\documentclass[10pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage{textcomp}
\usepackage{lmodern}
\usepackage[a4paper,margin=2.2cm]{geometry}
\usepackage{microtype}
\usepackage{parskip}
\usepackage{xcolor}
\usepackage{longtable,booktabs,array}
\usepackage{calc}
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\usepackage[normalem]{ulem}
\newcommand{\st}[1]{\sout{#1}}
\newcommand{\hxemdash}{\ifmmode\text{---}\else\textemdash\fi}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Conditional Gromov\textendash{}Hausdorff\textendash{}Prokhorov convergence of bipolar-oriented maps and two-dimensional locally causal dynamical triangulations to Liouville quantum gravity spheres},pdfauthor={Beno\^{\i}t Vignali}}
\begin{document}
\begin{center}
{\LARGE\bfseries Conditional Gromov--Hausdorff--Prokhorov convergence of bipolar-oriented maps and two-dimensional locally causal dynamical triangulations to Liouville quantum gravity spheres\par}
\vspace{0.8em}
{\large Three research notes, with an overview and a verification record\par}
\vspace{1.2em}
{\large Beno\^it Vignali\par}
Independent researcher, France --- ORCID 0009-0007-3541-4077\par
\vspace{0.6em}
Version 1, 10 December 2026\par
\end{center}

\begin{abstract}
These notes concern the metric scaling limits of random planar maps whose Liouville quantum gravity (LQG) parameter satisfies $\gamma<\sqrt2$, a range in which we know of no Gromov--Hausdorff--Prokhorov (GHP) convergence result. They build on an unrefereed, AI-written preprint released by OpenAI, \emph{Metric-measure limits of subcritical FK and spanning-tree planar maps} (24 September 2026, repository \texttt{openai/math}), which treats $\gamma=\sqrt2$ and $\gamma\in(\sqrt2,2)$ by a route whose central step is a rigidity theorem for local passage laws. The \emph{repair note} (RN) restates that rigidity theorem under closed axioms, for every $\gamma\in(0,2)$, repairs the gaps found in the spanning-tree half of the preprint, and checks the axioms for the spanning-tree model. The \emph{bipolar note} (BN) checks the same axioms for uniform bipolar-oriented maps, replacing the arguments of the preprint that assume independent walk coordinates, and concludes that these maps, with graph distance suitably rescaled, converge in the GHP topology to the $\sqrt{4/3}$-LQG sphere. Gwynne and Miller list this model among those to which their Conjecture~1.7 (arXiv:1905.00383) should apply. The \emph{LCDT note} (LN) does the same for two-dimensional locally causal dynamical triangulations on a causal diamond, at every face weight $\mu>0$, for the timelike (red) skeleton and for the full triangulation. All three results are conditional: on the parts of the preprint that are cited and not re-proved, on cited literature, and in places on steps proved at sketch level. The notes were written by an AI system (Claude Opus~5.5). They were checked by internal AI referee reports and by external reviews with ChatGPT (GPT-6.2) and Claude Opus~5.5. No human specialist has reviewed them. This overview states what is claimed, at which level each part was checked, and what remains open.
\end{abstract}

\section{Overview}

\subsection{What this document contains}

\begin{itemize}
\item \textbf{Part I, the repair note (RN), version 2.11.} The closed-axiom rigidity theorem (RN Theorem~1.10, which restates Theorem~8.30 of the preprint), the spanning-tree model ($\gamma=\sqrt2$), and repairs of Sections~17 and~19 of the preprint.
\item \textbf{Part II, the bipolar note (BN), version 2.10.} The axioms for uniform bipolar-oriented maps ($\gamma=\sqrt{4/3}$, $\kappa'=12$) and the main theorem, BN Theorem~1.1\_bp.
\item \textbf{Part III, the LCDT note (LN), version 2.7.} The axioms for the red skeleton and for the full triangulation of two-dimensional locally causal dynamical triangulations (LCDT), and Theorems~R and~T.
\end{itemize}

Each note is reproduced from its Markdown source without change to its text, except for the version history noted below; only the typesetting differs. The notes are working research notes, not a self-contained article. They cite the preprint (``the source'') by statement number and by line: ``$\ell N$'' means line $N$ of the plain-text extraction \texttt{main.txt} of the source. They use proofs of the source ``verbatim'' where these apply, and they refer to fragments (for example \texttt{bipolar/T26\_lemma152\_bp.md}), to scripts and to referee reports V1--V27 by file name. These files are in the archive deposited with this document on Zenodo, under the paths the notes give, except transcripts of AI conversations and working logs. The version history at the head of each Markdown source is left out here. Each note begins with its conventions and a summary (its Section~0).

\subsection{Main results}

\textbf{Rigidity (RN Theorem 1.10).} Fix $\gamma\in(0,2)$. A local kernel system $\mathbf K$ (a family of local passage laws on a $\gamma$-LQG background) that satisfies the closed axioms A1--A4 and A6 of RN~\S{}1.2 has equal optimal lower and upper constants, $c_{\mathbf K}=C_{\mathbf K}=:C$, with $C$ deterministic, and its limiting passage values are $C$ times the LQG metric $D_h$, simultaneously on all admissible open sets. RN checks the axioms for the spanning-tree model and repairs the steps of the source that the theorem needs (RN~\S{}0.3 lists what was found).

\textbf{Uniform bipolar-oriented maps (BN Theorem 1.1\_bp).} Let $P_n$ be a uniform plane bipolar orientation with $n$ edges, $d_n$ its graph distance (orientation forgotten), $\mu^P_n$ its degree measure (or the uniform vertex measure), and let $(S,D_h,\mu_h)$ be the unit-area $\sqrt{4/3}$-LQG sphere with its LQG metric and area measure. There are deterministic $a_n\to0$, given by an explicit self-normalizing formula (BN~(19.21)), such that
\[
\big(V(P_n),\,a_nd_n,\,\mu^P_n\big)\Longrightarrow(S,D_h,\mu_h)
\]
in the GHP topology, along all positive integers $n$. Status: [P-sk given C], conditional on RN Theorem~1.10 with RN's trust base and on the cited external results of BN~\S{}9.1.

\textbf{Two-dimensional LCDT on a causal diamond (LN Theorems R and T).} Fix $\mu>0$ and let $T_k$ be the LCDT configuration on the causal diamond with $k$ inner vertices, drawn with weight $\mu^F$, where $F$ is the number of red faces (uniform at $\mu=1$). Let $\gamma(\mu)\in(0,0.8022]$ be given by $\gamma(\mu)^2=\frac4\pi\arccos(-\rho(\mu))$ (at $\mu=1$, $\gamma^2=\frac4\pi\arccos\frac78\approx0.6434$). Theorem~R: with the graph distance of the red skeleton, rescaled by its own self-normalizing factor, $T_k$ converges in the GHP topology to the unit-area $\gamma(\mu)$-LQG sphere, along all $k\ge0$, with the uniform vertex measure or the other measures of LN~\S{}0.1. Theorem~T: the same holds for the graph distance of the full triangulation, with its own normalization. Status: [P-sk given C], conditional on RN, on the parts of BN reused by LN, and on the cited external results; Theorem~T also on the full-triangulation fragment and on the T forms of Section~17 (LN~\S{}0.1).

The precise statements, with all definitions and conditions, are RN~\S{}1.3, BN~\S{}\S{}0.1 and~1.3, and LN~\S{}0.1.

\subsection{Status of the claims}

Every statement in the notes carries a tag: \textbf{[P]} proved; \textbf{[P-sk]} proved at sketch level (every step named, routine measure-theoretic verifications not all written out); \textbf{[C]} rests on a cited statement that the verification did not re-prove (a statement of the source, with its lines, or a published result, with version and statement number); \textbf{[X]} open. ``P given C'' means proved assuming the cited items listed after it.

The three main theorems are \textbf{conditional}. They rest on the statements of the source that are used without re-proof (RN~\S{}4.2, BN~\S{}9, LN~\S{}9), on the cited literature, and on the P-sk steps listed in each note. One case is open and declared: in RN Theorem~1.10, the case of a nontrivial order (RN~\S{}1.3, [X]). It is not on the path of BN or LN, where the order is a singleton. The source itself is AI-written and unrefereed; its README calls its manuscripts ``raw research data'' and warns that unformalized results could have issues.

\subsection{How the notes were checked}

\textbf{Internal reviews.} Each fragment and each note was read by a separate instance of the writing AI system that saw only the text under review and its inputs (reports V1--V27, cited in the notes). Finite statements were checked by scripts, deposited with their logs.

\textbf{External reviews.} The proofs were then read in packets of 15--25 pages by ChatGPT (OpenAI, GPT-6.2) and by Claude Opus~5.5 (Anthropic), in new conversations without memory, under a fixed protocol. Some packets contained planted errors, to check that the reviewers find them. Further audits rechecked numerical values, citations, the transfers between the notes, and prior art.

\textbf{Findings.} The reviews raised 140 findings. None was fatal. Two were serious: a lemma of RN stated without a bound it needed (repaired in one line), and the nontrivial-order case above (now marked [X]). The others were minor or cosmetic. All resulting corrections are applied. They were validated by both reviewing systems, except a few late corrections (wording, and two minor fixes without effect on any conclusion), which were checked by the writing system only.

\textbf{Levels.} A target is at level \textbf{N2 (Opus)} when both reviewing systems judged it proved, or proved up to minor repairs, in a review with coverage of at least 80\%, and its corrections passed the final validation. ``Opus'' recalls that one of the two reviewing systems is the same as the writing system. A target is at level \textbf{N1} otherwise. A level applies to the proof at the level it declares: N2 on a ``P given C'' statement does not check the cited result. At N2 (Opus):
\begin{itemize}
\item RN: the proof of Theorem~1.10 in the case without order (Lemmas 1.2, 1.3, 1.8, 1.9, 1.11 with the source proof of its Lemma~8.12, 1.12, 1.13--1.16, 1.18, Props~1.17 and~1.19, \S{}\S{}1.6, 1.10--1.13), and the axioms for the spanning-tree model (Props~2.13, 2.16, 2.17, 2.20, Lemma~2.18, Theorem~2.22).
\item BN: the kernel bound (G), Lemma~15.4\_bp, the RN statements reused for the bipolar model, Section~19 (the sphere), the locality of the bipolar outputs, and the axioms (Props~2.13\_bp, 2.17\_bp, 2.20\_bp, Lemma~2.18\_bp, Theorem~2.22\_bp, the use of Lemma~15.4\_bp in RN Prop.~2.16).
\item LN: the kernel inputs (Lemmas G-a to G-c, bounds K1--K4), the full triangulation (Theorem~2.6\_T and its lemmas, except the items listed below), the transfers from BN \S{}\S{}2, 5, 6 and~7 listed in the table of levels, the volume-growth input, and the axioms A4 and A6 for both metrics. Theorems~2.22\_LCDT and~2.22\_T are at N2 (Opus) at their declared level, that is, given their listed inputs, some of which are at N1.
\end{itemize}
Still at level N1 (one of the two reviewing systems could not decide, usually because a cited text was not in the packet):
\begin{itemize}
\item LN: Lemma~15.4\_LCDT, used for the axioms A1--A3 of both metrics, and Theorem~2.6\_LCDT (red skeleton); part of the transfers of Sections 13--19 (13.E, (13.4), 14.1--14.4, 15.3, Section~17, 3.10, 3.11, 19.2); Lemma~K.1(c)--(e), Lemmas T3.6\_T, T3.7\_T, and item (ii$'$) of Theorem~2.6\_T.
\item BN: Props~15.5, 3.7 and~3.8.
\item Citations: 9 of the 23 audited citation lines were read by one reviewing system only.
\end{itemize}
The continuum locality statements T3.7\_bp(ii) and T3.7\_T(ii) are [P-sk] and declared as such. Parts of the notes not listed above were not targets of a protocol packet (for example the discrete encodings, the continuum facts at $\kappa'=12$ and Theorem~2.6\_bp of BN, and Section~3 of RN). They rest on the internal reviews and, for RN and BN, on earlier external reviews of the whole notes.

\textbf{What the verification does not certify.} No human specialist has read the notes. All reviewers are AI systems, which may share blind spots; one of them is the same as the writing system. The planted-error calibration is small. Statements of the source cited as C were checked for their use, not re-proved, except where a note says otherwise. The archive contains the table of levels (\texttt{verification/verification\_levels.md}); each note's \texttt{changelog.md} records its corrections.

\subsection{Prior art}

Searches made on 8, 9 and 10 December 2026 found no work that announces or proves GHP convergence to an LQG sphere for uniform bipolar-oriented maps, for LCDT, or for any walk-encoded planar map model with $\gamma<\sqrt2$. Borga and Gwynne (arXiv:2510.26123) treat directed distances in bipolar-oriented triangulations. Gwynne and Miller (arXiv:1905.00383, Conjecture~1.7) pose the general question and name bipolar orientations ($\gamma=\sqrt{4/3}$) among the models to which it should apply. An independent novelty review classifies the conditional main theorem of BN and the repaired rigidity theorem of RN as new, as conditional results; the kernel bound (G) as new in the stated form but close to a known bounded-jump result; and two auxiliary identities as known (BN~\S{}0.7). The notes make no priority claim beyond the date of this deposit. The LCDT model on a causal diamond and its encoding were the subject of an earlier note by the same author (Zenodo, doi:10.5281/zenodo.24981392; Hexagon 2612.00829).

\subsection{Use of AI}

The notes were written by an AI system, Claude Opus~5.5 (Anthropic), used through Claude Code, from 8 to 10 December 2026: literature search, proofs, scripts and the whole text, including this overview. The author chose the direction of the work, set the working rules (search the literature before proving anything, check every result independently) and took the decisions at each stage. ChatGPT (OpenAI) and Claude Opus~5.5 were used as reviewers. No human specialist has reviewed this work. The author takes responsibility for its content.

\subsection{Licences and source material}

This document is released under the Creative Commons Attribution 4.0 International licence. The source preprint is released by OpenAI under the Apache License~2.0 in the repository \texttt{openai/math} (\url{https://github.com/openai/math}). The notes comment on it and quote it by statement and line number. The archive contains the PDF of the source and the plain-text extraction \texttt{main.txt} that the line numbers refer to, unchanged, with a copy of the Apache License~2.0.

\subsection{References cited in this overview}

\begin{itemize}
\item OpenAI, \emph{Metric-measure limits of subcritical FK and spanning-tree planar maps}, preprint, 24 September 2026, \url{https://github.com/openai/math} (Apache License 2.0).
\item J.~Borga and E.~Gwynne, arXiv:2510.26123 (directed distances in bipolar-oriented triangulations).
\item E.~Gwynne and J.~Miller, \emph{Existence and uniqueness of the Liouville quantum gravity metric for $\gamma\in(0,2)$}, arXiv:1905.00383, Conjecture~1.7.
\item R.~Kenyon, J.~Miller, S.~Sheffield and D.~B.~Wilson, \emph{Bipolar orientations on planar maps and SLE$_{12}$}, arXiv:1511.04068.
\item B.~Vignali, \emph{Two-dimensional locally causal dynamical triangulations on a causal diamond: transversal structures, space--time duality and Liouville quantum gravity}, Zenodo, 2026, doi:10.5281/zenodo.24981392.
\end{itemize}
Each note has its own list of literature keys, with versions and statement numbers.

\clearpage
\tableofcontents
\clearpage
\part{The repair note (RN)}
\hypertarget{rn-a-repair-note-for-the-spanning-tree-half-of-metric-measure-limits-of-subcritical-fk-and-spanning-tree-planar-maps}{%
\section{A repair note for the spanning-tree half of "Metric-measure limits of subcritical FK and spanning-tree planar maps"}\label{rn-a-repair-note-for-the-spanning-tree-half-of-metric-measure-limits-of-subcritical-fk-and-spanning-tree-planar-maps}}

\textbf{Closed-axiom rigidity (Theorem 8.30\ensuremath{{}^{\prime}}), its verification for the spanning-tree model, and repairs of Sections 15--17 and 19}

\emph{Consolidated repair note, version 1 (2026-12-09). It assembles the repair fragments R1, R1b and R4 v2 and the referee reports V1--V10b into one text, with every outstanding correction applied.}

\textbf{Source.} OpenAI, \emph{Metric-measure limits of subcritical FK and spanning-tree planar maps}, preprint dated 24 September 2026, released under the Apache License 2.0 in the repository \texttt{openai/\allowbreak{}math} (https://github.com/openai/math). The source is AI-written and unrefereed. This note is a commentary on it and a derivative work under that licence. It quotes the source only by section, statement and line number. "\ensuremath{\ell}N" means line N of the plain-text extraction \texttt{main.\allowbreak{}txt} (11,996 lines) used by every fragment and review.

\textbf{How to read this note.} Read it next to the source. Section and statement numbers with a prime (8.30\ensuremath{{}^{\prime}}, 8.14\ensuremath{{}^{\prime}}, \ldots) are restatements that replace the source\textquotesingle s statements. Unprimed numbers refer to the source. Short proofs are given in full. Long proofs that were cold-checked in a fragment and are not changed here are given as a numbered outline, with a pointer to the fragment that has every line.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{rn-conventions}{%
\subsection{Conventions}\label{rn-conventions}}

\hypertarget{rn-status-tags}{%
\subsubsection{Status tags}\label{rn-status-tags}}

Every statement carries one tag.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Tag
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Meaning
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{{[}P{]}} & Proved. The proof is in this note, or in the named fragment with its outline here. \\
\textbf{{[}P-sk{]}} & Proved at sketch level: every step is named, and routine measure-theoretic verifications are not all written out. \\
\textbf{{[}C{]}} & Rests on a cited statement that this verification did not re-prove: either a statement of the source (with its lines) or a literature result (\S{}4). \\
\textbf{{[}X{]}} & Open. \\
\end{longtable}

After the tag, a second label records who checked the step.

\begin{itemize}
\tightlist
\item
  "ref. Vn" means that referee Vn cold-checked it.
\item
  "author only" means that only the fragment\textquotesingle s author checked it.
\item
  "\textbf{new}" marks text written for this note, to close a listed correction. In version 1 it had been checked only by the author of this note. The nine new items listed in \S{}4.3 have since been seen by one referee, V11, and their labels now include "ref. V11".
\item
  "new in v2, V11" marks text added in version 2 to carry out a correction of V11. It has been checked only by the author of this note.
\item
  A label "V19-n" or "V20 Fn.m" after text added in version 2.2 marks text that carries out that correction of V19 or V20. Its wording follows the review; its integration has been checked only by the author of this note.
\item
  A label "V21 \ldots", "V22 \ldots" or "V23-n" after text added in version 2.3 marks text that carries out that item of V21, V22 or V23. Its wording follows the review; its integration has been checked only by the author of this note.
\item
  "\textbf{new}" is a provenance label: it says the text was written for this note, not that the mathematics is new in the literature. Claims about the literature are those of the prior-art table \texttt{bipolar/\allowbreak{}prior\_\allowbreak{}art\_\allowbreak{}table.\allowbreak{}md}.
\end{itemize}

"P given C" means: proved, assuming the cited {[}C{]} items listed after it.

\hypertarget{rn-fragments-and-reviews}{%
\subsubsection{Fragments and reviews}\label{rn-fragments-and-reviews}}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Label
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
File (under \texttt{lcdt\_\allowbreak{}ghp/\allowbreak{}})
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Content
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
R1 & \texttt{repair/\allowbreak{}R1\_\allowbreak{}axioms.\allowbreak{}md} & closed axiom list A0--A6, Thm 8.30\ensuremath{{}^{\prime}}, Prop. 8.28\ensuremath{{}^{\prime}} \\
R1b & \texttt{repair/\allowbreak{}R1b\_\allowbreak{}prop814.\allowbreak{}md} & Cor. 8.6(2)\ensuremath{{}^{\prime}}, Prop. 8.14\ensuremath{{}^{\prime}}, Lemma A5\ensuremath{{}^{\prime}}; \S{}5 lists 11 edits to R1 \\
R4 v2 & \texttt{repair/\allowbreak{}R4\_\allowbreak{}tree\_\allowbreak{}repairs\_\allowbreak{}v2.\allowbreak{}md} & tree-model repairs (Sections 15, 17, 19), V7 corrections applied \\
V1, V2 & \texttt{reviews/\allowbreak{}V1\_\allowbreak{}def82.\allowbreak{}md}, \texttt{reviews/\allowbreak{}V2\_\allowbreak{}rigidity.\allowbreak{}md} & Def. 8.2 and hidden hypotheses HH1--HH8; Section 8 gaps G1--G13 \\
V3, V4, V5 & \texttt{reviews/\allowbreak{}V3\_\allowbreak{}lemma152.\allowbreak{}md}, \texttt{V4\_\allowbreak{}sec17\_\allowbreak{}inputs.\allowbreak{}md}, \texttt{V5\_\allowbreak{}sec19.\allowbreak{}md} & Section 15 (Lemma 15.2); Section 17; Section 19 \\
V6, V7 & \texttt{reviews/\allowbreak{}V6\_\allowbreak{}R1\_\allowbreak{}referee.\allowbreak{}md}, \texttt{V7\_\allowbreak{}R4\_\allowbreak{}referee.\allowbreak{}md} & cold referees of R1 and R4 v1 \\
V8, V9 & \texttt{reviews/\allowbreak{}V8\_\allowbreak{}R1b\_\allowbreak{}referee.\allowbreak{}md}, \texttt{V9\_\allowbreak{}R4v2\_\allowbreak{}referee.\allowbreak{}md} & cold referees of R1b and R4 v2 \\
V10a, V10b & \texttt{reviews/\allowbreak{}V10a\_\allowbreak{}sec8\_\allowbreak{}lemmas.\allowbreak{}md}, \texttt{V10b\_\allowbreak{}sec15\_\allowbreak{}16.\allowbreak{}md} & Lemmas 8.8--8.13; Prop. 15.1, Lemmas 15.6, 15.8, 16.1, 16.3, Prop. 16.4, Thm 16.5 \\
V11 & \texttt{reviews/\allowbreak{}V11\_\allowbreak{}note\_\allowbreak{}referee.\allowbreak{}md} & cold referee of this note (version 1); its corrections are applied in version 2 \\
V19 & \texttt{reviews/\allowbreak{}V19\_\allowbreak{}sec8\_\allowbreak{}rederivation.\allowbreak{}md} & blind re-derivation of Props 8.15, 8.26 (singleton order), Lemmas 8.19, 8.20, Cor. 8.6(1) with Lemma 8.5 (upper form), Prop. 8.31, Lemma 8.32; its corrections are applied in version 2.2 \\
V20 & \texttt{reviews/\allowbreak{}V20\_\allowbreak{}sec15\_\allowbreak{}rederivation.\allowbreak{}md} & blind re-derivation of Props 15.5, 15.9, Lemma 15.7 and Route A, the identification \(\lambda=Cu^p\) (Thm 17.3), and V3 F10a; its corrections are applied in version 2.2 \\
CS & \texttt{repair/\allowbreak{}trust/\allowbreak{}continuum\_\allowbreak{}steps.\allowbreak{}md} & proofs of the four continuum steps (Thms 1.0, 2.0, 3.5 with Cor. 3.6 and Lemma 3.7, Thm 4.0 with Cor. 4.6); each is P given C \\
GN & \texttt{repair/\allowbreak{}trust/\allowbreak{}ghs\_\allowbreak{}and\_\allowbreak{}numbers.\allowbreak{}md} & proofs of GHS v3 Lemmas 3.11, 3.13, 3.14 (Thm G.2, Props G.3, G.4); theorem-number check (\S{}1); random-closed-set facts (\S{}2) \\
V21 & \texttt{reviews/\allowbreak{}V21\_\allowbreak{}trust\_\allowbreak{}proofs.\allowbreak{}md} & cold referee of CS and GN; minor points applied in version 2.3 \\
V22 & \texttt{reviews/\allowbreak{}V22\_\allowbreak{}sec17\_\allowbreak{}verbatim\_\allowbreak{}rows.\allowbreak{}md} & line-by-line re-reading, for the bipolar model, of the statements of this note that the bipolar note uses verbatim (\S{}3.1 and the \S{}2 rows listed in \S{}0.2) \\
V23 & \texttt{reviews/\allowbreak{}V23\_\allowbreak{}tangent\_\allowbreak{}forcing.\allowbreak{}md} & blind re-derivation of Lemma 1.18 and the interfaces of Prop. 1.19; its corrections (\S{}8) are applied in version 2.3 \\
ext. & \texttt{reviews/\allowbreak{}external/\allowbreak{}review\_\allowbreak{}chatGPT\_\allowbreak{}2026-\allowbreak{}12-\allowbreak{}09.\allowbreak{}md}, \texttt{review\_\allowbreak{}Fable\_\allowbreak{}2026-\allowbreak{}12-\allowbreak{}09.\allowbreak{}md} & external reviews: cross-vendor (ChatGPT) and Claude Fable 5.2; they concern mainly the bipolar note \\
registry & \texttt{repair/\allowbreak{}claims\_\allowbreak{}registry.\allowbreak{}md} & status registry of the repair project \\
\end{longtable}

Item labels such as "V8 G-1" or "V10a F5" refer to the findings tables of those reports. V19\textquotesingle s corrections are its \S{}5 items 1--9, cited "V19-1" to "V19-9". V20\textquotesingle s findings are F1.1--F4.3 (its \S{}\S{}1--4); its corrections for this note are its \S{}6.1 items 1--7. The source\textquotesingle s own gap labels are V2\textquotesingle s G1--G13, V1\textquotesingle s HH1--HH8, and the F-items of V3, V4 and V5. Every one of them appears in the table of \S{}5.

\hypertarget{rn-notation}{%
\subsubsection{Notation}\label{rn-notation}}

\begin{itemize}
\tightlist
\item
  \(\gamma\in(0,2)\), \(Q=2/\gamma+\gamma/2\), \(d_\gamma\) the LQG dimension, \(p=1/d_\gamma\), \(\xi=\gamma p\), \(\chi=2/\gamma-\gamma/2\). Also \(\lambda>1\), \(v_i=\lambda^{-i}\), \(c_v=\gamma^{-1}\log v\), \(w_i=v_i^{\,p}\).
\item
  \(S_a\) multiplies every recorded cost by \(a\). \(B_r=B_r(0)\), \(\bar B\) is a closed disk, and \(U\Subset V\) means \(\overline U\subset V\) with \(\overline U\) compact.
\item
  To remove notation clashes flagged by V2 C1, V6 C-6, V10a F9, V11 F-T2 and V19-3, seven symbols are renamed:
\end{itemize}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Old symbol
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
New symbol
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Meaning
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\beta\) (Lemma 8.12) & \(b_{\rm cov}\) & the covering fraction \\
\(\rho^\infty\) (R1) & \(w^\infty\) & the crossed width \\
"2C2N" (\ensuremath{\ell}3814, \ensuremath{\ell}3819) & \(2^{C_2N}\) & the number of subsets of the at most \(C_2N\) trials (binomial bound; v2.10, O-133) \\
\(A'\) (Reg3 constant, R1b \S{}3.1) & \(A_3\) & the upper bound in (Reg3). \(A'\) now denotes only the annulus of \ensuremath{\ell}3553--3554 (V11) \\
\(V_0\) (disk of Prop. 1.19 Step 5) & \(V_{\rm cov}\) & the coverage disk. \(V_0\) now denotes only \(B_4\) of (AT) and Lemmas 1.14--1.15 (V11) \\
\(a\) (outer-shell constant of Prop. 8.26) & \(a_{\rm out}\) & the outer-shell constant. \(a\) remains the radius exponent of Lemma 1.11 (V11) \\
\(A'\) (\ensuremath{\ell}4602, \ensuremath{\ell}4646; Prop. 8.26) & \(A_1\) & the thin-domain connection bound of Lemma 8.20(iii), as in Prop. 1.19 Step 4 and \S{}1.10 item 7. The letter \(A'\) is reserved for the annulus of \ensuremath{\ell}3553 (V19-3) \\
\end{longtable}

The letter \(\rho\) is kept for the law of the imaginary input.

\begin{itemize}
\tightlist
\item
  \ensuremath{\mathfrak{F}}\ensuremath{\mathfrak{G}} is R4\textquotesingle s first-generation class (renamed from \ensuremath{\mathfrak{G}} by V7-10). \ensuremath{\mathfrak{G}} is R1\textquotesingle s class of field laws.
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{rn-summary}{%
\subsection{0. Summary}\label{rn-summary}}

\hypertarget{rn-what-the-source-claims}{%
\subsubsection{0.1 What the source claims}\label{rn-what-the-source-claims}}

\textbf{Main theorem.} Theorem 1.1 (\ensuremath{\ell}211--219) states Gromov--Hausdorff--Prokhorov (GHP) convergence of uniform spanning-tree-decorated planar maps, suitably rescaled, to the \(\sqrt2\)-LQG sphere. It states the same for subcritical FK-decorated maps, towards \(\gamma\)-LQG with \(\gamma\in(\sqrt2,2)\).

\textbf{Route for trees.}

\begin{itemize}
\tightlist
\item
  \textbf{Section 8: abstract rigidity.} Def. 8.2 (\ensuremath{\ell}3331) lists the properties of an "admissible family of local passage laws". Thm 8.30 (\ensuremath{\ell}4813--4824, stated for \(\gamma\in[\sqrt2,2)\)) says that such a law with finite positive optimal constant is a constant multiple of the LQG metric. The proof runs through:

  \begin{itemize}
  \tightlist
  \item
    Lemma 8.12 (\ensuremath{\ell}3718), the annulus transfer;
  \item
    Prop. 8.14 (\ensuremath{\ell}3894), amplification;
  \item
    Prop. 8.15, the equality tangent;
  \item
    Prop. 8.28 (\ensuremath{\ell}4689), rigidity from local forcing.
  \end{itemize}
\item
  \textbf{Sections 13--16: the tree model.}

  \begin{itemize}
  \tightlist
  \item
    Mullin\textquotesingle s encoding and the bilateral Brownian contour build the discrete passage data.
  \item
    Section 15 extracts certificate limits: Prop. 15.1 (\ensuremath{\ell}8959), Lemma 15.2 (finite-band reconstruction), Prop. 15.5 (product structure), Prop. 15.9 (affine covariance).
  \item
    Section 16 verifies the axioms (Lemma 16.2, \ensuremath{\ell}10144) and proves finiteness of the constant (Prop. 16.4, \ensuremath{\ell}10266--10353).
  \item
    Thm 16.5 (\ensuremath{\ell}10378) applies Thm 8.30 to the tree laws.
  \end{itemize}
\item
  \textbf{Section 17: the full sequence.} It chains dyadic scales in the continuum (Prop. 17.1) and runs a first-failure argument over compact classes of rigid laws (\S{}17.2--17.3). Thm 17.3 (\ensuremath{\ell}10737) obtains a single normalisation.
\item
  \textbf{Section 19 (\ensuremath{\ell}11385).} It transfers the result from the cone to the sphere by excursion sewing (Prop. 19.5, \ensuremath{\ell}11778).
\end{itemize}

This note covers only the spanning-tree half and the abstract Section 8. The FK half is outside its scope (\S{}4.2).

\hypertarget{rn-what-was-verified}{%
\subsubsection{0.2 What was verified}\label{rn-what-was-verified}}

\textbf{Reviews of the source.}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Report
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Scope
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Verdict
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
V1 & Def. 8.2 & open hypothesis list; eight hidden hypotheses HH1--HH8; per-axiom table for the tree model \\
V2 & rigidity chain of Section 8 & gaps G1--G7 and G13; no error in Lemmas 8.19, 8.20 (small defects (i)--(iii)) and 8.22, Prop. 8.26, the output count (G8--G12) \\
V3 & Lemma 15.2 and Section 15 & F-items; no a.s. coupling (F5); Lemma 15.7 sketched (F13) \\
V4 & Section 17 & F1--F8 \\
V5 & Section 19 & F1--F12 \\
V10a & Lemmas 8.8--8.13 & no fatal error; hypothesis list and constants of Lemma 8.12 to be closed \\
V10b & Prop. 15.1, Lemmas 15.6, 15.8, 16.1, 16.3, Prop. 16.4, Thm 16.5 & no fatal error; A4(b),(c) proofs; threshold transfer \\
V19 & Section 8: Props 8.15, 8.26 (singleton order), Lemmas 8.19, 8.20, Cor. 8.6(1) with Lemma 8.5 (upper form), Prop. 8.31, Lemma 8.32; blind plan, then line-by-line comparison (blind condition partly broken in three places, V19 \S{}\S{}2, 4) & all correct; no fatal or serious finding; two minor scope findings (Cor. 8.6(1) before \(C<\infty\); Lemmas 1.14--1.16 stated under \(C<\infty\)); cosmetic items; (R5) checked against arXiv:2512.09219 \\
V20 & Section 15: Props 15.5, 15.9, Lemma 15.7 and Route A; the identification \(\lambda=Cu^p\) (Thm 17.3); V3 F10a; blind plan, then line-by-line comparison & all match; no fatal or serious finding on the proof path (5 minor, 7 cosmetic); Lemma 15.7\textquotesingle s reconstruction clause is a sketch (V3 F13) but off the path, and Route A replaces it completely; F10a can be closed \\
\end{longtable}

\textbf{Repair fragments and their cold referees.}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Fragment
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Cold referee
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Outcome
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
R1 & V6 & no fatal error \\
R1b & V8 & correct; two minor gaps \\
R4 v1 & V7 & V7-1 to V7-16 \\
R4 v2 & V9 & V7 fixes resolved; two minor gaps \\
CS, GN (trust-base proofs, \S{}4.1) & V21 & CS: all four steps correct as "P given C", no fatal or serious finding; minor points (Thm 2.0(c) is a definition plus a citation; a removable forward reference in Step 2; Step 4 rests on a pathwise reading of DMS Thm 1.9). GN: correct; GHS L. 3.7 has a two-line proof, so Thm G.2 is P; 11 theorem numbers confirmed \\
\end{longtable}

\textbf{Reviews of version 2.2 (integrated in version 2.3).}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Report
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Scope
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Verdict
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
V22 & \S{}3.1 (Section 17) and the rows of \S{}2 that the bipolar note uses verbatim (Prop. 2.4, Def. 2.8, Thm 2.9, Lemmas 2.10, 2.12, Def.--Lemma 2.15, Prop. 2.16, Lemma 2.21, Thm 2.22), re-read line by line for the bipolar model & no item fails; no fatal or serious finding; one minor fix (the "lift" of internal paths, now bipolar Lemma 13.G(g)\_bp) and cosmetic items, all in the bipolar note \\
V23 & Lemma 1.18 and the interfaces of Prop. 1.19; blind derivation, then line-by-line comparison & no error; one minor measurable-selection gap (V23-1, closed below); X2 proved (V23 \S{}4); cosmetic items V23-3 to V23-10, applied \\
external, cross-vendor (ChatGPT) & mainly the bipolar note, with this note as its trust base & final: 0 fatal, 0 serious, 1 minor confirmed (bipolar Theorem D Step 4, Finding 5C; repaired in the bipolar note); "major verification revision, not rejection" \\
external, Claude Fable 5.2 & the bipolar note, this note and the source (the three texts only, no fragments or scripts) & final: no finding survives as fatal, serious or minor; items 2, 7, 10, 13 confirmed as cosmetic, all in the bipolar note \\
\end{longtable}

V22 and V23 are instances of the same AI system as the earlier referees. Fable is a different model of the same vendor; ChatGPT is a model of another vendor. Their probabilities are in \S{}0.4 and \S{}4.

\textbf{Computational checks.} Counts are taken from the review files and their logs. None of them proves a continuum statement. Each tests a discrete identity, a formula or an inequality that a proof uses.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Check (report, script)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
What was tested
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Count
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Failures
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
V3, \texttt{v3\_\allowbreak{}mullin\_\allowbreak{}check.\allowbreak{}py} & Mullin bijection, \(n\le5\): counts 2, 10, 70, 588, 5544 against the Tutte counts & all walks & 0 \\
V3 & internal graphs \(G_I\) (functionality, injectivity, edges, connectivity, monotonicity, distances) on quadrant excursions \(n\le5\) and free windows & 428,926 intervals (394,486 + 34,440) & 0 (214,024 non-induced intervals, as the source states) \\
V3 & band (record/min) rule & 9,796 cross links (9,331 L, 465 R) & 0 mismatches \\
V5, \texttt{v5\_\allowbreak{}*.\allowbreak{}py} & exhaustive excursion sewing, \(n\le7\) & 613,470 walks at \(n=7\) & 0 \\
V5 & chain and internal-vs-ambient inequalities & 774,000 & 0 \\
V5 & constant \(32/\pi\) & to \(2\cdot10^{-22}\) & -- \\
V5 & \(\sup E f^2\approx2.15\) against the continuum value 2.1493 & -- & consistent \\
V5 & Lemma 19.3 formula & 10,515 entries & 0 \\
V5 & density fit & \(\chi^2=539\) on 587 degrees of freedom & consistent \\
V7, \texttt{v7\_\allowbreak{}seam\_\allowbreak{}check.\allowbreak{}py} & seam coincidence (R4 Lemma 3.3), forward and backward chord pairs on lazy paths, \(n=4..10\) & 24,628,941 + 24,628,941 pairs & 0 \\
V7 & the same, other test families & 13,499,287 band tests; 42,692 triples; 3,439 \(\sigma_+\) cases; axial walks \(n\le7\) with 2,613,760 \ensuremath{\times} 2 pairs; random axial walks with 1,950,304 \ensuremath{\times} 2 pairs & 0 \\
V9 (script not retained in the project) & Lemma 2.6A forward constant & 20,000 random sequences & 0 \\
V10a, \texttt{v10a\_\allowbreak{}gff\_\allowbreak{}checks.\allowbreak{}py} & C1: covariance identities of Lemmas 8.10--8.11 & 3 configurations & agreement to \(\le4\cdot10^{-16}\) \\
V10a & C2--C3: Monte Carlo of the profiles & error \(7\cdot10^{-5}\to1.7\cdot10^{-5}\); decorrelation ratios 9.4, 3.7, 2.4 & consistent \\
V10a & C4: eigenvalue inequality at \ensuremath{\ell}3688--3691 & 20,000 random cases & 0 \\
V10a & C5: first-upward-crossing assignment & 4,000 walks & 0 \\
V10a & C6: exponent algebra; the constant \(B\) grows like \((Q-2)^{-1}\) as \(\gamma\to2\) & \(\gamma\in\{0.5,1,\sqrt2,1.9,1.99\}\) & consistent \\
V10b, \texttt{v10b\_\allowbreak{}exhaustive.\allowbreak{}py} & all \(4^N\) walks, \(N\le8\): window consistency, edge injection, distance monotonicity, concatenation (14.2), \(X_I\le\lvert I\rvert\), the dyadic diameter bound of Lemma 14.2, Lemma 14.1 & 38,856,644 pairs + 13,191,344 triples + 2,922,420 intervals = 54,970,408 tests & 0 \\
V10b, \texttt{v10b\_\allowbreak{}algebra.\allowbreak{}py} & (16.1), the chart of Lemma 16.1, \(v=2^{-21}\), (16.6), (16.7), Prop. 8.31 constants, Lemma 8.32 counting & \(10^5\) / \(10^4\) / \(10^5\) random tests & 0 \\
V10b, \texttt{v10b\_\allowbreak{}montecarlo.\allowbreak{}py} & dyadic norms up to \(n=2^{13}\); Lemma 15.3 at fixed and identified cuts & -- & fixed cuts decay; identified cuts do not (\(\approx0.25A_j\)), so the singleton-fibre hypothesis is essential \\
V21, \texttt{v21\_\allowbreak{}ghs\_\allowbreak{}sewing.\allowbreak{}py} & GHS L. 3.11 (all clauses, lines computed geometrically from the rotation system) on nested window pairs; GHS L. 3.7; the sentence in GHS\textquotesingle s proof of L. 3.14 & 232,731 window pairs; 9,933,914 L. 3.7 edge instances & 0 (the L. 3.14 proof sentence is false in 115,706 windows; the lemma holds) \\
V21, \texttt{v21\_\allowbreak{}params.\allowbreak{}py} & parameter facts of CS at \(\kappa'=8,12\): IG4 angle ranges for G1(c),(d), G1(b), Benoist covariance exponent \(=Q\), force point & 2 parameter sets & 0 \\
V23, \texttt{v23\_\allowbreak{}tangent\_\allowbreak{}forcing\_\allowbreak{}checks.\allowbreak{}py} & \(\gamma\)-dependence of the constants; budgets of Prop. 1.19 Step 4; margin chain; a toy model for A2 under limits (Lemma 1.18 Step 4); restriction continuity of record spaces (Lemma 1.18 Step 0) & 5 check groups & 0 \\
\end{longtable}

V10b also notes a limit of the numerical work: (14.5) needs moments of order \(k\ge49\) at \(\gamma=\sqrt2\), which simulation cannot estimate.

\hypertarget{rn-what-was-found}{%
\subsubsection{0.3 What was found}\label{rn-what-was-found}}

\textbf{No fatal error} was found by any of the eleven review reports (V1--V10b), each within its assigned scope. The gaps fall into seven categories.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Open statements in Section 8.}

  \begin{itemize}
  \tightlist
  \item
    Def. 8.2 is not a closed list (V2 G1; V1 HH1--HH8).
  \item
    Lemma 8.12 is applied under the open hypothesis "the common intrinsic local-kernel properties stated above" (V10a F1).
  \item
    Its constants depend on more than the source says (V10a F5).
  \end{itemize}
\item
  \textbf{Logical gaps in the rigidity proof.} Each is repaired in \S{}1.

  \begin{itemize}
  \tightlist
  \item
    Prop. 8.14 must be re-applied to the tangent (V2 G2/HH6).
  \item
    The product structure must pass to limits (G3).
  \item
    The scope of Lemma 8.12 (G4): which law, the enlarged kernel, the geometry.
  \item
    The cut at first/last visit (G5).
  \item
    Hausdorff attainability (G6).
  \item
    The exterior patch must be bounded (G7).
  \item
    The continuum form of Cor. 8.6(2) and Prop. 8.14 (R1 X1).
  \item
    Measurability of the shell events (V8 G-1).
  \end{itemize}
\item
  \textbf{Missing probabilistic framework for the tree model.}

  \begin{itemize}
  \tightlist
  \item
    Almost-sure statements are made without a coupling (V3 F5, V10b F-1).
  \item
    Undefined objects and measurable selections (F5\ensuremath{{}^{\prime}}, F9).
  \item
    The clock is missing (F10b).
  \item
    The closure Lemma 15.7 is only sketched (F13).
  \item
    Lemma 15.6 has no probability quantifiers (V10b F-8 to F-10).
  \end{itemize}
\item
  \textbf{Axioms of the tree model not verified in the source.}

  \begin{itemize}
  \tightlist
  \item
    A4(b) and A4(c) (V10b F-5).
  \item
    Kernels on all bounded sets (V10b \S{}9.3).
  \item
    The cone-to-Gaussian threshold transfer and the \(2^{-21}\) index shift (V10b F-19).
  \item
    A trap: the "A5 is a lemma" route cannot be used inside the proof of \(C<\infty\) (V10b F-18).
  \end{itemize}
\item
  \textbf{Section 17.}

  \begin{itemize}
  \tightlist
  \item
    Undefined classes and closure (V4 F2, F3).
  \item
    Identification of shifted limits (V4 F4).
  \item
    Forward laws (V7-3).
  \item
    Integer units (V7-6).
  \item
    Joint shell tests (V9-1) and joint extraction (V9-5).
  \end{itemize}
\item
  \textbf{Section 19.}

  \begin{itemize}
  \tightlist
  \item
    Excursion versions of Section 15 are asserted, not proved (V5 F2).
  \item
    What is reweighted (F3).
  \item
    The root fibre (F5).
  \end{itemize}
\item
  \textbf{Cosmetic items and misprints.} Examples: (15.17) is missing \(N^{-1/2}\) (V3 F12); the Mullin citation (F1). All are listed in \S{}5.
\end{enumerate}

\hypertarget{rn-what-this-note-supplies}{%
\subsubsection{0.4 What this note supplies}\label{rn-what-this-note-supplies}}

\begin{itemize}
\tightlist
\item
  \textbf{\S{}1, Theorem 8.30\ensuremath{{}^{\prime}}.} A closed-axiom form for every \(\gamma\in(0,2)\) under A1--A4 and A6, with:

  \begin{itemize}
  \tightlist
  \item
    Lemma 8.12\ensuremath{{}^{\prime}} under the closed hypotheses H1--H6;
  \item
    Cor. 8.6(2)\ensuremath{{}^{\prime}}, Prop. 8.14\ensuremath{{}^{\prime}}, Lemma A5\ensuremath{{}^{\prime}} and Prop. 8.28\ensuremath{{}^{\prime}}, with every R1b \S{}5 edit and every V6, V8 and V10a correction applied.
  \end{itemize}
\item
  \textbf{\S{}2, the tree model.} The spanning-tree kernel system satisfies A0--A4 and A6. This section integrates R4 v2, the V9 corrections and V10b\textquotesingle s proofs of A4(b),(c).
\item
  \textbf{\S{}3, Sections 17 and 19.} Their repairs, including the joint shell test (V9-1) and the joint extraction (V9-5).
\item
  \textbf{\S{}4, the trust base.} The external results and the unchecked source statements on which the conclusion rests.
\item
  \textbf{\S{}5, the gap table.} Every gap, where it is repaired, and its status.
\item
  \textbf{\S{}0.5, conflicts.} Conflicts between fragments, and the version adopted for each.
\end{itemize}

\textbf{Referee probabilities.} These are the referees\textquotesingle{} subjective estimates; this note does not re-estimate them.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Report
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
(a) correct as written
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
(b) after the fixes
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
V6 on Thm 8.30\ensuremath{{}^{\prime}} / R1 skeleton & 0.65 for \(\gamma\in[\sqrt2,2)\) & 0.60 for \(\gamma\in(0,\sqrt2)\) \\
V8 on R1b & 0.75 & 0.88 \\
V7 on R4 v1 & \ensuremath{\approx} 0.10 & \ensuremath{\approx} 0.80 \\
V9 on R4 v2 & 0.65 & 0.88 \\
V10a on Lemmas 8.8--8.13 (as statements) & \ensuremath{\approx} 0.30 & \ensuremath{\approx} 0.93 \\
V10b on \S{}\S{}15.1, 15.4, 16 & \ensuremath{\approx} 0.25 & \ensuremath{\approx} 0.8 (\ensuremath{\approx} 0.9 conditional on Section 8 and the readability citations) \\
V5 on Section 19 (conditional on Thm 17.3, Lemma 15.2, Thm 13.2) & 0.75 & 0.97 \\
V4 on the whole tree half (Sections 13--17 and 19), taking Thm 8.30 as a black box & about 5\% & about 35\% ("repairable without a new idea") \\
V19 on the Section 8 items of \S{}0.2 (each as used in this note) & --- & Prop. 8.15: 0.95; Lemma 8.19: 0.97; Lemma 8.20: 0.93; Prop. 8.26 (singleton order): 0.92; Cor. 8.6(1) with Lemma 8.5 (upper): 0.93; Prop. 8.31: 0.95; Lemma 8.32: 0.99. End to end: tree half 0.55 \ensuremath{\to} \ensuremath{\approx} 0.60 (range 0.55--0.65); bipolar note 0.35 \ensuremath{\to} \ensuremath{\approx} 0.38 (range 0.33--0.43) \\
V20 on the Section 15 items of \S{}0.2 (each as used in this note) & --- & Prop. 15.5: 0.98 (bipolar 0.97); Prop. 15.9: 0.98 (bipolar 0.97); Route A as a complete replacement of Lemma 15.7: 0.97; \(\lambda=Cu^p\) given dyadic rigidity: 0.96; F10a fix harmless downstream: 0.99; Lemma 15.7 itself \ensuremath{\approx} 0.6 (off the path). End to end: tree half 0.55 \ensuremath{\to} \ensuremath{\approx} 0.59 (range 0.50--0.65); bipolar note 0.35 \ensuremath{\to} \ensuremath{\approx} 0.38 (range 0.30--0.45) \\
V21 on CS and GN (\S{}4.1) & --- & CS Step 3: 0.95; Step 4: 0.90; Step 2: 0.90; Step 1: 0.85; CS overall 0.80. GN Task 1 (G.0--G.4, Remark G.6): 0.95; Task 2 (numbers, \S{}\S{}2.2--2.3): 0.90; GN overall 0.88 \\
V22 on \S{}3.1 and the verbatim rows, for the bipolar model & --- & transfer correct after its fixes: \ensuremath{\approx} 0.95; \S{}3.1 and the rows correct for the bipolar model, including this note\textquotesingle s own risk in them: \ensuremath{\approx} 0.85 (0.78--0.90). End to end: bipolar note \ensuremath{\approx} 0.41 (0.33--0.47) \\
V23 on Lemma 1.18 and Prop. 1.19 (after V23\textquotesingle s corrections) & --- & Lemma 1.18: 0.97; Prop. 1.19 interfaces: 0.94; tangent and forcing chain with the cited Section 8 lemmas: \ensuremath{\approx} 0.82 (0.75--0.88). End to end: tree half \ensuremath{\approx} 0.60 \ensuremath{\to} \ensuremath{\approx} 0.62 (0.55--0.67); bipolar note \ensuremath{\approx} 0.40 \ensuremath{\to} \ensuremath{\approx} 0.41 (0.35--0.46) \\
external, cross-vendor (ChatGPT), final & --- & bipolar main theorem true: 85\%; bipolar proof correct given this note and its stipulated inputs: 50\%; end to end including this note\textquotesingle s trust-base risk: \ensuremath{\approx} 35\% \\
external, Claude Fable 5.2, final & --- & bipolar main theorem true: 0.97; bipolar proof correct given this note: \ensuremath{\approx} 0.6 (0.45--0.72); repairable without a new idea: \ensuremath{\approx} 0.8; unconditional: 0.15--0.2 \\
\end{longtable}

The V6 row is different in kind: its two figures are the two ranges of \(\gamma\), not "as written" and "after fixes". The V4 figures predate R1, R4 and every later review. In version 1 no referee had estimated the end-to-end conclusion of this note; V11\textquotesingle s estimate is given in \S{}4. The V19 and V20 rows give no "as written" figure: their per-item figures are probabilities that the item holds as used in this note, after their corrections. Both reviews apply only about half of their raw end-to-end update, because all referees are instances of one AI system (\S{}4). V22 and V23 do the same. The two external rows concern mainly the bipolar note; they are not estimates for the tree half alone.

\hypertarget{rn-conflicts-between-fragments-and-the-version-adopted}{%
\subsubsection{0.5 Conflicts between fragments, and the version adopted}\label{rn-conflicts-between-fragments-and-the-version-adopted}}

The brief\textquotesingle s rule is: where two fragments conflict, follow the version that the latest referee endorsed. Each conflict below is resolved in the text where it occurs.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\#
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Conflict
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Adopted
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Why
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
K1 & R1 Rem. 2.3(iv) says A2 need not pass to tangents, so A5 is an axiom. V6 G-1 and R1b Lemma 4.3 say A2 passes, so A5 is a lemma. & A5 is a lemma (Lemma 1.18 below) & V8 checked R1b Lemma 4.3 "in full" (V8 \S{}4.2) \\
K2 & R1 Step 3 fixes G-8.14c with "summable windows, Borel--Cantelli". R1b \S{}3.6 Step 1 uses probability \ensuremath{\to} 1 along bad windows (reverse Fatou). & R1b & V8 endorsed it. The summability sentence is deleted, and R1 X6 is closed. \\
K3 & R1 \S{}6 Step 5 item 3 says the enlarged kernel \(\tilde{\mathbf K}^\infty\) satisfies A3(b). V10a F2 says it does not; it satisfies (H2) and (H4). & V10a & latest referee \\
K4 & R1 writes \(\varepsilon_*=\varepsilon_*(\alpha,\text{geometry})\). V10a F5 says it also depends on \((V_{\rm cov},\bar U,A,A',S,G_*)\) and on the law of \(\min_ow_o\). & V10a & latest referee \\
K5 & R1 Rem. 6.2 gives one order of constants. V6 C-1, R1b \S{}5 item 8 and V10a F5 each amend it. & a merged order (\S{}1.10) & it satisfies all three \\
K6 & The R1 \S{}5.2 row for Lemma 8.13 lists "A1, A3(a),(b), A4(b),(d)". V10a lists "A1(a), A3(a), A4(a),(c),(d), \(C<\infty\); A3(b) only across domains". & V10a & latest referee \\
K7 & V6 says M5, and with it Lemma 15.7 (V3 F13), is not needed for Section 8. V10b F-18 says R4\textquotesingle s Route A (the tree replacement of Lemma 15.7) is load-bearing inside Prop. 16.4 and \S{}17. & both, with scopes & They do not contradict each other. Route A is not used for Thm 8.30\ensuremath{{}^{\prime}} (Lemma A5\ensuremath{{}^{\prime}} is), but it is used to prove \(C<\infty\) and in \S{}17 (\S{}2.9). \\
K8 & R4 v2 \S{}7 items 3--4 and Cor. 2.7(a) mark A4(c) and the threshold transfer \textbf{X}. V10b \S{}9.2 and \S{}7.4 supply proofs. & V10b & latest referee. Status here: A4(b),(c) \textbf{P-sk}; threshold transfer \textbf{P}. In version 1 both had been checked by V10b only; V11 has since checked both (V11 F8, F-S1 to F-S3; \S{}4.3). \\
K9 & V10b lists R4 Lemma 2.14 (here Lemma 2.10) as "not cold-checked". V9 cold-checked it. & V9 & V9 is the dedicated referee of R4 v2, and its report checks that lemma first. V10b did not use V9\textquotesingle s report. \\
K10 & R4 v2 Lemma 2.14(0) states only restriction, and \S{}4.3 claims the transfer for \(F\cap\mathcal R\) is \textbf{P}. V9-2 and V9-1 disagree. & V9 & Monotonicity is added (Lemma 2.10(0)). The joint transfer is proved in Lemma 2.12. \\
K11 & R1 Thm 8.30\ensuremath{{}^{\prime}} assumes "A5 holds at \textbf{K}". R1b Thm 4.4 drops it. & R1b & V8 \\
K12 & V1 calls A1(a) without a real buffer (HH7) "a strong requirement". V6 C-7 shows that "no real buffer" is equivalent to "every real buffer" by exhaustion. & V6 & later referee (Remark 1.6) \\
K13 & V2 G3 regards the product structure under limits as possibly not inherited. V6 and V8: A2 passes for limits of a fixed law satisfying A1--A4 (Lemma A5\ensuremath{{}^{\prime}}, Step 4). & V8 & V8. Its scope caveat is kept: exact locality on sets with disjoint closures is used. \\
K14 & R1b \S{}5 item 7 places the envelope family "inside \(B_{3/2}\setminus B_{1/4}\), the region of Lemma 8.20(a)". V8 C-5 calls that coordinate-mixed and irrelevant. & V8 & the trial-disk placement is Prop. 8.26\textquotesingle s job \\
K15 & For V8 G-2 / V6 C-5 (countable cut class), V8 proposes a rational mesh for the cut centres. This note also has an approximation lemma that makes the restriction to a countable class harmless. & both & The proofs use V8\textquotesingle s mesh (Lemma 1.13, Lemma 1.15). Whether a step also needs Lemma 1.9 depends on how A4(c) is read (V11 F1.2; remark after Lemma 1.9): under the full form, or with A4(c) verified for each fixed pair \((F',F'')\), it does not; if A4(c) is taken in its rational-disk form, every cut in \S{}1 passes through Lemma 1.9. The tree model proves the full form (Prop. 2.17), so for Theorem 2.22 neither the mesh nor Lemma 1.9 is needed. \\
K16 & The registry lists "X remaining: A4(c), threshold transfer, F10a". & updated status & A4(c) is closed at P-sk (V10b) and the threshold transfer at P (V10b). F10a stays \textbf{X} (cosmetic). Version 2.2 closes it at \textbf{P} (edit; V20 \S{}5). \\
K17 & Thm 4.4 of R1b is called "Theorem 8.30\ensuremath{{}^{\prime\prime}}"; elsewhere it is "8.30\ensuremath{{}^{\prime}}" (V8 C-8). & 8.30\ensuremath{{}^{\prime}} & one name \\
K18 & V10b \S{}7.4(b) gives the index-shift factors as \((m\,2^{21p}R^{-21},\ M\,2^{21p}R^{21})\). This note\textquotesingle s computation gives \((m\min\{1,a_+^{-1}\},\ M\max\{1,a_-^{-1}\})\), with \(a_\pm=2^{21p}R^{\pm21}\). & this note\textquotesingle s version (Lemma 2.19(b)) & V11 (F6) ruled on it. V10b\textquotesingle s lower factor \(m\,2^{21p}R^{-21}\) is invalid (too large by \(2^{42p}\); it also omits the clamp coming from the \(D\)-parts). V11 found counterexamples to it in 37,640 of 200,000 random cases, and none to this note\textquotesingle s factors. The valid factors are those adopted here. Since \(a_-<1<a_+\) under (17.8), they equal \(m'=m\,2^{-21p}R^{-21}\) and \(M'=M\,2^{-21p}R^{21}\). No conclusion changes: the note uses its own version, and only finiteness and positivity of the factors, uniformly in \(i\), is used. \\
\end{longtable}

No conflict concerns a mathematical claim that one referee found false and another found true.\footnote{Except K18, found by V11 (F6.3) after version 1: V10b\textquotesingle s lower index-shift factor is an invalid implication, and this note\textquotesingle s factors are valid. No conclusion changes, because the note uses its own version.} Every conflict is about scope, wording, or which repair is used.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{rn-the-closed-axiom-rigidity-theorem-theorem-8.30}{%
\subsection{1. The closed-axiom rigidity theorem (Theorem 8.30\ensuremath{{}^{\prime}})}\label{rn-the-closed-axiom-rigidity-theorem-theorem-8.30}}

This section replaces Def. 8.2 (\ensuremath{\ell}3331), Thm 8.30 (\ensuremath{\ell}4813--4824) and Prop. 8.28 with Lemma 8.29 (\ensuremath{\ell}4689--4812). Its sources are R1 with the 11 edits of R1b \S{}5, R1b with the V8 corrections, and the V6 and V10a corrections. Nothing in it uses \(\gamma\ge\sqrt2\) (\S{}1.13).

\hypertarget{rn-standing-conventions-a0}{%
\subsubsection{1.1 Standing conventions (A0)}\label{rn-standing-conventions-a0}}

These are definitions, not hypotheses (R1 \S{}1, with R1b \S{}5 item 4).

\textbf{Definition 1.1 (A0).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{Parameters.} As in the Conventions. {[}\ensuremath{\ell}3278--3283, \ensuremath{\ell}3521--3525{]}
\item
  \textbf{Real fields.} A real field is a random distribution \(h\) on an open domain \(\mathrm{Dom}\subset\mathbb C\).

  \begin{itemize}
  \tightlist
  \item
    \(G_V\) is the zero-boundary GFF on an open disk \(V\).
  \item
    \(G^R\) is the whole-plane GFF normalised to mean zero on \(\partial B_R\), viewed on \(B_R\).
  \item
    \(G_*:=G^{16}\) is the unit reference law. The annuli \(A,A',S\) of \ensuremath{\ell}3553--3554 lie in \(B_8\).
  \item
    \ensuremath{\mathfrak{G}} is the class of laws \(G\) such that \(G|_U\sim G_V|_U\) (mutual absolute continuity) whenever \(V\Subset\mathrm{Dom}(G)\) is a disk and \(U\Subset V\) is open. It contains \(G_V\), \(G^R\), and \(G_f\), the law of \(h+f\) for \(G\in\ensuremath{\mathfrak{G}}\) and \(f\in C^\infty_c(\mathrm{Dom}(G))\).
  \end{itemize}

  \textbf{{[}P-sk, ref. V6{]}}: Markov decomposition, plus the Cameron--Martin property of smooth compactly supported shifts. These are the equivalences used at \ensuremath{\ell}3294--3297, 3620--3629 and 4020--4027.
\item
  \textbf{Imaginary input.} \(\hat h\) is either trivial, or a whole-plane GFF modulo \(2\pi\chi\mathbb Z\) with uniform phase. Its law is \(\rho\). Under every joint law, \(\hat h\) is independent of \(h\), and \(\rho\) is never changed. {[}\ensuremath{\ell}3602--3603, 3720, 4522--4523; this settles V1 HH3.{]}
\item
  \textbf{Certificates and records.}

  \begin{itemize}
  \tightlist
  \item
    The certificate space is \(\mathcal C:=\{c=(x,y,\Gamma,a):\Gamma\subset\mathbb C\) nonempty compact, \(x,y\in\Gamma\), \(a\ge0\}\), with the Euclidean \ensuremath{\times} Hausdorff \ensuremath{\times} usual topology. It is locally compact, second countable and Hausdorff (LCSH; Blaschke selection theorem).
  \item
    The reversal of \(c\) is \(c^{\rm rev}=(y,x,\Gamma,a)\).
  \item
    For open \(U\), \(\mathcal C_U:=\{c:\Gamma\subset U\}\); it is open in \(\mathcal C\).
  \item
    A record is a closed set \(Z\subset\mathcal C\), and \(Z_U:=Z\cap\mathcal C_U\). Records carry the Fell topology.
  \item
    The infimal internal cost is \(F_U(x,y):=\inf\{a:(x,y,\Gamma,a)\in Z_U\}\). {[}\ensuremath{\ell}3331--3333, \ensuremath{\ell}3414--3416{]}
  \end{itemize}

  \textbf{Remark (X2: record spaces) {[}P; V23 \S{}4, V23-2, V23-3; Effros = Borel: GN \S{}2.2{]}.} The record space of a bounded open \(U\) is \(\mathcal F(\mathcal C_U)\), the closed subsets of \(\mathcal C_U\) with the Fell topology of the open subspace \(\mathcal C_U\). Three facts are used (Lemma 1.16, Lemma 1.18 Step 0, Lemma 2.10). Let \(E\) be LCSH.

  \begin{itemize}
  \tightlist
  \item
    \emph{\(\mathcal F(E)\) is compact metrizable.} The one-point compactification \(E^*=E\cup\{\infty\}\) is compact, Hausdorff and second countable, hence metrizable. The map \(\iota(F)=F\cup\{\infty\}\) sends \(\mathcal F(E)\) onto \(\mathcal K_\infty=\{K\in\mathcal K(E^*):\infty\in K\}\), a closed subset of the compact space \((\mathcal K(E^*),d_H)\). On \(\mathcal K_\infty\) the Vietoris subbase consists of the sets \(\{K:K\cap G\ne\emptyset\}\) with \(G\subset E\) open (the Fell "hit" sets; for \(G\ni\infty\) the set is all of \(\mathcal K_\infty\)) and the sets \(\{K:K\subset G\}\), which are nonempty on \(\mathcal K_\infty\) only if \(G=E^*\setminus C\) with \(C\subset E\) compact (the Fell "miss" sets). So \(\iota\) is a homeomorphism from the Fell topology onto \((\mathcal K_\infty,d_H)\).
  \item
    \emph{Fell = PK.} In a compact metric space Hausdorff convergence is Kuratowski convergence. Since \(E\) is open in \(E^*\), the lower and upper limits in \(E^*\), intersected with \(E\), are those in \(E\). (For sequences, Fell = PK holds in every metrizable space; V23 \S{}4, remark 1.)
  \item
    \emph{Effros = Borel.} Each hit set \(\mathcal F_G\), \(G\) open, is Fell-open. Conversely, the Fell topology is second countable, so its Borel \(\sigma\)-algebra is generated by the subbase, and for compact \(K\), \(\mathcal F_K=\bigcap_n\mathcal F_{G_n}\) with \(G_n\) the open \(1/n\)-neighbourhood of \(K\) (GN \S{}2.2).
  \end{itemize}

  They apply to \(E=\mathcal C_U\). \(\mathcal C\) is closed in \(\mathbb C^2\times\mathcal K(\mathbb C)\times[0,\infty)\), and \(\mathcal K(\mathbb C)\) is locally compact and separable, so \(\mathcal C\) is LCSH; \(\mathcal C_U\) is open in \(\mathcal C\), hence LCSH. For open \(V\subset U\), restriction \(Z\mapsto Z\cap\mathcal C_V\) is continuous from \(\mathcal F(\mathcal C_U)\) into \(\mathcal F(\mathcal C_V)\), since \(\mathcal C_V\) is open in \(\mathcal C_U\). It is not continuous into \(\mathcal F(\mathcal C)\) (V23-3; script \texttt{v23\_\allowbreak{}tangent\_\allowbreak{}forcing\_\allowbreak{}checks.\allowbreak{}py}, C5).
\item
  \textbf{Local kernel systems and joint laws.}

  \begin{itemize}
  \tightlist
  \item
    A local kernel system \(\mathbf K=(K_U)\) assigns to each bounded open \(U\) a probability kernel \(K_U(h,\hat h;\cdot)\) to records in \(\mathcal C_U\).
  \item
    The kernels are consistent under restriction \(Z\mapsto Z\cap\mathcal C_V\).
  \item
    The kernels are fixed Borel versions, used for every \(G\in\ensuremath{\mathfrak{G}}\) {[}\ensuremath{\ell}3296--3297{]}.
  \item
    \(P^{\mathbf K}_G\) is the joint law of \((h,\hat h,(Z_U)_{U\Subset\mathrm{Dom}(G)})\): \(h\sim G\) and \(\hat h\sim\rho\) are independent, and \(Z_U\) has conditional law \(K_U(h,\hat h)\).
  \item
    Area marks, if a model has them, are integrated into \(K_U\) {[}\ensuremath{\ell}3350--3351{]}.
  \item
    All spaces are standard Borel. Separated restrictions are completed by regular conditional distributions {[}\ensuremath{\ell}3382--3384{]}.
  \end{itemize}
\item
  \textbf{Reference metric and comparisons.} \(D=D_h\) is the \(\gamma\)-LQG metric and \(D_U\) its internal metric on \(U\) (Thm 3.5, \ensuremath{\ell}734--748).

  \begin{itemize}
  \tightlist
  \item
    \emph{Upper comparison \(u\)} {[}Def. 8.3, \ensuremath{\ell}3408--3413{]}. Almost surely, for every nonconstant \(D\)-rectifiable path \(P\), every open \(U\Subset\mathrm{Dom}\) containing \(P([0,1])\), all open \(O_0\ni P(0)\) and \(O_1\ni P(1)\), and every \(\epsilon>0\), some \((x,y,\Gamma,a)\in Z_U\) has \(x\in O_0\), \(y\in O_1\) and \(a\le u\,\mathrm{len}_D(P)+\epsilon\).
  \item
    \emph{Lower comparison \(c\).} Almost surely every \((x,y,\Gamma,a)\in Z\) has \(a\ge c\,D(x,y)\).
  \item
    \emph{Optimal constants} {[}(8.14), \ensuremath{\ell}3850--3858{]}. \(C_{\mathbf K}\) is the infimum of the valid upper comparisons, and \(c_{\mathbf K}\) the supremum of the valid lower ones. When \(C_{\mathbf K}<\infty\), \(C_{\mathbf K}\) is itself valid, and so is \(c_{\mathbf K}\) {[}C \ensuremath{\ell}3853--3857{]}. Both are independent of \(G\in\ensuremath{\mathfrak{G}}\) (Lemma 1.14(d)).
  \end{itemize}
\item
  \textbf{Indexed systems} {[}(8.2), \ensuremath{\ell}3525; \ensuremath{\ell}3354{]}. For \(v>0\), \(K^{(v)}_U(g,\hat g):=(S_{v^{-p}})_\#K_U(g+c_v,\hat g)\), and \(\mathbf K_i:=\mathbf K^{(v_i)}\). The volume identity (8.4), \((S_{M^p})_\#K^{(Mv)}(g+b)=K^{(v)}(g+b+c_M)\), holds by definition. \textbf{{[}P{]}}
\end{enumerate}

\textbf{Lemma 1.2 (affine invariance of \(\rho\); V6 C-4, V10a F14, R1b \S{}3.4) {[}P given C-ext; ref. V8{]}.} For \(\phi(z)=z_0+rz\) with \(r>0\), \(\hat h\circ\phi\overset d=\hat h\).

\emph{Proof.} The whole-plane GFF modulo additive constants is invariant in law under \(\phi\) {[}C-ext{]}. A uniform phase modulo \(2\pi\chi\), independent of the field, absorbs any additive constant, including one that is a function of the field. \ensuremath{\blacksquare}

\textbf{Lemma 1.3 (separated-patch absolute continuity; R1b Lemma 4.2 with V8 C-3) {[}P given C-ext; ref. V8{]}.} Let \(U_1,\dots,U_m\) be bounded open sets with pairwise disjoint closures and \(\overline{U_j}\subset B_n\). Let \(U_j'\Supset U_j\) be \textbf{bounded} open buffers with pairwise disjoint closures. (With unbounded imaginary buffers the claim can fail: for suitable unbounded buffers the joint law and the product law are mutually singular. Bounded buffers suffice for every use, since A1(a) allows buffers as small as wanted; v2.4, O-25.) Put \(X_j:=(h|_{U_j},\hat h|_{U'_j})\), with \(h\sim G_{B_n}\) independent of \(\hat h\sim\rho\). Then
\[\mathrm{law}(X_1,\dots,X_m)\ll\textstyle\bigotimes_j\mathrm{law}(X_j).\]

\emph{Proof outline} (R1b \S{}4.1).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Choose disjoint \(V_j\Supset\overline{U_j}\) with \(\overline{V_j}\subset B_n\). This is where \(\overline{U_j}\subset B_n\) is needed (V8 C-3).
\item
  Markov decomposition: \(h=\sum_jh^0_{V_j}+\mathfrak h\) {[}C-ext{]}.
\item
  Cut off \(\mathfrak h\) by \(\chi_j\in C_c^\infty(V_j)\); the cut-off harmonic part is a Cameron--Martin shift. Given \(\mathfrak h\), the law of \((h|_{U_j})_j\) is equivalent to \(\Pi^0=\bigotimes_j\mathrm{law}(h^0_{V_j}|_{U_j})\), so the mixture is \(\ll\Pi^0\sim\bigotimes_j\mathrm{law}(h|_{U_j})\).
\item
  Imaginary part: the same argument for the whole-plane field normalised on a circle disjoint from the buffers. The common constant is absorbed into the shifts. Reduction modulo \(2\pi\chi\) preserves \(\ll\).
\item
  Real and imaginary parts are independent. \ensuremath{\blacksquare}
\end{enumerate}

\textbf{Convention 1.4.}

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  \textbf{\(G\)-admissible sets} (R1b \S{}0.2(b)). A bounded open \(U\) is \(G\)-admissible if \(U\Subset V\) for a disk \(V\Subset\mathrm{Dom}(G)\). Every law used in this note has a disk domain, and statements "for every \(G\)" are read for \(G\)-admissible sets.
\item
  \textbf{Completion (new; makes V8 G-1 and V6 C-5 precise).}
\end{enumerate}

\begin{itemize}
\tightlist
\item
  All laws are completed.
\item
  An axiom or property quantified over uncountably many objects "holds a.s." if its failure set is contained in a null event.
\item
  Each such failure set is defined from the restriction of \((h,\hat h,Z)\) to a bounded set. Changing \(G\) within \ensuremath{\mathfrak{G}} therefore preserves null sets (Remark 1.6(a)). Under \(G^R\), the whole-plane \(D\) of (F2) is not a function of a bounded restriction; the comparison properties are then read in the intrinsic local forms of Lemma 1.14(c), which hold under one \(G\in\ensuremath{\mathfrak{G}}\) iff under all (Lemma 1.14(d)) (v2.4, O-36).
\end{itemize}

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\setcounter{enumi}{2}
\tightlist
\item
  \textbf{Facts about \(D\)} (R1b \S{}0.2(c)). Each is used for countably many fixed maps and constants, so they hold simultaneously a.s.
\end{enumerate}

\begin{itemize}
\tightlist
\item
  \textbf{(F1)} For connected open \(O\), \(D_O\) is a finite continuous metric on \(O\) with \(D_O\ge D\), and it equals \(D\) on close pairs in compacts of \(O\). Every point has a neighbourhood with this property; so the statement also holds for non-connected \(O\), componentwise (V8 C-8(c)). {[}C \ensuremath{\ell}734--748, \ensuremath{\ell}3438--3441{]}
\item
  \textbf{(F2)} Under \(G^R\), \(D\) is proper and geodesic and induces the Euclidean topology. {[}C \ensuremath{\ell}734--736{]} Under \(G^R\), "\(D\)" is the whole-plane metric (V6 C-8).
\item
  \textbf{(F3)} For \(\phi(w)=z_0+rw\) and constant \(c\): \(D_{h\circ\phi+Q\log r-c}(u,v;O)=e^{-\xi c}D_h(\phi u,\phi v;\phi O)\). The same holds for lengths of paths. {[}C (R2), \ensuremath{\ell}3545--3547{]}
\end{itemize}

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\setcounter{enumi}{3}
\tightlist
\item
  \textbf{Reference inputs} (R1 \S{}1.7). These are facts about \(D_h\), cited from Thm 3.5 (\ensuremath{\ell}734--758) and the Section 8 preamble (\ensuremath{\ell}3288--3291), which asserts them "for every fixed subcritical \(\gamma\)".
\end{enumerate}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Input
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Content
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Status
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
(R1) & continuity, length metric inducing the Euclidean topology, locality; in whole-plane coordinates also proper and geodesic, which is (F2) (Thm 3.5: "In whole-plane GFF coordinates it is proper and geodesic", \ensuremath{\ell}735--736; v2.7, O-83) & C \\
(R2) & Weyl scaling \(D_{h+f}=e^{\xi f}\cdot D_h\); the affine rule (8.3) & C \\
(R3) & a.s. uniqueness of geodesics between fixed points & C \\
(R4) & connection, box and face-access bounds, with exponents in \((0,\xi(Q-2))\) & C \\
(R5) & strong confluence & C; V4 checked that reference {[}6{]} covers \(\gamma\in(0,2)\) \\
(R6) & imaginary-geometry inputs of Lemma 8.24, from {[}24{]} & C, and only for a nontrivial order; {[}24{]} assumes \(\kappa'=16/\gamma^2>4\), so it covers every \(\gamma\in(0,2)\): \textbf{C (range checked, V12)} \\
\end{longtable}

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\setcounter{enumi}{4}
\tightlist
\item
  \textbf{Modulus} (R1b \S{}0.2(d)).
  \[\omega_{U,K}(t):=\sup\{D_U(v,v'):v,v'\in K^{(d_K/2)},\ |v-v'|\le t\},\qquad d_K:=\mathrm{dist}(K,\mathbb C\setminus U).\]
  By (F1), \(\omega_{U,K}(t)\to0\) a.s. as \(t\downarrow0\). \textbf{{[}P, ref. V8{]}}
\end{enumerate}

\hypertarget{rn-the-axioms}{%
\subsubsection{1.2 The axioms}\label{rn-the-axioms}}

\textbf{Definition 1.5 (Axioms).} A local kernel system \(\mathbf K\) is \emph{admissible} if it satisfies A1--A4. Theorem 1.10 also assumes A6. "Almost surely" means \(P^{\mathbf K}_G\)-a.s. for one, equivalently every, \(G\in\ensuremath{\mathfrak{G}}\), for \(G\)-admissible sets (Remark 1.6(a)).

\textbf{A1 (locality; buffers; order input).} For every bounded open \(U\):

\begin{itemize}
\tightlist
\item
  \textbf{(a)} There is a measurable map \(o_U\) from imaginary inputs to a countable label set \(\mathcal O\): the \emph{genuine order} of the traversals relevant to \(U\). In the order-free case \(o_U\equiv*\). For every open \(U'\Supset U\) there is a kernel \(K_{U,U'}\) with
  \[K_U(h,\hat h;\cdot)=K_{U,U'}\big(h|_U,\ \hat h|_{U'},\ o_U(\hat h);\cdot\big)\qquad G\otimes\rho\text{-a.e.}\]
  The real field enters through \(h|_U\) itself, with no buffer (HH7). The imaginary buffer is arbitrarily small (HH2).
\item
  \textbf{(b)} \(\rho\)-a.s., the conditional law of \(o_U\) given \(\hat h|_{U'}\) has finite support, with weights \(w_o(\hat h|_{U'})>0\). Moreover \(o_{\phi(U)}(\hat h)=o_U(\hat h\circ\phi)\) for affine \(\phi\).
\item
  \textbf{(c)} There are events \(D_{U,R}\in\sigma(\hat h|_{B_R})\) with \(\rho(D_{U,R})\to1\) as \(R\to\infty\), and \(\sigma(\hat h|_{B_R})\)-measurable maps \(\tilde o_{U,R}\), such that \(o_U=\tilde o_{U,R}\) on \(D_{U,R}\).
\end{itemize}

In the order-free case, (b) and (c) are vacuous.

\textbf{A2 (conditional product structure).} For bounded open \(U_1,\dots,U_m\) with pairwise disjoint closures, a.s. \(Z_{U_1},\dots,Z_{U_m}\) are conditionally independent given \((h,\hat h)\). Their joint conditional law is \(\bigotimes_jK_{U_j,U_j'}(h|_{U_j},\hat h|_{U'_j},o_{U_j}(\hat h))\).

\textbf{A3 (affine covariance; common versions).}

\begin{itemize}
\tightlist
\item
  \textbf{(a)} The versions in A1 are fixed Borel functions, used for every \(G\in\ensuremath{\mathfrak{G}}\).
\item
  \textbf{(b)} For every \(\phi(z)=z_0+rz\) and every bounded open \(U\), a.s. the conditional law given \((h,\hat h)\) of
  \[\phi^*Z_{\phi(U)}:=\{(\phi^{-1}x,\phi^{-1}y,\phi^{-1}\Gamma,a):(x,y,\Gamma,a)\in Z_{\phi(U)}\}\]
  is \(K_U(h\circ\phi+Q\log r,\hat h\circ\phi)\). Costs are not rescaled. Unwound through (8.2), this is the rule of \ensuremath{\ell}3529--3535. \textbf{{[}P, ref. V6{]}}
\end{itemize}

\textbf{A4 (certificate calculus).} Almost surely:

\begin{itemize}
\item
  \textbf{(a)} \(Z\) is closed. \(c\in Z\) implies \(c^{\rm rev}\in Z\). \((x,x,\{x\},0)\in Z\) for every \(x\) in the domain.
\item
  \textbf{(b)} \emph{Subdivision.} For every \(c=(x,y,\Gamma,a)\in Z\) there are \(x_t\in\Gamma\), \(t\in\mathbb Q\cap[0,1]\), with \(x_0=x\) and \(x_1=y\), such that for rational \(s<t\) some \((x_s,x_t,\Gamma_{s,t},a_{s,t})\in Z\) has \(\Gamma_{s,t}\subset\Gamma\) and \(a_{s,t}\le(t-s)a\).
\item
  \textbf{(c)} \emph{Robust hitting-time cut} (G5). Let \(F'\) be compact, \(F''\supset F'\) bounded open, and \(c=(x,y,\Gamma,a)\in Z\) with \(x\notin\overline{F''}\) and \(\Gamma\cap F'\ne\emptyset\). Then there are \(x'\in\partial F''\) and certificates \((x,x',\Gamma_1,a_1),(x',y,\Gamma_2,a_2)\in Z\) with \(\Gamma_1\subset\Gamma\setminus F''\), \(\Gamma_2\subset\Gamma\) and \(a_1+a_2\le a\).

  By Lemma 1.9 it is equivalent (on the event that \(Z\) is closed) to require this only for \(F'\) a closed rational disk and \(F''\) a finite union of open rational disks. Under Convention 1.4(b) either form may be taken as the axiom. Which steps then use Lemma 1.9 is said after it (V11 F1.2).
\item
  \textbf{(d)} \emph{Concatenation once \(C<\infty\).} Suppose \(\mathbf K\) has an a.s. finite upper comparison. If \((x,z,\Gamma_1,a_1),(z,y,\Gamma_2,a_2)\in Z\), \(U\supset\Gamma_1\cup\Gamma_2\) is open and \(\epsilon>0\), then some \((x,y,\Gamma,a)\in Z\) has \(\Gamma\subset U\) and \(a\le a_1+a_2+\epsilon\).
\end{itemize}

\textbf{A5} is not an axiom. It is Lemma 1.18 (R1b \S{}5 item 1; V6 G-1; conflict K1).

\textbf{A6 (non-degeneracy).} \(0<C_{\mathbf K}<\infty\). This is H9 of Thm 8.30. It is not required of tangents.

The axioms are satisfiable. The record of the LQG metric itself, with every path certificate of cost \(C\,\mathrm{len}_D\), satisfies A1--A4 and A6 (V6 \S{}3.3). This is a consistency check of the list, not part of any proof. \textbf{{[}P-sk, ref. V6{]}}

\textbf{Remark 1.6 (immediate consequences; R1 Rem. 2.1; V6 C-7) {[}P; (c) P given (R2) (C) (v2.7, O-80); ref. V6{]}.}

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  \emph{Independence of \(G\).} For \(G,G'\in\ensuremath{\mathfrak{G}}\) and \(U\) admissible for both, the laws of \((h|_U,\hat h,Z_U)\) under \(P^{\mathbf K}_G\) and \(P^{\mathbf K}_{G'}\) are mutually absolutely continuous, with a density that is a function of \(h|_U\) (A1(a), A3(a), \ensuremath{\mathfrak{G}}). Hence local a.s. properties do not depend on \(G\).
\item
  A1(a) without a real buffer is not stronger than "A1(a) for every real buffer \(U''\Supset U\)". Assume the latter, and let \(U_n\Subset U\) increase to \(U\). Every compact range in \(U\) lies in some \(U_n\), so \(Z_U=\bigcup_nZ_{U_n}\). Each \(Z_{U_n}\) has a conditional law that depends on \(h|_U\), via the buffer \(U\Supset U_n\). Hence so does \(Z_U\). This resolves V1\textquotesingle s concern that HH7 is "a strong requirement" (conflict K12).
\item
  \emph{Indexed systems.} Each \(\mathbf K^{(v)}\) satisfies A1--A4 with the same \(o_U\). It has the same optimal constants as \(\mathbf K\), by Weyl scaling (V23-5). Under \(P^{\mathbf K^{(v)}}_G\) the triple \((h+c_v,\hat h,S_{v^p}Z)\) has law \(P^{\mathbf K}_{G'}\) with \(G'=\mathrm{law}(h+c_v)\), which lies locally in \ensuremath{\mathfrak{G}} (a constant is locally a Cameron--Martin shift). Also \(D_{h+c_v}=v^pD_h\) by (R2), since \(\xi c_v=p\log v\). So \(u\) is an upper (lower) comparison of \(\mathbf K^{(v)}\) if and only if it is one of \(\mathbf K\). The continuum parts are Lemmas 1.14--1.15. This replaces the citation of Lemma 8.13 {[}C \ensuremath{\ell}3877--3883{]} used up to version 2.2.
\item
  A3(b) with A1(a) gives covariance of the restricted kernels along countably many deterministic charts. This settles HH1; see (H2) of Lemma 1.11.
\end{enumerate}

\textbf{Remark 1.7 (open form of A4(c); R1b Rem. 1.1) {[}P, ref. V8{]}.} Fix a sample. A4(c) is equivalent to:

\begin{quote}
(A4(c)\ensuremath{^\circ}) For \(c\in Z\) and bounded open \(F''\) with \(x\notin\overline{F''}\) and \(\Gamma\cap F''\ne\emptyset\), there are \(x'\in\partial F''\) and pieces as in A4(c).
\end{quote}

Proof: take \(F'=\{w\}\) for \(w\in\Gamma\cap F''\). With the countable class of Lemma 1.9, take instead a closed rational disk \(\ni w\) inside \(F''\) (V8 G-2(iii)).

Since endpoints lie in ranges, the cut point satisfies \(x'\in\Gamma\cap\partial F''\). This is how every cut point below is located.

\textbf{Lemma 1.8 (connected ranges; R1b Lemma 1.2) {[}P, ref. V8{]}.} Almost surely every certificate range is connected.

\emph{Proof.} Suppose \(\Gamma=\Gamma_a\sqcup\Gamma_b\) with both parts nonempty and compact, and \(x\in\Gamma_a\). Let \(\eta=\mathrm{dist}(\Gamma_a,\Gamma_b)\) and \(F''\) the open \(\eta/3\)-neighbourhood of \(\Gamma_b\). By Remark 1.7 there is a cut point in \(\Gamma\cap\partial F''\). But that set is empty. \ensuremath{\blacksquare}

The countable-class version (R1b Rem. 1.3, restored per V11 F1.3) takes \(F'=\bar B(q,\eta/4)\) with rational \(q\) within \(\eta/8\) of \(\Gamma_b\), and for \(F''\) a finite union of open rational disks of radius \(\eta/3\) with centres within \(\eta/12\) of \(\Gamma_b\cup\{q\}\), covering \(\Gamma_b\cup F'\). These disks lie within \(13\eta/24<\eta\) of \(\Gamma_b\), and \(\bar B(q,\eta/4)\subset B(q',\eta/3)\) whenever \(|q-q'|<\eta/12\). Without the conditions on the centres, \(F'\subset F''\) can fail. Lemma 1.9 covers this case anyway.

Connectedness excludes disconnected ("teleporting") ranges. It does not exclude zero-cost certificates when \(c_{\mathbf K}=0\) (V8 C-7). Lemma 1.8 is structural: the inequalities below use only the cut points A4(c) produces.

\textbf{Lemma 1.9 (countable cut class; closes V6 C-5 and V8 G-2 uniformly) {[}P; new, ref. V11{]}.} Fix a sample on which \(Z\) is closed. Suppose A4(c) holds for every closed rational disk \(F'\) and every finite union \(F''\) of open rational disks with \(F'\subset F''\). Then A4(c) holds for every compact \(F'\) and every bounded open \(F''\supset F'\).

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Let \(c=(x,y,\Gamma,a)\in Z\), \(x\notin\overline{F''}\) and \(w\in\Gamma\cap F'\).
\item
  Write \(F''=\bigcup_nF''_n\), where \(F''_n\) is an increasing sequence of finite unions of open rational disks contained in \(F''\), with \(w\in F''_1\).
\item
  Choose closed rational disks \(F'_n\ni w\) with \(F'_n\subset F''_n\). Then \(x\notin\overline{F''}\supset\overline{F''_n}\), and the hypothesis applies to \((F'_n,F''_n)\).
\item
  It gives \(x'_n\in\partial F''_n\subset\overline{F''}\) and pieces \(c^1_n=(x,x'_n,\Gamma^1_n,a^1_n)\), \(c^2_n=(x'_n,y,\Gamma^2_n,a^2_n)\), with \(\Gamma^1_n\subset\Gamma\setminus F''_n\), \(\Gamma^2_n\subset\Gamma\) and \(a^1_n+a^2_n\le a\).
\item
  All ranges lie in the compact set \(\Gamma\) and all costs are at most \(a\). So the pieces lie in a compact subset of \(\mathcal C\) (Blaschke), and a subsequence converges to \(c^1=(x,x',\Gamma^1,a^1)\) and \(c^2=(x',y,\Gamma^2,a^2)\). Both lie in \(Z\), since \(Z\) is closed.
\item
  For fixed \(m\) and \(n\ge m\), \(\Gamma^1_n\subset\mathbb C\setminus F''_m\), which is closed. Hence \(\Gamma^1\cap F''_m=\emptyset\) for every \(m\), i.e. \(\Gamma^1\subset\Gamma\setminus F''\). Also \(\Gamma^2\subset\Gamma\), and \(a^1+a^2\le a\).
\item
  Finally \(x'\in\Gamma^1\), so \(x'\notin F''\); and \(x'\in\overline{F''}\). Hence \(x'\in\partial F''\). \ensuremath{\blacksquare}
\end{enumerate}

\emph{Role of Lemma 1.9} (V11 F1.2; conflict K15). The cut sets that \S{}1 uses are: annuli \(\{r<|w-z|<4r\}\) (Lemma 1.13, Cut 1); \(B(z,4r)\setminus\)(closed square) (Cut 2); \(\{\ell<\eta\}\cap B(z,4r)\) (Cut 3); \(B(z,R_0)\setminus\)(closed disk) (Lemmas 1.12(b), 1.15(a)); and \(B_{3r},B_{4r}\) (Prop. 1.19 Step 8). None of them is a finite union of rational disks. Whether a step needs Lemma 1.9 depends on how A4(c) is read.

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \tightlist
  \item
    \emph{Full form of A4(c).} Neither V8\textquotesingle s rational mesh (Lemmas 1.13 and 1.15) nor Lemma 1.9 is needed.
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    \emph{A4(c) verified a.s. for each fixed pair \((F',F'')\).} The mesh suffices, because the mesh family is countable. Lemma 1.9 is not needed.
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    \emph{A4(c) taken as the axiom in the rational-disk form that Def. 1.5 allows.} Then every cut in \S{}1 passes through Lemma 1.9.
  \end{enumerate}
\end{itemize}

Lemma 1.9 is proved, so nothing breaks under any reading. The tree model proves the full form (Prop. 2.17), so for Theorem 2.22 neither the mesh nor Lemma 1.9 is needed. Lemma 1.9 also shows that the slack \(F'\subset F''\) of A4(c) matters only for passage to limits (R1b Rem. 1.1).

\hypertarget{rn-the-theorem}{%
\subsubsection{1.3 The theorem}\label{rn-the-theorem}}

\textbf{Theorem 1.10 (Theorem 8.30\ensuremath{{}^{\prime}}).} Fix \(\gamma\in(0,2)\) and \(\lambda>1\). Let \(\mathbf K\) satisfy A1--A4 and A6. Then \(c_{\mathbf K}=C_{\mathbf K}=:C\). Moreover, for every \(G\in\ensuremath{\mathfrak{G}}\), \(P^{\mathbf K}_G\)-a.s., simultaneously for all \(G\)-admissible bounded open \(U\) and all \(x,y\in U\),
\[F_U(x,y)=C\,D_h(x,y;U).\]
\(C\) is deterministic.

The theorem identifies each such law up to its own constant. It says nothing about a prescribed discrete endpoint, nor about the constants of different subsequential laws (V2 G13).

\textbf{Status:} {[}P given C: Lemma 8.12 in the form of Lemma 1.11; the Section 8 lemmas listed in \S{}1.11 as C; (F1)--(F3); (R1)--(R5); X2 (P since v2.3); C-ext; for a nontrivial order, also (R6), the order-dependent case of Prop. 8.26 {[}X{]} (v2.4, O-54) and the catalogue-uniform order weights of Prop. 1.19, Step 5 {[}X{]} (v2.5, O-71){]}. Checked by V6 (skeleton), V8 (R1b parts) and V10a (black boxes). If \(C_{\mathbf K}=0\), the conclusion is trivial (R1 \S{}4), with the convention \(0\cdot\infty=\infty\) when \(x\) and \(y\) lie in different components of \(U\) (v2.4, O-37); A6 excludes this case only to match the source.

\textbf{Proof skeleton} (R1 \S{}5.1, with R1b Thm 4.4). \textbf{{[}P, ref. V6, V8{]}}

\begin{itemize}
\tightlist
\item
  \textbf{(S1)} \(C\) and \(c\) are deterministic and valid {[}C \ensuremath{\ell}3850--3858{]}. If \(c=C\), go to (S6).
\item
  \textbf{(S2)} Suppose \(c<C\). The indexed systems have the same constants (Remark 1.6(c)). Lemma 1.11 gives annulus transfer for the indexed family of \(\mathbf K\).
\item
  \textbf{(S3)} Prop. 1.17 (8.14\ensuremath{{}^{\prime}}), parts (i) and (ii), holds for \(\mathbf K\).
\item
  \textbf{(S4)} Prop. 8.15 is applied to \(\mathbf K\). Its extraction is supplied by Lemma 1.18 (A5\ensuremath{{}^{\prime}}), which needs \(C<\infty\) (A6). The two label sets of Prop. 1.17 (fixed \(c_1\); \(\delta_k\downarrow0\)) each have density above \(3/4\) in late windows, so they meet in more than half of each such window, as \ensuremath{\ell}3983--3984 require. This gives an equality tangent with a saturation witness and a low witness.
\item
  \textbf{(S5)} Prop. 1.19 (8.28\ensuremath{{}^{\prime}}) derives a contradiction. So \(c=C\).
\item
  \textbf{(S6)} \emph{Upper:} Lemma 8.4, second paragraph (A4(a),(d)), gives \(F_U\le CD_U\). \emph{Lower:} Lemma 1.12(c) (8.7, intrinsic form; A4(b)) with \(c=C>0\) gives \(F_U\ge CD_U\). Both hold on one a.s. event, simultaneously for all \(U\).
\end{itemize}

\hypertarget{rn-lemma-8.12-annulus-transfer-under-closed-hypotheses}{%
\subsubsection{1.4 Lemma 8.12\ensuremath{{}^{\prime}}: annulus transfer under closed hypotheses}\label{rn-lemma-8.12-annulus-transfer-under-closed-hypotheses}}

\textbf{Lemma 1.11 (Lemma 8.12\ensuremath{{}^{\prime}}; V10a F1, F5) {[}C \ensuremath{\ell}3718--3846, every inequality re-derived by V10a under (H1)--(H6); covariance identities of Lemmas 8.10--8.11 also checked numerically (V10a C1--C6){]}.}

\emph{Hypotheses.} Let \(V\) be a disk and \(K\subset V\) compact. The \emph{candidates} are \(\beta=(z,r,i)\): \(z\) on fixed deterministic meshes of spacing \(c_{\rm mesh}r\), where \(c_{\rm mesh}\) is one of the constants of the conclusion (v2.4, O-34), \(r\) on a fixed geometric sequence, \(i\in\mathbb Z\). Put
\[\phi_\beta(w)=z+rw,\qquad g_\beta=h\circ\phi_\beta+Q\log r-c_{v_i},\qquad \hat g_\beta=\hat h\circ\phi_\beta .\]
The variant with \(v_i\) replaced by \(Mv_i\) for a fixed \(M\) is allowed, after increasing \(N_0\) as needed (\ensuremath{\ell}3737--3739, \ensuremath{\ell}3828--3830; v2.6, O-78).

\begin{itemize}
\tightlist
\item
  \textbf{(H1) Fields.} \(h\sim G_V\), independent of \(\hat h\sim\rho\); or \(\hat h\) is trivial.
\item
  \textbf{(H2) Candidate covariance.} For each candidate there is an observation \(O_\beta\) with \(\mathrm{Law}(O_\beta\mid h,\hat h)=L_i(g_\beta|_S,\hat g_\beta|_S,o(\hat g_\beta))\) a.s. Here \(L_i\) is a fixed kernel that does not depend on \((z,r)\).
\item
  \textbf{(H3) Finite orders.} Given \(\hat g|_S\), the order \(o\) has finite conditional support, with weights \(w_o(\hat g|_S)>0\).
\item
  \textbf{(H4) Product structure.} If the sets \(\phi_\beta(\bar S)\) are pairwise disjoint, the \(O_\beta\) are conditionally independent given \((h,\hat h)\).
\item
  \textbf{(H5) Reference.} There is a fixed law \(G_{\rm ref}\) with \(G_{\rm ref}|_S\) equivalent to the restriction to \(S\) of the zero-boundary GFF on the annulus \(A\). Each test event \(E_i\in\sigma(g|_S,\hat g|_S,O)\) is measurable for the completed law (Lemma 1.16) and satisfies \((G_{\rm ref}\otimes\rho\otimes L_i)(E_i)\ge1-\varepsilon_*\), with the genuine order. \emph{Reduction to the source\textquotesingle s fixed reference experiment} (v2.4, O-33): let \(G_*\) be the source\textquotesingle s unit reference law and \(f=d(G_*|_S)/d(G_{\rm ref}|_S)\). By (8.7) (\ensuremath{\ell}3620--3630), for every event \(E\) and every \(M\), \((G_*\otimes\rho\otimes L_i)(E)\le M\,(G_{\rm ref}\otimes\rho\otimes L_i)(E)+E_{G_{\rm ref}}[f\mathbf 1_{f>M}]\). This is uniform in \(i\) and in \(L_i\), because \(f\) is a function of \(g|_S\) alone, and it also applies to the kernel that first samples the order (\ensuremath{\ell}3627--3628). Shrinking \(\varepsilon_*\) therefore gives the source\textquotesingle s hypothesis; this is why the constants depend on \(G_{\rm ref}\).
\item
  \textbf{(H6)} \(\rho\) is affine-invariant (Lemma 1.2).
\end{itemize}

\emph{Conclusion} (as printed at \ensuremath{\ell}3718--3735, with the law named; V10a F9). There are constants
\[0<a<B,\quad b_{\rm cov}>0,\quad c_{\rm mesh}>0,\quad L,\ C_2,\ C_0,\ c_0,\ N_0,\ \varepsilon_*\]
with the following property. Let \(N\ge N_0\), let \(I_N\subset[N,2N]\) be deterministic with \(|I_N|\ge\alpha N\), and let \(E_i\) (\(i\in I_N\)) be as in (H5). Then with \(P_{G_V}\)-probability at least \(1-C_0e^{-c_0N}\), every \(x\in K\) lies in the central hole \(B(z,r/128)\) of at least \(b_{\rm cov}N\) pairwise disjoint \emph{good} annuli. A candidate \(\beta\) is good if:

\begin{itemize}
\tightlist
\item
  \(e^{-BN}\le r\le e^{-aN}\) and \(i\in I_N\);
\item
  the test passes: \((g_\beta,\hat g_\beta,O_\beta)\in E_i\);
\item
  the label is aligned: \(|\gamma(Q\log r+H(z,r))+i\log\lambda-\log M|\le L\), with \(H(z,r):=h_{8r}(z)\) (V10a F8; it is not Lemma 8.1\textquotesingle s \(H(r)\)).
\end{itemize}

The aligned labels are distinct. The source\textquotesingle s "2C2N" (\ensuremath{\ell}3814, \ensuremath{\ell}3819, in the proof) is to be read \(2^{C_2N}\) (V1 G-8.12b; V10a F9).

\emph{Dependence of the constants} (V10a F5; conflict K4). They depend on
\[(\gamma,\lambda,\alpha,V,K,A,A',S,G_{\rm ref})\ \text{and on the law of }\min_ow_o,\]
not only on "geometry and \(\alpha\)". In the variant with \(Mv_i\), \(N_0\) also depends on \(M\); the other constants do not, because the shift by \(\log M\) is absorbed by the endpoint margins for large \(N\) (\ensuremath{\ell}3828--3830; v2.6, O-78).

\emph{Change of law.} Under a law locally equivalent to \(G_V\) on the relevant patch, only "probability \(\to1\) as \(N\to\infty\)" survives, via (8.7) (\ensuremath{\ell}3836--3840; V1 G-8.12c). That is all that is used.

\emph{Which systems satisfy (H1)--(H6)} (V10a \S{}3.1).

\begin{itemize}
\tightlist
\item
  A system satisfying A0--A3, with \(O_\beta=S_{v_i^{-p}}\phi_\beta^*Z_{\phi_\beta(U)}\) for \(U\Subset S\): (H2) is A3(b) with A1(a) on the candidate charts; (H4) is A2; (H6) is Lemma 1.2.
\item
  The tangent \(\mathbf K^\infty\) of Lemma 1.18, which satisfies A1--A3 with the same \(o_U\).
\item
  The enlarged kernel \(\tilde{\mathbf K}^\infty\) of Prop. 1.19, Step 5: it satisfies (H2) and (H4) by construction. It does \textbf{not} satisfy A3(b) as stated for every affine map and every bounded open set (V10a F2; conflict K3), and A3(b) is not needed.
\end{itemize}

A1(c) is not used: the all-order device replaces it. \emph{The all-order device} (v2.4, O-32) is the source\textquotesingle s own: Lemma 8.8 (\ensuremath{\ell}3560--3594), its combination with (8.7) (\ensuremath{\ell}3626--3630), and its use in the proof of Lemma 8.12 (\ensuremath{\ell}3808--3821) (v2.5, O-57). For each candidate, adjoin conditionally independent observations for every feasible order \(o\) in the finite conditional support of (H3); the actual observation is the component of its genuine order. Given the local fields, the vector has the product law of the feasible-order kernels, which depends only on the local fields, so by (H4) disjoint candidates stay conditionally independent (coupling claim, \ensuremath{\ell}3587--3594). The \emph{all-order event} asks every component to pass. By the union bound (8.5), its failure probability is at most \(P[\min_ow_o<\tau]+\varepsilon_*/\tau\) for every \(\tau>0\), uniformly in \(i\), since the law of \(\min_ow_o\) does not depend on \(i\) (H3, H6). Every successful all-order event ensures success of the actual observation, whatever its global order (\ensuremath{\ell}3820--3821). The count therefore never needs the order to be locally determined, which is the role of Def. 8.2(vi) and A1(c); and the constants depend on the law of \(\min_ow_o\). The "no real buffer" part of A1(a) is not used either; only "the full input of a test lies in \(S\)" (\ensuremath{\ell}3557) is.

\hypertarget{rn-separator-chains-and-cor.-8.62}{%
\subsubsection{1.5 Separator chains and Cor. 8.6(2)\ensuremath{{}^{\prime}}}\label{rn-separator-chains-and-cor.-8.62}}

\textbf{Lemma 1.12 (R1b Lemmas 2.1, 2.2, Cor. 2.3, Lemma 2.5) {[}P, ref. V8{]}.} Fix a sample on which A4(c) and (F1) hold. Let \(U\) be bounded open, \(K\subset U\) compact, \(\omega=\omega_{U,K}\), and \(0<\varepsilon\le d_K/4\).

\textbf{(a) Disk chains.} Let \(B_1,\dots,B_m\) be closed disks of diameter \(\le\varepsilon\), each meeting \(K\), with consecutive disks intersecting, and with \(D_U(\zeta,\zeta')\le Aw_j\) on \(\partial B_j\). Then
\[D_U(v,v')\le A\sum_jw_j+2\omega(\varepsilon)\qquad\text{for }v\in B_1,\ v'\in B_m .\]

\textbf{(b) Separator chain (Lemma 8.5\ensuremath{{}^{\prime}}).} Let \(c\ge0\), \(\kappa>0\) and \(A>0\) be constants (v2.4, O-26). Let \(\mathcal B\) be a finite family of triples \((B,H,w)\): closed disks \(B\) of diameter \(\le\varepsilon\), open holes \(H\) with \(\overline H\subset\mathrm{int}B\), weights \(w>0\), the holes covering \(K\). Assume:

\begin{itemize}
\tightlist
\item
  \textbf{(H0)} every \((u,v,\Gamma',\alpha')\in Z\) with \(\Gamma'\subset K\) has \(\alpha'\ge cD_U(u,v)\);
\item
  \textbf{(H1)} for every relevant triple, every certificate from the hole \(H\) to \(\partial B\) inside \(B\) costs at least \(cD_U(\text{ends})+\kappa w\);
\item
  \textbf{(H2)} \(D_U\le Aw\) on \(\partial B\), for relevant triples.
\end{itemize}

Then every \((x,y,\Gamma,\alpha)\in Z\) with \(\Gamma\subset K\) has
\[\alpha\ge\Big(c+\frac\kappa A\Big)D_U(x,y)-\frac{3\kappa}{A}\,\omega(\varepsilon).\]

\textbf{(c) Cor. 8.6(2)\ensuremath{{}^{\prime}} and Lemma 8.7\ensuremath{{}^{\prime}}.}

\begin{itemize}
\tightlist
\item
  If, a.s., for every compact \(K\subset U\) and every small \(\varepsilon\) there is a family as in (b) with \(c=0\) and \(\kappa=a\), then a.s. every certificate with range in \(U\) has \(\alpha\ge(a/A)D_U(x,y)\).
\item
  If \(u>0\) is a lower comparison and A4(b) holds, then a.s. every certificate with \(\Gamma\subset U\) has \(a\ge uD_U(x,y)\) ("old intrinsic bound").
\end{itemize}

\emph{Proof outline.}

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \tightlist
  \item
    Pass to the inclusion-maximal disks. Distinct maximal intersecting disks have intersecting boundary circles. Chain through their intersection points and sum the bounds (Lemma 8.5, \ensuremath{\ell}3458--3469).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    Iterate A4(c)\ensuremath{^\circ} with \(F''=B(z,R_0)\setminus B_{k+1}\), where \(B_{k+1}\) is the triple whose hole contains the current point and \(R_0\) is rational. This gives pieces \(T_j\) from \(H_j\) to \(\partial B_j\), with ranges in \(B_j\cap\Gamma\) and additive costs.
  \end{enumerate}

  \begin{itemize}
  \tightlist
  \item
    Each piece costs at least \(\kappa w_{\min}\), so the iteration stops after at most \(\alpha/(\kappa w_{\min})\) cuts.
  \item
    The cost side gives \(\alpha\ge cD_U(x,y)+\kappa\sum w_j\). The chain side, (a), gives \(D_U(x,y)\le A\sum w_j+3\omega(\varepsilon)\).
  \item
    If there are no cuts (\(k_*=0\)), then \(D_U(x,y)\le\omega(\varepsilon)\) directly.
  \end{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    First part: take \(K=\Gamma\) in (b) and let \(\varepsilon\downarrow0\). Second part: the marks of A4(b) give a \((a/u)\)-Lipschitz map into \((\Gamma,D)\). It extends to a path in \(\Gamma\subset U\), so \(D_U(x,y)\le a/u\). \ensuremath{\blacksquare}
  \end{enumerate}
\end{itemize}

All cut sets in (b) are differences of disks with deterministic centres, deterministic radii and rational \(R_0\). This replaces the source\textquotesingle s discrete-path proofs (\ensuremath{\ell}3494--3502, \ensuremath{\ell}3454--3457, \ensuremath{\ell}3954--3956). Neither "move stopping circles" (\ensuremath{\ell}3498) nor separate endpoint corrections (\ensuremath{\ell}3506--3507) are needed. Cor. 8.6, \emph{first} assertion (an upper comparison from passage boundary connections) needs A4(d). It is not used in Thm 1.10. It is used in the tree model\textquotesingle s proof of \(C<\infty\) (\S{}2.9) as \textbf{{[}C{]}} (\S{}4.2).

\hypertarget{rn-prop.-8.14-geometry-events-constants}{%
\subsubsection{1.6 Prop. 8.14\ensuremath{{}^{\prime}}: geometry, events, constants}\label{rn-prop.-8.14-geometry-events-constants}}

\textbf{Setting} (R1b \S{}3.1, with V8 G-2, C-5, C-6).

\begin{itemize}
\tightlist
\item
  \(\mathbf K\) satisfies A1--A4, with optimal constants \(0\le c<C<\infty\). The indexed systems have the same constants (Remark 1.6(c)).
\item
  The source\textquotesingle s clause "comparisons pass to further extractions" (\ensuremath{\ell}3897) is not used (G-8.14d).
\item
  At label \(i\) the law is \(\mathbf P_i:=P^{\mathbf K_i}_{G_*}\) (G-8.14b). The field is \(g\), and its marginal is \(G_*\) for every \(i\).
\end{itemize}

\emph{Shell geometry.}

\begin{itemize}
\tightlist
\item
  \(S=\{1/16<|w|<4\}\), with central hole \(B(0,1/128)\).
\item
  An event is \(S\)-local if it is measurable with respect to \(g|_S\) and the certificates with ranges in a fixed compact subset of \(S\), with internal metrics on fixed open sets with closures in \(S\).
\end{itemize}

\emph{Fixed sets.} All have closures in \(S\).

\begin{itemize}
\tightlist
\item
  \(\mathcal A_\partial=\{7/4<|w|<9/4\}\).
\item
  For (i): the band \(\bar A_1=\{1/2\le|w|\le1\}\) and the collar \(W=\{1/4<|w|<3/2\}\).
\item
  For (ii): \(s=1/8\) and \(\eta=1/32=s/4\). For \(p\) in the closed annulus \(\mathbb A^\sharp:=\{1-\frac1{64}\le|p|\le1+\frac1{64}\}\) and \(k\in\{0,1,2,3\}\), with \(\varrho_k\) the rotation by \(k\pi/2\):
  \[R_{p,k}=p+\varrho_k([\eta,s]\times[-s,s]),\qquad R^+_{p,k}=p+\varrho_k\big((0,\tfrac{5s}4)\times(-\tfrac{5s}4,\tfrac{5s}4)\big),\]
  with faces \(f^{\rm in}_{p,k}\) at first coordinate \(\eta\) and \(f^{\rm out}_{p,k}\) at first coordinate \(s\). In R1b, \(p\) ranged over the unit circle. The annulus is V8\textquotesingle s G-2 fix.
\item
  \emph{Containments} (checked here for the annulus): \(R_{p,k}\subset\bar B(p,\sqrt2s)\subset K_S:=\{4/5\le|w|\le6/5\}\), because \(1+\frac1{64}+0.1768<1.2\) and \(1-\frac1{64}-0.1768>0.8\). Also \(R^+_{p,k}\subset B(p,\frac{5\sqrt2}4s)\subset S_0:=\{3/4<|w|<5/4\}\), because \(1.0157+0.2210<1.25\) and \(0.9843-0.2210>0.75\). \textbf{{[}P, new arithmetic, ref. V11{]}}
\item
  The crossed width is \(3/32\), and the aspect ratio is \(8/3\) rather than the source\textquotesingle s "between 1/2 and 2". Nothing downstream needs \([1/2,2]\) (V8 \S{}2.9). The name 8.14\ensuremath{{}^{\prime}} is kept, and "8.14(ii)" is never cited for the ratio (V8 C-6).
\item
  The family \(\mathcal R=\{R_{p,k}\}\) is compact.
\item
  \emph{Finite net.} Points \(p_1,\dots,p_M\) whose \(s/16\)-balls cover \(\mathbb A^\sharp\), and the boxes
  \[L_{m,k}=p_m+\varrho_k\big([\eta-\tfrac s{16},\tfrac{17s}{16}]\times[-\tfrac{17s}{16},\tfrac{17s}{16}]\big)\Subset O_{m,k}=p_m+\varrho_k\big((\eta-\tfrac s8,\tfrac{9s}8)\times(-\tfrac{9s}8,\tfrac{9s}8)\big).\]
  If \(|p-p_m|<s/16\), then \(R_{p,k}\subset L_{m,k}\Subset O_{m,k}\subset R^+_{p,k}\), with the same margins as in R1b.
\item
  \emph{Placement} (V8 C-5; conflict K14). The trial conditioning disk of Prop. 8.26 must contain the dependency region of \(\mathrm{Low}^{c_1}\): the closure of \(W\cup S_0\cup\mathcal A_\partial\), which lies in \(\{1/4\le|w|\le9/4\}\) ((Reg1) reads \(W\) and (Reg4) reads \(\mathcal A_\partial\)), plus the imaginary buffer (v2.4, O-45). Placing it is Prop. 8.26\textquotesingle s job; where the copies go is said in Prop. 1.19, Step 4 (v2.9, O-121). The statement "\(R\subset B_{3/2}\setminus B_{1/4}\), the region of Lemma 8.20(a)" is withdrawn.
\end{itemize}

\emph{Regularity event \(\mathrm{Reg}\)} (a function of \(g|_S\)).

\begin{itemize}
\tightlist
\item
  (Reg1) \(D_g(u,v;W)\ge a_0\) for \(|u|=\frac12\), \(|v|=1\).
\item
  (Reg2) \(D_g(u,v;S_0)\ge a_0\) for \(u,v\in K_S\) with \(|u-v|\ge s-\eta\). This condition does not involve \(p\), so it is unchanged by the passage from the circle to \(\mathbb A^\sharp\); only the containment \(R_{p,k}\subset K_S\) had to be rechecked (above).
\item
  (Reg3) \(D_g(u,v;O_{m,k})\le A_3\) on \(L_{m,k}\), for all \(m,k\).
\item
  (Reg4) \(D_g(u,v;\mathcal A_\partial)\le A_0\) for \(|u|=|v|=2\).
\end{itemize}

\emph{Annulus transfer (AT).} Lemma 1.11 for the indexed family of \(\mathbf K\), with \(V_0=B(0,4)\), \(K_0=\bar B(0,2)\), \(U_0=B(0,3)\) and \(\alpha=1/4\). Under \(P^{\mathbf K}_{G_{V_0}}\) it gives \(\mathrm{Cov}_N\), the event that every \(x\in K_0\) is in the hole \(H_\beta=B(z,r/128)\) of at least one good \(\beta\). Here the test of \(\beta\) reads \((g_\beta,Z^\beta)\in E_i\), with \(Z^\beta:=S_{v_i^{-p}}\phi_\beta^*Z_{\phi_\beta(S)}\). \(\mathrm{Cov}_N\) is a function of \((h|_{U_1},\hat h,Z_{U_1})\) with \(U_1=B(0,5/2)\), once \(8e^{-a_*N}<1/2\).

\emph{Constants.}

\begin{itemize}
\tightlist
\item
  Fix \(\varepsilon_*\) from (AT).
\item
  Choose \(a_0,A_0,A_3\) with \(G_*(\mathrm{Reg}^c)\le\varepsilon_*/2\); by (F1) the infima are a.s. positive and the suprema a.s. finite.
\item
  Put \(b=b_1=\varepsilon_*/2\).
\end{itemize}

None of these depends on \(\delta\) or \(c_1\).

\emph{Events.}

\begin{itemize}
\tightlist
\item
  \(\mathrm{Sat}^\delta=\mathrm{Reg}\cap\mathrm{Sat}^\delta_{\rm core}\), where \(\mathrm{Sat}^\delta_{\rm core}\) says: some \(D_W\)-geodesic \(P\) in \(\bar A_1\) from \(\{|w|=\frac12\}\) to \(\{|w|=1\}\) has \(F_W(P(0),P(1))\ge(C-\delta)\mathrm{len}_{D_g}(P)\).
\item
  \(\mathrm{Low}^{c_1}=\mathrm{Reg}\cap\mathrm{Short}^{c_1}\), where \(\mathrm{Short}^{c_1}\) says: some \((x,y,\Gamma,a)\in Z\) and \((p,k)\in\mathbb A^\sharp\times\{0,..,3\}\) have \(\Gamma\subset R_{p,k}\), \(x\in f^{\rm in}_{p,k}\), \(y\in f^{\rm out}_{p,k}\) and \(a<c_1D_g(x,y;R^+_{p,k})\).
\end{itemize}

\emph{Physical reading (R1b Lemma 3.1) {[}P from (F3), ref. V8{]}.} With \(w_\beta=v_i^p\):

\begin{itemize}
\tightlist
\item
  \(D_h(\phi_\beta u,\phi_\beta v;\phi_\beta O)=w_\beta D_{g_\beta}(u,v;O)\);
\item
  \(F^{Z^\beta}_O=w_\beta^{-1}F^Z_{\phi_\beta O}\circ\phi_\beta\).
\end{itemize}

So \(\mathrm{Reg}\), \(\mathrm{Short}\) and \(\mathrm{Sat}\) at \(\beta\) are the physical statements with constants multiplied by \(w_\beta\), and cost-to-distance ratios are scale-free.

\textbf{Lemma 1.13 (marking; R1b Lemma 3.3 with V8 G-2(i)) {[}P; R1b version ref. V8; mesh version new, ref. V11{]}.} Fix a sample with A4(a),(c). Let \(z\) and \(r\) be on their deterministic meshes, and let \(T=(u,u',\Gamma_T,\alpha_T)\in Z\) with \(|u-z|<r/128\), \(|u'-z|=2r\) and \(\Gamma_T\subset\bar B(z,2r)\). Then there are:

\begin{itemize}
\tightlist
\item
  a point \(p'\) on the mesh \(z+\frac{sr}{128}(\mathbb Z+i\mathbb Z)\) with \(\tilde p':=(p'-z)/r\in\mathbb A^\sharp\);
\item
  \(k\in\{0,..,3\}\) and points \(p,q',q\);
\item
  certificates \((u,p),(p,q'),(q',q),(q,u')\) in \(Z\), with ranges in \(\Gamma_T\) and total cost at most \(\alpha_T\);
\end{itemize}

such that the third piece has range in \(\phi(R_{\tilde p',k})\) and endpoints on \(\phi(f^{\rm in}_{\tilde p',k})\) and \(\phi(f^{\rm out}_{\tilde p',k})\), where \(\phi(w)=z+rw\).

\emph{Proof.} There are three cuts by Remark 1.7.

\emph{Cut 1.} \(F''=\{r<|w-z|<4r\}\). The cut point \(p\) has \(|p-z|=r\). Choose a mesh point \(p'\) with \(|p'-p|<sr/64\); the mesh spacing \(sr/128\) allows this. Then \(|\tilde p'|\in(1-\frac s{64},1+\frac s{64})\subset\mathbb A^\sharp\).

\emph{Cut 2.} \(Q'=p'+r[-s,s]^2\) and \(F''=B(z,4r)\setminus Q'\).

\begin{itemize}
\tightlist
\item
  \(p\in\mathrm{int}\,Q'\), since \(\|p-p'\|_\infty<sr/64\).
\item
  \(u'\in F''\), since \(\|u'-p'\|_\infty\ge(|u'-p|-\frac{sr}{64})/\sqrt2\ge(r-\frac{sr}{64})/\sqrt2>sr\).
\item
  The cut point \(q\) lies on \(\partial Q'\), and the prefix range lies in \(Q'\). Let \(k\) be the exit face, and let \(\ell(w)=\langle\varrho_k^{-1}(w-p'),e_1\rangle/r\).
\end{itemize}

\emph{Cut 3}, on the reversal (A4(a)). \(F''=\{\ell<\eta\}\cap B(z,4r)\).

\begin{itemize}
\tightlist
\item
  \(\ell(p)\le s/64<\eta=s/4\), so \(p\in F''\).
\item
  \(\ell(q)=s>\eta\), so \(q\notin\overline{F''}\).
\item
  The cut point \(q'\) has \(\ell(q')=\eta\), and the piece \((q',q)\) has range in \(Q'\cap\{\ell\ge\eta\}=r\text{-image of }R_{\tilde p',k}\).
\end{itemize}

Costs add over the three cuts. All \(F''\) belong to a countable family indexed by mesh data. \ensuremath{\blacksquare}

The midline shift \(\eta>0\) is needed. With \(\eta=0\) the marked point is not in \(\{\ell<0\}\), and A4(c) gives no cut (V6 G-2(iv); V8 \S{}2.5). The two marked endpoints lie on opposite faces, so \(|q-q'|\ge(s-\eta)r\), and (Reg2) applies to their pullbacks, which lie in \(K_S\).

\textbf{Lemma 1.14 (transport and intrinsic comparisons; R1b Lemmas 3.4, 3.5 with V8 C-2, C-8; V10a F6, F7) {[}P, ref. V8{]}.} Let \(\mathbf K\) satisfy A1--A4 with \(C<\infty\), and let \(G\in\ensuremath{\mathfrak{G}}\).

\textbf{(a) Transport.} Let \(E\in\sigma(h|_{U_0},\hat h,Z_{U_0})\) with \(P^{\mathbf K}_{G_{V_0}}(E)=1\). Let \(\Phi\) be a countable set of affine maps with \(\phi(V_0)\Subset\mathrm{Dom}(G)\). Then \(P^{\mathbf K}_G\)-a.s. the pulled-back triple
\[\mathfrak t_\phi=\big((h\circ\phi+Q\log\varrho)|_{U_0},\ \hat h\circ\phi,\ \phi^*Z_{\phi(U_0)}\big)\]
lies in \(E\) for all \(\phi\in\Phi\).

\emph{Ingredients:}

\begin{itemize}
\tightlist
\item
  the law of \(h\circ\phi+Q\log\varrho\) is locally equivalent to \(G_{V_0}\) on \(U_0\), by conformal invariance plus a Cameron--Martin constant {[}C-ext{]};
\item
  A3(b);
\item
  Lemma 1.2;
\item
  Remark 1.6(a).
\end{itemize}

\textbf{(b) Pullback of standard properties.} On the standard event, \(\mathfrak t_\phi\) satisfies, on \(U_0\): A4, (8.1), the old intrinsic bound, and (F1), (F3). This holds for every \(\phi\) in the fixed countable family \(\bigcup_R\Phi_R\), where \(\Phi_R\) is the set of maps \(q+\varrho w\) with \(q\in\mathbb Q^2\), \(\varrho\in\mathbb Q_+\) and \(\phi(V_0)\Subset B_R\). The family is countable because (F3) is a.s. only for countably many maps (V8 C-2).

\textbf{(c) Intrinsic forms.}

\begin{itemize}
\tightlist
\item
  Under A4(a),(d) and \(C<\infty\): \(u\) is an upper comparison iff a.s. \(F_U\le uD_U\) for all bounded open \(U\Subset\mathrm{Dom}\). "Only if" is Lemma 8.4, second paragraph {[}C \ensuremath{\ell}3433--3437{]}; "if" is the definition of the infimum.
\item
  Under A4(b): \(u\) is a lower comparison iff a.s. \(a\ge uD_U(x,y)\) for every certificate with \(\Gamma\subset U\) (Lemma 1.12(c)).
\end{itemize}

\textbf{(d) Independence of \(G\).} Both conditions in (c) are local events. With a countable reduction over \(U\) in the finite unions of rational disks, with \(\Gamma\) or the path inside \(U''\Subset U\), they hold under one \(G\in\ensuremath{\mathfrak{G}}\) iff under all (V8 C-8). So \(C_{\mathbf K}\) and \(c_{\mathbf K}\) do not depend on \(G\). This is the continuum part of Lemma 8.13 (\ensuremath{\ell}3859--3871), which uses A1(a) (V10a F7) and the countable reduction (V10a F6). \ensuremath{\blacksquare}

\textbf{Lemma 1.15 (globalisation; R1b Lemmas 3.6, 3.7 with V8 G-2(ii)) {[}P; R1b version ref. V8; mesh version new, ref. V11{]}.} Let \(\mathbf K\) satisfy A1--A4 with \(C<\infty\), and let \(c',C''>0\). Let \(E\) be as in Lemma 1.14(a).

\textbf{(a)} If (L-low)\(_{c'}\) holds at every triple in \(E\cap\Omega^{\rm loc}\), then \(c_{\mathbf K}\ge c'\). Here (L-low)\(_{c'}\) says: every certificate with \(\Gamma\subset K_0\) has \(a\ge c'D_{U_0}(x,y)\).

\textbf{(b)} If (L-up)\(_{C''}\) holds there, then \(C_{\mathbf K}\le C''\). Here (L-up)\(_{C''}\) says: every \(D_{U_0}\)-geodesic \(P\) in \(K_0\) has \(F_{U_0}(P(0),P(1))\le C''\mathrm{len}_D(P)\).

\emph{Proof of (a)}, with V8\textquotesingle s mesh.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Work under \(G^R\). By Lemma 1.14(a), a.s. for every \(\phi\in\Phi_R\), every certificate with \(\Gamma\subset\phi(K_0)\) costs at least \(c'D_h(x,y;\phi(U_0))\).
\item
  Fix \((x,y,\Gamma,a)\in Z\) with \(\Gamma\subset U\Subset B_R\). Put \(d=\mathrm{dist}(\Gamma,\mathbb C\setminus U)\). The case \(x=y\) is trivial; for \(x\ne y\) take a rational \(\varepsilon\le d/4\) with \(\varepsilon<|x-y|\) (v2.4, O-38), and set
  \[m_\varepsilon:=\min\{D(v,v'):v\in\Gamma,\ \tfrac78\varepsilon\le|v-v'|\le\tfrac98\varepsilon\}>0 \quad\text{(by (F1), (F2))}.\]
\item
  Run the construction of Lemma 1.12(b) with disks \(\bar B(q_k,\varepsilon)\) and holes \(B(q_k,\varepsilon/2)\). Here \(q_k\) is rational with \(|q_k-u_k|<\varepsilon/8\), and the cut set is \(F''=B(q_k,R_0)\setminus\bar B(q_k,\varepsilon)\) with rational \(R_0\). Since \(d\) is random, \(\varepsilon\) must range over a fixed countable set (here \(\mathbb Q\)) for these \(F''\) to form a countable family (V11 F2). The cut points satisfy \(\frac78\varepsilon\le|u_{k+1}-u_k|\le\frac98\varepsilon\).
\item
  For the piece at \(u_k\), use \(\phi(w)=q_k+\varrho w\) with rational \(\varrho\in(\varepsilon/2,5\varepsilon/8)\). Then \(\phi(K_0)=\bar B(q_k,2\varrho)\supset\bar B(q_k,\varepsilon)\), and \(\phi(V_0)\subset B(u_k,\frac{21}8\varepsilon)\subset U\), since \(\frac{21}{8}\varepsilon\le\frac{21}{32}d<d\).
\item
  Each piece therefore costs at least \(c'D_U(u_k,u_{k+1})\ge c'm_\varepsilon>0\), so there are finitely many cuts. Summing gives \(a\ge c'D_U(x,y)\).
\item
  Conclude with Lemma 1.14(c),(d). {[}R1b Lemma 3.6 used centres \(u_k\) and steps exactly \(\varepsilon\); V8 checked the containments there.{]}
\end{enumerate}

\emph{Proof of (b)} (R1b Lemma 3.7; V8 checked the containments).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Under \(G^R\), a.s. for every \(\phi\in\Phi_R\) and every \(D\)-geodesic \(\gamma\) in \(\phi(K_0)\): \(F_{\phi(U_0)}(\gamma(0),\gamma(1))\le C''\mathrm{len}_D(\gamma)\).
\item
  Given a path \(\pi\) in \(U\) with \(\mathrm{len}_D(\pi)\le D_U(x,y)+\epsilon\), choose \(\vartheta\) such that \(D\)-closeness to \(\pi\) forces Euclidean distance \(<d/16\); this uses (F2).
\item
  Cut \(\pi\) into pieces of \(D\)-diameter \(<\vartheta\), and replace each by a \(D\)-geodesic inside \(B(\pi(t_j),d/16)\subset\phi_j(K_0)\). Here \(\phi_j\) has rational centre within \(d/64\) and \(\varrho_j\in(5d/128,3d/64)\).
\item
  Concatenate with A4(d). Then \(F_U(x,y)\le C''D_U(x,y)+(C''+1)\epsilon\).
\item
  Conclude with Lemma 1.14(c). \ensuremath{\blacksquare}
\end{enumerate}

Part (b) also settles G-8.14a: general rectifiable paths are handled through short geodesics. Part (a) is the continuum replacement for "divide into finitely many marked pieces" (\ensuremath{\ell}3873--3876; V10a F3).

\textbf{Lemma 1.16 (measurability, X-meas; V8 G-1 written out) {[}P-sk; V8\textquotesingle s sketch, written out here (new), ref. V11; (c), (e) and the kernel paragraph completed per V11 F3.2--F3.3 (new in v2, V11); (f) added per V23-7 (new in v2.3); C-ext: Kechris 1995, Thm 21.10, and for (f) Kechris 1995, \S{}14.C{]}.} Let \(\mathbf K\) satisfy A1--A4 with \(C<\infty\). Under each \(\mathbf P_i\):

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  \textbf{\(\mathrm{Reg}\) is measurable.} Its infima and suprema of continuous functions over compact sets reduce to countable dense sets.
\item
  \textbf{\(\mathrm{Sat}^\delta_{\rm core}\) is universally measurable.}
\end{enumerate}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For fixed \((x,y,t)\), take compact sets \(W_n\) with \(W_n\subset\mathrm{int}W_{n+1}\) and \(\bigcup W_n=W\). Then
  \[\{F_W(x,y)<t\}=\bigcup_n\{Z\cap\mathcal K_{n,x,y,t}\ne\emptyset\},\qquad \mathcal K_{n,x,y,t}=\{(x,y,\Gamma,a):\Gamma\subset W_n,\ a\le t-\tfrac1n\},\]
  and \(\mathcal K_{n,x,y,t}\) is compact. Hitting events of a fixed compact set are Effros-measurable.
\item
  On the a.s. event of (8.1) for \(\mathbf K_i\) (constant \(C\)) and A4(d): \(|F_W(x,y)-F_W(x',y)|\le CD_W(x,x')\), by concatenation (Lemma 8.4, second paragraph). So \(F_W\) is continuous on \(W\times W\) and is determined by rational pairs.
\item
  The set \(\mathcal G_g\) of endpoint pairs of \(D_W\)-geodesics in \(\bar A_1\) from \(\{|w|=\frac12\}\) to \(\{|w|=1\}\) is closed.

  \begin{itemize}
  \tightlist
  \item
    Parametrise the geodesics at constant \(D\)-speed. Their lengths are bounded by \(\sup_{\bar A_1^2}D_W<\infty\) (F1).
  \item
    By Arzel\`{a}--Ascoli, using that \(D\) induces the Euclidean topology, a subsequence converges uniformly.
  \item
    Lower semicontinuity of length and continuity of \(D_W\) show that the limit is a \(D_W\)-geodesic. Its range and endpoint constraints are closed.
  \end{itemize}
\item
  \(\mathrm{Sat}^\delta_{\rm core}=\{\max_{\mathcal G_g}(F_W-(C-\delta)D_W)\ge0\}\), where the maximum of a continuous function on a compact set is attained.
\item
  This event is the projection to the sample of the Borel set of pairs (sample, path \(P\in C([0,1],\mathbb C)\)) such that \(P\) is a crossing \(D_W\)-geodesic with \(F_W(P(0),P(1))\ge(C-\delta)\mathrm{len}_D(P)\). Here \(\mathrm{len}_D\) is a supremum over rational partitions, and \(F_W\) is measurable by step 1 and continuous by step 2. So the event is analytic, hence universally measurable {[}C-ext{]}.
\end{enumerate}

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\setcounter{enumi}{2}
\tightlist
\item
  \textbf{\(\mathrm{Short}^{c_1}\) is universally measurable.} It equals \(\bigcup_n\{Z\cap\mathcal K_n(g)\ne\emptyset\}\) for compact \(\mathcal K_n(g)\) (R1b \S{}3.9). Of the two routes, route 1 (V8: \(\{(K,F):K\cap F\ne\emptyset\}\) is closed in Hausdorff \ensuremath{\times} Fell) would also need \(g\mapsto\mathcal K_n(g)\) to be measurable as a random compact set, which is not shown here. Route 2, projection of a Borel set, is carried out below (V11 F3.2).
\end{enumerate}

\emph{Countable inner representation} (new in v2, V11 F3.2). For open \(O\) and \(x,y\in O\),
\[D_g(x,y;O)=\inf\{D_g(x,y;\mathrm{int}K):\ K\text{ a finite union of closed rational squares},\ K\subset O,\ x,y\in\mathrm{int}K\}.\]
The inequality \(\le\) holds because \(\mathrm{int}K\subset O\). For \(\ge\): a near-optimal path from \(x\) to \(y\) in \(O\) has compact range, and the closed squares of a fine rational grid that meet this range cover a neighbourhood of it and lie in \(O\); their union is an admissible \(K\) that contains the path in its interior, so \(D_g(x,y;\mathrm{int}K)\) is at most the length of the path.

\begin{itemize}
\tightlist
\item
  The condition \(K\subset R^+_{p,k}\) is open in \(p\), and "\(x,y\in\mathrm{int}K\)" is open in \((x,y)\).
\item
  For each of the countably many \(K\), \((x,y)\mapsto D_g(x,y;\mathrm{int}K)\) is continuous by (F1), and it is measurable in \(g\).
\end{itemize}

So \((g,p,x,y)\mapsto D_g(x,y;R^+_{p,k})\) is a countable infimum of jointly measurable functions, hence jointly measurable. \emph{Route 2.} \(\mathrm{Short}^{c_1}\) is the projection to the sample of the Borel set of (sample, \((x,y,\Gamma,a)\), \(p\), \(k\)) with \((x,y,\Gamma,a)\in Z\), \(\Gamma\subset R_{p,k}\), \(x\in f^{\rm in}_{p,k}\), \(y\in f^{\rm out}_{p,k}\) and \(a<c_1D_g(x,y;R^+_{p,k})\). So it is analytic, hence universally measurable {[}C-ext{]}. The representation also shows that \(D_g(x,y;R^+_{p,k})\) is upper semicontinuous in \((p,x,y)\), which is what route 1 needs for \(\mathcal K_n(g)\) to be compact.

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\setcounter{enumi}{3}
\item
  \textbf{\(\mathrm{Cov}_N\) and the events built from it} are Borel preimages of universally measurable sets, hence universally measurable.
\item
  \textbf{The shell events \(E_i\) of Prop. 8.26} (new in v2, V11 F3.3(i)). Prop. 1.19 Step 5 item 4 cites this lemma for them: catalogue success with fresh auxiliary records, regularity, amplitudes, clipping and the reference tests. They are universally measurable by the same arguments: they are finite unions of \(\mathrm{Short}\)-type events with deterministic geometry, combined with field events as in (a).
\item
  \textbf{The ratio \(R\) of (8.16) and the output events \(B_\beta\)} (new in v2.3, V23-7). Lemma 8.17 needs them measurable (Prop. 1.19 Steps 8--10).
\end{enumerate}

\begin{itemize}
\tightlist
\item
  \((Z,x,y)\mapsto F_U(x,y)\) is Borel on \(\mathcal F(\mathcal C_U)\times U^2\). Indeed \(\{F_U(x,y)<t\}=\bigcup_n\{Z\cap\mathcal K_{n,x,y,t}\ne\emptyset\}\) as in (b) step 1, and the set of \((Z,x,y)\) with \(Z\cap\mathcal K_{n,x,y,t}\ne\emptyset\) is closed: a sequence of hitting certificates lies in a compact set, so a subsequence converges, and its limit lies in the PK upper limit.
\item
  The fixed-anchor geodesic \(P\) is a.s. unique (R3), and the set of pairs \((h,P)\) with \(P\) a \(D_h\)-geodesic from \(a_0\) to \(a_1\) is Borel. Restrict to a full-measure Borel set inside the uniqueness set. A map between standard Borel spaces with Borel graph is Borel (Souslin; Kechris 1995, \S{}14.C, theorem number not re-checked) {[}C-ext{]}. So \(h\mapsto P\) is measurable for the completed law.
\end{itemize}

Hence \(R\) and the events \(B_\beta\) are measurable under \(\mu_0\) and under each output law.

Under Convention 1.4(b) this is enough for (H5) of Lemma 1.11 and for the probabilities \(\mathbf P_i(\mathrm{Sat}^\delta)\), \(\mathbf P_i(\mathrm{Low}^{c_1})\). The same argument covers the \(T(m,M)\) tests of \S{}2 (V10b \S{}7.6).

\emph{Kernels} (new in v2, V11 F3.3(ii)). Lemma 1.11 integrates test events against kernels: \((G_{\rm ref}\otimes\rho\otimes L_i)(E_i)\), and the conditional pass probabilities. For a universally measurable \(E\) and a Borel kernel \(L\), the map \(x\mapsto L(x)(E)\) is universally measurable {[}C-ext, standard{]}. So (H5) is meaningful. \ensuremath{\blacksquare}

\hypertarget{rn-proposition-8.14}{%
\subsubsection{1.7 Proposition 8.14\ensuremath{{}^{\prime}}}\label{rn-proposition-8.14}}

\textbf{Proposition 1.17 (Prop. 8.14\ensuremath{{}^{\prime}}; R1b Prop. 3.2 with V8 C-1, C-6, G-2) {[}P given Lemma 1.11 (C, re-derived by V10a), Lemma 1.16 and Lemma 8.13 in the form of Remark 1.6(c); ref. V8{]}.} Assume the setting of \S{}1.6.

\textbf{(i)} For every \(\delta>0\) there is \(N_\delta\) such that, for \(N\ge N_\delta\), more than \(3/4\) of the labels \(i\in[N,2N]\) satisfy \(\mathbf P_i(\mathrm{Sat}^\delta)\ge b\).

\textbf{(ii)} For every \(c_1\in(c,C)\) there is \(N'_{c_1}\) such that, for \(N\ge N'_{c_1}\), more than \(3/4\) of the labels \(i\in[N,2N]\) satisfy \(\mathbf P_i(\mathrm{Low}^{c_1})\ge b_1\).

The following do not depend on \(\delta\) or \(c_1\): the collars, the envelope family \(\mathcal R\), \(R^+\), the constants \(a_0,A_0,A_3\), and \(b=b_1=\varepsilon_*/2\).

\begin{itemize}
\tightlist
\item
  The witness of (ii) has a closed envelope in \(\mathcal R\), endpoints on opposite faces, and denominator \(D_g(x,y;R^+)\in[a_0,A_3]\).
\item
  The traversal of (i) has range in \(\bar A_1\), minimises in \(W\), and its endpoints are at Euclidean distance at least \(1/2\).
\item
  \(\mathrm{Reg}\) may be intersected with further \(S\)-local field events, as long as \(G_*(\mathrm{Reg}^c)\le\varepsilon_*/2\) still holds (\ensuremath{\ell}3912--3914, \ensuremath{\ell}3962--3965).
\end{itemize}

\emph{Proof of (ii)} (R1b \S{}3.6).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Negation.} If (ii) fails, there is an infinite set \(\mathcal N\) of \(N\) for which \(I_N:=\{i:\mathbf P_i(\mathrm{Low}^{c_1})<b_1\}\) has \(|I_N|\ge N/4\). Then \(E_i:=\mathrm{Reg}\setminus\mathrm{Short}^{c_1}\) has \(\mathbf P_i(E_i)\ge1-\varepsilon_*\).
\item
  \textbf{Coverage infinitely often.} By (AT), \(P(\mathrm{Cov}_N)\ge1-C_0e^{-c_0N}\) on \(\mathcal N\). Hence \(E_0:=\limsup_{N\in\mathcal N}\mathrm{Cov}_N\) has probability 1. Probability tending to one along the bad windows suffices; no summability is needed. This fixes G-8.14c (conflict K2).
\item
  \textbf{Local improvement.} On \(E_0\cap\Omega^{\rm loc}\) and for every large enough \(N\in\mathcal N\) at which \(\mathrm{Cov}_N\) holds (there are infinitely many on \(E_0\); v2.9, O-123), apply Lemma 1.12(b) with:

  \begin{itemize}
  \tightlist
  \item
    the triples \((\bar B(z,2r),B(z,r/128),\lambda^{-ip})\) of the good \(\beta\);
  \item
    \(A=A_0\) and the old constant \(c\);
  \item
    \(\kappa=(c_1-c)a_0\).
  \end{itemize}

  Hypothesis (H2) is (Reg4). For (H1), the marking Lemma 1.13 splits a traversal into four pieces. The marked piece costs at least \(c_1D(q',q;R^+)\ge cD_{U_0}(q',q)+(c_1-c)a_0w_\beta\), by \(\neg\mathrm{Short}^{c_1}\) and (Reg2). The other three pieces satisfy the old intrinsic bound. Letting \(N\to\infty\) gives (L-low)\(_{c'}\) with
  \[c'=c+\frac{(c_1-c)a_0}{A_0}>c .\]
\item
  \textbf{Contradiction.} Lemma 1.15(a) gives \(c_{\mathbf K}\ge c'>c\). \ensuremath{\blacksquare}
\end{enumerate}

\emph{Proof of (i)} (R1b \S{}3.7, with V8 C-1).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Negation and coverage}, as for (ii), with \(E_i:=\mathrm{Reg}\setminus\mathrm{Sat}^\delta_{\rm core}\).
\item
  \textbf{Stopping.} Fix a \(D_{U_0}\)-geodesic \(P\) in \(K_0\). Stop at the exits \(t_{k+1}\) from \(\bar B(z,2r)\) of the good disks whose holes contain \(P(t_k)\).
\item
  \textbf{Retained subarcs.} In each step, retain the subarc from the last visit to \(|w-z|=r/2\) before the first visit to \(|w-z|=r\). It is a \(D_{\phi_\beta W}\)-geodesic in \(\phi_\beta\bar A_1\).

  \begin{itemize}
  \tightlist
  \item
    By \(E_i\) it carries a shortcut certificate of cost \(<(C-\delta)\ell_k\).
  \item
    By (Reg1), \(\ell_k\ge a_0w_\beta\).
  \end{itemize}
\item
  \textbf{Cost side.} Concatenate the shortcuts and the gap certificates from (8.1) with A4(d). This gives \(F_{U_0}\le C\,\mathrm{len}_D(P)-\delta a_0\sum w_{\beta_k}\).
\item
  \textbf{Chain side.} Put \(\varepsilon_N:=4e^{-aN}\), a bound on the diameters of the disks \(\bar B(z,2r)\) with \(r\le e^{-aN}\) (Lemma 1.11); this \(\varepsilon_N\) is local to this proof and is not the sequence of Prop. 1.19, Step 6 (v2.4, O-47). Lemma 1.12(a) gives \(\mathrm{len}_D(P)\le A_0\sum w_{\beta_k}+3\omega(\varepsilon_N)\). If \(k_*=0\), there is no chain, and \(\mathrm{len}_D(P)=D_{U_0}(P(0),P(1))\le\omega(\varepsilon_N)\) directly (V8 C-1).
\item
  \textbf{Conclusion.} Combining the two sides, (L-up)\(_{C''}\) holds with
  \[C''=\max\Big\{C-\frac{\delta a_0}{A_0},\ \frac C2\Big\}<C .\]
  Lemma 1.15(b) gives \(C_{\mathbf K}\le C''<C\), a contradiction. \ensuremath{\blacksquare}
\end{enumerate}

\emph{Axioms used} (R1b \S{}3.8).

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    uses A1--A3 through (AT), and A4(a),(b),(c). It uses neither A4(d) nor \(c_1<C\) (V6 C-9).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \tightlist
  \item
    uses A1--A3 through (AT), A4(a),(d), and \(C<\infty\).
  \end{enumerate}
\item
  G-8.14a is settled by Lemma 1.15(b), G-8.14b by the choice of \(\mathbf P_i\), G-8.14c by step 2 of (ii), and G-8.14d is unused.
\end{itemize}

\hypertarget{rn-a5-is-a-lemma}{%
\subsubsection{1.8 A5 is a lemma}\label{rn-a5-is-a-lemma}}

\textbf{Lemma 1.18 (Lemma A5\ensuremath{{}^{\prime}}; R1b Lemma 4.3 with V8 C-3, C-4) {[}P given C-ext, and (8.1), (R2) through Remark 1.6(c), and the validity of the upper constant \(C\) (C; Step 9) (v2.5, O-59; v2.7, O-80); ref. V8, Step 4 "checked in full"; V23 (blind re-derivation, no error){]}.} Let \(\mathbf K\) satisfy A1--A4 and \(C_{\mathbf K}<\infty\). Then for every \(i_k\to\infty\) there are a subsequence and a local kernel system \(\mathbf K^\infty\) with the following properties.

\textbf{(a)} \(\mathbf K^\infty\) satisfies A1 (with the same \(o_U\)), A2, A3, A4(a)--(c), and A4(d) unconditionally. For every \(G\in\ensuremath{\mathfrak{G}}\) and every \(G\)-admissible \(U\), the law of \((h|_U,\hat h,Z_U)\) under \(P^{\mathbf K_{i_k}}_G\) converges weakly to its law under \(P^{\mathbf K^\infty}_G\), with the Fell topology on records.

\textbf{(b)} For each \(G\in\ensuremath{\mathfrak{G}}\) and tight \(W_k=\Psi_k(h,\hat h,Z)\), along a further subsequence there is a coupling with:

\begin{itemize}
\tightlist
\item
  \((h_k,\hat h_k,\mathfrak r(h_k),W_k)\to(h,\hat h,\mathfrak r(h),W)\) a.s., where \(\mathfrak r\) is the family of internal-metric readouts over rational \((L,O)\);
\item
  \(Z^k_U\to Z_U\) in the Painlev\'{e}--Kuratowski sense for every \(G\)-admissible \(U\in\mathcal U\) (V23-10).
\end{itemize}

Here \(\Psi_k\) is universally measurable (V23-1). For the witnesses of Prop. 8.15 such a \(\Psi_k\) exists: the set of pairs (sample, witness) is Borel (Lemma 1.16(b) step 5, (c) Route 2), so the Jankov--von Neumann uniformization theorem (Kechris 1995, Thm 18.1; number not re-checked) {[}C-ext{]} gives a universally measurable selector on its projection; off that projection \(\Psi_k\) takes a dummy value. Completed laws (Convention 1.4(b)) make Lemma 4.1 and the Skorokhod representation applicable.

In particular every limit certificate is attained (Hausdorff attainability, G6).

\textbf{(c)} Every a.s. upper comparison of \(\mathbf K\) is one of \(\mathbf K^\infty\).

\emph{Proof outline} (R1b \S{}4.3, Steps 0--9).

\begin{itemize}
\tightlist
\item
  \textbf{0. Spaces.} The record space of a bounded open \(U\) is \(\mathcal F(\mathcal C_U)\), with the Fell topology of the open subspace \(\mathcal C_U\). It is compact metrizable, Borel = Effros, and Fell convergence equals PK convergence (Remark X2 after Def. 1.1(4)). Restriction \(\mathcal F(\mathcal C_U)\to\mathcal F(\mathcal C_V)\) is continuous for open \(V\subset U\); it is not continuous into \(\mathcal F(\mathcal C)\) (V23-3).
\item
  \textbf{1. Extraction.} Under \(G_n=G_{B_n}\) the field marginal is fixed and the record factor is compact. A diagonal extraction over \(n\) and over the countable class \(\mathcal U\) of finite unions of rational disks gives limits \(\mu_n\), consistent under restriction.
\item
  \textbf{2. A1(a) passes.} If, under every approximant, the conditional law given \((h,\hat h)\) is \(\sigma(F)\)-measurable, then the same holds in the limit. Fixed-marginal convergence (Lemma 4.1 of R1b: \(\int f\Theta\,d\mu_k\to\int f\Theta\,d\mu\) for \(f\in L^1\) of the fixed marginal) is used with monotone class.
\item
  \textbf{3. Kernel versions; A3(a); A1(b),(c).} The Radon--Nikodym factors \(Y_U\) between \(G_{n+1}|_U\) and \(G_n|_U\) pass to the limit. Fix one Borel version per \(U\in\mathcal U\) and restrict for other \(U\).
\item
  \textbf{4. A2 passes.}

  \begin{itemize}
  \tightlist
  \item
    (\ensuremath{\alpha}) Lemma 1.3, together with an order argument, gives \(\mathrm{law}(F_1,..,F_m)\ll\bigotimes_j\mathrm{law}(F_j)\) for \(F_j=(h|_{U_j},\hat h|_{U'_j},o_{U_j})\). The imaginary buffers \(U'_j\) are chosen bounded, with pairwise disjoint closures, as Lemma 1.3 requires; A1(a) allows this choice (v2.4, O-46).
  \item
    (\ensuremath{\beta}) The \(k\)-th joint law is \(\psi\cdot\bigotimes_jm^k_j\).
  \item
    (\ensuremath{\gamma}) Products pass to the limit by Lemma 4.1 and density in \(L^1(\Pi)\).
  \item
    (\ensuremath{\delta}) Full conditioning, via Step 2.
  \end{itemize}

  The classical counterexample (both records reading the same conditioning variable) is excluded by exact locality on sets with disjoint closures. Here \(\overline{U_j}\subset B_n\) is required (V8 C-3).
\item
  \textbf{5. A3(b) passes.} The density of \(L\circ T\) with respect to \(L\) is the same for every \(k\). For the real part, use the Markov decomposition on \(D=B_n\cap\phi^{-1}B_n\): \(G_n|_U\sim G_D|_U\sim(G_{\phi^{-1}B_n}+\mathrm{const})|_U\). No disk between \(U\) and \(B_n\cap\phi^{-1}B_n\) is needed (V8 C-4).
\item
  \textbf{6. Convergence under every \(G\).} Multiply by \(Y=d(G|_U)/d(G_n|_U)\) and apply Lemma 4.1.
\item
  \textbf{7. Coupling.} Skorokhod representation. The readouts converge because \((h,\mathfrak r(h))\) is carried by the graph of \(\mathfrak r\).
\item
  \textbf{8. A4(a)--(c) pass} through PK limits.

  \begin{itemize}
  \tightlist
  \item
    (a): closedness, reversal and constants.
  \item
    (b): diagonal extraction of the marks.
  \item
    (c): use \(F'_\epsilon\subset F''\) for a rational \(\epsilon\), and cut points converging into the closed set \(\partial F''\). With the countable class, \(F'_\epsilon\) is a rational disk.
  \end{itemize}
\item
  \textbf{9. A4(d) and (c).} Since \(C_{\mathbf K}<\infty\), the Weyl-scaling argument of Remark 1.6(c) shows that each \(\mathbf K_{i_k}\) has upper constant \(C\) (V23-5; up to version 2.2 this cited Lemma 8.13; A6 is not a hypothesis of this lemma, v2.4, O-42). Lemma 1.18 then uses no source statement other than (8.1), the Weyl scaling (R2) used in Remark 1.6(c), and the validity of the upper constant \(C\), all cited as C (v2.4, O-44; v2.7, O-80).

  \begin{itemize}
  \tightlist
  \item
    Join approximants through tiny certificates given by (8.1) and readout convergence. Concatenate in law \(k\), then take the PK limit.
  \item
    Inheritance (c) partitions \(P\) into pieces inside rational balls and uses only the internal-metric readouts. It never uses \(\mathrm{len}_{D_{h_k}}\), which is only lower semicontinuous (V6 G-3). \ensuremath{\blacksquare}
  \end{itemize}
\end{itemize}

\emph{Use.} Lemma 1.18 is the only source of tangents in Theorem 1.10, used in (S4) and in Step 0 of Prop. 1.19. It needs \(C_{\mathbf K}<\infty\). It therefore \textbf{cannot} be used inside a proof of \(C<\infty\). For the tree model, that proof uses Route A instead (\S{}2.9; V10b F-18; conflict K7).

\hypertarget{rn-proposition-8.28}{%
\subsubsection{1.9 Proposition 8.28\ensuremath{{}^{\prime}}}\label{rn-proposition-8.28}}

\textbf{Proposition 1.19 (Prop. 8.28\ensuremath{{}^{\prime}}; R1 \S{}6 with R1b \S{}5 items 7, 11, V6 C-1 to C-3 and C-8, and V10a F2, F5) {[}P given the C-items listed in each step; for a nontrivial order, also the order-dependent case of Prop. 8.26 {[}X{]} (\S{}1.11), the catalogue-uniform order weights of Step 5 {[}X{]} (v2.5, O-71) and (R6) (v2.4, O-54); skeleton ref. V6, R1b parts ref. V8, Step 5 ref. V10a; interfaces re-derived by V23, no error{]}.} Let \(\mathbf K\) satisfy A1--A4 and A6. Then \(c_{\mathbf K}=C_{\mathbf K}\).

This replaces Prop. 8.28 and Lemma 8.29 (\ensuremath{\ell}4689--4812). The source\textquotesingle s hypotheses (a)--(d) (HH8) are established for the tangent in Steps 4--9.

\emph{Proof.} Suppose \(c:=c_{\mathbf K}<C:=C_{\mathbf K}\).

\textbf{Step 0 (equality tangent) {[}C \ensuremath{\ell}3967--4033, applied to \(\mathbf K\) only; re-derived by V19, no error{]}.} Prop. 8.15 applies to \(\mathbf K\). Its inputs are:

\begin{itemize}
\tightlist
\item
  Prop. 1.17 for \(\mathbf K\);
\item
  extraction and coupling by Lemma 1.18(a),(b);
\item
  endpoint corrections by A4(d) and the upper constant \(C\) of each \(\mathbf K_{i_k}\), through the Lipschitz bound \(|F_W(x,y)-F_W(x',y)|\le C\,D_W(x,x')\) at each index (Lemma 1.16(b) step 2; V19-6);
\item
  the internal-metric readouts of Lemma 1.18(b) on a compact \(K'\subset W\) slightly larger than the band. The source retains only \(D_W|_{K\times K}\) (\ensuremath{\ell}3992--3998), and the approximating endpoints need not lie in \(K\) (V19-6);
\item
  (R1), (R3), (R5).
\end{itemize}

It yields deterministic \(c<c_1<c_2<C\) and \(\delta_0:=C-c_2\), and a tangent \(\mathbf K^\infty\) satisfying A1--A4 (Lemma 1.18(a)). Under \(P^\infty:=P^{\mathbf K^\infty}_{G_*}\):

\begin{itemize}
\tightlist
\item
  \textbf{(T1)} with positive probability, a \(D_W\)-geodesic \(P_*\) in a closed band \(K_*\subset W\) has \(F_W=C\,\mathrm{len}_D(P_*)\);
\item
  \textbf{(T2)} with positive probability, a certificate in a closed rectangle \(R\Subset\Omega\) of crossed width \(\ge w>0\) has endpoints on opposite faces and cost \(\le(C-\delta_0)D_\Omega(x,y)\);
\item
  \textbf{(T3)} \(C\) is an a.s. upper comparison (Lemma 1.18(c)).
\end{itemize}

Transfer to \(\mu_0:=P^{\mathbf K^\infty}_{G^R}\), where \(\partial B_R\) lies outside a fixed patch \(U_\star\) containing all later supports (\ensuremath{\ell}4020--4033, A1, A3(a), \S{}1.1). This gives anchors \(a_0\ne a_1\), rationals \(t_1<t_2\), and a bounded open \(U\) with \(\mu_0(\mathrm{Sat})>0\), where
\[\mathrm{Sat}=\{P([t_1,t_2])\Subset U,\ F_U(P(t_1),P(t_2))=C(t_2-t_1)D(a_0,a_1)\}\quad(8.15),\]
and \(P\) is the a.s. unique geodesic from \(a_0\) to \(a_1\). Under \(G^R\), \(D\) is the whole-plane metric (V6 C-8).

\textbf{Step 1 (\(C_{\mathbf K^\infty}=C\)) {[}P, ref. V6{]}.}

\begin{itemize}
\tightlist
\item
  \(\le\): by (T3).
\item
  \(\ge\): if some \(u<C\) were an upper comparison, then on (T1) the definition gives certificates \(c_n\in Z_{W'}\) with ends converging to the ends of \(P_*\) and \(a_n\le u\,\mathrm{len}_D(P_*)+1/n\). Compactness (A4(a), Blaschke) gives a limit certificate with \(F_W\le u\,\mathrm{len}_D(P_*)<C\,\mathrm{len}_D(P_*)\), contradicting (T1).
\end{itemize}

This is the second paragraph of Lemma 8.4 with \(u\) in place of \(C\). Remark (V6 C-9; R1b \S{}5 item 11; reworded in v2.4, O-49): Steps 1 and 2 give the hypothesis \(c_1\in(c_{\mathbf K^\infty},C_{\mathbf K^\infty})\) of Prop. 1.17(ii) as stated, for \(c_1=c_1^\infty\). Later steps use only (T3); the equality also follows from (T1) (V23-4).

\textbf{Step 2 (\(c_{\mathbf K^\infty}\le C-\delta_0\)) {[}P, ref. V6{]}.} If \(u>C-\delta_0\) were a lower comparison, Lemma 1.12(c) on the event (T2) would give \(a\ge uD_\Omega(x,y)>(C-\delta_0)D_\Omega(x,y)\ge a\). Hence
\[0\le c_{\mathbf K^\infty}\le C-\delta_0<C=C_{\mathbf K^\infty}<\infty .\]

\textbf{Step 3 (Prop. 8.14\ensuremath{{}^{\prime}}(ii) for the tangent; G2/HH6) {[}P, ref. V6, V8{]}.} Prop. 1.17(ii) applies to \(\mathbf K^\infty\):

\begin{itemize}
\tightlist
\item
  it satisfies A1--A4 (Lemma 1.18);
\item
  its constants satisfy Steps 1--2;
\item
  (AT) holds for its indexed family, by Lemma 1.11 under A1--A3;
\item
  Lemma 1.16 applies.
\end{itemize}

Take \(c_1^\infty:=C-\delta_0/2\). This gives:

\begin{itemize}
\tightlist
\item
  the envelope family \(\mathcal R\) (crossed width \(3/32\), ratio \(8/3\), indexed by \(\mathbb A^\sharp\));
\item
  \(a'=a_0\) and \(A_3\) from (Reg2)--(Reg3);
\item
  \(b_1^\infty=\varepsilon_*^\infty/2\), independent of \(c_1^\infty\);
\item
  \(N_1\) such that for \(N\ge N_1\) the set \(I^\infty_N:=\{i\in[N,2N]:P^{\mathbf K^\infty_i}_{G_*}(\mathrm{Low}_i)\ge b_1^\infty\}\) has \(|I^\infty_N|>3N/4\).
\end{itemize}

Here \(\mathrm{Low}_i=\mathrm{Low}^{c_1^\infty}\) at label \(i\). These are \textbf{labels of \(\mathbf K^\infty\)}. Labels of \(\mathbf K\) would be useless (V1 HH6). The sentence "Fix G-8.14c \ldots{} summable windows" of R1 and R1\textquotesingle s item X6 are deleted (conflict K2).

\textbf{Step 4 (catalogue and budgets) {[}C \ensuremath{\ell}4564--4678, \ensuremath{\ell}4239--4431, \ensuremath{\ell}4754--4812; P for the arithmetic, ref. V6; Prop. 8.26 (singleton order) and Lemma 8.20 re-derived by V19, no error{]}.} Prop. 8.26 applies to \(\mathbf K^\infty\) at the labels \(I^\infty_N\). Its hypotheses:

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \tightlist
  \item
    A1(a) and A2;
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    Step 3 with (R1), (R4);
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    A3(b) and (8.4);
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{3}
  \tightlist
  \item
    Lemma 8.11;
  \end{enumerate}
\item
  for a nontrivial order, A1(b),(c).
\end{itemize}

For every \(\theta>0\) it gives:

\begin{itemize}
\tightlist
\item
  finitely many trial disks per shell (placed so that they contain the dependency region of \(\mathrm{Low}\); \S{}1.6 Placement). Their \(J\) disjoint affine copies \(\psi_j\) are packed into \(\{1/4<|w|<3/2\}\) of the candidate chart, in which Lemma 8.20 has \(K=B_2\) and \(I=B_{1/8}\); this is possible because the spatial ratio of the copies is fixed after \(J\) (\ensuremath{\ell}4639--4640). Then \(V\subset\Omega\subset\psi_j(R^+)\Subset B_{3/2}\setminus\bar B_{1/4}\), as Lemma 8.20(a) requires, inside \(S\) and away from \(I\) (v2.9, O-121);
\item
  a finite grid \(\mathcal B\) of exact shifts;
\item
  a finite smooth catalogue (Lemma 8.20);
\item
  uniformly over \(i\in I^\infty_N\), a shell event \(E_i\) of probability \(\ge1-\theta\) in the unit reference experiment, with observations normalized at the candidate index \(M\lambda^{-i}\) (Step 5, item 3; v2.9, O-116).
\end{itemize}

\(E_i\) consists of: catalogue success with fresh auxiliary observations; regularity (a); bounded amplitudes and energies (b); clipping at \(\Lambda\) (c); and the reference tests (d).

\emph{Budgets.} Put \(u=\lambda^{-ip}\) and \(w=M^pu\). Choose \(\varepsilon\) with
\[4C\varepsilon<\tfrac{\delta_0}2a'\qquad(\text{instead of }4C\varepsilon<\delta_0a'\text{ at \ensuremath{\ell}4776}).\]
Put \(e=\varepsilon u\), choose \(M\) with \(A_1+4\varepsilon<a_{\rm out}M^p\), and put \(B=A_1u+2e\). Then \(B+2e<a_{\rm out}w\) and \(4Ce<\frac{\delta_0}2d\) for prepared denominators \(d\ge a'u\). These are the hypotheses of Lemma 8.19 with \(\delta=\delta_0/2\).

Lemma 8.20 is used with V2 G9\textquotesingle s corrections (i) and (iii) and V19\textquotesingle s edit (iv) (\S{}1.11); edit (ii) was withdrawn in v2.9 (O-117). In particular, the outer caps are gridded after \(M\).

\textbf{Step 5 (enlarged kernel; coverage; G4) {[}P + C \ensuremath{\ell}3718--3846; ref. V10a \S{}3.3{]}.}

\emph{Enlarged kernel.} \(\tilde{\mathbf K}^\infty\) is \(\mathbf K^\infty\) with auxiliary records added (\ensuremath{\ell}4657--4665):

\begin{itemize}
\tightlist
\item
  one for every candidate shell of the countable meshes, every trial disk, bin, \(b\in\mathcal B\) and feasible order;
\item
  each drawn from \(K^\infty_V\) at \(h|_V+b\) on its preservation patch \(V\);
\item
  each at the \textbf{genuine order} \(o_{V_\beta}(\hat h)\) (V6 C-3). In the order-free case, the one claimed, the order is a singleton and these two clauses coincide; for a nontrivial order they must be reconciled with the all-order device of Lemma 1.11, which belongs to the open case {[}X{]} (v2.9, O-123);
\item
  conditionally independent of each other and of \(Z\) given \((h,\hat h)\).
\end{itemize}

Then:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  each auxiliary record is a kernel of \((h|_V,\hat h|_{V'},o)\), by A1(a) for \(\mathbf K^\infty\);
\item
  conditional independence holds by construction, and the actual record still satisfies A2;
\item
  \textbf{candidate covariance (H2) holds.} Here, as in the application of Lemma 1.11 below, the candidate index is \(M\lambda^{-i}\): \(g_\beta=h\circ\phi_\beta+Q\log r-c_{M\lambda^{-i}}\), and observations are pulled back with costs multiplied by \((M\lambda^{-i})^{-p}\). By A3(b) for \(\mathbf K^\infty\), and because \(b\) is a constant, the pullback of the auxiliary record of \(\beta\) then has law \(K^{\infty,(M\lambda^{-i})}(g_\beta+b)\), a fixed kernel that does not depend on \((z,r)\). By (8.4) it equals \((S_{M^{-p}})_\#K^\infty_i(g_\beta+b+c_M)\), where \(K^\infty_i=K^{\infty,(\lambda^{-i})}\) is the kernel of the favorable labels of Step 3. The fixed displacement \(c_M\) is part of the compensation that the grid \(\mathcal B\) approximates (Prop. 8.26(iii); \ensuremath{\ell}4646--4653), so the shell event \(E_i\) of Step 4 is stated for this kernel (v2.9, O-116). \emph{\(\tilde{\mathbf K}^\infty\) is not claimed to satisfy A3(b)} (V10a F2; conflict K3);
\item
  \(E_i\) is a local event of \(\tilde{\mathbf K}^\infty\) with input in \(S\), and it is measurable (Lemma 1.16).
\end{enumerate}

Hence Lemma 1.11 applies to \(\tilde{\mathbf K}^\infty\) under (H1)--(H6), with \(v_i=M\lambda^{-i}\), \(\alpha=3/4\) and \(I_N=I^\infty_N\). Its constant \(\varepsilon_*\) depends on \((\alpha,V_{\rm cov},\bar U,A,A',S,G_*,\text{law of }\min_ow_o)\) (V10a F5). Require \(\theta\le\varepsilon_*\).

\emph{Order-free case only} (v2.5, O-71). In the order-free case the order is a singleton, \(\min_ow_o\equiv1\), and \(\varepsilon_*\) does not depend on the catalogue. For a nontrivial order, the order input of a candidate\textquotesingle s enlarged observation can involve the patches of the catalogue, whose number grows as \(\theta\downarrow0\); the law of \(\min_ow_o\), hence \(\varepsilon_*\), may then depend on \(\theta\) (\S{}1.10, items 5--7), and finite conditional support alone does not prevent \(\varepsilon_*(\theta)\to0\). Choosing \(\theta\le\varepsilon_*(\theta)\) needs a catalogue-uniform bound on that law, for instance all patch orders being functions of one order fixed before the catalogue. This is not proved here \textbf{{[}X{]}}; it joins the order-dependent case of Prop. 8.26 (\S{}5.4, item 3).

\emph{Coverage} (G4(a)).

\begin{itemize}
\tightlist
\item
  Fix a disk \(V_{\rm cov}\) containing a fixed neighbourhood of \(\overline U\) (e.g. the patch \(U_\star\) of Step 0), with \(\overline{V_{\rm cov}}\subset B_R\). The candidate shells have radius \(\le e^{-aN}\) and scale-free buffers \(B(z,8r)\), so any fixed neighbourhood of \(\overline U\) works, and \(V_{\rm cov}\) does not depend on the catalogue (V11 F-T2).
\item
  Under \(P^{\tilde{\mathbf K}^\infty}_{G_{V_{\rm cov}}}\), \(\mathrm{Cov}_N\) has probability \(\ge1-C_0e^{-c_0N}\). It is measurable with respect to the fields and enlarged records in some \(U_1\Subset V_{\rm cov}\).
\item
  Let \(\mu:=P^{\tilde{\mathbf K}^\infty}_{G^R}\) and \(Y=d(G^R|_{U_1})/d(G_{V_{\rm cov}}|_{U_1})\). Then
  \[\mu(\mathrm{Cov}_N^c)\le TC_0e^{-c_0N}+E[Y;Y>T]\qquad\text{for every }T,\]
  so \(\mu(\mathrm{Cov}_N^c)\to0\).
\item
  \(\tilde{\mathbf K}^\infty\) only adds auxiliary records to \(\mathbf K^\infty\), so the marginal of \(\mu\) on \((h,\hat h,Z)\) is \(\mu_0\). Events of Steps 0 and 6 that are measurable with respect to \((h,\hat h,Z)\) have the same probability under \(\mu\) and \(\mu_0\). \(\mathrm{Sat}'\) and \(\mathrm{Err}_N\) are such events: they are defined from the field, the records \(Z\) of \(\mathbf K^\infty\) and the reference metric \(D\) (Step 6), not from the auxiliary records. \(\mathrm{Cov}_N\), which uses the auxiliary records, is computed under \(\mu\) (v2.7, O-82; v2.8, O-114).
\item
  (8.7) is used here with the two laws in the roles opposite to \ensuremath{\ell}3808. This is legitimate because they are equivalent on \(U_1\), where the density \(Y\) is taken (V10a F10; "on \(S\)" up to v2.8; v2.9, O-123). Only "probability \(\to1\)" is used (V1 G-8.12c).
\item
  Geometry (V2 G4(c)): input in \(S\); forcing in \(B_2\), \(B_{1/8}\), \(B_3\); output shell \(B_{3r}\setminus B_{2r}\); alignment average at radius \(8r\).
\end{itemize}

\textbf{Step 6 (source events and weights) {[}C \ensuremath{\ell}4707--4725; P for the integration; ref. V6{]}.}

\begin{itemize}
\item
  With the rationals \(t_1<t_2\) of (8.15) (Step 0), fix rationals \(s_1<s_2\) in \((t_1,t_2)\) and deterministic \(\ell_{\min}\le\ell_{\max}\) with \(\mu_0(\mathrm{Sat}')>0\), where \(\mathrm{Sat}'=\mathrm{Sat}\cap\{(t_2-t_1)D(a_0,a_1)\ge\ell_{\min},\ D(a_0,a_1)\le\ell_{\max}\}\) (v2.5, O-74). Put \(\ell_{\rm mid}:=(s_2-s_1)\ell_{\min}/(t_2-t_1)\). On \(\mathrm{Sat}'\), \(\mathrm{len}_D(P([s_1,s_2]))=(s_2-s_1)D(a_0,a_1)\ge\ell_{\rm mid}\), since \(P\) is parametrized by fractional length (v2.5, O-60).
\item
  \(\mathrm{Err}_N\) is the deterministic-threshold event of Rem. 8.23, enlarged by every "eventually" condition. For all candidate modifications of radius \(\le e^{-aN}\) near \(P([s_1,s_2])\), it requires:

  \begin{itemize}
  \tightlist
  \item
    the Lemma 8.22 error is \(\le\varepsilon_N\);
  \item
    visits to the closed ball \(\bar B_{4r}(z)\) occur in the fractional interval \((t_1,t_2)\) (V6 C-2: "support" is replaced by \(\bar B_{4r}(z)\));
  \item
    \(\mathrm{dist}(P([s_1,s_2]),\partial U)\ge8e^{-aN}\);
  \item
    the anchors and \(P'(t_1),P'(t_2)\) lie outside the \(8e^{-aN}\)-neighbourhood of \(P([s_1,s_2])\).
  \end{itemize}

  Then \(\mu_0(\mathrm{Sat}'\setminus\mathrm{Err}_N)\to0\).

  \emph{Measurability} (v2.5, O-72). Only finitely many candidate modifications of radius in \([e^{-BN},e^{-aN}]\) meet \(\overline U\). For each, the output geodesic \(P'\) is a measurable function of the field (Lemma 1.16(f), applied to \(h+f_\beta\)), and the Lemma 8.22 error is a random variable (Rem. 8.23 {[}C{]}). So \(\mathrm{Err}_N\) is a finite intersection of universally measurable events. A recipe \(q\) fixes a trial, a bin, a grid value \(b\in\mathcal B\), an outer-cap pair and a Lemma 8.20 shift. It is \emph{successful} if its own trial succeeded in the catalogue event of \(E_i\) at that bin and grid value (a low witness in its auxiliary record at \(h+b\), with endpoints in the bin and the bounds of \(E_i\)), and exterior minimizers with the required properties exist in its caps. These are the "successful members of the finite catalogue" of \ensuremath{\ell}4722 (v2.9, O-120). The cap condition is the projection of a Borel set, hence analytic and universally measurable; the trial condition is one of the finitely many components of \(E_i\) (Lemma 1.16(e)); and "the first successful recipe" is a finite case split over a fixed enumeration.
\item
  Put \(\mathcal S_N=\mathrm{Sat}'\cap\mathrm{Cov}_N\cap\mathrm{Err}_N\). Then \(\mu(\mathcal S_N)\ge\mu_0(\mathrm{Sat}')/2\) for \(N\ge N_2\), where \(N_2\ge\max(N_0,N_1)\) (v2.5).
\item
  \textbf{Candidates} are \(\beta=(z,r,i,q)\), with weight \(w_\beta=(M\lambda^{-i})^p\) and shift \(f_\beta\) supported in \(B_{2r}(z)\setminus B_{r/8}(z)\), equal to \(b\) on \(V_\beta\), with uniformly bounded amplitude and energy.
\item
  \textbf{Selection} \(A_\beta\): \(\mathcal S_N\) holds; \((z,r,i)\) is good with its hole meeting \(P([s_1,s_2])\); \(q\) is the first successful recipe; and the clipping holds.
\item
  Tonelli along the arc gives \(\sum_\beta w_\beta\mu(A_\beta)\ge\alpha_0N\), with
  \[\alpha_0=K_{\rm bd}^{-1}b_{\rm cov}\,\ell_{\rm mid}\,\mu_0(\mathrm{Sat}')/2 .\]
  Here \(K_{\rm bd}\) is the source\textquotesingle s \(K_0\) (\ensuremath{\ell}4712--4717): a good ball accounts for at most \(K_{\rm bd}w\) of geodesic length, because the time between its first and last visits is bounded by a reference boundary connection, an upper reference bound of order \(w\) of the shell event (item (a) of Prop. 8.28, \ensuremath{\ell}4694). It is renamed to avoid a clash with the reference compact \(K_0=\bar B_2\) (v2.4, O-52).
\end{itemize}

\textbf{Step 7 (outputs; Lemma 8.16; G7) {[}C \ensuremath{\ell}4062--4081; P for the hypotheses; ref. V6, V2{]}.}

\begin{itemize}
\tightlist
\item
  The exterior patch is bounded (G7): \(E_\beta=U_2\setminus\overline{B_{2r}(z)}\) with a fixed open \(U_2\) such that \(\overline U\subset U_2\Subset B_R\); records exist only on sets compactly contained in \(\mathrm{Dom}(G^R)=B_R\) (v2.5, O-73).
\item
  The output is \((h+f_\beta,\hat h,Z'_\beta)\). \(Z'_\beta\) is completed from the old \(Z_{E_\beta}\) and the auxiliary record of \(\beta\), by regular conditional law under \(\mathbf K^\infty(h+f_\beta,\hat h)\).
\item
  A1(a) (no real buffer, HH7), A2 and A0 identify the unselected output law as \(P^{\mathbf K^\infty}_{G^R_{f_\beta}}\), with \(G^R_{f_\beta}\sim G^R\) globally.
\item
  Lemma 8.16 then gives \(\nu_\beta\le\Lambda\mu_0\).
\end{itemize}

\textbf{Step 8 (output ratio; Lemmas 8.19, 8.20, 8.22; G5) {[}C + P; ref. V6, V2; Lemmas 8.19, 8.20 re-derived by V19, no error{]}.}

\begin{itemize}
\tightlist
\item
  \emph{Gate forcing.} Lemma 8.20 supplies hypotheses (i)--(iv) of Lemma 8.19 and the confinement in \(W_\beta\). The gap \(D(a_0,a_1)\ge\ell_0+\ell_1+a_{\rm out}w\) comes from the hole meeting \(P([s_1,s_2])\) and the outer crossing test of \(E_i\) (\ensuremath{\ell}4766--4772); the anchors lie outside \(\bar B_{2r}(z)\) by \(\mathrm{Err}_N\); the exterior minimizers land in the caps of the selected recipe (Step 6) (v2.9, O-122). Hypothesis (v) holds by Step 1, A4(d) and the preserved low certificate, of cost \(<(C-\delta_0/2)d\). This gives a strict shortcut \(F'_{W_\beta}(z_0,z_1)<CD_{h+f_\beta}(z_0,z_1)\) in \(W_\beta=z+3r\mathbb D\).
\item
  \emph{Stability.} The cut of Lemma 8.22, "at first and last visits to a larger ball" (\ensuremath{\ell}4488--4495), is done with A4(c):

  \begin{itemize}
  \tightlist
  \item
    first with \((F',F'')=(\bar B_{2r}(z),B_{3r}(z))\) for the output certificate;
  \item
    then with \((\bar B_{3r}(z),B_{4r}(z))\) on the reversal of the remainder.
  \end{itemize}

  The pieces lie in \(E_\beta\), so they are old certificates (a certificate that misses \(\bar B_{2r}(z)\) lies in \(E_\beta\) already; v2.9, O-123). They are joined at cost \(\le C\omega_n+o(1)\). Only hitting-time cuts are used, so the case of zero cost needs no separate treatment. These cut pairs are deterministic, hence in the countable family.
\item
  On \(\mathrm{Err}_N\), \(R(\text{output})\ge C-\varepsilon_N\), and \(R(\text{output})<C\) by the strict shortcut and A4(d). So \(\nu_\beta(H_N)=\nu_\beta(1)\), where \(H_N=\{C-\varepsilon_N\le R<C\}\). Here \(P'\) is \(\nu_\beta\)-a.s. unique, since \(\nu_\beta\le\Lambda\mu_0\) and uniqueness holds \(\mu_0\)-a.s. (v2.5).
\end{itemize}

\textbf{Step 9 (multiplicity) {[}C \ensuremath{\ell}4796--4812; P for the count; ref. V6, V2 G12{]}.}

\begin{itemize}
\tightlist
\item
  Define
  \[B_\beta=\{\mathrm{len}_{D'}(P'\cap B_{4r}(z))\ge\kappa w_\beta\}\cap\{|\gamma(Q\log r+h_{8r}(z))+i\log\lambda-\log M|\le L\}\cap\{\mathrm{len}_{D'}(P')\le\ell'_{\max}\}.\]
\item
  Every output from \(A_\beta\) lies in \(B_\beta\): the unchanged shell forces the crossing cost, \(h_{8r}(z)\) is unchanged, and \(D'\le e^{\xi H_{\max}}D\).
\item
  Deterministically, \(\sum_\beta w_\beta\mathbf 1_{B_\beta}\le\kappa^{-1}K_{\rm ov}(2+\lceil2L/\log\lambda\rceil)n_{\rm rec}C_{\rm rad}\ell'_{\max}N=:KN\). Here \(2+\lceil2L/\log\lambda\rceil\) bounds the aligned labels per ball (\ensuremath{\ell}4806), and \(C_{\rm rad}N\) bounds the number of radii of the fixed geometric sequence in \([e^{-BN},e^{-aN}]\) (\ensuremath{\ell}4807: "O(N) radii") (v2.5, O-75).
\end{itemize}

\textbf{Step 10 (conclusion) {[}C \ensuremath{\ell}4084--4103; P; ref. V6{]}.} Lemma 8.17 gives \(\mu_0(H_N)\ge\alpha_0/(\Lambda K)>0\) for \(N\ge N_2\). But \(\mu_0(H_N)\to0\) by bounded convergence, since \(\varepsilon_N\downarrow0\) and \(R\) is one fixed random variable. This is a contradiction. \ensuremath{\blacksquare}

\emph{No regress} (R1 Rem. 6.1). Prop. 8.15 is the only extraction, and it is applied once, to \(\mathbf K\). No tangent of \(\mathbf K^\infty\) is formed.

\hypertarget{rn-order-of-constants-merged-conflict-k5}{%
\subsubsection{1.10 Order of constants (merged; conflict K5)}\label{rn-order-of-constants-merged-conflict-k5}}

\textbf{{[}P, bookkeeping; merges R1 Rem. 6.2, V6 C-1, R1b \S{}5 item 8, V10a F5, F11, V2 G9(iii) and G11.{]}} The constants of Prop. 1.19 are chosen in the following order. Each depends only on earlier ones.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(\delta_0\), the anchors, \(U\) and \(R\) (Step 0, from \(\mathbf K\)).

  \begin{itemize}
  \tightlist
  \item
    Then \(U_2\) (Step 7) and the data of Step 6: \((s_1,s_2,\ell_{\min},\ell_{\max})\) and \(\ell_{\rm mid}\); \(t_1,t_2\) are Step 0 data (v2.5, O-60, O-73, O-74). They depend only on Step 0 data: \(U\), \(R\), \(t_1\), \(t_2\) and the law \(\mu_0\) on Sat (V11 F-T2; v2.7, O-81).
  \end{itemize}
\item
  The data of Prop. 1.17 for \(\mathbf K^\infty\):

  \begin{itemize}
  \tightlist
  \item
    the reference pair \((V_0,U_0,K_0)=(B_4,B_3,\bar B_2)\), the shell geometry and \(\alpha=1/4\);
  \item
    then \(\varepsilon_*^{\rm AT}\);
  \item
    then \((a_0,A_0,A_3)\) and \(b_1^\infty=\varepsilon_*^{\rm AT}/2\).
  \end{itemize}
\item
  \(c_1^\infty=C-\delta_0/2\), then \(a'=a_0\), then \(N_1\) and \(I^\infty_N\).
\item
  \(\varepsilon\) with \(4C\varepsilon<\delta_0a'/2\).
\item
  The disk \(V_{\rm cov}\) of Step 5 (it contains a fixed neighbourhood of \(\overline U\), so it does not depend on item 7; V11 F-T2), and the constants of Lemma 1.11 for \(\tilde{\mathbf K}^\infty\) with \(\alpha=3/4\): \((a,B,b_{\rm cov},c_{\rm mesh},L,C_2,\varepsilon_*)\) (\(J\), listed here up to v2.3, is a catalogue constant of item 7; v2.4, O-53). They depend on \((V_{\rm cov},\bar U,A,A',S,G_*)\) and the order-weight law. In the order-free case that law is fixed (\(\min_ow_o\equiv1\)); for a nontrivial order it may depend on the catalogue of item 7, which is not resolved here (Step 5, {[}X{]}; v2.5, O-71). The geometric constant \(T\) of the source is fixed before \(B\) (V10a F11). These constants do not depend on the kernel or on the test events, so they may be fixed before \(\tilde{\mathbf K}^\infty\) is defined (V23-6). Then \(C_{\rm rad}\) of Step 9, which depends only on \(a\), \(B\) and the radius sequence (v2.5, O-75).
\item
  \(\theta\le\varepsilon_*\).
\item
  The catalogue of Prop. 8.26, in V2 G11\textquotesingle s internal order: mesh, bins, caps, \(A_1\), \(\beta^*\), \(J\), outer-shell constant \(a_{\rm out}\), then \(M\) with \(A_1+4\varepsilon<a_{\rm out}M^p\), then the outer-cap gridding (after \(M\); V2 G9(iii)), then \(\mathcal B\), the heights and widths, and \(\Lambda\). The constants of the shell traversal tests are part of the catalogue and are fixed here, before the test events: the lower reference cost \(\kappa w\) (\ensuremath{\ell}4702--4703, \ensuremath{\ell}4796--4797), the overlap multiplicity \(K_{\rm ov}\) (\ensuremath{\ell}4703) and the boundary-connection bound \(K_{\rm bd}\) of Step 6 (\ensuremath{\ell}4694, \ensuremath{\ell}4712--4713) (v2.4, O-52).
\item
  \(n_{\rm rec}\). (\(K_{\rm bd}\), \(\kappa\) and \(K_{\rm ov}\) moved to item 7 in v2.4, O-52.)

  \begin{itemize}
  \tightlist
  \item
    Then \(H_{\max}\), the uniform amplitude bound of the shifts of item 7, and \(\ell'_{\max}=e^{\xi H_{\max}}\ell_{\max}\) (Step 9).
  \item
    The deterministic sequence \(\varepsilon_N\downarrow0\) of Step 6. \(\mathrm{Err}_N\) quantifies over the candidate modifications, so \(\varepsilon_N\) comes after items 5 and 7 (V11 F-T2).
  \end{itemize}
\item
  \(\alpha_0\) and \(K\).
\item
  \(N\to\infty\).
\end{enumerate}

There is no circularity: \(U\) and \(V_{\rm cov}\) are fixed before \(\theta\) (V10a \S{}3.4).

\hypertarget{rn-axioms-used-by-each-result-edits-to-the-cited-section-8-lemmas}{%
\subsubsection{1.11 Axioms used by each result; edits to the cited Section 8 lemmas}\label{rn-axioms-used-by-each-result-edits-to-the-cited-section-8-lemmas}}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Result (lines)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Applied to
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Axioms and inputs used
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Status
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Lemma 8.4, second paragraph (\ensuremath{\ell}3431--3440) & \(\mathbf K\), \(\mathbf K_i\), \(\mathbf K^\infty\), outputs & A4(a),(d); (R1) & C (re-used in Step 1 with \(u\) for \(C\): P) \\
Cor. 8.6(2) \ensuremath{\to} Lemma 1.12 & inside Prop. 1.17 & A4(c) only; (F1) & P, ref. V8 \\
Cor. 8.6(1) & not in this chain; tree \(C<\infty\) (\S{}2.9), before \(C<\infty\) is known (Prop. 2.20, "Use before \(C<\infty\)"; V19-1) & A4(d) \textbf{unconditionally} (Prop. 2.17; Prop. 2.17\_bp), and boundary connections between all pairs of points of the outer circle (T(m,M)(i), \ensuremath{\ell}10256--10258). A test giving only one cheap circuit would not suffice in the disk version of Lemma 8.5 (V19-2) & C; re-derived by V19, no error \\
Lemma 8.7 \ensuremath{\to} Lemma 1.12(c) & all & A4(b) & P, ref. V8 \\
Lemma 8.8 (\ensuremath{\ell}3560--3601) & \(\mathbf K\), \(\tilde{\mathbf K}^\infty\) & A1(a),(b), A2, Lemma 1.2; the coupling needs every kernel input inside the conditioned region and the Markov property of both fields (V10a F13) & C, re-derived by V10a \\
Lemma 8.9 and (8.7) (\ensuremath{\ell}3602--3629) & inside Lemma 1.11 & A1(a) with input in \(S\); A0 & C. Edit G-8.9a: restrict its last clause to events measurable with respect to (fields on \(S\), observation); harmless by \ensuremath{\ell}3557 \\
Lemmas 8.10, 8.11 (\ensuremath{\ell}3631--3717) & inside Lemma 1.11, Prop. 8.26 & GFF only & C, re-derived and numerically checked by V10a. Edit V10a F12: apply Lemma 8.10 with a compact set larger than \(K\), containing the finest-mesh points used at \ensuremath{\ell}3747 \\
Lemma 8.12 \ensuremath{\to} Lemma 1.11 & \(\mathbf K\); \(\mathbf K^\infty\); \(\tilde{\mathbf K}^\infty\) & (H1)--(H6): A1(a),(b), A2, A3(a), A3(b) only on the candidate charts, Lemma 1.2, Lemma 1.16 & C, re-derived by V10a (V10a table rows) \\
Lemma 8.13 \ensuremath{\to} Remark 1.6(c), Lemmas 1.14--1.15 & \(\mathbf K\), \(\mathbf K^\infty\), outputs & A1(a), A3(a), A4(a),(b),(c),(d) (A4(b) through Lemma 1.12(c), for Lemma 1.14(c); v2.9, O-118), \(C<\infty\); A3(b) only for laws on different domains (conflict K6) & P for the continuum parts (ref. V8); the indexed-scale identity is now P by Weyl scaling (Remark 1.6(c), V23-5); up to version 2.2 it was C \ensuremath{\ell}3877--3883 \\
Prop. 8.14 \ensuremath{\to} Prop. 1.17 & (i),(ii): \(\mathbf K\); (ii): \(\mathbf K^\infty\) & see \S{}1.7 & P given C, ref. V8 \\
Prop. 8.15 (\ensuremath{\ell}3967--4033) & \(\mathbf K\) only & Lemma 1.18; A4(a),(d); A1, A3(a); (R1), (R3), (R5); the Lipschitz endpoint correction of Lemma 1.16(b) step 2 and the readouts of Lemma 1.18(b) on a compact \(K'\subset W\) slightly larger than the band (Prop. 1.19 Step 0; V19-6) & C (ref. V6 for the hypothesis check); re-derived by V19, no error \\
Lemma 8.16 (\ensuremath{\ell}4062--4081) & outputs & A1(a), A2, A0; bounded patch (G7) & C, re-derived by V2 \\
Lemma 8.17 (\ensuremath{\ell}4084--4103) & \(\mu_0\) & none & C, re-derived by V2 \\
Lemma 8.19 (\ensuremath{\ell}4125--4234) & deterministic & upper constant \(C\); A4(d); (R1), (R2) at the point of use (v2.5, O-76) & C, no error (V2 G8); re-derived by V19, no error \\
Lemma 8.20 (\ensuremath{\ell}4239--4431) & deterministic & (R4) & C, no error (V2 G9); re-derived by V19, no error. Edits (i), (iii), (iv) below; (ii) withdrawn in v2.9 (O-117) \\
Lemma 8.22, Rem. 8.23 (\ensuremath{\ell}4441--4521) & old sample, outputs & A4(a) (reversal), A4(c) (G5), A4(d), upper comparison \(C\) (v2.4, O-55); (R1)--(R3) at the point of use (v2.5, O-76) & C + P (Step 8) \\
Lemma 8.24, Rem. 8.25 (\ensuremath{\ell}4522--4563) & route from (R6) to A1(c) & (R6) & C; only for a nontrivial order \\
Prop. 8.26 (\ensuremath{\ell}4564--4678) & \(\mathbf K^\infty\) & A1(a), A2, Prop. 1.17(ii) with (R1), (R4) (hypothesis (ii)), A3(b), (8.4), Lemma 8.11, Lemma 1.16(e) (measurability of \(E_i\); v2.9, O-118); A1(b),(c) for orders. The singleton case also uses the imaginary-field half: the Markov property of \(\hat h\), reduction mod \(2\pi\chi\), Lemma 8.11 for \(\hat h\), and Lemma 1.2. The Dirichlet transfer (\ensuremath{\ell}4614--4618) uses \textbf{mutual} absolute continuity (\ensuremath{\mathfrak{G}}, plus a Cameron--Martin constant for the imaginary phase) (V19-5) & C; order of constants checked by V2 G11; singleton case re-derived by V19, no error; \textbf{order-dependent case not checked {[}X{]}} \\
Prop. 8.28 \ensuremath{\to} Prop. 1.19 & -- & -- & P given C; for a nontrivial order, also the order-dependent case of Prop. 8.26 {[}X{]}, the catalogue-uniform order weights of Step 5 {[}X{]} (v2.5, O-71) and (R6) (v2.4, O-54) \\
\end{longtable}

\textbf{Edits to Lemma 8.20} (V2 G9; R1 X7; V19-4) \textbf{{[}P, ref. V2; edit (iv) and the sharpened form of (i): V19{]}}:

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \tightlist
  \item
    the supports of \(\chi_j\) lie inside \(T_j^0\) (hence inside \(T_j^2\)), not merely "inside \(S^0\)" (\ensuremath{\ell}4386). This follows from "\(\rho\) smaller than all the fixed geometric margins" with \(C_j\subset T_j^0\), and it is what "\(f\ge b\) on \(N^2\setminus(T_0^2\cup T_1^2)\)" needs (sharpened by V19-4);
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    \emph{withdrawn in v2.9 (O-117).} Up to version 2.8 this item replaced the closed polygonal cores of hypothesis (iv) by open ones, "so the internal metric is finite without the face-access statement". That gives only pointwise finiteness, whereas (iv) needs one bound \(K_*w\) for every point of the core, which fixes the core depth \(J\) of Lemma 8.20 (not the trial count \(J\) of Step 4) with \(e^{-\xi J}K_*w<e/3\) (\ensuremath{\ell}4381--4382). The source\textquotesingle s closed cores are kept: the uniform bound comes from the internal box and face-access bounds of (R4) on a finite rectangular cover (\ensuremath{\ell}4353--4358), and \(\chi_j=1\) on \(C_j\) (\ensuremath{\ell}4385), so \(f=-J\) along these connections;
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    the outer caps, of \(D\)-diameter \(\le e=\varepsilon M^{-p}w\), are chosen after \(M\);
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{3}
  \tightlist
  \item
    \(N^2\Subset\Omega\), not only \(N^2\subset\Omega\) (\ensuremath{\ell}4316--4318). Lemma 8.19(iii) requires \(N\Subset\Omega\) for the closure extension at the terminal contacts, and the strict margins allow it (V19-4).
  \end{enumerate}
\end{itemize}

\textbf{Notation edits} (V2 C1, V6 C-6, V10a F9, V11 F-T2, V19-3), applied throughout: \(b_{\rm cov}\), \(w^\infty\), \(2^{C_2N}\), \(A_3\), \(V_{\rm cov}\), \(a_{\rm out}\) and \(A_1\) (the source\textquotesingle s \(A'\) at \ensuremath{\ell}4602, \ensuremath{\ell}4646), as listed in the Conventions. The source\textquotesingle s \(K\) (disk, kernel, multiplicity) and \(J\) (core depth, trial count) keep their local meanings; this note writes \(K_{\rm ov}\) for the overlap multiplicity and \(J\) only for the trial count.

\hypertarget{rn-model-checklist}{%
\subsubsection{1.12 Model checklist}\label{rn-model-checklist}}

To apply Theorem 1.10 to a model, verify the following items (R1 \S{}7, with M5 deleted by R1b \S{}5 item 3, and M0 extended by V10b F-15).

\begin{itemize}
\tightlist
\item
  \textbf{M0 (interface).} Build \(\mathbf K\) in whole-plane coordinates from each subsequential limit. Show that on ordinary buffered charts the model\textquotesingle s joint law is \(P^{\mathbf K}_G\) for a law \(G\) locally in \ensuremath{\mathfrak{G}}. Bridge separately to singular points: a cone law is \textbf{not} in \ensuremath{\mathfrak{G}} near its marked point, since \(\gamma\log|z|\) has infinite Dirichlet energy there.
\item
  \textbf{M1.} A1 (no real buffer, by Remark 1.6(b); arbitrarily small imaginary buffer; finite feasible orders or a singleton order).
\item
  \textbf{M2.} A2.
\item
  \textbf{M3.} A3: the affine rule, and the same kernels under a change of field law.
\item
  \textbf{M4.} A4(a)--(d), with A4(c) in the form of Remark 1.7 or Lemma 1.9.
\item
  \textbf{M6.} A6.
\end{itemize}

A5 is not on the list. It follows from M1--M4 and M6 by Lemma 1.18.

\hypertarget{rn-range-of-gamma}{%
\subsubsection{\texorpdfstring{1.13 Range of \(\gamma\)}{1.13 Range of \textbackslash gamma}}\label{rn-range-of-gamma}}

\textbf{{[}P by inspection, ref. V6, V10a; C for (R1)--(R5) at every \(\gamma\){]}.} In Section 8, \(\sqrt2\) appears only at \ensuremath{\ell}3279--3280, \ensuremath{\ell}3288--3291 and \ensuremath{\ell}4813--4814. The proofs use:

\begin{itemize}
\tightlist
\item
  \(Q>2\) (\ensuremath{\ell}3741, \ensuremath{\ell}3743; exponent range of (R4));
\item
  \(\chi>0\);
\item
  \(\xi>0\).
\end{itemize}

\(Q>\gamma\) is used only in Lemma 8.1, which is not in the chain of Theorem 1.10. Lemma 8.1 is on the tree path, through Lemma 2.21 (the M0 bridge) and the lower bound of Prop. 3.3; this is harmless, since \(Q-\gamma=\chi>0\) for every \(\gamma\in(0,2)\) (V11 F-T4). Lemmas 8.8, 8.10 and 8.11 do not involve \(\gamma\); Lemma 8.13 involves it only through \(\xi\), \(p\) and \(c_v\), none of which needs \(\gamma\ge\sqrt2\) (v2.5). Theorem 1.10 is therefore stated for \(\gamma\in(0,2)\).

The \(\kappa'\)-range of {[}24{]} matters only through (R6), for a nontrivial order. It covers every \(\kappa'>4\), hence every \(\gamma\in(0,2)\): \textbf{C (range checked, V12)}. The constant \(B\) of Lemma 1.11 blows up as \(\gamma\to2\): the source\textquotesingle s proof chooses it with \(\gamma(Q-2-\epsilon)B>3d\), where \(0<\epsilon<Q-2\) and \(d=\log\lambda\) ((8.12), \ensuremath{\ell}3741--3743; \ensuremath{\ell}3522), so it is at least of order \((Q-2)^{-1}\) (V10a C6; v2.6, O-77). This is harmless at each fixed \(\gamma\): no step needs a bound uniform as \(\gamma\to2\). Here \(Q-2=(2-\gamma)^2/(2\gamma)>0\) on \((0,2)\); at \(\gamma=\sqrt{4/3}\) it is \(\approx0.309\), larger than at \(\sqrt2\) (\(\approx0.121\)). No step of Lemma 1.18 or Prop. 1.19 uses \(\gamma\ge\sqrt2\) (V23-9).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{rn-the-spanning-tree-model-satisfies-a0a4-and-a6}{%
\subsection{2. The spanning-tree model satisfies A0--A4 and A6}\label{rn-the-spanning-tree-model-satisfies-a0a4-and-a6}}

This section fixes \(\gamma=\sqrt2\), so \(Q=3/\sqrt2\) and \(\gamma Q=3\). The exponents \(k\) and \(s\) are those of (14.5): \(ks>8\) (\ensuremath{\ell}8380), and \(s<p\). The source\textquotesingle s own verification is Lemma 16.2 (\ensuremath{\ell}10144), which V1 found to be "in substance a list of pointers". Here it is replaced by \S{}\S{}2.1--2.10, which integrate R4 v2 (with the V9 corrections) and V10b.

\hypertarget{rn-microscopic-randomness-and-the-data-space}{%
\subsubsection{2.1 Microscopic randomness and the data space}\label{rn-microscopic-randomness-and-the-data-space}}

\textbf{Definition 2.1 (R4 v2 \S{}\S{}1.1--1.2, with V7-4, V7-8, V7-13, V7-15) {[}P, ref. V7, V9{]}.}

\emph{Microscopic randomness.} \(\omega=(W_1,W_2,\mathbf a,\Theta,\mathcal P,U)\) has independent components:

\begin{itemize}
\tightlist
\item
  two-sided Brownian motions \(W_1,W_2\);
\item
  fair coordinate choices \(\mathbf a\), which together with \(W\) produce the bilateral axial walk \(Z^{\rm disc}\) (\ensuremath{\ell}9997--10004);
\item
  a rate-one Poisson clock \(\Theta\), with counting function \(J\);
\item
  a Poisson process \(\mathcal P\) on \(\mathbb R\times(0,\infty)\) (the cuts);
\item
  a uniform variable \(U\).
\end{itemize}

The contour is \(B(t)=(W_1(t/2),W_2(t/2))\), and the background is \(C:=G(B,U)\) with \(G(b,U)\sim Q(b,\cdot)\), by the randomization lemma {[}C-ext: Kallenberg, FMP, 2nd ed. (2002), Lemma 3.22; Lemma 4.22 in the 3rd ed. (2021); GN \S{}2.1 row 4{]}. So \emph{every coordinate of the data is a function of \(\omega\)} (V7-4).

\emph{Scale-\(j\) data.}

\begin{itemize}
\tightlist
\item
  Contour: \(\hat Z_j(t)=2^{-j/2}Z^{\rm disc}(J(2^jt))\), a c\`{a}dl\`{a}g path (V7-8).
\item
  Background: \(B_j=S_{2^j}B\), \(C_j=T_{2^j}C\).
\item
  Cuts: \(\Pi^j_q\) for \textbf{all} \(q\in\mathbb Z\) (V7-3).
\item
  Clock measure: \(\varrho_j\).
\item
  All time labels are clock times (F10b).
\end{itemize}

\emph{Data space \ensuremath{\mathfrak{E}}.} A Polish product of the following coordinates:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Coordinate
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Content
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
(E1) & contours in \(C\) and \(D(\mathbb R,\mathbb R^2)\) \\
(E2) & the background orbit \((T_{2^m}C)_{m\in\mathbb Z}\), containing \(\eta\) and the internal-metric readouts {[}C \ensuremath{\ell}9960--9990{]} \\
(E3) & cuts \((\Pi_q)_{q\in\mathbb Z}\) \\
(E4) & raw time-labelled marked arrays \(H_{J,m}\) (Hausdorff) \\
(E5) & chart outputs for templates with levels \(q\in\mathbb Z\) and band endpoints in \(\mathbb Q\cdot2^{\mathbb Z/2}\) (V7-1) \\
(E6) & endpoint variables \(X_I\) and \(X^{\rm cl}_I\), and diameters \(\Delta_I\), for every dyadic \(I\) (V7-13; \(\Delta_I\) added in v2.10, O-131: the modulus of Prop. 2.13(2) uses it; tight by (14.6)) \\
(E7) & reference laws, closed under \(\rho_r\mapsto(\psi_{i,a})_\#\rho_{r^{(i)}}\) (V7-2; deterministic, so V7-15 drops \(\zeta\)) \\
(E8) & the clock measure \(\varrho\) \\
\end{longtable}

\(\mu^B_j\) is the law of the scale-\(j\) data with cost unit \(B\). The transport \(\Phi_{v,a}\) changes the time unit by \(v\) and multiplies costs by \(a\).

\textbf{Lemma 2.2 (contour coupling; corrects (15.17), V3 F12) {[}P given C: a Skorokhod-embedding invariance principle, M\"{o}rters--Peres 2010, Lemma 5.24 with Thm 5.15 and Ex. 5.16 (authors\textquotesingle{} PDF numbering), extended as in GN \S{}2.3 (P-sk); ref. V7{]}.} (15.17) at \ensuremath{\ell}10008 is missing a factor \(N^{-1/2}\) on \(B(Nt)\). With it inserted, \(\sup_{|t|\le T}|\hat Z_j(t)-B_j(t)|\to0\) in probability, and \(\varrho_j\to\mathrm{Leb}\) vaguely a.s.

\textbf{Lemma 2.3 (finite-resolution structure and transport; R4 Lemmas 1.2, 1.3 for all \(i\in\mathbb Z\)) {[}P except C as marked in R4; ref. V7, V9{]}.} At each finite scale the data satisfy the exact window, chart and cut-layer identities of R4 Lemma 1.2. The transport \(\Phi_{2^{-i},a}\) maps scale-\(j\) data to scale-\((j-i)\) data for every \(i\in\mathbb Z\), including the actions on (E5) and (E7) (V7-1, V7-2, V7-3).

\textbf{Proposition 2.4 (integer units; R4 Def. 1.4, Prop. 1.5, V7-6) {[}P given C as marked; ref. V9, with V9-4{]}.} For \(N\in\mathbb N\), define unit-\(N\) data \(\mu^B_{(N)}\) as the scale-\(j\) data with \(2^j\) replaced by \(N\), and put \(j(N)=\lfloor\log_2N\rfloor\). Let \(\mathfrak{FG}^{\mathbb N}(K,s')\) be the set of weak limits of \(\mu^{B_n}_{(N_n)}\) along sequences satisfying (14.5) at \(j(N_n)\). Then the following hold verbatim for these laws:

\begin{itemize}
\tightlist
\item
  Lemma 2.7 below, with \(C_T\to C_{2T}\);
\item
  Lemma 2.2, and Lemma 1.2(a),(b) of R4;
\item
  Lemmas 2.4(1),(3), 2.5 and 4.3 of R4, and Lemma 2.10 below;
\item
  Theorems 2.5 and 2.6 below.
\end{itemize}

Dyadic-only results (R4 Lemmas 1.2(c), 1.3, 2.4(2), 2.6, 2.6A, Thm 2.3) are not claimed in integer units, and they are not used there.

\emph{V9-4 constants.}

\begin{itemize}
\tightlist
\item
  (14.6) in unit \(N\) carries an extra factor \(2^{s}\).
\item
  The dyadic modulus \(\Omega_{j,2T}(2\delta)\) requires \(2\delta\le1\).
\item
  Near \(\pm T\), use the window \(T+1\).
\end{itemize}

These change constants only.

\hypertarget{rn-the-coupling-and-lemma-15.2}{%
\subsubsection{2.2 The coupling and Lemma 15.2}\label{rn-the-coupling-and-lemma-15.2}}

\textbf{Theorem 2.5 (coupling; R4 Thm 3.1; repairs V3 F5 and F10b, V10b F-1) {[}P given C: (15.20); Billingsley 1999 (2nd ed.) Thm 6.7 and Kallenberg FMP 2nd ed. (2002) Thms 4.30, 6.10, numbers confirmed (GN \S{}2.1, V21); ref. V7 (modulo V7-4, fixed), V9{]}.} Let \(\mu^{B_l}_{j_l}\to\mu\) be a \textbf{discrete} generating sequence (in dyadic or integer units). Then there are \(D_l\sim\mu^{B_l}_{j_l}\) and \(D_\infty\sim\mu\) on one space with the following properties.

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \tightlist
  \item
    \(D_l\to D_\infty\) a.s.
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    \(D_l=F_{j_l,B_l}(\omega_l)\) for some \(\omega_l\overset d=\omega\). So every finite-stage identity holds exactly, including those for the background orbit.
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    In the limit: \(\hat Z_\infty=B_\infty\), \(\varrho_\infty=\mathrm{Leb}\), the contour of \(C_\infty\) is \(B_\infty\), \((B_\infty,C_\infty,H_\infty)\) is independent of the Poisson cuts \(\Pi_\infty\), and (15.20) holds.
  \end{enumerate}
\end{itemize}

Different stages are not coupled through the same \(\omega\). For a sequence of \emph{continuum} laws only (i) is available, and what passes along it is Lemma 2.10.

On this space, Lemma 15.3 {[}C{]} gives \(X_{I,l}-X^{\rm cl}_{I,l}\to0\), so the index-time and clock-time endpoint variables have the same limit (F10b; V7-13).

\textbf{Theorem 2.6 (Lemma 15.2 restated; R4 Thm 3.8 with Def. 3.2, Lemmas 3.3, 3.5--3.7; repairs V3 F5\ensuremath{{}^{\prime}}, F8, F9; V7-1, V7-7, V7-9, V7-16) {[}P given BF (DMS fibre facts, C) and C as marked in R4; ref. V7; seam coincidence checked numerically (\S{}0.2){]}.} On the space of Theorem 2.5, almost surely, simultaneously for all compact \(K\in\mathcal K(U)\), rational \(r>0\) and levels \(q\in\mathbb Z\), the following hold.

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \tightlist
  \item
    \emph{Capture.}
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    \emph{Realization.}
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    \emph{Reconstruction.} The local projected record on \(U\) is the image under the first-hit selection map \(\Psi_U\) of the chart outputs of admissible templates.
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{3}
  \tightlist
  \item
    \emph{Interior clause.}
  \end{enumerate}
\end{itemize}

The precise statements are in R4 \S{}3.4.

\emph{Ingredients.}

\begin{itemize}
\tightlist
\item
  \textbf{Seam coincidence} (Lemma 3.3), with base points excluded (BF1\ensuremath{{}^{\prime}}; V7-9).
\item
  \textbf{Admissible charts} (Def. 3.4, including the label-free and window-free event \(A^{\rm lf}\); V7-7).
\item
  \textbf{Validity} (Lemma 3.5) and \textbf{existence} (Lemma 3.6) of admissible templates.
\item
  \textbf{Measurability} (Lemma 3.7(i)): an infimum over rationals plus endpoints (V7-16).
\item
  \textbf{Locality} (Lemma 3.7(ii)) for \(A^{\rm lf}\): \textbf{P modulo the local-readability citations} {[}24, L. 2.4{]}, {[}3, Def. 2.11, Prop. 3.3{]}, {[}18, (4.3){]} (\ensuremath{\ell}9047--9062). These are \textbf{C, checked against arXiv versions (V12)}; two routine adaptations (labelled frontier arcs; transfer of {[}3{]} to whole-plane flow lines), P-sk up to version 2.2, are now \textbf{P given C} (CS Theorems 1.0, 2.0; ref. V21; \S{}4.1). {[}8, L. 3.7{]}, listed here up to version 2.7, is no longer needed (CS \S{}1.2; v2.8, O-115).
\end{itemize}

\hypertarget{rn-the-first-generation-class-and-route-a}{%
\subsubsection{2.3 The first-generation class and Route A}\label{rn-the-first-generation-class-and-route-a}}

\textbf{Lemma 2.7 (R4 Lemma 0.1: Lemmas 14.2--14.3 for a general exponent) {[}P, ref. V7{]}.} For \(s'>1/k\), (14.6)--(14.7) hold with \(q=s'-1/k\). Lemma 14.3 holds when \(ks'>1\), with the tail bound (0.1) of R4. Since \(ks>8\), every first-generation statement of Section 15 holds verbatim for the exponents \(s/2\) and \(s/4\) {[}C for the Section 15 statements themselves{]}.

\textbf{Definition 2.8 (R4 Defs 2.1, 2.2; V7-10).}

\begin{itemize}
\tightlist
\item
  \(q_l(\mu)=\|X_{[0,2^{-l}]}\|_{L^k(\mu)}\) for \(l\in\mathbb Z\).
\item
  \(\mathfrak{FG}(K,s')\) is the set of weak limits of \(\mu^{B_n}_{j_n}\) with \(j_n\to\infty\) and \(A_{j_n-r}/B_n\le K2^{-s'r}\) for \(0\le r\le j_n\).
\item
  \(\mathfrak{FG}:=\bigcup_K\mathfrak{FG}(K,s/2)\).
\item
  For \(\mu\in\mathfrak{FG}(K,s')\), the bound at \(r=j_n\) gives \(B_n\ge A_0K^{-1}2^{s'j_n}\to\infty\) (\(A_0>0\)). So Section 15\textquotesingle s standing hypothesis \(B_n\to\infty\) holds along every generating sequence, including diagonal ones, as R4 Prop. 1.5(a) already says for integer units (V20 F3.2).
\end{itemize}

\textbf{Theorem 2.9 (Route A; R4 Thm 2.3; replaces Lemma 15.7, V3 F13) {[}P given C for the Section 15 first-generation statements; ref. V7, V9; V20 \S{}3: the replacement of Lemma 15.7 is complete, checked use by use{]}.} Let \(\mu\in\mathfrak{FG}(K,s)\) satisfy (16.4): \(q_l(\mu)\le K'2^{-lp}\) for \(l\ge0\). Let \(\nu_k=(\Phi_{2^{-i_k},2^{i_kp}})_\#\mu\) with \(i_k\to\infty\). Then:

\begin{itemize}
\tightlist
\item
  \((\nu_k)\) has subsequential limits;
\item
  every limit lies in \(\mathfrak{FG}(2K',s/2)\), with the fixed cone law as its background marginal;
\item
  every first-generation statement of Section 15 (Prop. 15.1, Thm 2.6, Lemma 15.4, Props 15.5, 15.9) applies to the limits and to iterated tangents, with the same constant \(2K'\).
\end{itemize}

\emph{Ingredients} {[}P, ref. V7, V9{]}:

\begin{itemize}
\tightlist
\item
  moments and uniform integrability (R4 Lemma 2.4);
\item
  compactness and diagonal closure of \(\mathfrak{FG}(K,s')\) (R4 Lemma 2.5);
\item
  absorption (R4 Lemma 2.6): \(q_l\le K'2^{-\sigma l}\) for \(l\ge0\) puts the limit in \(\mathfrak{FG}(2K',s'')\);
\item
  two-directional transports (R4 Lemma 2.6A; V7-3). The forward constant is valid but not sharp: \(aK2^{|i|}\) suffices since \(s'<1\) (V9-9). This was confirmed on 20,000 random sequences.
\end{itemize}

\emph{Consequences} (R4 Cor. 2.7, Lemma 2.8) {[}P given C; ref. V9{]}.

\begin{itemize}
\tightlist
\item
  The tree tangents satisfy A1(a), A2 (Prop. 15.5 with Thm 2.6(iii)), A3 (Prop. 15.9), and A4(a),(b),(d) (Prop. 15.1).
\item
  \textbf{A4(c)} for them is now proved by Prop. 2.17 below. R4\textquotesingle s "X" is superseded (conflict K8).
\item
  Records converge in the Fell topology, with a.s. PK convergence along a subsequence (Lemma 2.8 of R4: truncation \(p_T\), which is uniform because the background marginal is fixed).
\item
  Upper comparisons pass to the limit (Lemma 2.10(4b)).
\end{itemize}

\emph{Route B} (R4 \S{}2.5: the class \(\mathfrak M\), Lemma 2.10, Props 2.11--2.13) is \textbf{P / P-sk} and is not used. The certificate calculus for laws in \(\mathfrak M\setminus\bigcup\mathfrak{FG}\) is \textbf{{[}X{]} (unused)}.

\textbf{Scope of Route A after R1b} (V10b \S{}7.6; conflict K7). For Theorem 1.10, tangents come from Lemma 1.18, once A6 is known. Route A is load-bearing in two places only:

\begin{itemize}
\tightlist
\item
  inside the proof of \(C<\infty\) (Prop. 2.20), where Lemma 1.18 would be circular (V10b F-18);
\item
  in Section 17 (\S{}3.1).
\end{itemize}

The varying-law closure clause of Lemma 16.2 (\ensuremath{\ell}10146--10149, 10189--10199) and the sentence at \ensuremath{\ell}10394--10395 are superseded for the rigidity step.

\hypertarget{rn-statements-along-sequences-of-continuum-laws}{%
\subsubsection{2.4 Statements along sequences of continuum laws}\label{rn-statements-along-sequences-of-continuum-laws}}

\textbf{Lemma 2.10 (R4 Lemma 2.14, with V9-2 and V9-3; replaces Lemma 15.6 along continuum sequences, V10b F-8 to F-10) {[}P given C: Prop. 15.1(2)--(4) for single laws in \ensuremath{\mathfrak{F}}\ensuremath{\mathfrak{G}} read for time-labelled endpoints, and Theorem 2.5 for each law\textquotesingle s own generating sequence; ref. V9, "checked first"; ref. V11 (F-S4){]}.} Let \(\mu_n,\mu\in\mathfrak{FG}(K,s')\) with \(\mu_n\to\mu\), and let \(D_n\to D\) a.s. be a Skorokhod representation on \ensuremath{\mathfrak{E}}.

\textbf{(0) Window consistency and monotonicity (V9-2).} For a single law, a.s., for rational windows \(J\subset J'\):

\begin{itemize}
\tightlist
\item
  \emph{restriction:} each \(z\in H_{J',m}\) with trace \(T(z)\subset\mathrm{int}J\) lies in \(H_{J,m}\);
\item
  \emph{monotonicity:} \(H_{J,m}\subset H_{J',m}\). Proof: \(H^l_J\subset H^l_{J'}\) at every finite stage; pass to Hausdorff limits.
\end{itemize}

On \(\{\eta^{-1}(L)\subset(-T,T)\}\), every certificate with range in \(L\) therefore lies in \(H_{[-T,T],m}\).

\textbf{(1) Uniform joining.} For \(K\subset U\), \(r\) with \(K^{2r}\subset U\), and \(\varepsilon>0\), there are \(\rho>0\) and \(n_0\) with the following property. For \(n\ge n_0\), outside an event \(\mathcal E_n\) with \(P(\mathcal E_n)\le\varepsilon\), every pair \(\eta_n(t),\eta_n(t')\in K\) at distance \(\le\rho\) is joined in \(D_n\) by a certificate with range in \(K^r\) and cost \(\le\varepsilon\). The certificate has time endpoints \(t,t'\), by Lemma 2.11 below (V9-3).

\textbf{(2) Upper bounds pass to the sequence.} If with probability \(\ge1-\theta\) every pair in \(E\) is joined in \(D\) inside \(L\) at cost \(\le c\), then for \(n\ge n_1\), with probability \(\ge1-\theta-\varepsilon\), every pair is joined in \(D_n\) inside \(L^r\) at cost \(\le c+\varepsilon\).

\textbf{(3) Violations pass to the limit.} If infinitely often, with probability \(\ge\theta\), \(D_n\) has an \(m\)-marked certificate with marks in closed sets \(A_i\), range in \(L\) and cost \(\le\kappa_n\to\kappa\), then with probability \(\ge\theta\) \(D\) has one with cost \(\le\kappa\).

\textbf{(4) Comparisons pass to the limit.}

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \tightlist
  \item
    Lower bounds \(c_n\to c\) pass to the limit.
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    Upper comparisons \(u_n\to u\) pass, in R1\textquotesingle s sense.
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    Rigidity with constants \(C_n\to C\) passes.
  \end{enumerate}
\end{itemize}

The same holds in \(\mathfrak{FG}^{\mathbb N}(K,s')\).

\emph{Rigidity on rational \(W\)} (V9-7). Rigidity is required on rational \(W\). By exhaustion and the monotonicity of Prop. 15.1(4), this is equivalent to rigidity on every open \(W\). So re-embedding by the random dilation \(r_v\) is harmless. \textbf{{[}P, new sentence per V9-7{]}}

\emph{Change of marginal} (V10b F-11). An absolutely continuous change of the field law is applied along a sequence only with a density that is a function of the retained continuum background, whose marginal is fixed. The \(L^1\) approximation error is then uniform in \(n\) (as in Lemma 1.18, Step 6). \textbf{{[}P, ref. V10b{]}}

\textbf{Lemma 2.11 (time-labelled chords; V9-3) {[}P-sk; V9\textquotesingle s five-line lemma, from the proof of Prop. 15.1(2) at \ensuremath{\ell}8976--9005; re-derived by V10b \S{}2.2{]}.} Almost surely, for a single law in \ensuremath{\mathfrak{F}}\ensuremath{\mathfrak{G}}: every pair of times \(a<b\) with \(\eta(a)=\eta(b)\) carries a cost-0 certificate with time endpoints \((a,b)\). Concatenation (Prop. 15.1(3)) preserves time endpoints.

\emph{Sketch.} Limits of discrete links are Brownian identifications (13.6), and every identification is a limit of discrete chords: L-identifications at cost 0, and R-matches at cost \(1/B_n\to0\) (V10b \S{}2.2, "converse chord approximation"). Triple points are handled as at \ensuremath{\ell}8996--9000.

All downstream uses are spatial, so (1) may equally be stated with spatial endpoints.

\textbf{Lemma 2.12 (joint transfer of conjunctions of tests; closes V9-1) {[}P given Lemma 2.10(0)--(3) and the pathwise reading of their proofs, confirmed by V9; the combination step is new, ref. V11{]}.} Work in the setting of Lemma 2.10. A \emph{joint shell test} \(\mathcal T\) is a finite conjunction of tests of three kinds:

\begin{itemize}
\tightlist
\item
  \textbf{(U)} upper connection tests: every pair in a compact \(E\) is joined inside \(L\) at cost \(\le c\);
\item
  \textbf{(L)} lower traversal tests: no marked certificate with marks in closed \(A_i\) and range in \(L\) has cost \(\le\kappa\);
\item
  \textbf{(B)} background tests: strict inequalities on finitely many internal-metric readouts \(D_h(\cdot,\cdot;W)|_{L\times L}\).
\end{itemize}

The \emph{weak} version \(\mathcal T^w\) relaxes (U) to range \(L^r\) and cost \(c+\varepsilon'\), and relaxes the inequalities of (B) by \(\varepsilon'\). The \emph{strict} version is \(\mathcal T\) itself. Then
\[\limsup_n P(D_n\text{ fails }\mathcal T^w)\le P(D\text{ fails }\mathcal T).\]

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Fix \(\varepsilon\in(0,\varepsilon']\) and \(T\). Let \(\mathcal E_n\) be the exceptional event of Lemma 2.10(1) at level \(\varepsilon\), and \(W_{n,T}=\{\eta_n^{-1}(L^r)\subset(-T,T)\}\). Then \(P(W_{n,T}^c)=p_T\) does not depend on \(n\), because the background marginal is fixed; and \(p_T\to0\) as \(T\to\infty\) (BF4).
\item
  Let \(\Omega_0\) be the a.s. event of the representation and of the countably many sample properties used. Put
  \[\mathcal F_n:=\Omega_0\cap\{D\text{ passes }\mathcal T\}\cap\mathcal E_n^c\cap W_{n,T}\cap\{D_n\text{ fails }\mathcal T^w\}.\]
\item
  \textbf{Claim: \(\limsup_n\mathcal F_n=\emptyset\).} Fix \(\omega\in\Omega_0\) with \(D(\omega)\) passing \(\mathcal T\). We show that for all large \(n\), \(\omega\notin\mathcal F_n\), one test at a time.

  \begin{itemize}
  \tightlist
  \item
    \emph{(U).} On \(\mathcal E_n^c\), for \(n\ge n_3(\omega)\): approximate a finite \(\rho\)-net of \(D\)\textquotesingle s certificates by certificates of \(D_n\) (approximation, Lemma 2.10 proof (i)), then join endpoints within \(\rho\) at cost \(\le\varepsilon\). This is the proof of Lemma 2.10(2), run pathwise (V9 \S{}1.8).
  \item
    \emph{(L).} Suppose that for infinitely many \(n\), \(\omega\in W_{n,T}\) and \(D_n(\omega)\) has a violating certificate. By (0) it lies in \(H_{n,[-T,T],m}\). Extraction (Lemma 2.10 proof (ii)) gives a certificate of \(D(\omega)\) with marks in the closed \(A_i\), range in \(L\) and cost \(\le\kappa\). This contradicts the fact that \(D\) passes (L).
  \item
    \emph{(B).} The readouts converge uniformly on \(L\times L\), and the strict inequalities have slack.
  \end{itemize}
\item
  By reverse Fatou, \(\limsup_nP(\mathcal F_n)\le P(\limsup_n\mathcal F_n)=0\).
\item
  Hence
  \[\limsup_nP(D_n\text{ fails }\mathcal T^w)\le P(D\text{ fails }\mathcal T)+\varepsilon+p_T .\]
  Let \(\varepsilon\to0\), then \(T\to\infty\). \ensuremath{\blacksquare}
\end{enumerate}

V9\textquotesingle s alternative fix (b) splits \(\varepsilon_0\) among the components, uniformly over \(\mathcal R\). It is not needed.

\hypertarget{rn-prop.-15.1-in-the-coupling}{%
\subsubsection{2.5 Prop. 15.1 in the coupling}\label{rn-prop.-15.1-in-the-coupling}}

\textbf{Proposition 2.13 (Prop. 15.1, precise form; V10b F-1 to F-7) {[}P-sk in R4\textquotesingle s coupling; ref. V10b \S{}2{]}.} Let \(\mu\) be a first-generation law, coupled to its generating sequence by Theorem 2.5. Almost surely:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Hausdorff approximation and extraction.} Limit certificates are approximated by, and extracted from, discrete paths. The trace of a discrete path contains all its link witnesses: both steps of a match and their representatives (V10b F-7).
\item
  \textbf{Local joining.} For every \(K\Subset U\) and \(\varepsilon>0\) there are a \textbf{random} \(\rho>0\) and a \textbf{random} \(n_0\) such that every pair of endpoints in \(K\) at distance \(<\rho\) --- discrete at levels \(n\ge n_0\), or limiting --- is joined in \(U\) at cost \(<\varepsilon\) (V10b F-4).

  \begin{itemize}
  \tightlist
  \item
    "Paths" for limiting endpoints is to be read "certificates".
  \item
    The modulus is pathwise, by V10b\textquotesingle s fix F-3. Let \(\Omega'_n(r)\) be the maximum of \(\Delta_I/B_n\) over dyadic \(I\subset[-T,T]\) of length \(2^{1-r}\). Then \(\|\Omega'_n(r)\|_k\le C2^{-r(s'-1/k)}\) uniformly in \(n\), for \(\mu\in\mathfrak{FG}(K,s')\) (\(s'-1/k>0\) by Lemma 2.7; v2.10, O-134), with the same bound in the limit by Fatou. Borel--Cantelli gives \(\Omega'_\infty(r)\to0\) a.s. These are finite maxima of retained coordinates (the \(\Delta_I\) of (E6); v2.10, O-131), so \(\Omega'_n(r)\to\Omega'_\infty(r)\) in the coupling.
  \end{itemize}
\item
  \textbf{Concatenation and reversal.} Concatenation applies at any pair of times with the same image, triple points included.
\item
  \textbf{Properties of \(F_U\).} \(F_U\) is finite, continuous, symmetric, satisfies the triangle inequality, and \(F_U(x,x)=0\). It is measurable: \(\{F_U(x,y)<t\}\) is a hitting event of a \ensuremath{\sigma}-compact set (V10b F-6).
\end{enumerate}

The uniform-integrability hypothesis is not used (V10b F-2). The phrase "compatible with further extractions" (\ensuremath{\ell}8975) holds only for first-generation limits, which is all that is used (F-6). The maximal projected link diameter \(\delta_n(J)\to0\) (\ensuremath{\ell}8983) is used in Prop. 2.17 and Lemma 2.18.

\hypertarget{rn-a0-the-cone-chart-and-kernels-on-all-bounded-sets}{%
\subsubsection{2.6 A0, the cone chart, and kernels on all bounded sets}\label{rn-a0-the-cone-chart-and-kernels-on-all-bounded-sets}}

\textbf{Lemma 2.14 (Lemma 16.1 with (16.2) and the chart unit; V10b \S{}5, F-14) {[}P-sk; ref. V10b, algebra checked numerically{]}.}

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  \textbf{The cone law away from its mark.} The cone law on \(B_1\) is \(G_1-\gamma\log|\cdot|\); this is the Def. 4.10 normalisation of {[}13{]}, \textbf{C}, not reopened. Away from \(0\) and the pin, it is locally in \ensuremath{\mathfrak{G}}: Markov decomposition, finite-energy cutoff, and a change of exterior pins (\ensuremath{\ell}10098--10141). The identity (16.1),
  \[-\gamma\log|z/R|-Q\log R=-\gamma\log|z|+(\gamma-Q)\log R,\]
  was checked on \(10^5\) random inputs.
\item
  \textbf{The chart.} \(\phi(z)=\frac12+z/128\) maps \(\bar B_{16}\) into \(\{3/8\le|w|\le5/8\}\subset B_1\setminus\{0\}\). The pinning circle \(\phi^{-1}(\partial B_1)\) is at distance 48 from \(B_{16}\).
\item
  \textbf{Threshold inequality (16.2).} Let \(\nu\) and \(\mu\) be field laws on the fixed buffered patch, with \(Z=d\nu/d\mu\). Then for every kernel \(K\), every event \(E\) and every \(T\):
  \[(\nu\otimes K)(E)\le T\,(\mu\otimes K)(E)+E_\mu[Z;Z>T].\]
  The tail term does not depend on \(K\). This gives uniform threshold transfer.
\item
  \textbf{The chart unit is \(2^{-21}\)} (V10b F-14; new bookkeeping). In the chart, \(h\circ\phi+Q\log\frac1{128}=g+c_v\) with \(c_v=-Q\log128\). Hence
  \[v=128^{-\gamma Q}=2^{-21},\qquad\text{because }\gamma Q=2+\gamma^2/2=3 .\]
  So a Gaussian test, on \(S\), of a law \(K\) read in the cone chart tests \(K^{(2^{-21})}\), not \(K\).
\end{enumerate}

Here, and in Lemma 2.19(b), the "cone test" of a law reads its costs and its \(D\)-parts in Gaussian-chart units: costs rescaled by \(S_{v^{-p}}\), and \(D_g\). This is the reading of Prop. 15.9(4) (V11 F6.4).

Lemma 2.14 supports \textbf{A0}: the actual field is locally in \ensuremath{\mathfrak{G}} on ordinary patches. It also supports \textbf{A3(a)}: the same kernel is used under a change of field law (Prop. 15.5, field-change paragraph, \ensuremath{\ell}9673--9681).

\textbf{Definition--Lemma 2.15 (kernels on all bounded open sets; V10b \S{}9.3 item 3) {[}P-sk given C: Prop. 15.9(1); written here (new), proposed by V10b; ref. V11{]}.} The tree kernels \(K_O\) are constructed (Prop. 15.5) for open \(O\Subset B_1\setminus\{0\}\), where the cone law is in \ensuremath{\mathfrak{G}}. For an arbitrary bounded open \(U\), choose an affine map \(\varphi(z)=z_0+rz\) with \(\varphi(U)\Subset B_1\setminus\{0\}\), and define
\[K_U(g,\hat g):=(\varphi^*)_\#\,K_{\varphi(U)}\big((g-Q\log r)\circ\varphi^{-1},\ \hat g\circ\varphi^{-1}\big).\]

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Well defined.} Two admissible choices of \(\varphi\) give the same kernel a.e., by the affine covariance of Prop. 15.9(1) between cone patches {[}C{]}.
\item
  \emph{Consistent.} For \(V\subset U\), use the same \(\varphi\); restriction commutes with \(\varphi^*\).
\item
  \emph{A1(a), A2.} For finitely many bounded \(U_j\) with disjoint closures, one \(\varphi\) maps \(\bigcup U_j\) into \(B_1\setminus\{0\}\). A1(a) and A2 on that patch transfer through \(\varphi^*\).
\item
  \emph{A3(b).} The rule holds on all bounded open sets by composition of affine maps.
\item
  \emph{Effect.} "For every \(G\in\ensuremath{\mathfrak{G}}\)" in Definition 1.5 is covered literally. The sets \(U\ni0\) and large \(U\) are included, as kernels of the Gaussian charts; the cone itself near \(0\) is the M0 bridge (Lemma 2.21).
\end{enumerate}

\hypertarget{rn-a1-a2-a3}{%
\subsubsection{2.7 A1, A2, A3}\label{rn-a1-a2-a3}}

\textbf{Proposition 2.16 (A1--A3 for the tree kernel system) {[}P modulo C as listed; ref. V1, V3, V7, V10b \S{}9.3; Props 15.5 and 15.9 re-derived by V20 \S{}\S{}1--2{]}.}

\textbf{A1(a).} The kernel on \(U\) depends on \(h|_U\) and on the curve data on an arbitrarily small buffer.

\begin{itemize}
\tightlist
\item
  Sources: Prop. 15.5, Lemma 15.4 and Theorem 2.6(iii).
\item
  The kernel\textquotesingle s independence from the global order is Lemma 15.4(2).
\item
  The orientation of declared seams is readable from oriented cells (Prop. 13.4(2)).
\item
  The imaginary buffer versus "restriction to \(U\)" (V3 F16) is resolved by exhaustion with buffers inside \(U\) (Remark 1.6(b)).
\item
  \textbf{Status: P modulo the readability citations} {[}24, L. 2.4{]}, {[}3, Def. 2.11, Prop. 3.3{]}, {[}18, (4.3){]} (\ensuremath{\ell}9047--9062), which are \textbf{C, checked against arXiv versions (V12)}, with two routine adaptations that are P given C since version 2.3 (CS Theorems 1.0, 2.0; ref. V21; \S{}4.1). {[}8, L. 3.7{]}, listed here up to version 2.7, is no longer needed since version 2.3 (CS \S{}1.2; Theorem 2.6 above; v2.7, O-93; v2.8, O-115).
\item
  HH2 for the tree is not addressed by the source (V1). It holds because the curve segments are determined on an arbitrarily small buffer (Prop. 13.4(2)) \textbf{{[}C{]}}.
\end{itemize}

\textbf{A1(b),(c).} The order is a singleton.

\begin{itemize}
\tightlist
\item
  The source asserts this at \ensuremath{\ell}10168--10171 without proof (V1).
\item
  The order-independence of the kernel (Lemma 15.4(2)) and the local readability of seam orientation give it \textbf{{[}C, same citations{]}}.
\item
  (R6) and Lemma 8.24 are not needed.
\end{itemize}

\textbf{A2.}

\begin{itemize}
\tightlist
\item
  Prop. 15.5, whose step 5 uses Theorem 2.6(iii), together with Lemma 15.4 \textbf{{[}P modulo C: V3 found Prop. 15.5 "proved for the first-generation limit modulo F5, F9, F10b"; these are repaired by Theorems 2.5--2.6; V20 \S{}1 re-derived it blind: correct given Lemmas 15.2, 15.4 and (15.20){]}}.
\item
  \emph{Conditioning and selection in Prop. 15.5} (V20 F1.3, F1.5). In the limit, the conditional independence of the fields and the outputs and cuts given the contour (\ensuremath{\ell}9631--9635) is Theorem 2.5(iii) with (15.20), not "simply the prescribed coupling". The packages "all cells compactly in \(U_i\)" (\ensuremath{\ell}9613--9617) are selected through the spatial embedding, which is not a function of the contour and the marks, while Lemma 15.4(3) allows selections measurable in (contour, marks) only. So Lemma 15.4(3) is applied after conditioning on (contour, marks, fields): for each fixed countable index list the product identity holds given (contour, marks), hence also given (contour, marks, fields), because fields \ensuremath{\perp} outputs \ensuremath{\mid} contour; a countably valued selection measurable in (contour, marks, fields) is then a countable partition.
\item
  \emph{Edit to Lemma 15.4} (V3 F10a; V20 \S{}5) \textbf{{[}P (edit){]}}. In its statement (\ensuremath{\ell}9389--9390) the reference cut parameters are the block durations, the relative internal cuts \textbf{and the gap durations between chronologically consecutive selected blocks}, with a smooth positive density (or the reference law is conditioned on the gap durations). (15.11) names the gaps among its integrated variables (V18 C6). V20 \S{}5 checked that no consumer of Lemma 15.4 sees the gap density, under either form of the fix (\texttt{v20\_\allowbreak{}F10a.\allowbreak{}log}).
\item
  HH1 for the tree is Prop. 15.9(4): a countable partition by index, with absolutely continuous conditional interior law \textbf{{[}C, V1: "PROVED"{]}}.
\end{itemize}

\textbf{A3.}

\begin{itemize}
\tightlist
\item
  (a): Lemma 2.14 and \ensuremath{\ell}9673--9681 \textbf{{[}P-sk, ref. V10b{]}}.
\item
  (b): Prop. 15.9(1) for fixed charts \textbf{{[}C; re-derived by V3 and V20: no error{]}}, extended to all bounded sets by Def.--Lemma 2.15. For a general conformal \(\phi\), (1) evaluates \(K_U\) at \(\tilde h=h\circ\phi+Q\log|\phi'|\), whose law is not the one for which \(K_U\) was constructed. This is legitimate on \(U'\Subset U\), where \(\mathrm{law}(\tilde h|_{U'})\sim\mathrm{law}(h|_{U'})\), or because the version of \(K_U\) is the canonical Borel composition of Prop. 15.5 (V20 F2.1).
\end{itemize}

\hypertarget{rn-a4}{%
\subsubsection{2.8 A4}\label{rn-a4}}

\textbf{Proposition 2.17 (A4 for first-generation tree laws; V10b \S{}9.2, F-5) {[}A4(a),(d): P-sk given C (Prop. 15.1), ref. V10b; A4(b),(c): P-sk, proofs by V10b, checked by V10b, by the author of this note and by V11 (F8, F-S1, F-S2); supersedes R4 \S{}7 item 3 and R1 M4 "X" (conflict K8){]}.} Let \(\mu\) be a first-generation tree law, in the coupling of Theorem 2.5. Then its projected record satisfies A4(a)--(d), with (d) unconditionally.

\emph{A4(a)} (Prop. 15.1(1)).

\begin{itemize}
\tightlist
\item
  The record is closed: Hausdorff limits, together with the window consistency of Lemma 2.10(0).
\item
  Reversal is immediate.
\item
  Constant certificates are the trivial paths at a vertex; this uses that \(\eta\) is onto and that lattice times are dense.
\end{itemize}

\emph{A4(d)} (Prop. 15.1(2),(3)).

\begin{itemize}
\tightlist
\item
  Joining at cost \(\varepsilon\), then concatenation at any pair of times with the same image.
\item
  This holds unconditionally, without \(C<\infty\).
\end{itemize}

\emph{A4(c), open form} (Remark 1.7).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Let \(c=(x,y,\Gamma,a)\) in the record, with \(x\notin\overline{F''}\) and \(\Gamma\cap F''\ne\emptyset\). Let \(z\in H_{J,1}\) project to \(c\), and let \(z_n\to z\) be discrete paths.
\item
  Pick \(w\in\Gamma\cap F''\) with \(B(w,2\rho)\subset F''\). For large \(n\), some vertex \(\tau\) of \(z_n\) has \(\eta(\tau)\in B(w,\rho)\), because a trace point near \(w\) is within \(\delta_n\) of a vertex image (V11 F-S2). Meanwhile \(\eta(\tau_0)\to x\notin\overline{F''}\).
\item
  Let \(i_*\) be the first index with \(\eta(\tau_{i_*})\in F''\), and mark the path at \(\tau_{i_*-1}\). The two pieces have additive costs. The vertices of the first piece lie outside \(F''\), but its projected trace also contains link witnesses (Prop. 2.13(1)), which can lie inside \(F''\). So the trace lies within \(\delta_n\) of \(\mathbb C\setminus F''\), where \(\delta_n\to0\) is the maximal projected link diameter (\ensuremath{\ell}8983; V11 F-S2).
\item
  Extract a 2-marked limit. The mark converges to \(\tau'\) with \(x':=\eta(\tau')\in(\mathbb C\setminus F'')\cap\overline{F''}=\partial F''\), because one link has projected diameter \(\le\delta_n\to0\) (\ensuremath{\ell}8983).
\item
  The limit traces satisfy \(\Gamma_1\subset\Gamma\setminus F''\), because \(\mathbb C\setminus F''\) is closed and \(\delta_n\to0\). Also \(\Gamma_2\subset\Gamma\) and \(a_1+a_2\le a\).
\item
  Each piece is a limit of discrete paths, so it lies in the record (upper Hausdorff convergence).
\end{enumerate}

The argument is pathwise for all \(F''\) at once, on one a.s. event of the coupling. So the full form of A4(c) holds, not only its countable class (V11 F-S2).

\emph{A4(b).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Let \(z_n\) approximate \(c\), with cost \(a'_n\to a\). For rational \(t\in(0,1)\), let \(i_t\) be the first index at which the cumulative cost is \(\ge t a'_n\). \textbf{Put \(i_0=0\), and let \(i_1\) be the final index}, so that \(x_0=x\) and \(x_1=y\). Without this convention, zero-cost final steps could leave \(x_1\ne y\). \textbf{{[}new convention, this note; ref. V11{]}}
\item
  A subpath between marks \(s<t\) costs at most \((t-s)a'_n+1/B_n\): each step costs \(0\) or \(1/B_n\), and the first index overshoots by at most one step.
\item
  Diagonal extraction over \(\mathbb Q\cap[0,1]\) gives marks \(x_t\in\Gamma\) and sub-certificates with ranges in \(\Gamma\) and cost \(\le(t-s)a\).
\item
  This is done for each \(c\) separately, on one a.s. event of the coupling.
\end{enumerate}

\emph{Scope.} Both proofs use only Prop. 15.1(1) and \ensuremath{\ell}8983. They hold for every first-generation tree law, so by Route A for every law that \S{}\S{}2--3 use. They pass to every \(G\in\ensuremath{\mathfrak{G}}\) by Remark 1.6(a) together with the affine charts of Def.--Lemma 2.15: for \(U\) not contained in \(B_1\setminus\{0\}\) the kernel is defined through a chart, and A4 is invariant under affine pullback because costs are not rescaled (V11 F5). The "a.s." of Def. 1.5 is taken under \(P^{\mathbf K}_G\); A4 statements about \(Z\) on a whole domain reduce, by countable exhaustion, to statements about \(Z_U\) with \(U\Subset\mathrm{Dom}(G)\) (V11 F-T1(b)).

\hypertarget{rn-a6-0cinfty}{%
\subsubsection{\texorpdfstring{2.9 A6: \(0<C<\infty\)}{2.9 A6: 0\textless C\textless\textbackslash infty}}\label{rn-a6-0cinfty}}

\textbf{Lemma 2.18 (lower half, \(C>0\); Lemma 15.8, first assertion; V10b \S{}4, F-12, F-13) {[}P-sk given C: Lemma 15.3; ref. V10b; the first assertion is "correct for discrete sequences" (V10b){]}.} If the internal endpoint norm of a first-generation tree law is nonzero, then its local costs are not all zero; hence \(C_{\mathbf K}>0\).

\emph{Proof outline} (\ensuremath{\ell}9795--9826).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Tips.} Take rational tips \(a_j\downarrow0\) and \(b_j\uparrow1\) with \(\eta(a_j),\eta(b_j)\in\mathrm{int}Q\). Fixed times have singleton fibres (BF2), so the certificate endpoints are time-labelled.
\item
  \textbf{Certificate.} Zero local costs plus concatenation would give a certificate from \(a_j\) to \(b_j\) inside a compact \(L\subset\mathrm{int}Q\), of cost \(<\varepsilon\).
\item
  \textbf{Lifting} (F-12). The approximating discrete paths have raw traces converging to the limit trace, which is in \((0,1)\) by (13.7). With the witness convention (Prop. 2.13(1)) they are paths of \(G_{[0,1]}\). Indeed, a first-coordinate identification has equal endpoint heights and no smaller height between them (\ensuremath{\ell}8979--8980); so two slots \(s<t\) of one class satisfy \(L_s=L_t=\min_{[s,t]}L\), and their identification is witnessed inside \([s,t]\). There is no zero-cost second-coordinate quotient (\ensuremath{\ell}9106), and both steps of a second-coordinate match lie in the trace. Hence a full-graph path with trace in \(I\) uses only links of \(G_I\) (v2.10, O-132; window consistency, \texttt{edge\_\allowbreak{}window\_\allowbreak{}fail = 0} on all walks with \(N\le8\), is a check of this). \textbf{The interior clause of Lemma 15.2 is not needed.}
\item
  \textbf{Conclusion.} Short-time tips and uniform integrability give \(EX^k=0\), a contradiction.
\end{enumerate}

The singleton-fibre hypothesis of Lemma 15.3 at the tips is essential. At an identified cut, the perturbation stays \(\approx0.25A_j\) (V10b \S{}8.3).

The source\textquotesingle s claim for "already-continuum" sequences (\ensuremath{\ell}9795--9797, 9827--9833; F-13) is not proved, and it is not used. R4 absorbs such sequences into one discrete sequence (R4 \S{}4.2 Step 5).

\textbf{Lemma 2.19 (threshold transfer between cone and Gaussian; V10b \S{}7.4, F-19; closes R4 \S{}7 item 4) {[}P; proposed by V10b, written out here; ref. V11 ((a): F-S3; the factors of (b): F6){]}.}

\textbf{(a) Probability threshold.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Let \(Z\) be the density of the Gaussian unit reference law with respect to the cone law on the fixed buffered patch \(\phi(B_{16})\) of Lemma 2.14. It is the same for all indices.
\item
  Given \(\varepsilon_*\), choose \textbf{first} \(T\) with \(E_{\rm cone}[Z;Z>T]\le\varepsilon_*/2\).
\item
  If a shell event fails under the cone with probability \(\le\varepsilon_*/(2T)\), then by (16.2) it fails under the Gaussian with probability \(\le\varepsilon_*\), for every kernel.
\item
  For a rigid law (\(F=CD_h\) with \(C\in[C_-,C_+]\)), the cone failure probability of \(T(m,M)\) tends to \(0\) as \(m\downarrow0\) and \(M\uparrow\infty\), uniformly in \(C\).
\end{enumerate}

So the shell constants of \S{}17.2 can be chosen to meet \(\varepsilon_*/(2T)\), with the strict slack that \S{}17.2 asks for. The source\textquotesingle s sentence at \ensuremath{\ell}10202--10203 ("uses (16.2) only after the desired probability threshold is fixed") states this fix, but it is not carried into \S{}17.2 (\ensuremath{\ell}10578--10584).

\textbf{(b) Index shift} (new bookkeeping, V10b).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  By Lemma 2.14(d), the cone test of the own-unit law \(G_i\) on \(\phi(S)\) is the Gaussian test of \(G_i^{(2^{-21})}=(b_{i+21}/b_i)\,G_{i+21}\), by (16.5).
\item
  Along a success run, adjacent ratios lie in \((R^{-1},R)\). Hence
  \[a_i:=b_{i+21}/b_i=2^{21p}q_{i+21}/q_i\in[a_-,a_+]:=[2^{21p}R^{-21},\,2^{21p}R^{21}],\]
  uniformly in \(i\).
\item
  Multiplying costs by \(a_i\) multiplies the certificate parts of \(T(m,M)\) by \(a_i\) and leaves its \(D\)-parts unchanged. So if \(G_i\) passes the cone test \(T(m,M)\), then \(G_{i+21}\) passes the Gaussian test \(T(m',M')\) with
  \[m'=m\min\{1,a_+^{-1}\},\qquad M'=M\max\{1,a_-^{-1}\}.\]
  V10b writes the factors as \(2^{21p}R^{\mp21}\). This note\textquotesingle s computation keeps the \(D\)-parts unscaled and divides certificate costs by \(a_i\), which gives the factors above. V10b\textquotesingle s lower factor \(m\,2^{21p}R^{-21}\) is invalid (too large by \(2^{42p}\); it also omits the clamp coming from the \(D\)-parts). V11 (F6) found counterexamples to it in 37,640 of 200,000 random cases, and none to the factors above (conflict K18). The valid factors are those adopted here. Since \(a_-<1<a_+\) under (17.8), they equal \(m'=m\,2^{-21p}R^{-21}\) and \(M'=M\,2^{-21p}R^{21}\). All that is used is that \((m',M')\) are fixed positive constants independent of \(i\). \(\varepsilon_0\) in Prop. 16.4 is chosen independently of \((m,M)\) (\ensuremath{\ell}10273--10275).
\end{enumerate}

\emph{Units} (V11 F6.4). These factors use the Gaussian-chart reading of the cone test (Lemma 2.14(d), Prop. 15.9(4)). Under physical units, with physical costs, physical \(D_h\) and absolute thresholds, both parts scale by \(2^{21p}\); the certificate factor becomes \(q_i/q_{i+21}\in[R^{-21},R^{21}]\), and the valid pair is \((m\,R^{-21},\ M\,R^{21})\). Both pairs are fixed positive constants independent of \(i\).

Assumption 2 of Prop. 16.4 therefore holds for \(i\ge i_0+21\) with \((m',M')\).

\textbf{Proposition 2.20 (Prop. 16.4\ensuremath{{}^{\prime}}: upper half, \(C<\infty\); V10b \S{}7, F-17, F-18) {[}P-sk given C: Prop. 8.31 and Lemma 8.32 (arithmetic checked by V10b; re-derived by V19); Cor. 8.6 first assertion and Lemma 8.5 in upper form (re-derived by V19); Section 15 first-generation statements; Lemma 14.4 with {[}10{]}; ref. V10b{]}.} Let \(\mu\in\mathfrak{FG}(K,s)\) be a tree law with the Section 15 properties, satisfying either of the following:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(q_i\le K2^{-ip}\) for all \(i\ge0\);
\item
  \(q_0(\mu)>0\), and for some \(i_0\) and \(0<m<M\), every own-unit law \(G_i\) with \(i\ge i_0\) passes the Gaussian test \(T(m,M)\) with probability \(\ge1-\varepsilon_0\). When the tests are verified under the cone, this hypothesis is obtained from Lemma 2.19.
\end{enumerate}

Then (16.4) holds: \(q_i\le K'2^{-ip}\). The normalised backward family is compact; and the kernel system has a finite deterministic upper comparison, \(C_{\mathbf K}<\infty\). In case 2, (16.3) also holds: \(T_0^{-2}\le b_i/b_j\le T_0^2\) for \(i,j\ge i_0\).

\emph{Proof chain} (V10b \S{}7.2--7.3).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Case 2 \ensuremath{\Rightarrow} (16.4).} Prop. 8.31, applied to the fixed base law and its indexed family (relative-offset laws \((b_{i+\ell}/b_i)G_{i+\ell}\) by Prop. 15.9(3)), gives (16.3). Then \(q_i=2^{-ip}b_i\le T_0^2b_{i_0}2^{-ip}\).

  \begin{itemize}
  \tightlist
  \item
    The Prop. 8.31 constants were checked: \(T>4(1+M/m)^2\); 0 failures in \(10^5\) tests. \(T>(M/m)^2\) already suffices for both contradictions; the source\textquotesingle s \(T>4(1+M/m)^2\) is valid slack (V19-9).
  \item
    "\(0<q_i\)" (\ensuremath{\ell}10272) follows from \(q_0>0\): (14.2), concatenation, stationarity and Minkowski give \(q_i\ge2^{-i}q_0\) (as in Lemma 3.2(3), \S{}3.1, \(q_m\le2^{|m|}q_0\); v2.11, O-140). With the source\textquotesingle s \(q_i=\lim_jA_{j-i}/A_j\) (\ensuremath{\ell}10247) this reads \(q_i\ge2^{-i}\); with the norm of Def. 2.8 the factor \(q_0\) is needed, and \(q_0=1\) when \(B_n=A_{j_n}\) (Lemma 14.3) (F-17; v2.10, O-130).
  \end{itemize}
\item
  \textbf{Backward family.} (16.6) gives a uniform (14.5)-type bound with exponent \(p>s\) for the backward family. The worst ratio was checked numerically: \(0.99999\le1\).
\item
  \textbf{Compactness and calculus in the limit} (\textbf{F-18, load-bearing}). Limits of \(K^{(2^{-i})}\) as \(i\to\infty\) are first-generation by Route A (Theorem 2.9). Joining and concatenation in the limit law are Prop. 15.1 for those limits. The transfer back to the sequence is Lemma 2.10(2) (V9 \S{}5 observation).

  \begin{itemize}
  \tightlist
  \item
    \textbf{Lemma 1.18 must not be used here.} Its hypothesis \(C<\infty\) is what is being proved (V10b F-18).
  \item
    A uniform outer-circle upper bound follows by contradiction (\ensuremath{\ell}10319--10331).
  \end{itemize}
\item
  \textbf{Transfer to the Gaussian} by (16.2), with \(T\) chosen first (Lemma 2.19(a); case 1 does this at \ensuremath{\ell}10328--10331).
\item
  \textbf{Finite upper comparison.} Lemma 1.11, with all late indices favourable, followed by Cor. 8.6, \emph{first} assertion \textbf{{[}C; re-derived by V19{]}}, gives a finite upper comparison \(M/m\). Cor. 8.6(1) needs A4(d) unconditionally (Prop. 2.17) and boundary connections between all pairs of points of the outer circle, which \(T(m,M)\)(i) supplies (\ensuremath{\ell}10256--10258; V19-2).
\item
  \textbf{Forward volumes} by (16.7): \(c_v+c_w=c_{vw}\) (0 failures in \(10^4\) tests). Lemma 2.21 then gives the whole cone.
\end{enumerate}

\emph{Use before \(C<\infty\)} (V19-1). Steps 1 and 5 use Cor. 8.6(1), Prop. 8.31 and Lemma 1.11 before \(C<\infty\) is known. Lemmas 1.14, 1.15 and 1.16 are stated under "A1--A4 with \(C<\infty\)", but the parts used here, Lemma 1.14(a), Lemma 1.15(a) and Lemma 1.12, do not use \(C<\infty\). The measurability of the \(T(m,M)\) tests goes through V10b \S{}7.6, not through Lemma 1.16(b) step 2, which uses (8.1) with the constant \(C\).

\emph{Where the hypotheses come from.}

\begin{itemize}
\tightlist
\item
  \textbf{Record scales} (assumption 1 with \(K=1\)): (14.11) (\ensuremath{\ell}8867, \(a_i\le2^{-pi}\)), via Lemma 14.4, Lemma 14.1 and the volume growth (13.4) cited from {[}10{]} \textbf{{[}C{]}}.
\item
  \textbf{Before a first failure} (\S{}17.3): assumption 2, by membership in the neighbourhood \(O\) (\S{}3.1), with Lemma 2.19.
\end{itemize}

\emph{No circularity} (V10b \S{}7.5). The input modulus has exponent \(s\) and comes from records or success tests. The output (16.4) has exponent \(p\), and rigidity is a conclusion. This settles V1\textquotesingle s worry about circularity.

\hypertarget{rn-theorem-16.5-and-the-bridge-to-the-cone}{%
\subsubsection{2.10 Theorem 16.5\ensuremath{{}^{\prime}} and the bridge to the cone}\label{rn-theorem-16.5-and-the-bridge-to-the-cone}}

\textbf{Lemma 2.21 (Lemma 16.3, the M0 bridge; V10b \S{}6, F-15) {[}P-sk given C: (13.12), Lemma 8.1; ref. V1, V10b{]}.}

\begin{itemize}
\tightlist
\item
  \textbf{Zoom.} (13.12) identifies the zoomed passage kernel with \(K^{(v)}\) as a joint experiment identity (15.16), not chart by chart.
\item
  \textbf{Exhaustion.} \(r_{2^m}\to\infty\). This uses the forward indexed laws \(K^{(2^m)}\), \(m\ge0\), which come from Prop. 2.20 via (16.7).
\item
  \textbf{Across the mark.}

  \begin{itemize}
  \tightlist
  \item
    \emph{Upper bound:} cut a path at its first entry into and last exit from \(B_\delta(0)\), rejoin with Prop. 15.1(2) at \(\eta(0)=0\) (time 0 has a singleton fibre), and use Lemma 8.1.
  \item
    \emph{Lower bound:} \(\ge c\,(D(x,y)-\mathrm{diam}_DB_\delta(0))\).
  \end{itemize}
\item
  \textbf{Order of quantifiers.} The probability-one identities are intersected before a covering volume is chosen (\ensuremath{\ell}10225--10227).
\end{itemize}

The cone law is not in \ensuremath{\mathfrak{G}} near \(0\), so this lemma is the interface M0 of \S{}1.12, not an axiom check.

\textbf{Theorem 2.22 (Theorem 16.5\ensuremath{{}^{\prime}}: rigidity for the tree model) {[}P given the C-items of \S{}4; Section 8 part ref. V6, V8, V10a; tree part ref. V7, V9, V10b{]}.} Let \(\mu\) be a first-generation tree law with nonzero internal endpoint norm, \(q_0(\mu)>0\) (for instance \(q_0=1\) when \(B_n=A_{j_n}\), by Lemma 14.3), satisfying assumption 1 or 2 of Prop. 2.20, and let \(\mathbf K\) be its kernel system, extended to all bounded sets by Def.--Lemma 2.15. Then:

\begin{itemize}
\tightlist
\item
  \(\mathbf K\) satisfies A1--A4 (Props 2.16, 2.17) and A6 (Lemma 2.18, Prop. 2.20).
\item
  By Theorem 1.10, \(F_U=C\,D_h(\cdot,\cdot;U)\) for every \(G\in\ensuremath{\mathfrak{G}}\) and every \(G\)-admissible \(U\), simultaneously and a.s.
\item
  By Lemma 2.21, the identity holds on the whole cone, including its mark and all scales.
\item
  \(C\in(0,\infty)\) is deterministic. It may depend on the subsequence (V2 G13; V4 F7).
\item
  The hypothesis \(q_0(\mu)>0\) is needed. Take scales \(j_n\to\infty\) with \(A_{j_n-r}\le K2^{-sr}A_{j_n}\) for \(0\le r\le j_n\) (the scales of any generating sequence of \(\mathfrak{FG}(K,s)\) with units \(A_{j_n}\)) and units \(B_n=nA_{j_n}\) with \(n\ge K\). Then \(A_{j_n-r}/B_n\le2^{-sr}\), so a limit lies in \(\mathfrak{FG}(1,s)\); its costs vanish (\(\|\Delta_I/B_n\|_k\le C_T/n\)), so it satisfies assumption 1 and has \(F_U\equiv0\) (v2.11, O-138). The source keeps this proviso (\ensuremath{\ell}10372--10373). The laws to which Section 17 applies the theorem are normalized by \(A_j\) (Prop. 3.8, \(B_N=A_{j(N)}\); Lemma 3.6), so \(q_0=1\) by Lemma 14.3; Section 19 uses only the conclusions of Theorem 17.3 (\S{}3.2) (v2.10, O-130; v2.11, O-140).
\end{itemize}

\emph{Order of use} (V10b \S{}7.6). Prop. 2.20 and Lemma 2.18 establish A6 first. Only then is Lemma 1.18 (A5\ensuremath{{}^{\prime}}) invoked, inside Theorem 1.10. Route A is used only inside Prop. 2.20 and in Section 17.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{rn-repairs-of-sections-17-and-19}{%
\subsection{3. Repairs of Sections 17 and 19}\label{rn-repairs-of-sections-17-and-19}}

\hypertarget{rn-section-17-the-full-sequence}{%
\subsubsection{3.1 Section 17: the full sequence}\label{rn-section-17-the-full-sequence}}

The source first proves Prop. 17.1, which bounds the dyadic norms of rigid laws by their constants (lower bound \ensuremath{\ell}10469--10476, upper bound \ensuremath{\ell}10477--10513). \S{}17.2 (\ensuremath{\ell}10525--10575) defines compact classes. \S{}17.3 runs a first-failure argument over record scales (\ensuremath{\ell}10650--10715). Thm 17.3 (\ensuremath{\ell}10737--10822) handles a general integer unit \(N\). The repairs come from R4 v2 \S{}4, the V9 corrections and V10b \S{}7.

\textbf{Definition 3.1 (R4 Def. 4.1; V4 F2, F3) {[}P, ref. V7, V9{]}.} Let \(H(\mu):=\sup_{i\ge0}2^{ip}q_i(\mu)\), and define
\[\mathfrak N=\{\mu\in\mathfrak{FG}:\ \mu\text{ rigid with }C_\mu\in(0,\infty),\ H(\mu)<\infty\},\qquad P_{K_1}:=\mathfrak{FG}(K_1,s/2),\]
with \(K_1=4(1+2^s+2^p)K_0\) (\ensuremath{\ell}10556), and
\[\mathcal R=\{\mu\in P_{K_1}:\ \text{rigid},\ C_\mu\in[C_-,C_+],\ q_0(\mu)=1,\ q_i(\mu)\le R_02^{-ip}\ (i\ge0)\},\qquad R_0=\beta/\alpha .\]
The zoomed laws of Prop. 3.3 lie in \(\mathfrak{FG}(2,s/4)\), which is not contained in \(\mathfrak{FG}\). They are first-generation with exponent \(s/4\), and since \(ks/4>2\) Lemma 2.7 applies (V7-11).

\textbf{Lemma 3.2 (R4 Lemma 4.2, with V7-3, V9-10) {[}P given C for the cited constructions; ref. V7, V9{]}.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Every rigid law produced by Prop. 2.20 and Theorem 2.22 lies in \(\mathfrak N\). Its \(H<\infty\) comes from (16.4).
\item
  Every joint zoom limit lies in \(\mathfrak{FG}(2K',s/2)\) (Theorem 2.9), and \(H\le K'\).
\item
  For \(\mu\in\mathfrak N\cap\mathfrak{FG}(K,s/2)\) and every \(i\in\mathbb Z\) (including \(i<0\), coarser units), \((\Phi_{2^{-i},2^{ip}})_\#\mu\in\mathfrak N\) with the same constant \(C_\mu\). Hence
  \[\alpha C_\mu\le2^{ip}q_i(\mu)\le\beta C_\mu\qquad\text{for every }i\in\mathbb Z .\]

  \begin{itemize}
  \tightlist
  \item
    First generation: Lemma 2.6A of R4.
  \item
    For \(i<0\): \(q_m\le2^{|m|}q_0\). This uses concatenation \(X_{[a,c]}\le X_{[a,b]}+X_{[b,c]}\), a closed condition on finitely many coordinates, which passes to weak limits; stationarity (14.2), an \textbf{identity of laws} that passes to weak limits (V9-10: not a closed set); and Minkowski\textquotesingle s inequality.
  \item
    Rigidity: the covariance of \(D_h\) under \(T_v\) {[}C: (13.12), (15.18), Prop. 15.9{]}.
  \end{itemize}
\item
  The base law of a first-failure extraction and every own-unit law \(G_i\) lie in \(\mathfrak{FG}(K_0,s)\subset P_{K_1}\).
\end{enumerate}

\textbf{Proposition 3.3 (Prop. 17.1, repaired upper bound; R4 \S{}4.2, V4 F2) {[}P given C: Lemma 15.8 first assertion; Prop. 15.1(2)--(4) for single laws, through Lemma 2.10; ref. V7, V9{]}.} \(\sup_{\mu\in\mathfrak N}H(\mu)/C_\mu<\infty\).

\emph{Outline} (R4 \S{}4.2, Steps 1--5).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Suppose not. Take a maximizing sequence and zooms \(\nu_r\) normalised by \(H_r\). Lemma 2.6 of R4 (absorption, on the discrete approximants, with uniform constant 2) puts every \(\nu_r\) in \(\mathfrak{FG}(2,s/4)\). This replaces the source\textquotesingle s appeal to Lemmas 14.2--14.3 for continuum laws.
\item
  Extract \(\nu_r\to\nu\) with \(E_\nu\tilde X^k\ge2^{-k}\).
\item
  Uniform integrability (Lemma 2.4(1) of R4) and the uniform trace-form modulus (Lemma 4.3 of R4: \(\|\Omega_T(\delta)\|_k\le C_TK\delta^{s'-1/k}\)) hold.
\item
  Rigidity constants \(C_r/H_r\to0\) pass to the limit by Lemma 2.10(4c), so all compactly local costs of \(\nu\) vanish.
\item
  The first assertion of Lemma 15.8 (Lemma 2.18), applied on one discrete sequence obtained by a diagonal argument, contradicts the positive moment.
\end{enumerate}

\emph{Lower bound} (\ensuremath{\ell}10469--10476; V4 F6) \textbf{{[}P-sk given C: Lemma 8.1; this note\textquotesingle s reading, ref. V11 (F9); written out in v2 (new in v2, V11){]}}. The comparison \(X_{[0,1]}\ge C\,D_h(\eta(0),\eta(1))\) uses the lower comparison at the cone\textquotesingle s marked point. It is obtained by a cut near the mark, as in Lemma 2.21\textquotesingle s lower bound across the mark.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Take the certificate realising \(X_{[0,1]}\), from \(\eta(0)=0\) to \(\eta(1)\), with range \(\Gamma=\eta([0,1])\). It exists by extraction of the discrete minimisers (Prop. 2.13(1)), with \(X\) and \(X^{\rm cl}\) identified (Theorem 2.5).
\item
  For \(\delta<|\eta(1)|\), apply A4(c)\ensuremath{^\circ} (Remark 1.7) to the reversal, with \(F''=B_\delta(0)\). This gives a cut point \(x'\in\partial B_\delta(0)\) and a piece \((\eta(1),x')\) with range in \(\Gamma\setminus B_\delta(0)\), a compact set away from \(0\). On such sets the chart lower bound of Theorem 2.22 holds, so
  \[X_{[0,1]}\ge C\,D(x',\eta(1))\ge C\Big(D(0,\eta(1))-\sup_{|w|=\delta}D(0,w)\Big).\]
\item
  Let \(\delta\to0\), using Lemma 8.1 (\ensuremath{\ell}3298--3302: \(\mathrm{diam}_{D_h}B_\varepsilon(0)\to0\)). This gives \(X_{[0,1]}\ge C\,D_h(0,\eta(1))\).
\item
  The tree\textquotesingle s A4(c) is proved directly in the cone coupling (Prop. 2.17), so the cut near \(0\) is available.
\end{enumerate}

\textbf{Lemma 3.4 (closure of the rigid class; R4 Lemma 4.4, V4 F3) {[}P given C for Prop. 3.3 and Prop. 15.1(2)--(4) through Lemma 2.10; ref. V7, V9{]}.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(P_{K_1}\) is compact.
\item
  \(\mathcal R\) is compact. Rigidity with \(C\in[C_-,C_+]\) passes to limits by Lemma 2.10(4c). (V7-5: R4 v1 cited Lemma 15.6(3) along continuum sequences.)
\item
  Every rigid \(\mu\in\mathfrak{FG}(K,s)\) with \(H(\mu)<\infty\) and \(q_0(\mu)=1\) lies in \(\mathcal R\). This uses Prop. 3.3, Lemma 2.6 of R4 with \((K',s',s'',\sigma)=(R_0,s,s/2,p)\), and \(K_1\ge4K_0\ge2R_0\).
\end{enumerate}

\textbf{Proposition 3.5 (disjointness \(F\cap\mathcal R=\emptyset\); \ensuremath{\ell}10577--10607; V4 F3, V7-5, V9-1, V10b F-19) {[}P given C: the shell tests of Prop. 16.4 and their strict slack on \(\mathcal R\) (\ensuremath{\ell}10578--10584); ref. V9 for the transfer; the joint form and the threshold are new here{]}.} Let \(F\) be the set of laws in \(P_{K_1}\) that fail the weaker shell tests. Then \(F\cap\mathcal R=\emptyset\). Moreover, every sequence in \(P_{K_1}\) converging to a law in \(\mathcal R\) eventually passes the weaker shell tests.

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The shell test \(T(m,M)\) (\ensuremath{\ell}10256--10264) is a conjunction. It requires:

  \begin{itemize}
  \item
    \begin{enumerate}
    \def\labelenumii{(\roman{enumii})}
    \tightlist
    \item
      an internal outer-circle connection of cost \(\le M\);
    \end{enumerate}
  \item
    \begin{enumerate}
    \def\labelenumii{(\roman{enumii})}
    \setcounter{enumii}{1}
    \tightlist
    \item
      a crossing lower bound \(\ge m\);
    \end{enumerate}
  \item
    \begin{enumerate}
    \def\labelenumii{(\roman{enumii})}
    \setcounter{enumii}{2}
    \tightlist
    \item
      the same statements for \(D\);
    \end{enumerate}
  \item
    one \(D\)-connection and one passage connection of cost \(\le M\) across the band.
  \end{itemize}

  Its upper parts allow an arbitrarily small extra cost in a fixed open margin. It carries \textbf{one} failure probability \(\varepsilon_0\).
\item
  By Lemma 2.19(a), \(\varepsilon_0\) is a Gaussian threshold. The cone tests on \(\mathcal R\) are required with failure \(<\varepsilon_0/(2T)\), \(T\) chosen first, and with strict slack in every component. Every \(\mu\in\mathcal R\) is rigid with \(C\in[C_-,C_+]\), so the constants \((m,M)\) can be chosen to achieve this uniformly over \(\mathcal R\) {[}C, \ensuremath{\ell}10578--10584{]}.
\item
  Let \(\mu_n\to\mu\in\mathcal R\) in \(P_{K_1}\). Lemma 2.12 (joint transfer) gives
  \[\limsup_nP_{\mu_n}(\text{fail weak }T)\le P_\mu(\text{fail strict }T)<\varepsilon_0/(2T).\]
  So \(\mu_n\) passes the weaker tests with the same single failure probability for large \(n\), and (16.2) converts this to the Gaussian threshold.
\end{enumerate}

V9-1 is resolved by step 3. V9 confirmed that separate transfers (Lemma 2.10(2) and (3)) would only bound the sum of the component failure probabilities. The overall status is \textbf{C}, through the cited shell-test facts.

\textbf{Lemma 3.6 (identification of scale-shifted limits; R4 Lemma 4.5, V4 F1, F4, V7-12) {[}P given C: Prop. 15.9; ref. V7{]}.} In the first-failure extraction (\ensuremath{\ell}10666--10686), let \(\mu_\infty=\lim_l\mu^{A_{j_l}}_{j_l}\) and \(a_l=A_{j_l}/A_{j_l-i}\in[R^{-i},R^i]\). Then:

\begin{itemize}
\tightlist
\item
  \(a_l\to1/q_i(\mu_\infty)\) along the whole extraction;
\item
  \(\mu^{A_{j_l-i}}_{j_l-i}\to G_i:=(\Phi_{2^{-i},1/q_i(\mu_\infty)})_\#\mu_\infty\), the source\textquotesingle s own-unit law, with \(b_i=2^{ip}q_i\) (V7-12);
\item
  \(G_i\in P_{K_1}\), and \(G_i\in\bar O\) (not \(O\); V4 F1) when the approximants lie in \(O\).
\end{itemize}

Since \(3\varepsilon<d(\mathcal R,F)\), \(\bar O\cap P_{K_1}\subset P_{K_1}\setminus F\). So these laws pass the weaker tests, which is assumption 2 of Prop. 2.20, read through Lemma 2.19(b) (V10b \S{}7.5).

\textbf{Lemma 3.7 (forward laws; R4 Lemma 4.6, V7-3; V9-8) {[}P given C: rigidity of the base laws (Prop. 2.20, Thm 2.22) and the rigidity transport of Lemma 3.2(3); ref. V9: "correct, and not circular"{]}.}

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \tightlist
  \item
    For record runs, \(\mu_{\rm rec}\in\mathfrak{FG}(1,s)\). \(H(\mu_{\rm rec})\le1\) follows directly from (17.13). Only rigidity needs Prop. 2.20 and Thm 2.22 (V9-8). The normalised forward laws converge to \(\lambda_{L'}\in\mathcal R\).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    At the failed level, the forward laws are handled in the same way.
  \end{enumerate}
\end{itemize}

Prop. 17.1 is proved here (Prop. 3.3), not cited (V9-8). The V4 F5 diagonal choice of record runs (\ensuremath{\ell}10650--10663) uses (17.13) with exponents \(t_l\ge s\) along the diagonal subsequence. Stated so \textbf{{[}P, ref. V4{]}}.

\textbf{Proposition 3.8 (Thm 17.3 in integer units; R4 \S{}1.3, V7-6, V9-5; V4 F7) {[}P for the framework and the joint extraction; P-sk given C for the identification \(\lambda=Cu^p\) (\ensuremath{\ell}10770--10812): dyadic rigidity along every subsequence (Prop. 17.2 with \S{}3.1), (13.12), (F3), Weyl; re-derived by V20 \S{}4{]}.} Put \(B_N=A_{j(N)}\), and let \(N_r\to\infty\) with \(u_r:=N_r/2^{j(N_r)}\to u\in[1,2]\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  By (17.12), the laws \(\mu^{B_{N_r}}_{(N_r)}\) satisfy Def. 1.4 of R4 with \((K,s)\). Along a subsequence they converge to a law in \(\mathfrak{FG}^{\mathbb N}(K,s)\), to which Section 15, Theorems 2.5--2.6 and Lemma 2.10 apply.
\item
  \textbf{Joint extraction (V9-5; new text, ref. V11).} The identification at \ensuremath{\ell}10770--10800 compares the unit-\(N_r\) data and the scale-\(j_r\) data \textbf{of the same \(\omega\)}. The unit-\(N_r\) law is not a push-forward of \(\mu_{j_r}\) on \ensuremath{\mathfrak{E}}, because the windows \(u_rJ\) are not stored. So the extraction must be joint.

  \begin{itemize}
  \tightlist
  \item
    The triple \(\big(F_{(N_r),B_{N_r}}(\omega),\ F_{j_r,B'_r}(\omega),\ u_r\big)\) is tight on \(\mathfrak E\times\mathfrak E\times[1,2]\), because each marginal is tight (Lemma 2.5 of R4; Prop. 2.4).
  \item
    Extract a weak limit and use a Skorokhod representation.
  \item
    The transfer theorem {[}C-ext: Kallenberg, FMP, 2nd ed. (2002), Thm 6.10; Thm 8.17 in the 3rd ed.{]} gives \(\omega_r\overset d=\omega\) with the pair equal to \((F_{(N_r)}(\omega_r),F_{j_r}(\omega_r))\) a.s. This is the argument of Theorem 2.5(i)--(ii), applied to the pair.
  \item
    Add to the data the countable \(u\)-dilations of the template and reference families: windows in \(\mathbb Q\cdot u^{\mathbb Z}\), heights in \(\mathbb Q\cdot2^{\mathbb Z/2}u^{\mathbb Z/2}\), and reference densities dilated by \(u^{\pm1}\), \(u^{\pm1/2}\). Also retain the triple \((C_{j_r},T_uC_{j_r},r_u(C_{j_r}))\) (\ensuremath{\ell}10780--10790).
  \end{itemize}

  The sample-by-sample comparison of \ensuremath{\ell}10770--10800 then runs on one space.

  \emph{Backgrounds} (V20 F4.1). The source compares the unit-\(N_r\) data with the background \(T_uC_{j_r}\) (fixed \(u\); \ensuremath{\ell}10788--10799), while the integer-unit data carry their own background \(T_{N_r}C=T_{u_r}C_{j_r}\). The two limiting backgrounds coincide. They have the same limiting contour \(u^{-1/2}B(u\cdot)\). The field, curve and contour components of \(T_vC\) are a.s. continuous in \(v\) at the fixed \(v=u\): the circle-average dilation \(r_v\) is a passage time of a Brownian motion with drift at a level fixed by \(v\), which is a.s. continuous in the level there, and \(c_v\) and the time change are continuous. The metric readouts are the measurable function \(D\) of the field, an identity of the fixed marginal law that passes to the limit.
\item
  \textbf{Identification {[}P-sk given C: dyadic rigidity along every subsequence (Prop. 17.2 with \S{}3.1), (13.12), (F3), Weyl; re-derived by V20 \S{}4{]}.} The local rule of the unit-\(N\) limit is \(\lambda D_h\) with \(\lambda=Cu^p\) (\ensuremath{\ell}10770--10812). Outline (V20 \S{}4.1--4.2):

  \begin{itemize}
  \tightlist
  \item
    the unit-\(N_r\) data are the scale-\(j_r\) data of the same \(\omega\), with time labels divided by \(u_r\) and the same costs, in units \(A_{j_r}=B_{N_r}\);
  \item
    in the limit, the unit-\(N\) spatial record is the dyadic record pulled back by the dilation \(r_u\), with costs unchanged; the background field is \(h^{(u)}=(h-c_u)\circ r_u+Q\log r_u\);
  \item
    dyadic rigidity gives \(F^{\rm dy}_U=C\,D_h(\cdot,\cdot;U)\), with \(C\) deterministic along the subsequence \(j_r\); (F3) and Weyl scaling give \(D_{h^{(u)}}(x,y;U)=u^{-p}D_h(r_ux,r_uy;r_uU)\); hence \(F_U(x,y)=C\,D_h(r_ux,r_uy;r_uU)=Cu^p\,D_{h^{(u)}}(x,y;U)\).
  \end{itemize}

  (17.18) concerns spatial records only. For them, window consistency (Lemma 2.10(0)) on \(\{\eta^{-1}(\bar U)\subset(-T,T)\}\), whose probability does not depend on \(r\), together with the truncation of R4 Lemma 2.8, handles the windows \(J\) (unit \(N\)) versus \(u_rJ\) (dyadic); this replaces the appeal to finite-band reconstruction at \ensuremath{\ell}10785--10787 (V20 F4.2). \(\lambda\) depends on the subsequence through \(u\); this dependence is removed only through Lemma 2.5 of R4 (V4 F7).
\end{enumerate}

The V4 F8 estimates ((17.19) and the uniform estimates from (17.12) and Lemma 14.2) are correct \textbf{{[}C, ref. V4{]}}.

\hypertarget{rn-section-19-from-the-cone-to-the-sphere}{%
\subsubsection{3.2 Section 19: from the cone to the sphere}\label{rn-section-19-from-the-cone-to-the-sphere}}

The source conditions the bilateral walk to an excursion and sews blocks (Lemma 19.1 \ensuremath{\ell}11420--11569; Lemma 19.2 \ensuremath{\ell}11614--11655; \S{}19.3 \ensuremath{\ell}11705--11754; Lemma 19.4 \ensuremath{\ell}11756--11776; Prop. 19.5 \ensuremath{\ell}11778--11873; \S{}19.5 \ensuremath{\ell}11875--11890). V5 found the formulas correct, with numerical confirmations (\S{}0.2), and three gaps: F2, F3, F5.

\textbf{Lemma 3.9 (what is reweighted; R4 Lemma 5.1, V5 F3, V7-15) {[}P given C: (19.5)--(19.6), (19.11); ref. V7{]}.} Let \(\omega_N\) be the walk increments on the block \([aN,bN]\) (\(N=2n\)), and \(\zeta=(\Theta,\mathcal P)\) the clock and the cuts. \(\zeta\) is independent of the walk under both laws, and
\[E^{\rm exc}[\Phi(\omega_N,\zeta)]=E^{\rm free}[f_N(\omega_N)\Phi(\omega_N,\zeta)]\]
for the block density \(f_N\) of (19.5). "Block-measurable passage data" means measurable functions of \((\omega_N,\zeta)\).

\textbf{Lemma 3.10 (excursion versions of Prop. 15.1 and Lemma 15.2; R4 Lemmas 5.2--5.4, Prop. 5.5; V5 F2, V7-14, V9-6) {[}Lemmas 5.2--5.4: P given C (Thm 13.2, {[}13, \S{}1.3{]} (v4)); Prop. 5.5: P-sk given C ((19.6), (19.11), local absolute continuity \ensuremath{\ell}8487); ref. V7, V9{]}.}

\begin{itemize}
\tightlist
\item
  \emph{Internal capture} (Lemma 5.2). A path in the full finite Mullin graph is a path of \(G_I\) under the conditions (13.2)--(13.3).
\item
  \emph{Representative closeness} (Lemma 5.3). Only Theorem 2.5(i)--(ii) apply verbatim (V7-14).
\item
  \emph{Interior capture} (Lemma 5.4). It holds away from the root, using Lemma 3.11.
\item
  \emph{Prop. 5.5.} Every a.s. conclusion of Prop. 15.1 and of Theorem 2.6 (interior clause) for the free block data transfers to the excursion block \([\delta N,(1-\delta)N]\), in units \(N\) (Prop. 2.4). The free limit of the block data is \textbf{the image of a law in \(\mathfrak{FG}^{\mathbb N}(K,s)\) on an enlarged \ensuremath{\mathfrak{E}}}, not itself an element of \(\mathfrak{FG}^{\mathbb N}\) (V9-6). It is first-generation by (17.12).
\end{itemize}

\textbf{Lemma 3.11 (root fibre; R4 Lemma 5.6, V5 F5) {[}P given C: {[}34, Thm 1.1{]}; {[}13, Lemma 8.11{]} (v4; checked, V12); ref. V7{]}.} (19.13), \(\eta^{-1}(q)=\{0,1\}\) (\ensuremath{\ell}11606), follows from the properness of whole-plane space-filling SLE\(_8\) together with the area time change, and gives (19.20).

\emph{Other V5 items.}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Item
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Content
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Status
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
F1 & Lemma 19.1 is correct. At \ensuremath{\ell}11488--11489 the tail is stretched-exponential, \(e^{-cN^{1/2}}\), not exponential; it is still \(o(N^{-3})\) & cosmetic edit \\
F4 & Lemma 19.2 correct, modulo F2, F3 and the external citation & correct \\
F6 & Lemma 19.3 is correct but unused; the "down to block length 1" claim is (19.6) & correct, unused \\
F7--F11 & excursion invariance principle, endpoint diameters, Lemma 19.4 (exhaustive check \(n\le7\)), Prop. 19.5 (given F2), \S{}19.5 & correct \\
F12 & Section 19 uses only the conclusions of Thm 17.3: \(B_N\to\infty\), joint extraction with all local certificate data, deterministic \(\lambda\in[C_-,2^pC_+]\), (17.19) & recorded. The joint extraction is supplied by Prop. 3.8(2) \\
\end{longtable}

The GHP conclusion of Prop. 19.5 is therefore \textbf{P-sk given C}: Section 19\textquotesingle s formulas (ref. V5), Lemmas 3.9--3.11, Thm 17.3 as repaired in Prop. 3.8, and the trust base of \S{}4.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{rn-trust-base}{%
\subsection{4. Trust base}\label{rn-trust-base}}

The conclusion, GHP convergence of spanning-tree-decorated maps to the \(\sqrt2\)-LQG sphere through Theorems 1.10 and 2.22, Section 17 and Section 19, rests on the items below. "Not re-checked" means that no fragment or review of this project opened the source or reference to confirm the statement.

\textbf{End-to-end estimate.} An AI referee (V11) puts the probability that the tree half is correct, after the corrections applied in version 2, at 0.5 (plausible range 0.4--0.6); this is its subjective estimate, not re-estimated here. Its reasons: every item of this note that it checked holds, or holds after cosmetic or minor edits, and it puts about 0.9 on the note\textquotesingle s own reasoning. The remaining risk lies in the trust base (long source arguments that are cited but were never re-derived, and external citations that no review re-checked); it puts the chance that the trust base holds as used at about 0.55, giving about 0.5 overall (V11 \S{}5).

\textbf{Update by V19 and V20 (version 2.2).} After checking the external citations, V12 raised this figure to about 0.55 (range 0.52--0.58; V12 \S{}5). V19 re-derived the Section 8 arguments of \S{}4.2 and V20 the Section 15 arguments and the identification \(\lambda=Cu^p\); their per-item figures are in \S{}0.4.

\begin{itemize}
\tightlist
\item
  V19: tree half 0.55 \ensuremath{\to} \ensuremath{\approx} 0.60 (range 0.55--0.65); bipolar note 0.35 \ensuremath{\to} \ensuremath{\approx} 0.38 (range 0.33--0.43).
\item
  V20: tree half 0.55 \ensuremath{\to} \ensuremath{\approx} 0.59 (range 0.50--0.65); bipolar note 0.35 \ensuremath{\to} \ensuremath{\approx} 0.38 (range 0.30--0.45).
\item
  Each applies only about half of its raw update, because it is an instance of the same AI system as the earlier referees and its errors are correlated with theirs.
\end{itemize}

Taking V19 and V20 together, the end-to-end estimates are about 0.6 (tree half) and about 0.4 (bipolar); all referees are instances of one AI system, so these are not independent confirmations. The remaining risks that the two reports name and that neither re-derived are: the shell-test slack (\ensuremath{\ell}10578--10584, statement only), the local-readability and fibre citations, the C paragraphs of Lemmas 15.2 and 15.4, and X2 inside Lemma 1.18 (V19 \S{}6.2, V20 \S{}7).

\textbf{Update by V21--V23 and the external reviews (version 2.3).}

\begin{itemize}
\tightlist
\item
  V21 checked the trust-base proofs CS and GN (probabilities 0.80 and 0.88, \S{}0.4). With them, the labelled frontier arcs, the transfer of {[}3{]} and the record statement of {[}13, L. 8.8{]} are P given C (\S{}4.1), GHS Lemmas 3.11, 3.13, 3.14 are proved (they are used only by the bipolar note), and the theorem numbers are confirmed (\S{}4.1).
\item
  V23 re-derived Lemma 1.18 and the interfaces of Prop. 1.19 blind and found no error; X2 is now proved (Remark after Def. 1.1(4)). Its estimate: tree half \ensuremath{\approx} 0.60 \ensuremath{\to} \textbf{\ensuremath{\approx} 0.62} (range 0.55--0.67); bipolar note \ensuremath{\approx} 0.40 \ensuremath{\to} \textbf{\ensuremath{\approx} 0.41} (range 0.35--0.46), again applying about half of the raw update. The tangent and forcing steps are no longer the main residual risk (V23 \S{}9).
\item
  V22 re-read \S{}3.1 and the verbatim rows for the bipolar model: bipolar note end to end \textbf{\ensuremath{\approx} 0.41} (range 0.33--0.47).
\item
  \textbf{Combined internal estimates, end to end: \ensuremath{\approx} 0.62 (tree half) and \ensuremath{\approx} 0.41 (bipolar note)}, per V22 and V23.
\item
  \textbf{External figures} (final, after each reviewer\textquotesingle s second pass; both read only the source and the two notes, version 2.2, and concern mainly the bipolar note). ChatGPT (cross-vendor): bipolar main theorem true 85\%; bipolar proof correct given this note 50\%; end to end including this note\textquotesingle s trust-base risk \ensuremath{\approx} 35\%. Claude Fable 5.2: theorem true 0.97; proof correct given this note \ensuremath{\approx} 0.6 (0.45--0.72); repairable without a new idea \ensuremath{\approx} 0.8; unconditional 0.15--0.2. Neither gives a figure for the tree half alone. Neither found a fatal or serious error.
\end{itemize}

\textbf{Caution.} All internal referees (V1--V23) and the authors of the notes and fragments are instances of one AI system. Their agreement is not independent confirmation, and the estimates above are subjective. The two external reviews are the only checks from outside that system (Fable is another model of the same vendor), and they did not see the fragments or the scripts.

The remaining risks named by V19--V23 and not re-derived are: the shell-test slack (\ensuremath{\ell}10578--10584, statement only), the C paragraphs of Lemmas 15.2 and 15.4, the Section 15 kernel construction and the local-kernel interface of the models, \(\lambda=Cu^p\), and the residual readability and fibre citations of \S{}4.1 (V23 \S{}9).

\hypertarget{rn-external-literature-results}{%
\subsubsection{4.1 External literature results}\label{rn-external-literature-results}}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Where used
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Status
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{Local readability}: {[}8{]} Contreras Hip--Gwynne, Lemma 3.7 (not needed since version 2.3, CS \S{}1.2; v2.7, O-93); {[}24{]} Gwynne--Miller--Sheffield, Lemma 2.4; {[}3{]} Benoist, Def. 2.11, Prop. 3.3; {[}18{]} Gwynne--Holden--Sun (survey), (4.3). Cells, orientation and frontier boundary lengths are determined by the fields in \(U\) (\ensuremath{\ell}9047--9062) & A1(a) and the locality of Theorem 2.6 (Lemma 3.7(ii) of R4); hence A1, A2 and the singleton order for the tree (Prop. 2.16) & \textbf{C, checked against arXiv versions (V12): {[}24, L. 2.4{]} (v3) gives oriented traversals from \(\hat h\) on \(B_\delta(U)\), for all \(\kappa'>4\); {[}8, L. 3.7{]} (arXiv v1; published numbering unverified) gives the Poisson cells \(\subseteq U\) as sets, for a whole-plane GFF, and transfers routinely to the cone; {[}18, (4.3){]} (v2 p. 35) is (15.2) verbatim; {[}3, Prop. 3.3{]} gives the frontier length as a \emph{deterministic constant multiple} of the \((\gamma/2)\)-chaos of the 5/4-Minkowski content, in the chordal zipper, transferred to whole-plane flow lines by local absolute continuity ({[}18{]} v2 p. 33). Locality of the labelled frontier arcs is not in any cited statement; up to version 2.2 it was a P-sk step (proof of {[}24, L. 2.4{]}; {[}13{]} v4 p. 147)} (R4 \S{}7 item 1; V10b \S{}9.3; registry). \textbf{Version 2.3: the two routine adaptations are P given C} (CS, ref. V21): CS Theorem 1.0 (traversals, cells, the four labelled arcs, their lengths and increments are \(\mathcal G_U\)-measurable, at \(\kappa'=8\) and \(12\)) and CS Theorem 2.0 (the transfer of {[}3, Prop. 3.3{]} to whole-plane flow lines). CS \S{}1.2 proves the cell statement directly, so {[}8, L. 3.7{]} is no longer needed. Residual C: the identification of the DMS length with \(C\Phi\) on whole-plane flow lines ({[}18{]} v2 pp. 33, 35); Theorem 2.0(c) is a definition (CS Def. 2.1) plus this cited identification, not a proof (V21); SS13 L. 3.9 was not re-read. CS Step 2\textquotesingle s forward reference to CS Lemma 4.3(b) is inessential and removable (V21). The projected chart output of R4 Lemma 3.7 (last paragraph) remains a separate C item \\
\textbf{DMS fibre facts BF1--BF5}: {[}13{]} Duplantier--Miller--Sheffield, \S{}1.3 (arXiv v4, pp. 20--23), Fig. 1.6, fn. 2, Prop. 1.6, Lemma 8.15; with {[}10, \S{}4.1.2{]} & seam coincidence, Theorem 2.6, Lemma 2.18 (singleton fibres), properness & \textbf{C}. V3 \S{}3.3 and V5 F2 re-read the source\textquotesingle s summary (\ensuremath{\ell}8471--8505), not {[}13{]} itself. V7-9 corrected BF1\ensuremath{{}^{\prime}}. Seam coincidence was tested numerically (\S{}0.2). \textbf{Checked against {[}13{]} v4 by V12}: Fig. 1.6 and fn. 2 (p. 22), Prop. 1.6 (p. 23), Lemmas 8.9, 8.14, 8.15 (pp. 143--148; Section 8 assumes \(\kappa'\in(4,8]\)). BF1\ensuremath{{}^{\prime}} agrees with {[}13{]}\textquotesingle s own exclusion of \(t=0,T\). The mixed-class exclusion is sketched in {[}13{]} (fn. 2), and is standard for independent coordinates (\(\gamma=\sqrt2\)). \textbf{Version 2.3} (CS, ref. V21): BF2 at fixed times and at the times of an independent Poisson process is \textbf{P given C} (CS Lemma 3.7, from (I3), (D) and re-rooting, without {[}13, L. 8.15{]}); the record statement in the proof of {[}13, L. 8.8{]} is \textbf{P given C} (CS Theorem 4.0, Cor. 4.6, with the no-loop Lemma 4.2, absent from {[}13{]}). The latter uses a pathwise reading of (BM) = {[}13{]} v4 Thm 1.9 and L. 8.2: a.s. \(L_t\) is finite for every \(t\) and \(t\mapsto L_t\) is continuous. This reading is an explicit C item (V21). The other fibre facts remain C (statements of {[}13{]}) \\
{[}13{]} normalisations: Def. 4.10 and Prop. 4.13 (cone law), \textbf{Lemma 8.11} (v4 p. 144; transience for \(\kappa'>4\), citing {[}33{]}) (properness of whole-plane space-filling SLE\(_8\)) & Lemma 2.14(a), Lemma 3.11 & \textbf{C}; Def. 4.10 and Prop. 4.13(i) confirmed (v4 pp. 79--80) and the properness pointer corrected (V12) \\
\textbf{GM}: {[}23{]} Gwynne--Miller, and Thm 3.5 of the source (\ensuremath{\ell}734--758): existence, locality, Weyl and affine rules, uniqueness of geodesics; (R1)--(R4), (F1)--(F3) & all of \S{}1 & \textbf{C}. The registry records "GM" as checked against its use. V4 found the three external inputs it examined correct \\
\textbf{DG}: {[}10{]} Ding--Gwynne, Thm 1.6 and \S{}4.1.2 (volume growth (13.4)) & Lemma 14.1 \ensuremath{\to} record scales (assumption 1 of Prop. 2.20) & \textbf{C}; registry: checked against its use (V4) \\
\textbf{Bhatia--Kavvadias} {[}6{]}, arXiv:2512.09219v2: strong confluence (R5) & Prop. 8.15 (Step 0) & \textbf{C, checked by V19 against arXiv:2512.09219 (listing updated 2026-08-24)}: Prop. 6 states that a.s., simultaneously for all geodesics \(P\) and \(0<s<t<T\), every geodesic between points \(\delta\)-close to \(P(s),P(t)\) contains the restriction of \(P\) to \([s+\varepsilon,t-\varepsilon]\); whole-plane GFF, \(\gamma\in(0,2)\). This is the source\textquotesingle s countable-dense-pair assertion. V4 checked that it covers \(\gamma\in(0,2)\). Its refereeing status was unknown to V4 \\
{[}24, \S{}2.1.3, Lemma 2.4{]}: imaginary-geometry inputs (R6), and its \(\kappa'\)-range & Lemma 8.24, only for a nontrivial order. \textbf{Not used for trees} & \textbf{C (range checked, V12: every \(\kappa'>4\))} \\
{[}34{]} Miller--Sheffield, Thm 1.1 and p. 49 & Lemma 3.11, Lemma 3.9 & \textbf{C} \\
{[}36{]} Mullin; Bernardi {[}4{]} for the explicit form (V3 F1) & the encoding of Section 13 & \textbf{C}. The bijection was checked numerically for \(n\le5\) (V3) \\
Standard probability: Billingsley, \emph{Convergence of Probability Measures}, 2nd ed. (1999), Thm 5.1 (p. 59; Prokhorov, direct half; Thm 5.2 is not needed) and Thm 6.7 (p. 70; Skorokhod representation); Kallenberg, \emph{Foundations of Modern Probability}, 2nd ed. (2002), Lemma 3.22 (randomization), Thm 4.30 (Skorokhod coupling), Thm 6.10 (transfer) (3rd ed. 2021: Lemma 4.22, Thms 5.31, 8.17); Kechris (1995) Thm 21.10 (Lusin), with Thm 18.1 (Jankov--von Neumann) and \S{}14.C (Souslin) for Lemmas 1.16(f), 1.18(b), numbers not re-checked; for (15.17), M\"{o}rters--Peres (2010) Lemma 5.24 with Thm 5.15 and Ex. 5.16, extended in GN \S{}2.3 {[}P-sk given C{]} & Theorem 2.5, Prop. 3.8(2), Def. 2.1, Lemmas 1.16, 1.18, 2.2 & \textbf{C; numbers confirmed} (GN \S{}2.1, V21 T-1). Only Billingsley was read in the book. The Kallenberg and Kechris 21.10 numbers rest on published citers (secondary); M\"{o}rters--Peres on the authors\textquotesingle{} posted PDF. RN\textquotesingle s former "Lemma 4.22" was the 3rd-edition number and is corrected to Lemma 3.22 (2nd ed.) \\
Random closed sets (X2): Fell compactness, Effros = Borel, Fell = PK in LCSH spaces & Lemmas 1.16, 1.18, 2.10 & \textbf{P} (version 2.3): proved in the Remark after Def. 1.1(4), by the one-point compactification (V23 \S{}4, V23-2) and GN \S{}2.2. Up to version 2.2 this row was C. For reference, the numbers found are Matheron 1975, Thm 1-2-1 and Beer 1993, Thm 5.1.5 (compactness), Molchanov 2017 (2nd ed.), Thm C.7 or Beer 1993, Thm 5.2.10 (Fell = PK), all secondary (GN \S{}2.1) \\
GFF facts (C-ext): Markov property (zero-boundary and whole-plane with circle normalisation), Cameron--Martin, conformal invariance of the zero-boundary GFF, affine invariance of the whole-plane GFF modulo constants & Lemmas 1.2, 1.3, 1.14, 1.18; Lemma 2.14 & \textbf{C} (standard) \\
\end{longtable}

\hypertarget{rn-source-statements-used-but-not-re-proved-here}{%
\subsubsection{4.2 Source statements used but not re-proved here}\label{rn-source-statements-used-but-not-re-proved-here}}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Source statement
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Where used
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Who has read it
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{Cor. 8.6, first (upper) assertion, and Lemma 8.5 in its upper form} & Prop. 2.20 step 5 (\(C<\infty\) for the tree). It runs before \(C<\infty\) is known, so it uses A4(d) \textbf{unconditionally} (Prop. 2.17; Prop. 2.17\_bp), and boundary connections between all pairs of points of the outer circle (T(m,M)(i), \ensuremath{\ell}10256--10258) (V19-2) & re-derived by V19 (blind plan + line-by-line), no error. R1b re-proved only the lower form \\
\textbf{Prop. 8.31 and Lemma 8.32} & Prop. 2.20 step 1 (case 2; \S{}17) & re-derived by V19 (blind plan + line-by-line), no error; V10b checked the arithmetic and the logic \\
Prop. 8.15 (\ensuremath{\ell}3967--4033) & Prop. 1.19 Step 0 & re-derived by V19 (blind plan + line-by-line), no error; V6 checked the hypotheses \\
Prop. 8.26 (\ensuremath{\ell}4564--4678) & Prop. 1.19 Step 4 & singleton case re-derived by V19 (blind plan + line-by-line), no error; V2 independently (G11, order of constants). \textbf{The order-dependent case was not checked {[}X{]}}; it is not needed for trees \\
Lemma 8.12 (\ensuremath{\ell}3718--3846) as Lemma 1.11; Lemmas 8.8, 8.10, 8.11, 8.13 & \S{}1 & re-derived by V10a \\
Lemmas 8.16, 8.17, 8.19, 8.20, 8.22 & Prop. 1.19 & re-derived by V2; Lemmas 8.19 and 8.20 also by V19 (blind plan + line-by-line), no error \\
Lemma 8.4 (second paragraph), Lemma 8.1 & \S{}\S{}1--3 (Lemma 8.1: Lemma 2.21, Prop. 3.3) & read by V6, V10b \\
Section 13: (13.7), properness, cell disk topology, the covariance (13.12) & \S{}\S{}2--3 & not re-opened (V10b \S{}11, V9 \S{}7), except: cell disk topology at \(\kappa'=8\): {[}10, \S{}4.1.2{]}, {[}24, \S{}2.1.3{]} (checked, V12); properness: {[}13, Lemma 8.11{]} (checked, V12) \\
Section 15 first-generation statements: Prop. 15.1, Lemma 15.3, Lemma 15.4 (including (2) and templates of negative level), Props 15.5, 15.9 & \S{}2 & V3 and V4 read them; V10b re-derived Prop. 15.1; no error beyond the listed F-items. Props 15.5 and 15.9 re-derived blind by V20 (\S{}\S{}1--2): match; findings minor or cosmetic (F1.1--F1.5, F2.1--F2.3) \\
Shell tests of Prop. 16.4 and their strict slack on \(\mathcal R\) (\ensuremath{\ell}10578--10584) & Prop. 3.5 & statement only \\
Identification \(\lambda=Cu^p\) (\ensuremath{\ell}10770--10812) & Prop. 3.8(3) & re-derived by V20 \S{}4 (blind plan + line-by-line), correct, including the sign of the exponent; now P-sk given C (dyadic rigidity along every subsequence). V9 could not check it \\
(19.5), (19.6), (19.11) and the formulas of Section 19 & \S{}3.2 & V5, with numerical checks \\
(15.20) & Theorem 2.5 & V7 \\
\end{longtable}

The FK half of the source is \textbf{not covered by this note {[}X{]}}. That includes the FK-specific inputs named in R1 \S{}7, such as Thm 7.13, Prop. 7.11 and Prop. 9.8.

\hypertarget{rn-steps-written-for-this-note-and-seen-by-one-independent-referee}{%
\subsubsection{4.3 Steps written for this note and seen by one independent referee}\label{rn-steps-written-for-this-note-and-seen-by-one-independent-referee}}

These items are marked "new". The steps are short. In version 1 each had been checked only by the author of this note. Since then each has been seen by exactly one independent referee, V11, with the verdict given (V11 \S{}2):

\begin{itemize}
\tightlist
\item
  Lemma 1.9 (countable cut class): correct. Its role is now stated after the lemma.
\item
  The mesh versions of Lemmas 1.13 and 1.15, and the containments for \(\mathbb A^\sharp\): correct, also verified numerically by V11. \(\varepsilon\) in Lemma 1.15(a) is now rational.
\item
  The write-up of Lemma 1.16: correct with a fixable gap. Part (c), part (e) and the kernel paragraph were completed in version 2.
\item
  The combination step of Lemma 2.12: correct.
\item
  Def.--Lemma 2.15: correct.
\item
  The constant factors in Lemma 2.19(b): correct. V10b\textquotesingle s lower factor is invalid (conflict K18).
\item
  The joint extraction in Prop. 3.8(2): correct.
\item
  The convention \(i_1\) = final index in the proof of A4(b): correct, and needed.
\item
  The lower bound at the mark in Prop. 3.3: correct with a fixable gap. The cut is written out in version 2.
\end{itemize}

Each of these items has been seen by one referee only. The text added in version 2 to carry out V11\textquotesingle s corrections (marked "new in v2, V11") has been checked only by the author of this note. The text added in version 2.2 to carry out the corrections of V19 and V20 (labelled "V19-n" or "V20 Fn.m") follows those reports; its integration has been checked only by the author of this note. The same holds for the text added in version 2.3 (labelled "V21 \ldots", "V22 \ldots", "V23-n"; CS and GN are cited, not copied).

\emph{Single-referee items added in version 2.3.}

\begin{itemize}
\tightlist
\item
  CS (the four continuum steps) and GN (GHS lemmas, theorem numbers, \S{}\S{}2.2--2.3) have been checked by one referee, V21.
\item
  Lemma 1.18 and the interfaces of Prop. 1.19 have been re-derived by V23, in addition to V8 and V6; the X2 proof (V23 \S{}4) and the measurable selection (V23-1) have been seen by V23 only.
\item
  \S{}3.1 and the rows of \S{}2 that the bipolar note uses verbatim have been re-read for the bipolar model by V22 only.
\end{itemize}

\emph{Text added in version 2.4.} The corrections 20--36 of the external verification protocol (packets R-A1--R-A3 of \S{}1, read by ChatGPT and Claude Opus) are marked "v2.4, O-n". They were written by the author of this note and are pending the protocol\textquotesingle s differential re-reading (step 4).

The items that version 1 listed as checked by a single referee have since also been checked by V11: A4(b),(c) for the tree and the threshold transfer (proposed by V10b; V11 F8, F-S1 to F-S3), and Lemma 2.10 (V9; V11 F-S4).

\hypertarget{rn-what-the-verification-does-not-certify}{%
\subsubsection{4.4 What the verification does not certify}\label{rn-what-the-verification-does-not-certify}}

\textbf{This verification does not certify that the published versions of {[}8{]} and {[}13{]} (only their arXiv versions were checked, V12) prove what the source attributes to them, nor the two adaptations that no cited statement contains (locality of the labelled frontier arcs; transfer of {[}3{]} to whole-plane flow lines; written out in CS and checked by one referee, V21, which leaves the identification of {[}18{]} v2 pp. 33, 35 as C), nor that the other cited literature proves what the source attributes to it, that the long Section 8 and Section 15 proofs read but not rewritten here contain no error beyond those that AI referees found (V19 and V20 re-derived several of them, \S{}4.2, and V23 Lemma 1.18 and Prop. 1.19; they are instances of the same AI system as the earlier referees), or anything about the FK half; no part of it has been checked by a human referee. The two external reviews (ChatGPT, Claude Fable 5.2) are AI reviews that read only the source and the notes.}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{rn-gap-table}{%
\subsection{5. Gap table}\label{rn-gap-table}}

Status: \textbf{P} = repaired by a proof (P-sk where so marked); \textbf{C} = reduced to a cited statement (\S{}4); \textbf{X} = open. "---" in the Repair column means no repair was needed: the item is correct, cosmetic, or a scope remark.

\hypertarget{rn-section-8-v1-v2-r1-v6-v8-v10a}{%
\subsubsection{5.1 Section 8 (V1, V2, R1, V6, V8, V10a)}\label{rn-section-8-v1-v2-r1-v6-v8-v10a}}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Gap
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Source lines
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Content
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Repaired in
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Status
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
V2 G1 & \ensuremath{\ell}3331 & Def. 8.2 not a closed list & Def. 1.1, Def. 1.5 & P \\
V2 G2 / V1 HH6 / G-8.28 & \ensuremath{\ell}4709--4711, 4758 & 8.14 must be re-applied to the tangent, with the tangent\textquotesingle s labels & Prop. 1.19 Steps 1--3 & P \\
V2 G3 & \ensuremath{\ell}3967--4033 & product structure under limits & Lemma 1.18 Step 4; trees: Theorem 2.9 & P (given C-ext; X2 is P since v2.3) \\
V2 G4(a)--(c) & \ensuremath{\ell}3718--3846, 4657--4665 & Lemma 8.12 scope: law, enlarged kernel, geometry & Lemma 1.11; Prop. 1.19 Step 5 & P given C \\
V2 G5 & \ensuremath{\ell}4488--4495 & cut at first/last visit & A4(c); Lemma 1.12; Prop. 1.19 Step 8 & P \\
V2 G6 & \ensuremath{\ell}3999--4003 & Hausdorff attainability & Lemma 1.18(b) & P \\
V2 G7 & \ensuremath{\ell}4062--4081 & exterior patch must be bounded & Prop. 1.19 Step 7 & P \\
V2 G8, G10, G12 & \ensuremath{\ell}4125--4234, 4441--4521, 4796--4812 & no error & --- & C (re-derived by V2; G8, Lemma 8.19, also by V19) \\
V2 G9 (i)--(iii) / R1 X7 & \ensuremath{\ell}4386, 4669--4672 & Lemma 8.20 small defects & \S{}1.11 edits (i), (iii) (edit (ii) withdrawn in v2.9, O-117: the source\textquotesingle s closed cores and (R4) are kept); \S{}1.10 item 7 & P \\
V2 G11 & \ensuremath{\ell}4564--4678 & order of constants in Prop. 8.26 & \S{}1.10 & P (non-order case; singleton case re-derived by V19); order-dependent case \textbf{X} \\
V2 G13 & \ensuremath{\ell}4813--4824 & scope: constants may depend on the subsequence & Theorem 1.10, Theorem 2.22 statements & recorded \\
V2 C1 / V6 C-6 / V10a F9 & -- & notation clashes & Conventions; \S{}1.11 & P \\
V1 HH1 & \ensuremath{\ell}3529--3545 & common versions, affine rule under conditioning & A3(a),(b); Remark 1.6(d); (H2) & P (trees: Prop. 15.9(4), C) \\
V1 HH2 & \ensuremath{\ell}3557 & imaginary buffer inside \(S\) & A1(a); (H2); trees: Prop. 2.16 & P (abstract); C (trees) \\
V1 HH3 & \ensuremath{\ell}3618 & period invariance; independence of fields & Def. 1.1(3) & P \\
V1 HH4 & \ensuremath{\ell}3886--3897 & annulus transfer and equal constants assumed & Lemma 1.11; Remark 1.6(c) & P (derived) \\
V1 HH5 & \ensuremath{\ell}3967--4003 & closure under joint extraction & Lemma 1.18 & P \\
V1 HH7 & \ensuremath{\ell}4566--4569 & no real-field buffer & A1(a); Remark 1.6(b) & P \\
V1 HH8 & \ensuremath{\ell}4694--4704 & hypotheses (a)--(d) of Prop. 8.28 & Prop. 1.19 Steps 4--9 & P given C \\
V1 G-8.9a & \ensuremath{\ell}3602--3629 & restrict Lemma 8.9\textquotesingle s last clause & \S{}1.11 & C (harmless) \\
V1 G-8.12a/b/c & \ensuremath{\ell}3557, 3719--3729, 3836--3840 & buffer; "2C2N"; only probability \(\to1\) off \(G_V\) & A1(a); Lemma 1.11 & P \\
V1 G-8.14a--d & \ensuremath{\ell}3894--3965 & paths; law; windows; extractions & Prop. 1.17; Lemma 1.15(b) & P \\
R1 X1 & \ensuremath{\ell}3494--3502, 3940--3962 & continuum Cor. 8.6(2), Prop. 8.14 & Lemma 1.12; Prop. 1.17 & P \\
R1 X2 & -- & Fell/PK facts & Remark after Def. 1.1(4); \S{}4.1 & P (v2.3; V23 \S{}4, GN \S{}2.2) \\
R1 X3 & -- & A5 sketches & Lemma 1.18 & P \\
R1 X4 & -- & Lemmas 8.8, 8.10--8.12; Prop. 8.26 order case & Lemma 1.11; \S{}1.11 & C (re-derived by V10a); order case \textbf{X} \\
R1 X5 & -- & references (R1)--(R6) & \S{}4.1 & C; \(\kappa'\)-range checked (V12) \\
R1 X6 & -- & one-sentence fixes in 8.14 & Prop. 1.17 & P \\
R1 X8 & -- & model obligations & \S{}2 & see \S{}5.2 \\
R1 M5 & -- & A5 for the model & deleted (Lemma 1.18) & P \\
V6 G-1 & R1 Rem. 2.3(iv) & A2 passes, so A5 is a lemma & Lemma 1.18; conflict K1 & P \\
V6 G-2 & -- & continuum 8.6(2) and 8.14 needed & Lemma 1.12; Prop. 1.17 & P \\
V6 G-3 & -- & write Rem. 2.3 out; do not use \(\mathrm{len}_{D_{h_k}}\) & Lemma 1.18 Steps 5, 9 & P \\
V6 C-1 & -- & order of constants & \S{}1.10 & P \\
V6 C-2 & -- & "support" \ensuremath{\to} \(\bar B_{4r}(z)\) in \(\mathrm{Err}_N\) & Prop. 1.19 Step 6 & P \\
V6 C-3 & -- & auxiliary record at the genuine order & Prop. 1.19 Step 5 & P \\
V6 C-4 / V10a F14 & \ensuremath{\ell}3562--3563 & affine invariance of \(\rho\) & Lemma 1.2 & P (C-ext) \\
V6 C-5 & -- & countable class for A4(c) & A4(c); Lemma 1.9 & P \\
V6 C-7 & -- & no real buffer \ensuremath{\Leftrightarrow} every real buffer & Remark 1.6(b) & P \\
V6 C-8 & -- & \(D\) under \(G^R\) is the whole-plane metric & Conv. 1.4(c); Step 0 & P \\
V6 C-9 & -- & Step 1 partly optional & Prop. 1.19 Step 1 remark & P \\
V8 G-1 & R1b \S{}3.9 & measurability of \(\mathrm{Sat}^\delta_{\rm core}\) (X-meas) & Lemma 1.16 & P-sk \\
V8 G-2 & R1b Rem. 1.3 & cuts centred at random points & Lemmas 1.13, 1.15 (mesh); Lemma 1.9 & P (new) \\
V8 C-1 & R1b \S{}3.7 & case \(k_*=0\) & Prop. 1.17(i) step 5 & P \\
V8 C-2 & R1b Lemma 3.4(b) & countable family \(\bigcup_R\Phi_R\) & Lemma 1.14(b) & P \\
V8 C-3 & R1b Lemma 4.2 & \(\overline{U_j}\subset B_n\) & Lemma 1.3; Lemma 1.18 Step 4 & P \\
V8 C-4 & R1b Lemma 4.3 Step 5 & Markov decomposition on \(B_n\cap\phi^{-1}B_n\) & Lemma 1.18 Step 5 & P \\
V8 C-5 & R1b \S{}5 item 7 & placement of the envelope is Prop. 8.26\textquotesingle s job & \S{}1.6 Placement; conflict K14 & P \\
V8 C-6 & -- & keep the name 8.14\ensuremath{{}^{\prime}}; ratio 8/3 & \S{}1.6 & P \\
V8 C-7 & R1b Rem. 1.4 & connectedness vs zero cost & after Lemma 1.8 & P \\
V8 C-8 & -- & 8.30\ensuremath{{}^{\prime\prime}} \ensuremath{\to} 8.30\ensuremath{{}^{\prime}}; statuses; (F1) for non-connected \(U\) & Theorem 1.10; Conv. 1.4(c) & P \\
V10a F1 & \ensuremath{\ell}3718--3719 & open hypothesis list of Lemma 8.12 & Lemma 1.11 (H1)--(H6) & P (statement) \\
V10a F2 & R1 \S{}6 Step 5 & \(\tilde{\mathbf K}^\infty\) does not satisfy A3(b) & Prop. 1.19 Step 5 item 3 & P \\
V10a F3 & \ensuremath{\ell}3873--3876 & lower-constant localisation & Lemma 1.15(a) & P \\
V10a F4 & \ensuremath{\ell}3859--3871 & constants across domains & Lemmas 1.14--1.15 & P \\
V10a F5 & \ensuremath{\ell}3841--3842 & constants depend on \((V,K)\) and the order weights & Lemma 1.11; \S{}1.10 & P \\
V10a F6, F7 & \ensuremath{\ell}3864--3868 & countable reduction; A1(a) uncited & Lemma 1.14(c),(d) & P \\
V10a F8 & \ensuremath{\ell}3734, 3739 & \(H(z,r):=h_{8r}(z)\) & Lemma 1.11 & P \\
V10a F10 & \ensuremath{\ell}3808 & (8.7) with roles swapped & Prop. 1.19 Step 5 & P \\
V10a F11 & \ensuremath{\ell}3632, 3841 & order of \(T\) & \S{}1.10 item 5 & P \\
V10a F12 & \ensuremath{\ell}3633 vs 3747 & larger compact in Lemma 8.10 & \S{}1.11 & P \\
V10a F13 & \ensuremath{\ell}3570--3591 & coupling in Lemma 8.8 & \S{}1.11 & P (one sentence) \\
R1b X-meas & R1b \S{}3.9 & measurability & Lemma 1.16 & P-sk \\
R1b C-ext & R1b \S{}6 & GFF facts & \S{}4.1 & C \\
V19-1 & -- & Cor. 8.6(1), Prop. 8.31 and Lemma 1.11 are used before \(C<\infty\); Lemmas 1.14--1.16 are stated under \(C<\infty\) & Prop. 2.20, "Use before \(C<\infty\)" & P (scope sentence) \\
V19-2 & \ensuremath{\ell}3482--3488, 10256--10258 & Cor. 8.6(1) needs unconditional A4(d) and all-pairs outer-circle connections & \S{}1.11 row Cor. 8.6(1); Prop. 2.20 step 5; \S{}4.2 & C (scope recorded; both conditions hold for the tree) \\
V19-3 & \ensuremath{\ell}4602, 4646 & the source\textquotesingle s \(A'\) in Prop. 8.26 is this note\textquotesingle s \(A_1\) & Conventions; \S{}1.11 & P \\
V19-4 & \ensuremath{\ell}4316--4318, 4386 & \(N^2\Subset\Omega\); \(\operatorname{supp}\chi_j\subset T_j^0\) & \S{}1.11 edits (i), (iv); Prop. 1.19 Step 4 & P \\
V19-5 & \ensuremath{\ell}4614--4618 & mutual absolute continuity; imaginary-field inputs of the singleton case & \S{}1.11 row Prop. 8.26 & P (recorded) \\
V19-6 & \ensuremath{\ell}3992--4004 & inputs of Prop. 8.15: Lipschitz endpoint correction; readouts on \(K'\supset K\) & Prop. 1.19 Step 0; \S{}1.11 row Prop. 8.15 & P \\
V19-7, V19-8 & -- & (R5) checked against arXiv:2512.09219; \S{}4.2 "Who has read it" & \S{}4.1; \S{}4.2 & C (checked); bookkeeping \\
V19-9 & \ensuremath{\ell}4847 & \(T>(M/m)^2\) suffices in Prop. 8.31 & Prop. 2.20 step 1 & recorded \\
V23-1 & \ensuremath{\ell}3987--3995 & measurable choice of the witnesses \(W_k=\Psi_k(h,\hat h,Z)\) & Lemma 1.18(b) (Jankov--von Neumann) & P given C-ext \\
V23-2 & -- & X2 has a short proof & Remark after Def. 1.1(4); \S{}4.1 & P \\
V23-3 & -- & record space \(\mathcal F(\mathcal C_U)\) with the Fell topology of \(\mathcal C_U\); restriction continuous into \(\mathcal F(\mathcal C_V)\), not into \(\mathcal F(\mathcal C)\) & Remark after Def. 1.1(4); Lemma 1.18 Step 0 & P (wording) \\
V23-4 & -- & only (T3) is used after Step 1 & Prop. 1.19 Step 1 remark & P (wording) \\
V23-5 & \ensuremath{\ell}3877--3883 & indexed-scale identity by Weyl scaling, replacing the citation of Lemma 8.13 & Remark 1.6(c); Lemma 1.18 Step 9; \S{}1.11 & P \\
V23-6 & -- & constants of item 5 fixed before \(\tilde{\mathbf K}^\infty\) & \S{}1.10 item 5 & P (wording) \\
V23-7 & -- & measurability of \(R\) (8.16) and \(B_\beta\) & Lemma 1.16(f) & P given C-ext \\
V23-8, V23-9 & \ensuremath{\ell}4776 & the margin \(\delta_0/2\) is necessary; \(Q-2=(2-\gamma)^2/(2\gamma)\) & Prop. 1.19 Step 4 (unchanged); \S{}1.13 & recorded \\
V23-10 & -- & "for each \(G\in\ensuremath{\mathfrak{G}}\)", "\(G\)-admissible \(U\in\mathcal U\)" & Lemma 1.18(b) & P (wording) \\
\end{longtable}

\hypertarget{rn-the-tree-model-sections-1316-v1-v3-v7-v9-v10b-r4}{%
\subsubsection{5.2 The tree model: Sections 13--16 (V1, V3, V7, V9, V10b, R4)}\label{rn-the-tree-model-sections-1316-v1-v3-v7-v9-v10b-r4}}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Gap
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Source lines
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Content
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Repaired in
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Status
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
V3 F1 & \ensuremath{\ell}8408 & Mullin citation & cite {[}36{]} or Bernardi {[}4{]} & P (edit) \\
V3 F2 & \ensuremath{\ell}8414 & "horizontal step in I" & read "both endpoints in I" & P (edit) \\
V3 F5 / V10b F-1 & \ensuremath{\ell}9175--9191, 9296, 8959--8961 & no a.s. coupling & Theorem 2.5 & P \\
V3 F5\ensuremath{{}^{\prime}} & \ensuremath{\ell}9180, 9185 & approach, capture, \(\Psi_U\) undefined & Theorem 2.6 & P \\
V3 F8 & \ensuremath{\ell}9219 & sequence-dependent bands & Theorem 2.6 (closed chord set) & P \\
V3 F9 & \ensuremath{\ell}9171--9173 & measurable selection; locality & Theorem 2.6 (Lemma 3.7 of R4) & P (selection); locality P modulo C \\
V3 F10a & \ensuremath{\ell}9391, 9463 & gap durations lack a density & edit to Lemma 15.4 (Prop. 2.16, A2); harmless downstream under either form of the fix (V20 \S{}5) & P (edit) \\
V3 F10b & \ensuremath{\ell}9372--9377 & clock missing from the coupling & Def. 2.1; Theorem 2.5 & P \\
V3 F12 & \ensuremath{\ell}10008 & (15.17) missing \(N^{-1/2}\) & Lemma 2.2 & P \\
V3 F13 & \ensuremath{\ell}9728--9793 & Lemma 15.7 sketched & Theorem 2.9 (Route A); the replacement is complete, checked use by use (V20 \S{}3.3) & P (Route B for non-first-generation laws: \textbf{X}, unused) \\
V3 F16 & \ensuremath{\ell}9600--9601 & imaginary buffer vs restriction & Prop. 2.16 & P \\
V1 tree HH2 & -- & not addressed & Prop. 2.16 & C \\
V1 singleton order & \ensuremath{\ell}10168--10171 & asserted without proof & Prop. 2.16 & C (readability citations) \\
V7-1 & \ensuremath{\ell}8940--8944 & band endpoints under \(\Phi\) & Def. 2.1 (E5) & P \\
V7-2 & \ensuremath{\ell}9387--9400, 9974--9982 & \(\Phi\) on reference laws & Def. 2.1 (E7); Lemma 2.3 & P \\
V7-3 & \ensuremath{\ell}10517--10524, 10653--10715 & forward laws; cut layers \(q<0\) & Def. 2.1; Lemma 2.3; Lemmas 3.2(3), 3.7 & P \\
V7-4 & \ensuremath{\ell}10039--10043 & background outside \(\omega\) & Def. 2.1 (\(C=G(B,U)\)) & P \\
V7-5 & \ensuremath{\ell}9688--9727 & statements along continuum sequences & Lemma 2.10 & P \\
V7-6 & \ensuremath{\ell}10744--10830; \S{}19 & integer units & Prop. 2.4 & P \\
V7-7 & \ensuremath{\ell}9620--9623 & first-hit selection; label-free locality & Theorem 2.6 & P (locality modulo C) \\
V7-8 & (E1) & jump paths & Def. 2.1 & P \\
V7-9 & \ensuremath{\ell}8477--8484 & BF1\ensuremath{{}^{\prime}} at base points & Theorem 2.6 & P \\
V7-10 & -- & name clash \ensuremath{\mathfrak{G}} & Conventions (\ensuremath{\mathfrak{F}}\ensuremath{\mathfrak{G}}) & P \\
V7-11 & -- & \(\nu_r\in\mathfrak{FG}(2,s/4)\) & Def. 3.1 & P \\
V7-12 & \ensuremath{\ell}10248--10253 & \(b_i\) misnamed & Lemma 3.6 & P \\
V7-13 & \ensuremath{\ell}9377--9378 & clock-time \(X_I\) not stored & Def. 2.1 (E6); Theorem 2.5 & P \\
V7-14 & R4 Lemma 5.3 & "Thm 3.1 verbatim" overstated & Lemma 3.10 & P \\
V7-15 & R4 \S{}1.1 & superfluous \(\zeta\) & Def. 2.1; Lemma 3.9 & P \\
V7-16 & R4 Lemma 3.7(i) & Borel argument & Theorem 2.6 & P \\
V9-1 & R4 \S{}4.3 & joint shell test & Lemma 2.12; Prop. 3.5 & P (new combination) \\
V9-2 & R4 Lemma 2.14(0) & monotonicity of windows & Lemma 2.10(0) & P \\
V9-3 & R4 Lemma 2.14(1) & time-labelled chords & Lemma 2.11 & P-sk \\
V9-4 & R4 Prop. 1.5(a), Lemma 4.3 & constants \(2^s\), \(2\delta\le1\), \(T+1\) & Prop. 2.4 & P \\
V9-5 & R4 \S{}1.3 & joint extraction of unit-\(N\) and dyadic data & Prop. 3.8(2),(3) & P (new); identification P-sk given C (V20 \S{}4) \\
V9-6 & R4 Prop. 5.5 & free limit is the image of an \ensuremath{\mathfrak{F}}\ensuremath{\mathfrak{G}}\(^{\mathbb N}\) law & Lemma 3.10 & P \\
V9-7 & R4 Lemma 2.14, 4.2(3) & rational-\(W\) rigidity \ensuremath{\Leftrightarrow} all-\(W\) rigidity & after Lemma 2.10 & P \\
V9-8 & R4 Lemma 4.6 & \(H(\mu_{\rm rec})\le1\) directly; Prop. 17.1 proved, not cited & Lemma 3.7 & P \\
V9-9 & R4 Lemma 2.6A & sharp constant \(aK2^{|i|}\) & Theorem 2.9 ingredients & P \\
V9-10 & R4 Lemma 4.2(3) & stationarity is a law identity & Lemma 3.2(3) & P \\
V10b F-2 & \ensuremath{\ell}8959--8960 & unused uniform integrability & Prop. 2.13 & P \\
V10b F-3 & \ensuremath{\ell}9001--9012 & \(L^k\) modulus used pathwise & Prop. 2.13(2) & P-sk \\
V10b F-4 & \ensuremath{\ell}8966--8968 & random \((\rho,n_0)\) form & Prop. 2.13(2) & P \\
V10b F-5 & (absent) & A4(b),(c) for the tree & Prop. 2.17 & P-sk \\
V10b F-6 & \ensuremath{\ell}8972--8975 & measurability of \(F_U\); "further extractions" & Prop. 2.13(4) & P \\
V10b F-7 & \ensuremath{\ell}8920--8922 & traces contain the witnesses & Prop. 2.13(1) & P \\
V10b F-8, F-9, F-10 & \ensuremath{\ell}9688--9723 & Lemma 15.6: quantifiers, joining modulus, second-generation calculus, geodesics only & Lemma 2.10; Theorem 2.9 & P \\
V10b F-11 & \ensuremath{\ell}9701, 9724--9727 & density must depend on the background only & after Lemma 2.10 & P \\
V10b F-12 & \ensuremath{\ell}9815 & interior clause unnecessary & Lemma 2.18 & P-sk \\
V10b F-13 & \ensuremath{\ell}9795--9797, 9827--9833 & "already-continuum" scope & Lemma 2.18 (not used) & unused (unproved in the source) \\
V10b F-14 & \ensuremath{\ell}10112--10119 & chart unit \(2^{-21}\) & Lemma 2.14(d) & P \\
V10b F-15 & \ensuremath{\ell}10205--10243 & cone law \ensuremath{\notin} \ensuremath{\mathfrak{G}} near 0; M0 bridge & \S{}1.12 M0; Lemma 2.21 & P-sk \\
V10b F-17 & \ensuremath{\ell}10272 & \(q_i>0\) automatic & Prop. 2.20 & P \\
V10b F-18 & \ensuremath{\ell}10311--10331 & Lemma A5\ensuremath{{}^{\prime}} would be circular in Prop. 16.4 & Prop. 2.20 step 3; Theorem 2.9 scope & P given C (Route A) \\
V10b F-19 & \ensuremath{\ell}10202--10203, 10271--10276, 10578--10584 & threshold transfer and \(2^{-21}\) shift & Lemma 2.19 & P (V10b, V11) \\
V10b \S{}9.3 item 3 & -- & kernels on all bounded \(U\) & Def.--Lemma 2.15 & P-sk \\
Lemma 16.2 closure clause & \ensuremath{\ell}10146--10149, 10189--10199, 10394--10395 & varying-law closure & superseded (Lemma 1.18 after A6; Route A in Prop. 2.20) & P \\
R4 \S{}7 item 1 & -- & locality of the labelled frontier arcs; transfer of {[}3{]} to whole-plane flow lines (P-sk up to v2.2) & \S{}4.1 (CS Theorems 1.0, 2.0); Theorem 2.6 & P given C (v2.3; ref. V21) \\
R4 \S{}7 item 3 & -- & A4(c) for the tree & Prop. 2.17 & P-sk \\
R4 \S{}7 item 4 & -- & threshold transfer & Lemma 2.19 & P \\
R4 \S{}7 item 5 & -- & Route B calculus outside \ensuremath{\cup}\ensuremath{\mathfrak{F}}\ensuremath{\mathfrak{G}} & --- & \textbf{X} (unused) \\
R4 \S{}7 item 7 & -- & reference numbers to check & \S{}4.1; Def. 2.1, Lemma 2.2, Theorem 2.5, Prop. 3.8(2) & closed (v2.3): numbers confirmed, Kallenberg corrected to 2nd ed. Lemma 3.22 (GN \S{}2.1, V21); citations remain C \\
V20 F1.3, F1.5 & \ensuremath{\ell}9613--9617, 9631--9635 & the limit conditional independence is Theorem 2.5(iii) with (15.20); the package selection uses the spatial embedding & Prop. 2.16, A2 & P (presentational) \\
V20 F2.1 & \ensuremath{\ell}9846--9852 & \(K_U\) evaluated at a transformed field & Prop. 2.16, A3(b) & P (one sentence) \\
V20 F3.2 & R4 Lemma 2.5 & \(B_n\to\infty\) along diagonal sequences & Def. 2.8 & P \\
V20 F1.1, F1.2, F1.4, F2.2, F2.3, F3.4 & -- & cosmetic remarks or confirmations (F1.1 = V3 F16; F2.3 = V7-1, V7-2) & --- & --- \\
\end{longtable}

\hypertarget{rn-sections-17-and-19-v4-v5-r4}{%
\subsubsection{5.3 Sections 17 and 19 (V4, V5, R4)}\label{rn-sections-17-and-19-v4-v5-r4}}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Gap
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Source lines
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Content
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Repaired in
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Status
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
V4 F1 & \ensuremath{\ell}10680--10681 & \(O\) vs \(\bar O\) & Lemma 3.6 & P \\
V4 F2 & \ensuremath{\ell}10477--10513 & Prop. 17.1 upper bound & Prop. 3.3 & P \\
V4 F3 & \ensuremath{\ell}10525--10575 & \(\mathcal R\), \(P_{K_1}\) undefined; closure & Def. 3.1; Lemma 3.4; Prop. 3.5 & P (closure); disjointness C \\
V4 F4 & \ensuremath{\ell}10676--10685 & identification of shifted limits & Lemma 3.6 & P \\
V4 F5 & \ensuremath{\ell}10650--10663 & diagonal choice of record runs & after Lemma 3.7 & P \\
V4 F6 & \ensuremath{\ell}10469--10476 & lower comparison at the marked point & Prop. 3.3 (lower bound); Lemma 2.21 & P-sk \\
V4 F7 & \ensuremath{\ell}10737--10822 & \(\lambda=Cu^p\) depends on the subsequence & Prop. 3.8(3) & recorded (C) \\
V4 F8 & -- & (17.19) and uniform estimates & --- & C (correct) \\
V5 F1 & \ensuremath{\ell}11488--11489 & stretched-exponential tail & \S{}3.2 table & P (edit) \\
V5 F2 & \ensuremath{\ell}11626--11628, 11785--11787, 11802--11803 & excursion versions asserted & Lemma 3.10 & P (Lemmas 5.2--5.4); P-sk (Prop. 5.5) \\
V5 F3 & \ensuremath{\ell}11447--11452, 11556--11558 & what is reweighted & Lemma 3.9 & P \\
V5 F4, F7--F11 & \S{}19 & correct & --- & C (ref. V5) \\
V5 F5 & \ensuremath{\ell}11606 & (19.13) & Lemma 3.11 & P \\
V5 F6 & \ensuremath{\ell}11658--11703 & Lemma 19.3 unused & --- & --- \\
V5 F12 & -- & dependence on Thm 17.3 & Prop. 3.8 & recorded \\
V20 F4.1 & \ensuremath{\ell}10788--10799 & the limiting backgrounds \(\lim T_{N_r}C\) and \(\lim T_uC_{j_r}\) coincide & Prop. 3.8(2) & P (one paragraph) \\
V20 F4.2 & \ensuremath{\ell}10785--10787 & windows \(J\) versus \(u_rJ\); (17.18) needs spatial records only & Prop. 3.8(3) & P \\
V20 F4.3 & \ensuremath{\ell}10770--10771 & \(C\), hence \(\lambda\), may depend on the subsequence & Prop. 3.8(3) & recorded (as V4 F7) \\
\end{longtable}

\hypertarget{rn-remaining-x-items}{%
\subsubsection{5.4 Remaining X items}\label{rn-remaining-x-items}}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \st{\textbf{V3 F10a}: densities for the gap durations in the reference parameters (cosmetic).} \textbf{Closed (V20 \S{}5):} P (edit to Lemma 15.4, Prop. 2.16); the fix is harmless downstream under either form.
\item
  \textbf{Route B}: the certificate calculus for laws in \(\mathfrak M\setminus\bigcup\mathfrak{FG}\) (unused).
\item
  \textbf{The order-dependent case of Prop. 8.26} (V2 G11; R1 X4), together with a catalogue-uniform bound on the order weights in Prop. 1.19, Step 5 (v2.5, O-71). It is not needed for the tree model, whose order is a singleton. It is needed for a general admissible system with a nontrivial order, and so for FK.
\item
  \st{\textbf{The \(\kappa'\)-range of {[}24{]}} for (R6).} \textbf{Closed (V12):} {[}24{]} covers every \(\kappa'>4\).
\item
  \st{\textbf{Theorem numbers to check} in Billingsley, Kallenberg, Kechris (editorial).} \textbf{Closed (version 2.3; GN \S{}2.1, confirmed by V21 T-1):} Billingsley 2nd ed. (1999) Thms 5.1, 6.7, read in the book; Kallenberg FMP 2nd ed. (2002) Lemma 3.22 (RN\textquotesingle s former "Lemma 4.22" is the 3rd-edition number), Thms 4.30, 6.10; Kechris (1995) Thm 21.10; (15.17): M\"{o}rters--Peres (2010) Lemma 5.24 with Thm 5.15 and Ex. 5.16. Kallenberg, Kechris and M\"{o}rters--Peres rest on secondary sources (published citers; the authors\textquotesingle{} posted PDF), as \S{}4.1 says. The {[}13{]} pointer is now {[}13, Lemma 8.11{]}, checked (V12).
\item
  \textbf{The FK half} of the source (out of scope).
\end{enumerate}

No substantive X item lies on the proof path of the tree-model conclusion (V11 F-T3). Version 2.2 listed one X item with a trivial fix on it, item 5, the editorial theorem numbers; version 2.3 closes it (GN \S{}2.1, V21). Version 2.1 listed a second one, item 1, V3 F10a, inside the density-ratio argument of Lemma 15.4, which feeds Prop. 15.5 and hence A1(a) and A2 for the tree; version 2.2 closes it by the edit in Prop. 2.16 (V20 \S{}5). \textbf{No X item now lies on the proof path.}

The other X items are off the path: Route B (item 2) is unused; item 3 concerns nontrivial orders (items 1 and 4 are closed), and the tree\textquotesingle s order is a singleton; the FK half (item 6) is out of scope. The path rests on the C items of \S{}4, on the items of \S{}4.3, on the version-2 text marked "new in v2, V11", on the version-2.2 text added for V19 and V20, and on the version-2.3 text added for V21--V23 (with the trust-base proofs CS and GN, each checked by one referee, V21).

\clearpage
\part{The bipolar note (BN)}
\hypertarget{bn-ghp-convergence-of-uniform-bipolar-oriented-maps-to-the-sqrt43-lqg-sphere-conditional-on-a-repaired-rigidity-framework}{%
\section{\texorpdfstring{GHP convergence of uniform bipolar-oriented maps to the \(\sqrt{4/3}\)-LQG sphere, conditional on a repaired rigidity framework}{GHP convergence of uniform bipolar-oriented maps to the \textbackslash sqrt\{4/3\}-LQG sphere, conditional on a repaired rigidity framework}}\label{bn-ghp-convergence-of-uniform-bipolar-oriented-maps-to-the-sqrt43-lqg-sphere-conditional-on-a-repaired-rigidity-framework}}

\textbf{Framework.} This note is a companion to the repair note RN (\texttt{repair/\allowbreak{}note/\allowbreak{}repair\_\allowbreak{}note.\allowbreak{}md}, version 2.3; versions 1--2.2 of this note cited RN version 2.1). RN proves a closed-axiom rigidity theorem, RN Theorem 1.10 (= Theorem 8.30\ensuremath{{}^{\prime}}), for every \(\gamma\in(0,2)\), and verifies its axioms for the spanning-tree model (\(\gamma=\sqrt2\)). This note verifies the same axioms for uniform bipolar-oriented maps (\(\gamma=\sqrt{4/3}\), \(\kappa'=12\)) and runs RN\textquotesingle s Sections 17 and 19 for that model. It uses RN Theorem 1.10 as a black box and does not repeat RN \S{}1. Statements of RN are cited by number ("RN Lemma 2.10").

\textbf{Source.} OpenAI, \emph{Metric-measure limits of subcritical FK and spanning-tree planar maps}, preprint dated 24 September 2026, released under the Apache License 2.0 in the repository \texttt{openai/\allowbreak{}math} (https://github.com/openai/math). The source is AI-written and unrefereed. Like RN, this note is a commentary on it and a derivative work under that licence. It quotes the source only by section, statement and line number. "\ensuremath{\ell}N" means line N of the plain-text extraction \texttt{main.\allowbreak{}txt} (11,996 lines) used by every fragment and review. The source treats only \(\gamma=\sqrt2\) and \(\gamma\in(\sqrt2,2)\); it says nothing about bipolar orientations.

\textbf{How to read this note.}

\begin{itemize}
\tightlist
\item
  The suffix "\_bp" marks the bipolar version of the source or RN statement with the same number (Theorem 2.6\_bp is the bipolar RN Theorem 2.6). Fragment-internal labels (Lemma 13.A, Lemma D.1, Lemma K.1, Theorem D, G2, \ldots) are kept, so every statement can be found in its fragment.
\item
  Every statement is given in full, with its status tag and a pointer "{[}fragment \S{}, referee item{]}". Short proofs are given in full. Long proofs that a referee checked and that are not changed here are given as numbered outlines, with a pointer to the fragment section that has every line.
\item
  Read it next to RN and the fragments. Where this note says "verbatim", the RN or source proof is used word for word, with the bipolar inputs named in the same sentence.
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{bn-conventions}{%
\subsection{Conventions}\label{bn-conventions}}

\hypertarget{bn-status-tags}{%
\subsubsection{Status tags}\label{bn-status-tags}}

Every statement carries one tag. The first four are RN\textquotesingle s (RN, Conventions); the last two are used by the fragments.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Tag
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Meaning
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{{[}P{]}} & Proved. The proof is in this note, or in the named fragment with its outline here. \\
\textbf{{[}P-sk{]}} & Proved at sketch level: every step is named, and routine measure-theoretic verifications are not all written out. \\
\textbf{{[}C{]}} & Rests on a cited statement that this verification did not re-prove: a statement of the source (with its lines), of RN (with its number), or of the literature (with version and number; \S{}9). \\
\textbf{{[}X{]}} & Open. \\
\textbf{{[}C\_fwd{]}} & A forward reference, in a fragment, to a bipolar statement written in a later fragment. \textbf{Every C\_fwd of the fragments is discharged in this note} (\S{}10.2); the tag survives only in the changelog. \\
\textbf{{[}N{]}} & Numerical illustration by a script. Not a statement, and not used in any proof. \\
\end{longtable}

"P given C" means: proved, assuming the cited items listed after it. "P modulo C" (T26) means the same.

After the tag, a second label records who checked the step.

\begin{itemize}
\tightlist
\item
  "ref. Vn" means that referee Vn cold-checked it. All four referees V13--V16 are cold referees of one fragment each (or two, for V14). V17 is a cold referee of version 1 of this note as a whole. V19 and V20 re-derived source Section 8 and Section 15 arguments that RN and this note use verbatim; they are not referees of a bipolar fragment. V18 is a cold referee of Lemma 15.4\_bp (L154). V21 is a cold referee of the trust-base proofs CS and GN. V22 re-read, line by line for the bipolar model, the RN statements this note uses verbatim. V23 re-derived RN Lemma 1.18 and the interfaces of RN Prop. 1.19.
\item
  "author only" means that only the fragment\textquotesingle s author checked it.
\item
  "\textbf{new}" marks text written for this note to carry out a referee correction or to join two fragments. It has been checked only by the author of this note. Each "new" passage is listed in the changelog. It is a provenance label: it does not say that the mathematics is new in the literature. Claims about the literature follow the prior-art table \texttt{bipolar/\allowbreak{}prior\_\allowbreak{}art\_\allowbreak{}table.\allowbreak{}md} (\S{}0.2, \S{}4.12).
\item
  A label "V21 \ldots", "V22 C\ldots", "V23-n", "ChatGPT 5C" or "Fable n" after text added in version 2.3 marks text that carries out that item of the review. Its wording follows the review; its integration has been checked only by the author of this note.
\end{itemize}

"Script-checked" means that a finite instance was verified by the named script. That is a check, not a proof.

\textbf{Transfer labels of the plan.} BP classifies each RN statement by how it transfers: \textbf{V} (verbatim: the proof carries over word for word), \textbf{K} (constants change), \textbf{R} (routine rewrite, no new idea), \textbf{N} (new proof needed), \textbf{O} (open; no row has it). These labels are BP\textquotesingle s classification, not a verification. Where no fragment re-read a V row for the bipolar model, \S{}6 and \S{}10 say so.

\hypertarget{bn-fragments-and-reviews}{%
\subsubsection{Fragments and reviews}\label{bn-fragments-and-reviews}}

All files are under \texttt{lcdt\_\allowbreak{}ghp/\allowbreak{}}.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Label
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
File
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Content
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Cold referee
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
RN & \texttt{repair/\allowbreak{}note/\allowbreak{}repair\_\allowbreak{}note.\allowbreak{}md} (v2.3) & rigidity Thm 1.10 (= 8.30\ensuremath{{}^{\prime}}), tree model, Sections 17 and 19 & V6--V11, V19, V20, V23 (see RN \S{}0) \\
BP & \texttt{bipolar/\allowbreak{}blueprint.\allowbreak{}md} & plan: statement-by-statement table, obstructions, probabilities & none \\
G & \texttt{bipolar/\allowbreak{}G\_\allowbreak{}cone\_\allowbreak{}bound.\allowbreak{}md} & the kernel bound (G): Theorem 1, Corollary (G) & V13 \\
S13 & \texttt{bipolar/\allowbreak{}S13\_\allowbreak{}14\_\allowbreak{}encoding.\allowbreak{}md} & discrete encoding: Sections 13--14, Lemma 15.3 & V14 \\
K12 & \texttt{bipolar/\allowbreak{}kappa12\_\allowbreak{}facts.\allowbreak{}md} & \(\kappa'=12\) continuum facts & V14 \\
T26 & \texttt{bipolar/\allowbreak{}T26\_\allowbreak{}lemma152\_\allowbreak{}bp.\allowbreak{}md} & Theorem 2.6\_bp (Lemma 15.2), Lemma 2.11\_bp, Props 2.13\_bp, 2.17\_bp & V15 \\
S15 & \texttt{bipolar/\allowbreak{}S15\_\allowbreak{}19\_\allowbreak{}coupling\_\allowbreak{}sec19\_\allowbreak{}bp.\allowbreak{}md} & contour coupling, Section 19\_bp, constants & V16 \\
L154 & \texttt{bipolar/\allowbreak{}L154\_\allowbreak{}bp.\allowbreak{}md} & Lemma 15.4\_bp: joint 2D density, 2D local limit theorem, 2D bridges (version 2; V17-1) & V18 \\
CS & \texttt{repair/\allowbreak{}trust/\allowbreak{}continuum\_\allowbreak{}steps.\allowbreak{}md} & written proofs of four continuum steps at \(\kappa'=8,12\): (I2) at every time (Thm 3.5, Cor. 3.6), BF2 at fixed and Poisson times (Lemma 3.7), the record statement of DMS L. 8.8 (Thm 4.0, Cor. 4.6), the Benoist transfer (Thm 2.0), locality of the labelled arcs (Thm 1.0) & V21 \\
GN & \texttt{repair/\allowbreak{}trust/\allowbreak{}ghs\_\allowbreak{}and\_\allowbreak{}numbers.\allowbreak{}md} & proofs of GHS v3 Lemmas 3.11 (Thm G.2), 3.14 (Prop. G.3), 3.13 (Prop. G.4); Remark G.6; theorem-number check & V21 \\
PAT & \texttt{bipolar/\allowbreak{}prior\_\allowbreak{}art\_\allowbreak{}table.\allowbreak{}md} & prior-art table for the claims C1--C6 (independent novelty referee) & --- \\
reg & \texttt{bipolar/\allowbreak{}claims\_\allowbreak{}registry.\allowbreak{}md} & status registry of the bipolar track & --- \\
PA & \texttt{bipolar/\allowbreak{}prior\_\allowbreak{}art\_\allowbreak{}recheck\_\allowbreak{}2026-\allowbreak{}12-\allowbreak{}09.\allowbreak{}md} & prior-art check & --- \\
V13 & \texttt{reviews/\allowbreak{}V13\_\allowbreak{}G\_\allowbreak{}cone\_\allowbreak{}bound.\allowbreak{}md} & referee of G & --- \\
V14 & \texttt{reviews/\allowbreak{}V14\_\allowbreak{}encoding\_\allowbreak{}kappa12.\allowbreak{}md} & referee of S13 and K12 & --- \\
V15 & \texttt{reviews/\allowbreak{}V15\_\allowbreak{}T26\_\allowbreak{}referee.\allowbreak{}md} & referee of T26 & --- \\
V16 & \texttt{reviews/\allowbreak{}V16\_\allowbreak{}S15\_\allowbreak{}19\_\allowbreak{}referee.\allowbreak{}md} & referee of S15 & --- \\
V17 & \texttt{reviews/\allowbreak{}V17\_\allowbreak{}bipolar\_\allowbreak{}note\_\allowbreak{}referee.\allowbreak{}md} & referee of this note (version 1) & --- \\
V19 & \texttt{reviews/\allowbreak{}V19\_\allowbreak{}sec8\_\allowbreak{}rederivation.\allowbreak{}md} & blind re-derivation of source Section 8 arguments used by RN and this note: Props 8.15, 8.26 (singleton order), Lemmas 8.19, 8.20, Cor. 8.6(1) with Lemma 8.5 (upper form), Prop. 8.31, Lemma 8.32 & --- \\
V20 & \texttt{reviews/\allowbreak{}V20\_\allowbreak{}sec15\_\allowbreak{}rederivation.\allowbreak{}md} & blind re-derivation of source Props 15.5, 15.9, Lemma 15.7 and Route A, the identification \(\lambda=Cu^p\), and V3 F10a, for RN and this note & --- \\
V18 & \texttt{reviews/\allowbreak{}V18\_\allowbreak{}L154\_\allowbreak{}referee.\allowbreak{}md} & referee of L154 (Lemma 15.4\_bp) & --- \\
V21 & \texttt{reviews/\allowbreak{}V21\_\allowbreak{}trust\_\allowbreak{}proofs.\allowbreak{}md} & referee of CS and GN (scripts \texttt{v21\_\allowbreak{}ghs\_\allowbreak{}sewing.\allowbreak{}py}, \texttt{v21\_\allowbreak{}params.\allowbreak{}py}) & --- \\
V22 & \texttt{reviews/\allowbreak{}V22\_\allowbreak{}sec17\_\allowbreak{}verbatim\_\allowbreak{}rows.\allowbreak{}md} & line-by-line bipolar re-reading of RN \S{}3.1 (Section 17) and of the "V" / "BP only" rows of \S{}6.1 and \S{}10.3 (script \texttt{v22\_\allowbreak{}sec17\_\allowbreak{}checks.\allowbreak{}py}) & --- \\
V23 & \texttt{reviews/\allowbreak{}V23\_\allowbreak{}tangent\_\allowbreak{}forcing.\allowbreak{}md} & blind re-derivation of RN Lemma 1.18 and of the interfaces of RN Prop. 1.19 & --- \\
ext. & \texttt{reviews/\allowbreak{}external/\allowbreak{}review\_\allowbreak{}chatGPT\_\allowbreak{}2026-\allowbreak{}12-\allowbreak{}09.\allowbreak{}md}, \texttt{review\_\allowbreak{}Fable\_\allowbreak{}2026-\allowbreak{}12-\allowbreak{}09.\allowbreak{}md} & external reviews of this note (version 2.2), RN and the source: cross-vendor (ChatGPT) and Claude Fable 5.2 & --- \\
\end{longtable}

\textbf{Item labels.}

\begin{itemize}
\tightlist
\item
  V13\textquotesingle s corrections are its \S{}7 items 1--5, cited "V13-1" to "V13-5".
\item
  V14\textquotesingle s are C1--C5 (on S13) and K1--K7 (on K12), cited "V14 C1", "V14 K1".
\item
  V15\textquotesingle s are C1--C12, cited "V15 C1".
\item
  V16 numbers its corrections 1--9 in \S{}5. Its \S{}0 calls the three minor ones m1--m3 and lists nine cosmetic ones. This note uses "V16 m1--m3" for its items 1--3 and "V16 c4--c9" for its items 4--9.
\item
  V17\textquotesingle s findings are F1--F7 (its \S{}\S{}2--3), cited "V17 F1"; its corrections are items 1--7 of its \S{}4, cited "V17-1" to "V17-7". The changelog maps each to its place (section "Version 2").
\item
  V21\textquotesingle s items are C\ldots{} (on CS) and G-\ldots{} (on GN) and T-1 (theorem numbers). V22\textquotesingle s corrections are C1--C9 (its \S{}3), cited "V22 C1"; C1 is the lift (fix F-a). V23\textquotesingle s corrections concern RN (V23-1 to V23-10). The ChatGPT review\textquotesingle s findings are cited by its numbers ("ChatGPT 5C"); Fable\textquotesingle s by the numbers of its second-pass table ("Fable 7").
\item
  V19\textquotesingle s corrections (its \S{}5 items 1--9) concern RN; this note records its results (V19 \S{}\S{}3--4, 6). V20\textquotesingle s findings are F1.1--F4.3 (its \S{}\S{}1--4), cited "V20 F3.3"; its corrections for this note are its \S{}6.2 items 1--5. The changelog maps each to its place (section "Version 2.2").
\item
  S13\textquotesingle s discrepancies with BP are D1--D7 (S13 \S{}7). S15\textquotesingle s are D-a to D-g (S15 \S{}15.2). K12\textquotesingle s corrections to BP are K12 \S{}8.3.
\item
  Conflicts resolved in this note are CF1--CF35 (\S{}0.6; CF32 is new in version 2, CF33--CF35 in version 2.3). The labels avoid RN\textquotesingle s K1--K18 and V14\textquotesingle s K1--K7.
\end{itemize}

\hypertarget{bn-literature-keys}{%
\subsubsection{Literature keys}\label{bn-literature-keys}}

RN\textquotesingle s bracket numbers are given where RN cites the same work. Versions and statement numbers are those read by the fragments and referees (\S{}9.1).

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Key
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Work
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
RN key
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
KMSW & Kenyon--Miller--Sheffield--Wilson, arXiv:1511.04068v2 & --- \\
GHS & Gwynne--Holden--Sun, arXiv:1711.00723v3 & --- \\
GHS16 & Gwynne--Holden--Sun, arXiv:1603.01194v2 & --- \\
DMS & Duplantier--Miller--Sheffield, arXiv:1409.7055v4 & {[}13{]} \\
IG4 & Miller--Sheffield, imaginary geometry IV, arXiv:1302.4738v2 & --- \\
GHMS & Gwynne--Holden--Miller--Sun, arXiv:1510.04687v2 & --- \\
Survey & Gwynne--Holden--Sun, arXiv:1910.04713v2 & {[}18{]} \\
DG & Ding--Gwynne, arXiv:1807.01072v3 & {[}10{]} \\
GMS & Gwynne--Miller--Sheffield, arXiv:1807.07511v3 & {[}24{]} \\
Benoist & Benoist, arXiv:1708.03801v1 & {[}3{]} \\
CHG & arXiv:2406.08674v1 & {[}8{]} \\
MS15 & Miller--Sheffield, arXiv:1506.03804v4 & {[}34{]} \\
RS & Rohde--Schramm, arXiv:math/0106036v4 & --- \\
Zai98 & A. Yu. Zaitsev, ESAIM: P\&S 2 (1998) 41--108 & --- \\
DW & Denisov--Wachtel, arXiv:1110.1254v3 & --- \\
DW-rev & Denisov--Wachtel, arXiv:2112.10244v1 & --- \\
DuW & Duraj--Wachtel, arXiv:1508.07966v3 & --- \\
FMP & Kallenberg, \emph{Foundations of Modern Probability}, 2nd ed., Springer 2002 & as in RN \\
Billingsley & Billingsley, \emph{Convergence of Probability Measures}, 2nd ed., Wiley 1999 & as in RN \\
BMFR & Bousquet-M\'{e}lou--Fusy--Raschel, \emph{Plane bipolar orientations and quadrant walks}, arXiv:1905.04256v3, S\'{e}m. Lothar. Combin. 81 (2020) B81l & --- \\
BoMa & Borga--Maazoun, arXiv:2008.09086 (Ann. Probab. 2022) & --- \\
DRTW & Duraj--Raschel--Tarrago--Wachtel, \emph{Martin boundary of random walks in convex cones}, arXiv:2003.03647v1 (Ann. Henri Lebesgue, 2022): Lemma 6, Prop. 8 & --- \\
Var99 & Varopoulos, \emph{Potential theory in conical domains}, Math. Proc. Camb. Phil. Soc. 125 (1999) 335--384 & --- \\
\end{longtable}

\hypertarget{bn-notation}{%
\subsubsection{Notation}\label{bn-notation}}

\begin{itemize}
\tightlist
\item
  \textbf{The walk} (S13, Conventions). \(Z_t=(X_t,Y_t)\) with steps in \(\{(1,-1)\}\cup\{(-i,j):i,j\ge0\}\) and law
  \[\nu(1,-1)=\tfrac12,\qquad \nu(-i,j)=2^{-i-j-3}\quad(i,j\ge0)\]
  (KMSW v2 Rem. 3; GHS (3.12)). Step \(t\) is an \textbf{edge step} if \(\Delta Z_t=(1,-1)\), and a \textbf{face step} of type \((i_t,j_t)\) if \(\Delta Z_t=(-i_t,j_t)\); at edge steps \(i_t=j_t=-1\), so \(\Delta Z_t=(-i_t,j_t)\) always. The \textbf{step cost} is \(c_t:=1\) at edge steps and \(c_t:=i_t\) at face steps, so \(0\le c_t\le\max(1,i_t)\). \(r\) is a \textbf{glue step} if step \(r+1\) is an edge step; \(\mathcal G\) is the set of glue steps. \(e_t\) is the edge added at step \(t\), \(\pi(t):=\mathrm{tail}(e_t)\) is the contour projection, \(\mu_t:=\min_{[0,t]}Y\). \(d_M\) is graph distance in the sewn map (undirected, all edges of cost 1). GHS write \((L,R)=(Y,X)\); every GHS statement is translated to these coordinates.
\item
  \textbf{Cone data.} \(\Sigma=\begin{pmatrix}2&-1\\-1&2\end{pmatrix}\) is the step covariance (eigenvalues 1 and 3), so the correlation is \(\rho=-1/2\), the cone angle after \(\Sigma^{-1/2}\) is \(\pi/3\), and the cone exponent is \(p_c=3\). \(Q=\mathbb Z_{\ge0}^2\) is the quadrant, \(\tau\) the exit time of \(Q\), \(q_n(x,y):=P_x(S_n=y,\tau>n)\), \(\bar x:=(x_2,x_1)\).
\item
  \(W(a,b)=(a+1)(b+1)(a+b+2)\), \(\mathrm{Vb}(a,b)=(b+1)(a^2+ab+5a+2b+4)\), \(\psi(r,n)=\min(r^2/n,r)\).
\item
  \textbf{LQG.} \(\gamma=\sqrt{4/3}\), \(\kappa'=16/\gamma^2=12\), \(\kappa=4/3\). \(Q_\gamma:=2/\gamma+\gamma/2=4/\sqrt3\) (written \(Q_\gamma\) to avoid a clash with the quadrant), \(\gamma Q_\gamma=8/3\), \(\chi=2/\sqrt\kappa-\sqrt\kappa/2=2/\sqrt3\), \(\lambda=\pi/\sqrt\kappa=\pi\sqrt3/2\). \(d_\gamma\) is the LQG dimension, \(p=1/d_\gamma\), \(s=p/2\) (as at \ensuremath{\ell}8380), and \(k\) is the fixed integer with \(ks>8\) (here \(k=53\), \S{}8).
\item
  \textbf{Excursion.} \(P^{\rm exc}_L\) is the law of the \(\nu\)-walk of length \(L\) from 0 conditioned on \(\{S_L=0,\tau>L\}\). Its sewn map \(M_L\) has edges \(e_0,\dots,e_L\), and \(P_L:=M_L\setminus\{e_0,e_L\}\) (\S{}2.1).
\item
  RN\textquotesingle s notation (RN, Conventions, Notation) is used unchanged for the axioms and the data space, with \(\gamma=\sqrt{4/3}\).
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{bn-summary}{%
\subsection{0. Summary}\label{bn-summary}}

\hypertarget{bn-the-main-theorem-and-its-conditions}{%
\subsubsection{0.1 The main theorem and its conditions}\label{bn-the-main-theorem-and-its-conditions}}

A \textbf{plane bipolar orientation} is a planar map with an acyclic orientation of its edges that has exactly one source \(S\) and one sink \(N\), both on the outer face. The number of plane bipolar orientations with \(n\) edges is the Baxter number \(\mathrm{Baxter}(n)\) (Baxter, Ann. Comb. 5 (2001); bijectively Fusy--Poulalhon--Schaeffer 2009; the encoding is KMSW v2 Thm 2, \S{}2.1; KMSW do not state the count; v2.7, O-87). A \textbf{uniform bipolar-oriented map} with \(n\) edges is a uniform sample \(P_n\) from this set ("Baxter-uniform"), with its orientation forgotten.

\textbf{Main Theorem (\S{}1, Theorem 1.1\_bp).} Let \((S,h)\) be the unit-area \(\gamma\)-quantum sphere with \(\gamma=\sqrt{4/3}\), \(\mu_h\) its area measure and \(D_h\) its LQG metric (one fixed deterministic normalization). Let \(d_n\) be graph distance on \(V(P_n)\), let \(\mu^P_n:=\sum_v\deg_{P_n}(v)\,\delta_v/(2n)\) be the degree measure on \(V(P_n)\), and let \(\nu^V\) be the uniform measure on \(V(P_n)\) (\S{}1.1). There are deterministic \(a_n\to0\) (given by (19.21), \S{}1) such that
\[\big(V(P_n),\,a_n d_n,\,\mu^P_n\big)\xrightarrow[n\to\infty]{\ \rm law\ }(S,D_h,\mu_h)\]
in the Gromov--Hausdorff--Prokhorov topology, along all positive integers \(n\). The same holds with \(\nu^V\) in place of \(\mu^P_n\).

\textbf{Status: {[}P-sk given C{]}, conditional on (1) and (2).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{The rigidity framework of RN.} RN Theorem 1.10 (Theorem 8.30\ensuremath{{}^{\prime}}), with its own status in RN ("P given C", RN \S{}1.3), and RN\textquotesingle s trust base (RN \S{}4) for every RN or source statement that this note uses verbatim. RN Theorem 1.10 is stated for \(\gamma\in(0,2)\) (RN \S{}1.13); this note uses it at \(\gamma=\sqrt{4/3}\).
\item
  \textbf{The cited external results of \S{}9.1.} These are the literature results listed there, with versions and statement numbers as checked by the fragments and referees.
\end{enumerate}

The verification status inside the conditional claim is recorded in \S{}\S{}9--10. In short:

\begin{itemize}
\tightlist
\item
  the proof path contains P-sk steps (Lemmas 14.2--14.4\_bp, Props 2.13\_bp, 2.17\_bp, 5.5\_bp, 19.5\_bp, Lemmas 2.18\_bp, 19.2\_bp, Prop. 2.20\_bp, the sphere fibre facts of K12 \S{}6.12, and Lemma 15.4\_bp, \S{}6.10, new in version 2 and checked by one referee, V18; versions 2--2.2 said here "checked by no referee", which contradicted the version header and is corrected, Fable 5);
\item
  several RN statements and source Section 17 were used "verbatim" on the strength of BP\textquotesingle s classification; V17 re-read them for parameter dependence only (V17 F3). \textbf{Version 2.3:} V22 re-read them line by line for the bipolar model and found one minor fix (the lift, Lemma 13.G(g)\_bp, \S{}2.3) and cosmetic items (\S{}0.4, \S{}10.3);
\item
  every bipolar fragment has been seen by exactly one cold referee, and no human referee has seen any of it (\S{}9.4). All internal referees are instances of one AI system. Two external AI reviews (cross-vendor, ChatGPT; Claude Fable 5.2) read this note (version 2.2), RN and the source, without the fragments (\S{}0.5).
\end{itemize}

\hypertarget{bn-new-relative-to-the-source-and-rn}{%
\subsubsection{0.2 New relative to the source and RN}\label{bn-new-relative-to-the-source-and-rn}}

This section lists what is new relative to the source and RN. Whether an item is also new in the literature is a separate question, answered by the prior-art table PAT (items 1 and 6, \S{}4.12); no sentence of this note claims more literature novelty than PAT supports.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{A uniform two-sided Gaussian bound for the killed KMSW kernel} (\S{}4).

  \begin{itemize}
  \tightlist
  \item
    \textbf{Theorem 1 {[}P, ref. V13{]}.} There are absolute constants \(C,c>0\) such that for all \(n\ge1\) and \(x,y\in Q\),
    \[q_n(x,y)\le C\,\mathrm{Vb}(x)\,\mathrm{Vb}(\bar y)\,n^{-4}\exp\!\big(-c\,\psi(|y-x|,n)\big).\]
  \item
    \textbf{Corollary (G) {[}P, ref. V13{]}.} For all \(n\ge0\) and \(x\in Q\), \(\max\{q_n(0,x),q_n(x,0)\}\le C'W(x)(n+1)^{-4}\exp(-c\,\psi(|x|,n+1))\), with \(C'=128C\).
  \item
    The proof chain has no external citation. The constant proved is \(c\approx10^{-13}\) (V13-1). Numerically, the two-sided form can hold only for \(c\le c^*\approx0.137\), and it fails at \(c=0.2\); the one-sided (G) holds numerically for \(c\le0.2\) and \(n\le1024\), with threshold \(\approx0.2048\) (V13-2, V16 c6). Every use in this note needs only some \(c>0\).
  \item
    \textbf{Wording (version 2.3, PAT C2, C3).} Theorem 1 and (G) are \textbf{new only as stated} (unbounded jumps with exponential moments, uniform in both endpoints and in all \(n\)), \textbf{not in form}: the bounded-jump analogue is Varopoulos 1999, Thm 5 (Var99); BMFR Prop. 8.3 and BoMa give the same \(V(x)V(\bar y)n^{-4}\) shape as a fixed-endpoint asymptotic; DRTW arXiv:2003.03647v1, Lemma 6 and Prop. 8, give the closest statements for unbounded jumps: in convex cones, under polynomial moments, a fixed-start Gaussian survival bound \(P(|S(n)|\ge t,\tau_x\ge n)\le C\big(V(x)n^{-p/2}e^{-t^2/(cn)}+n^{-r}\big)\) for \(t\le n^{1/2+\kappa}\) (Lemma 6), with an additive error and a restricted range, and its local form (Prop. 8) {[}independent prior-art search, protocol v2, R07/R07bis; Lemma 6 checked on arXiv v1{]}; PAT calls the result an incremental technical lemma. The harmonic function \(\mathrm{Vb}\) is BMFR\textquotesingle s (Prop. 8.2 at the KMSW weights; \S{}4.1 (F2)). Varopoulos\textquotesingle{} paper was not read (paywalled); its hypotheses are taken from two agreeing secondary sources. DW-rev Thm 3(a) gives uniform survival only (\S{}4.12).
  \end{itemize}
\item
  \textbf{The discrete encoding in band language} (\S{}2): the rules (B0)--(B3), the internal graphs \(G_I^+\) with face links (needed because the naive internal graph is disconnected with probability exactly \(1/8\) for one-step windows), and the scalar tests of Lemmas D.1--D.5. {[}P, ref. V14, V15.{]}
\item
  \textbf{Imaginary-geometry proofs of the fibre facts at \(\kappa'=12\)} (\S{}3): G0--G4, BF1\ensuremath{{}^{\prime}}, BF1, and Theorem D (cells are closed disks; a full Jordan-curve and Schoenflies proof). {[}P given C, ref. V14. Since version 2.3 their two DMS proof-internal inputs, (I2) and the L. 8.8 record statement, are proved in CS (P given C, ref. V21); Theorem D Step 4 repaired (ChatGPT 5C).{]}
\item
  \textbf{Theorem 2.6\_bp} (Lemma 15.2 in KMSW band language) with Lemma 2.11\_bp, Props 2.13\_bp and 2.17\_bp (\S{}6). {[}P given C; ref. V15.{]}
\item
  \textbf{A strong-approximation contour coupling} (Lemma 2.2\_bp, \S{}5) in place of the exit-sign embedding (15.17), which has no analogue for KMSW steps. {[}P given C: Zai98 Cor. 1.4; ref. V16.{]}
\item
  \textbf{Section 19\_bp} (\S{}7): the excursion densities from (G), the explicit bound \(q_L(0,0)\ge\frac3{512}L^{-4}\), the excursion time modulus, the measures, and the reduction from the KMSW excursion map \(M_L\) to the Baxter-uniform orientation \(P_n\). {[}P / P-sk given C; ref. V16.{]} The identity \(8^Lq_L(0,0)=\mathrm{Baxter}(L-1)\) behind the bound is known (KMSW with BMFR \S{}3 and \S{}9.1, Baxter\textquotesingle s formula; PAT C6); only the explicit constant \(\frac3{512}\) is ours.
\item
  \textbf{Lemma 15.4\_bp} (\S{}6.10; full proof in \texttt{bipolar/\allowbreak{}L154\_\allowbreak{}bp.\allowbreak{}md}): source Lemma 15.4 with the joint two-dimensional density (15.8)\(_{\rm bp}\), a 2D local limit theorem and 2D bridge bounds in place of the one-dimensional argument, which holds only at \(\rho=0\) (V17 F1). {[}P-sk given C; new in version 2; ref. V18 (correct; P \ensuremath{\approx} 0.96 given the kept source paragraphs).{]}
\item
  \textbf{Lemma 13.G(g)\_bp (lift of internal paths)} (\S{}2.3): an optimal internal path of \(G_I^+\) is a full-graph path with trace in \(I\), and conversely. {[}P; new in version 2.3; V22 C1; script-checked.{]}
\end{enumerate}

\hypertarget{bn-dependencies-on-gammasqrt2-found-in-the-source-and-in-rn-and-their-replacements}{%
\subsubsection{\texorpdfstring{0.3 Dependencies on \(\gamma=\sqrt2\) found in the source and in RN, and their replacements}{0.3 Dependencies on \textbackslash gamma=\textbackslash sqrt2 found in the source and in RN, and their replacements}}\label{bn-dependencies-on-gammasqrt2-found-in-the-source-and-in-rn-and-their-replacements}}

Four places in the source or RN use independence of the two coordinates of the contour, which holds only at \(\gamma=\sqrt2\) (correlation 0), in a fibre-fact argument, a citation or a density computation. K12 \S{}8.2 found the first three {[}ref. V14{]}. V17 found the fourth (F1); its repair is new in version 2 and checked by one referee, V18. None transfers to \(\rho=-1/2\). All four are replaced.

The preprint has \textbf{further instances}, all replaced (Fable 10, cosmetic): explicit walk computations rather than silent uses. BP\textquotesingle s fragments identify them; they are listed below under "Other tree-specific steps replaced". (i) Source \S{}15.5, \ensuremath{\ell}9997: "Take independent two-sided Brownian motions \(W_1\), \(W_2\)", the exit-sign embedding (15.17), replaced by Lemma 2.2\_bp (\S{}5.2; the construction \ensuremath{\ell}9997--10012 is not used). (ii) The proof of source Lemma 19.1, \ensuremath{\ell}11467: "Given the number \(J\) of first-coordinate moves in \(m\) steps, the two coordinate walks are independent", with (19.7)--(19.8), and (19.12) with the schedule argument \ensuremath{\ell}11570--11600; dropped (\S{}7.2). (iii) The source\textquotesingle s Lemma 15.3 instance (\ensuremath{\ell}9371ff), replaced by Lemmas 15.3a\_bp and 15.3\_bp (row 4). The pointer in the proof of source Lemma 16.2 (\ensuremath{\ell}10163: "uses the independent Brownian contour coordinates") is the dependency of row 1, in a lemma that RN replaces (Fable 11, withdrawn).

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\#
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Place
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
What it uses
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Replacement
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1 & Proof of BF1\ensuremath{{}^{\prime}} (mixed classes excluded), source \ensuremath{\ell}8477--8484 and DMS \S{}1.3 fn. 2 & polarity of points for planar Brownian motion built from independent reflected coordinates & K12 \S{}6.6: the IG4 interaction rule \(n=1\) (G1(c)), applied to boundary paths through (I2), with G2 and G3 (\S{}3.3 here) \\
2 & RN Lemma 3.10, citation "{[}13, \S{}1.3{]} (v4)" & the \(\gamma=\sqrt2\) picture of independent excursions (Moore\textquotesingle s theorem) & DMS \S{}8.2 (Thm 8.18) together with K12 \S{}6.12 (sphere fibre facts on \((0,1)\), P-sk); Lemma 3.10\_bp (\S{}7.4) \\
3 & RN \S{}4.1, row "BF (fibre facts)": "standard for independent coordinates" & independence & K12 \S{}\S{}6.5--6.7; \S{}3.3 here. The same row\textquotesingle s "Section 8 assumes \(\kappa'\in(4,8]\)" applies to DMS \S{}8.1 only (\S{}3.2) \\
4 & Proof of source Lemma 15.4: \ensuremath{\ell}9390 (with \ensuremath{\ell}9371--9372), \ensuremath{\ell}9430--9462, (15.9)--(15.10) and the bridges, \ensuremath{\ell}9469--9503 & independent coordinate walks: "First treat one coordinate" (\ensuremath{\ell}9430) and "Multiply Equation (15.8) for the two coordinates" (\ensuremath{\ell}9462); the one-dimensional LCLT (15.9)--(15.10); one-dimensional bridge bounds & Lemma 15.4\_bp (\S{}6.10; \texttt{bipolar/\allowbreak{}L154\_\allowbreak{}bp.\allowbreak{}md}): the joint density (15.8)\(_{\rm bp}\) with a block-diagonal unimodular offset map for \((T_X,T_Y)\), a 2D LCLT by Fourier inversion, 2D bridge bounds; P-sk given C. The source\textquotesingle s Lemma 15.3 instance of the same pattern (\ensuremath{\ell}9371ff) was already replaced by Lemmas 15.3a\_bp and 15.3\_bp (\S{}2.6) \\
\end{longtable}

V14 \S{}2.5 adds a structural remark: the mixed-orientation event behind BF1\ensuremath{{}^{\prime}} is critical for every correlation (it fails at \(\rho=0\) by polarity, fails at \(\rho=-1/2\) by \(n=1\), and occurs for \(\rho>0\), where \(\kappa'<8\) and pinch points exist). So no soft Brownian argument can replace the structural input \(n=1\).

\textbf{Other tree-specific steps replaced} (T26 \S{}10, S15, S13; all ref. V14--V16):

\begin{itemize}
\tightlist
\item
  the strip rule of the tree\textquotesingle s band language is deleted; exact integer level equality with one-sided skip-free hits replaces "nearest lattice level" (Lemma D.2);
\item
  the scalar test (15.5) holds exactly, with no full-step convention (Lemma D.3);
\item
  the tree\textquotesingle s "each step costs 0 or \(1/B_n\)" becomes "0, \(1/B_l\) (edge) or \(i_r/B_l\) (face link)"; the overshoot is controlled along a fixed subsequence (Lemma 9.1);
\item
  the exit-sign Brownian embedding (15.17) is replaced by the strong approximation of Zai98 Cor. 1.4 (Lemma 2.2\_bp);
\item
  the parity lattices of Section 19 are dropped (\(\nu(0,0)=1/8\), so the walk is strongly aperiodic), and (19.7)--(19.8), (19.12) are dropped;
\item
  the chart \(1/2+z/128\) becomes \(1/2+z/512\) and the index shift 21 becomes 24, because \(\gamma Q_\gamma=8/3\) (\S{}8).
\end{itemize}

\textbf{No dependency on \(\kappa'\le8\)} was found in DMS \S{}8.2 (K12 \S{}3, \S{}8.1; ref. V14). The hypothesis "\(\kappa'\in(4,8]\)" of DMS p. 137 is the standing hypothesis of DMS \S{}8.1 only, which identifies the covariance; GHMS v2 Thm 1.1 replaces it for \(\gamma\in(0,\sqrt2)\).

\hypertarget{bn-what-is-verbatim}{%
\subsubsection{0.4 What is verbatim}\label{bn-what-is-verbatim}}

"Verbatim" means: the RN or source proof is used word for word, with bipolar inputs. Three kinds must be distinguished.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{RN \S{}1 (Theorem 1.10 and everything it rests on).} Used as a black box. It is condition (1) of the Main Theorem.
\item
  \textbf{Verbatim transfers re-read by a fragment and checked by a referee.} Examples: source Lemmas 14.2--14.4 (S13 \S{}5, with edits E1, E2; V14), R4 Lemmas 3.3--3.7 inside Theorem 2.6\_bp (T26 \S{}4; V15; here Lemmas T3.3\_bp--T3.7\_bp, \S{}6.3), the source proof of Lemma 15.3 (S13 \S{}6; V14), RN Lemmas 3.9 and 3.11 and source \ensuremath{\ell}11795--11890 (S15; V16).
\item
  \textbf{Verbatim by BP\textquotesingle s classification, re-read by V22 (version 2.3).} BP labels the following \textbf{V} (or V given the bipolar rows), and no fragment re-read them for the bipolar model. V17 re-read them for parameter dependence only, not line by line (V17 F3), and found that all of them transfer except source Lemma 15.4 (F1). V22 has since re-read the first two groups line by line for the bipolar model (RN Prop. 2.16 apart from Lemma 15.4 and Props 15.5, 15.9): no item fails, there is no fatal or serious finding, and the one minor fix is the lift, Lemma 13.G(g)\_bp (\S{}2.3); its other items (C2--C9) are cosmetic and applied here. V22 is an instance of the same AI system as the earlier referees:

  \begin{itemize}
  \tightlist
  \item
    RN Prop. 2.4, Def. 2.8, Thm 2.9 (Route A), Lemma 2.10, Lemma 2.12, Def.--Lemma 2.15, Prop. 2.16, Lemma 2.21, Thm 2.22 (as statements; T26 and S15 cite some of them);
  \item
    RN \S{}3.1 (Def. 3.1, Lemma 3.2, Props 3.3, 3.5, 3.8, Lemmas 3.4, 3.6, 3.7), i.e. source Section 17 in bipolar form ("Section 17\_bp"). BP \S{}6.2 planned a "Section 17 verbatim pass"; no fragment did it, and V22 did it in version 2.3;
  \item
    source Props 15.5, 15.9, which BP calls model-free (V15 took them as C), now used \textbf{given Lemma 15.4\_bp}. Source Lemma 15.4 itself is \textbf{not} model-free: its proof uses independent coordinates and a one-dimensional local limit theorem (V17 F1). It is replaced by Lemma 15.4\_bp (\S{}6.10), whose new part is P-sk given C and checked by one referee, V18.
  \end{itemize}

  Up to version 2.2 these were listed in \S{}10.3 as the main unverified part of the proof path, with the status "P given C, by BP\textquotesingle s classification", not "ref.". Since version 2.3 the first two groups carry "re-read for the bipolar model by V22" (\S{}6.1, \S{}7.1, \S{}10.3). Both external reviewers named this part as the weakest (ChatGPT: Lemma T3.7\_bp(ii) / Prop. 13.4(2)\_bp feeding RN Prop. 2.16; Fable: \S{}7.1 and the "BP only" rows of \S{}6.1); V22 answers that request with a re-reading by the same AI system, not by an independent referee.

  In version 2.2, V20 re-derived source Props 15.5 and 15.9 and the identification clause of RN Prop. 3.8(3), and found them model-free given Lemma 15.4\_bp; it also checked that RN Thm 2.9 (Route A) is model-free (V20 F3.4). \S{}10.3 records this row by row.
\end{enumerate}

\hypertarget{bn-review-table}{%
\subsubsection{0.5 Review table}\label{bn-review-table}}

The referee probabilities are the referees\textquotesingle{} subjective estimates. This note does not re-estimate them.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Report
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Text
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Verdict
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Worst finding
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
P(correct after corrections)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Other figures
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
V13 & G & correct & minor: two-sided Theorem 1 false at \(c=0.2\) (claim restricted to (G)) & 0.95 (written proof) & (G) true: 0.995; fatal error \(\le0.01\) \\
V14 & S13 & correct & minor: Lemma 13.G(c) second path false for incomplete walks (unused) & 0.92 & discrete core \ensuremath{\approx} 0.98 \\
V14 & K12 & correct at DMS \S{}8.2 rigour & minor: status label of (I2), citations & 0.85 & Theorem D given G2, G4: \ensuremath{\approx} 0.97; BF1\ensuremath{{}^{\prime}} replacement given the DMS sketches: \ensuremath{\approx} 0.95 \\
V15 & T26 & correct & minor: quantifiers in (ii\ensuremath{{}^{\prime}}), (iv); reach of BF1\ensuremath{{}^{\prime}} overstated & 0.88 (Thm 2.6\_bp and dependants, jointly, given cited and forward items) & D.1--D.5: 0.99; K.1--K.4: 0.97; (i),(ii),(ii\ensuremath{{}^{\prime}}),(iv): 0.95; (iii): 0.92; Lemma 2.11\_bp: 0.95; Prop. 2.13\_bp: 0.88; Prop. 2.17\_bp: 0.90 \\
V16 & S15 & correct & minor: sign error in the end-block reversal of (19.5)\_bp & 0.92 (given the cited items) & Lemma 2.2\_bp: 0.98; (19.4)--(19.6)\_bp: 0.98; Prop. 8.1, Lemma 19.4\_bp, Prop. 11.1: 0.95; fatal error \(\le0.02\) \\
V17 & this note (version 1) & correct as a conditional claim; no fatal finding & serious but fixable: F1 (source Lemma 15.4 is not model-free; repaired by Lemma 15.4\_bp, \S{}6.10) & (a) 0.77 (the note\textquotesingle s own reasoning, after V17\textquotesingle s corrections) & (b) 0.71 (the main theorem, given RN\textquotesingle s framework and the cited external results); (c) 0.35, range 0.25--0.45 (end to end, including RN\textquotesingle s trust base) \\
V19 & source Section 8 arguments used through RN Theorem 1.10 and Prop. 2.20\_bp: Props 8.15, 8.26 (singleton order), Lemmas 8.19, 8.20, Cor. 8.6(1) with Lemma 8.5 (upper), Prop. 8.31, Lemma 8.32 & all correct; no fatal or serious finding; nothing depends on \(\gamma\ge\sqrt2\) or on independent coordinates & minor (scope): Cor. 8.6(1) runs before \(C<\infty\) and needs the model\textquotesingle s unconditional concatenation (here Prop. 2.17\_bp, P-sk) and all-pairs outer-circle connections & per item, as used: Prop. 8.15: 0.95; Lemma 8.19: 0.97; Lemma 8.20: 0.93; Prop. 8.26 (singleton): 0.92; Cor. 8.6(1) with Lemma 8.5 (upper): 0.93, also for the bipolar model; Prop. 8.31: 0.95; Lemma 8.32: 0.99 & end to end: this note 0.35 \ensuremath{\to} \ensuremath{\approx} 0.38 (range 0.33--0.43); RN\textquotesingle s tree half 0.55 \ensuremath{\to} \ensuremath{\approx} 0.60 (range 0.55--0.65) \\
V20 & source Section 15 arguments used verbatim: Props 15.5, 15.9, Lemma 15.7 and Route A, the identification \(\lambda=Cu^p\); V3 F10a & all match; no fatal or serious finding on the path; Props 15.5, 15.9, Route A and the identification are model-free given Lemma 15.4\_bp & cosmetic for this note: F3.3 (Lemma 15.7 is not on the bipolar path); minor items F1.3, F1.5, F2.1, F4.1, F4.2 concern RN\textquotesingle s wording & per item, as used (bipolar): Prop. 15.5: 0.97; Prop. 15.9: 0.97; Route A as a complete replacement of Lemma 15.7: 0.97; \(\lambda=Cu^p\) given dyadic rigidity: 0.96; F10a fix harmless: 0.99; Lemma 15.7 itself \ensuremath{\approx} 0.6 (not used) & end to end: this note 0.35 \ensuremath{\to} \ensuremath{\approx} 0.38 (range 0.30--0.45); RN\textquotesingle s tree half 0.55 \ensuremath{\to} \ensuremath{\approx} 0.59 (range 0.50--0.65) \\
V18 & L154 (Lemma 15.4\_bp) and its integration (version 2) & correct & minor: M1 (a KMSW string must record the \((0,0)\)-steps; applied) & \ensuremath{\approx} 0.96 given the kept source paragraphs & \ensuremath{\approx} 0.92 including the risk in those paragraphs \\
V21 & CS and GN (trust-base proofs) & CS: all four steps correct as "P given C"; GN correct & minor: Thm 2.0(c) is a definition plus a citation; a removable forward reference; the pathwise reading of DMS Thm 1.9 must be stated; GHS L. 3.7 left as C, but it has a two-line proof & CS 0.80; GN 0.88 & CS Step 3: 0.95, Step 4: 0.90, Step 2: 0.90, Step 1: 0.85; GN Task 1: 0.95, Task 2: 0.90 \\
V22 & RN \S{}3.1 (Section 17) and the "V" / "BP only" rows of \S{}6.1 and \S{}10.3, re-read line by line for the bipolar model & no item fails; no fatal or serious finding & minor: the lift (C1, now Lemma 13.G(g)\_bp); C2--C9 cosmetic & transfer correct after C1--C9: \ensuremath{\approx} 0.95; \S{}7.1 and the rows correct for the bipolar model: \ensuremath{\approx} 0.85 (0.78--0.90) & end to end: this note \ensuremath{\approx} 0.41 (0.33--0.47) \\
V23 & RN Lemma 1.18 and the interfaces of RN Prop. 1.19 (blind re-derivation) & no error & minor: measurable choice of witnesses (V23-1, applied in RN) & Lemma 1.18: 0.97; Prop. 1.19 interfaces: 0.94; tangent and forcing chain: \ensuremath{\approx} 0.82 (0.75--0.88) & end to end: this note \ensuremath{\approx} 0.40 \ensuremath{\to} \ensuremath{\approx} 0.41 (0.35--0.46); RN\textquotesingle s tree half \ensuremath{\approx} 0.60 \ensuremath{\to} \ensuremath{\approx} 0.62 (0.55--0.67) \\
external, cross-vendor (ChatGPT) & this note (v2.2), RN (v2.2) and the source; no fragments & final (after an adversarial second pass): 0 fatal, 0 serious, 1 minor confirmed; "major verification revision, not rejection" & minor: Theorem D Step 4 (Finding 5C; repaired in \S{}3.4) & (b) proof correct given RN and its stipulated inputs: 50\% & (a) main theorem true: 85\%; end to end including RN\textquotesingle s trust-base risk: \ensuremath{\approx} 35\%; weakest step: Lemma T3.7\_bp(ii) / Prop. 13.4(2)\_bp feeding RN Prop. 2.16 \\
external, Claude Fable 5.2 & this note (v2.2), RN (v2.2) and the source; no fragments or scripts & final (second pass): no finding survives as fatal, serious or minor; items 2, 7, 10, 13 confirmed as cosmetic (applied: \S{}1.3, \S{}6.9, \S{}0.3, \S{}4.12) & cosmetic only & (b) proof correct given RN: \ensuremath{\approx} 0.6 (0.45--0.72) & (a) theorem true: 0.97; repairable without a new idea: \ensuremath{\approx} 0.8; unconditional: 0.15--0.2; weakest step: \S{}7.1 and the "BP only" rows of \S{}6.1; outside the note RN Lemma 1.18, Prop. 1.19 \\
\end{longtable}

BP\textquotesingle s own estimates (before any fragment): a draft at RN\textquotesingle s rigour with (G) at P-sk, about 0.65; with (G) written out, about 0.45; "referee-defensible overall", about 0.35, inheriting RN\textquotesingle s residual risk. V17 was the first referee to estimate the end-to-end conclusion of this note: about 0.35 (row V17, (c)). Its (a) and (b) refer to the note after V17\textquotesingle s corrections, which version 2 applies; Lemma 15.4\_bp, the repair of F1, was then checked by no referee (V18 has since reviewed it, row V18). V19 and V20 each update the end-to-end figure to about 0.38 (rows V19, V20); each applies only about half of its raw update, because it is an instance of the same AI system as the earlier referees. RN\textquotesingle s referee V11 estimated RN\textquotesingle s end-to-end conclusion for the tree half at about 0.5 (RN \S{}4); condition (1) inherits the Section 8 part of that risk. V12 raised that figure to about 0.55, and V19 and V20 put it at about 0.60 and 0.59 (RN \S{}4). Taking V19 and V20 together, the end-to-end estimates are about 0.6 (tree half) and about 0.4 (bipolar); all referees are instances of one AI system, so these are not independent confirmations.

\textbf{Version 2.3.} V22 re-read the verbatim rows and Section 17 for the bipolar model and puts this note at \textbf{\ensuremath{\approx} 0.41} end to end (0.33--0.47); V23 re-derived the tangent and forcing steps of RN Theorem 1.10 and puts this note at \textbf{\ensuremath{\approx} 0.41} (0.35--0.46) and RN\textquotesingle s tree half at \textbf{\ensuremath{\approx} 0.62} (0.55--0.67). These are the combined internal estimates, end to end: \textbf{\ensuremath{\approx} 0.62 (tree half) and \ensuremath{\approx} 0.41 (bipolar)}. The external reviewers\textquotesingle{} figures stand alongside: ChatGPT \ensuremath{\approx} 35\% end to end (50\% given RN, 85\% that the theorem is true); Fable 0.15--0.2 unconditional (\ensuremath{\approx} 0.6 given RN, 0.97 that the theorem is true). \emph{Caution.} All internal referees (V13--V23) and the authors of the fragments and of this note are instances of one AI system; their agreement is not independent confirmation, and every figure here is a subjective estimate. The two external reviews are the only checks from outside that system (Fable is another model of the same vendor); they saw only the notes and the source.

\hypertarget{bn-conflict-register}{%
\subsubsection{0.6 Conflict register}\label{bn-conflict-register}}

{[}\textbf{new}{]} The rule is: where two texts conflict, follow the version endorsed by the latest referee. Each entry is resolved in the text where it occurs.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\#
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Conflict
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Adopted
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Why / where
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
CF1 & \(A_0\): BP gives \(A_0^k=\frac12+\frac14\sum_i i^k2^{-i}\) (value \(A_0=29.148032\) at \(k=53\)); S13 Lemma 14.0\_bp gives the exact \(A_0^k=\frac9{16}+2^{k-4}+\mathrm{Fub}(k)/4\) & S13 (exact): \(A_0=28.769308\) (S15 \S{}12.6) & BP\textquotesingle s formula is \(E c_1^k\), an upper bound (S13 D1). V14 checked Lemma 14.0\_bp; V16 recomputed \(A_0\). \S{}2.5, \S{}8.5 \\
CF2 & BP: \(X_I\le\sum_{r\in I}\max(1,i_r)\); S13: \(X_I\le\sum_{a<r\le b}c_r\) & S13 & the measurable form for \(I=[a,b]\) (S13 D2, S15 D-g; V14, V16). \S{}2.5 \\
CF3 & BP: Lemmas 14.2--14.4 \textbf{V}; S13: V with edits E1, E2 & S13, plus V14 C4 & V14 endorsed E1, E2 and added the compactness line. \S{}2.5 \\
CF4 & BP: Lemma 15.3 \textbf{K}; S13: K plus a short R & S13 & S13 D4; V14 \S{}5.7. \S{}2.6 \\
CF5 & BP \S{}5.6 cites "KMSW Rem. 2" for the Baxter-uniform model & KMSW v2 Thm 2 and Rem. 3 & S13 D5; V14. \S{}2.1 \\
CF6 & S13 Lemma 13.G(c) asserts a second path of \(j_r+2\) edges and that the link cost \(\min(i_r,j_r+2)\) "would also do", in general; S13 \S{}7 "Not a discrepancy" & restricted to complete walks and the UIBOM & V14 C1 (counterexample for incomplete walks). Nothing uses it. \S{}2.3 \\
CF7 & BP item 6: cells are disks, P-sk; K12 Theorem D: P & P & K12 \S{}8.3 item 6; V14 \S{}3 checked every step. \S{}3.4 \\
CF8 & BP \S{}4 item 1 quotes GHMS Thm 1.1 for \(\gamma\in(0,2)\) & \(\gamma\in(0,\sqrt2)\) & K12 \S{}8.3 (pdftotext dropped the \ensuremath{\surd}); V14 confirmed in the v2 source. \S{}3.1 \\
CF9 & BP: \(\theta_c\) from IG4 Thm 1.7, and "stronger than at \(\kappa'=8\)" & IG4 (3.14), p. 108; reworded (the difference is the margin) & K12 \S{}8.3 item 3; V14. \S{}3.1 \\
CF10 & BP item 7: properness from IG4 Thm 1.12 & DMS L. 8.11, or K12 \S{}6.10 & IG4 Thm 1.12 is transience of flow lines (K12 \S{}8.3 item 7; V14). \S{}3.5 \\
CF11 & BP row Lemma 3.11: root fibre from positivity of both coordinates plus properness & K12 \S{}6.11: MS15 Thm 1.1, the area time change, BF4; positivity not needed & K12 \S{}8.3; V14; S15 \S{}7 follows. \S{}3.5, \S{}7.4 \\
CF12 & K12 labels (I2) and the L. 8.8 record statement plain \textbf{C} & "C (proof-internal sketch in DMS v4; same footing as DMS L. 8.13/Thm 8.18)" up to version 2.2; since version 2.3 both are \textbf{P given C} (CS Thm 3.5; CS Thm 4.0, Cor. 4.6, with (BM) read pathwise) & V14 K1; V21 (the latest referee). \S{}3.1 \\
CF13 & K12 \S{}6.10 step 6 cites IG4 Thm 1.19 for the past & the \(h+\pi\chi\) reversal symmetry (as in K12 \S{}6.4) or DMS fn. 4 & V14 K5 (IG4 Thm 1.19 is chordal; SLE\(_{12}\) reverses to SLE\(_{12}(2;2)\)). Moot, since DMS L. 8.11 is cited. \S{}3.5 \\
CF14 & Reach of BF1\ensuremath{{}^{\prime}}: T26 \S{}4 remark, \S{}10, \S{}13.2, and K12 \S{}9, list it among the inputs of Theorem 2.6\_bp generally & BF1\ensuremath{{}^{\prime}} enters only through locality (Lemma T3.3\_bp "\ensuremath{\Rightarrow}", used in Lemma T3.7\_bp(ii)) and through BF1\textquotesingle s single-coordinate clause in Lemma 2.11\_bp(b) for general pairs; not capture, not realization & V15 C1, \S{}3.10. \S{}6.3 \\
CF15 & T26 and S15 \S{}15.3 record BF1\ensuremath{{}^{\prime}} as "author only; review V14 pending" & ref. V14 & V14 reviewed K12 \S{}6.6 (\ensuremath{\approx} 0.95 given the DMS sketches). \S{}3.3 \\
CF16 & BP: strong approximation by "Zaitsev Thm 1.3, as in GHS \S{}1.4", or Einmahl 1989 & Zai98 \textbf{Cor. 1.4}, p. 43 & S15 D-a; V16 checked the quotation verbatim. Einmahl not read, not used. \S{}5.2 \\
CF17 & BP: (19.9)\_bp from DW 1805.01437v2 Cor. 3; the (19.4)\_bp limit from DW Thm 6 or Baxter asymptotics & DW 1110.1254v3 \textbf{Thm 5} (uniform in the endpoint); the limit by Chapman--Kolmogorov & S15 D-b; V16 \S{}3.6. \S{}7.2 \\
CF18 & BP: at the excursion ends "{[}0,1{]} costs \ensuremath{\le} 1" and the end "by reversal" & \(D([0,1])=0\), \(D([L-1,L])\le2\); end blocks via the reversed density \(f^{\rm end}\) & S15 D-c; V16 \S{}3.8. \S{}7.2, \S{}7.5 \\
CF19 & G \S{}3.10: "c is tiny, roughly \(10^{-8}\)" & about \(10^{-13}\) & V13-1. \S{}4.10 \\
CF20 & G \S{}1, \S{}3.10: "c = 0.2 already works"; S15 \S{}6: "(19.3)\_bp holds with constant 1 for \(c\le0.2\)" & only for the one-sided (G), and only for \(n\le1024\) (numerics); two-sided Theorem 1 needs \(c\le c^*\approx0.137\) & V13-2; V16 c6. \S{}4.11 \\
CF21 & S15 (19.5)\_bp: end-block reversal \(\omega^*_j:=\overline{(\omega_l-\omega_{l-j})}\) & \(\omega^*_j:=-\overline{(\omega_l-\omega_{l-j})}=\overline{(\omega_{l-j}-\omega_l)}\) & V16 m1 (the printed map does not preserve the free law). \S{}7.2 \\
CF22 & S15 (19.4)\_bp upper constant \(32C\) & \(2C\) (\(W(0)=2\)) & V16 c4. \S{}7.2 \\
CF23 & S15 cites only S13 Lemma 14.2\_bp for (19.2)\_bp and Prop. 8.1 & add the uniform norm control (17.12)\_bp / (17.19)\_bp (Prop. 17.2 / Thm 17.3 in bipolar form; one \(K\) for all \(L\)) & V16 m2. \S{}7.1, \S{}7.2, \S{}7.5 \\
CF24 & S15 Def. 2.1\_bp: "this time change only shifts the field by a deterministic constant" & the DMS contour is \(\Psi(B)\) for a deterministic linear time--space map commuting with every \(S_v\) & V16 m3. \S{}5.1 \\
CF25 & Kallenberg numbers: RN Def. 2.1 cites the randomization lemma as "Lemma 4.22, number to check"; S15 "number to check" & FMP 2nd ed. (2002) Lemma 3.22 (randomization), Thm 4.30, Thm 6.10 (transfer), as stated by V16 & V16 c9 is the latest. Version 2.3: confirmed by GN \S{}2.1 (secondary sources: published citers) and V21 T-1; RN\textquotesingle s "Lemma 4.22" is the 3rd-edition number and RN v2.3 now reads Lemma 3.22. "Number to check" is removed. \S{}5.1, \S{}9.1 \\
CF26 & S13 Lemma 13.L and Lemma 15.3\_bp (iii) carry \textbf{C\_fwd}; T26 carries C\_fwd on Thm 2.5\_bp and Def. 2.1\_bp & discharged by S15 (Prop. 8.1; Lemma 2.2\_bp; \S{}13) & S15 \S{}13 found no mismatch; V16 \S{}3.13 agreed. \S{}10.2 \\
CF27 & T26 Prop. 2.13\_bp header tags Lemma 14.2\_bp as proved & C (P-sk in S13) & V15 C10. \S{}6.6 \\
CF28 & T26 Lemma 9.1: overshoot bound stated with \(2TN^{-2}\) and \(\kappa_l\) implicit & \(\kappa_l(J):=\max(1,\max c_r)/B_l\); the D.5 tail at \(m=3j+1\), bound \(\lvert J\rvert2^{-2j-1}\) & V15 C8. \S{}6.7 \\
CF29 & K12 \S{}0 item 4, \S{}4 row 20, \S{}8.4: KMSW, DuW, GHS, rigidity, KMT marked \textbf{X} ("not re-read here") & not open: scope labels of K12. KMSW and GHS are the C inputs of S13 (V14 checked GHS Rem. 1.3, DG Thm 1.6, KMSW Rem. 3); DuW, KMSW Prop. 4 and Thm 9, and Zai98 are the C inputs of S15 (V16 checked Zai98 verbatim); rigidity is condition (1) & \S{}9.1, \S{}10.4 \\
CF30 & BP Lemma 2.18 row: "the \ensuremath{\approx} 0.25 \(A_j\) perturbation constant changes" & \ensuremath{\approx} 0.55--0.75 \(A_j\) at an identified cut for a shift \(n^{3/4}\); a \(\sqrt n\) shift decays & S15 D-e; {[}N{]} only, not used. \S{}8.6 \\
CF31 & S15 \S{}15.3 lists K12 \S{}6.12 (sphere fibre facts) as "P-sk, author only" & P-sk, ref. V14 & V14 \S{}1.1 verdict table: "acceptable as P-sk" (V14 is later than the S15 draft of \S{}15.3). \S{}3.5, \S{}7.4 \\
CF32 & BP \S{}2.3 row "Lemma 15.4, Props 15.5, 15.9: \textbf{V}" and BP\textquotesingle s row Prop. 2.16 ("model-free"); T26 \S{}11 item 9 and V15 take Lemma 15.4 as C & the proof of Lemma 15.4 is not model-free (independent coordinates, one-dimensional LCLT); it is replaced by Lemma 15.4\_bp; Props 15.5, 15.9 are used given Lemma 15.4\_bp & V17 F1 (the latest referee). \S{}0.3 row 4, \S{}6.10, \S{}10.1 row 33, \S{}10.3 (version 2) \\
CF33 & The version header (v2.1) reports V18\textquotesingle s review of Lemma 15.4\_bp; the body of versions 2--2.2 (\S{}0.1, \S{}0.2 item 7, \S{}0.3, \S{}6.9, \S{}6.10, \S{}9.3, \S{}10) still said "author only" / "checked by no referee" & ref. V18 (correct; P \ensuremath{\approx} 0.96 given the kept source paragraphs) & V18; Fable 5 found the inconsistency. Version 2.3 \\
CF34 & Theorem D Step 4: the condensed sentence of versions 1--2.2 versus K12 \S{}6.9\textquotesingle s full proof & the argument of ChatGPT 5C (Step 3 identity, continuity, area parametrization), consistent with K12 \S{}6.9, which was already valid & external review (ChatGPT 5C, minor), checked against K12 \S{}6.9 and \S{}3.4. Version 2.3 \\
CF35 & Novelty: versions 1--2.2 left the literature status of Theorem 1, \(\mathrm{Vb}\) and the \(q_L(0,0)\) identity open, called (G) "the result of independent interest", and did not cite BMFR & PAT: (G) new only as stated (Varopoulos 1999 Thm 5 for bounded jumps; BMFR Prop. 8.3, BoMa for the fixed-endpoint shape); \(\mathrm{Vb}\) = BMFR Prop. 8.2 at \(p=\infty\); the \(q_L(0,0)\) identity known (KMSW, BMFR \S{}3, \S{}9.1) & PAT (independent novelty referee); Fable 13. \S{}0.2, \S{}4, \S{}4.12, \S{}7.2. Version 2.3 \\
\end{longtable}

No conflict concerns a mathematical claim that one referee found false and another found true, except two claims that a referee found false and that nothing uses: CF6 (V14 C1) and the two-sided half of CF20 (V13-2). CF32 is different: a claim of BP, which no referee had checked, that V17 found false and that the proof path used; it is repaired by Lemma 15.4\_bp, whose conclusion is that of source Lemma 15.4. The sign error CF21 is in a proof step; with the corrected sign the stated conclusion holds (V16 m1).

\hypertarget{bn-prior-art}{%
\subsubsection{0.7 Prior art}\label{bn-prior-art}}

PA (2026-12-09) found no source that announces or proves GHP convergence (graph distance and measure) to the \(\gamma\)-LQG sphere for uniform bipolar-oriented maps, or for any \(\gamma<\sqrt2\) walk-encoded model. The source family on \texttt{openai/\allowbreak{}math} was unrevised at that date. Borga--Gwynne, arXiv:2510.26123v2, treats directed distances in bipolar-oriented triangulations only. arXiv:1905.00383, Conjecture 1.7 (as quoted in \texttt{lcdt\_\allowbreak{}ghp/\allowbreak{}prior\_\allowbreak{}art\_\allowbreak{}table.\allowbreak{}md}), lists bipolar orientations among the models to which it "should apply": "Examples of planar map models to which Conjecture 1.7 should apply include random planar maps weighted by the number of spanning trees (gamma = sqrt 2), the Ising model partition function (gamma = sqrt 3), the number of bipolar orientations (gamma = sqrt(4/3); {[}KMSW19{]}), or the Fortuin-Kasteleyn model partition function". PA found no work resolving it for \(\gamma<\sqrt2\). PA\textquotesingle s limits: keyword searches only, and the commit history of \texttt{openai/\allowbreak{}math} was not accessible. This note makes no priority claim.

\textbf{Prior-art table (PAT, version 2.3).} An independent novelty referee (\texttt{bipolar/\allowbreak{}prior\_\allowbreak{}art\_\allowbreak{}table.\allowbreak{}md}, with forward-citation and backward-reading searches) classifies the claims as follows. C1, the conditional main theorem: \textbf{new} (conditional; not pre-empted; confidence 0.85); Gwynne--Miller arXiv:1905.00383, Conjecture 1.7, poses it. C2, the bound (G): \textbf{partly known}; the bounded-jump analogue is Var99 Thm 5; as stated (unbounded jumps, both endpoints, all \(n\)) it is new but an incremental technical lemma (0.75). C3, \(\mathrm{Vb}\): \textbf{known in substance} (BMFR Prop. 8.2 at \(p=\infty\); 0.9). C4, the list of independence dependencies (\S{}0.3): \textbf{partly known}; the restriction to \(\gamma=\sqrt2\) is explicit in the source; the audit and Lemma 15.4\_bp are of erratum or adaptation type (0.8). C5, the repaired rigidity theorem for \(\gamma\in(0,2)\) (RN): \textbf{new} (conditional; 0.8). C6, the \(q_L(0,0)\) identity: \textbf{known}; only the constant \(\frac3{512}\) is ours (0.9). This note\textquotesingle s wording follows these verdicts (\S{}0.2, \S{}4.12, \S{}7.2). PAT recommends a recheck before any deposit.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{bn-setting-and-main-theorem}{%
\subsection{1. Setting and main theorem}\label{bn-setting-and-main-theorem}}

\hypertarget{bn-the-model}{%
\subsubsection{1.1 The model}\label{bn-the-model}}

Plane bipolar orientations and their KMSW encoding are recalled in \S{}2.1. For \(n\ge1\) let \(P_n\) be uniform among the \(\mathrm{Baxter}(n)\) plane bipolar orientations with \(n\) edges, with source \(S\) and sink \(N\). Its vertex set is \(V(P_n)\), \(d_n=d_{P_n}\) is graph distance using every edge (orientation forgotten), and two measures are used:

\begin{itemize}
\tightlist
\item
  the \textbf{uniform vertex measure} \(\nu^V=|V(P_n)|^{-1}\sum_v\delta_v\);
\item
  the \textbf{degree measure} \(\mu^P_n=\sum_v\deg_P(v)\,\delta_v/(2n)\).
\end{itemize}

The proof works with the \textbf{KMSW excursion map} \(M_L\) (\(L=n+1\)): the map sewn from a \(\nu\)-walk excursion of length \(L\) in \(Q\) from 0 to 0. It has edges \(e_0,\dots,e_L\), an outer face of degree 2, and \(P_L=M_L\setminus\{e_0,e_L\}\) has the law of \(P_n\) (Theorem 13.1\_bp(b), \S{}2.1; Prop. 11.1, \S{}7.7). On \(M_L\) the measures are the slot measure \(\mu_L\), the outdegree measure \(\nu^T_L\) and the uniform vertex measure \(\nu^V_L\) (Lemma 19.4\_bp, \S{}7.6).

\hypertarget{bn-the-limit}{%
\subsubsection{1.2 The limit}\label{bn-the-limit}}

As at \ensuremath{\ell}205--210: \((S,h)\) is the ordinary unit-area \(\gamma\)-quantum sphere (the quantum-sphere measure of {[}13, Def. 4.21(ii){]}, disintegrated at area one, with its distinguished points forgotten), here with \(\gamma=\sqrt{4/3}\). \(\mu_h\) is its quantum-area probability measure and \(D_h\) its intrinsic LQG metric, with one fixed deterministic multiplicative normalization ({[}23{]}, {[}22{]} of the source). \(X:=\mathrm{diam}_{D_h}S\in(0,\infty)\) a.s.

\hypertarget{bn-theorem-1.1_bp-formulation-new-from-s15-10-19.5_bp-and-source-19.21}{%
\subsubsection{\texorpdfstring{1.3 Theorem 1.1\_bp {[}formulation \textbf{new}, from S15 \S{}10 (\S{}19.5\_bp) and source (19.21){]}}{1.3 Theorem 1.1\_bp {[}formulation new, from S15 \S{}10 (\S{}19.5\_bp) and source (19.21){]}}}\label{bn-theorem-1.1_bp-formulation-new-from-s15-10-19.5_bp-and-source-19.21}}

\textbf{Theorem 1.1\_bp (main theorem).} For every positive integer \(n\) put
\[X_n:=\mathrm{diam}_{d_n}V(P_n),\qquad a_n:=\exp\!\big(m(\log X)-m(\log(X_n\vee1))\big),\tag{19.21}\]
where \(m\) is the center of source Lemma 2.4. Then \(a_n\to0\), and
\[\big(V(P_n),\,a_n d_n,\,\mu^P_n\big)\Longrightarrow(S,D_h,\mu_h)\]
in the Gromov--Hausdorff--Prokhorov topology on compact metric probability spaces modulo measure-preserving isometry, along all positive integers \(n\). The same holds with \(\nu^V\) in place of \(\mu^P_n\), and for the excursion maps \(M_L\), with the scale \(a_{L-1}\) (\(M_L\) minus \(e_0,e_L\) is \(P_L\), which has \(L-1\) edges; Prop. 11.1; Fable 2) and with \(\mu_L\), \(\nu^T_L\) or \(\nu^V_L\).

\textbf{Status.} {[}P-sk given C: conditions (1) and (2) of \S{}0.1.{]} The final step is \S{}19.5\_bp (\S{}7.7) {[}P-sk given C: \ensuremath{\ell}11875--11890 verbatim; S15 \S{}10; ref. V16{]}: source Lemma 2.5, whose hypotheses are supplied by Prop. 19.5\_bp with \(s_n=B_{n+1}\to\infty\), together with Prop. 11.1.

\hypertarget{bn-architecture-of-the-proof-new}{%
\subsubsection{\texorpdfstring{1.4 Architecture of the proof {[}\textbf{new}{]}}{1.4 Architecture of the proof {[}new{]}}}\label{bn-architecture-of-the-proof-new}}

The chain follows RN\textquotesingle s tree proof (RN \S{}0.1, "Route for trees"), with the bipolar inputs below. Each arrow is a statement of this note.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Discrete encoding} (\S{}2): Theorem 13.1\_bp, rules (B0)--(B3), the internal graphs \(G_I^+\), the norms \(A_j\) and Lemmas 14.1--14.4\_bp. {[}P / P-sk given C; ref. V14.{]}
\item
  \textbf{Continuum facts at \(\kappa'=12\)} (\S{}3): BF1--BF5, Theorem D, root fibre. {[}P given C; ref. V14. Since version 2.3, (I2) and the record statement of DMS L. 8.8 are P given C (CS, ref. V21), so no DMS proof-internal sketch remains on this path.{]}
\item
  \textbf{Kernel bound (G)} (\S{}4). {[}P; ref. V13.{]}
\item
  \textbf{Coupling} (\S{}5): Def. 2.1\_bp, Lemma 2.2\_bp, Lemma 2.3\_bp, Theorem 2.5\_bp. {[}P given C; ref. V16.{]}
\item
  \textbf{Axioms} (\S{}6): Theorem 2.6\_bp, Lemma 15.4\_bp (\S{}6.10) and the bipolar forms of RN \S{}2 give A0--A4 and A6 for the bipolar kernel system, hence Theorem 2.22\_bp (rigidity for the bipolar model) from RN Theorem 1.10. {[}P / P-sk given C; T26 ref. V15; S15 Part III ref. V16; Lemma 15.4\_bp ref. V18; the rows of \S{}6.1 that were "V by BP\textquotesingle s classification" re-read line by line for the bipolar model by V22, with one minor fix (Lemma 13.G(g)\_bp, \S{}2.3).{]}
\item
  \textbf{Section 17\_bp} (\S{}7.1): one normalization along the full sequence (Prop. 3.8\_bp). {[}P given C; re-read line by line for the bipolar model by V22, one minor fix (Lemma 13.G(g)\_bp); the identification clause of Prop. 3.8\_bp(3): P-sk given C, re-derived by V20 \S{}4.{]}
\item
  \textbf{Section 19\_bp} (\S{}7): excursion densities, sphere identification (Prop. 19.5\_bp), model reduction (Prop. 11.1), and \S{}19.5\_bp. {[}P / P-sk given C; ref. V16.{]}
\end{enumerate}

\hypertarget{bn-the-range-conditions-at-gammasqrt43-new-assembly-of-bp-k12-rn-facts}{%
\subsubsection{\texorpdfstring{1.5 The range conditions at \(\gamma=\sqrt{4/3}\) {[}\textbf{new} assembly of BP, K12, RN facts{]}}{1.5 The range conditions at \textbackslash gamma=\textbackslash sqrt\{4/3\} {[}new assembly of BP, K12, RN facts{]}}}\label{bn-the-range-conditions-at-gammasqrt43-new-assembly-of-bp-k12-rn-facts}}

{[}P by arithmetic; BP rows Lemma 2.21, Thm 2.22; K12 \S{}2; RN \S{}1.13.{]}

\begin{itemize}
\tightlist
\item
  RN Theorem 1.10 needs \(\gamma\in(0,2)\), and its proof uses \(Q_\gamma>2\), \(\chi>0\), \(\xi>0\) (RN \S{}1.13). Here \(Q_\gamma=4/\sqrt3\approx2.309>2\), \(\chi=2/\sqrt3>0\), and \(\xi=\gamma p>0\).
\item
  Lemma 8.1 (on the path through Lemma 2.21\_bp and Prop. 3.3\_bp) needs \(Q_\gamma>\gamma\): \(Q_\gamma-\gamma=\chi=2/\sqrt3\approx1.155>0\).
\item
  The \(\kappa'\)-range of GMS {[}24{]} (RN (R6)) is \(\kappa'>4\); here \(\kappa'=12\).
\item
  The cone law \(G_1-\gamma\log|\cdot|\) ({[}13, Def. 4.10{]}) is defined for every \(\gamma\).
\item
  \(\gamma^2=4/3\) is the unique solution of \(\rho=-\cos(\pi\gamma^2/4)\) with \(\rho=-1/2\) (BP \S{}1.2 item 1; GHMS v2 Thm 1.1: for \(\gamma\in(0,\sqrt2)\) the correlation is \(-\cos(4\pi/\kappa')\)).
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{bn-the-discrete-encoding-source-sections-1314-and-lemma-15.3}{%
\subsection{2. The discrete encoding (source Sections 13--14 and Lemma 15.3)}\label{bn-the-discrete-encoding-source-sections-1314-and-lemma-15.3}}

Source: S13 (ref. V14). Every {[}P{]} statement of this section was checked line by line by V14 and by an independent re-implementation: the rules exhaustively up to \(L=10\) (3.99 million time pairs), \(G_I^+\) on 1.0 million windows (15 million class pairs), random uniform excursions up to \(L=300\) and padded bilateral windows up to \(n=400\) (V14 \S{}0, \S{}6). The author\textquotesingle s own checks are listed in S13 \S{}8 (\texttt{bp\_\allowbreak{}enc\_\allowbreak{}rules.\allowbreak{}py}, \texttt{bp\_\allowbreak{}enc\_\allowbreak{}graph.\allowbreak{}py}).

\hypertarget{bn-the-sewing-and-theorem-13.1_bp}{%
\subsubsection{2.1 The sewing and Theorem 13.1\_bp}\label{bn-the-sewing-and-theorem-13.1_bp}}

\textbf{Weight of a path {[}P; S13 \S{}1.1{]}.} For a path \(z_0,\dots,z_T\) with steps in \(\mathrm{supp}\,\nu\),
\[\prod_{t=1}^T\nu(\Delta z_t)=8^{-T}\,2^{(x_T-x_0)-(y_T-y_0)}.\]
In particular every path of length \(L\) from \((0,0)\) to \((0,0)\) has probability \(8^{-L}\). \emph{Proof:} \(\nu(1,-1)=8^{-1}2^{1-(-1)}\) and \(\nu(-i,j)=8^{-1}2^{-i-j}\). \ensuremath{\blacksquare} (This is the case \(\lambda=1/2\), \(C=8\) of the reweighting step in KMSW\textquotesingle s proof of Theorem 6; KMSW v2 Rem. 3.)

\textbf{The sewing {[}definition; S13 \S{}1.2, KMSW v2 \S{}2.2{]}.} The state after time \(t\) is the eastern boundary \(B_t=(B_t[0],\dots,B_t[k_t])\) (bottom to top) and an active index \(a_t\in\{1,\dots,k_t\}\); the boundary edge \((B_t[h],B_t[h+1])\) is present for \(h<a_t\) and missing for \(h\ge a_t\). Start: \(B_0=(b_0,b_1)\), \(a_0=1\), \(e_0=b_0\to b_1\).

\begin{itemize}
\tightlist
\item
  \emph{Edge step} (move \(m_e\)), \(a=a_t\): if \(a<k_t\), \(e_{t+1}:=B[a]\to B[a+1]\) (sewn onto the missing edge); otherwise \(e_{t+1}:=B[a]\to w\) with a fresh top vertex \(w\) appended. Then \(a_{t+1}:=a+1\).
\item
  \emph{Face step} of type \((i,j)\) (move \(f_{i,j}\) then \(m_e\)): legal iff \(a\ge i+1\). Put \(lo:=a-i-1\). The new face \(F_{t+1}\) has west side \(B[lo]\to\dots\to B[a]\) (\(i+1\) present edges) and east side \(B[lo]\to w_1\to\dots\to w_j\to B[a]\) (\(j+1\) missing edges, fresh \(w_q\)). Update \(B\leftarrow B[0..lo]\,{+}{+}\,(w_1,\dots,w_j)\,{+}{+}\,B[a..k_t]\), set the active index to \(lo\), then perform \(m_e\).
\item
  Always \(\mathrm{tail}(e_t)=B_t[a_t-1]\) and \(\mathrm{head}(e_t)=B_t[a_t]\). (1.1)
\end{itemize}

The walk \(Z_0=(0,m)\), \(Z_t=Z_{t-1}+\Delta Z_t\) is \textbf{X-admissible} on \([0,T]\) if \(X_t\ge0\) for \(t\le T\) (equivalently, every face move is legal, by Lemma 13.A(1)); it is \textbf{complete} if moreover \(Y_T=\mu_T\). Every walk \((0,m)\to(n,0)\) in \(\mathbb Z^2_{\ge0}\) is X-admissible and complete.

\textbf{Theorem 13.1\_bp.}

\textbf{(a) Finite bijection {[}C: KMSW v2 Thms 1--2, \S{}2.2; S13 \S{}1.3{]}.} For \(\ell\ge1\), \(m,n\ge0\), the sewing is a bijection from walks of length \(\ell-1\) from \((0,m)\) to \((n,0)\) in \(\mathbb Z^2_{\ge0}\) with steps in \(\mathrm{supp}\,\nu\) onto bipolar-oriented planar maps with \(\ell\) edges and \(m+1\) west and \(n+1\) east boundary edges. The edges are \(e_0,\dots,e_{\ell-1}\), each sewn once. A face step \((-i,j)\) at time \(t\) creates the inner face \(F_t\) with \(i+1\) west and \(j+1\) east edges (degree \(i+j+2\)). The order \(e_0,e_1,\dots\) is KMSW\textquotesingle s interface order. \emph{Script-checked:} \texttt{bp\_\allowbreak{}sewing.\allowbreak{}log} S1 (\(\sum_{m,n}\#\text{walks}=\mathrm{Baxter}(\ell)\) for \(\ell\le7\)), S2.

\textbf{(b) Cone excursions and plane bipolar orientations {[}P given (a); the count is C; S13 \S{}1.3{]}.} Let \(L\ge1\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  An \(L\)-step excursion \((0,0)\to(0,0)\) in \(\mathbb Z^2_{\ge0}\) has first step \((0,Y_1)\) and last step \((-X_{L-1},0)\).
\item
  The excursions correspond bijectively to bipolar maps \(M_L\) with \(L+1\) edges and outer face of degree 2, bounded by \(e_0\) (west) and \(e_L\) (east), both \(S\to N\). For \(L\ge2\), deleting \(e_0,e_L\) is a bijection onto plane bipolar orientations \(P_L\) with \(L-1\) edges. \(P_L\) is bipolar (\(S\) keeps \(e_1\), \(N\) keeps \(e_{L-1}\)). The west boundary of \(P_L\) is the east side of \(F_1\) (\(Y_1+1\) edges); its east boundary is the west side of \(F_L\) (\(X_{L-1}+1\) edges). The shifted walk \((Z_t)_{1\le t\le L-1}\) is the KMSW walk of \(P_L\) from \((0,Y_1)\) to \((X_{L-1},0)\): this last identification is \textbf{P-sk}, checked for all \(L\le8\) by R8 (\texttt{bp\_\allowbreak{}enc\_\allowbreak{}rules.\allowbreak{}log}) and independently for \(L\le9\) by V14\textquotesingle s slot-partition check (\texttt{v14\_\allowbreak{}sewing\_\allowbreak{}check.\allowbreak{}log} (D)) (V14 C5).
\item
  \emph{Uniformity.} Each excursion has \(\nu\)-probability \(8^{-L}\), so \(M_L\) and \(P_L\) are uniform under \(P^{\rm exc}_L\).
\item
  \emph{Same model as GHS.} \(P_L\) is the model \((M(n),O(n))\) of GHS Prop. 3.16 with \(n=L-1\), which converges, rooted at a uniform edge, in the Benjamini--Schramm sense to the UIBOM of (c).
\item
  \emph{Count {[}C{]}.} The number of \(L\)-step excursions is \(\mathrm{Baxter}(L-1)\): from (a) and the Baxter count of plane bipolar orientations (Baxter, Ann. Comb. 5 (2001); bijectively Fusy--Poulalhon--Schaeffer 2009; neither re-checked; KMSW v2 Rem. 3 cites FPS09 for the step law, not for the count; v2.7, O-87). Hence \(q_L(0,0)=8^{-L}\mathrm{Baxter}(L-1)\), with the convention \(\mathrm{Baxter}(0):=1\) (\(q_1(0,0)=1/8\); Baxter\textquotesingle s sum formula is empty at \(L=1\); v2.7, O-85). Checked for \(L\le40\) (\texttt{bp\_\allowbreak{}cone.\allowbreak{}log} C1); V16 confirmed \(8^Lq_L(0,0)=\mathrm{Baxter}(L-1)\) by an independent DP to \(L=520\).
\end{enumerate}

The model reference is KMSW v2 Thm 2 and Rem. 3, not "KMSW Rem. 2" (CF5; S13 D5: in v2, Rem. 2 concerns Theorem 6 for \(k\)-angulations; GHS\textquotesingle s "{[}KMSW19, Remark 2{]}" refers to the journal numbering, which was not checked).

\textbf{(c) Infinite volume {[}C: GHS v3 \S{}3.3.2 (construction), Def. 3.18, Props 3.16, 3.19, Rem. 1.3; KMSW v2 Rem. 6, Rem. 8; S13 \S{}1.3. GHS Lemmas 3.11, 3.13, 3.14: proved in GN (Thm G.2, Props G.3, G.4), ref. V21{]}.} Let \(Z\) be the bilateral walk with i.i.d. \(\nu\)-steps and \(Z_0=0\). GHS build the UIBOM \((M,e_0,O)\) (Def. 3.18) by padding \(Z|_{[m,n]}+(K,K)\) with edge steps, sewing, and taking unions in \(K\) and then in \(n\). GHS Lemma 3.11 (consistency \(M^{m,n}\subset M^{m',n'}\); proof "left to the reader" in GHS) is used; it is now proved in full (GN Theorem G.2, all clauses; ref. V21, which also confirmed it with lines computed geometrically on 232,731 nested window pairs, \texttt{v21\_\allowbreak{}ghs\_\allowbreak{}sewing.\allowbreak{}log}). The one cited input of G.2, GHS L. 3.7 (NW/SE edges via first and last hitting times; no proof in GHS), has a two-line proof (V21 G-1): in the KMSW sewing every new edge at a vertex is attached east of the edges already there, so at every vertex the out-edges and the in-edges in creation order run from west to east; the NW edge of \(v=\mathrm{head}(e_j)\) is its first out-edge and the SE edge of \(v=\mathrm{tail}(e_j)\) its last in-edge, whose times are given by Lemma 13.B(b),(c) (GN Lemma G.0(c),(d)). V21\textquotesingle s script finds 0 failures of L. 3.7 on 9,933,914 edge instances. So G.2 is \textbf{P}. Facts used: \(\lambda:\mathbb Z\to E(M)\) is a bijection (GHS L. 3.14; proved as GN Prop. G.3, \textbf{P}); \(M\) is a.s. locally finite (L. 3.13; proved as GN Prop. G.4, \textbf{P given Prop. 13.C}); \(Z\) and \((M,e_0,O)\) determine each other (Prop. 3.19); \((M,e_0,O)\) is the Benjamini--Schramm limit of uniform maps viewed from a uniform edge (Prop. 3.16); re-rooting is encoded by the translated walk (Rem. 1.3). Write \(e_t:=\lambda(t)\), \(\pi(t):=\mathrm{tail}(e_t)\).

\hypertarget{bn-identification-rules}{%
\subsubsection{2.2 Identification rules}\label{bn-identification-rules}}

\textbf{Lemma 13.A (two stacks) {[}P; S13 \S{}2{]}.} Let the walk be X-admissible on \([0,T]\) and \(0\le s\le t\le T\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(X_t=a_t-1\) and \(k_t-a_t=Y_t-\mu_t\).
\item
  \emph{Lower chain:} \(B_t[\ell]=B_s[\ell]\) for \(0\le\ell\le\min_{[s,t]}X\).
\item
  \emph{Upper chain:} with \(R_t(\ell):=B_t[a_t+Y_t-\ell]\) for \(\mu_t\le\ell\le Y_t\), \(R_t(\ell)=R_s(\ell)\) for \(\mu_s\le\ell\le\min_{[s,t]}Y\).
\item
  \(B_t\) has distinct entries; \(B_{t+1}\) arises from \(B_t\) by deleting the entries with index in \((lo,a_t)\) at a face step (\(lo=X_{t+1}\)) and inserting fresh vertices. A vertex that has left \(B\) never returns.
\end{enumerate}

So \(\mathrm{tail}(e_t)=B_t[X_t]\) (lower chain indexed by X-level) and \(\mathrm{head}(e_t)=R_t(Y_t)\) (upper chain indexed by Y-level). \emph{Proof:} induction on \(t\), case by case over the three moves (S13 \S{}2, Parts 1--4). Script: R1--R3.

\textbf{Lemma 13.B (lifetimes) {[}P; S13 \S{}2{]}.} Let the walk be X-admissible on \([0,T]\). For a vertex \(v\ne b_0\) created at time \(c_v\) with level \(y_v\) (\(v=R_{c_v}(y_v)\)), put \(r_v:=\min\{t\in[c_v,T-1]:Y_{t+1}<y_v\}\) (\(\infty\) if empty), and if \(r_v<\infty\), \(x_v:=X_{r_v+1}\) and \(d_v:=\min\{t\in(r_v+1,T]:X_t<x_v\}\) (\(T+1\) if empty). Then:

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \tightlist
  \item
    \(\{t:\mathrm{head}(e_t)=v\}=\{t\in[c_v,r_v\wedge T]:Y_t=y_v\}\), and \(Y\ge y_v\) on \([c_v,r_v\wedge T]\);
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    if \(r_v<\infty\): step \(r_v+1\) is an edge step, \(Y_{r_v}=y_v\), \(\mathrm{head}(e_{r_v})=v=\mathrm{tail}(e_{r_v+1})\), \(v=B_t[x_v]\) for \(r_v+1\le t<d_v\), and \(v\notin B_t\) for \(t\ge d_v\);
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    if \(r_v<\infty\): \(\{t:\mathrm{tail}(e_t)=v\}=\{t\in[r_v+1,d_v):X_t=x_v\}\) and \(X\ge x_v\) there; if \(r_v=\infty\), \(v\) is never a tail and \(v=R_T(y_v)\);
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{3}
  \tightlist
  \item
    every in-time of \(v\) is \(\le r_v\) and every out-time is \(\ge r_v+1\);
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{4}
  \tightlist
  \item
    \(b_0=B_t[0]\) for all \(t\); \(\{t:\mathrm{tail}(e_t)=b_0\}=\{t:X_t=0\}\), and \(b_0\) is never a head.
  \end{enumerate}
\end{itemize}

\emph{Proof:} from Lemma 13.A(2)--(4) and (1.1) (S13 \S{}2). Script: R4.

\textbf{Proposition 13.C (rules (B0)--(B3); the analogue of (13.2)--(13.3)) {[}P; S13 \S{}2{]}.} Let the walk be X-admissible on \([0,T]\), \(0\le s<t\le T\).

\begin{itemize}
\tightlist
\item
  \textbf{(B0)} Every edge of the sewn map is \(e_u\) for exactly one \(u\); \(\mathrm{tail}(e_u)\ne\mathrm{head}(e_u)\); each costs 1. There are no matched-pair edges: the role of Mullin\textquotesingle s (13.3) is taken by (B2)--(B3).
\item
  \textbf{(B1)} \(\mathrm{tail}(e_s)=\mathrm{tail}(e_t)\iff X_s=X_t=\min_{[s,t]}X\).
\item
  \textbf{(B2)} \(\mathrm{head}(e_s)=\mathrm{head}(e_t)\iff Y_s=Y_t=\min_{[s,t]}Y\).
\item
  \textbf{(B3)} \(\mathrm{head}(e_s)=\mathrm{tail}(e_t)\iff\) there is \(r\in[s,t-1]\) such that step \(r+1\) is an edge step, \(r=s\) or \((s,r)\) satisfies (B2), and \(r+1=t\) or \((r+1,t)\) satisfies (B1). Such an \(r\) is unique; it is \(r_v\) for \(v=\mathrm{head}(e_s)\).
\item
  \textbf{(B3\ensuremath{{}^{\prime}})} \(\mathrm{head}(e_t)\ne\mathrm{tail}(e_s)\).
\end{itemize}

\emph{Proof:} (B1), (B2) "\ensuremath{\Leftarrow}" from Lemma 13.A(2),(3); "\ensuremath{\Rightarrow}" from Lemma 13.B(a),(c),(e); (B3\ensuremath{{}^{\prime}}) from Lemma 13.B(d),(e); (B3) by chaining and uniqueness from Lemma 13.B(d) (S13 \S{}2). \emph{Consequence:} every non-source vertex \(v\) with \(r_v<\infty\) is its in-class (a (B2)-class of heads) glued to its out-class (a (B1)-class of tails) at the unique glue step \(r_v\). Script: all 88,818 pairs of all excursions with \(L\le8\), all walks with \(\le6\) steps, 6 uniform excursions of lengths 100--300, 9 padded bilateral windows; negative controls refuted.

\textbf{Corollary 13.D (glue bijection and vertex count) {[}P; S13 \S{}2; V14 C3{]}.} Let the walk be X-admissible on \([0,T]\) and \(\mathcal G_T:=\{r\in[0,T-1]:\Delta Z_{r+1}=(1,-1)\}\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(r\mapsto v_r:=\mathrm{head}(e_r)=\mathrm{tail}(e_{r+1})\) is a bijection from \(\mathcal G_T\) onto \(\{v\ne b_0:r_v<\infty\}\), with inverse \(v\mapsto r_v\).
\item
  The remaining vertices are \(b_0\) and the upper chain \(\{R_T(\ell):\mu_T\le\ell\le Y_T\}\). Hence \(V=|\mathcal G_T|+2+(Y_T-\mu_T)\). Here \(V\) counts the vertices of the marked map: when the walk is incomplete, upper-chain vertices may carry only missing edges (V14 C3).
\item
  For a complete walk, \(V=\#(\text{edge steps})+2\); the upper chain is the single vertex \(\mathrm{head}(e_T)=N\), and \(b_0=S\).
\item
  For an \(L\)-step excursion, \(\#(\text{edge steps})=\sum_{\text{face steps}}i_t=\sum_{\text{face steps}}j_t\).
\end{enumerate}

This replaces "a pair has \(1+\#\{\)first-coordinate up-steps\(\}\) vertices" (\ensuremath{\ell}8410--8412). Script: R5, S2.

\textbf{Proposition 13.E (the bilateral map) {[}P given Prop. 13.C and GN Thm G.2, Props G.3--G.4 (ref. V21); C only for the construction, GHS v3 \S{}3.3.2; S13 \S{}2. Up to version 2.2: P given C: GHS Lemmas 3.11, 3.13, 3.14{]}.} Almost surely, in the UIBOM with \(e_t=\lambda(t)\):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  (B0)--(B3\ensuremath{{}^{\prime}}) hold for all \(s<t\) in \(\mathbb Z\);
\item
  every vertex has at least one in-edge and one out-edge;
\item
  every vertex \(v\) has exactly one glue step \(r_v\in\mathbb Z\), with \(\mathrm{head}(e_{r_v})=v=\mathrm{tail}(e_{r_v+1})\);
\item
  \(v\mapsto r_v\) is a bijection from \(V(M)\) onto \(\mathcal G:=\{r\in\mathbb Z:\Delta Z_{r+1}=(1,-1)\}\);
\item
  the in-times of \(v\) are \(\{t\le r_v:Y_t=Y_{r_v}=\min_{[t,r_v]}Y\}\), and the out-times are \(\{t\ge r_v+1:X_t=X_{r_v+1}=\min_{[r_v+1,t]}X\}\).
\end{enumerate}

\emph{Proof outline (S13 \S{}2):} (1) transfer Prop. 13.C from the finite padded maps \(M^{-N,N,K}\), which embed in \(M\) (GHS L. 3.11 = GN Lemma G.1 and Thm G.2(a),(b),(g)), using that \(\lambda\) is a bijection (GN Prop. G.3); (2) first passage of \(Y\) below \(Y_k\) and last passage of \(X\) below \(X_k\), a.s. finite for the mean-zero walks; (3) maximal in-time, finite by local finiteness (GHS L. 3.13 = GN Prop. G.4(a)), and (B3); (4)--(5) as in Cor. 13.D. Script: R7. V14 \S{}5.2 put the residual risk of S13 partly here, in GHS L. 3.11, whose proof GHS omit; GN now proves it (ref. V21). There is no circularity: Prop. G.4 uses the transferred rules (B1)--(B2), hence (1), but not (3) (GN \S{}1.4).

\hypertarget{bn-internal-graphs-g_i}{%
\subsubsection{\texorpdfstring{2.3 Internal graphs \(G_I^+\)}{2.3 Internal graphs G\_I\^{}+}}\label{bn-internal-graphs-g_i}}

\textbf{Definition 13.F {[}S13 \S{}3{]}.} Let \(I=[a,b]\cap\mathbb Z\), \(a\le b\). The slots are \(S_I:=I\times\{-,+\}\) (\((t,-)\) for \(\mathrm{tail}(e_t)\), \((t,+)\) for \(\mathrm{head}(e_t)\)). Let \(\approx_I\) be the equivalence relation on \(S_I\) generated by

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \tightlist
  \item
    \((s,-)\approx(t,-)\) if \(a\le s<t\le b\) and \(X_s=X_t=\min_{[s,t]}X\) (X-chord);
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    \((s,+)\approx(t,+)\) if \(a\le s<t\le b\) and \(Y_s=Y_t=\min_{[s,t]}Y\) (Y-chord);
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    \((r,+)\approx(r+1,-)\) if \(a\le r<b\) and \(\Delta Z_{r+1}=(1,-1)\) (glue).
  \end{enumerate}
\end{itemize}

\(V_I:=S_I/\!\approx_I\) and \(\pi_I(t):=[(t,-)]\). The graph \(G_I^+\) on \(V_I\) has \textbf{edges} \(\varepsilon_t:[(t,-)]-[(t,+)]\), \(t\in I\), of cost 1, and \textbf{face links} \(\psi_r:\pi_I(r-1)-\pi_I(r)\), one for each \(a<r\le b\) with step \(r\) a face step, of cost \(i_r\). \(d_I^+\) is least-cost distance in \(G_I^+\), \(X_I:=d_I^+(\pi_I(a),\pi_I(b))\), \(\Delta_I:=\mathrm{diam}(V_I,d_I^+)\). The \textbf{naive graph} \(G_I\) is \(G_I^+\) without face links.

\textbf{Lemma 13.G (properties of \(G_I^+\)) {[}P; (g) uses GHS L. 3.14, now GN Prop. G.3 (P; ref. V21); S13 \S{}3; V14 C1, C2{]}.} The setting is a finite X-admissible walk with \(I\subset[0,T]\), or the UIBOM.

\begin{itemize}
\tightlist
\item
  \textbf{(a) Measurability.} \(G_I^+\), with its labels, is a function of \((Z_t-Z_a)_{t\in I}\) alone. Hence, \textbf{for the i.i.d. (bilateral) walk}, graphs on intervals with disjoint interiors are independent, and the law of \(G_I^+\) depends only on \(b-a\) (V14 C2).
\item
  \textbf{(b) Restriction.} \(\iota_I:[(t,-)]\mapsto\mathrm{tail}(e_t)\), \([(t,+)]\mapsto\mathrm{head}(e_t)\) is well defined and injective from \(V_I\) into \(V(M)\) and sends \(\varepsilon_t\) to \(e_t\). The image is generally not an induced subgraph (as at \ensuremath{\ell}8419).
\item
  \textbf{(c) Comparison.} \(d_M(\iota_Iu,\iota_Iw)\le d_I^+(u,w)\). The endpoints of \(\psi_r\) are joined in \(M\) by the directed path of \(i_r\) edges along the west side of \(F_r\). \textbf{For complete walks and in the UIBOM} they are also joined by a path of \(j_r+2\) edges (east side of \(F_r\), then \(e_{r-1}\)), so in those settings the link cost \(\min(i_r,j_r+2)\) would also do. For X-admissible walks that are not complete, the second path can fail: from \((0,5)\) with steps \(e,e,e,e,(-4,1)\), \(d_M(\pi(4),\pi(5))=4>3\) (V14 C1). Nothing in this note uses the second path; the link cost is \(i_r\) throughout.
\item
  \textbf{(d) Monotonicity.} If \(I\subset J\), the natural map \(V_I\to V_J\) is injective, compatible with \(\iota\), and carries \(G_I^+\) into \(G_J^+\); so \(d_J^+\le d_I^+\) on \(V_I\).
\item
  \textbf{(e) Connectivity and consecutive costs.} \(d_I^+(\pi_I(t-1),\pi_I(t))\le c_t\le\max(1,i_t)\) for \(a<t\le b\), and every \(u\in V_I\) is within \(d_I^+\)-distance 1 of some \(\pi_I(t)\). Hence \(G_I^+\) is connected,
  \[X_I\le\sum_{a<r\le b}c_r\le\sum_{a<r\le b}\max(1,i_r),\qquad \Delta_I\le2+\max_{a\le s\le t\le b}X_{[s,t]}.\]
\item
  \textbf{(f) Concatenation.} \(X_{[a,c]}\le X_{[a,b]}+X_{[b,c]}\) for \(a\le b\le c\).
\item
  \textbf{(g) Exhaustion.} In the UIBOM, for \(u,w\in V_I\), \(d_J^+(u,w)\downarrow d_M(\iota_Iu,\iota_Iw)\) as \(J\uparrow\mathbb Z\), with equality for all large \(J\). For an excursion, \(V_{[0,L]}=V(M_L)\) and \(d^+_{[0,L]}=d_M\).
\end{itemize}

\emph{Proof outline (S13 \S{}3):} (a) every generator and link is decided by increments inside \(I\); (b) the rules (B0)--(B3\ensuremath{{}^{\prime}}) (Prop. 13.C, 13.E), with (B3) giving \(r\in[s,t-1]\subset I\) for a head--tail pair; (c) the present boundary path \(B_{r-1}[lo]\to\dots\to B_{r-1}[a-1]\) of \(i_r\) edges; (d) inclusion of generators; (e) consecutive costs at edge and face steps; (f) by (d); (g) a geodesic of \(M\) has edges \(\lambda(t_1),\dots,\lambda(t_\ell)\) (GHS L. 3.14 = GN Prop. G.3), all generated in a large \(J\). Script: G1 (2,421,054 pairs); injectivity of the increment-built quotient: R6.

\textbf{Lemma 13.G(g)\_bp (lift of internal paths) {[}P; new; V22 C1; script \texttt{v22\_\allowbreak{}sec17\_\allowbreak{}checks.\allowbreak{}py} B1{]}.} (This is a separate lemma, not item (g) of Lemma 13.G; the name is V22\textquotesingle s.) Let \(I=[a,b]\) be an index interval at stage \(l\), and let \(\mathfrak p\) be a path in \(G^+_I\). Make four replacements: each vertex of \(\mathfrak p\) (an \(\approx_I\) class of slots of \(I\)) by one of its slots; each generator (X-chord, Y-chord or glue pair inside \(I\)) by the corresponding representative change; each edge \(\varepsilon_t\), \(t\in I\), by the link \(\varepsilon_t\); and each face link \(\psi_r\) of \(G^+_I\) by the face link \(\psi_r\) of \(\mathfrak G_l\). The result is a full-graph path (T26 Def. A). Its trace lies in the slot times of \(I\), and its cost is the \(G^+_I\)-cost of \(\mathfrak p\) divided by \(B_l\). Hence \(d^+_I(x,y)/B_l\) is the least cost of a full-graph path from \(x\) to \(y\) whose trace lies in the slot times of \(I\), for all slots \(x,y\) of \(I\). In particular, a \(d^+_I\)-geodesic from \(\pi_I(a)\) to \(\pi_I(b)\) gives an element of \(H_{l,J,1}\) for every window \(J\supset\tau_l([a,b])\), with endpoint slots at times \(a\) and \(b\) and cost \(X_I/B_l\).

\emph{Proof.} By Lemma 13.G(b), \(\iota\) is well defined on \(\approx_I\) classes. So two slots in one class have the same \(\iota\)-image, and a change between them is a representative change, of cost 0 in \(\mathfrak G_l\). An edge \(\varepsilon_t\) costs \(1/B_l\) in both graphs, and a face link \(\psi_r\) costs \(i_r/B_l\) in both. Every link witness lies in \([a,b]\): \(t\) for an edge, \((r-1,r)\) for a face link, the chord endpoints, and \((r,r+1)\) with \(r+1\le b\) for glue. This proves the lift. The converse, that a full-graph path with slot times in \(I\) is a \(G^+_I\) path, is S15 \S{}12.5 step 3 (behind Lemma 2.18\_bp, \S{}6.8). The two directions give the equality. \ensuremath{\blacksquare}

Script B1 checks the equality exactly: 103,619 exhaustive windows and 4,837,908 slot pairs, and 450 random windows and 327,880 pairs, with 0 mismatches; a negative control without glue edges gives 108,402 mismatches out of 281,188 pairs. \emph{Uses} (V22 C1): R4 Lemma 4.3 (the trace-form modulus), hence RN Prop. 3.3 Step 3, RN Lemma 2.10(1) and RN Prop. 2.4; and RN Prop. 3.3, lower bound, step 1. In each, the tree\textquotesingle s "paths of the whole graph with representatives in their interval" (\ensuremath{\ell}8676) is replaced by this lemma (\S{}6.1, \S{}7.1). No bipolar text stated it before version 2.3 (V22 fix F-a, minor).

\textbf{Remark 13.G\ensuremath{{}^{\prime}} ((0,0)-steps are metrically lazy) {[}P; V22 C8; script \texttt{v22\_\allowbreak{}sec17\_\allowbreak{}checks.\allowbreak{}py} B2{]}.} A \((0,0)\)-step \(r\) gives the X-chord and the Y-chord \((r-1,r)\). So \(e_r\) is parallel to \(e_{r-1}\), \(\psi_r\) is a loop of cost 0, and \(X_I\), \(\Delta_I\) and \(|V_I|\) do not change when the \((0,0)\)-steps are deleted (script B2: 3,000 random windows, 7,605 deletions, 0 changes). This closes the question whether any RN argument silently assumes that every step moves. Exact concatenation has no additive constant (script B3: 3,000 random splits, 0 violations).

\textbf{Remark 13.G\ensuremath{{}^{\prime\prime}} (a false sentence in GHS\textquotesingle s proof of L. 3.14) {[}P; GN Remark G.6; ref. V21 G-2; scripts \texttt{ghs\_\allowbreak{}l311.\allowbreak{}log} R6a, R6b and \texttt{v21\_\allowbreak{}ghs\_\allowbreak{}sewing.\allowbreak{}log}{]}.} GHS\textquotesingle s proof of L. 3.14 states: "for each \(t<\mathcal R_{-n}+K\) there is no face in \(\mathring F(M^{-n,n,K})\) with \(\lambda^{-n,n,K}(t)\) being an edge." This is false as written: an initial padding edge can lie on an inner face (the bounded face on its east side). Smallest instance: window \([0,1]\), one face step \((-1,0)\), \(K=K_{\min}=2\); the face\textquotesingle s west side is \(e_1\) (label (\textquotesingle L\textquotesingle, \ensuremath{-}1)) followed by \(e_2=\lambda(0)\). \texttt{ghs\_\allowbreak{}l311.\allowbreak{}log} (R6b) finds such an edge in 7,667 of 12,290 padded windows. In GHS\textquotesingle s symmetric setting, \(Z_0-Z_{-1}=(1,-1)\), \(Z_1-Z_0=(-2,0)\), window \([-1,1]\), \(K=3\), gives an instance of positive probability, and V21\textquotesingle s families show the sentence false in 115,706 of 232,731 windows (\texttt{v21\_\allowbreak{}ghs\_\allowbreak{}sewing.\allowbreak{}log}). GHS\textquotesingle s next sentence ("Similarly \ldots{} on the east boundary") rests on the analogous claim, which is false in the same way (V21 G-2). What GHS\textquotesingle s argument needs is true: every initial padding edge has the outer face on its west side, so it lies on the west boundary (R6a and V21: no exception); likewise every closing padding edge has the outer face on its east side (V21 G-2). So the conclusion of GHS L. 3.14 stands. This note uses GN Prop. G.3, which proves the bijectivity of \(\lambda\) without this step.

\textbf{Remark 13.H (the naive \(G_I\) is disconnected) {[}P; consistent with C: GHS v3 Rem. 1.3; S13 \S{}3{]}.} \(G_{[r-1,r]}\) is disconnected iff step \(r\) is \((-i,j)\) with \(i,j\ge1\). So \(P(G_{[0,1]}\text{ disconnected})=\sum_{i,j\ge1}2^{-i-j-3}=1/8\) exactly (V14 confirmed). Without face links \(X_I=\infty\) with positive probability and the moments (14.1) would be infinite; the links are necessary. GHS Rem. 1.3: the subgraph with edge set \(\lambda([-n,n])\) "is not necessarily connected in cases 3 and 4"; by Lemma 13.G(b) it is exactly the naive \(G_{[-n,n]}\). Face links are microscopic: \(c_r=O(\log n)\) on windows of \(n\) steps (Lemma 13.K), against \(B_n\) growing like a power of \(n\). Capture in Theorem 2.6\_bp uses map edges only.

\textbf{(13.4)\_bp (volume growth) {[}C: DG v3 Thm 1.6, model 3, (1.12); S13 \S{}3; checked by V14{]}.} For a vertex \(\rho\) of the UIBOM, a.s. \(\lim_{R\to\infty}\log\#B_{d_M}(\rho,R)/\log R=d_\gamma\), \(\gamma=\sqrt{4/3}\). DG list as model 3 "the uniform infinite bipolar oriented planar map, as constructed in {[}KMSW15{]}". The limit does not depend on the root {[}P{]}, so \(\rho=\pi(0)\) may be taken. As at \ensuremath{\ell}8426--8427: \(P(\#B_{d_M}(\rho,R)>R^{d_\gamma+\varepsilon})\to0\) for each \(\varepsilon>0\).

\hypertarget{bn-vertex-count-and-vertex-measures}{%
\subsubsection{2.4 Vertex count and vertex measures}\label{bn-vertex-count-and-vertex-measures}}

\textbf{Lemma 13.I (slot measures and the vertex counting measure) {[}P; S13 \S{}4{]}.}

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \tightlist
  \item
    For \(M_L\) and every vertex \(v\): \(\#\{0\le t\le L:\mathrm{tail}(e_t)=v\}=\mathrm{outdeg}(v)\) and \(\#\{t:\mathrm{head}(e_t)=v\}=\mathrm{indeg}(v)\). So uniform measure on \(\{0,\dots,L\}\) pushed forward by \(\pi\) is \(\nu^T_L:=\sum_v\mathrm{outdeg}(v)\delta_v/(L+1)\), and uniform measure on the half-slots pushes forward to \(\mu_L:=\sum_v\deg(v)\delta_v/(2(L+1))\). This is (19.17)\_bp.
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    \(\sum_{v\in V(M_L)}\delta_v=\delta_S+\delta_N+\sum_{r\in\mathcal G_L}\delta_{\pi(r+1)}\).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    In the UIBOM, \(\sum_{v\in V(M)}\delta_v=\sum_{r\in\mathcal G}\delta_{\pi(r+1)}\); in particular the vertices \(\pi(r+1)\), \(r\in\mathcal G\cap[a,b)\), are pairwise distinct.
  \end{enumerate}
\end{itemize}

\emph{Proof:} (B0); Cor. 13.D; Prop. 13.E. \ensuremath{\blacksquare}

\textbf{Lemma 13.J (density of glue steps) {[}S13 \S{}4{]}.} Let \(G(a,b):=\#(\mathcal G\cap[a,b))\).

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \tightlist
  \item
    {[}P{]} For every \(T<\infty\), a.s. \(n^{-1}\sup_{-Tn\le a\le b\le Tn}|G(a,b)-(b-a)/2|\to0\) (strong law for i.i.d. Bernoulli(1/2) indicators).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    {[}P given C: the Baxter count{]} For all \(L\ge1\), \(q_L(0,0)=8^{-L}\mathrm{Baxter}(L-1)\ge\frac12(L+1)^{-6}\), with \(\mathrm{Baxter}(0):=1\) (v2.7, O-85). (One term of the Baxter formula; \(L\le3\) direct. Superseded in strength by (19.4)\_bp, \S{}7.2, but kept: it is what Lemmas 13.J(c), 13.K use. Fallback without the Baxter count: the sub-exponential decay stated in the proof of GHS Prop. 3.16.)
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    {[}P given (b){]} For every event \(A\) depending on the first \(L\) steps, \(P^{\rm exc}_L(A)\le P_0(A)/q_L(0,0)\le2(L+1)^6P_0(A)\). With Hoeffding, \(P^{\rm exc}_L(\max_{t\le L}|G(0,t)-t/2|>\varepsilon L)\le4L(L+1)^6e^{-2\varepsilon^2L}\to0\).
  \end{enumerate}
\end{itemize}

\textbf{Lemma 13.K (maximal face size) {[}S13 \S{}4{]}.} \(P(i_r\ge m)=P(j_r\ge m)=2^{-m-1}\).

\begin{itemize}
\tightlist
\item
  {[}P{]} Bilateral: \(P(\max_{|r|\le Tn}\max(i_r,j_r)\ge3\log_2n)\le(2Tn+1)n^{-3}\); so a.s. for \(n\) large, \(\max_{|r|\le Tn}\max(1,i_r,j_r)\le3\log_2n\).
\item
  {[}P given 13.J(b){]} Excursion: \(P^{\rm exc}_L(\max_{r\le L}\max(i_r,j_r)\ge9\log_2(L+1))\le2(L+1)^{-2}\).
\end{itemize}

\textbf{Lemma 13.L (uniform vertex measure versus time measure) {[}P given Prop. 8.1 of \S{}7.5; S13 \S{}4; the C\_fwd of S13 is discharged by S15 \S{}8 (CF26){]}.} Let \(\nu^V_L:=V^{-1}\sum_v\delta_v\) on \(M_L\), with \(\nu^T_L\) as in Lemma 13.I(a), both on \((V(M_L),d_M/B_L)\) with deterministic \(B_L\to\infty\). Let \(\omega_L(\delta):=\max\{d_M(\pi(s),\pi(t))/B_L:|s-t|\le\delta L\}\). \emph{If} for all \(\varepsilon>0\), \(\lim_{\delta\to0}\limsup_LP^{\rm exc}_L(\omega_L(\delta)>\varepsilon)=0\), \emph{then} \(d_{\rm Prok}(\nu^V_L,\nu^T_L)\to0\) in probability, and \(d_{\rm Prok}(\nu^T_L,\mu_L)\le1/B_L\).

The hypothesis is the non-cyclic part of Proposition 8.1 (\S{}7.5). \emph{Proof outline (S13 \S{}4):} reduce to glue times (\(\|\nu^V-\nu^G\|_{TV}\le2/V\), \(V\ge L/4\) w.p. \(\to1\) by 13.J(c)); couple \(\pi(\lfloor U(L+1)\rfloor)\) with \(\pi(g_{\lfloor UN\rfloor+1}+1)\); on \(E_\varepsilon\) the coupled times differ by \(\le5\varepsilon L\). For windows of the bilateral walk the hypothesis follows from (14.7) of Lemma 14.2\_bp, so the bilateral analogue is P given Lemma 14.2\_bp (P-sk).

\hypertarget{bn-section-14_bp}{%
\subsubsection{2.5 Section 14\_bp}\label{bn-section-14_bp}}

\textbf{(14.1)\_bp {[}definition; S13 \S{}5{]}.} For an integer interval \(I=[a,b]\) (\(|I|=b-a\)): \(X_I:=d_I^+(\pi_I(a),\pi_I(b))\), \(\Delta_I:=\mathrm{diam}(G_I^+,d_I^+)\), \(A_j:=(E\,X_{[0,2^j]}^k)^{1/k}\) (\(j\ge0\)), with \(k\) the fixed integer with \(ks>8\) (\(k=53\), \S{}8).

\textbf{Lemma 14.0\_bp {[}P, ref. V14; S13 \S{}5; CF1, CF2{]}.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Cost bound.} \(X_I\le\sum_{a<r\le b}c_r\le\sum_{a<r\le b}\max(1,i_r)\); \(Ee^{\theta\max(1,i_1)}<\infty\) for \(\theta<\log2\); hence \(A_j\le2^j\|\max(1,i_1)\|_k<\infty\). The sum runs over \(a<r\le b\), which is the form measurable with respect to \(I\) (S13 D2; BP\textquotesingle s \(\sum_{r\in I}\) includes step \(a\)).
\item
  \emph{Exact \(A_0\).} \(X_{[0,1]}=1\) at an edge step; at a face step \((-i,j)\), \(X_{[0,1]}=0\) if \(i=0\), \(1\) if \(i=1\), \(2\) if \(i\ge2,j=0\), and \(i\) if \(i\ge2,j\ge1\). Hence, with \(\mathrm{Fub}(k):=\sum_{i\ge1}i^k2^{-i-1}\) (ordered Bell numbers),
  \[A_0^k=\tfrac9{16}+2^{k-4}+\mathrm{Fub}(k)/4\in(0,\infty).\]
  BP\textquotesingle s \(\frac12+\frac14\sum_ii^k2^{-i}=Ec_1^k\) is only an upper bound (S13 D1). Only \(0<A_0<\infty\) is used. At \(k=53\): \(A_0=28.769308\) (S15 \S{}12.6; recomputed by V16).
\item
  \emph{Positivity.} \(A_j>0\) for every \(j\).
\item
  \textbf{(14.2)\_bp:} \(X_{[a,c]}\le X_{[a,b]}+X_{[b,c]}\); with Minkowski and stationarity, \(A_{j+1}\le2A_j\).
\item
  \emph{Independence and stationarity} over intervals with disjoint interiors, for the i.i.d. walk (Lemma 13.G(a)).
\end{enumerate}

\textbf{Lemma 14.1\_bp (norm growth) {[}P given C: (13.4)\_bp; S13 \S{}5{]}.} \(\limsup_j(\log_2A_j)/j\ge p\).

\emph{Proof outline} (\ensuremath{\ell}8698--8731, with S13\textquotesingle s replacements): dyadic maxima \(\|M_{j,r}\|_k\le2^{r/k}A_{j-r}\); distance from the root \(\le\sum_rM_{j,r}\) (Lemma 13.G(c)); if the claim fails, all \(\pi(u)\), \(u\le2^j\), lie in a ball of radius \(\lceil2^{\beta j}\rceil\) with \(\beta<p\); that ball contains \(\ge2^j/4\) distinct vertices (the glue steps, Lemma 13.I(c), \(G(0,2^j)\sim\mathrm{Bin}(2^j,1/2)\)), replacing the up-step count of \ensuremath{\ell}8725--8728; this contradicts (13.4)\_bp. \ensuremath{\blacksquare}

\textbf{Lemmas 14.2--14.4\_bp {[}P-sk: the source proofs \ensuremath{\ell}8737--8878, re-read sentence by sentence, with edits E1, E2; ref. V14 (E1, E2 "correct and sufficient"; no other tree-specific sentence); S13 \S{}5; CF3{]}.} The statements of source Lemmas 14.2--14.4 hold verbatim for (14.1)\_bp. The proofs use only (14.2), concatenation, monotonicity, independence and stationarity over disjoint intervals, \(A_0>0\), finite \(k\)th moments, Lemma 14.1, and the inequalities of Minkowski, H\"{o}lder, Lyapunov and Markov; all hold for \(G^+\) by Lemma 14.0\_bp and Lemma 13.G. Two sentences are replaced.

\begin{itemize}
\tightlist
\item
  \textbf{E1} (Lemma 14.2, diameter bound, \ensuremath{\ell}8773). A vertex of \(G_I^+\) need not be a contour vertex; every vertex is within \(d_I^+\)-distance 1 of some \(\pi_I(t)\) (Lemma 13.G(e)). The bound becomes \(\Delta_I/B\le2/B+2\sum_{r\ge r_0}M_r(I)\). By (14.5) with \(r=j\), \(1/B\le K2^{-sj}/A_0\le(K/A_0)(m/2^j)^s\), so (14.6) holds with \(C_T\) replaced by \(C_T+2/A_0\) (\(2/A_0=0.069519\) at \(k=53\)).
\item
  \textbf{E2} (Lemma 14.3, \ensuremath{\ell}8824--8825). A piece with at most one step \(r\) costs \(\le c_r\le\max(1,i_r)\), not \(\le1\); hence \(EY_{n,i}^k\le\|\max(1,i_1)\|_k^kB_n^{-k}=O(2^{-ksj_n})\), and the conclusion stands.
\item
  \textbf{No edit needed} (V14 C4): the interpolation step of Lemma 14.2 (compactness) needs no edit, because (14.7) includes the length-1 dyadic pieces, of cost \(\le c_r\).
\item
  Everything else is verbatim: the time modulus (14.7), compactness and Arzel\`{a}--Ascoli, the mixed-monomial argument and \(E(X_{I_n}/A_{j_n})^k=1\), Lemma 14.4 with (14.10)--(14.11), and the change of units (\ensuremath{\ell}8881--8888) with covariance \(\Sigma\) in place of \(\frac12I\).
\end{itemize}

\hypertarget{bn-lemma-15.3_bp-index-versus-clock-time}{%
\subsubsection{2.6 Lemma 15.3\_bp (index versus clock time)}\label{bn-lemma-15.3_bp-index-versus-clock-time}}

\textbf{Lemma 15.3a\_bp (one-step perturbation) {[}P; S13 \S{}6{]}.} For an integer interval \(J\), \(a\le a'\) in \(J\) and \(x\in V_J\),
\[|d_J^+(\pi(a),x)-d_J^+(\pi(a'),x)|\le\sum_{a<r\le a'}c_r\le\sum_{a<r\le a'}\max(1,i_r).\]
(Triangle inequality and Lemma 13.G(e).) With Lemma 13.K and \(B_n\ge A_0K^{-1}2^{sj_n}\) (\ensuremath{\ell}8788), one-step perturbations are \(o(1)\) in cost units. Used in place of "at most \(2/B_N\)" (\ensuremath{\ell}11794--11795, which becomes \(2\max_rc_r/B_N\)), in A4(b), and for rounding cuts.

\textbf{Lemma 15.3\_bp (stability at nonidentified cuts) {[}P-sk given C: the proof of source Lemma 15.3, \ensuremath{\ell}9346--9369; Lemma 2.2\_bp (\S{}5.2; the C\_fwd of S13 is discharged, CF26); S13 \S{}6; ref. V14 \S{}5.7{]}.} The statement of \ensuremath{\ell}9340--9345 holds unchanged, with internal endpoint distances computed in \(G^+\). Proof edits to the source proof:

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \tightlist
  \item
    Newly available items (edges, X- or Y-chords, glue pairs \((r,r+1)\), face links \((r-1,r)\)) each have a witnessing time in one of the two fringes.
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    An old vertex represented in a fringe is linked to its representative in the smaller interval by a chain of at most three identifications: a (B2)-chord, the glue pair \((r_v,r_v+1)\), a (B1)-chord. This replaces "a first-coordinate identification".
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    Localization: glue pairs and face links have consecutive times; for chords, under uniform convergence of \(n^{-1/2}Z(\lfloor n\cdot\rfloor)\) (Lemma 2.2\_bp), limits of discrete chords satisfy the closed condition \(X_s=X_t=\inf_{[s,t]}X\) (or the same for \(Y\)), i.e. the relation (13.6)\_bp; at a fixed cut, singleton fibres hold a.s. (BF2, \S{}3.3), so the other endpoint also tends to the cut; chains are handled link by link.
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{3}
  \tightlist
  \item
    The path surgery is verbatim; a newly available face link is discarded with the fringe visits; the reconnection uses (14.7)\_bp.
  \end{enumerate}
\end{itemize}

\textbf{The Poisson-clock paragraph (\ensuremath{\ell}9371--9388), bipolar form {[}P-sk; S13 \S{}6{]}.} The walk on an independent rate-\(n\) Poisson clock is a compound Poisson process with covariance rate \(\Sigma\). There is no parity constraint (\(\nu(0,0)=1/8\)); the clock is kept for the independent-block structure. Replacing the ring times of the clock by step indices is an exact relabeling of the full sewn graph: every ring is a step, including the face steps \((0,0)\), which do not move \(Z\) (v2.7, O-92). The count bound (\ensuremath{\ell}9383) becomes \(X_I\le\sum_{r\le N_I}\max(1,i_r)\); on the event \(A\) that \(N_I\) lies outside a fixed multiple of its mean, H\"{o}lder and independence give \(E[(X_I/B_n)^k1_A]\le B_n^{-k}(EN_I^{2k})^{1/2}(E\max(1,i_1)^{2k})^{1/2}P(A)^{1/2}\to0\). The mixed-monomial argument of Lemma 14.3 then applies in Poisson time.

BP\textquotesingle s label "K" for Lemma 15.3 understates this: the witness list is a short rewrite (R) and the clock covariance changes (K) (CF4; S13 D4).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{bn-continuum-facts-at-kappa12}{%
\subsection{\texorpdfstring{3. Continuum facts at \(\kappa'=12\)}{3. Continuum facts at \textbackslash kappa\textquotesingle=12}}\label{bn-continuum-facts-at-kappa12}}

Source: K12 (ref. V14, "correct, at the level of rigour of DMS \S{}8.2"; P(correct after K1--K7) \ensuremath{\approx} 0.85). Versions read: K12 \S{}1 (\S{}9.1 here).

\hypertarget{bn-parameters-setting-and-inputs}{%
\subsubsection{3.1 Parameters, setting and inputs}\label{bn-parameters-setting-and-inputs}}

\textbf{Parameters {[}P by arithmetic; K12 \S{}2; V14 \S{}2.3 re-did the arithmetic{]}.} \(\kappa=4/3\), \(\gamma^2=4/3\), \(\chi=2/\sqrt3\) (IG4 (1.3)), \(\lambda=\pi\sqrt3/2\). The critical angle is \(\theta_c=\pi\kappa/(4-\kappa)=\pi/2\) (IG4 (3.14), p. 108; not IG4 Thm 1.7: CF9). The (8.9) index is \(n=1\) (\(\kappa/4=1/3\in(0,1/2]\)). The correlation of \((L,R)\) is \(-\cos(4\pi/\kappa')=-1/2\) (GHMS Thm 1.1, stated there for \(\gamma\in(0,\sqrt2)\): CF8). Cone exponent \(\sigma=\pi/\arccos(1/2)=3=p_c\) (GHMS L. 1.9). Flow lines are whole-plane SLE\(_{4/3}(2/3)\), simple (IG4 Thm 1.1). Frontier dimension \(d=1+\kappa/8=7/6\); chaos parameter \(\tilde\gamma=\gamma/2\), \(\tilde\gamma^2=1/3<2d=7/3\) (Benoist Def. 2.11); zipper wedge parameter \(\gamma-2/\gamma=-1/\sqrt3<Q_\gamma=4/\sqrt3\) (Benoist Prop. 3.3 via QZIP).

\textbf{Imaginary-geometry consequences at \(\kappa=4/3\) {[}C: IG4 Thm 1.7, with the gap computed from the angles; K12 \S{}2; V14 K2{]}.}

\begin{itemize}
\tightlist
\item
  \emph{Angle \(\pi/2\) against angle \(-\pi/2\).} A flow line and a dual flow line from different points have height gap \(D\in\pi\chi+2\pi\chi\mathbb Z\). The allowed gap at a right-side hit is \((-\pi\chi,2\lambda-\pi\chi)=(-\pi\chi,\pi\chi/2)\), and at a left-side hit \((\pi\chi-2\lambda,\pi\chi)=(-\pi\chi/2,\pi\chi)\) (V14 K2). Neither open interval meets \(\pi\chi(2\mathbb Z+1)\), so the two lines never meet.
\item
  \emph{Same angle.} \(D\in2\pi\chi\mathbb Z\), so only \(D=0\) is allowed, and the lines merge at first contact.
\item
  \emph{Same start point.} \(\eta_z^R\) given \(\eta_z^L\) is SLE\(_\kappa(-\kappa/2;-\kappa/2)\) (GHMS L. 1.8, from IG4 Thms 1.1, 1.11). Since \(-\kappa/2=-2/3\ge\kappa/2-2=-4/3\), it does not hit \(\eta_z^L\) away from \(z\) (IG4 \S{}2.3, p. 58; Survey L. 3.21).
\item
  The rule "\(n=1\)" is not "stronger than at \(\kappa'=8\)": (8.9) gives \(n=1\) at \(\kappa=2\) as well. The difference is the margin: at \(\kappa=2\) the gap \(\pi\) equals \(\theta_c(2)=\pi\), at \(\kappa=4/3\), \(\pi>\theta_c=\pi/2\) (K12 \S{}8.3 item 3).
\end{itemize}

\textbf{Setting.} \(\eta\) is whole-plane space-filling SLE\(_{12}\) from \(\infty\) to \(\infty\), independent of a \(\gamma\)-quantum cone \((\mathbb C,h,0,\infty)\), parametrized by \(\mu_h\)-area, \(\eta(0)=0\), with boundary-length process \(Z=(L,R)\). \(P_t=\eta((-\infty,t])\), \(F_t=\eta([t,\infty))\); \(\eta^{t,L},\eta^{t,R}\) are the left and right boundary paths of \(P_t\) from \(\eta(t)\) (DMS p. 147), \(\Gamma_t=\eta^{t,L}\cup\eta^{t,R}\); \(\eta_z^L,\eta_z^R\) are the flow lines of angle \(\pm\pi/2\) from \(z\). A \textbf{record set} of \(L\) from a base time \(u\) is \(\{t\ge u:L_t=\min_{[u,t]}L\}\) (forward) or \(\{t\le u:L_t=\min_{[t,u]}L\}\) (backward); likewise for \(R\). Base times are fixed rational times or independent Poisson ("cut") times.

\textbf{Inputs (K12 \S{}6.1).}

\begin{itemize}
\tightlist
\item
  (I1) DMS L. 8.11: properness (BF4). {[}C{]}
\item
  (I2) DMS p. 147: boundary paths exist at every time, \(\partial P_t=\Gamma_t\), and the covering claim (sub-arcs of \(\eta^{t,L}\) avoiding \(\eta(t)\) lie in angle-\(\pi/2\) lines \(\eta_y^L\), and sub-arcs of \(\eta^{t,R}\) in angle-\((-\pi/2)\) lines). \textbf{{[}P given C: CS Theorem 3.5 (ref. V21), at every time simultaneously, in a stronger, localized form, from (I1), (I3), (D) (GMS v3 p. 18: \(\eta^{-1}(\mathbb Q^2)\) is dense) and G1 (c),(d); every C input is a theorem or an explicit sentence of the cited paper, not a proof-internal sketch.{]}} Up to version 2.2 this was C (proof-internal sketch in DMS v4; V14 K1, CF12): V14 found the quoted claim verbatim (proof of L. 8.13, p. 147), noted that it is informal in DMS ("very likely to merge \ldots{} see {[}IG4, L. 3.11{]} for a similar argument"), and that it does not reduce cheaply to fixed-point statements (V14 \S{}2.5). CS does not use the merging-probability heuristic.
\item
  (I3) For rational \(y\), \(\eta_y^L\cup\eta_y^R=\Gamma_{t(y)}\) (DMS p. 143 and \S{}8.2). {[}C{]}
\item
  (I4) DMS L. 8.12--8.15, Thm 8.18. {[}C{]}
\item
  (I5) The IG4 rules above. {[}C{]}
\item
  The record statement in the proof of DMS L. 8.8 (p. 143), used in G3: \textbf{{[}P given C: CS Theorem 4.0 (forward and backward records from \(t(z)\) lie on \(\eta_z^L\), in order, with the converse and the lengths) and Cor. 4.6 (DMS L. 8.8, the key claim); ref. V21{]}}. C = GHMS v2 L. 1.4; RS05 v4 \S{}2, Thms 4.1, 5.1 and LSW04 v3 \S{}4.4; the length definition of DMS v4 p. 26 (= Survey (4.3)); CS \S{}2; and (BM) = DMS v4 Thm 1.9 and L. 8.2 (p. 139), \textbf{read pathwise: a.s. \(L_t\) is finite for every \(t\) and \(t\mapsto L_t\) is continuous}. This reading is an explicit C item (V21 C4-1; DMS state that the process is defined for all \(t\)). The "hit in order" clause needs CS Lemma 4.2 (no loop of the boundary path at first-hit times), which is absent from DMS. Up to version 2.2 this was C (proof-internal sketch in DMS v4; V14 K1; DMS: "It is not hard to see").
\end{itemize}

\hypertarget{bn-dms-8-has-no-hidden-dependency-on-kappale8}{%
\subsubsection{\texorpdfstring{3.2 DMS \S{}8 has no hidden dependency on \(\kappa'\le8\)}{3.2 DMS \S{}8 has no hidden dependency on \textbackslash kappa\textquotesingle\textbackslash le8}}\label{bn-dms-8-has-no-hidden-dependency-on-kappale8}}

\textbf{{[}C by inspection; K12 \S{}3, \S{}8.1; ref. V14.{]}} The hypothesis "\(\kappa\in[2,4)\), \(\kappa'\in(4,8]\)" (DMS p. 137) is the standing hypothesis of DMS \S{}8.1 only, which identifies the covariance (Thm 8.1 through Lemmas 8.4--8.5, 8.7). GHMS Thm 1.1 replaces it for \(\gamma\in(0,\sqrt2)\). Lemma 8.2, which sits in \S{}8.1, is stated for \(\kappa'\in(4,\infty)\), and Lemma 8.3, used in its proof, has no \(\kappa'\le8\) use; in \S{}8.2, L. 8.8, 8.11--8.18 have no \(\kappa'\le8\) use (v2.8, O-112); L. 8.12 treats \(\kappa'\ge8\) explicitly ("there is in fact only one component if \(\kappa'\ge8\)"); (8.9) gives \(n=1\) for \(\kappa\in(0,2]\); \S{}9 (proof of DMS Thm 1.11) holds for \(\kappa'\in(4,\infty)\). Cosmetic issues of DMS \S{}8.2 (K12 \S{}3: "minima and maxima", the "each boundary point" wording, typos in L. 8.13--8.14, merge points defined for \(L\) only, no IG4 number for (8.9)) change no conclusion. RN \S{}4.1\textquotesingle s remark that "Section 8 assumes \(\kappa'\in(4,8]\)" (from V12) describes DMS \S{}8.1, not \S{}8.2.

\hypertarget{bn-boundary-paths-records-and-the-fibre-facts}{%
\subsubsection{3.3 Boundary paths, records and the fibre facts}\label{bn-boundary-paths-records-and-the-fibre-facts}}

Everything holds a.s., simultaneously over the countable families named; "rational \(y\)" means \(y\in\mathbb Q+i\mathbb Q\) and \(t(y)\) is its hitting time.

\textbf{G0 {[}P; K12 \S{}6.2{]}.} For every \(t\in\mathbb R\), \(P_t\cap F_t=\Gamma_t\). \emph{Proof:} \(P_t,F_t\) are closed (I1); \(\partial P_t\subset F_t\); a point of \(P_t\cap F_t\) in \(\mathrm{int}P_t\) would give an interval \(I\subset[t,\infty)\) with \(\eta(I)\subset P_t\), and area parametrization gives \(\mu_h(\eta(I))=0<|I|\); so \(P_t\cap F_t=\partial P_t=\Gamma_t\) by (I2). \ensuremath{\blacksquare}

\textbf{G1 (rational points) {[}C: IG4 v2, GHMS v2, Survey; K12 \S{}6.2{]}.} For all rational \(x\ne y\): (a) \(\eta_x^L,\eta_x^R\) are simple and transient (IG4 Thms 1.1, 1.12); (b) \(\eta_x^L\cap\eta_x^R=\{x\}\) (Survey p. 31; GHMS L. 1.8 with IG4 \S{}2.3); (c) \(\eta_x^L\cap\eta_y^R=\emptyset\) (IG4 Thm 1.7, gap computation above); (d) \(\eta_x^L,\eta_y^L\) are disjoint before their merge point and coincide after it (IG4 Thms 1.7, 1.9); any two rational \(L\)-lines through a point coincide after it; the same for \(R\).
\emph{Consequence of (I3) and G0 {[}P{]}:} if \(w\in\eta_y^L\setminus\{y\}\), then \(w\) has a non-singleton fibre.

\textbf{G2 (boundary paths behave like rational flow lines) {[}P given (I2), G1; K12 \S{}6.3; ref. V14. Since (I2) is now P given C (CS Thm 3.5; every C input is a statement of the cited paper), G2 rests on statements only. CS Cor. 3.6 (ref. V21) gives (b) and (c) for \textbf{all} pairs of times, and (a) at singleton times is CS Thm 3.5(b){]}.} Simultaneously for all \(u,v\in\mathbb R\) with singleton fibres:

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \tightlist
  \item
    \(\eta^{u,L}\), parametrized from \(\eta(u)\), is injective and transient; the same for \(\eta^{u,R}\);
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    \(\eta^{u,L}\cap\eta^{v,R}\subset\{\eta(u),\eta(v)\}\); in particular \(\eta^{u,L}\cap\eta^{u,R}=\{\eta(u)\}\);
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    there are a point \(m=m_L(u,v)\) and a common tail \(T\), a sub-ray from \(m\) to \(\infty\) of both \(\eta^{u,L}\) and \(\eta^{v,L}\), with \(\eta^{u,L}\cap\eta^{v,L}\subset T\cup\{\eta(u),\eta(v)\}\); the same for \(R\).
  \end{enumerate}
\end{itemize}

\emph{Proof outline (K12 \S{}6.3):} local picture from (I2): every point \(x=\eta^{u,L}(r)\), \(r>0\), lies in the relative interior of an arc of some \(\eta_y^L\), \(x\ne y\); forward uniqueness from G1(d) and an open--closed argument; (a) injectivity (a repeated point would be visited twice along a simple ray; \(\eta(u)\in\eta_y^L\setminus\{y\}\) would give a non-singleton fibre), transience from IG4 Thm 1.12; (b) from G1(b),(c); (c) merging (IG4 Thm 1.9) and closedness. \ensuremath{\blacksquare}
\emph{Remark (V14 K4).} For \(u\ne v\) with singleton fibres, \(\eta(v)\notin\Gamma_u\), by the consequence of G1 above (through the local picture: a point of \(\Gamma_u\) other than \(\eta(u)\) lies on some \(\eta_y^L\setminus\{y\}\) or \(\eta_y^R\setminus\{y\}\)). The exceptional points in G2(c) then disappear.

\textbf{G3 (records lie on boundary paths) {[}P given C for rational points, both orientations: CS Theorem 4.0 (F), (B), ref. V21, with (BM) read pathwise (explicit C, \S{}3.1); up to version 2.2: C (proof-internal sketch, DMS L. 8.8 proof, p. 143; V14 K1); Survey v2 p. 39 for the forward orientation at each \(t\); P for the transfers; K12 \S{}6.4{]}.} Let \(u\) be a base time. If \(t\) is in the forward or backward \(L\)-record set from \(u\), then \(\eta(t)\in\eta^{u,L}\). The same holds with \(R\). \emph{Transfers:} to fixed base times by translation invariance (DMS (1.9), L. 8.3); to Poisson base times by independence and Fubini. K12 \S{}6.4 also gives a P-sk mechanism through the boundary-length identity \(L_t-L_s=\nu(\eta^{t,L}[\eta(t),m])-\nu(\eta^{s,L}[\eta(s),m])\) (Survey (4.3)); the backward case is the forward case for the reversed curve, i.e. the same construction for \(h+\pi\chi\), whose angle-\(\pm\pi/2\) lines are the \(\mp\pi/2\) lines of \(h\).

\textbf{BF2 {[}P; K12 \S{}6.5; ref. V14{]}.} Fixed times and independent Poisson times have singleton fibres. \emph{Proof:} a non-singleton fibre at \(t\) makes \(t\) an endpoint of a strict chord (DMS L. 8.15), i.e. a one-sided local minimum of a marginal Brownian motion at a fixed time, which a.s. fails; union bound over rationals; Fubini for Poisson times. Weak chords ((13.6)) and strict chords (DMS \(\equiv\)) generate the same classes: by BF3 a weak chord has at most one interior point at its minimum level. \ensuremath{\blacksquare}
\emph{Second proof without DMS L. 8.15 (version 2.3) {[}P given (I3), (D), (R); CS Lemma 3.7; ref. V21{]}.} Fixed points are hit once (DMS v4 p. 145, for any fixed point). For a fixed time \(u\), the re-rooted pair at \(u\) has the law of \((h,\eta)\) (DMS L. 8.3), in which \(\eta(0)=0\) is hit only at time 0. Poisson times: condition on the independent Poisson process and use Fubini.

\textbf{BF3 {[}P (standard one-dimensional Brownian facts); K12 \S{}6.5{]}.} On rational or Poisson intervals each coordinate has a unique minimum, not at an endpoint; distinct strict local minima have distinct heights. These are statements about \(L\) and \(R\) separately; the correlation plays no role. \ensuremath{\blacksquare}

\textbf{BF1\ensuremath{{}^{\prime}} (no mixed records) {[}P given G2(b), G3, BF2; K12 \S{}6.6; ref. V14 (\ensuremath{\approx} 0.95 given the DMS sketches); CF15. Version 2.3: its inputs no longer rest on DMS proof-internal sketches: G2(b) is CS Cor. 3.6(b\ensuremath{{}^{\prime}}), G3 is CS Thm 4.0, BF2 is CS Lemma 3.7 (ref. V21); the remaining C items are cited statements, with (BM) read pathwise{]}.} Let \(u,v\) be base times (rational or Poisson; \(u=v\) allowed). No time \(t\notin\{u,v\}\) lies both in an \(L\)-record set from \(u\) and in an \(R\)-record set from \(v\), in either orientation.

\emph{Proof.} (1) By G3, \(\eta(t)\in\eta^{u,L}\cap\eta^{v,R}\). (2) By G2(b), this intersection is contained in \(\{\eta(u),\eta(v)\}\). (3) By BF2, \(u\) and \(v\) have singleton fibres, so \(\eta(t)=\eta(u)\) forces \(t=u\) and \(\eta(t)=\eta(v)\) forces \(t=v\); both are excluded. \ensuremath{\blacksquare}

This replaces the polarity argument of \ensuremath{\ell}8477--8484 (\S{}0.3 item 1).

\textbf{BF1 {[}P given (I4), (8.9), BF1\ensuremath{{}^{\prime}}, BF3; K12 \S{}6.7; ref. V14{]}.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Fibres are the classes of (13.6) (DMS Thm 8.18, L. 8.15, with BF2/BF3: weak = strict).
\item
  Fibres have at most 3 elements: a multiple point is a merge point (hit 3 times) or a \(k\)-flow point (hit \(k+1\) times) (DMS L. 8.12--8.13), and \(k=1\) by (8.9) with \(n=1\). This agrees with IG4 Prop. 4.9 (\(I(12)=3\)).
\item
  Every non-singleton fibre uses a single coordinate: an \(L\)-chord and an \(R\)-chord sharing an endpoint \(t_i\) would put \(t_i\) in an \(L\)-record set from a rational \(r\) and in an \(R\)-record set from a rational \(r'\), contradicting BF1\ensuremath{{}^{\prime}}.
\item
  In a triple \(t_1<t_2<t_3\), any two chords imply the third, all three pairs are direct chords, and \(t_2\) is a strict local minimum (BF3 on a rational interval).
\item
  Distinct strict local minima have distinct heights (BF3).
\end{enumerate}

\textbf{Second route to BF1 and BF1\ensuremath{{}^{\prime}} {[}C: DMS L. 8.12--8.14, (8.9); recorded per V14 K3 (V14 \S{}2.6), as an independent cross-check; not used in the proof path{]}.} With \(n=1\), every multiple point is a merge point or a 1-flow point. A merge point is hit three times and its times are equivalent through one coordinate only (L. 8.12). A 1-flow point is hit twice (L. 8.13), and the two visits are separated by one strand, which gives a single \(L\)- or \(R\)-chord (L. 8.14). BF1\ensuremath{{}^{\prime}} then follows by chord extension: if \(t\ne u\) is a forward \(L\)-record from a fixed \(u\), put \(s^*:=\sup\{r\le u:L_r\le L_t\}\); since \(L_u>L_t\) a.s., \((s^*,t)\) is an \(L\)-chord; an \(R\)-record likewise gives an \(R\)-chord at \(t\); single-coordinate classes exclude both at once. This route uses the same DMS sketches but avoids G2 and G3.

\textbf{G4 (two half-planes) {[}P given G0, G2; K12 \S{}6.8; also C: Survey p. 31, DMS fn. 4, GHS16 \S{}1.4.2{]}.} For \(t\) with a singleton fibre: \(\Gamma_t\cup\{\infty\}\) is a Jordan curve in \(\hat{\mathbb C}\); \(\mathbb C\setminus\Gamma_t=U_t^-\sqcup U_t^+\); \(P_t=\mathrm{cl}\,U_t^-\), \(F_t=\mathrm{cl}\,U_t^+\), \(\mathrm{int}P_t=U_t^-\) and \(P_t\cap F_t=\Gamma_t\). \emph{Proof outline:} G2(a)--(b) make \(\Gamma_t\cup\{\infty\}\) a Jordan curve; G0 splits the complement into two nonempty open parts (each of infinite area); the Jordan curve theorem gives the closures. \ensuremath{\blacksquare}

\hypertarget{bn-theorem-d-cells-are-closed-disks}{%
\subsubsection{3.4 Theorem D (cells are closed disks)}\label{bn-theorem-d-cells-are-closed-disks}}

\textbf{Theorem D {[}P given G0, G2, G4, BF2; K12 \S{}6.9; ref. V14 \S{}3 (\ensuremath{\approx} 0.97 given G2 and G4); Step 4 repaired per ChatGPT 5C (version 2.3); CF7{]}.} Let \(a<b\) be times with singleton fibres (fixed times, a countable family of rational pairs simultaneously, or independent Poisson endpoints), \(H=\eta([a,b])\). Let \(m_L=m_L(a,b)\), \(m_R=m_R(a,b)\) with tails \(T_L,T_R\) (G2(c)), and
\[A_1=\eta^{a,L}[\eta(a),m_L],\ A_2=\eta^{b,L}[\eta(b),m_L],\ A_3=\eta^{a,R}[\eta(a),m_R],\ A_4=\eta^{b,R}[\eta(b),m_R],\ J=A_1\cup A_2\cup A_3\cup A_4.\]
Then: (a) \(J\) is a Jordan curve; (b) \(H=\mathrm{cl}\,D\), where \(D\) is the bounded component of \(\mathbb C\setminus J\), so \(H\) is homeomorphic to the closed disk (Schoenflies); (c) \(\mathrm{int}H=D\) and \(\partial H=J\); (d) \(\eta^{-1}(D)\subset(a,b)\) (this is (13.7), BF5); (e) for fixed \(t\in(a,b)\), \(\eta(t)\in D\); \(\eta(a),\eta(b)\in J\) are accessible from \(D\).

\emph{Proof outline (K12 \S{}6.9, every step checked by V14).}

\begin{itemize}
\tightlist
\item
  \textbf{Step 0.} \(\eta(b)\notin P_a\), \(\eta(a)\notin F_b\) (singleton fibres); \(U_a^-\subset U_b^-\), \(U_b^+\subset U_a^+\).
\item
  \textbf{Step 1 (arc structure).} \(A_1\cap A_4=A_2\cap A_3=\emptyset\), \(A_1\cap A_2=\{m_L\}\), \(A_3\cap A_4=\{m_R\}\), \(A_1\cap A_3=\{\eta(a)\}\), \(A_2\cap A_4=\{\eta(b)\}\), and \(m_L\ne m_R\) (G2). So \(J\) is the cyclic chain \(\eta(a)\to m_L\to\eta(b)\to m_R\to\eta(a)\) of simple arcs meeting only at consecutive endpoints: (a).
\item
  \textbf{Step 2 (cross-cut).} \(\beta=A_2\cup A_4\) meets \(\Gamma_a\) only at \(m_L,m_R\), and its interior lies in \(U_a^+\).
\item
  \textbf{Step 3 (\ensuremath{\theta}-curve lemma).} A cross-cut of a Jordan domain divides it into exactly two Jordan domains bounded by the cross-cut and the two boundary arcs. So \(U_a^+\setminus\beta=D\sqcup W\) with \(\partial D=J\), \(\partial W=\Gamma_b\cup\{\infty\}\), and \(W=U_b^+\); hence \(F_a=\bar D\cup F_b\).
\item
  \textbf{Step 4 (\(H=\bar D\)).} \(D\subset\eta((a,b))\), so \(\bar D\subset H\) (this also proves (d)). Conversely, suppose \(t_0\in(a,b)\) and \(\eta(t_0)\notin\bar D\). Since \(\bar D\) is closed and \(\eta\) is continuous, there is an open interval \(I\ni t_0\), \(I\subset(a,b)\), with \(\eta(I)\cap\bar D=\emptyset\). As \(\eta(I)\subset F_a=\bar D\cup F_b\) (Step 3), \(\eta(I)\subset F_b=\eta([b,\infty))\). But \(\mu_h(\eta(I)\cap\eta([b,\infty)))=0\) by the area parametrization, as in G0, while \(\mu_h(\eta(I))=|I|>0\): a contradiction. So \(\eta((a,b))\subset\bar D\). Also \(\eta(a),\eta(b)\in J\subset\bar D\), so \(H\subset\bar D\). (Repaired in version 2.3, ChatGPT 5C, minor. The condensed sentence of versions 1--2.2, "a visit to \((T_L\cup T_R)\setminus\{m_L,m_R\}\) during \((a,b)\) would give an interval mapped into \(P_a\)", did not justify its inference. The full proof of K12 \S{}6.9 was already valid: it has \(H\setminus\bar D\subset O\) with \(O\) disjoint from the closed set \(\bar D\). The repair above is consistent with K12 \S{}6.9 and with \S{}3.4 here.)
\item
  \textbf{Step 5.} \(\eta(a),\eta(b)\in J\) are accessible; a fixed \(t\in(a,b)\) with \(\eta(t)\in J\subset\Gamma_a\cup\Gamma_b\) would contradict BF2. \ensuremath{\blacksquare}
\end{itemize}

\textbf{Remarks.} BF5 now has a topological proof; the source\textquotesingle s area argument (\ensuremath{\ell}8500--8505) is also valid at \(\kappa'=12\). BP item 6\textquotesingle s sketch omitted Step 4 and the meeting points at \(\eta(a),\eta(b)\) (K12 \S{}8.3). The \ensuremath{\theta}-curve lemma is cited as standard plane topology; V14 K6 asks for a book reference, which no fragment supplies (not applied here; \S{}10.4). DG v3 \S{}4.1.2, GMS v3 \S{}2.1.3 and Survey v2 p. 39 and Rem. 5.2 state disk cells for \(\kappa'\ge8\) without proof.

\hypertarget{bn-properness-root-fibre-and-sphere-fibres}{%
\subsubsection{3.5 Properness, root fibre and sphere fibres}\label{bn-properness-root-fibre-and-sphere-fibres}}

\textbf{BF4 (properness) {[}C: DMS v4 L. 8.11 ("Suppose that \(\kappa'>4\) \ldots{} transient"); also P by a second route; K12 \S{}6.10; CF10, CF13{]}.} \(\eta^{-1}(\text{bounded})\) is bounded. \emph{Second route (K12 \S{}6.10, V14 K5):} by G4, \(U_0^+\) is a Jordan domain whose boundary passes through \(\infty\); \(\eta|_{[0,\infty)}\) is chordal SLE\(_{12}\) from 0 to \(\infty\) in \(U_0^+\) (GHMS L. 1.4; GHS16 \S{}1.4.2); transfer to \(\mathbb H\) by a conformal map extending homeomorphically (Carath\'{e}odory); the \(\mathbb H\)-curve is transient (RS Thm 7.1, \(\kappa=12\ne8\)); area time is finite exactly when capacity time is finite; so \(\eta(t)\to\infty\) as \(t\to\infty\). For the past, use the \(h+\pi\chi\) reversal symmetry of whole-plane space-filling SLE from \(\infty\) to \(\infty\) (as in G3) or the splicing of DMS fn. 4. IG4 Thm 1.19 is not the right citation: it concerns chordal space-filling SLE\(_{\kappa'}(\rho_1;\rho_2)\), and plain SLE\(_{12}\) reverses to SLE\(_{12}(2;2)\) (V14 K5). The point is moot, since DMS L. 8.11 is cited. IG4 Thm 1.12 is transience of flow lines, not properness of the space-filling curve (CF10).

\textbf{Root fibre (19.13) {[}P given C: MS15 v4 Thm 1.1 (construction), the area time change, BF4; K12 \S{}6.11; ref. V14; CF11{]}.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  In MS15 Thm 1.1 (and fn. 4) the sphere curve is whole-plane space-filling SLE\(_{12}\) from \(\infty\) to \(\infty\), sampled independently of the field and parametrized by \(\mu_h\)-area; \(q=\infty\) in whole-plane coordinates.
\item
  Let \(\eta\) be the whole-plane curve parametrized by the area of an auxiliary independent \(\gamma\)-quantum cone field; G0 and Theorem D are topological statements about the unparametrized curve, so they apply (V14 K7, \S{}4). Put \(\tau(t)=\mu_h(\eta((-\infty,t]))\).
\item
  \(\tau\) is strictly increasing (each \(\eta([s,t])\) contains the interior of a rational cell, Theorem D, and \(\mu_h\) charges open sets) and continuous (\(\mu_h\) has no atoms).
\item
  By BF4 and \(\mu_h(\mathbb C)=1\), \(\tau(t)\to0\) as \(t\to-\infty\) and \(\tau(t)\to1\) as \(t\to\infty\).
\item
  \(\eta_{\rm sph}=\eta\circ\tau^{-1}\) on \((0,1)\), \(\eta_{\rm sph}(0)=\eta_{\rm sph}(1)=q\), and since \(\eta(\mathbb R)\subset\mathbb C\), \(\eta_{\rm sph}^{-1}(q)=\{0,1\}\). \ensuremath{\blacksquare}
\end{enumerate}

Positivity of the excursion\textquotesingle s coordinates (BP\textquotesingle s route) is not needed.

\textbf{Sphere fibre facts on \((0,1)\) {[}P-sk; K12 \S{}6.12; ref. V14 (verdict table: "acceptable as P-sk"; no line-by-line check recorded); CF31{]}.} BF1--BF3 and BF5 hold for the sphere curve on compact subintervals of \((0,1)\). The sphere curve on \((0,1)\) is a time change of \(\eta\); the fibre facts are statements about the boundary-length process, so they transfer either directly (G0--G3 and BF1--BF5 use only (I1)--(I5), area parametrization and Brownian marginals on compact windows) or by local absolute continuity of \((Z_s)_{s\in[\delta,1-\delta]}\) with respect to the bilateral \(Z\) on finite windows (the device of \ensuremath{\ell}8487 and MS15 p. 49). This replaces "{[}13, \S{}1.3{]}" in RN Lemma 3.10 (\S{}0.3 item 2).

\hypertarget{bn-main-table}{%
\subsubsection{3.6 Main table}\label{bn-main-table}}

{[}K12 \S{}4, \S{}7; ref. V14 for rows 1--12, 16; rows 13--18 not re-checked by V14, whose parameter arithmetic for them is right. Version 2.3: rows 6, 17, 18 updated from CS (ref. V21).{]}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\#
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Fact at \(\kappa'=12\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Source or proof
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Status
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1 & \(Z\) is a two-sided planar Brownian motion with stationary increments, \(\mathrm{Var}L_t=\mathrm{Var}R_t=\alpha|t|\), \(\mathrm{Cov}=-(\alpha/2)|t|\) & DMS L. 8.2 (\(\kappa'>4\)), Thm 1.9/(1.9), Rem. 1.10; GHMS Thm 1.1; GHS16 \S{}1.4.3 & C \\
2 & \(Z\) determines \((h,\eta)\) mod rotation; interval determination & DMS Thm 1.11 (\S{}9, \(\kappa'\in(4,\infty)\)); Survey L. 4.9 & C \\
3 & \(\eta:\mathbb R/\!\equiv\to\mathbb C\) is a homeomorphism; fibres are \(\equiv\)-classes & DMS Thm 8.18, L. 8.15 & C \\
4 & \(n=1\) & DMS (8.9); IG4 Thm 1.7, (3.14)--(3.15), Thm 1.9 & C \\
5 & BF1 & \S{}3.3 & P \\
6 & BF1\ensuremath{{}^{\prime}} & \S{}3.3 & P given C ((I2): CS Thm 3.5; the L. 8.8 record statement: CS Thm 4.0, with (BM) read pathwise; both ref. V21). Up to version 2.2: P given two proof-internal sketches \\
7 & BF2 & \S{}3.3 & P \\
8 & BF3 & \S{}3.3 & P \\
9 & BF4 & DMS L. 8.11; second route \S{}3.5 & C + P \\
10 & BF5, interior and tips & Theorem D (c)--(e) & P \\
11 & half-planes, no \(\pi/2\)-cone times, future chordal & G4; Survey p. 31; DMS fn. 4; GHS16 \S{}1.4.2; GHMS L. 1.4, \S{}1.3 & C + P \\
12 & disk cells & Theorem D & P \\
13 & sphere encoding by the correlated cone excursion & MS15 v4 Thm 1.1 (\(\gamma\in(0,2)\)), branch \(\gamma\le\sqrt2\), pp. 47--49 & C \\
14 & symmetric-interval reconstruction & MS15 v4 p. 49, final paragraph of the proof of Thm 1.1 & C \\
15 & sphere fibres on \((0,1)\) & \S{}3.5 & P-sk \\
16 & root fibre (19.13) & \S{}3.5 & P \\
17 & locality: oriented traversals, Poisson cells, frontier lengths & GMS v3 L. 2.4 (\(\kappa'>4\)); CHG v1 L. 3.7 (\(\gamma\in(0,2)\)); Benoist v1 Prop. 3.3 (\(\kappa=4/3<4\), \(d=7/6\), \(\tilde\gamma^2=1/3<7/3\)); Survey (4.3), L. 4.9, p. 33 & C; transfer to whole-plane flow lines \textbf{P given C} (CS Thm 2.0, at \(\kappa'=8\) and \(12\); ref. V21); residual C: the identification of the DMS length with \(C\Phi\), Survey v2 pp. 33, 35; Thm 2.0(c) is a definition plus this cited identification (V21). CHG v1 L. 3.7 is no longer needed (CS \S{}1.2) \\
18 & labelled frontier arcs & CS Theorem 1.0 (traversals, cells, the four labelled arcs, their lengths and increments are \(\mathcal G_U\)-measurable); up to version 2.2: proof of GMS L. 2.4 plus DMS p. 147 covering & \textbf{P given C} (CS \S{}1.5: GMS v3 L. 2.4, IG4 v2 Thms 1.1--1.2 with SS13 L. 3.9 (not re-read), Theorem D, CS Steps 2--4); ref. V21. Up to version 2.2: P-sk \\
19 & volume growth (13.4) & DG v3 Thm 1.6, model 3 & C \\
\end{longtable}

Every frontier arc is a segment of a rational flow line or dual flow line, i.e. of an SLE\(_{4/3}\)-type curve, so Benoist\textquotesingle s \(\kappa<4\) hypothesis applies to every frontier piece (K12 \S{}7). K12\textquotesingle s row 20 ("discrete inputs: X, not re-read here") is a scope label, not an open item (CF29).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{bn-the-kernel-bound-g}{%
\subsection{4. The kernel bound (G)}\label{bn-the-kernel-bound-g}}

Source: G \S{}3 (ref. V13: "The proof of Theorem 1 and Corollary (G) is correct"; every step checked; no fatal or serious error; P((G) true) = 0.995, P(written proof correct after V13-1 to V13-5) = 0.95). V13-1 to V13-5 are applied below. The proof chain has no external citation. The proofs are given in full (lightly condensed from G \S{}3). Theorem 1 and (G) are new only as stated (unbounded jumps, uniform in both endpoints and in \(n\)), not in form: the bounded-jump analogue is Varopoulos 1999, Thm 5 (\S{}4.12).

\hypertarget{bn-setting}{%
\subsubsection{4.0 Setting}\label{bn-setting}}

Steps \(\xi,\xi_1,\xi_2,\dots\) are i.i.d. with law \(\nu\); under \(P_y\), \(S_n=y+\xi_1+\dots+\xi_n\). \(Q=\mathbb Z^2_{\ge0}\), \(\tau=\inf\{n\ge1:S_n\notin Q\}\), \(q_n(x,y)=P_x(S_n=y,\tau>n)\), \(\bar x=(x_2,x_1)\). \(|\cdot|\) is Euclidean, \(|\cdot|_1\) the \(\ell^1\) norm. \(\psi(r,n)=\min(r^2/n,r)\); for \(\alpha,\beta\in(0,1]\), \(\psi(\alpha r,\beta n)\ge\alpha^2\psi(r,n)\), and \(\psi\) is nonincreasing in \(n\). \(\theta_0=(\log2)/2\). "Absolute constant" means a number that depends on nothing (the step law is fixed).

\hypertarget{bn-standing-facts-f1f4-p-g-3.1-ref.-v13}{%
\subsubsection{4.1 Standing facts (F1)--(F4) {[}P; G \S{}3.1; ref. V13{]}}\label{bn-standing-facts-f1f4-p-g-3.1-ref.-v13}}

\textbf{(F1) Step law.} \(E\xi=0\), \(\mathrm{Cov}\,\xi=\Sigma\) (eigenvalues 1, 3; \(\|\Sigma^{-1}\|=1\)). \(P(\xi^1=-i)=2^{-i-2}\) (\(i\ge1\)), \(P(\xi^2=-1)=1/2\), \(P(\xi^2=j)=2^{-j-2}\) (\(j\ge0\)); so \(\xi^1\le1\), \(\xi^2\ge-1\). \(K_{\rm free}:=Ee^{\theta_0|\xi|_1}\approx2.457\). \(Ee^{\lambda\cdot\xi}=\frac12e^{\lambda_1-\lambda_2}+\frac18(1-e^{-\lambda_1}/2)^{-1}(1-e^{\lambda_2}/2)^{-1}\), finite and analytic for \(\lambda_1>-\log2\), \(\lambda_2<\log2\).

\textbf{(F2) Harmonic function.} \(E_x[\mathrm{Vb}(S_1);S_1\in Q]=\mathrm{Vb}(x)\) for every \(x\in Q\) (symbolic: \texttt{bp\_\allowbreak{}walk\_\allowbreak{}law.\allowbreak{}log} \S{}6, \texttt{bp\_\allowbreak{}G\_\allowbreak{}drift.\allowbreak{}log} S1; V13 re-derived it on all of \(Q\)). \(W\le\mathrm{Vb}\le2W\) on \(Q\), since \(\mathrm{Vb}-W=(b+1)(2a+b+2)\) and \(2W-\mathrm{Vb}=a(b+1)(a+b+1)\). \(\mathrm{Vb}\ge4\), \(\mathrm{Vb}(0)=4\), \(W(0)=2\).
\emph{Credit (version 2.3; PAT C3).} \(\mathrm{Vb}\) is known in substance: it is the \(p=\infty\) specialisation of BMFR Prop. 8.2 (the generating function of the harmonic function of \(p\)-tandem walks) at the KMSW weights \(z_r=2^{-r-3}\), \(z=1/2\), where \(\Lambda(u)=1/(2-u)\) and \(\sigma^2=1\); BoMa use it for the KMSW walk. BMFR\textquotesingle s proof assumes bounded face degrees (\(p<\infty\)). The extension to the KMSW walk is the harmonicity identity above, checked symbolically (\texttt{bp\_\allowbreak{}walk\_\allowbreak{}law.\allowbreak{}log} \S{}6, \texttt{bp\_\allowbreak{}G\_\allowbreak{}drift.\allowbreak{}log} S1; the prior-art referee also extracted the coefficients of BMFR\textquotesingle s formula by sympy for \(a,b\le5\)).

\textbf{(F3) Reversal.} \(\nu\) is invariant under \(z\mapsto-\bar z\). Reversing a path and swapping coordinates is a weight-preserving bijection between \(Q\)-paths \(x\to y\) and \(Q\)-paths \(\bar y\to\bar x\) of the same length, so \(q_n(x,y)=q_n(\bar y,\bar x)\). Consequently, for \(x\in Q\), \(\rho\ge0\):
\[\sum_{w\in Q}q_m(w,x)=P_{\bar x}(\tau>m),\qquad \sum_{w\in Q:|w-x|\ge\rho}q_m(w,x)=P_{\bar x}(\tau>m,\,|S_m-\bar x|\ge\rho).\tag{3.1}\]

\textbf{(F4) Doob transform.} \(p^V(x,x+z)=\nu(z)\mathrm{Vb}(x+z)1_Q(x+z)/\mathrm{Vb}(x)\) is a Markov kernel on \(Q\), with law \(P^V_y\); for \(A\in\mathcal F_k\), \(P^V_y(A)=E_y[\mathrm{Vb}(S_k)1_A;\tau>k]/\mathrm{Vb}(y)\). Its drift is \(b(x):=E^V_x[\xi_1]=N(x)/\mathrm{Vb}(x)\) with \(N(x)=\sum_z\nu(z)\,z\,\mathrm{Vb}(x+z)1_Q(x+z)\).

\hypertarget{bn-lemma-a-free-walk-p-g-3.2-ref.-v13}{%
\subsubsection{4.2 Lemma A (free walk) {[}P; G \S{}3.2; ref. V13{]}}\label{bn-lemma-a-free-walk-p-g-3.2-ref.-v13}}

There are absolute constants \(C_1,C_2,c_2,c_3>0\) such that for all \(m\ge1\), \(v\in\mathbb Z^2\), \(\rho\ge0\):

\begin{itemize}
\tightlist
\item
  (A1) \(\sup_vP_0(S_m=v)\le C_1/m\);
\item
  (A2) \(P_0(S_m=v)\le C_2m^{-1}\exp(-c_2\psi(|v|,m))\);
\item
  (A3) \(P_0(|S_m|_1\ge\rho)\le4\exp(-c_3\psi(\rho,m))\).
\end{itemize}

\emph{Proof.} For \(|\lambda|_\infty\le1/4\) let \(\Lambda(\lambda)=\log Ee^{\lambda\cdot\xi}\) and \(\mu_\lambda(z)=\nu(z)e^{\lambda\cdot z-\Lambda(\lambda)}\); then \(P_0(S_m=v)=e^{-\lambda\cdot v+m\Lambda(\lambda)}\mu_\lambda^{*m}(v)\), and \(\mu_\lambda(0,0),\mu_\lambda(0,1),\mu_\lambda(-1,0)\ge c_\mu>0\) uniformly. Keeping the pairs \(\{(0,0),(0,1)\}\) and \(\{(0,0),(-1,0)\}\) in \(1-|\varphi_\lambda(t)|^2\) gives \(|\varphi_\lambda(t)|^2\le1-(4c_\mu^2/\pi^2)|t|^2\) on \([-\pi,\pi]^2\), and Fourier inversion gives \(\sup_v\mu_\lambda^{*m}(v)\le C_1/m\); \(\lambda=0\) gives (A1). For (A2), \(\Lambda(\lambda)\le\frac12\lambda^T\Sigma\lambda+C_\Lambda|\lambda|^3\): if \(|v|\le\varepsilon m\) take \(\lambda=\Sigma^{-1}v/m\), which gives exponent \(\le-|v|^2/(12m)\) for \(\varepsilon\le\min(1/4,1/(12C_\Lambda))\); if \(|v|>\varepsilon m\) take \(\lambda=\eta v/|v|\), which gives \(\le-\eta|v|/2\) for \(\eta\le\min(\eta_0,\varepsilon/4)\). (A3) is Lemma D applied to each coordinate with threshold \(\rho/2\), \(\theta=\theta_0\), \(K=K_{\rm free}\). \ensuremath{\blacksquare}

\hypertarget{bn-lemma-d-bernstein-inequality-for-martingales-p-g-3.3-ref.-v13}{%
\subsubsection{4.3 Lemma D (Bernstein inequality for martingales) {[}P; G \S{}3.3; ref. V13{]}}\label{bn-lemma-d-bernstein-inequality-for-martingales-p-g-3.3-ref.-v13}}

Let \(M_j=\sum_{i\le j}d_i\) with \(E[d_i\mid\mathcal F_{i-1}]=0\) and \(E[e^{\theta|d_i|}\mid\mathcal F_{i-1}]\le K\) a.s. Put \(\kappa=8K/(e^2\theta^2)\). Then for \(k\ge1\), \(r\ge0\):
\[P\big(\max_{j\le k}|M_j|\ge r\big)\le2\exp\!\big(-\min(r^2/(4\kappa k),\,\theta r/4)\big).\]
\emph{Proof.} From \(e^x\le1+x+\frac12x^2e^{|x|}\) and \(d^2\le(4/(e\theta))^2e^{\theta|d|/2}\): for \(|\lambda|\le\theta/2\), \(E[e^{\lambda d_i}\mid\mathcal F_{i-1}]\le1+\kappa\lambda^2\le e^{\kappa\lambda^2}\). So \(\exp(\lambda M_j-\kappa\lambda^2j)\) is a nonnegative supermartingale; Ville\textquotesingle s inequality gives \(P(\max_{j\le k}M_j\ge r)\le\exp(-\lambda r+\kappa\lambda^2k)\); take \(\lambda=\min(r/(2\kappa k),\theta/2)\); apply the same to \(-M\). \ensuremath{\blacksquare}

\hypertarget{bn-lemma-b-uniform-survival-p-g-3.4-ref.-v13-also-c-dw-rev-v1-thm-3a-as-a-cross-check-only}{%
\subsubsection{4.4 Lemma B (uniform survival) {[}P; G \S{}3.4; ref. V13; also C: DW-rev v1 Thm 3(a), as a cross-check only{]}}\label{bn-lemma-b-uniform-survival-p-g-3.4-ref.-v13-also-c-dw-rev-v1-thm-3a-as-a-cross-check-only}}

There is an absolute constant \(A\) such that \(P_y(\tau>k)\le A\,\mathrm{Vb}(y)\,k^{-3/2}\) for all \(y\in Q\), \(k\ge1\). The same holds for the reversed walk with \(\mathrm{Vb}(\bar y)\), by (F3).

\emph{Proof.} Let \(g(k):=\sup_{y\in Q}P_y(\tau>k)/\mathrm{Vb}(y)\le1/4\). Fix \(k\), \(\delta\in(0,1)\), \(L=\delta k^{3/2}\), \(\sigma=\inf\{j\ge0:S_j\in Q,\mathrm{Vb}(S_j)\ge L\}\), \(R=\{z\in Q:\mathrm{Vb}(z)<L\}\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{High level.} \(Y_j=\mathrm{Vb}(S_j)1\{\tau>j\}\) is a nonnegative martingale (F2); optional stopping at \(\sigma\wedge k\) gives \(P_y(\sigma\le k,\sigma<\tau)\le\mathrm{Vb}(y)/L\).
\item
  \emph{Markov.} With \(k_1=\lfloor k/2\rfloor\): \(P_y(\tau>k,\sigma>k)\le P_y(\tau>k_1)\sup_{z\in R}P_z(\tau\wedge\sigma>k-k_1)\).
\item
  \emph{Thin region.} For \(z\in R\), \(m=\min(z_1,z_2)\) satisfies \((m+1)^3\le W(z)<\delta k^{3/2}\), so \(m<w:=\delta^{1/3}\sqrt k-1\). Let \(T=\inf\{j:S_j\notin Q\text{ or }\min(S_j)>w\}\); then \(\tau\wedge\sigma\le T\) on paths from \(R\). Let \(\varphi(t)=t^2\) (\(t\le2w\)), \(4w^2+4w(t-2w)-\frac12(t-2w)^2\) (\(2w\le t\le6w\)), \(12w^2\) (\(t\ge6w\)), and \(f(x)=\varphi(x_1)+\varphi(x_2)\). By Taylor with integral remainder, each coordinate contributes \(\ge-\frac12E\xi_i^2=-1\) to the drift of \(f\), and a coordinate with \(x_i\le w\) contributes \(\ge2-\frac32\varepsilon(w)\), \(\varepsilon(w):=E[(\xi^2)^2;\xi^2\ge w]\); so the drift is \(\ge\frac12\) on \(\{\min x\le w\}\) once \(w\ge10\) (\(\varepsilon(10)=0.0601\)). Hence \(f(S_{j\wedge T})-\frac12(j\wedge T)\) is a submartingale. Before \(T\) or if \(S_T\in Q\), \(f\le24w^2\); at a \(Y\)-exit \(\varphi(-1)=1\); at an \(X\)-exit the overshoot is Geometric(1/2) on \(\{1,2,\dots\}\) (memoryless), so \(E[(S^1_T)^2;X\text{-exit}]\le6\). So \(E_zT\le48w^2+14\) and \(P_z(T>k-k_1)\le96\delta^{2/3}+28/k=:\eta\).
\item
  \emph{Recursion.} \(g(k)\le1/(\delta k^{3/2})+\eta\,g(\lfloor k/2\rfloor)\). With \(\delta=2^{-17}\) (\(96\delta^{2/3}=0.0372\)) and \(k\ge k_0=3.13\cdot10^5\) (\(w\ge10\), \(\eta\le0.04\)), induction gives \(g(k)\le Ak^{-3/2}\) with \(A=\max(k_0^{3/2}/4,\,2^{17}/(1-0.04\cdot3^{3/2}))\approx4.4\cdot10^7\). \ensuremath{\blacksquare}
\end{enumerate}

\emph{Remark (V13-3).} The structure (a high-level hit plus a geometric recursion) is that of DW-rev Lemma 23, but the proof here differs: it uses the exact martingale \(\mathrm{Vb}\) and a Lyapunov function, and no strong approximation (DW-rev Lemma 23 uses a strong approximation and a Brownian bound). DW-rev Thm 3(a) ("there exist positive constants \(C\) and \(R\) such that \(P(\tau_x>n)\le Cu(x+Rx_0)/n^{p/2}\) for all \(x\in K\)", under its (G), (M), \(p\ge1\)) applies to this walk after \(x\mapsto\Sigma^{-1/2}x\) (a wedge of angle \(\pi/3\), \(u=r^3\sin3\theta\), \(p=3\)), \textbf{at the point \(y+(1,1)\) of the open quadrant}: killing outside \(\mathbb Z^2_{\ge0}\) is the exit of \(y+(1,1)\) from the open quadrant. It gives \(Cu(\Sigma^{-1/2}(y+(1,1))+Rx_0)k^{-3/2}\le C'W(y)k^{-3/2}\). It is a cross-check, not an input.

\hypertarget{bn-lemma-c0-exact-drift-of-the-doob-transform-p-g-3.5-ref.-v13-re-derived-symbolically-0-violations-on-01202-exactly}{%
\subsubsection{\texorpdfstring{4.5 Lemma C0 (exact drift of the Doob transform) {[}P; G \S{}3.5; ref. V13 (re-derived symbolically; 0 violations on \([0,120]^2\) exactly){]}}{4.5 Lemma C0 (exact drift of the Doob transform) {[}P; G \S{}3.5; ref. V13 (re-derived symbolically; 0 violations on {[}0,120{]}\^{}2 exactly){]}}}\label{bn-lemma-c0-exact-drift-of-the-doob-transform-p-g-3.5-ref.-v13-re-derived-symbolically-0-violations-on-01202-exactly}}

For \(x=(a,b)\in Q\) and \(s:=2^{-a-1}\in(0,1/2]\):
\[N_1=-a^2+2ab-a+2b^2+4b-s\,b(b+1),\qquad N_2=2a^2+2ab+14a-b^2+b+12.\]
With \(b_\ell:=b_1+b_2=(N_1+N_2)/\mathrm{Vb}\):

\begin{itemize}
\tightlist
\item
  \textbf{(D1)} \(N_1+N_2\ge a^2+4ab+13a+b^2/2+9b/2+12>0\).
\item
  \textbf{(D2)} \(|N_1|\le5(N_1+N_2)\) and \(|N_2|\le2(N_1+N_2)\); hence \(|b(x)|_1\le7b_\ell(x)\).
\item
  \textbf{(D3)} \((1+a)N_1\le2\mathrm{Vb}\), i.e. \(b_1(x)\le2/(1+x_1)\).
\item
  \textbf{(D4)} \((1+b)N_2\le3\mathrm{Vb}\), i.e. \(b_2(x)\le3/(1+x_2)\).
\item
  \textbf{(D5)} \(N_1+N_2\le3\mathrm{Vb}\); hence \(b_\ell\le3\) and \(|b|_1\le21\).
\item
  \textbf{(D6)} \(\sup_xE^V_xe^{\theta_0|\xi|_1}\le K_0:=37.98\).
\end{itemize}

\emph{Proof.} In \(N(x)\) the \((1,-1)\) term needs no indicator (\(\mathrm{Vb}(\cdot,-1)=0\)); the face steps contribute \(\sum_{i=0}^a\sum_{j\ge0}2^{-i-j-3}(-i,j)\mathrm{Vb}(a-i,b+j)\); exact geometric summation gives the closed forms (symbolic and brute-force rational checks, \texttt{bp\_\allowbreak{}G\_\allowbreak{}drift.\allowbreak{}log} S1--S2). Each inequality is affine in \(s\in[0,1/2]\) and reduces to two polynomial inequalities with nonnegative coefficients at \(s=0\) and \(s=1/2\) (S3). By hand: (D1) \(N_1+N_2=a^2+4ab+13a+b^2+5b+12-s\,b(b+1)\); (D2) compare coefficients of \(|N_1|\le a^2+2ab+a+\frac52b^2+\frac92b\) and \(|N_2|\le2a^2+2ab+14a+b^2+b+12\) with the (D1) bound; (D3) \(N_1\le-a(a+1)+2b(a+b+2)\) and \((a+1)(a+b+2)\le a^2+ab+5a+2b+4\); (D4) \(3(a^2+ab+5a+2b+4)-N_2=a^2+ab+a+b^2+5b\); (D5) \(3\mathrm{Vb}-(a^2+4ab+13a+b^2+5b+12)=2a^2+14ab+2a+13b+3a^2b+3ab^2+5b^2\); (D6) \(\mathrm{Vb}(x+z)/\mathrm{Vb}(x)\le2W(x+z)/W(x)\le4\) for \(z=(1,-1)\) and \(\le2(1+j)(1+j/2)\) for \(z=(-i,j)\), so \(K_0=2e^{2\theta_0}+\frac14\sum_{i,j}(e^{\theta_0}/2)^{i+j}(1+j)(1+j/2)=37.97\). \ensuremath{\blacksquare}

\emph{Why (D2) holds, and why coordinatewise bounds are needed (V13-5).} \(\ell=(1,1)\) is a left eigenvector of \(\Sigma\) (\(\ell\Sigma=\ell\)), so the \(\ell\)-drift is approximately \(\partial_a\log V+\partial_b\log V>0\). Along the face \(a=0\) the conditioned walk has an \(O(1)\) inward drift in \(b\): at \((0,10^6)\), \((1+a)b_1=0.75\) and \(b_2\approx-1/2\) (V13 \S{}3.5). This is why the proof works with the coordinatewise outward bounds (D3)--(D4) rather than with a bound on \(|b|\). Grid values on \([0,400]^2\): \(\max|b|_1/b_\ell=4.90\), \(\max(1+a)b_1=1.94\), \(\max(1+b)b_2=3.00\) (equality at the corner, \(b(0,0)=(0,3)\)).

\hypertarget{bn-lemma-e-one-sided-lamperti-bound-by-last-crossing-p-g-3.6-ref.-v13}{%
\subsubsection{4.6 Lemma E (one-sided Lamperti bound by last crossing) {[}P; G \S{}3.6; ref. V13{]}}\label{bn-lemma-e-one-sided-lamperti-bound-by-last-crossing-p-g-3.6-ref.-v13}}

Let \(Z_j\ge0\) be adapted, \(\Delta_j=Z_{j+1}-Z_j\), \(a_j=E[\Delta_j\mid\mathcal F_j]\), and \(\beta\ge0\). Assume (i) \(a_j\le\beta/(1+Z_j)\) and (ii) \(E[e^{\theta|\Delta_j-a_j|}\mid\mathcal F_j]\le K\). With \(\kappa\) as in Lemma D, \(c_E=\min(1/(256\kappa),\theta/32)\) and \(C_E=\max(2,e^{16\beta c_E})\): for \(k\ge1\), \(r\ge0\),
\[P\big(\max_{j\le k}(Z_j-Z_0)\ge r\big)\le C_E\exp(-c_E\psi(r,k)).\]
\emph{Proof.} If \(r=0\), the bound is at least \(C_E\ge2\). If \(\beta=0\), then \(a_j\le0\), so \(Z_j-Z_0\le N_j\) (defined below), and Lemma D, used as at the end of this proof, gives the bound. {[}Protocol v2, R01, O-01.{]} Assume now \(\beta>0\) and \(r>0\). If \(r<8\beta\) or \(r^2<16\beta k\), then \(\psi(r,k)<16\beta\) and the bound exceeds 1. Otherwise, on the event, let \(T=\min\{j\le k:Z_j\ge Z_0+r\}\) and \(\sigma=\max\{j<T:Z_j<Z_0+r/2\}\). For \(\sigma<i<T\), \(Z_i\ge r/2\), so \(a_i\le2\beta/r\); \(a_\sigma\le\beta\). With \(N_j=\sum_{i<j}(\Delta_i-a_i)\): \(r/2<Z_T-Z_\sigma\le N_T-N_\sigma+\beta+2\beta k/r\le N_T-N_\sigma+r/4\). So \(\max_{j\le k}|N_j|>r/8\), and Lemma D bounds this by \(2\exp(-\min(r^2/(256\kappa k),\theta r/32))\). \ensuremath{\blacksquare} (V13: the overshoot at the crossing sits inside the martingale increment; \(\sigma\) is not a stopping time but is never conditioned on.)

\hypertarget{bn-proposition-h-displacement-of-the-conditioned-walk-p-g-3.7-ref.-v13}{%
\subsubsection{4.7 Proposition H (displacement of the conditioned walk) {[}P; G \S{}3.7; ref. V13{]}}\label{bn-proposition-h-displacement-of-the-conditioned-walk-p-g-3.7-ref.-v13}}

There are absolute constants \(C_H,c_H\) such that for all \(y\in Q\), \(k\ge1\), \(r\ge0\):
\[P^V_y\big(\max_{j\le k}|S_j-y|_1\ge r\big)\le C_H\exp(-c_H\psi(r,k)).\]
The same holds for the Doob transform of the reversed walk by \(\mathrm{Vb}(\bar x)\), the swap image of \(P^V\) (F3).

\emph{Proof.} Under \(P^V_y\) write \(S_j-y=M_j+D_j\), \(D_j=\sum_{i<j}b(S_i)\). The martingale differences satisfy \(E^V[e^{\theta_0|d^{(i)}|}\mid\mathcal F]\le e^{21\theta_0}K_0=:K_V\approx5.5\cdot10^4\). With \(\ell(v)=v_1+v_2\) and (D1)--(D2): \(|D_j|_1\le7\sum_{i<j}b_\ell(S_i)=7(\ell(S_j-y)-\ell(M_j))\le7[(S^1_j-y_1)^++(S^2_j-y_2)^++|M_j|_1]\). Hence \(\max_j|S_j-y|_1\le8\max_j|M_j|_1+7\sum_i\max_j(S^i_j-y_i)^+\). On the event, either some \(\max_j|M^{(i)}_j|\ge r/32\) (Lemma D, \(\theta_0\), \(K_V\)) or some \(\max_j(S^i_j-y_i)\ge r/28\) (Lemma E with \(Z=S^i\ge0\), \(\beta=2\) for \(i=1\), \(\beta=3\) for \(i=2\), by (D3)--(D4)). Finally \(\psi(\alpha r,k)\ge\alpha^2\psi(r,k)\). \ensuremath{\blacksquare}

\hypertarget{bn-lemma-f-survival-with-displacement-p-g-3.8-ref.-v13-v13-4}{%
\subsubsection{4.8 Lemma F (survival with displacement) {[}P; G \S{}3.8; ref. V13; V13-4{]}}\label{bn-lemma-f-survival-with-displacement-p-g-3.8-ref.-v13-v13-4}}

There are absolute constants \(C_F,c_F\) such that for all \(y\in Q\), \(m\ge1\), \(\rho\ge0\):
\[P_y(\tau>m,\,|S_m-y|\ge\rho)\le C_F\,\mathrm{Vb}(y)\,m^{-3/2}\exp(-c_F\psi(\rho,m)).\]
(G\textquotesingle s clause "likewise for the reversed walk with \(\mathrm{Vb}(\bar y)\)" is dropped as redundant: Theorem 1 uses only this statement for the original walk started at \(\bar y\), through (3.1). V13-4.)

\emph{Proof.} \(m=1\): \(P(|\xi|\ge\rho)\le K_{\rm free}e^{-\theta_0\rho}\) and \(\mathrm{Vb}\ge4\). \(m\ge2\): let \(m'=\lfloor m/2\rfloor\ge m/3\), \(m''=m-m'\ge m/2\); on the event, \(|S_m-S_{m'}|\ge\rho/2\) or \(|S_{m'}-y|\ge\rho/2\). The first case is bounded by \(P_y(\tau>m')P_0(|S_{m''}|\ge\rho/2)\le A\mathrm{Vb}(y)(m/3)^{-3/2}\cdot4e^{-c_3\psi(\rho,m)/4}\) (Lemma B, (A3)). The second by \(E_y[P_{S_{m'}}(\tau>m'');\tau>m',|S_{m'}-y|\ge\rho/2]\le A(m/2)^{-3/2}\mathrm{Vb}(y)P^V_y(|S_{m'}-y|\ge\rho/2)\le A(m/2)^{-3/2}\mathrm{Vb}(y)C_He^{-c_H\psi(\rho,m)/4}\) (Lemma B, (F4), Prop. H). \ensuremath{\blacksquare}

\hypertarget{bn-theorem-1-and-corollary-g-p-g-3.9-ref.-v13}{%
\subsubsection{4.9 Theorem 1 and Corollary (G) {[}P; G \S{}3.9; ref. V13{]}}\label{bn-theorem-1-and-corollary-g-p-g-3.9-ref.-v13}}

\textbf{Theorem 1 (two-sided Gaussian bound for the killed KMSW kernel).} There are absolute constants \(C,c>0\) such that for all \(n\ge1\) and \(x,y\in Q\),
\[q_n(x,y)\le C\,\mathrm{Vb}(x)\,\mathrm{Vb}(\bar y)\,n^{-4}\exp\!\big(-c\,\psi(|y-x|,n)\big).\]

("Two-sided" refers to the two harmonic factors \(\mathrm{Vb}(x)\) and \(\mathrm{Vb}(\bar y)\), one for each end; the statement is an upper bound only. Protocol v2, R01b.)

\emph{Proof.} \(n\le2\): \(q_n(x,y)\le P_0(|S_n|_1\ge|y-x|)\le K_{\rm free}^2e^{-\theta_0|y-x|}\), and \(\mathrm{Vb}(x)\mathrm{Vb}(\bar y)n^{-4}\ge1\). \(n\ge3\): let \(m_1=m_3=\lfloor n/3\rfloor\ge n/5\), \(m_2=n-2m_1\in[n/3,n]\). By Chapman--Kolmogorov with \(q_{m_2}(z,w)\le P_0(S_{m_2}=w-z)\),
\[q_n(x,y)\le\sum_{z,w\in Q}q_{m_1}(x,z)\,P_0(S_{m_2}=w-z)\,q_{m_3}(w,y).\]
Let \(r=|y-x|\); one of \(|z-x|\), \(|w-z|\), \(|y-w|\) is \(\ge r/3\). Using (3.1) to write \(\sum_wq_{m_3}(w,y)=P_{\bar y}(\tau>m_3)\):

\begin{itemize}
\tightlist
\item
  \(I_1\) (\(|w-z|\ge r/3\)) \(\le C_2(3/n)e^{-c_2\psi(r,n)/9}\cdot A\mathrm{Vb}(x)(n/5)^{-3/2}\cdot A\mathrm{Vb}(\bar y)(n/5)^{-3/2}\) ((A2), Lemma B);
\item
  \(I_2\) (\(|z-x|\ge r/3\)) \(\le C_F\mathrm{Vb}(x)(n/5)^{-3/2}e^{-c_F\psi(r,n)/9}\cdot C_1(3/n)\cdot A\mathrm{Vb}(\bar y)(n/5)^{-3/2}\) (Lemma F, (A1), Lemma B);
\item
  \(I_3\) (\(|y-w|\ge r/3\)) \(\le A\mathrm{Vb}(x)(n/5)^{-3/2}\cdot C_1(3/n)\cdot C_F\mathrm{Vb}(\bar y)(n/5)^{-3/2}e^{-c_F\psi(r,n)/9}\) ((3.1) for the restricted sum, Lemma B, (A1), Lemma F).
\end{itemize}

Adding gives the claim with \(c=\min(c_2,c_F)/9\); the exponents combine as \(n^{-1}n^{-3/2}n^{-3/2}=n^{-4}\), with no logarithm. \ensuremath{\blacksquare}

\textbf{Corollary (G) (= (19.3)\_bp).} For all \(n\ge0\) and \(x\in Q\),
\[\max\big(q_n(0,x),q_n(x,0)\big)\le C'\,W(x)\,(n+1)^{-4}\exp\!\big(-c\min(|x|^2/(n+1),|x|)\big),\qquad C'=128C.\]
\emph{Proof.} \(n=0\): \(q_0(0,x)=1\{x=0\}\le W(0)/2\). \(n\ge1\): Theorem 1 with \(x=0\) or \(y=0\), \(\mathrm{Vb}(0)=4\), \(\mathrm{Vb}(\bar x)\le2W(\bar x)=2W(x)\), \(\mathrm{Vb}(x)\le2W(x)\), \(n^{-4}\le16(n+1)^{-4}\), \(\psi(r,n+1)\le\psi(r,n)\). \ensuremath{\blacksquare}

Every constant is absolute; no \(n^\varepsilon\) or logarithmic factor appears. Compared with the source\textquotesingle s (19.3), \((x_1+1)(x_2+1)(m+1)^{-3}\) becomes \(W(x)(m+1)^{-4}\) because \(p_c=3\) instead of 2, and the Gaussian factor gains a linear branch because the jumps are unbounded.

\hypertarget{bn-constants-g-3.10-with-v13-1}{%
\subsubsection{4.10 Constants {[}G \S{}3.10 with V13-1{]}}\label{bn-constants-g-3.10-with-v13-1}}

All constants depend only on the step law: \(\theta_0=(\log2)/2\); \(K_{\rm free}=2.457\); \(K_0=37.98\); \(|b|_1\le21\); \(K_V\approx5.5\cdot10^4\); \(\kappa_V=8K_V/(e^2\theta_0^2)\approx5\cdot10^5\); \(\beta_1,\beta_2=2,3\); \(\delta,k_0,A=2^{-17},3.13\cdot10^5,4.4\cdot10^7\); \(C_1,C_2,c_2,c_3\) (Lemma A) not evaluated numerically. The value of \(c\) below takes \(c_2\ge c_F\); an external reviewer (protocol v2, R01, O-02) supports this with an explicit tilt \(\lambda=10^{-5}\min(|v|/m,1)\,v/|v|\) giving \(c_2\ge9\cdot10^{-6}\) (not re-derived here). Only \(c>0\) is used. \textbf{The resulting \(c\) is about \(10^{-13}\)} (\(c_E\approx7.9\cdot10^{-9}\), \(c_H\approx c_E/784\approx10^{-11}\), \(c_F\approx c_H/4\), \(c=\min(c_2,c_F)/9\approx3\cdot10^{-13}\); V13-1, CF19), not "roughly \(10^{-8}\)" as G states.

\hypertarget{bn-numerics-n}{%
\subsubsection{4.11 Numerics {[}N{]}}\label{bn-numerics-n}}

\begin{itemize}
\tightlist
\item
  \textbf{(G), one-sided} (G \S{}4, \texttt{bp\_\allowbreak{}G\_\allowbreak{}kernel.\allowbreak{}log}, box \([0,720)^2\)). For \(c\le0.2\) and \(n\le1024\), \(\sup_x(n+1)^4q_n(0,x)e^{c\psi}/W(x)\) stabilises at about \(0.368\) and its largest value is \(1.000\) (at \(n=1\), \(x=0\)); \(c=0.3\) and \(0.35\) fail at \(x=(0,n+1)\). So (G) holds numerically with constant 1 \textbf{for \(c\le0.2\) and \(n\le1024\)}; the asymptotic threshold for (G) is \(\Lambda^*(0,1)\approx0.2048\) (V13-2, V16 c6, CF20).
\item
  \textbf{Theorem 1, two-sided} (V13 \S{}4.2, exact DP to \(n=512\), 21 starting points). The two-sided bound cannot hold for any \(c>c^*:=\inf_v\Lambda^*(v)/\min(|v|^2,|v|)\approx0.137\), attained in direction \((-1,1)/\sqrt2\) with \(|v|=1\); at \(c=0.2\) the ratio is \(2.6\cdot10^7\) at \(x=(200,0)\), \(y=(0,471)\), \(n=512\). For \(c\le0.1\) the normalised ratio is at most \(0.0457\) and stabilises. \textbf{G\textquotesingle s sentence "c = 0.2 already works" is restricted to the one-sided (G)} (V13-2). No proof uses any value of \(c\) beyond its existence.
\item
  \textbf{Lemma B}: \(\sup_{y\in[0,250]^2}k^{3/2}P_y(\tau>k)/\mathrm{Vb}(y)=0.0625,0.1317,0.1404,0.1409\) at \(k=1,16,256,1024\), increasing to \(1/(4\sqrt\pi)=0.14105\) (G \S{}4; V13 \S{}4.4).
\item
  \textbf{Prop. H tails} are stable or decreasing in \(n\) (V13 \S{}4.3).
\end{itemize}

\hypertarget{bn-literature-and-wording-g-2-v13-5-pat-c2-c3-fable-13}{%
\subsubsection{4.12 Literature and wording {[}G \S{}2; V13 \S{}5; PAT C2, C3; Fable 13{]}}\label{bn-literature-and-wording-g-2-v13-5-pat-c2-c3-fable-13}}

\textbf{Version 2.3 (prior-art table, PAT C2).} The bounded-jump analogue of Theorem 1 is Varopoulos 1999, Thm 5 (Var99; as quoted in Raschel--Tarrago arXiv:1803.09253): \(q_n(x,y)\le C\,u(x+x_0)u(y+x_0)\,n^{-p-d/2}\exp(-|x-y|^2/(cn))\) for zero-drift walks in cones with \textbf{bounded} increments. BMFR Prop. 8.3 (for bounded face degrees) and BoMa (for the KMSW walk itself) give the fixed-endpoint asymptotic \(P_{(a,b)}(S_n=(c,d),\tau>n)\sim\kappa\,V(a,b)V(d,c)\,n^{-4}\): the same shape, but for fixed endpoints, with no uniform or Gaussian bound. DRTW arXiv:2003.03647v1, Lemma 6 and Prop. 8, give the closest statements for unbounded jumps: in convex cones, under polynomial moments, a fixed-start Gaussian survival bound \(P(|S(n)|\ge t,\tau_x\ge n)\le C\big(V(x)n^{-p/2}e^{-t^2/(cn)}+n^{-r}\big)\) for \(t\le n^{1/2+\kappa}\) (Lemma 6), with an additive error and a restricted range, and its local form (Prop. 8) {[}independent prior-art search, protocol v2, R07/R07bis; Lemma 6 checked on arXiv v1{]}. So (G) and Theorem 1 are \textbf{new only as stated} (unbounded jumps with exponential moments, uniform in both endpoints and in all \(n\ge1\), Bernstein-type tail \(\psi\), exact discrete \(\mathrm{Vb}\)), \textbf{not in form}; PAT calls this an incremental technical lemma (confidence 0.75). \(\mathrm{Vb}\) itself is BMFR\textquotesingle s (\S{}4.1, (F2)). BMFR was absent from versions 1--2.2 (Fable 13, confirmed as an omission, cosmetic).

\emph{Searches of versions 1--2.2, kept for the record.} No source found by G \S{}2 or V13 \S{}5 gives (G) or Theorem 1 for this walk. The closest statement, Varopoulos\textquotesingle{} Gaussian bound (Theorem 1 with \(\mathrm{Vb}\) replaced by \(u(\cdot+x_0)\)), requires bounded increments; it was not read (paywalled), and its hypotheses come from Raschel--Tarrago (arXiv:1803.09253v3, eq. (5)) and DW (p. 2), which agree. DW Lemmas 27--29 have constants depending on \(x\) or \((x,y)\), or are limit statements; DW-rev Thm 3(a) gives survival only; the other candidates (Raschel--Tarrago, Duraj--Raschel--Tarrago--Wachtel arXiv:2003.03647v1, non-lattice or one-dimensional results, Dirichlet-form theory for symmetric diffusions) do not apply (G \S{}2 table; V13 \S{}5). The searches were by keyword and author only; forward citations of Varopoulos (1999/2000) and DW (2015) were not traced by G or V13; PAT traced forward citations of DW and others and found no two-endpoint Gaussian bound in a 2D cone with unbounded jumps. \textbf{This note does not call Theorem 1 new beyond the sense above.} G \S{}5 also records that the proof uses only (F1)--(F4) and Lemma C0, so any walk with an explicit positive harmonic function satisfying analogues of (D1)--(D4) gets the same theorem.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{bn-the-coupling-source-15.5-rn-def.-2.1-lemmas-2.22.3-thm-2.5}{%
\subsection{5. The coupling (source \S{}15.5; RN Def. 2.1, Lemmas 2.2--2.3, Thm 2.5)}\label{bn-the-coupling-source-15.5-rn-def.-2.1-lemmas-2.22.3-thm-2.5}}

Source: S15 Part I (ref. V16: Lemma 2.2\_bp correct as stated, 0.98; Zai98 Cor. 1.4 quoted verbatim and accurately, p. 43 of the journal version). Corrections V16 m3 and c9 are applied.

\hypertarget{bn-definition-2.1_bp-microscopic-randomness-and-data-space-definition-measurability-p-s15-1-ref.-v16-3.2-v16-m3-c9}{%
\subsubsection{5.1 Definition 2.1\_bp (microscopic randomness and data space) {[}definition; measurability P; S15 \S{}1; ref. V16 \S{}3.2; V16 m3, c9{]}}\label{bn-definition-2.1_bp-microscopic-randomness-and-data-space-definition-measurability-p-s15-1-ref.-v16-3.2-v16-m3-c9}}

\emph{Microscopic randomness.} \(\omega=(B,U',\Theta,\mathcal P,U)\) has independent components:

\begin{itemize}
\tightlist
\item
  \(B\): a two-sided Brownian motion in \(\mathbb R^2\) with \(B(0)=0\) and \(\mathrm{Cov}\,B(t)=|t|\Sigma\) (equivalently \(B=\Sigma^{1/2}(W_1,W_2)\) with independent standard two-sided Brownian motions); its correlation is \(-1/2=-\cos(4\pi/\kappa')\) at \(\kappa'=12\);
\item
  \(U'\): uniform on \([0,1]\) (the \textbf{walk randomness}); the bilateral KMSW walk is \(Z^{\rm disc}:=\Phi(B,U')\) with \(\Phi\) the map of Lemma 2.2\_bp;
\item
  \(\Theta\): a rate-one Poisson process on \(\mathbb R\) (the jump clock), with counting function \(J\) as in R4 \S{}1.1;
\item
  \(\mathcal P\): a Poisson process on \(\mathbb R\times(0,\infty)\) with Lebesgue intensity (the cuts);
\item
  \(U\): uniform on \([0,1]\) (the background randomness); \(C:=G(B,U)\), where \(G(b,U)\) has law \(Q(b,\cdot)\), by the randomization lemma {[}C: FMP 2nd ed. (2002) Lemma 3.22 (Lemma 4.22 in the 3rd ed., 2021); number confirmed, GN \S{}2.1, V21; CF25{]}.
\end{itemize}

The coordinate-choice sequence \(\mathbf a\) of the tree model is dropped.

\emph{Background.} \(Q(b,dc)\) is the conditional law, given its contour \(b\), of the \(\sqrt{4/3}\)-quantum cone decorated by an independent whole-plane space-filling SLE\(_{12}\) from \(\infty\) to \(\infty\), parametrized by quantum area, with its residual imaginary-field and embedding data (\ensuremath{\ell}10017--10021). Its contour is a correlated Brownian motion with correlation \(-1/2\), and it determines the decorated cone {[}C: DMS v4 Thm 1.9, Rem. 1.10, Thm 1.11, L. 8.2; GHMS v2 Thm 1.1; \S{}3.6 rows 1--2{]}.

\emph{Variance normalization (V16 m3; CF24).} DMS normalize \(\mathrm{Var}L_t=\mathrm{Var}R_t=\alpha|t|\), while \(B\) has variance \(2|t|\) per coordinate. For deterministic \(\kappa_1,\kappa_2>0\) and a fixed coordinate relabelling \((B^X,B^Y)\leftrightarrow(R,L)\), \(B(t)=\kappa_1\,(\text{DMS contour})(\kappa_2t)\). So the DMS contour is \(\Psi(B)\) for the deterministic linear time--space map \(\Psi(b):=\kappa_1^{-1}b(\cdot/\kappa_2)\) (after the relabelling), and \(\Psi\) commutes with every \(S_v\). Then \(Q(b,\cdot):=Q_{\rm DMS}(\Psi(b),\cdot)\) is a kernel satisfying (15.18); the only effect is a deterministic constant in the metric normalization, absorbed into \(\Lambda\), as in the source (\ensuremath{\ell}11408--11410). (S15\textquotesingle s sentence "this time change only shifts the field by a deterministic constant" is withdrawn: a pure time change is not a symmetry of the quantum cone.)

\emph{Scale-\(j\) data} (\(j\ge0\); integer units \(N\) in place of \(2^j\) as in RN Prop. 2.4): contour \(\hat Z_j(t)=2^{-j/2}Z^{\rm disc}(J(2^jt))\); \(B_j=S_{2^j}B\), \(C_j=T_{2^j}C\) with \(S_vb(t)=v^{-1/2}b(vt)\); cuts \(\Pi^j_q\) (\(q\in\mathbb Z\)) and clock measure \(\varrho_j\) as in R4 \S{}1.1; all time labels are clock times.

\emph{Data space \(\mathfrak E\)} (Polish product):

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Coordinate
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Content (bipolar form)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
(E1) & contours \(B\in C(\mathbb R,\mathbb R^2)\) and \(\hat Z\in D(\mathbb R,\mathbb R^2)\) (\(J_1\)) \\
(E2) & the background orbit \((T_{2^m}C)_{m\in\mathbb Z}\), containing \(\eta\) and the internal-metric readouts {[}C \ensuremath{\ell}9960--9990{]} \\
(E3) & cuts \((\Pi_q)_{q\in\mathbb Z}\) \\
(E4) & raw time-labelled marked arrays \(H_{J,m}\) of paths of the full graph \(\mathfrak G_l\), with the slot convention of Def. A (\S{}6.2): slots \((t,\pm)\), links \(\varepsilon_t\) and \(\psi_r\), representative changes at cost 0 \\
(E5) & chart outputs \(Y_c\) for the templates of Def. B (\S{}6.2): levels \(q\in\mathbb Z\), band endpoints in \(\mathbb Q\cdot2^{\mathbb Z/2}\), coordinates \(a\in\{X,Y\}\); X-bands identify tails, Y-bands identify heads, at cost 0; no strip rule \\
(E6) & for every dyadic \(I\): \(X_I\), \(X^{\rm cl}_I\), \(\Delta_I\), \(\Delta^{\rm cl}_I\) of \(G_I^+\) (Def. 13.F, (14.1)\_bp) \\
(E7) & reference laws, closed under \(\rho_r\mapsto(\psi_{i,a})_\#\rho_{r^{(i)}}\) (R4 \S{}1.2, verbatim) \\
(E8) & the clock measure \(\varrho\) \\
\end{longtable}

\(\mu^B_j\) is the law of the scale-\(j\) data with cost unit \(B\); the transport \(\Phi_{v,a}\) changes the time unit by \(v\) and multiplies costs by \(a\).

\emph{Measurability {[}P{]}.} Every coordinate is a measurable function of \(\omega\): the walk is \(\Phi(B,U')\); the sewn graph, \(G_I^+\), the chord, glue and face-link structure and the chart graphs are functions of the step sequence and the clock (Prop. 13.E, Def. 13.F, Defs A--B); the background is \(G(B,U)\). This is V7-4 in the bipolar setting.

\hypertarget{bn-lemma-2.2_bp-contour-coupling-replaces-15.17-p-given-c-zai98-cor.-1.4-fmp-2nd-ed.-thm-6.10-transfer-number-confirmed-gn-2.1-s15-2-ref.-v16-3.1-0.98-cf16}{%
\subsubsection{5.2 Lemma 2.2\_bp (contour coupling; replaces (15.17)) {[}P given C: Zai98 Cor. 1.4; FMP 2nd ed. Thm 6.10 (transfer; number confirmed, GN \S{}2.1); S15 \S{}2; ref. V16 \S{}3.1 (0.98); CF16{]}}\label{bn-lemma-2.2_bp-contour-coupling-replaces-15.17-p-given-c-zai98-cor.-1.4-fmp-2nd-ed.-thm-6.10-transfer-number-confirmed-gn-2.1-s15-2-ref.-v16-3.1-0.98-cf16}}

\textbf{Statement.}

\begin{itemize}
\tightlist
\item
  \textbf{(a) One walk.} There is a Borel map \(\Phi:C(\mathbb R,\mathbb R^2)\times[0,1]\to(\mathbb Z^2)^{\mathbb Z}\) such that, if \(B\) is as in Def. 2.1\_bp and \(U'\) is uniform and independent of \(B\), then \(Z:=\Phi(B,U')\) has \(Z_0=0\), i.i.d. steps of law \(\nu\), and a.s.
  \[\sup_{n\in\mathbb Z}|Z_n-B(n)|/\log(|n|+2)<\infty.\tag{2.1}\]
\item
  \textbf{(b) All scales at once.} A.s., for every \(T<\infty\), as \(N\to\infty\) through the reals, \(\sup_{|t|\le T}N^{-1/2}|Z(\lfloor Nt\rfloor)-B(Nt)|=O(N^{-1/2}\log N)\to0\).
\item
  \textbf{(c) The clock.} A.s., for every \(T<\infty\), as \(N\to\infty\) through the reals, \(\sup_{|t|\le T}|N^{-1/2}Z(J(Nt))-(S_NB)(t)|\to0\) and \(N^{-1}\sum_k\delta_{\theta_k/N}\to\mathrm{Leb}\) vaguely. In particular \(\sup_{|t|\le T}|\hat Z_j(t)-B_j(t)|\to0\) and \(\varrho_j\to\mathrm{Leb}\) a.s., also in integer units.
\end{itemize}

(15.17) was a convergence in probability for a walk built from Brownian exit signs, which do not produce KMSW steps (BP \S{}1.2 item 5). Lemma 2.2\_bp is stronger: one walk, a.s., all scales at once.

\textbf{The cited theorem {[}C: Zai98, journal version, pp. 41--45; quoted verbatim, checked by V16{]}.} Corollary 1.4 (p. 43): "Suppose that a random vector \(\xi\) has finite exponential moments \(Ee^{\langle h,\xi\rangle}\), for \(h\in V\), where \(V\subset\mathbb R^d\) is some neighborhood of zero. Then one can construct on a probability space a sequence of independent random vectors \(X_1,X_2,\dots\) and a corresponding sequence of independent Gaussian random vectors \(Y_1,Y_2,\dots\) so that \(\mathcal L(X_k)=\mathcal L(\xi)\), \(k=1,2,\dots\), and \(\sum_{j=1}^nX_j-\sum_{j=1}^nY_j=O(\log n)\) a.s." "Corresponding" means the same mean and covariance (p. 41), so no covariance normalization is needed. The corollary has no lattice or smoothness restriction. (BP cited "Zaitsev Thm 1.3, as in GHS \S{}1.4": Thm 1.3 is the finite-horizon bound used by GHS (2.4); GHS \S{}1.4 cites "{[}KMT76, Zai98{]}" without a number. Einmahl 1989 was not read and is not used.)

\emph{Hypothesis check {[}P{]}.} \(Ee^{\langle h,\xi\rangle}=\frac12e^{h_1-h_2}+\frac18(1-e^{-h_1}/2)^{-1}(1-e^{h_2}/2)^{-1}\) is finite exactly on \(\{h_1>-\log2,h_2<\log2\}\), a neighbourhood of 0; the same holds for \(-\xi\). \(Ee^{b|\xi|_1}<\infty\) iff \(b<\log2\). \(E\xi=0\), \(\mathrm{cov}\,\xi=\Sigma\) positive definite.

\emph{Cross-check {[}P-sk; ref. V16{]}: Cor. 1.4 from Thm 1.3.} Apply Thm 1.3 to \(\Sigma^{-1/2}\xi\) on the blocks \((n_{k-1},n_k]\), \(n_k=2^{2^k}\), independently; Markov and Borel--Cantelli give block errors \(\le A\log n_k\) eventually, and \(\sum_{k\le K}\log n_k\le4\log n_{K-1}\). Doubly exponential blocks are what make the total \(O(\log n)\).

\textbf{Proof {[}S15 \S{}2.2; ref. V16{]}.}

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \tightlist
  \item
    \emph{Two half-lines:} apply Cor. 1.4 to \(\xi\sim\nu\) (giving \(X_k\sim\nu\), \(Y_k\sim N(0,\Sigma)\)) and independently to \(-\xi\) (giving \(X'_k\), \(Y'_k\)); put \(Z_n=\sum_{j\le n}X_j\), \(Z_{-n}=\sum_{j\le n}X'_j\); for \(k\le0\), \(Z_k-Z_{k-1}=-X'_{1-k}\sim\nu\). \emph{Brownian interpolation:} on each unit interval, linear interpolation of the Gaussian partial sums plus an independent Brownian bridge with covariance \(\Sigma\) per unit time; \(B\) is a two-sided Brownian motion with \(\mathrm{Cov}\,B(t)=|t|\Sigma\) and \(|Z_n-B(n)|=O(\log|n|)\) a.s. \emph{Transfer:} with \(\lambda\) the joint law of \((B,Z)\) on the Polish space \(C(\mathbb R,\mathbb R^2)\times(\mathbb Z^2)^{\mathbb Z}\), the transfer theorem {[}FMP 2nd ed. Thm 6.10; Thm 8.17 in the 3rd ed.{]} gives a Borel \(\Phi\) with \((B,\Phi(B,U'))\sim\lambda\); the event (2.1) is Borel (a countable supremum), so it has probability one.
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    Split \(Z(\lfloor Nt\rfloor)-B(Nt)\) at \(B(\lfloor Nt\rfloor)\); the first part is \(O(\log N)\) by (2.1); the second is at most \(\max_{|m|\le TN+1}\mathrm{osc}_{[m,m+1]}B\), and \(P(\mathrm{osc}_{[m,m+1]}B>x)\le4e^{-x^2/64}\); with \(x=12\sqrt{\log(|m|+2)}\) Borel--Cantelli gives \(O(\sqrt{\log N})\).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    With \(M=\lceil N\rceil\): \(E_1(M)=\{\sup_{|u|\le(T+1)M}|J(u)-u|\le M^{2/3}\}\) has \(P(E_1(M)^c)\le4\exp(-M^{1/3}/(4(T+2)))\) (Doob and Bennett); \(E_2(M)=\{|B(u)-B(u')|\le M^{0.45}\) for \(|u|,|u'|\le(T+2)M\), \(|u-u'|\le M^{2/3}\}\) has \(P(E_2(M)^c)\le C(T)M^{1/3}\exp(-M^{0.23}/512)\); both are summable; on \(E_1\cap E_2\) the clock error is \(\le N^{-1/2}M^{0.45}\to0\) and the walk error \(\le C_\omega N^{-1/2}\log((T+1)M+2)\to0\). The clock measure converges by the strong law of the Poisson process. \ensuremath{\blacksquare}
  \end{enumerate}
\end{itemize}

\emph{Remarks.} (1) Only the qualitative conclusion of (c) enters Theorem 2.5\_bp(iii); the rate is not used there (T26 \S{}11 item 1). The maximal jump is controlled separately (Lemmas D.5, 13.K). (2) \(Z=\Phi(B,U')\) makes every coordinate a function of \(\omega\) and gives the conditional independence of \(U'\) and \(U\) given \(B\), which (15.19)\_bp needs. (3) The source\textquotesingle s exit-sign construction and Brownian clock (\ensuremath{\ell}9997--10012) are not used; the Poisson clock \(\Theta\) is the only clock.

\hypertarget{bn-lemma-2.3_bp-finite-resolution-structure-and-transport-p-given-c-15.18-as-in-r4-lemma-1.2a-s15-3-ref.-v16-3.2}{%
\subsubsection{5.3 Lemma 2.3\_bp (finite-resolution structure and transport) {[}P given C: (15.18), as in R4 Lemma 1.2(a); S15 \S{}3; ref. V16 \S{}3.2{]}}\label{bn-lemma-2.3_bp-finite-resolution-structure-and-transport-p-given-c-15.18-as-in-r4-lemma-1.2a-s15-3-ref.-v16-3.2}}

This is RN Lemma 2.3 (R4 Lemmas 1.2--1.3) in bipolar form.

\begin{itemize}
\tightlist
\item
  \textbf{(a) (15.19)\_bp.} \(\mathrm{Law}(C_j\mid B_j,Y_j)=Q(B_j,\cdot)\), where \(Y_j\) is all walk, clock, cut, raw-array, chart and endpoint data at scale \(j\). (\(Y_j\) is a function of \((B,U',\Theta,\mathcal P)\), \(U\) is independent of it, \(S_{2^j}\) is invertible on bilateral paths, and (15.18) holds. (15.18) comes from the invariance (13.12) of the decorated cone under \((S_v,T_v)\), valid for every \(\gamma\in(0,2)\) with \(p=1/d_\gamma\), \(c_v=\gamma^{-1}\log v\) {[}C, \ensuremath{\ell}10022--10039{]}.)
\item
  \textbf{(b) Independence of the cuts {[}P{]}.} \((B,C,Z^{\rm disc},\Theta)\) is independent of \(\mathcal P\); the raw arrays \(H\) are functions of \((Z^{\rm disc},\Theta)\); so \((B,C,H)\) is independent of the cuts.
\item
  \textbf{(c) Exact coherence {[}P{]}.} For \(i\in\mathbb Z\) with \(j-i\ge0\): \(\hat Z_{j-i}=S_{2^{-i}}\hat Z_j\), \(B_{j-i}=S_{2^{-i}}B_j\), \(C_{j-i}=T_{2^{-i}}C_j\) on the full-measure set of (15.18), \(\Pi^{j-i}_q=2^i\Pi^j_{q+i}\), \(\varrho_{j-i}=2^i(x\mapsto2^ix)_\#\varrho_j\). The sewn map is the same map at all scales; only its time labels are multiplied by \(2^i\). This is exact because Lemma 2.2\_bp supplies one walk.
\item
  \textbf{(d) Transport on (E4)--(E6) {[}P given R4 Lemma 1.3 for (E7){]}.} (E4): slot times multiplied by \(2^i\); links, costs, representative changes unchanged. (E5): the band test \(\alpha\le H-s^a_b\le\bar\beta\) at scale \(j-i\) is the scale-\(j\) test with \((2^{-i/2}\alpha,2^{-i/2}\bar\beta)\); same-level tests and exact block minima are scale-free; there is no strip test. (E6): scale-free functions of the index interval. So \(\Phi_{2^{-i},a}\) maps scale-\(j\) data to scale-\((j-i)\) data for every \(i\in\mathbb Z\). (E7) is verbatim. The \emph{statement} of Lemma 15.4(2) does not see the encoding, but its \emph{proof} sees the step law through the correlation \(\rho\) (V17 F1); the bipolar form is Lemma 15.4\_bp(2) (\S{}6.10), proved with the joint two-dimensional density.
\end{itemize}

\hypertarget{bn-theorem-2.5_bp-coupling-p-given-c-15.20-billingsley-2nd-ed.-thm-6.7-fmp-2nd-ed.-thms-4.30-6.10-numbers-confirmed-gn-2.1-v21-as-in-rn-thm-2.5-s15-4-ref.-v16}{%
\subsubsection{5.4 Theorem 2.5\_bp (coupling) {[}P given C: (15.20); Billingsley 2nd ed. Thm 6.7, FMP 2nd ed. Thms 4.30, 6.10 (numbers confirmed, GN \S{}2.1, V21), as in RN Thm 2.5; S15 \S{}4; ref. V16{]}}\label{bn-theorem-2.5_bp-coupling-p-given-c-15.20-billingsley-2nd-ed.-thm-6.7-fmp-2nd-ed.-thms-4.30-6.10-numbers-confirmed-gn-2.1-v21-as-in-rn-thm-2.5-s15-4-ref.-v16}}

\textbf{Statement} (RN Theorem 2.5 verbatim). Let \(\mu^{B_l}_{j_l}\to\mu\) be a discrete generating sequence (dyadic or integer units). Then there are \(D_l\sim\mu^{B_l}_{j_l}\) and \(D_\infty\sim\mu\) on one probability space such that:

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \tightlist
  \item
    \(D_l\to D_\infty\) a.s.;
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    \(D_l=F_{j_l,B_l}(\omega_l)\) for some \(\omega_l\) with the law of \(\omega\) (including \(U'\) and \(U\)), so every finite-stage identity holds exactly at every stage;
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    in the limit: \(\hat Z_\infty=B_\infty\), \(\varrho_\infty=\mathrm{Leb}\), the contour of \(C_\infty\) is \(B_\infty\), \((B_\infty,C_\infty,H_\infty)\) is independent of the Poisson cuts \(\Pi_\infty\), and (15.20) holds.
  \end{enumerate}
\end{itemize}

On this space, Lemma 15.3\_bp {[}P-sk{]} gives \(X_{I,l}-X^{\rm cl}_{I,l}\to0\) in probability.

\emph{Proof.} R4 Theorem 3.1 verbatim: (i) Skorokhod representation on \(\mathfrak E\); (ii) the transfer theorem applied to \((\omega,F_{j,B}(\omega))\), with \(U'\) in place of \(\mathbf a\); (iii) Lemma 2.2\_bp(c) (a.s., more than the convergence in probability R4 uses), \(\varrho_l\to\mathrm{Leb}\), weakly closed graph or product identities, Lemma 2.3\_bp(b); (15.20) is the extraction argument of \ensuremath{\ell}10055--10071, which uses only (15.19)\_bp, the marginal \(\nu Q\) and \(L^1(\nu)\) approximation of \(Qg\). \ensuremath{\blacksquare} Different stages are not coupled through the same \(\omega\) (R4 \S{}3.1).

\emph{Integer units.} R4 \S{}1.3(b) uses (15.17) for integer \(N\), the Poisson strong law and \(S_NB\overset d=B\). Lemma 2.2\_bp(c) holds along all real \(N\), so RN Prop. 2.4 holds in the bipolar case with this replacement {[}P given RN Prop. 2.4; S15 \S{}4{]}.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{bn-theorem-2.6_bp-and-the-axioms-a0a4-a6}{%
\subsection{6. Theorem 2.6\_bp and the axioms A0--A4, A6}\label{bn-theorem-2.6_bp-and-the-axioms-a0a4-a6}}

The axioms A0--A4 and A6 are those of RN Def. 1.1 (A0) and Def. 1.5; the model checklist is RN \S{}1.12 (M0--M4, M6). They are not repeated here. This section verifies them for the bipolar kernel system, statement by statement against RN \S{}2.

Sources: T26 (ref. V15, jointly 0.88 for Theorem 2.6\_bp and its dependants), S15 Part III (ref. V16), S13 (ref. V14), and BP\textquotesingle s classification for the rows that no fragment re-proved (re-read line by line for the bipolar model by V22 in version 2.3). V15\textquotesingle s corrections C1--C12 are applied.

\hypertarget{bn-statement-by-statement-table-against-rn-2-new}{%
\subsubsection{\texorpdfstring{6.1 Statement-by-statement table against RN \S{}2 {[}\textbf{new}{]}}{6.1 Statement-by-statement table against RN \S{}2 {[}new{]}}}\label{bn-statement-by-statement-table-against-rn-2-new}}

"BP" is BP\textquotesingle s transfer label (Conventions). "Bipolar status" is the status in this note. "Seen by" names the cold referee, or says that no one re-read the row for the bipolar model.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
RN statement
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
BP
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Bipolar statement here
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Bipolar status
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Seen by
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Def. 2.1 (microscopic randomness, data space) & R & Def. 2.1\_bp, \S{}5.1 & definition; measurability P & V16 \\
Lemma 2.2 (contour coupling) & R & Lemma 2.2\_bp, \S{}5.2 & P given C (Zai98 Cor. 1.4) & V16 \\
Lemma 2.3 (finite resolution, transport) & V given 2.1--2.2 & Lemma 2.3\_bp, \S{}5.3 & P given C ((15.18)) & V16 \\
Prop. 2.4 (integer units) & V & RN Prop. 2.4 with Lemma 2.2\_bp(c) along real \(N\), Lemma 2.7\_bp with E1, L154 \S{}7 for (E7), T26 Conventions (general \(N_l\)) for Theorem 2.6\_bp, and Lemma 13.G(g)\_bp (\S{}2.3), \S{}5.4 (V22 C5) & P given C, as RN & V16 (the replacement only); V22 (line by line) \\
Thm 2.5 (coupling) & V given 2.2 & Thm 2.5\_bp, \S{}5.4 & P given C, as RN & V16 \\
Thm 2.6 (= Lemma 15.2) & N & Thm 2.6\_bp, \S{}6.4 & P given C; locality in (iii) P-sk given C (v2.6, O-65) & V15 \\
Lemma 2.7 (exponents \(s/2\), \(s/4\)) & K & Lemma 2.7\_bp, \S{}8.2 (\(k=53\)) & P given C (DG v3 Thm 1.2; Lemmas 14.2--14.3\_bp, P-sk) & V16 \\
Def. 2.8 (first-generation class \ensuremath{\mathfrak{F}}\ensuremath{\mathfrak{G}}) & V & RN Def. 2.8 with the bipolar data & definition & V22 (line by line) \\
Thm 2.9 (Route A) & V given Section 15\_bp, \textbf{including Lemma 15.4\_bp (\S{}6.10)} & RN Thm 2.9 for bipolar laws & P given C; model-free (V20 F3.4) & V22 (line by line); V20 F3.4 (model dependence): it uses only (14.5), \(A_{j+1}\le2A_j\) (Lemma 13.G(f)), Lemma 14.3\_bp and Lemma 2.3\_bp \\
Lemma 2.10 (sequences of continuum laws) & V & RN Lemma 2.10 for bipolar laws, with Lemma 2.11\_bp(b),(c) (chords of cost 0), BF4, Prop. 2.13\_bp(1),(4) and Lemma 13.G(g)\_bp (V22 C5) & P given C ("model-free given Prop. 15.1\_bp" and Lemma 2.11\_bp, V17 F3) & V22 (line by line; the lift, Lemma 13.G(g)\_bp, was its one minor fix) \\
Lemma 2.11 (time-labelled chords) & R & Lemma 2.11\_bp, \S{}6.5 & \textbf{P} given C (upgraded from RN\textquotesingle s P-sk) & V15 \\
Lemma 2.12 (joint shell tests) & V & RN Lemma 2.12, with BF4 at \(\kappa'=12\) & P given C & V22 (line by line); BF4: V14 \\
Prop. 2.13 (Prop. 15.1, precise form) & R & Prop. 2.13\_bp, \S{}6.6 & P-sk given C; items (1), (5) P & V15 \\
Lemma 2.14 (cone law, chart, unit) & K & Lemma 2.14\_bp, \S{}8.3 (chart \(1/2+z/512\), \(v=2^{-24}\)) & P-sk ((a) C {[}13, Def. 4.10{]}) & V16 \\
Def.--Lemma 2.15 (kernels on all bounded sets) & V & RN Def.--Lemma 2.15 & P-sk given C & V22 (line by line) \\
Prop. 2.16 (A1--A3) & V given Thm 2.6\_bp & RN Prop. 2.16 with Thm 2.6\_bp(iii), Prop. 13.4(2)\_bp and Lemma 15.4\_bp (\S{}6.10); Props 15.5, 15.9 given Lemma 15.4\_bp (BP: "Props 15.5 and 15.9 are model-free"; the proof of Lemma 15.4 is not, V17 F1) & P modulo C, \textbf{given Lemma 15.4\_bp} (P-sk) & V22 (line by line, apart from Lemma 15.4 and Props 15.5, 15.9); Thm 2.6\_bp: V15; inputs: V17 F1, F2; Props 15.5, 15.9: V20 \S{}\S{}1--2; Lemma 15.4\_bp: V18 \\
Prop. 2.17 (A4) & R & Prop. 2.17\_bp, \S{}6.7 & A4(a)--(d) P-sk; Lemma 9.1 P & V15 \\
Lemma 2.18 (lower half, \(C>0\)) & R & Lemma 2.18\_bp, \S{}6.8 & P-sk given C & V16 (structure) \\
Lemma 2.19 (threshold transfer, index shift) & K & Lemma 2.19\_bp, \S{}8.4 (shift 24) & P & V16 \\
Prop. 2.20 (upper half, \(C<\infty\)) & R/K & Prop. 2.20\_bp, \S{}6.8 & P-sk given C & V16 (structure) \\
Lemma 2.21 (M0 bridge) & V & RN Lemma 2.21, with BF2 (singleton fibre at time 0), Prop. 2.13\_bp(2) along the Lemma 9.1 subsequence (replacing the tree joining estimate, \ensuremath{\ell}10236--10239) and Prop. 2.20\_bp via (16.7) for the forward laws (V22 C6); \(Q_\gamma-\gamma=\chi=2/\sqrt3>0\) is used twice, in the exhaustion \(r_{2^m}\to\infty\) and in Lemma 8.1 & P-sk given C & V22 (line by line) \\
Thm 2.22 (rigidity for the model) & V given the rows above & Thm 2.22\_bp, \S{}6.9 & P-sk given C (P-sk inputs: Prop. 2.17\_bp, Lemma 2.18\_bp, Prop. 2.20\_bp, Lemma 15.4\_bp; V22 C7, Fable 7) & V22 (line by line) \\
\end{longtable}

V16 states that it checked the P-sk "verbatim" transfers of S15 (Lemma 19.2\_bp, Prop. 19.5\_bp, Lemma 2.18\_bp, Prop. 2.20\_bp) "for structure but not against every source sentence" (V16 \S{}6). Up to version 2.2 the rows Def. 2.8, Thm 2.9, Lemmas 2.10, 2.12, Def.--Lemma 2.15, Prop. 2.16 and Lemma 2.21 were marked "BP only": no fragment had re-read them for the bipolar model, and T26 and S15 use them as C (\S{}10.3). V17 re-read them for parameter dependence only, not line by line (V17 F2, F3), and found that they transfer once Lemma 15.4\_bp, Prop. 13.4(2)\_bp (\S{}6.10) and Lemma 2.11\_bp (row Lemma 2.10) are supplied. \textbf{Version 2.3:} V22 re-read these rows, and Prop. 2.4 and Thm 2.22, line by line for the bipolar model. It asked of each sentence whether it uses \(\gamma=\sqrt2\) or \(\kappa'=8\) numerically, independent coordinates, the Mullin \(\pm1\) rule, unit step costs, the tree chart, the index shift, \(v\), \(k\) or \(A_0\), the singleton order, tree fibre facts, the absence of \((0,0)\)-steps or of face links. No row fails; there is one minor fix, the lift (Lemma 13.G(g)\_bp, \S{}2.3), and the inputs above are filled in (V22 C5--C7). V22 is an instance of the same AI system as the earlier referees, so this re-reading is not independent of them.

\hypertarget{bn-discrete-lemmas-paths-and-chart-graphs-t26-12}{%
\subsubsection{6.2 Discrete lemmas, paths and chart graphs (T26 \S{}\S{}1--2)}\label{bn-discrete-lemmas-paths-and-chart-graphs-t26-12}}

Notation (T26, Conventions). \emph{Skip pattern:} forward in time, \(X\) moves by \(+1\) or \(-i\), \(Y\) by \(-1\) or \(+j\); \(X\) is forward-skipping and \(Y\) backward-skipping. A \textbf{slot} is \((t,\varepsilon)\), \(\varepsilon\in\{-,+\}\), with \(\iota(t,-)=\mathrm{tail}(e_t)\), \(\iota(t,+)=\mathrm{head}(e_t)\); \(\varepsilon(X):=-\), \(\varepsilon(Y):=+\). A \emph{discrete \(a\)-chord} is a pair \(s\le t\) with \(Z^a_s=Z^a_t=\min_{[s,t]}Z^a\) (level \(Z^a_s\)); a \emph{continuum \(a\)-chord} is \(s\le t\) with \(B^a(s)=B^a(t)=\min_{[s,t]}B^a\), \emph{strict} if \(B^a>B^a(s)\) on \((s,t)\). \emph{Generator pairs:} (i) \(((s,-),(t,-))\) for an X-chord, (ii) \(((s,+),(t,+))\) for a Y-chord, (iii) \(((r,+),(r+1,-))\) for a glue step. \emph{Link pairs:} \(\varepsilon_t\) joins \((t,-),(t,+)\); \(\psi_r\) joins \((r-1,-),(r,-)\). \emph{Stages:} scales \(j_l\to\infty\), cost units \(B_l\to\infty\) with (14.5), \(N_l:=2^{j_l}\); index \(k\) has clock time \(\tau_l(k):=\theta_k/N_l\); \(\hat Z_l(t)=N_l^{-1/2}Z(J_l(N_lt))\); \textbf{all time labels are clock times}. \(B=(B^X,B^Y)\) is the limit contour (Theorem 2.5\_bp); \(\eta\) the space-filling SLE\(_{12}\) with contour \(B\). Every continuum statement used is symmetric under exchanging the coordinates and invariant under multiplying both by one positive constant, so the identification \((L,R)=(Y,X)\) up to positive multiples does not matter.

\textbf{Lemma D.1 (vertex classes are chains) {[}P given C: Prop. 13.E (itself P given GHS L. 3.11, 3.13, 3.14); T26 \S{}1; ref. V15{]}.} In the UIBOM every vertex \(v\) has a unique glue step \(r_v\), \(\mathrm{In}(v)=\{t\le r_v:Y_t=Y_{r_v}=\min_{[t,r_v]}Y\}\) (max \(r_v\)), \(\mathrm{Out}(v)=\{t\ge r_v+1:X_t=X_{r_v+1}=\min_{[r_v+1,t]}X\}\) (min \(r_v+1\)). Then: (1) any two in-times form a Y-chord and any two out-times an X-chord; (2) two slots of \(v\) are joined by at most three generator pairs: one Y-chord; one X-chord; or, for \((s,+),(t,-)\), the Y-chord \((s,r_v)\), the glue pair \((r_v,r_v+1)\), the X-chord \((r_v+1,t)\) (each absent if degenerate); (3) every slot time used in (2) lies in \([\min\mathrm{In}(v),\max\mathrm{Out}(v)]\). For a finite complete X-admissible walk the same holds for every non-pole vertex (one chord at the poles). Script: T5.

\textbf{Lemma D.2 (skip pattern and one-sided skip-free hits) {[}P; T26 \S{}1; ref. V15{]}.} Let \(Z\) be any path with steps in \(\mathrm{supp}\,\nu\), \(m\) an index.

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \tightlist
  \item
    \emph{Exact directions.} If \(h\le X_m\) and \(k:=\max\{k\le m:X_k\le h\}\) exists, then \(X_k=h\). If \(h\le Y_m\) and \(k:=\min\{k\ge m:Y_k\le h\}\) exists, then \(Y_k=h\).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    \emph{Skipping directions overshoot by less than one jump.} If \(k:=\min\{k\ge m:X_k\le h\}\) exists and \(k>m\), then \(0\le h-X_k\le i_k-1\). If \(k:=\max\{k\le m:Y_k\le h\}\) exists and \(k<m\), then \(0\le h-Y_k\le j_{k+1}-1\).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    \emph{One-sided construction of a chord.} Let \(h<Z^a_m\) be an integer. For \(a=X\): \(v:=\min\{k\ge m:X_k\le h\}\), \(h':=X_v\), \(u:=\max\{k\le m:X_k\le h'\}\). For \(a=Y\): \(u:=\max\{k\le m:Y_k\le h\}\), \(h':=Y_u\), \(v:=\min\{k\ge m:Y_k\le h'\}\). If these exist, \((u,v)\) is a discrete \(a\)-chord at level \(h'\) with \(u<m<v\), \(Z^a>h'\) on \((u,m]\), \(Z^a>h\) on \([m,v)\) (\(a=X\)) or on \((u,m]\) (\(a=Y\)), and \(0\le h-h'\le(\text{local jump})-1\), the local jump being \(i_v\) (\(a=X\)) or \(j_{u+1}\) (\(a=Y\)). So \(\mathrm{tail}(e_u)=\mathrm{tail}(e_v)\) (\(a=X\)) or \(\mathrm{head}(e_u)=\mathrm{head}(e_v)\) (\(a=Y\)).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{3}
  \tightlist
  \item
    \emph{Record arcs of a block} \([p,q]\): \(O^a=\{u:Z^a_u=\min_{[u,q]}Z^a\}\) (outgoing), \(I^a=\{v:Z^a_v=\min_{[p,v]}Z^a\}\) (incoming), \(m^a=\min_{[p,q]}Z^a\). The level set of \(O^X\) is exactly \([m^X,X_q]\cap\mathbb Z\) and that of \(I^Y\) is exactly \([m^Y,Y_p]\cap\mathbb Z\) (contiguous arcs); consecutive levels of \(I^X\) differ by at most \(\max_{p<k\le q}i_k\), and those of \(O^Y\) by at most \(\max_{p<k\le q}j_k\) (skipping arcs).
  \end{enumerate}
\end{itemize}

\emph{Proof:} elementary from the step set (T26 \S{}1). Scripts: T1, T2, J3 (level error \(\le11\), at most \(0.025\sqrt N\), on \(2\cdot10^5\) steps).

\textbf{Lemma D.3 (the scalar test (15.5)\_bp) {[}P; T26 \S{}1; ref. V15{]}.} Let \(b=[p,q]\), \(d=[p',q']\) be blocks with \(q<p'\), \(a\in\{X,Y\}\), \(g:=\min_{q<k<p'}Z^a_k\) (\(+\infty\) if \(p'=q+1\)). For \(u\in b\), \(v\in d\):
\[(u,v)\text{ is an }a\text{-chord}\iff u\in O^a_b,\ v\in I^a_d,\ Z^a_u=Z^a_v=:H,\ H\le g.\tag{15.5}_{\rm bp}\]
Then \(\iota(u,\varepsilon(a))=\iota(v,\varepsilon(a))\) by (B1)/(B2). The splitting of \(g\) over selected blocks and omitted gaps is exact; no "full-step convention" (\ensuremath{\ell}9203) is needed. The set of levels of cross-block \(a\)-chords is \(\mathrm{lev}(I^X_d)\cap[\max(m_b,m_d),\min(g,X_q)]\) for \(X\) and \(\mathrm{lev}(O^Y_b)\cap[\max(m_b,m_d),\min(g,Y_{p'})]\) for \(Y\). Scripts: T2, T3. (V15 C12: with the exact gap test, the equality "\#permitted = \#cross-block chords" checked by T3 is D.3 itself; T3\textquotesingle s informative content is the classification of losses, which occur only through glue steps in omitted gaps.)

\textbf{Lemma D.4 (west side of a face) {[}P; T26 \S{}1; ref. V15{]}.} Let \(r\) be a face step of type \((i,j)\), \(i\ge1\). For \(h\in[X_r,X_{r-1}-1]\) put \(u_h:=\max\{u\le r-1:X_u=h\}\). Then (1) \(X>h\) on \((u_h,r-1]\) and step \(u_h+1\) is an edge step; (2) the west side of \(F_r\) consists of \(e_{u_h}\), \(h=X_r,\dots,X_{r-1}-1\), bottom to top, followed by \(e_{r-1}\); (3) the chain \((r,-)\approx(u_{X_r},-)\,\text{\hxemdash{}e\hxemdash{}}\,(u_{X_r},+)\approx(u_{X_r}+1,-)\approx\cdots\approx(r-1,-)\) (X-chords or glue pairs, and edges \(e_{u_h}\)) is a map path of \(i\) edges from \(\mathrm{tail}(e_r)\) to \(\mathrm{tail}(e_{r-1})\). So \(\psi_r\) can be replaced by a path of \(M\) of the same cost \(i_r\); if \(i=0\), \(\psi_r\) is a loop of cost 0. Script: T4.

\textbf{Lemma D.5 (maximal step cost and maximal jump) {[}P; T26 \S{}1; ref. V15{]}.} Let \(N\) be Poisson(\(\lambda\)), independent of i.i.d. \(\nu\)-steps. Then \(P(\max_{r\le N}c_r\ge m)\le\lambda2^{-m-1}\) (\(m\ge2\)) and \(P(\max_{r\le N}\max(i_r,j_r)\ge m)\le\lambda2^{-m}\) (\(m\ge1\)). At stage \(l\), with \(\lambda=2TN_l\) and \(m=\lceil3\log_2N_l\rceil\): \(P(\max_{\tau_l(r)\in[-T,T]}\max(c_r,i_r,j_r)\ge3\log_2N_l+1)\le2TN_l^{-2}\). (Exact tails, Wald, Markov.) For one fixed bilateral walk this gives Lemma 13.K.

\textbf{Definition A (the full graph, discrete paths, traces) {[}definition; replaces R4 Def. 3.2 and \ensuremath{\ell}8904--8926; T26 \S{}2; V15 C9{]}.} At stage \(l\), the full graph \(\mathfrak G_l\) has the vertices of the UIBOM \(M_l\), represented by slots; its links are the edges \(\varepsilon_t\) (cost \(1/B_l\)) and face links \(\psi_r\) (cost \(i_r/B_l\)); a representative change is a pair of slots with the same \(\iota\)-image (cost 0). A discrete path is a slot sequence whose consecutive pairs are links or representative changes; its cost is the sum of link costs; its trace is \(T(\mathfrak p):=\{\tau(\sigma_k)\}\); its projected range is \(\pi(\mathfrak p):=\eta(T(\mathfrak p))\) (the \textbf{limit} curve; never at finite stage, V5 F3(ii)). Marks and the raw array \(H_{l,J,m}\) (closure of marked data of paths with \(T(\mathfrak p)\subset J\); coordinate (E4)) are as in R4. \textbf{The trace contains all link witnesses} (edges: \(t\); face links: \(r-1,r\); changes: the two slot times). A change between an in-slot and an out-slot also has hidden witnesses (the glue pair and the chord partners of Lemma D.1), which project within \(\delta^{\rm cl}_l\to0\) of the trace (Lemma K.3).
\emph{Remarks.} (1) {[}P; \textbf{new} wording: "first path" (V14 C1){]} The least cost of a full-graph path between \(\sigma,\sigma'\) is \(d_M(\iota\sigma,\iota\sigma')/B_l\), since a face link costs \(i_r\ge d_M\) of its endpoints (Lemma 13.G(c), first path). (2) The generator-only reading of representative changes inserts at most two slots per change, at cost 0 (Lemma D.1); every statement holds for both readings. (3) Paths may use face links; by Remark 6.1, replacing each face link by its west-side path changes neither costs nor projected limits, so the two records have the same projected limits (P-sk). The time-labelled raw arrays differ by the times \(u_h,u_h+1\), whose images converge to \(\eta(\tau(r))\) (Lemma K.4) (V15 C9). (4) With tail-only representatives, a Y-identification costs \(2/B_l\) (\(e_u\), common head, \(e_v\)); everything holds with that convention too.

\textbf{Definition B (templates and chart graphs) {[}definition; bipolar form of R4 \S{}3.3 and \ensuremath{\ell}9070--9109; T26 \S{}2{]}.} Templates are as in R4 \S{}3.3 with coordinates \(a\in\{X,Y\}\): a level \(q\), a rational window, runs (rank intervals of \(\Pi_q\)-points), forests on the runs for each \(a\), and bands \(\beta=(b,d,a,\alpha,\bar\beta,W)\), \(\alpha<\bar\beta\) in \(\mathbb Q\cdot2^{\mathbb Z/2}\), \(W=\emptyset\) or \(\{w\}\); label-free and rank forms and the shift \(c\mapsto c^{[i]}\) are verbatim. At stage \(l\) the run \(b_l\) has block \(I_{b,l}=\{k:\tau_l(k)\in[a^l_b,e^l_b]\}\), start height \(s^{a,l}_b:=\hat Z^a_l(a^l_b)\), block minimum \(m^{a,l}_b\), and arcs \(O^{a,l}_b\), \(I^{a,l}_d\) (Lemma D.2(d)). The chart graph \(G_{c,l}\) has slot set \(\sqcup_bI_{b,l}\times\{-,+\}\); its internal part is \(G^+_{I_{b,l}}\) for each run; a band \textbf{permits} \((u,v)\in I_{b,l}\times I_{d,l}\) if \(u\in O^{a,l}_b\), \(v\in I^{a,l}_d\), \(\hat Z^a_l(u)=\hat Z^a_l(v)=:H\), \(\alpha\le H-s^{a,l}_b\le\bar\beta\), and \(H\le m^{a,l}_w\) for \(w\in W\) (exact discrete minimum, \ensuremath{\ell}9108--9109). A permitted pair identifies \((u,\varepsilon(a))\) with \((v,\varepsilon(a))\) --- \textbf{tails for X-bands, heads for Y-bands, at cost zero}. There is no strip rule and no cross-block edge. \(\approx_{c,l}\) is generated by the internal generators and band identifications; chart paths and the chart output \(Y_{c,l}\) (coordinate (E5)) are as in R4; the general package of \ensuremath{\ell}9111--9146 is verbatim (no rule in it is coordinate-specific).

\textbf{Definition C (approach, capture) {[}definition; R4 Def. 3.2{]}.} (a) \((\mathfrak p_l)\) approaches \(K\) if for every \(r>0\), \(\pi(\mathfrak p_l)\subset K^r\) for all large \(l\). (b) \(c\) captures \(\mathfrak p\) at stage \(l\) if every slot of \(\mathfrak p\) is a chart slot, every link is an internal link of \(G_{c,l}\), and every representative change \(\sigma\to\sigma'\) has \(\sigma\approx_{c,l}\sigma'\).

\textbf{Lemma K.1 (pathwise consequences) {[}(a)--(d) P given Theorem 2.5\_bp; (e) P given the convergence of the generating sequence of Theorem 2.6\_bp (Def. 2.1\_bp) (v2.6, O-68); T26 \S{}3; ref. V15{]}.} A.s., for every rational \(T\): (a) \(\sup_{|t|\le T}|\hat Z_l(t)-B(t)|\to0\); (b) the scaled maximal jump \(J_l(T)\to0\); (c) the maximal clock gap \(g_l(T)\to0\); (d) the cut points converge rank-preservingly; (e) \(H_{l,J,m}\to H_{J,m}\) (Hausdorff), \(Y_{c,l}\to Y_c\), and the stored \(X_I,X^{\rm cl}_I,\Delta_I,\Delta^{\rm cl}_I\) converge ((E6); v2.10, O-131).

\textbf{Lemma K.2 (bounded chord partners) {[}P given Theorem 2.5\_bp; T26 \S{}3{]}.} A.s., for every \(T\) there are \(T''<\infty\) and \(l_0\) such that, for \(l\ge l_0\), every discrete chord with one time in \([-T,T]\) has both times in \((-T'',T'')\), and every vertex with a slot time in \([-T,T]\) has all its slot times in \((-T'',T'')\).

\textbf{Lemma K.3 (vanishing link and class diameters) {[}P given Theorem 2.5\_bp and C: BF1 at \(\kappa'=12\) (\S{}3.3); T26 \S{}3{]}.} Let \(\delta_l(T)\) be the largest \(|\eta(\tau(\sigma))-\eta(\tau(\sigma'))|\) over generator and link pairs of stage \(l\) with a time in \([-T,T]\), and \(\delta^{\rm cl}_l(T)\) the largest diameter of \(\eta(\text{slot times of }v)\) over vertices with a slot time in \([-T,T]\). A.s., for every \(T\): \(\delta_l(T)\to0\) and \(\delta^{\rm cl}_l(T)\le3\delta_l(T'')\to0\). (Limits of edges, glue pairs and face links are single times; limits of \(a\)-chords are continuum \(a\)-chords, which lie in one fibre by BF1 --- only its "\ensuremath{\Leftarrow}" half, chords \ensuremath{\Rightarrow} same image, V15 \S{}3.10.)

\textbf{Lemma K.4 (the west-side path is spatially short) {[}P given Theorem 2.5\_bp and C: BF1; T26 \S{}3; V15 C6{]}.} A.s., for every \(T\), \(\delta^W_l(T):=\max\{|\eta(\tau(u_h))-\eta(\tau(r))|:r\text{ a face step with }\tau_l(r)\in[-T,T],\ h\in[X_r,X_{r-1}-1]\}\to0\). \emph{Proof:} the level error is \(\le N_l^{-1/2}i_r\le J_l(T)\to0\); the times are bounded, since \(\tau(u_h)>-T'\) as in K.2 (V15 C6: "\(\tau(u_h)\ge T'\)" corrected); \(X\ge X_r\) on \([u_h,r]\) exactly (Lemma D.4(1); V15 C6 drops "up to \(J_l\)"); limits are continuum X-chords, hence one fibre; compactness as in K.3. \ensuremath{\blacksquare}

\hypertarget{bn-continuum-seams-at-kappa12-t26-4}{%
\subsubsection{\texorpdfstring{6.3 Continuum seams at \(\kappa'=12\) (T26 \S{}4)}{6.3 Continuum seams at \textbackslash kappa\textquotesingle=12 (T26 \S{}4)}}\label{bn-continuum-seams-at-kappa12-t26-4}}

\emph{Labels (version 2, V17-3).} T26 numbers the statements of this subsection after R4 (Lemmas 3.3\_bp, 3.5\_bp--3.7\_bp, Def. 3.4\_bp). Here they are called Lemmas T3.3\_bp, T3.5\_bp--T3.7\_bp and Def. T3.4\_bp, so that they do not clash with Prop. 3.3\_bp and RN Lemmas 3.6, 3.7 of Section 17\_bp (\S{}7.1). In T26 they keep their old labels.

The fibre facts BF1--BF5 are those of \S{}3.3--3.4. For a run \(b=[a_b,e_b]\) and coordinate \(a\): \(m^a_b:=\min_bB^a\), \(s^a_b:=B^a(a_b)\); \(t^{\rm out}_b(H)\) is any \(t\in b\) with \(B^a(t)=H=\min_{[t,e_b]}B^a\) (\(H\in[m^a_b,B^a(e_b)]\)), and \(t^{\rm in}_d(H)\) any \(t\in d\) with \(B^a(t)=H=\min_{[a_d,t]}B^a\). Any choice gives the same \(\eta(\cdot)\) (BF1), and \(H\mapsto\eta(t^{\rm out}_b(H))\) is continuous.

\textbf{Lemma T3.3\_bp (seam coincidence) {[}P given C: BF1, BF1\ensuremath{{}^{\prime}}, BF2, BF3; T26 \S{}4; ref. V15{]}.} A.s., for all runs \(b\ne d\), \(a\in\{X,Y\}\), \(H\in[m^a_b,B^a(e_b)]\) and \(H'\in[m^a_d,B^a(a_d)]\):
\[\eta(t^{\rm out}_b(H))=\eta(t^{\rm in}_d(H'))\iff H=H'\in\Sigma^a(b\to d),\]
with \(\Sigma^a(b\to d):=[\max(m^a_b,m^a_d),\min_{[e_b,a_d]}B^a]\) if \(e_b<a_d\) and \(\emptyset\) if \(e_d<a_b\); if nonempty it has nonempty interior.
\emph{Proof outline.} "\ensuremath{\Leftarrow}": a continuum \(a\)-chord, so one fibre (BF1). "\ensuremath{\Rightarrow}": by BF1 the class of \(t\) uses one coordinate and \(t,t'\) form a direct chord; if it were the other coordinate \(a'\), then \(t\) would lie in an \(a'\)-record set from a rational \(u\) between \(t,t'\) and in the backward \(a\)-record set from the cut \(e_b\), with \(t\notin\{u,e_b\}\) (BF2), contradicting \textbf{BF1\ensuremath{{}^{\prime}}}; so it is a direct \(a\)-chord, \(H=H'\), and the case \(e_d<a_b\) contradicts BF3. Nonempty interior: verbatim R4 Lemma 3.3. \ensuremath{\blacksquare}

\textbf{Where BF1\ensuremath{{}^{\prime}} enters (V15 C1, \S{}3.10; CF14).} BF1\ensuremath{{}^{\prime}} --- the only new author-written continuum input, now refereed by V14 --- enters Theorem 2.6\_bp and its dependants through exactly two routes: (1) the "\ensuremath{\Rightarrow}" half of Lemma T3.3\_bp, which lets \(\Sigma\) be read off the spatial coincidence of embedded arcs, used in Lemma T3.7\_bp(ii) (locality of \(A^{\rm lf}\), hence (iii)); (2) the single-coordinate clause of BF1 (proved via BF1\ensuremath{{}^{\prime}}), used in Lemma 2.11\_bp(b) for general pairs \(\eta(a)=\eta(b)\) (hence Prop. 2.13\_bp(2),(3)). It does \textbf{not} enter capture (Step 3), which uses only the "\ensuremath{\Leftarrow}" half of BF1, nor realization (Step 2), which uses no fibre fact; (A2), (A3) and Lemma T3.6\_bp are scalar or use only "\ensuremath{\Leftarrow}", BF2 and BF3. The other \(\kappa'\)-dependent inputs are the size-\(\le3\) clause of BF1 (DMS (8.9) with \(n=1\)), used in Lemma 2.11\_bp(b) and Step 4, and BF5 (Theorem D), used in (iv). T26\textquotesingle s sentence "the only place in Theorem 2.6\_bp where the correlation \(\rho=-1/2\) could have mattered" and its \S{}13.2 list are corrected accordingly.

\textbf{Definition T3.4\_bp (admissible chart; the event \(A_{c,K,r,\delta}\)) {[}definition; T26 \S{}4{]}.} Verbatim R4 Def. 3.4 with \(B^a\), \(a\in\{X,Y\}\): (A0) geometry; (A1) runs are the maximal unions of consecutive level-\(q\) cells meeting \(K^{2r}\); (A2) admissible bands: \(s_b+\bar\beta+\delta\in\Sigma^a(b\to d)\) if \(W=\emptyset\), \(m^a_w+\delta\in\Sigma^a(b\to w)\cap\Sigma^a(w\to d)\) if \(W=\{w\}\); (A3) cover with slack: \(\Lambda^a(b\to d;K^r):=\{H\in\Sigma^a(b\to d):\eta(t^{\rm out}_b(H))\in K^r\}\) is contained in the union of the open intervals \((s^a_b+\alpha+\delta,s^a_b+\bar\beta-\delta)\) of the bands \((b,d,a,\dots)\); (A4) lexicographically first spanning forests; the label-free event \(A^{\rm lf}\) and the rank form.

\textbf{Lemma T3.5\_bp (validity) {[}P; verbatim R4 Lemma 3.5 with Lemma T3.3\_bp{]}.} On \(A_{c,K,r,\delta}\): if \(W=\emptyset\), \(s^a_b+\bar\beta\le\min_{[e_b,a_d]}B^a-\delta\); if \(W=\{w\}\), \(e_b<a_w\le e_w<a_d\), the gap minimum equals \(m^a_w\) and is attained inside \(w\), and the two outer gap pieces have minima \(\ge m^a_w+\delta\).

\textbf{Lemma T3.6\_bp (existence) {[}P given C: BF1--BF4; verbatim R4 Lemma 3.6{]}.} A.s., for every \(K\in\mathcal K(U)\) there are \(r_K>0\) and \(q_K(r)\) such that for all rational \(r<r_K\) and \(q\ge q_K(r)\) some template \(c\) and rational \(\delta>0\) satisfy \(A_{c,K,r,\delta}\). (Inputs: uniform continuity and BF4; compactness of \(\Lambda^a\); \(W=\emptyset\) bands for \(H<\sigma_+\); the unique gap minimizer for \(H=\sigma_+\) (BF3), interior to a selected run since it is not a cut time (BF2); a finite subcover. None uses the walk.)

\textbf{Lemma T3.7\_bp (measurability and locality) {[}(i) P; (ii) P-sk given C (through Lemma 15.4\_bp, P-sk; v2.6, O-65; reason corrected in v2.8, O-105); T26 \S{}4{]}.} (i) \(A_{c,K,r,\delta}\) and \(A^{\rm lf}_{c,K,r,\delta}\) are Borel events of \((B,C,\Pi)\) (verbatim R4 Lemma 3.7(i), with V7-16). (ii) Up to null sets, \(A^{\rm lf}\) is measurable with respect to \(h|_U\), the imaginary field on a buffer and the Poisson marks in \(U\). Inputs at \(\kappa'=12\): cells, orientation and boundary arcs are local ({[}24{]} = GMS v3 L. 2.4, \(\kappa'>4\)) {[}C{]}; {[}8{]} = CHG v1 L. 3.7, cited here up to version 2.8, is no longer needed (CS \S{}1.2; \S{}3.6 row 17; v2.9, O-124); relative heights from the boundary-length identity (15.2), {[}18, (4.3){]} {[}C{]}; \textbf{frontier lengths}: the frontier arcs are arcs of SLE\(_{4/3}\)-type flow lines of Minkowski dimension \(7/6\), and their quantum length is a deterministic multiple of the \((\gamma/2)\)-chaos of the Minkowski content, \((\gamma/2)^2=1/3<2\cdot7/6\) ({[}3{]} = Benoist v1 Def. 2.11, Prop. 3.3, \(\kappa=4/3<4\)) {[}C{]} --- this replaces the source\textquotesingle s SLE\(_2\) / \(5/4\)-dimension sentence (\ensuremath{\ell}9057--9058); the two transfers (chordal zipper to whole-plane flow lines; labelled frontier arcs), P-sk up to version 2.2, are P given C since version 2.3 (CS Theorems 2.0 and 1.0, at \(\kappa'=8\) and \(12\); \S{}3.6 rows 17 and 18; v2.8, O-105; rows corrected in v2.9, O-125). The locality of \(\pi_\eta\circ\iota_c\) is inherited from the source\textquotesingle s argument for Prop. 15.5 (\ensuremath{\ell}9617--9626) {[}C; given Lemma 15.4\_bp, \S{}6.10{]}. \textbf{Selection rule {[}P for existence and measurability; its locality is that of (ii), P-sk given C (v2.7, O-79){]}:} \((r^*,q^*,\delta^*,c^*)(K)\) is the first quadruple in a fixed enumeration with \(A^{\rm lf}\); it exists by Lemma T3.6\_bp and is measurable and local by Lemma T3.7\_bp.

\hypertarget{bn-theorem-2.6_bp-lemma-15.2-in-kmsw-band-language}{%
\subsubsection{6.4 Theorem 2.6\_bp (Lemma 15.2 in KMSW band language)}\label{bn-theorem-2.6_bp-lemma-15.2-in-kmsw-band-language}}

\textbf{Theorem 2.6\_bp {[}P given C: BF1--BF5 at \(\kappa'=12\) (\S{}3), Props 13.C, 13.E, Lemma 13.G (\S{}2), Theorem 2.5\_bp and Def. 2.1\_bp (\S{}5); locality in (iii) P-sk given C (Lemma T3.7\_bp(ii); v2.6, O-65); T26 \S{}\S{}5--6; ref. V15 ((i),(ii),(ii\ensuremath{{}^{\prime}}),(iv): 0.95; (iii): 0.92); V15 C2, C3{]}.} Let \(\mu^{B_l}_{j_l}\to\mu\) be a discrete generating sequence of bipolar data, in dyadic or integer units, on the space of Theorem 2.5\_bp. Fix a bounded open \(U\) and a countable basis \(\mathcal K(U)\) of compact subsets of \(U\). Almost surely, the following hold simultaneously for all \(K\in\mathcal K(U)\), rational \(r>0\), levels \(q\in\mathbb Z\), and every template \(c\) of level \(q\) and rational \(\delta>0\) with \(A_{c,K,r,\delta}\) (in particular for \((c^{*\rm rk},\delta^*)\) at \((r^*,q^*)\)).

\textbf{(i) Capture.} There is \(l_0\) such that for every \(l\ge l_0\), every stage-\(l\) discrete path \(\mathfrak p\) with \(\pi(\mathfrak p)\subset K^r\) is captured by \(c\). In particular: every face link and edge of \(\mathfrak p\) is internal to one block; for every representative change of \(\mathfrak p\) between an in-slot and an out-slot of a vertex \(v\), the glue pair \((r_v,r_v+1)\) lies in one block, at clock distance \(\ge\varepsilon/2\) from its ends (\(\varepsilon\) as in Step 0); every cross-block chord needed is permitted by a band of \(c\), at its exact discrete level. Every sequence approaching \(K\) is eventually captured, uniformly in the number of seam crossings.

\textbf{(ii) Realization.} There is \(l_1\) such that for every \(l\ge l_1\): every pair permitted by a band of \(c\) is a discrete chord of its coordinate, so its identification is a true (B1)- or (B2)-identification; \(\approx_{c,l}\subset\approx\) (vertex identity in \(M_l\)); every chart path is a full-graph path with the same slots, trace, marks and cost.

\textbf{(ii\ensuremath{{}^{\prime}}) Density of band links.} Let \(a\in\{X,Y\}\), \(b,d\) runs, \(H\in\Lambda^a(b\to d;K^r)\), \(t:=t^{\rm out}_b(H)\), \(t':=t^{\rm in}_d(H)\). \textbf{For every choice of \(t\in t^{\rm out}_b(H)\) and \(t'\in t^{\rm in}_d(H)\), there are \(l_2\) and, for \(l\ge l_2\), pairs \((u_l,v_l)\)} permitted by a band of \(c\), with \(\tau(u_l)\to t\), \(\tau(v_l)\to t'\) and levels \(H_l\to H\) (V15 C2). The construction is that of Lemma D.2(c); the lattice level differs from its target by less than one local jump (\(i_{v_l}\) for \(X\), \(j_{u_l+1}\) for \(Y\)), which is \(\le3\log_2N_l+1\) outside an event of probability \(\le2TN_l^{-2}\) (Lemma D.5) and \(o(N_l^{1/2})\) a.s. (K.1(b)).

\textbf{(iii) Reconstruction.} Let \(H\) be the limit raw array on \([-T,T]\), with all mark numbers, and \(H[L]\) its elements with projected range in \(L\). For every \(\rho<r\), \(H[K^\rho]\subset\iota_c(Y_c)\subset H\), hence \(H[K]=\iota_c(Y_c)[K]\). \(\Psi_U(Y,\Pi,C):=(\pi_\eta(\iota_{c^{*\rm rk}(K)}(Y_{c^{*\rm rk}(K)})[K]))_{K\in\mathcal K(U)}\) is Borel, local (given Lemma T3.7\_bp(ii) and the cited locality of \(\pi_\eta\circ\iota_c\)), and determines \(H_U:=\bigcup_K\pi_\eta(H[K])\), which is relatively closed in \(\mathcal C_U\).

\textbf{(iv) Interior clause.} The same holds inside a fixed interval cell \(\eta([a,b])\) (\(a<b\) with singleton fibres), with the full graph replaced by \(G^+_{[a,b]}\), \textbf{for \(r\) with \(K^{3r}\subset\mathrm{int}\,\eta([a,b])\)} (so \(K\subset\eta((a,b))^\circ\) at positive distance from \(\eta(\{a,b\})\)) (V15 C3).

No moment bound is used in (i)--(iv). The statement holds in integer units verbatim.

\emph{Proof outline} (T26 \S{}6; every {[}P{]} step checked by V15). Fix an outcome in the intersection of K.1--K.3, BF1--BF5, Prop. 13.E at every stage, and Lemma T3.3\_bp.

\begin{itemize}
\tightlist
\item
  \textbf{Step 0 (localisation with a margin) {[}P{]}.} \(\eta^{-1}(K^{3r})\subset(-T,T)\); run endpoints are cut times bounding unselected cells, so at distance \(>2r\) from \(K\); choose \(\varepsilon\) with \(\omega_\eta(\varepsilon;[-T-1,T+1])<r/2\); then times projecting into \(K^{3r/2}\) lie in a run at distance \(>\varepsilon\) from its ends; for \(l\ge l_A\), stage-\(l\) run endpoints are within \(\varepsilon/4\), such indices lie in their block at clock distance \(>\varepsilon/2\) from both ends, and \(g_l(T+1)<\varepsilon/4\).
\item
  \textbf{Step 1 (internal links) {[}P given Lemma 13.G(a),(b){]}.} \(G^+_{I_{b,l}}\) is a function of the block\textquotesingle s increments, and its identifications are the restriction of vertex identity.
\item
  \textbf{Step 2 (proof of (ii)) {[}P{]}.} Start heights, block minima and discrete gap minima converge (K.1(a),(d), BF3). With Lemma T3.5\_bp, a permitted pair has level below the discrete gap minimum, hence is a chord by Lemma D.3; finitely many bands give one \(l_1\). The tree\textquotesingle s separate strip argument for its second coordinate is deleted.
\item
  \textbf{Step 3 (proof of (i)) {[}P given C: BF1 ("\ensuremath{\Leftarrow}"){]}.} Edges are internal; face links join consecutive indices (\(<\varepsilon/4\) apart). A representative change decomposes into \(\le3\) generator pairs (Lemma D.1), each chord having an endpoint among the path\textquotesingle s slot times (\ensuremath{\alpha}), and every time projecting within \(\delta^{\rm cl}_l(T)\) of the path (\ensuremath{\beta}, Lemma K.3). \emph{Glue in retained runs:} for \(l\ge l_B\), \(\eta(r_v)\in K^{3r/2}\), so \(r_v\) lies in a block at distance \(>\varepsilon/2\) from its ends; \textbf{since \(r_v+1\in\mathrm{Out}(v)\), (\ensuremath{\beta}) and Step 0 give the same clock distance \(>\varepsilon/2\) for \(r_v+1\) directly} (V15 C5; T26\textquotesingle s "\(<\varepsilon/4\) from \(r_v\)" gave only \(>\varepsilon/4\)). So the glue pair is internal. (T3 counts 453,888 lost (in, out) pairs over all block configurations of the \(L=8\) excursions, all due to glue steps in omitted gaps; V15 reproduced the count.) Cross-block chords are permitted for large \(l\): otherwise extract a fixed \((a,b,d)\) and limits \(t,t'\), \(H\); the chord property and K.1(a) give \(H\in\Sigma^a(b\to d)\) and \(\eta(t)=\eta(t')\) (BF1), (\ensuremath{\alpha}) gives \(\eta(t)\in K^r\), so \(H\in\Lambda^a(b\to d;K^r)\), and (A3) gives a band permitting \((u_l,v_l)\) for large \(l\) --- a contradiction. The argument is per link, so any number of seam crossings is covered.
\item
  \textbf{Step 4 (proof of (ii\ensuremath{{}^{\prime}})) {[}P given C: BF1--BF3 and Lemma 2.11\_bp(b){]}.} By Lemma T3.3\_bp, \(\eta(t)=\eta(t')\) with class in coordinate \(a\); \(t,t'\) are not cut times (BF2); Lemma 2.11\_bp(b) gives the chords, including the outer pair of a triple (levels \(H_l<H\)); they are permitted for large \(l\). (ii\ensuremath{{}^{\prime}}) is not used in (iii).
\item
  \textbf{Step 5 (proof of (iii)) {[}P given (i), (ii); locality P-sk given C (v2.6, O-65){]}.} Verbatim R4 Step 4: upper inclusion by (ii) and K.1(e); lower inclusion by (i) and compactness.
\item
  \textbf{Step 6 (proof of (iv)) {[}P given C: BF5 (Theorem D){]}.} Take \(r\) with \(K^{3r}\subset\mathrm{int}\,\eta([a,b])\); then \(\eta^{-1}(K^{3r})\subset(a,b)\) by BF5, every slot time and every decomposition time lies in \((a,b)\), and in \(G^+_{[a,b]}\) internal classes are joined by internal generators (Lemma 13.G(b)); Steps 0--5 apply with blocks in \([a,b]\). The poles of a finite excursion project to the root, which is excluded. \ensuremath{\blacksquare}
\end{itemize}

\textbf{Remark 6.1 (map-edge paths) {[}P given Lemma D.4 and K.4; the record statement is P-sk; T26 \S{}6; V15 C9{]}.} Replacing every face link \(\psi_r\) of a full-graph path by the map path of Lemma D.4 leaves the cost unchanged; the added slot times \(u_h,u_h+1\) project within \(\delta^W_l(T)+\delta_l(T)\to0\) of \(\eta(\tau(r))\). So the projected certificates of map-edge paths and of \(\mathfrak G_l\)-paths have the same Hausdorff limits. The time-labelled raw arrays differ by the times \(u_h,u_h+1\), whose images converge to \(\eta(\tau(r))\) (K.4) (V15 C9; T26\textquotesingle s "differ by chord partners that have the same image" is replaced). The full-graph record is the convenient one, because chart outputs then embed into it exactly ((ii)).

\hypertarget{bn-lemma-2.11_bp-time-labelled-chords-p-given-c-bf1-bf3-3.3-theorem-2.5_bp-t26-7-ref.-v15-0.95-the-p-upgrade-is-justified-v15-c4}{%
\subsubsection{6.5 Lemma 2.11\_bp (time-labelled chords) {[}P given C: BF1, BF3 (\S{}3.3); Theorem 2.5\_bp; T26 \S{}7; ref. V15 (0.95; "the {[}P{]} upgrade is justified"); V15 C4{]}}\label{bn-lemma-2.11_bp-time-labelled-chords-p-given-c-bf1-bf3-3.3-theorem-2.5_bp-t26-7-ref.-v15-0.95-the-p-upgrade-is-justified-v15-c4}}

On the space of Theorem 2.5\_bp, almost surely, for a single first-generation bipolar law:

\begin{itemize}
\tightlist
\item
  \textbf{(a) Limits of discrete identifications are identifications.} If \((u_l,v_l)\) are generator or link pairs of stage \(l\) with \(\tau(u_l)\to t\), \(\tau(v_l)\to t'\), then \(\eta(t)=\eta(t')\); for \(a\)-chords, \((t,t')\) is a continuum \(a\)-chord.
\item
  \textbf{(b) Converse chord approximation by one-sided skip-free hits, simultaneously for all \(a<b\) with \(\eta(a)=\eta(b)\)} (V15 C4: the proof is deterministic on one a.s. event; Prop. 2.13\_bp(2) needs the uniformity). By BF1 there is a unique coordinate \(a^*\) with \(B^{a^*}(a)=B^{a^*}(b)=:H=\min_{[a,b]}B^{a^*}\). Then there are \(l_0\) and discrete \(a^*\)-chords \((u_l,v_l)\), \(l\ge l_0\), built by Lemma D.2(c), with \(\tau(u_l)\to a\), \(\tau(v_l)\to b\), and levels \(H_l>H\) if \((a,b)\) is a strict chord (a class of size 2, or an adjacent pair of a triple), \(H_l<H\) if \((a,b)\) is the outer pair of a triple. At the construction the lattice level lies within one local jump of the target.
\item
  \textbf{(c) Zero-cost certificates.} For every rational window \(J\) containing \(a,b\) in its interior, \((a,b;\{a,b\};0)\in H_{J,1}\), also with repeated marks. With tail-only representatives the approximants cost \(\le2/B_l\to0\) and the limit is the same.
\item
  \textbf{(d)} Concatenation (Prop. 2.13\_bp(3)) preserves time endpoints.
\end{itemize}

\emph{Proof outline (T26 \S{}7).} (b), Case 1 (strict chord): pick \(\lambda\in(H,\mu_e)\) with \(\mu_e=\min_{[a+e,b-e]}B^{a^*}\), run Lemma D.2(c) from the index nearest \((a+b)/2\) at the lattice level nearest \(\lambda\); the skipping-side hit lands within \(e\) of \(b\) (for \(X\)) and the exact-side hit within \(e\) of \(a\); diagonalize in \(e\). Case 2 (outer pair \(t_1<t_3\) of a triple): \(\min_{[t_1-e,t_1]}B^{a^*}<H\) and \(\min_{[t_3,t_3+e]}B^{a^*}<H\) (else a fourth class element, excluded by BF1, or a second strict local minimum at height \(H\), excluded by BF3 --- the reason for \ensuremath{\ell}8997--8999); run Lemma D.2(c) from near \(t_2\) at a level in \((\nu_e,H)\). (c): the single representative change \((u_l,\varepsilon(a^*))\to(v_l,\varepsilon(a^*))\) has cost 0, and K.1(e). (d): \ensuremath{\ell}9020--9022 with Prop. 2.13\_bp(2). \ensuremath{\blacksquare}

In the tree, R-identifications were approximated by matched edges of cost \(1/B_n\) at a "nearest lattice level" (\ensuremath{\ell}8993--8995); here both coordinates give cost-0 identifications and the nearest lattice level is replaced by one-sided hits. RN Lemma 2.11 is P-sk; Lemma 2.11\_bp is P given BF1 and BF3.

\hypertarget{bn-proposition-2.13_bp-prop.-15.1-precise-form-p-sk-in-the-coupling-of-theorem-2.5_bp-as-in-rn-items-1-5-p-item-2-p-sk-given-c-lemma-14.2_bp-14.614.7-in-clock-time-p-sk-in-s13-tagged-c-per-v15-c10-cf27-t26-8-ref.-v15-0.88-v15-c7-c10-c11}{%
\subsubsection{6.6 Proposition 2.13\_bp (Prop. 15.1, precise form) {[}P-sk in the coupling of Theorem 2.5\_bp, as in RN; items (1), (5) P; item (2) P-sk given C: Lemma 14.2\_bp (14.6)--(14.7) in clock time (P-sk in S13; tagged C per V15 C10, CF27); T26 \S{}8; ref. V15 (0.88); V15 C7, C10, C11{]}}\label{bn-proposition-2.13_bp-prop.-15.1-precise-form-p-sk-in-the-coupling-of-theorem-2.5_bp-as-in-rn-items-1-5-p-item-2-p-sk-given-c-lemma-14.2_bp-14.614.7-in-clock-time-p-sk-in-s13-tagged-c-per-v15-c10-cf27-t26-8-ref.-v15-0.88-v15-c7-c10-c11}}

Let \(\mu\) be a first-generation bipolar law, coupled to its generating sequence by Theorem 2.5\_bp. Almost surely:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Hausdorff approximation and extraction.} Limit certificates are approximated by, and extracted from, discrete full-graph paths (K.1(e)). The trace contains all link witnesses: edges (\(t\)), face links (\(r-1,r\)), and representative changes, whose generator pairs are X- and Y-chord endpoint pairs and glue pairs \((r,r+1)\). Hidden witnesses project within \(\delta^{\rm cl}_l\to0\) of the trace (K.3). \textbf{{[}P given Theorem 2.5\_bp{]}}
\item
  \textbf{Local joining.} For every \(K\Subset U\) and \(\varepsilon>0\) there are a random \(\rho>0\) and a random \(n_0\) such that every pair of endpoints in \(K\) at distance \(<\rho\) --- discrete at stages \(l=l_k\ge n_0\) of the deterministic subsequence \((l_k)\) of Lemma 9.1, or limiting --- is joined in \(U\) at cost \(<\varepsilon\) ("certificates" for limiting endpoints). Along the full sequence \(\kappa_l(J)\to0\) only in probability, so the discrete clause is stated along \((l_k)\); a subsequence of a generating sequence is a generating sequence of the same law, with the restricted coupling, and every use of this item at discrete stages (A4(b), Lemma 2.18\_bp, RN Lemma 2.21 row) is along \((l_k)\) or at the limit (v2.10, O-129). \emph{Modulus:} \(\Omega'_l(r):=\max\{\Delta^{\rm cl}_I/B_l:I\subset[-T,T]\text{ dyadic of length }2^{1-r}\}\) satisfies \(\|\Omega'_l(r)\|_k\le C2^{-r(s'-1/k)}\) uniformly in \(l\), for \(\mu\in\mathfrak{FG}(K,s')\) (\S{}8.2; v2.10, O-134) ((14.6)\_bp with edit E1, in clock time via \S{}2.6); by Fatou and Borel--Cantelli \(\Omega'_\infty(r)\to0\) a.s. \emph{Proof {[}P-sk{]}:} if the claim fails, endpoints \(x_l,y_l\) with \(|\eta(x_l)-\eta(y_l)|\to0\) have times converging (BF4) to \(a,b\) with \(\eta(a)=\eta(b)\); if \(a\ne b\), Lemma 2.11\_bp(b) gives a zero-cost chord \((u_l,v_l)\to(a,b)\); join \(x_l\) to \(u_l\) and \(v_l\) to \(y_l\) inside \(G^+_I\), with \(I\) the union of at most two adjacent dyadic intervals of length \(2^{1-r}\): \textbf{joining across two adjacent dyadic intervals \(I_1,I_2\) costs \(\le\Delta_{I_1}+\kappa_l(J)+\Delta_{I_2}\)} (V15 C11; \(\kappa_l\) as in Lemma 9.1; the total below is \textbf{new}), which is \(\le2\Omega'_l(r)+\kappa_l(J)\); these are full-graph paths (Lemma 13.G(b),(c)) with ranges near \(\eta(a)\in K\); the total cost is \(\le4\Omega'_l(r)+2\kappa_l(J)\), small for large \(r\) and large \(l\) along the subsequence of Lemma 9.1 --- a contradiction. (In the tree the chord cost \(1/B_n\); here 0, or \(2/B_l\) with tail-only representatives.)
\item
  \textbf{Concatenation and reversal.} Concatenation at any pair of times with the same image, triple points included (Lemma 2.11\_bp(b)--(d) for all three pairs of a merge point); reversal is immediate. \textbf{{[}P-sk, as in RN{]}}
\item
  \textbf{Properties of \(F_U\).} Finite, continuous, symmetric, triangle inequality, \(F_U(x,x)=0\), measurable (\(\{F_U(x,y)<t\}\) is a hitting event of a \ensuremath{\sigma}-compact set, V10b F-6). Verbatim from \ensuremath{\ell}9023--9028. \textbf{{[}P-sk, as in RN{]}}
\item
  \textbf{Maximal projected link diameter.} \(\delta_l(J)\to0\) and \(\delta^{\rm cl}_l(J)\le3\delta_l(J'')\to0\) (Lemma K.3; V15 C7: the bound is \(3\delta_l\) at the enlarged window \(T''\) of K.2). This is \ensuremath{\ell}8983. \textbf{{[}P given Theorem 2.5\_bp and BF1{]}}
\end{enumerate}

The uniform-integrability hypothesis is not used (V10b F-2). "Compatible with further extractions" (\ensuremath{\ell}8975) holds for first-generation limits only. In Lemma 2.18\_bp the vanishing link diameter enters only through item (1) (S15 \S{}13).

\hypertarget{bn-proposition-2.17_bp-a4-for-first-generation-bipolar-laws-a4ad-p-sk-given-prop.-2.13_bp-a4bc-p-sk-rns-proofs-v10b-v11-f8-f-s1-f-s2-with-the-bipolar-witness-convention-and-lemma-9.1-lemma-9.1-p-t26-9-ref.-v15-0.90-lemma-9.1-0.98}{%
\subsubsection{6.7 Proposition 2.17\_bp (A4 for first-generation bipolar laws) {[}A4(a),(d): P-sk given Prop. 2.13\_bp; A4(b),(c): P-sk, RN\textquotesingle s proofs (V10b; V11 F8, F-S1, F-S2) with the bipolar witness convention and Lemma 9.1; Lemma 9.1: P; T26 \S{}9; ref. V15 (0.90; Lemma 9.1 \ensuremath{\approx} 0.98){]}}\label{bn-proposition-2.17_bp-a4-for-first-generation-bipolar-laws-a4ad-p-sk-given-prop.-2.13_bp-a4bc-p-sk-rns-proofs-v10b-v11-f8-f-s1-f-s2-with-the-bipolar-witness-convention-and-lemma-9.1-lemma-9.1-p-t26-9-ref.-v15-0.90-lemma-9.1-0.98}}

Let \(\mu\) be a first-generation bipolar law, in the coupling of Theorem 2.5\_bp. Its projected record satisfies A4(a)--(d), with (d) unconditionally.

\textbf{Lemma 9.1 (the overshoot vanishes along a fixed subsequence) {[}P given Lemma D.5; V15 C8; CF28{]}.} Let
\[\kappa_l(J):=\max\big(1,\max\{c_r:\text{step }r\text{ has clock time in }J\}\big)/B_l .\]
It bounds the cost of any single link of a stage-\(l\) path with trace in \(J\) (an edge costs \(1/B_l\), a face link \(c_r/B_l\), a change 0). There is a deterministic subsequence \((l_k)\) such that, a.s., \(\kappa_{l_k}(J)\to0\) for every rational window \(J\).
\emph{Proof.} Choose \(l_k\) increasing with \(j_{l_k}\ge k\) (in integer units \(N_{l_k}\ge2^k\)). In integer units, the D.5 tail formula at \(m=3j_{l_k}+1\) gives \(P(\kappa_{l_k}(J)B_{l_k}\ge3j_{l_k}+1)\le|J|N_{l_k}2^{-(3j_{l_k}+1)-1}\le|J|2^{-2j_{l_k}-1}\le|J|2^{-2k-1}\) (V15 C8: this replaces the displayed "\(2TN^{-2}\)"; the chain of inequalities is \textbf{new}). The D.5 tail at \(m\) is \(\lambda2^{-m-1}\), here with \(\lambda=|J|N_{l_k}\) and \(N_{l_k}<2^{j_{l_k}+1}\); version 1 wrote \(|J|N_{l_k}2^{-3j_{l_k}-1}\) for the first term, which can exceed the second by a factor up to 2 (V17 F5, V17-5). The bound is summable. \(\kappa_l(J)\) is a measurable function of the contour coordinate of \(D_l\), whose law is that of stage \(l\), so Borel--Cantelli applies on the coupling space. Finally \((3j+1)/B_l\to0\) since \(B_l\ge A_0K^{-1}2^{sj_l}\) (14.5, \ensuremath{\ell}8788). Countably many \(J\). \ensuremath{\blacksquare}
\emph{Why a subsequence.} Stages are not coupled through one walk (Theorem 2.5\_bp), so Lemma 13.K\textquotesingle s "eventually a.s." does not transfer; a subsequence suffices because \(H\) is the Hausdorff limit of \(H_l\) along the full sequence. (Alternative, not used: store \(\kappa_l(J)\) as a coordinate.) V15 \S{}0: this is the one place where a naive transfer from the tree would have been wrong --- \(B_l\ll\sqrt{N_l}\), so "jumps\(/\sqrt N\to0\)" does not control \(O(\log N_l)/B_l\).

\textbf{A4(a) (Prop. 2.13\_bp(1)) {[}P-sk{]}.} The record is closed (Hausdorff limit, with window consistency, RN Lemma 2.10(0)); reversal is immediate; constant certificates are trivial one-slot paths (\(\eta\) onto, clock times dense).

\textbf{A4(d) (Prop. 2.13\_bp(2),(3)) {[}P-sk{]}.} Joining at cost \(\varepsilon\), then concatenation at any pair of times with the same image; unconditionally, without \(C<\infty\).

\textbf{A4(c), open form {[}P-sk; V15 C7{]}.} As in RN, with two simplifications. (1) Let \(c=(x,y,\Gamma,a)\) be in the record, \(x\notin\mathrm{cl}F''\), \(\Gamma\cap F''\ne\emptyset\); \(z\in H_{J,1}\) projects to \(c\), \(z_l\to z\) discrete paths. (2) Pick \(w\in\Gamma\cap F''\) with \(B(w,2\rho)\subset F''\); some slot of \(z_l\) projects into \(B(w,\rho)\) for large \(l\) (every trace point is a slot time, so no "\(\delta_n\) of a vertex image" step is needed). (3) Let \(k^*\) be the first slot index with \(\eta(\tau(\sigma_{k^*}))\in F''\); mark at \(\sigma_{k^*-1}\); costs are additive; the first piece\textquotesingle s trace lies outside \(F''\) exactly. (4) Extract a 2-marked limit; the step \(\sigma_{k^*-1}\to\sigma_{k^*}\) is an edge (projected length 0), a face link (\(\le\delta_l\)) or a change (\(\le\delta^{\rm cl}_l\le3\delta_l(T'')\), V15 C7), so the limit mark lies in \(\partial F''\). Face-link witnesses are consecutive times, so their projected diameter is \(\le\delta_l\). (5) The limit traces satisfy \(\Gamma_1\subset\Gamma\setminus F''\), \(\Gamma_2\subset\Gamma\), \(a_1+a_2\le a\). (6) Each piece lies in the record. The argument is pathwise for all \(F''\) at once, so the full form of A4(c) holds.

\textbf{A4(b) {[}P-sk{]}.} (1) Let \(z_l\) approximate \(c\) with cost \(a'_l\to a\), along \((l_k)\) of Lemma 9.1; for rational \(t\in(0,1)\) let \(i_t\) be the first slot index with cumulative cost \(\ge ta'_l\) (\(i_0=0\), \(i_1\) the final index). (2) For \(s<t\) the subpath between \(i_s\) and \(i_t\) costs \(\le(t-s)a'_l+\kappa_l(J)\): \textbf{each link costs 0 (a change), \(1/B_l\) (an edge) or \(i_r/B_l\) (a face link)}, where the tree had "0 or \(1/B_n\)", and \(\kappa_{l_k}(J)\to0\) a.s. by Lemma 9.1. (3) Diagonal extraction over \(\mathbb Q\cap[0,1]\) gives marks \(x_t\in\Gamma\) and sub-certificates of cost \(\le(t-s)a\). (4) For each \(c\) separately, on one a.s. event. \emph{Scope:} verbatim RN Prop. 2.17 "Scope" (Route A; extension to every \(G\in\mathfrak G\) by the affine charts of RN Def.--Lemma 2.15; invariance of A4 under affine pullback).

\hypertarget{bn-a6-0cinfty}{%
\subsubsection{\texorpdfstring{6.8 A6: \(0<C<\infty\)}{6.8 A6: 0\textless C\textless\textbackslash infty}}\label{bn-a6-0cinfty}}

\textbf{Lemma 2.18\_bp (lower half, \(C>0\)) {[}P-sk given C: Prop. 2.13\_bp(1)--(3); BF2, BF5 (\S{}3); Lemmas 14.2--14.3\_bp and 15.3\_bp (P-sk); Lemma 15.3a\_bp (P); S15 \S{}12.5; ref. V16 (structure){]}.} If the internal endpoint norm of a first-generation bipolar law is nonzero, then its local costs are not all zero; hence \(C_{\mathbf K}>0\). As in RN, this is proved for discrete sequences only (the source\textquotesingle s claim for continuum sequences, F-13, is not used; R4 \S{}4.2 Step 5 absorbs such sequences).
\emph{Proof outline (\ensuremath{\ell}9795--9826 with bipolar inputs; S15 \S{}12.5).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Tips {[}P given BF2, BF5{]}.} Rational \(a_j\downarrow0\), \(b_j\uparrow1\) with \(\eta(a_j),\eta(b_j)\in\mathrm{int}\,Q\) (initial and terminal intervals have positive area; \(\partial Q\) is \(\mu_h\)-null); fixed times have singleton fibres (BF2), so endpoints are time-labelled.
\item
  \emph{Certificate {[}P-sk given Prop. 2.13\_bp(2)--(3){]}.} Zero local costs, a finite cover and concatenation give a certificate from \(a_j\) to \(b_j\) with range in a compact \(L\subset\mathrm{int}\,Q\) and cost \(<\varepsilon\).
\item
  \emph{Lifting into \(G^+_{[0,1]}\) {[}P given Prop. 2.13\_bp(1){]}.} Approximating full-graph paths (Def. A) have traces in \([\delta,1-\delta]\) (BF5: \(\eta^{-1}(\mathrm{int}\,Q)\subset(0,1)\)). \emph{Deterministic step:} a full-graph path of the UIBOM whose slot times all lie in an index interval \(I\) is a path of \(G^+_I\) with the same cost (as Lemma 5.2\_bp, \S{}7.4, with Prop. 13.E: edges and face links have their times in \(I\); a representative change is generated by \(\le3\) generator pairs with both times in \([s,t]\), Lemma D.1(2)). This replaces the tree\textquotesingle s numerical window check by a proof (script E6, 112,279 windows). The interior clause of Theorem 2.6\_bp is not needed.
\item
  \emph{From the tips to the cut ends {[}P-sk given Lemma 15.3\_bp at fixed times, Lemma 15.3a\_bp{]}.} Moving endpoints to the indices of \(a_j,b_j\) costs \(o(1)\) in units \(B_l\) (singleton fibres at fixed times; single steps cost \(\le\max(1,i_r)=O(\log n)=o(B_l)\)); subadditivity (Lemma 13.G(f)) gives \(X_{I_l}/B_l\le X_{[0,a_j]}/B_l+\varepsilon+X_{[b_j,1]}/B_l+o(1)\).
\item
  \emph{Conclusion {[}P-sk given Lemmas 14.2--14.3\_bp{]}.} Short-time tips are small in \(L^k\) uniformly in \(l\) ((14.7)\_bp in clock time); \((X_{I_l}/B_l)^k\) is uniformly integrable (Lemma 14.3\_bp, \(ks/4>1\)); so \(EX^k\le(C\varepsilon+o_j(1))^k\to0\), contradicting the nonzero norm. \ensuremath{\blacksquare}
  BP\textquotesingle s phrase "uniform integrability from \(X_I\le\sum_{r\in I}\max(1,i_r)\)" is corrected (S15 D-g): that bound alone does not give uniform integrability (the sum over \(2^j\) steps is of order \(2^j\gg A_j\asymp2^{jp}\)); it enters through edit E2; uniform integrability is Lemma 14.3\_bp; the measurable form is \(\sum_{a<r\le b}\). The perturbation constant at an identified cut is {[}N{]} only (\S{}8.6).
\end{enumerate}

\textbf{Proposition 2.20\_bp (upper half, \(C<\infty\)) {[}P-sk given C: as RN Prop. 2.20, with the bipolar inputs below; S15 \S{}12.7; ref. V16 (structure){]}.} RN Prop. 2.20 holds for first-generation bipolar laws with the Section 15\_bp properties, with Lemma 2.19\_bp (shift 24) in place of RN Lemma 2.19: under assumption 1 (\(q_i\le K2^{-ip}\)) or assumption 2 (\(q_0>0\) and Gaussian tests \(T(m,M)\) for \(i\ge i_0\); from cone tests by Lemma 2.19\_bp, for \(i\ge i_0+24\) with \((m',M')\)), (16.4) holds, the normalised backward family is compact, and \(C_{\mathbf K}<\infty\); in case 2, (16.3) holds.
\emph{Changes in the proof chain (S15 \S{}12.7).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Case 2 \ensuremath{\Rightarrow} (16.4): RN Prop. 8.31 and Lemma 8.32 do not depend on \(\gamma\) (re-derived by V19: correct; \(T>(M/m)^2\) already suffices); \(T>4(1+M/m)^2\) unchanged; relative-offset laws by (16.5); "\(0<q_i\)" {[}P-sk{]}: \(q_i\ge2^{-i}q_0\) from (14.2)\_bp, which passes to first-generation limits by concatenation, stationarity and Lemma 14.3\_bp; so \(q_i>0\) when \(q_0>0\), and \(q_0=1\) when \(B_n=A_{j_n}\) (v2.10, O-130).
\item
  Backward family (16.6) {[}P{]}: a geometric series valid for every \(p>0\) (worst ratio 1.000000 over the bipolar range of \(p\), Q4).
\item
  Compactness and calculus in the limit (F-18): Route A (RN Thm 2.9) and RN Lemma 2.10 for bipolar laws (\textbf{BP rows, not re-proved}); joining and concatenation from Prop. 2.13\_bp with the slot convention of Def. A. RN Lemma 1.18 is not used (V10b F-18).
\item
  Transfer to the Gaussian: Lemma 2.19\_bp(a), with \(T\) chosen first.
\item
  Finite upper comparison: RN Lemma 1.11 and Cor. 8.6 (first assertion) {[}C; Cor. 8.6(1) re-derived by V19{]}; neither depends on \(\gamma\). Cor. 8.6(1) runs before \(C<\infty\) is known, so it needs the model\textquotesingle s unconditional concatenation, A4(d) of Prop. 2.17\_bp (P-sk), and boundary connections between all pairs of points of the outer circle, which \(T(m,M)\)(i) gives (V19 \S{}4.2; RN Prop. 2.20, "Use before \(C<\infty\)").
\item
  Forward volumes (16.7): \(c_v+c_w=c_{vw}\) and \((vw)^{-p}=v^{-p}w^{-p}\) for every \(\gamma,p\); RN Lemma 2.21 (BP row V) gives the whole cone.
\end{enumerate}

\emph{Where the hypotheses come from.} Record scales (assumption 1, \(K=1\)): (14.11) via Lemma 14.4\_bp and Lemma 14.1\_bp (P given (13.4)\_bp = DG v3 Thm 1.6, model 3; checked by V14); the distinct-vertex count is Lemma 14.1\_bp (\(\ge2^j/4\) glue vertices w.p. \(\to1\)). Before a first failure (\S{}17.3): assumption 2 by Lemma 2.19\_bp for \(i\ge i_0+24\). No circularity (V10b \S{}7.5, verbatim).

\hypertarget{bn-theorem-2.22_bp-rigidity-for-the-bipolar-model}{%
\subsubsection{6.9 Theorem 2.22\_bp (rigidity for the bipolar model)}\label{bn-theorem-2.22_bp-rigidity-for-the-bipolar-model}}

\textbf{Theorem 2.22\_bp {[}P-sk given C: the C-items of \S{}9, RN Theorem 1.10 (condition (1)), the RN \S{}2 rows of \S{}6.1 (re-read for the bipolar model by V22), and the P-sk inputs Prop. 2.17\_bp, Lemma 2.18\_bp, Prop. 2.20\_bp and Lemma 15.4\_bp (\S{}6.10; ref. V18); bipolar part ref. V14--V16, V18, V22. Up to version 2.2 tagged "P given C" without naming its P-sk inputs (V22 C7, Fable 7){]}.} Let \(\mu\) be a first-generation bipolar law with nonzero internal endpoint norm, \(q_0(\mu)>0\) (for instance \(q_0=1\) when \(B_n=A_{j_n}\); RN Theorem 2.22, v2.10, O-130), satisfying assumption 1 or 2 of Prop. 2.20\_bp, and let \(\mathbf K\) be its kernel system, extended to all bounded sets by RN Def.--Lemma 2.15. Then:

\begin{itemize}
\tightlist
\item
  \(\mathbf K\) satisfies A1--A4 (RN Prop. 2.16 with Theorem 2.6\_bp, Prop. 13.4(2)\_bp and Lemma 15.4\_bp, \S{}6.10; Prop. 2.17\_bp) and A6 (Lemma 2.18\_bp, Prop. 2.20\_bp); A0 is RN Def. 1.1 at \(\gamma=\sqrt{4/3}\) with the cone chart of Lemma 2.14\_bp and the volume ratio \(\lambda=2\) of Def. 8.2 (\S{}8.7);
\item
  by RN Theorem 1.10 (valid for \(\gamma\in(0,2)\), \S{}1.5), \(F_U=C\,D_h(\cdot,\cdot;U)\) for every \(G\in\mathfrak G\) and every \(G\)-admissible \(U\), simultaneously and a.s.;
\item
  by RN Lemma 2.21 (M0 bridge; Lemma 8.1 needs \(Q_\gamma>\gamma\), true), the identity holds on the whole cone, including its mark and all scales;
\item
  \(C\in(0,\infty)\) is deterministic; it may depend on the subsequence (V2 G13; V4 F7).
\end{itemize}

\emph{Order of use} (V10b \S{}7.6, verbatim): Prop. 2.20\_bp and Lemma 2.18\_bp establish A6 first; only then is RN Lemma 1.18 invoked, inside RN Theorem 1.10. Route A is used only inside Prop. 2.20\_bp and in Section 17\_bp.

\emph{Status remark} {[}\textbf{new}{]}. The RN statements used verbatim here (Prop. 2.16, Def.--Lemma 2.15, Lemma 2.21, Thm 2.9, Lemma 2.10, Lemma 2.12) are classified V by BP. V17 re-read them for parameter dependence (F2, F3); since version 2.3 they have been re-read line by line for the bipolar model by V22, with one minor fix, Lemma 13.G(g)\_bp (\S{}6.1, \S{}10.3). In particular, RN Prop. 2.16 (A1--A3) rests on source Props 15.5, 15.9 and on source Lemma 15.4, which BP called model-free and which T26 \S{}11 item 9 and V15 take as C. V17 found that the proof of Lemma 15.4 is not model-free (F1). Version 2 replaces it by Lemma 15.4\_bp (\S{}6.10); Prop. 2.16 and Props 15.5, 15.9 are used given Lemma 15.4\_bp.

\hypertarget{bn-lemma-15.4_bp-and-rn-prop.-2.16-a1a3-new-in-version-2-v17-1-v17-2-full-proof-in-bipolarl154_bp.md-l154}{%
\subsubsection{\texorpdfstring{6.10 Lemma 15.4\_bp and RN Prop. 2.16 (A1--A3) {[}\textbf{new} in version 2; V17-1, V17-2; full proof in \texttt{bipolar/\allowbreak{}L154\_\allowbreak{}bp.\allowbreak{}md} ("L154"){]}}{6.10 Lemma 15.4\_bp and RN Prop. 2.16 (A1--A3) {[}new in version 2; V17-1, V17-2; full proof in  ("L154"){]}}}\label{bn-lemma-15.4_bp-and-rn-prop.-2.16-a1a3-new-in-version-2-v17-1-v17-2-full-proof-in-bipolarl154_bp.md-l154}}

\textbf{Why this subsection exists (V17 F1).} Source Lemma 15.4 (\ensuremath{\ell}9387--9597) is used on the proof path through:

\begin{itemize}
\tightlist
\item
  source Prop. 15.5 (\ensuremath{\ell}9616--9617, \ensuremath{\ell}9626--9627, \ensuremath{\ell}9635, \ensuremath{\ell}9644);
\item
  source Lemma 15.7 (\ensuremath{\ell}9749, \ensuremath{\ell}9757), which RN replaces by Route A (RN Thm 2.9), so this use is not on the proof path (V20 F3.3);
\item
  Prop. 15.9 (\ensuremath{\ell}9927);
\item
  RN Prop. 2.16.
\end{itemize}

BP called it model-free. Its statement is model-free; its proof is not. The proof samples the two contour coordinates as independent walks (\ensuremath{\ell}9371--9372, \ensuremath{\ell}9390). It builds a one-coordinate density and then says "Multiply Equation (15.8) for the two coordinates" (\ensuremath{\ell}9430, \ensuremath{\ell}9462). Its local limit theorem (15.9)--(15.10) is the one-dimensional simple-walk formula. For KMSW the joint law of a gap displacement is not the product of its coordinate marginals: the total-variation distance tends to \(\approx0.184\) (V17 \S{}3.1). This is the fourth independence dependency of \S{}0.3.

Two precisions on V17 \S{}3.1 (L154 \S{}0.1); F1\textquotesingle s conclusion is unchanged by them.

\begin{itemize}
\tightlist
\item
  The product of the two coordinate masses does sum to one over \(\mathbb Z^2\). What fails is that it is the law of a walk with independent coordinates, so the density identity fails.
\item
  \ensuremath{\ell}9749 and \ensuremath{\ell}9757 lie in the proof of Lemma 15.7, not of Prop. 15.5.
\end{itemize}

\textbf{Lemma 15.4\_bp (finite reference experiment and conditional transfer, bipolar form) {[}P-sk given C; new; ref. V18 (correct; P \ensuremath{\approx} 0.96 given the kept source paragraphs); L154 \S{}2{]}.} Source Lemma 15.4 (\ensuremath{\ell}9387--9419) holds for the bipolar model, with three changes to the reference experiment:

\begin{itemize}
\tightlist
\item
  (R1) the cut parameters are the block durations, the relative internal cuts {[}and the gap durations, with an independent density: V3 F10a\textquotesingle s fix, \S{}10.4 item 1{]}; the reference density is a product of one smooth positive density per package and one for the gap durations (L154 (R1); v2.5, O-18);
\item
  (R2) the strings on the blocks are independent Poissonized KMSW strings, with heights in \(\epsilon_n\mathbb Z^2\) (\(\epsilon_n=n^{-1/2}\)) and dependent coordinates; each string is the block restriction of the marked jump process, \((0,0)\)-steps included (by thinning an independent Poisson process of rate \(n/8\), on which \(W_n\) does not depend but the outputs do, Def. 13.F; V18 M1);
\item
  (R3) each package carries one offset forest per coordinate, \(F^X_r\) and \(F^Y_r\), with offsets in \(\epsilon_n\mathbb Z\) sampled from smooth positive densities discretized to their centred lattice cells.
\end{itemize}

Its conclusions (15.6) and (1)--(3) are the source\textquotesingle s, verbatim. The intermediate statements that Prop. 15.5 cites hold in the following form. Source Lemma 15.7 cites them too, but it is not used here: it is replaced by Route A (RN Thm 2.9), which uses (a)--(d) and (1)--(3) along each first-generation sequence (V18 C1); items (b)--(d) are needed for Lemma 15.4\_bp(1) itself (V20 F3.3). Notation: list the selected blocks chronologically \(1,\dots,m\), with starts \(s_i\), increments \(e_i\), gap durations \(g_i>0\) and \(s_1=0\), and complete the package \(a\)-forests to spanning trees \(T_a\), \(a\in\{X,Y\}\), with offsets \(A^a_e\).

\begin{itemize}
\tightlist
\item
  \textbf{(a) Exact joint density.} The actual law of (strings, offsets) has density with respect to the reference law
  \[W^a_n=\frac{\prod_{i=1}^{m-1}p_{ng_i}\big(\epsilon_n^{-1}(s_{i+1}-s_i-e_i)\big)}{\prod_{e\in T_X}r_{n,e}(A^X_e)\prod_{e\in T_Y}r_{n,e}(A^Y_e)},\tag{15.8$_{\rm bp}$}\]
  times the ratio of cut-parameter densities. Here \(p_s(k)=P(Z(s)=k)\), \(k\in\mathbb Z^2\), is the \textbf{joint} transition mass of the Poissonized walk.
\item
  \textbf{(b)} On compact parameter sets with positive gap durations, \(W_n\to W\) uniformly. \(W\) is finite, positive and continuous, with numerator \(\prod_ig_{g_i}(s_{i+1}-s_i-e_i)\), where \(g_t\) is the \(N(0,t\Sigma)\) density.
\item
  \textbf{(c)} Conditional on the block paths and starts, the gaps are independent bridges of the Poissonized KMSW walk, independent of the outputs. They converge uniformly on such compact sets to Brownian bridges with covariance \(\Sigma\) per unit time. The limiting bridge law is weakly continuous in the endpoints and the durations.
\item
  \textbf{(d)} The limit law is \(W\,\nu\,B\prod_rK_r\) (15.11\(_{\rm bp}\)). Under the bracketed clause of (R1), the gap durations are among the integrated reference variables; if the reference law is conditioned on them instead (L154 \S{}8, fix (b)), they are fixed parameters (V18 C6).
\end{itemize}

\emph{Proof outline (L154 \S{}\S{}3--7).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Torus bound {[}P{]}.} On \([-\pi,\pi]^2\),
  \[\mathrm{Re}(1-\varphi(\theta))\ge\nu(-1,0)(1-\cos\theta_1)+\nu(0,1)(1-\cos\theta_2)\ge|\theta|^2/(8\pi^2),\]
  using the steps \((-1,0)\) and \((0,1)\), each of mass \(\frac1{16}\). More generally, strong aperiodicity (\(\nu(0,0)=\frac18\), steps generating \(\mathbb Z^2\)) and \(\Sigma>0\) alone give such a bound (L154 Lemma 3.3). For the Poissonized walk only \(\mathrm{Re}(1-\varphi)\) enters.
\item
  \textbf{2D LCLT {[}P{]}.} By Fourier inversion, \(p_s(k)=(2\pi)^{-2}\int_{[-\pi,\pi]^2}e^{-s(1-\varphi(\theta))-i\theta\cdot k}d\theta\). This gives:

  \begin{itemize}
  \tightlist
  \item
    \(\sup_kp_s(k)\le2\pi/s\);
  \item
    \(\sup_{t\in[t_-,t_+]}\sup_{k\in\mathbb Z^2}|\epsilon_n^{-2}p_{nt}(k)-g_t(\epsilon_nk)|\le C(t_-)n^{-1/2}\).
  \end{itemize}

  Only \(E|\xi|^3<\infty\) is used, which follows from the exponential moments (\S{}5.2).
\item
  \textbf{Block-diagonal unimodular map {[}P{]}.} \ensuremath{\ell}9444--9449 applied to each coordinate. \(T_X\) and \(T_Y\) may differ in shape.
\item
  \textbf{Exact density {[}P{]}.} The compound Poisson walk has independent increments; the gap displacement has the joint mass \(p_{ng_i}\); the bijection of step 3 gives normalization.
\item
  \textbf{\(W_n\to W\) {[}P{]}.} The \(\epsilon_n\)-powers cancel factor by factor: each numerator factor\textquotesingle s \(\epsilon_n^2\) is matched by one \(X\)-edge and one \(Y\)-edge.
\item
  \textbf{Bridge bounds {[}P{]}.} The numerator is \(\le(4\pi/t_-)\epsilon_n^2\) and the denominator \(\ge\frac12g_{\min}\epsilon_n^2\), so the bridge density on a half-gap is \(\le8\pi/(t_-g_{\min})\). The second half is handled by time reversal; for KMSW this gives a bridge of the reversed law \(\check\nu(z)=\nu(-z)\), which satisfies the same bounds. (In the tree, time reversal maps the simple walk to itself.)
\item
  \textbf{Bridge convergence {[}P-sk given C: Donsker\textquotesingle s invariance principle{]}.} Finite-dimensional laws from the LCLT; tightness from the bounded density; uniformity by compactness.
\item
  \textbf{The rest} (\ensuremath{\ell}9420--9429, \ensuremath{\ell}9504--9597) is coordinate-free. It is kept with the substitutions listed in L154 \S{}7 {[}C: source text, checked by V3 for the tree{]}.
\end{enumerate}

\emph{Numerics {[}N{]}} (\texttt{bp\_\allowbreak{}L154\_\allowbreak{}\{torus,\allowbreak{}lclt,\allowbreak{}density,\allowbreak{}bridge\}.\allowbreak{}log}):

\begin{itemize}
\tightlist
\item
  the torus bound holds on grids; the grid minimum of the ratio is 0.0225, against the proved 0.0127;
\item
  \(s\sup_k|p_s-g_s|=0.036\to0.0013\) for \(s=16\to4096\), about \(s^{-1/2}\);
\item
  by Monte Carlo on the actual walk, (15.8\(_{\rm bp}\)) reproduces the true expectations within 1.3 standard errors, while the verbatim product formula is off by 40--75 standard errors;
\item
  the bridge bounds hold with large margins, and the bridge covariance tends to \(\Sigma\).
\end{itemize}

\textbf{V3 F10a} is closed in version 2.2 (V20 \S{}5; \S{}10.4 item 1): \textbf{P (edit)}. Its fix is the bracketed clause in (R1), with V18 C6 in (d). V20 \S{}5 checked that no consumer of Lemma 15.4 sees the gap density, under either form of the fix; for the bipolar model the gaps enter only through the joint 2D mass \(p_{ng_i}\), uniformly in \(g_i\in[t_-,t_+]\) (L154 Lemma 4.1(iii); \texttt{v20\_\allowbreak{}F10a.\allowbreak{}log}).

\textbf{Prop. 13.4(2)\_bp (seam orientation readable from oriented cells) {[}C, as at \(\kappa'=8\); V17-2{]}.} For an open \(U\) and a positive spatial buffer inside a chart, the imaginary field on the buffer determines all oriented segments of the space-filling SLE\(_{12}\) between entrance into and exit from \(U\). The real field gives their quantum-area parametrization and the quantum lengths of their directed frontier arcs. So the orientation of declared seams is readable from the oriented cells.

\begin{itemize}
\tightlist
\item
  Source Prop. 13.4(2) (\ensuremath{\ell}8602--8605) states this at \(\kappa'=8\), citing {[}24, L. 2.4{]}.
\item
  At \(\kappa'=12\) it holds by the locality facts of \S{}3.6 rows 17--18 (GMS v3 L. 2.4, \(\kappa'>4\); Benoist v1 Prop. 3.3 for frontier lengths at \(\kappa=4/3\); CHG v1 L. 3.7), with the two transfers recorded there (P-sk up to version 2.2, P given C since version 2.3: CS Theorems 1.0, 2.0, ref. V21), and by BF1--BF3 (\S{}3.3). The cells are closed disks by Theorem D (\S{}3.4).
\item
  It is on the same footing as Lemma T3.7\_bp(ii).
\end{itemize}

\textbf{RN Prop. 2.16 for the bipolar kernel system {[}P-sk given C: Lemma 15.4\_bp (P-sk), Prop. 13.4(2)\_bp; V17-1, V17-2; label corrected in v2.5, O-24{]}.} RN Prop. 2.16 holds verbatim, with these inputs:

\begin{itemize}
\tightlist
\item
  \textbf{A1(a):} Prop. 15.5 (given Lemma 15.4\_bp), Lemma 15.4\_bp and Theorem 2.6\_bp(iii). The kernel\textquotesingle s independence from the global order is Lemma 15.4\_bp(1) with (a) and \ensuremath{\ell}9535--9541 (the chronological permutation enters only through (15.8\(_{\rm bp}\))), together with the relabelling clause of Lemma 15.4\_bp(2) for rank versus label-free indexing (v2.5, O-19). Seam orientation comes from Prop. 13.4(2)\_bp. The readability citations are those of \S{}3.6 row 17 (Lemma T3.7\_bp(ii)).
\item
  \textbf{A1(b),(c), singleton order:} source \ensuremath{\ell}10168--10171. Directed local seams supply the only directional data that the chart graphs of Def. B use (arc roles \(O\)/\(I\) of each run, readable by Prop. 13.4(2)\_bp; runs in label-free form, local by Lemma T3.7\_bp(ii)). No chronological relation between runs enters the kernel. Prop. 13.4(2)\_bp gives the orientation of each segment, not the relative order of distinct segments, and the argument does not need it (v2.5, O-19). So the order space of Def. 8.2 is \(\{*\}\) with weight one.
\item
  \textbf{A2:} Prop. 15.5 (given Lemma 15.4\_bp), with Prop. 15.9(4) for HH1.
\item
  \textbf{A3:} Lemma 2.14\_bp and \ensuremath{\ell}9673--9681; Prop. 15.9(1) and Def.--Lemma 2.15.
\end{itemize}

V17 \S{}3.2 checked these inputs for parameter dependence: Theorem 2.6\_bp(iii) by V15, the readability citations by K12/V14, and Prop. 15.9 and Lemma 2.14\_bp in \S{}8.3. Props 15.5 and 15.9 are used verbatim, \textbf{given Lemma 15.4\_bp}. V20 \S{}\S{}1--2 confirm this: no step of their proofs outside Lemmas 15.2 and 15.4 uses independence of the coordinates, the \(\pm1\) rule, unit costs or \(\gamma=\sqrt2\). The model-specific inputs are Lemma 15.4\_bp, Theorem 2.6\_bp(iii) with Lemmas T3.3\_bp and T3.7\_bp(ii) (the seams and forests of both coordinates), and Prop. 13.4(2)\_bp. The exact time change of Prop. 15.9(3) holds for marked KMSW strings, \((0,0)\)-steps included (\texttt{v20\_\allowbreak{}prop159\_\allowbreak{}scaling.\allowbreak{}log}).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{bn-sections-17-and-19}{%
\subsection{7. Sections 17 and 19}\label{bn-sections-17-and-19}}

Sources: for \S{}7.1, RN \S{}3.1 and BP \S{}2.2 (no fragment re-read it; V22 re-read it line by line for the bipolar model, version 2.3); for \S{}\S{}7.2--7.7, S15 Part II (\S{}\S{}5--11), ref. V16 (P(correct after V16\textquotesingle s corrections, given the cited items) = 0.92, jointly with S15 Parts I and III). V16\textquotesingle s corrections m1, m2 and c4--c7 are applied here. In this section the excursion has \(L\) steps; \(N\) in a copied source display means \(L\). "Free" refers to i.i.d. \(\nu\)-increments.

\hypertarget{bn-section-17_bp-one-normalization-along-the-full-sequence-table-and-use-paragraph-new}{%
\subsubsection{\texorpdfstring{7.1 Section 17\_bp: one normalization along the full sequence {[}table and use paragraph \textbf{new}{]}}{7.1 Section 17\_bp: one normalization along the full sequence {[}table and use paragraph new{]}}}\label{bn-section-17_bp-one-normalization-along-the-full-sequence-table-and-use-paragraph-new}}

\textbf{Status of this subsection.} BP \S{}2.2 classifies every statement of RN \S{}3.1 as \textbf{V} (Prop. 3.5 as V/K). BP \S{}6.2 planned a "verbatim pass through Props 3.3--3.8"; no fragment did it. \textbf{Version 2.3:} V22 re-read all of RN \S{}3.1 (Def. 3.1, Lemma 3.2, Prop. 3.3, Lemma 3.4, Prop. 3.5, Lemmas 3.6, 3.7 with Prop. 17.2, Prop. 3.8) line by line for the bipolar model. Section 17 uses the model only through fifteen primitive facts (V22 \S{}2.1, S1--S15), each with a bipolar source. No item fails; the one minor fix is the lift, Lemma 13.G(g)\_bp (\S{}2.3), used in the trace-form modulus (R4 Lemma 4.3, hence Prop. 3.3 Step 3) and in step 1 of the lower bound of Prop. 3.3. The "Bipolar inputs" column below is filled in from V22 (C2). So every statement below now carries "P given C; re-read for the bipolar model by V22" on top of RN\textquotesingle s own tag (\S{}10.3); up to version 2.2 it carried "P given C, by BP\textquotesingle s classification; not re-read". V22 is an instance of the same AI system as the earlier referees. Since version 2.2 the identification clause \(\lambda=Cu^p\) of Prop. 3.8\_bp(3) has also been re-derived by V20 \S{}4 and found model-free. The source is \ensuremath{\ell}10426--10821 (V22 C3; the preamble \ensuremath{\ell}10426--10444 contains (17.1); then Prop. 17.1, \S{}\S{}17.2--17.4, Prop. 17.2, Thm 17.3); RN \S{}3.1 records its repairs (R4 v2 \S{}4, V9, V10b \S{}7). In RN \S{}3.1 the lower bound of Prop. 17.1 is at \ensuremath{\ell}10468--10473 and the upper bound at \ensuremath{\ell}10474--10516; some of RN\textquotesingle s line numbers are off by 1--3, without effect on the content (V22 C3).

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
RN statement (RN \S{}3.1)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
RN\textquotesingle s tag
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
BP label
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
What changes for the bipolar model (BP \S{}2.2)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Bipolar inputs
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Def. 3.1 (\(\mathfrak N\), \(P_{K_1}=\mathfrak{FG}(K_1,s/2)\), \(\mathcal R\), \(R_0=\beta/\alpha\)) & P & V & none; \(p,s\) as in \S{}8.1 & \(k=53\) (Lemma 2.7\_bp), \(ks/4>2\) \\
Lemma 3.2 (rigid laws lie in \(\mathfrak N\); zoom limits; \(\alpha C_\mu\le2^{ip}q_i(\mu)\le\beta C_\mu\), \(i\in\mathbb Z\)) & P given C & V & none & Prop. 2.20\_bp, Thm 2.22\_bp (\S{}6.8--6.9); (14.2)\_bp stationarity, concatenation (Lemma 13.G(f)); Lemma 2.3\_bp(c),(d) (V22 S5); (13.12), (15.18), (15.16) at \(\gamma=\sqrt{4/3}\) (V22 S6) \\
Prop. 3.3 (Prop. 17.1: \(\sup_{\mathfrak N}H(\mu)/C_\mu<\infty\); lower bound) & P given C; lower bound P-sk & V & uses Lemma 2.18\_bp and Prop. 15.1\_bp (= Prop. 2.13\_bp); the lower bound uses Lemma 8.1 (\(Q_\gamma>\gamma\), \S{}1.5) & \S{}6.6, \S{}6.8; RN\textquotesingle s step 4 (cut near the mark by A4(c)\ensuremath{^\circ}) read with Prop. 2.17\_bp; Lemma 14.0\_bp, Lemma 13.G(f), Lemma 15.3\_bp with BF2, Lemma 9.1 (\(\kappa_l\)), Lemma 13.G(g)\_bp (the lift; trace-form modulus and lower bound step 1), L154 \S{}7 for (E7) (V22 C1, C2) \\
Lemma 3.4 (compactness of \(P_{K_1}\) and \(\mathcal R\)) & P given C & V & none & Lemma 14.3\_bp (uniform integrability); Theorem 2.5\_bp(iii) for "(15.20)" \\
Prop. 3.5 (\(F\cap\mathcal R=\emptyset\); joint transfer) & C & V/K & shell constants through Lemma 2.19\_bp (index shift 24, \S{}8.4) & Lemma 2.19\_bp; RN Lemma 2.12; BF4; Lemma 2.14\_bp(c) for (16.2) \\
Lemma 3.6 (scale-shifted limits, \(a_l\to1/q_i(\mu_\infty)\)) & P given C & V & none & Prop. 15.9 (V20); Lemma 2.19\_bp(b) \\
Lemma 3.7 (forward laws) & P given C & V & none & Prop. 2.20\_bp, Thm 2.22\_bp; Lemma 14.4\_bp for (17.13) \\
Prop. 3.8 (Thm 17.3 in integer units; joint extraction) & P (framework); P-sk given C (identification \(\lambda=Cu^p\); V20 \S{}4) & V & \(\lambda=Cu^p\) with \(p=1/d_\gamma\), \(\gamma=\sqrt{4/3}\); the identification is model-free (V20 \S{}4) & Lemma 15.3\_bp (moving endpoints); Theorem 2.5\_bp (integer units); BF2; window consistency (T26 Def. A); Lemma 14.2\_bp with E1 for (17.19)\_bp \\
\end{longtable}

\textbf{Proposition 17.2\_bp (eventual control of all dyadic scales) {[}P given C (rows Prop. 3.3, Lemma 3.4, Prop. 3.5, Lemmas 3.6, 3.7; V22 C9); re-read for the bipolar model by V22; source \ensuremath{\ell}10634--10726 with RN \S{}3.1{]}.} Prop. 17.2 is proved by RN Prop. 3.5 and Lemmas 3.6--3.7, given Prop. 3.3 and Lemma 3.4; Prop. 3.8 uses it and does not prove it. There are an integer \(J\) and a finite deterministic \(K\) such that every \(j\ge J\) satisfies the success tests (17.10), and
\[\frac{A_{j-i}}{A_j}\le K2^{-si}\qquad(j\ge J,\ 0\le i\le j),\qquad\text{(17.12)}_{\rm bp}\]
with \(A_j\) the norms (14.1)\_bp. In particular \(A_j\to\infty\).

\textbf{Proposition 3.8\_bp (Theorem 17.3 in bipolar form, integer units) {[}P for the framework and the joint extraction, as RN Prop. 3.8; identification \(\lambda=Cu^p\): P-sk given C (dyadic rigidity along every subsequence, Prop. 17.2\_bp with \S{}7.1, as Prop. 17.2 with RN \S{}3.1; (13.12); RN\textquotesingle s affine rule (F3); Weyl scaling), as RN Prop. 3.8(3), with Lemma 15.3\_bp for the moving endpoints; re-derived by V20 \S{}4, model-free; otherwise, for the bipolar model: P given C, re-read line by line by V22{]}.} For a positive integer \(N\) put \(j(N)=\lfloor\log_2N\rfloor\) and \(B_N=A_{j(N)}\). Then:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(B_N\to\infty\).
\item
  From every sequence \(N_r\to\infty\) (with \(u_r:=N_r/2^{j(N_r)}\to u\in[1,2]\)) one can extract a subsequence along which the bilateral contours and all their local certificate data, in time units \(N_r\) and cost units \(B_{N_r}\), converge \textbf{jointly} with the scale-\(j_r\) data of the same \(\omega\) (RN Prop. 3.8(2), V9-5).
\item
  The continuum background is the fixed-unit \(\gamma\)-quantum cone, \(\gamma=\sqrt{4/3}\), decorated by its area-parametrized space-filling SLE\(_{12}\). For one deterministic \(\lambda\in[C_-,2^pC_+]\) (17.17) its limiting local passage rule is \(F_U(x,y)=\lambda D_h(x,y;U)\) (17.18) for every open \(U\) and every \(x,y\) joined by a path compactly in \(U\), including the upper realization and lower subpath-extraction assertions with open margins. \(\lambda=Cu^p\) depends on the subsequence through \(u\) (RN Prop. 3.8(3), V4 F7).
\item
  \textbf{(17.19)\_bp (uniform interval bound).} For each fixed \(T<\infty\) there is \(K_T<\infty\) such that, for every integer \(N\ge1\) and every translated integer interval \(I\) with \(|I|\le TN\),
  \[\Big\|\frac{\Delta_I}{B_N}\Big\|_{L^k}\le K_T\Big(\frac{|I|+1}{N}\Big)^s,\qquad\text{(17.19)}_{\rm bp}\]
  with \(\Delta_I=\mathrm{diam}(V_I,d_I^+)\) (Def. 13.F; the source\textquotesingle s \(\mathrm{diam}(V(G_I),d_I)\)). The curve-time modulus on each bounded window is uniform, with any exponent smaller than \(s-1/k\), and the fixed-interval endpoint \(k\)-th moments are uniformly integrable.
\end{enumerate}

\emph{Proof pointer.} Source \ensuremath{\ell}10737--10822 with RN Prop. 3.8. (17.19)\_bp is Lemma 14.2\_bp ((14.6)--(14.7), with edit E1; \S{}2.5) applied to (17.12)\_bp, which is hypothesis (14.5) with \(B=A_j\) and \textbf{one \(K\) for all \(j\)}; since \(N/2\le2^{j(N)}\le N\), enlarging the constant gives (17.19)\_bp (\ensuremath{\ell}10816--10821). Lemma 14.3\_bp gives the uniform integrability.

\textbf{Use in Section 19\_bp (V16 m2; CF23).} Section 19\_bp uses only these conclusions of Section 17\_bp: \(B_L\to\infty\); the joint extraction with all local certificate data; the deterministic \(\lambda\) (renamed \(\Lambda\)) in a fixed compact subset of \((0,\infty)\); and the uniform norm control (17.12)\_bp / (17.19)\_bp (RN \S{}3.2, V5 F12). S15 cited only S13 Lemma 14.2\_bp ((14.6), (14.7)) for (19.2)\_bp and Proposition 8.1. Those estimates need hypothesis (14.5) with \(B=B_L\) and one \(K\) for all \(L\), which is (17.12)\_bp. The citation is completed here: (19.2)\_bp, the free modulus in Proposition 8.1, and the polynomial growth of \(B_L\) all rest on (17.12)\_bp / (17.19)\_bp of Proposition 3.8\_bp. V16: "a citation-completeness issue, not a gap in the argument."

\hypertarget{bn-units-distances-and-lemma-19.1_bp-excursion-densities-s15-56-ref.-v16-3.33.6}{%
\subsubsection{7.2 Units, distances and Lemma 19.1\_bp (excursion densities) {[}S15 \S{}\S{}5--6; ref. V16 \S{}\S{}3.3--3.6{]}}\label{bn-units-distances-and-lemma-19.1_bp-excursion-densities-s15-56-ref.-v16-3.33.6}}

\textbf{Distances {[}P; S15 \S{}5{]}.} \(d_M\) is graph distance in the full sewn map \(M_L\), using all edges (\ensuremath{\ell}11400--11403). Internal interval distances \(d^+_I\) are those of \(G_I^+\) (Def. 13.F), built from the increments \(\Delta Z_r\), \(a<r\le b\), of \(I=[a,b]\). They are upper bounds: \(d_M\le d^+_I\) on contour vertices, by Lemma 13.G(b)--(c). \emph{Clarification (\textbf{new}; CF6):} S15 \S{}5 says "Lemma 13.G(b) needs complete walks (V14 C1)". V14 C1 concerns only the second path (\(j_r+2\) edges) of Lemma 13.G(c), which nothing uses; the comparison \(d_M\le d^+_I\) uses the first path (\(i_r\) edges) and holds for every X-admissible walk. Excursions are complete walks in any case. \emph{Script} (E6, \texttt{bp\_\allowbreak{}s19\_\allowbreak{}maps.\allowbreak{}log}): on every window of every excursion with \(L\le8\) and on random windows up to \(L=300\) (112,279 windows), the increment-built classes of \(G_I^+\) are exactly the map vertices touched by \(e_t\), \(t\in I\), and \(d^+_I\le d_{M_I}\).

\textbf{(19.1)\_bp {[}C: Prop. 3.8\_bp{]}.} \(B_L=A_{\lfloor\log_2L\rfloor}\), with \(A_j\) from (14.1)\_bp. Proposition 3.8\_bp gives \(B_L\to\infty\), the joint extraction, and the deterministic \(\Lambda\) in a fixed compact subset of \((0,\infty)\).

\textbf{(19.2)\_bp {[}C: (17.12)\_bp / (17.19)\_bp of Prop. 3.8\_bp (V16 m2), through Lemma 14.2\_bp (14.6) with edit E1 (P-sk){]}.} Let \(D(I):=\max_{s,t\in I}d^+_I(\pi(s),\pi(t))\) be the internal contour-vertex diameter of \(G_I^+\). For integer intervals with \(1\le|I|\le L\), under the free law,
\[B_L^{-1}\|D(I)\|_{L^k}\le C(|I|/L)^s.\]

\textbf{Polynomial growth of \(B_L\) {[}C: (14.5) = (17.12)\_bp, \ensuremath{\ell}8788{]}.} \(B_L\ge A_0K^{-1}2^{s\lfloor\log_2L\rfloor}\). So any \(O(\log L)\) microscopic error is \(o(B_L)\).

\textbf{(19.3)\_bp = (G) {[}P: Corollary (G), \S{}4.9; ref. V13{]}.} There are \(C,c>0\) such that for all \(m\ge0\) and \(x\in Q\),
\[\max\big(q_m(0,x),q_m(x,0)\big)\le C\,W(x)\,(m+1)^{-4}\exp\big(-c\,\psi(|x|,m+1)\big).\qquad\text{(19.3)}_{\rm bp}\]
More generally, Theorem 1 (\S{}4.9) gives \(q_n(x,y)\le C\,\mathrm{Vb}(x)\mathrm{Vb}(\bar y)\,n^{-4}\exp(-c\,\psi(|y-x|,n))\) for \(n\ge1\).

\begin{itemize}
\tightlist
\item
  The proved \(c\) is about \(10^{-13}\) (V13-1; \S{}4.10).
\item
  Numerically {[}N{]}, (19.3)\_bp holds with constant 1 for \(c\le0.2\) \textbf{for \(n\le1024\)} (G \S{}4; V16 c6, CF20); the threshold is about 0.2048. The two-sided Theorem 1 needs \(c\le c^*\approx0.137\) (V13-2).
\item
  Only the existence of some \(c>0\) is used below, and only the one-sided form (V16 \S{}3.3: "the two-sided Theorem 1 is not used anywhere in a proof").
\item
  Against the source\textquotesingle s (19.3): \((x_1+1)(x_2+1)(m+1)^{-3}\) becomes \(W(x)(m+1)^{-4}\), because the cone exponent is \(p_c=3\) instead of 2; the Gaussian factor gains a linear branch, because the jumps are unbounded.
\end{itemize}

\textbf{(19.4)\_bp {[}P given C: the Baxter count (Theorem 13.1\_bp(b) item 5); DW 1110.1254v3 Thm 5 for the limit; ref. V16 \S{}3.4; V16 c4, CF22{]}.} For all \(L\ge1\),
\[\frac3{512}L^{-4}\le q_L(0,0)\le 2C(L+1)^{-4},\qquad c_0:=\lim_{L\to\infty}L^4q_L(0,0)\in(0,\infty)\ \text{exists.}\qquad\text{(19.4)}_{\rm bp}\]
There is no parity restriction: the walk is strongly aperiodic (\(\nu(0,0)=1/8\)). Numerically {[}N{]} \(c_0=4/(\sqrt3\pi)=0.73510\), which is the Baxter asymptotics \(b(n)\sim2^{3n+5}/(\pi\sqrt3n^4)\) {[}C, not used; K8: \(L^4q_L(0,0)=0.734493\) at \(L=4000\){]}.

\emph{Credit (version 2.3; PAT C6).} The identity \(8^Lq_L(0,0)=\mathrm{Baxter}(L-1)\) and the asymptotics are known: they follow from KMSW (the walk weight depends only on the length and the endpoints) with BMFR \S{}3 (excursions count bipolar orientations by edges) and BMFR \S{}9.1 (Baxter\textquotesingle s formula recovered from KMSW walks). Only the explicit all-\(L\) constant \(\frac3{512}\) is ours, a routine corollary.

\emph{Proof.}

\begin{itemize}
\tightlist
\item
  \textbf{Upper bound.} (19.3)\_bp at \(x=0\), with \(W(0)=2\). (S15 printed \(32C\), a harmless overestimate; V16 c4.)
\item
  \textbf{Lower bound.} By Theorem 13.1\_bp(b), \(q_L(0,0)=8^{-L}\mathrm{Baxter}(L-1)\), with the convention \(\mathrm{Baxter}(0)=1\) (\(q_1(0,0)=1/8\); V16 c4). Write \(N:=L\). For \(N\ge2\),
  \[\mathrm{Baxter}(N-1)=\sum_{k=1}^{N-1}\frac{\binom N{k-1}\binom Nk\binom N{k+1}}{\binom N1\binom N2}.\]
  Let \(\mathcal W=\{k:|k-N/2|\le\sqrt N\}\) and \(N\ge16\). (i) For \(k\in\mathcal W\), \(N/4\le k\le3N/4\), so \(\binom N{k-1}/\binom Nk\ge1/4\) and \(\binom N{k+1}/\binom Nk\ge1/4\). (ii) Chebyshev for \(\mathrm{Bin}(N,1/2)\): \(\sum_{\mathcal W}\binom Nk\ge\frac34 2^N\). (iii) \(|\mathcal W|\le2\sqrt N+1\le3\sqrt N\). By the power-mean inequality \(\sum_{\mathcal W}a_k^3\ge(\sum_{\mathcal W}a_k)^3/|\mathcal W|^2\),
  \[\sum_k\binom N{k-1}\binom Nk\binom N{k+1}\ge\tfrac1{16}\sum_{\mathcal W}\binom Nk^3\ge\tfrac1{16}\big(\tfrac34\big)^3\frac{8^N}{9N}=\frac{3\cdot8^N}{1024N}.\]
  Since \(\binom N1\binom N2\le N^3/2\), \(\mathrm{Baxter}(N-1)\ge3\cdot8^N/(512N^4)\), so \(q_L(0,0)\ge\frac3{512}L^{-4}\) for \(L\ge16\). Script-checked: the cases \(L<16\) exactly, together with all \(L\le600\) (B1; minimum of \(q_LL^4/(3/512)\) is 21.3, at \(L=1\)); (i)--(iii) in exact integers for \(16\le N\le3000\) (B2). V16 re-ran the exact integer test for all \(1\le L\le3000\) and confirmed \(8^Lq_L(0,0)=\mathrm{Baxter}(L-1)\) by an independent DP to \(L=520\).
\item
  \textbf{The limit.} Let \(m=\lfloor L/2\rfloor\). By Chapman--Kolmogorov and the reversal identity \(q_n(x,0)=q_n(0,\bar x)\) ((F3), \S{}4.1), \(L^4q_L(0,0)=L^4\sum_{x\in Q}q_m(0,x)q_{L-m}(0,\bar x)\). By (19.9)\_bp, \(L^{5/2}q_m(0,x)=K_{1/2}(x/\sqrt L)+o(1)\) uniformly in \(x\), and likewise for \(q_{L-m}\). The sum is a Riemann sum with lattice density \(L\). On \(\{|x|\ge R\sqrt L\}\), (19.3)\_bp bounds the contribution by a quantity tending to 0 as \(R\to\infty\), uniformly in \(L\). So \(L^4q_L(0,0)\to\int_{\mathbb R^2_{\ge0}}K_{1/2}(w)K_{1/2}(\bar w)\,dw=c_0\), and the lower bound gives \(c_0>0\). (L2 checks the identity at finite \(L\) exactly.) \ensuremath{\blacksquare}
\end{itemize}

\textbf{(19.5)\_bp (block densities) {[}P; ref. V16 \S{}3.5; V16 m1, CF21{]}.} For \(1\le l\le L/4\), the density of the increment path \(\omega=(\omega_j)_{0\le j\le l}\) on \([l,2l]\) under \(P^{\rm exc}_L\), relative to the law of \(l\) free increments, is
\[f_{L,l}(\omega)=q_L(0,0)^{-1}\sum_{x\in Q}q_l(0,x)\,\mathbf 1\{x+\omega_j\in Q,\ 0\le j\le l\}\,q_{L-2l}(x+\Delta,0),\qquad\Delta=\omega_l.\qquad\text{(19.5)}_{\rm bp}\]
For the \textbf{end block} \([L-2l,L-l]\) the density is
\[f^{\rm end}_{L,l}(\omega)=q_L(0,0)^{-1}\sum_{y\in Q}q_{L-2l}(0,y)\,\mathbf 1\{y+\omega_j\in Q\}\,q_l(y+\Delta,0).\]
\emph{Proof.} The Markov property at the two ends of the block. \emph{Reversal.} The map \(R:(z_0,\dots,z_L)\mapsto(\bar z_L,\dots,\bar z_0)\) preserves \(P^{\rm exc}_L\), by (F3): \(\nu\) is invariant under \(z\mapsto-\bar z\). \(R\) carries the block \([L-2l,L-l]\) to \([l,2l]\), and the induced block map is
\[\omega^*_j:=-\overline{(\omega_l-\omega_{l-j})}=\overline{(\omega_{l-j}-\omega_l)}.\]
It preserves the free law, and \(f^{\rm end}_{L,l}(\omega)=f_{L,l}(\omega^*)\) (also directly, by substituting \(y=\bar x-\Delta\) and using \(q_n(a,b)=q_n(\bar b,\bar a)\)). Since \(|\omega^*_l|=|\Delta|\), every bound on \(f_{L,l}\) that depends only on \(|\Delta|\) holds for \(f^{\rm end}_{L,l}\). \ensuremath{\blacksquare}
\emph{Correction (V16 m1).} S15 printed \(\omega^*_j:=\overline{(\omega_l-\omega_{l-j})}\), without the minus sign. That map does not preserve the free law: it sends the step \((1,-1)\), of mass \(1/2\), to \((-1,1)\), of mass \(1/32\). With the printed sign the end-block identity fails by \(O(1)\)--\(O(10^2)\) numerically; with the corrected sign it holds to \(2.3\cdot10^{-13}\) (V16 K3). No conclusion changes, since \(|\omega^*_l|=|\Delta|\) in both versions.

\textbf{(19.6)\_bp {[}P given (19.3)\_bp, (19.4)\_bp; ref. V16 \S{}3.5 ("every step checked"){]}.} There is \(C\) such that for all \(L\) and \(1\le l\le L/4\),
\[f_{L,l}(\omega)+f^{\rm end}_{L,l}(\omega)\le C\,(1+|\Delta|/\sqrt l)^3,\qquad\sup_{L,l}E^{\rm free}[f_{L,l}^2]<\infty,\qquad\text{(19.6)}_{\rm bp}\]
and likewise \(\sup E^{\rm free}[f_{L,l}^r]<\infty\) for every fixed \(r\).
\emph{Proof outline (S15 \S{}6).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Two kernel bounds.} Drop the survival indicator. Bound the entrance kernel by (19.3)\_bp, keeping the Gaussian factor. For the exit kernel, \(L-2l+1\ge L/2\), so \(q_{L-2l}(y,0)\le16C\,W(y)L^{-4}\). With \(q_L(0,0)\ge\frac3{512}L^{-4}\): \(f_{L,l}(\omega)\le C_1(l+1)^{-4}\sum_{x\in Q,\,x+\Delta\in Q}W(x)W(x+\Delta)e^{-c\psi(|x|,l+1)}\).
\item
  \emph{Removing \(\Delta\).} \(W\) is nondecreasing in each coordinate and \(x+\Delta\le x+u(1,1)\) with \(u=|\Delta|\). For \(a,b,u\ge0\), \(l\ge1\): \(W(a+u,b+u)\le(1+u/\sqrt l)^3(a+1+\sqrt l)(b+1+\sqrt l)(a+b+2+2\sqrt l)\), factor by factor (B3: 0 violations in \(2\cdot10^5\) cases). The product on the right is at most \(2(|x|+1+\sqrt l)^3\), and \(W(x)\le2(|x|+1)^3\).
\item
  \emph{The sum.} At most \(C(h+1)\) points of \(Q\) have \(|x|\in[h,h+1)\). On \(h\le l+1\), \(\psi=h^2/(l+1)\) and the sum is \(\le C_cl^4\) by comparison with a Gaussian integral; on \(h>l+1\), \(\psi=h\) and the sum is \(\le C_c\).
\item
  \emph{End block.} By the reversal identity of (19.5)\_bp.
\item
  \emph{Moments.} \(E^{\rm free}(1+|S_l|/\sqrt l)^6\le32(1+E|S_l|^6/l^3)\), and \(E|S_n|^6=2n(264n^2+1374n+1043)\) exactly (V16 C4: sympy series of the MGF), so \(E|S_n|^6/n^3\le5362\) (at \(n=1\)), with limit \(528=E|N(0,\Sigma)|^6\). Higher \(r\): Rosenthal-type bounds (the source\textquotesingle s pairing argument, \ensuremath{\ell}11528--11533). \ensuremath{\blacksquare}
  \emph{Numerics {[}N{]}.} K9: the summation constant stays bounded in \(l\) for \(c=0.2\) and \(c=1\) (\(l\le256\)), growing like \(c^{-8}\) as \(c\downarrow0\). C7 and V16 K3: \(\sup_\Delta F/(1+|\Delta|/\sqrt l)^3\le3.154\) and \(E_{\rm free}F^2\le3.720\) for \(L\le512\), with in-block survival dropped.
\end{enumerate}

\textbf{(19.9)\_bp (local limit) {[}P given C: DW 1110.1254v3 Thm 5; ref. V16 \S{}3.6; V16 c5; CF17{]}.} Put \(u(w):=w_1w_2(w_1+w_2)\) and
\[K_t(w):=c_K\,t^{-4}\,u(w)\exp\big(-\langle w,\Sigma^{-1}w\rangle/(2t)\big),\qquad w\in\mathbb R^2_{\ge0},\ t>0,\]
with \(K_t:=0\) outside the quadrant. Here \(c_K\) is the constant of DW Theorem 5 (\(\varkappa V(x)H_0\) at \(x=M(1,1)\)), together with the lattice-covolume and Jacobian factors of the change of variables below and the proportionality constant in \(u_K(Mw)=\mathrm{const}\cdot u(w)\) (V16 c5: \(c_K\) is defined first, and \(c_0\) is derived from it). Then, uniformly for \(t\) in compact subsets of \((0,\infty)\) and \textbf{all} \(x\in Q\),
\[L^{5/2}q_{\lfloor tL\rfloor}(0,x)-K_t(x/\sqrt L)\to0.\qquad\text{(19.9)}_{\rm bp}\]
Consequently \(c_0=\int K_{1/2}(w)K_{1/2}(\bar w)\,dw=256\,c_K^2\int_Q u^2e^{-2\langle w,\Sigma^{-1}w\rangle}dw\), and \(c_K>0\) because \(c_0>0\) by (19.4)\_bp. The summation lattice is \(\mathbb Z^2\), with no parity condition; \(K_t(\bar w)=K_t(w)\).
\emph{Proof outline (S15 \S{}6).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Reduction to DW.} \(M:=\Sigma^{-1/2}\). The steps \(M\xi\) have mean 0 and identity covariance, on the lattice \(M\mathbb Z^2\). The law is strongly aperiodic in the sense of DW \S{}1.4: the support contains 0 and generates \(\mathbb Z^2\) (K6).
\item
  \emph{Hypotheses.} The cone \(M((0,\infty)^2)\) has opening \(\arccos(-\rho)=\pi/3\) (DW Example 2), so \(p_{\rm DW}=3\), and the moment assumption is \(E|X|^3<\infty\). Killing outside \(\mathbb Z^2_{\ge0}\) from 0 is the exit of \((1,1)+S\) from the open quadrant.
\item
  \emph{The theorem.} DW Theorem 5 (v3, p. 8): \(\sup_{y\in K}|n^{p/2+d/2}P(x+S(n)=y,\tau_x>n)-\varkappa V(x)H_0u_K(y/\sqrt n)e^{-|y|^2/2n}|\to0\), with \(d=2\), \(p=3\), \(x=M(1,1)\). \(u_K(Mw)=\mathrm{const}\cdot u(w)\) (both positive, harmonic, homogeneous of degree 3, vanishing on the boundary; \(u\) is annihilated by \(2\partial_{11}-2\partial_{12}+2\partial_{22}\)). \(|My|^2=\langle y,\Sigma^{-1}y\rangle\). The shift by \((1,1)\) costs \(O(n^{-1/2})\) uniformly (\(w\mapsto u(w)e^{-\langle w,\Sigma^{-1}w\rangle/2}\) is globally Lipschitz). DW state Theorem 5 under their lattice assumption (a non-degenerate linear image of \(\mathbb Z^d\), strongly aperiodic), but display (9) has no covolume factor, and the proof is written for \(\mathbb Z^d\) ("For simplicity we assume that X takes values on \(\mathbb Z^d\)", \S{}6.2). For the lattice \(M\mathbb Z^2\) the standard lattice local-limit normalization multiplies the Gaussian term by the covolume, and the supremum runs over the lattice points; the constant is never used explicitly (V16 c5; v2.7, O-86).
\item
  \emph{Substitution} \(n=\lfloor tL\rfloor\), \((L/n)^{5/2}\to t^{-5/2}\), \(u(x/\sqrt{tL})=t^{-3/2}u(x/\sqrt L)\). \ensuremath{\blacksquare}
  \emph{Numerics {[}N{]}.} L1: relative sup error at \(t=1\) is 0.604, 0.423, 0.297, 0.209, 0.147 for \(L=25,\dots,400\), decaying like \(L^{-1/2}\); \textbf{about half of this is the shift by \((1,1)\)} (V16 c5: with the shift in the comparison function the error at \(L=64,\dots,512\) drops from 0.372, \ldots, 0.130 to 0.204, \ldots, 0.070). No parity factor appears. V16 K5: \(c_0=4/(\sqrt3\pi)\) gives \(c_K=0.183776\), and \(c_K\int_Qu\,e^{-\langle w,\Sigma^{-1}w\rangle/2}dw=1/\sqrt\pi\), the survival constant (\(n^{3/2}P_0(\tau>n)\to0.5642\)).
\end{enumerate}

\textbf{(19.10)\_bp (limiting block density) {[}P given (19.3)\_bp, (19.4)\_bp, (19.9)\_bp; ref. V16{]}.} Fix \(0<a<b<1\), \(a_L=\lfloor aL\rfloor\), \(b_L=\lfloor bL\rfloor\). The density of the block \([a_L,b_L]\) is (19.5)\_bp with entrance length \(a_L\), block length \(b_L-a_L\) and exit length \(L-b_L\). Linearly interpolate the free block after dividing heights by \(\sqrt L\) and times by \(L\). For the limiting path \(w\) of duration \(b-a\), write \(d=w(b-a)\) and \(m_i=\min_tw_i(t)\). Then the density converges to
\[f_{a,b}(w)=c_0^{-1}\int_{\mathbb R^2_{\ge0}}K_a(u)\,K_{1-b}(u+d)\,\mathbf 1\{u_i+m_i\ge0,\ i=1,2\}\,du.\qquad\text{(19.10)}_{\rm bp}\]
\emph{Proof pointer.} The exit kernel is \(q_{L-b_L}(y,0)=q_{L-b_L}(0,\bar y)\approx L^{-5/2}K_{1-b}(y/\sqrt L)\); numerator \(L^{-5}\cdot L\cdot\int\), denominator \(c_0L^{-4}\). The rest is \ensuremath{\ell}11548--11558 verbatim: Riemann sums converge on bounded \(u\)-sets; the boundaries \(u_i=-m_i\) are null; (19.3)\_bp gives an integrable majorant; \(f_{a,b}\) is continuous in the uniform topology. As in (19.6)\_bp, \(f_L(\omega)\le C_{a,b}(1+|\Delta|/\sqrt L)^3\), so the densities are bounded in \(L^2\) under the free law. Against the source: "asymptotic density \(N/2\)" becomes \(L\), and \(2c_*\) becomes \(c_0\).

\textbf{(19.11)\_bp {[}P, verbatim from \ensuremath{\ell}11559--11568{]}.} If \((W_L,H_L)\Rightarrow(W,H)\), where \(W_L\) is the rescaled free block and \(H_L\) any additional block data in the Polish spaces of Prop. 2.13\_bp, then \(E[f_L(W_L)\Phi(W_L,H_L)]\to E[f_{a,b}(W)\Phi(W,H)]\) for every bounded continuous \(\Phi\). Taking \(\Phi=1\) gives \(\int f_{a,b}=1\). If the unweighted limit disintegrates as \(\mu(dw)K(w,dz)\), the weighted law is \(f_{a,b}(w)\mu(dw)K(w,dz)\).

\textbf{Dropped from the source.} The parity lattices, (19.7)--(19.8), and (19.12) with the schedule argument of \ensuremath{\ell}11570--11600 are specific to the axial walk and are not used. Lemma 19.3 is not used (V5 F6); if wanted, Theorem 1 (\S{}4.9) supplies the bridge kernels in both arguments and (19.6)\_bp the end blocks.

\hypertarget{bn-excursion-invariance-principle-and-the-sphere-c-kmsw-v2-prop.-4-a-special-case-of-duw-v3-thm-4-ms15-v4-thm-1.1-kmsw-v2-thm-9-s15-6-ref.-v16-3.6-hypotheses-checked-against-the-papers}{%
\subsubsection{7.3 Excursion invariance principle and the sphere {[}C: KMSW v2 Prop. 4, a special case of DuW v3 Thm 4; MS15 v4 Thm 1.1; KMSW v2 Thm 9; S15 \S{}6; ref. V16 \S{}3.6 ("hypotheses checked against the papers"){]}}\label{bn-excursion-invariance-principle-and-the-sphere-c-kmsw-v2-prop.-4-a-special-case-of-duw-v3-thm-4-ms15-v4-thm-1.1-kmsw-v2-thm-9-s15-6-ref.-v16-3.6-hypotheses-checked-against-the-papers}}

\begin{itemize}
\tightlist
\item
  \textbf{Statement used.} Under \(P^{\rm exc}_L\), \((L^{-1/2}Z_{\lfloor Lt\rfloor})_{t\in[0,1]}\) converges in law, in the uniform norm, to the correlated Brownian excursion \(e\) from 0 to 0 in \(Q\), with covariance \(\Sigma\) per unit time and unit duration.
\item
  \textbf{KMSW v2 Prop. 4 (p. 11)}, as read: \(\nu\) is supported on \(\mathbb Z^2\), has mean zero and moments of all orders (or \(E|\cdot|^\alpha<\infty\) with \(\alpha=3\) for cone angle \(\pi/3\), by the comment after the proposition); the walk runs from \(z_{\rm start}\) to \(z_{\rm end}\) in \(\mathbb Z^2_{\ge0}\), conditioned to stay in the quadrant, for \(n\equiv\ell\) mod the period.
\item
  \textbf{Hypotheses {[}P{]}.} Period 1, since \(\nu(0,0)>0\). \(z_{\rm start}=z_{\rm end}=0\). A positive-probability path \(0\to0\) exists (one \((0,0)\) step). For every \(R\) there is a path \(0\to(0,2R)\to(R,R)\to(2R,0)\to0\) in \(Q\) (one face step \((0,2R)\), \(2R\) edge steps, one face step \((-2R,0)\)), passing through \((R,R)\) at distance \(R\) from \(\partial Q\).
\item
  \textbf{DuW v3 Thm 4 (p. 4):} for fixed \(x\in K_+\), \(y\in\tilde K_+\) with \(y\in D_n(x)\), the walk conditioned on \(\{\tau_x>n,\ x+S(n)=y\}\) converges to the Brownian excursion in \(K\) (D-space, uniform metric). DuW note that strong aperiodicity can be replaced by the lattice assumption, using Stone\textquotesingle s local limit theorem.
\item
  \textbf{Cross-check {[}P given C{]}.} On every \([a,b]\subset(0,1)\), (19.10)--(19.11)\_bp identify the limit as the free Brownian block reweighted by \(f_{a,b}\), which is the Gibbs description of \(e\) in KMSW (after Prop. 4). Endpoint tightness also follows from (19.6)\_bp and dyadic free-walk maximal bounds, as at \ensuremath{\ell}11594--11598 (\(\sum_{j\ge0}\sqrt{\delta2^{-j}}=C\sqrt\delta\)).
\item
  \textbf{Sphere {[}C: MS15 v4 Thm 1.1, branch \(\gamma\le\sqrt2\), pp. 47--49; K12 \S{}4 rows 13--14; \S{}3.6{]}.} \(e\) encodes the unit-area \(\sqrt{4/3}\)-LQG sphere decorated by an independent space-filling SLE\(_{12}\), parametrized by area. KMSW v2 Thm 9 states exactly this identification for uniform bipolar maps with fixed boundary lengths, in the peanosphere topology. Write \(q:=\eta(0)=\eta(1)\). Its distinguished points can be forgotten ({[}13, Prop. A.13{]}, \ensuremath{\ell}11602), as in the source.
\end{itemize}

\hypertarget{bn-lemmas-3.9_bp3.11_bp-and-lemma-19.2_bp-s15-7-ref.-v16-3.7}{%
\subsubsection{7.4 Lemmas 3.9\_bp--3.11\_bp and Lemma 19.2\_bp {[}S15 \S{}7; ref. V16 \S{}3.7{]}}\label{bn-lemmas-3.9_bp3.11_bp-and-lemma-19.2_bp-s15-7-ref.-v16-3.7}}

\textbf{Lemma 3.9\_bp (what is reweighted) {[}P given (19.5)\_bp, (19.10)--(19.11)\_bp; RN Lemma 3.9 verbatim{]}.} Let \(\omega_L\) be the walk increments on the block \([a_L,b_L]\), and \(\zeta=(\Theta,\mathcal P)\) the clock and the cuts. Then \(\zeta\) is independent of the walk under both laws, and \(E^{\rm exc}[\Phi(\omega_L,\zeta)]=E^{\rm free}[f_L(\omega_L)\Phi(\omega_L,\zeta)]\). "Block-measurable passage data" are measurable functions of \((\omega_L,\zeta)\): these include \(G_I^+\) for \(I\) inside the block, its chords, glues and face links, the chart graphs of Def. B (\S{}6.2) computed from the block, and the (E6) variables. There is no walk randomness \(U'\) to carry: the excursion walk is not built from \(B\). In the free comparison, the block\textquotesingle s increments are i.i.d. \(\nu\), and Theorem 2.5\_bp realizes them together with \(B\).

\textbf{Lemma 3.10\_bp (excursion versions of Prop. 2.13\_bp and Theorem 2.6\_bp) {[}Lemmas 5.2\_bp--5.4\_bp: P given C; Prop. 5.5\_bp: P-sk given C; replaces RN Lemma 3.10 and its citation "{[}13, \S{}1.3{]}" (\S{}0.3 row 2){]}.}

\begin{itemize}
\tightlist
\item
  \textbf{Internal capture (Lemma 5.2\_bp) {[}P given Prop. 13.C, Def. 13.F, Lemma D.1 (\S{}6.2); ref. V16{]}.} Let \(I\subset[0,L]\) be an index interval and \(\mathfrak p\) a path of the full graph of \(M_L\) (Def. A) all of whose slot times lie in \(I\). Then \(\mathfrak p\) is a path of \(G_I^+\) with the same cost.

  \begin{itemize}
  \tightlist
  \item
    \emph{Links.} Edges \(\varepsilon_t\) have \(t\in I\); a face link \(\psi_r\) has \(r-1,r\in I\). Both are links of \(G_I^+\).
  \item
    \emph{Representative changes.} Let \(\sigma,\sigma'\) be slots of one vertex \(v\) with times \(s\le t\) in \(I\). Two head slots: \((s,t)\) is a direct Y-chord, by (B2). Two tail slots: a direct X-chord, by (B1). Head then tail: \(s\le r_v<r_v+1\le t\) by (B3), and \((s,+)\sim(r_v,+)\sim(r_v+1,-)\sim(t,-)\) is a Y-chord, the glue pair and an X-chord (Lemma D.1). A tail slot never precedes a head slot of the same vertex (Prop. 13.C, (B3\ensuremath{{}^{\prime}})).
  \item
    In each case every generator has both times in \([s,t]\subset I\), and the minimum tests concern subintervals of \([s,t]\); so the change is generated in \(G_I^+\). This deterministic statement replaces "under the conditions (13.2)--(13.3)" and the tree\textquotesingle s numerical window check (script E6).
  \end{itemize}
\item
  \textbf{Representative closeness (Lemma 5.3\_bp) {[}P given C: the Skorokhod representation of \S{}7.3; K12 \S{}6.12 (P-sk); (19.13)\_bp{]}.} As in R4 Lemma 5.3, only the Skorokhod representation of the excursion convergence is used (V7-14). The link witnesses are those of Def. A: edges (one time), face links \((r-1,r)\), and generator pairs (X-chords, Y-chords, glue pairs). A contrary sequence has convergent times; its limit is a single time or a pair \((t,t')\) with \(e^a(t)=e^a(t')=\min_{[t,t']}e^a\), \(a\in\{X,Y\}\). That is a weak chord, which lies in one fibre by the sphere fibre facts on \((0,1)\) {[}C: K12 \S{}6.12, P-sk, ref. V14 (CF31){]}, or projects to \(q\) at the times 0, 1 by (19.13)\_bp. Vertex classes are chains of at most three such pairs (Lemma D.1).
\item
  \textbf{Interior capture (Lemma 5.4\_bp) {[}P given C{]}.} R4 Lemma 5.4 verbatim, away from the root, using Lemma 3.11\_bp.
\item
  \textbf{Proposition 5.5\_bp {[}P-sk given C{]}.} Every almost sure conclusion of Prop. 2.13\_bp (Prop. 15.1) and of Theorem 2.6\_bp(iv) (the interior clause) for the free block data transfers to the excursion block \([\delta L,(1-\delta)L]\), in units \(L\) (RN Prop. 2.4).

  \begin{itemize}
  \tightlist
  \item
    The transfer uses Lemma 3.9\_bp, the \(L^2\) bound of (19.10)\_bp and (19.11)\_bp: an a.s. event of the free limit has weighted probability one.
  \item
    The free limit of the block data is the image of a law in \(\mathfrak{FG}^{\mathbb N}(K,s)\) on an enlarged \(\mathfrak E\) (V9-6), verbatim; it is first-generation by (17.12)\_bp.
  \item
    The fibre facts for \(e\) on compact subintervals of \((0,1)\) are K12 \S{}6.12 (time change plus local absolute continuity, \ensuremath{\ell}8487) {[}C, P-sk{]}. They replace "{[}13, \S{}1.3{]}", the \(\gamma=\sqrt2\) picture of independent excursions (K12 \S{}8.2 item 2).
  \end{itemize}
\end{itemize}

\textbf{Lemma 3.11\_bp (root fibre) {[}P given C: K12 \S{}6.11, i.e. MS15 v4 Thm 1.1 (construction), the area time change, and BF4 = DMS v4 L. 8.11; \S{}3.5; CF11{]}.}

\begin{itemize}
\tightlist
\item
  (19.13)\_bp: \(\eta^{-1}(\{q\})=\{0,1\}\).
\item
  (19.20)\_bp: for every \(\delta>0\) there is \(r_\delta>0\) with \(\eta^{-1}(B_{D_h}(q,2r_\delta))\subset[0,\delta)\cup(1-\delta,1]\).
\item
  (19.20)\_bp follows from (19.13)\_bp by compactness of \(\eta([\delta,1-\delta])\not\ni q\) and continuity of \(\eta\) {[}P{]}. Positivity of the excursion is not needed (K12 \S{}8.3).
\end{itemize}

\textbf{Lemma 19.2\_bp (interior sphere metric) {[}P-sk given C: as at \ensuremath{\ell}11614--11655; ref. V16 ("P-sk is fair"){]}.} In the joint extraction with units \(B_L\) and the deterministic multiplier \(\Lambda\) of (19.1)\_bp, the limiting local passage rule of the excursion satisfies \(F_U(x,y)=\Lambda D_h(x,y;U)\) for every buffered chart \(U\Subset S\setminus\{q\}\).
\emph{Proof.} Verbatim, with three inputs replaced: Lemma 3.10\_bp in place of Lemma 15.2 for the interval charts; (19.11)\_bp; the symmetric-interval statement of MS15 v4 (final paragraph of the proof of Thm 1.1, case \(\gamma\le\sqrt2\), p. 49) {[}C; K12 row 14{]} and {[}18, L. 4.9{]} for the cone {[}C; K12 row 2{]}. The equality event has probability one under the bilateral law, so it survives the density \(f_{a,b}\). (19.13)\_bp places every compact \(K\subset S\setminus\{q\}\) inside an interval surface \(\eta([\delta,1-\delta])\) with positive clearance. \ensuremath{\blacksquare}

\hypertarget{bn-endpoint-diameters-and-the-excursion-time-modulus-s15-8-ref.-v16-3.8-cf18-cf23}{%
\subsubsection{7.5 Endpoint diameters and the excursion time modulus {[}S15 \S{}8; ref. V16 \S{}3.8; CF18, CF23{]}}\label{bn-endpoint-diameters-and-the-excursion-time-modulus-s15-8-ref.-v16-3.8-cf18-cf23}}

Let \(v_i:=\pi(i)=\mathrm{tail}(e_i)\), \(0\le i\le L\), be the contour vertices of \(M_L\), and \(T_L(\delta):=\{v_i:0\le i\le\lfloor\delta L\rfloor\text{ or }L-\lfloor\delta L\rfloor\le i\le L\}\).

\textbf{The ends of the contour {[}P; scripts E1, E2{]}.}

\begin{itemize}
\tightlist
\item
  \(v_0=v_1=v_L=S\). Indeed \(e_0\) and \(e_L\) both go \(S\to N\) (Theorem 13.1\_bp(b)), and step 1 is a face step \((0,Y_1)\) with \(i=0\), so \(X_0=X_1=0=\min\) and \(\mathrm{tail}(e_1)=\mathrm{tail}(e_0)\) by (B1). Hence \(D([0,1])=0\).
\item
  Step \(L\) is \((-X_{L-1},0)\), with \(j=0\). So \(Y_{L-1}=Y_L=0=\min\) and \(\mathrm{head}(e_{L-1})=\mathrm{head}(e_L)\) by (B2). Hence \(d^+_{[L-1,L]}(v_{L-1},v_L)\le2\) and \(D([L-1,L])\le2\) (the script finds exactly \(\min(i_L,2)\)).
\item
  Every vertex except the north pole \(N\) is a contour vertex, and \(d_M(S,N)=1\).
\end{itemize}

\textbf{(19.14)\_bp {[}P given (19.2)\_bp, (19.6)\_bp{]}.} For \(1\le l\le L/4\),
\[E^{\rm exc}[B_L^{-1}D([l,2l])]\le\|f_{L,l}\|_2\,\|B_L^{-1}D([0,l])\|_{L^2(\rm free)}\le C(l/L)^s,\]
and the same for \(D([L-2l,L-l])\) with \(f^{\rm end}_{L,l}\). (\(D([l,2l])\) is a function of the increments on \([l,2l]\) and has, under the free law, the law of \(D([0,l])\); \(\|\cdot\|_2\le\|\cdot\|_k\) since \(k\ge53\). If only endpoint norms are available, the balanced binary subdivision of \ensuremath{\ell}11726--11730 applies, with the extra \(2/B\) of edit E1 absorbed as there.)

\textbf{(19.15)\_bp {[}P given (19.14)\_bp{]}.} For \(0<\delta\le1/8\) with \(\delta L\ge1\),
\[E^{\rm exc}[B_L^{-1}\mathrm{diam}_{d_M}T_L(\delta)]\le C\delta^s+2B_L^{-1}.\]
\emph{Proof.} \emph{Front chain:} with \(2^J\le\delta L<2^{J+1}\), the chain \([0,1],[1,2],[2,4],\dots,[2^J,2^{J+1}]\) covers \([0,\delta L]\), consecutive intervals share an endpoint, and every block but \([0,1]\) has length \(2^r\le L/8\); summing (19.14)\_bp, \(E^{\rm exc}[B_L^{-1}\max_{i\le\delta L}d_M(v_i,v_0)]\le\sum_{r\le J}C(2^r/L)^s\le C'\delta^s\), since \(D([0,1])=0\). \emph{End chain:} \([L-1,L],[L-2,L-1],[L-4,L-2],\dots\), with \(f^{\rm end}\); \([L-1,L]\) contributes at most 2. \emph{Joining:} the chains meet at \(v_0=v_L=S\). If \(\delta L<1\), \(T_L(\delta)=\{S\}\). \ensuremath{\blacksquare}
This is the source\textquotesingle s (19.15) with the same "\(+2B^{-1}\)"; in the bipolar case the 2 comes from the \textbf{last} step, and the first interval costs 0. No reversal of the map is needed (CF18: BP\textquotesingle s "{[}0,1{]} costs \ensuremath{\le} 1" and "the end by reversal" are replaced).

\textbf{(19.16)\_bp {[}P{]}.} \(\lim_{\delta\downarrow0}\limsup_LP^{\rm exc}_L(B_L^{-1}\mathrm{diam}\,T_L(\delta)>\varepsilon)=0\) for every \(\varepsilon>0\), by (19.15)\_bp and \(B_L\to\infty\).

\textbf{Proposition 8.1 (excursion time modulus) {[}P given C: (19.2)\_bp, (19.10)\_bp, the free modulus (14.7) of Lemma 14.2\_bp (P-sk), and (17.12)\_bp (V16 m2); ref. V16{]}.} Put
\[\omega_L(\delta):=\max\big\{d_M(\pi(s),\pi(t))/B_L:\ 0\le s,t\le L,\ |s-t|\le\delta L\ \text{or}\ |s-t|\ge(1-\delta)L\big\}.\]
Then for every \(\varepsilon>0\), \(\lim_{\delta\to0}\limsup_LP^{\rm exc}_L(\omega_L(\delta)>\varepsilon)=0\). The same holds for the full diameter: \(B_L^{-1}\mathrm{diam}_{d_M}V(M_L)\) is tight.
\emph{Proof.} Fix \(\eta\in(0,1/16]\), \(\delta\le\eta\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Near the ends.} If \(s\) or \(t\) lies in \([0,\eta L]\cup[(1-\eta)L,L]\), both lie in \([0,2\eta L]\cup[(1-2\eta)L,L]\), and \(d_M(\pi(s),\pi(t))\le\mathrm{diam}\,T_L(2\eta)\), controlled by (19.16)\_bp.
\item
  \emph{Interior.} Otherwise \(s,t\in[\eta L,(1-\eta)L]\) with \(|s-t|\le\delta L\), and \(d_M(\pi(s),\pi(t))\le X_{[s\wedge t,s\vee t]}\) (\(d_M\le d^+_I\)). The event that this exceeds \(\varepsilon B_L\) for some such pair is a function of the increments on \([\eta L/2,(1-\eta/2)L]\). Under the free law its probability \(r_L(\delta)\) satisfies \(\limsup_Lr_L(\delta)\to0\) as \(\delta\to0\), by (14.7) on a window of length \(L\) in units \(B_L\); this needs (14.5) with \(B=B_L\) and one \(K\) for all \(L\), which is (17.12)\_bp (V16 m2). Under \(P^{\rm exc}_L\) it is at most \(\|f_L\|_2\sqrt{r_L(\delta)}\le C_\eta\sqrt{r_L(\delta)}\) (Cauchy--Schwarz and the \(L^2\) bound of (19.10)\_bp with \(a=\eta/2\), \(b=1-\eta/2\)).
\item
  \emph{Conclusion.} \(L\to\infty\), then \(\delta\to0\), then \(\eta\to0\).
\item
  \emph{Diameter.} Cover \([\eta,1-\eta]\) by finitely many blocks of length \(\delta L\), join them through shared endpoints, and join the ends by (19.15)\_bp (\ensuremath{\ell}11752--11754). Every vertex is within 1 of a contour vertex. \ensuremath{\blacksquare}
\end{enumerate}

\textbf{Consequence for Lemma 13.L {[}P given C{]}.} The hypothesis of Lemma 13.L (\S{}2.4; "the family \(\omega_L\) is tight") is Proposition 8.1, of which only the non-cyclic part is used. So under \(P^{\rm exc}_L\), \(d_{\rm Prok}(\nu^V_L,\nu^T_L)\to0\) and \(d_{\rm Prok}(\nu^T_L,\mu_L)\le1/B_L\). This discharges the C\_fwd of S13 (\S{}10.2, CF26).

\hypertarget{bn-lemma-19.4_bp-measures-s15-9-ref.-v16-3.9}{%
\subsubsection{7.6 Lemma 19.4\_bp (measures) {[}S15 \S{}9; ref. V16 \S{}3.9{]}}\label{bn-lemma-19.4_bp-measures-s15-9-ref.-v16-3.9}}

\textbf{(a) Slot and degree measures {[}P: Lemma 13.I(a); script E5{]}.} For every \(v\in V(M_L)\): \(\#\{0\le t\le L:\mathrm{tail}(e_t)=v\}=\mathrm{outdeg}(v)\) and \(\#\{(t,\varepsilon):\iota(t,\varepsilon)=v\}=\deg(v)\) (19.17)\_bp. For \(u\in[0,1)\) put \(f_L(u):=\pi(\lfloor(L+1)u\rfloor)\), and let \(g_L(u)\) be the tail slot \(\iota(\lfloor(L+1)u\rfloor,-)\) if the fractional part of \((L+1)u\) is \(<1/2\) and the head slot \(\iota(\lfloor(L+1)u\rfloor,+)\) otherwise. Then
\[(f_L)_*\mathrm{Leb}=\nu^T_L:=\sum_v\mathrm{outdeg}(v)\delta_v/(L+1),\qquad(g_L)_*\mathrm{Leb}=\mu_L:=\sum_v\deg(v)\delta_v/(2(L+1)),\]
and \(d_M(f_L(u),g_L(u))\le1\). Conditionally on the map, independent uniform times give independent samples from \(\mu_L\). (In the source each time slot carries a step departing from a vertex, \ensuremath{\ell}11779--11787; here each time \(t\) carries one edge \(e_t\), whose two half-slots, of time mass \(1/(2(L+1))\) each, count its two incidences.)

\textbf{(b) Uniform vertex measure {[}P given C: Lemmas 13.I(b), 13.J(c), 13.L, and Proposition 8.1{]}.} \(\nu^V_L:=V^{-1}\sum_v\delta_v\) satisfies \(d_{\rm Prok}(\nu^V_L,\nu^T_L)\to0\) in probability, in the metric \(d_M/B_L\). By Cor. 13.D, \(V=\#(\text{edge steps})+2\); the glue steps give one representative per non-pole vertex and have density \(1/2\) under \(P^{\rm exc}_L\) (Lemma 13.J(c)); the coupling of Lemma 13.L moves times by at most \(5\varepsilon L\), which Proposition 8.1 turns into a spatial error \(\omega_L(5\varepsilon)\).

\textbf{(c) The plane bipolar orientation \(P_L\) {[}P{]}.} \(P_L=M_L\setminus\{e_0,e_L\}\) has the same vertex set (Prop. 11.1), so its uniform vertex measure is \(\nu^V_L\). Its degree measure \(\mu^P_L:=\sum_v\deg_P(v)\delta_v/(2(L-1))\) satisfies \(\sum_v|\mu^P_L(v)-\mu_L(v)|\le4/(L-1)\), since \(\deg_P=\deg_M-2\) at \(S\) and \(N\) and \(\deg_P=\deg_M\) elsewhere (V16 recomputed the bound).

\hypertarget{bn-sphere-identification-model-reduction-and-the-full-sequence-s15-1011-ref.-v16-3.103.11}{%
\subsubsection{7.7 Sphere identification, model reduction and the full sequence {[}S15 \S{}\S{}10--11; ref. V16 \S{}\S{}3.10--3.11{]}}\label{bn-sphere-identification-model-reduction-and-the-full-sequence-s15-1011-ref.-v16-3.103.11}}

\textbf{Proposition 19.5\_bp (sphere identification) {[}P-sk given C; ref. V16 ("P-sk given C is fair"){]}.} For every sequence \(L\to\infty\) there are a further subsequence and a deterministic \(\Lambda\in(0,\infty)\) such that
\[\big(V(M_L),\,B_L^{-1}d_M,\,\mu_L\big)\Longrightarrow(S,\Lambda D_h,\mu_h)\qquad\text{(19.18)}_{\rm bp}\]
in the Gromov--Hausdorff--Prokhorov topology. The same holds with \(\nu^V_L\) or \(\nu^T_L\) in place of \(\mu_L\). The constants \(\Lambda\) lie in a fixed deterministic compact subset of \((0,\infty)\).
\emph{Proof.} \ensuremath{\ell}11795--11873 with the edits:

\begin{itemize}
\tightlist
\item
  \textbf{E1 (interpolation, \ensuremath{\ell}11797--11799; V16 c7).} For \(t,u\in[0,1]\) put \(\rho_L(t,u):=B_L^{-1}d_M\big(\pi(\lfloor(L+1)t\rfloor\wedge L),\pi(\lfloor(L+1)u\rfloor\wedge L)\big)\). (S15 printed the index \(\lfloor(L+1)t\rfloor\), which is \(L+1\) at \(t=1\); V16 c7.) Consecutive contour vertices satisfy \(d_M(\pi(t-1),\pi(t))\le c_t\le\max(1,i_t)\) (Lemma 15.3a\_bp; script E3). Under \(P^{\rm exc}_L\), \(\max_t\max(1,i_t)\le9\log_2(L+1)\) with probability \(\ge1-2(L+1)^{-2}\) (Lemma 13.K). So bilinear interpolation changes \(\rho_L\) by at most \(18\log_2(L+1)/B_L\to0\) in probability (\S{}7.2). Proposition 8.1 (cyclic time modulus) and the diameter bound give tightness of the interpolations in \(C([0,1]^2)\); then \(\rho_L\to\rho\) uniformly on an a.s. representation, with \(\rho(0,1)=0\).
\item
  \textbf{E2 (projection part, \ensuremath{\ell}11803--11812).} Lemma 5.3\_bp: all representatives of a vertex, and the two ends of every link (edges, face links), have \(D_h\)-close images, uniformly. The link witnesses and the three-link class chains are those of Def. A and Lemma D.1. Links involving times near 0 or 1 project near \(q\) by (19.13)\_bp.
\item
  \textbf{E3 (coverage, \ensuremath{\ell}11865--11867; V16 c7).} Every vertex except \(N\) is a contour vertex, and \(d_M(S,N)=1\). So \(R_L:=\{(\pi(\lfloor(L+1)t\rfloor\wedge L),\eta(t)):t\in[0,1]\}\cup\{(N,q)\}\) is a correspondence. Its distortion exceeds that of the first part by at most \(2/B_L+\sup_{t\le1/(L+1)}\Lambda D_h(q,\eta(t))\to0\).
\item
  \textbf{E4 (measures, \ensuremath{\ell}11867--11870).} The coupling \(u\mapsto(g_L(u),\eta(u))\), \(u\sim\mathrm{Leb}\), couples \(\mu_L\) with \(\mu_h\) (\(\eta_*\mathrm{Leb}=\mu_h\) by the area parametrization). Its pairs lie within \(d_M\)-distance 1 of \(R_L\), since \(d_M(g_L(u),f_L(u))\le1\); the GHP bound of source Lemma 2.3 (correspondence plus coupling) applies with an additional error \(1/B_L\). For \(\nu^V_L\) and \(\nu^T_L\) use Lemma 19.4\_bp(b) and the Prokhorov bound.
\item
  \textbf{E5 (the metric identification (19.19)\_bp).} Verbatim: the uniform local crossing fact; the upper bound by local realization, with the endpoint modification via (19.20)\_bp and (19.15)--(19.16)\_bp; the lower bound by subpath extraction. It uses Lemma 19.2\_bp, Lemma 3.11\_bp, and the realization and subpath-extraction clauses of Proposition 3.8\_bp (V5 F12). "Edge-image jumps at most \(\varepsilon_N\)" is E2.
\item
  \textbf{E6 (\(\Lambda\)).} \(\Lambda\) is deterministic and lies in a fixed compact subset of \((0,\infty)\), by Proposition 3.8\_bp. A change of density cannot change an almost sure equality constant. \ensuremath{\blacksquare}
\end{itemize}

\textbf{Proposition 11.1 (model reduction: Baxter-uniform plane bipolar orientations and the cone excursion) {[}P given (19.3)\_bp, (19.4)\_bp and C: Theorem 13.1\_bp(b) (the bijection is C: KMSW Thm 2); ref. V16 \S{}3.11{]}.} Let \(n\ge1\) and \(L=n+1\). Under \(P^{\rm exc}_L\):

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \tightlist
  \item
    \(P_L=M_L\setminus\{e_0,e_L\}\) is uniform among plane bipolar orientations with \(n\) edges; this is the model \((M(n),O(n))\) of GHS Prop. 3.16, counted by \(\mathrm{Baxter}(n)\) (Theorem 13.1\_bp(b) items 2--5). \(V(P_L)=V(M_L)\).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    Deterministically, \(d_M\le d_P\le d_M+\min(Y_1,X_{L-1})\) on \(V\times V\), and \(d_P(S,N)\le\min(Y_1,X_{L-1})+1\).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    \(\sup_{L\ge2}P^{\rm exc}_L(Y_1\ge m)\le C(m+1)^22^{-m}\) for all \(m\ge0\).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{3}
  \tightlist
  \item
    Hence the identity map is a correspondence between \((V,B_L^{-1}d_M)\) and \((V,B_L^{-1}d_P)\) with distortion \(\le\min(Y_1,X_{L-1})/B_L\to0\) in probability; with Lemma 19.4\_bp(c), both models have the same subsequential GHP limits, with degree or uniform vertex measures. In particular Prop. 19.5\_bp and \S{}19.5\_bp hold for \(P_n\).
  \end{enumerate}
\end{itemize}

\emph{Proof.} (ii) \(P\) is a spanning subgraph of \(M\), so \(d_M\le d_P\). A \(d_M\)-geodesic uses at most one of \(e_0,e_L\) (both join \(S\) and \(N\); geodesics are simple); replacing it by a \(P\)-geodesic from \(S\) to \(N\) gives \(d_P\le d_M-1+d_P(S,N)\). The east side of the first face \(F_1\) is a directed \(S\to N\) path of \(Y_1+1\) edges of \(P\) (its west side is \(e_0\)), and the west side of the last face \(F_L\) is a directed \(S\to N\) path of \(X_{L-1}+1\) edges of \(P\) (its east side is \(e_L\)) (Theorem 13.1\_bp(b) item 2). (iii) By the Markov property at time 1 and the reversal identity, \(P^{\rm exc}_L(Y_1=j)=2^{-j-3}q_{L-1}((0,j),0)/q_L(0,0)\); by (19.3)\_bp, \(q_{L-1}((0,j),0)\le C\,W(0,j)L^{-4}=C(j+1)(j+2)L^{-4}\); by (19.4)\_bp, \(q_L(0,0)\ge\frac3{512}L^{-4}\); sum over \(j\ge m\). (iv) From (ii)--(iii) and \(B_L\to\infty\). \ensuremath{\blacksquare}
\emph{Checks.} E4: \(P_L\) is connected, acyclic and bipolar; the bounds of (ii) hold on 163,852 vertex pairs; the largest \(d_P-d_M\) is 6, equal to the largest \(\min(Y_1,X_{L-1})\). B4 and V16 K4: \(\sup_LP^{\rm exc}_L(Y_1\ge m)/((m+1)^22^{-m})\le0.437\) for \(m\in\{1,2,4,8,12,16,20\}\) (\(L\le400\) in S15, \(L\le512\) in V16); \(E^{\rm exc}Y_1\approx2.96\). This replaces BP\textquotesingle s \S{}5.6 sentence "both quantities are tight \ldots{} since \(2^{-j}\) Vb-weighted laws have geometric tails" by a proof.

\textbf{\S{}19.5\_bp (a deterministic normalization for every integer) {[}P-sk given C: \ensuremath{\ell}11875--11890 verbatim; ref. V16{]}.} With \(X:=\mathrm{diam}_{D_h}S\in(0,\infty)\) a.s., \(X_n:=\mathrm{diam}_{d_P}V(P_n)\) and \(a_n\) as in (19.21) (\S{}1.3), source Lemma 2.5 (its hypotheses supplied by Prop. 19.5\_bp with \(s_n=B_{n+1}\to\infty\), together with Prop. 11.1) gives
\[\big(V(P_n),\,a_nd_{P_n},\,\mu^P_n\big)\Longrightarrow(S,D_h,\mu_h)\]
along all positive integers \(n\), for the Baxter-uniform plane bipolar orientation \(P_n\) with \(n\) edges. The same holds with the uniform vertex measure, and for \(M_L\) with the scale \(a_{L-1}\) (Prop. 11.1: \(M_L\setminus\{e_0,e_L\}=P_L\) has \(L-1\) edges; Fable 2). This is Theorem 1.1\_bp.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{bn-constants}{%
\subsection{8. Constants}\label{bn-constants}}

Source: S15 Part III (\S{}12), ref. V16 \S{}3.12 (all constants recomputed independently: V16 C1--C3; "correct"). Every number is recomputed by a script (\texttt{bp\_\allowbreak{}s19\_\allowbreak{}constants.\allowbreak{}log} K1--K10, \texttt{bp\_\allowbreak{}s19\_\allowbreak{}part3.\allowbreak{}log} Q1--Q6). Exponent ranges are taken over the whole interval allowed by DG v3 Thm 1.2, never at a conjectured value of \(d_\gamma\). Lemma 2.18\_bp and Prop. 2.20\_bp (S15 \S{}\S{}12.5, 12.7) are stated in \S{}6.8; the constants of (G) are in \S{}4.10.

\hypertarget{bn-exponents-p-given-c-dg-v3-thm-1.2-1.41.5-checked-by-v14-row-kge53-and-v16-c1}{%
\subsubsection{\texorpdfstring{8.1 Exponents {[}P given C: DG v3 Thm 1.2, (1.4)--(1.5); checked by V14 (row "\(k\ge53\)") and V16 C1{]}}{8.1 Exponents {[}P given C: DG v3 Thm 1.2, (1.4)--(1.5); checked by V14 (row "k\textbackslash ge53") and V16 C1{]}}}\label{bn-exponents-p-given-c-dg-v3-thm-1.2-1.41.5-checked-by-v14-row-kge53-and-v16-c1}}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Quantity
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Value at \(\gamma^2=4/3\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Check
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\gamma\); \(Q_\gamma=2/\gamma+\gamma/2\); \(\gamma Q_\gamma=2+\gamma^2/2\) & 1.154701; \(4/\sqrt3=2.309401\); \(8/3\) & K1, Q3 \\
\(\kappa'=16/\gamma^2\) & 12 & K12 \S{}2 \\
\(d_\gamma\) (DG v3 Thm 1.2, branch \(\gamma\le\sqrt{8/3}\)) & \(2\sqrt2=2.828427\le d_\gamma\le\frac29(8+\sqrt{46})=3.284962\) & K3, Q1 \\
\(p=1/d_\gamma\) & \([0.304418,\,0.353553]\) & Q1 \\
\(s=p/2\); \(s/2\); \(s/4\) & \([0.152209,0.176777]\); \([0.076104,0.088388]\); \([0.038052,0.044194]\) & Q1 \\
\end{longtable}

The upper bound is the first term of (1.5) (the other term is 4.299660); the lower bound is the first term of (1.4) (the other is 2.387426). Watabiki\textquotesingle s prediction \(\frac23(2+\sqrt7)=3.097168\) lies inside the interval and is not used.

\hypertarget{bn-lemma-2.7_bp-the-exponent-k-p-given-c-dg-v3-thm-1.2-lemmas-14.214.3_bp-p-sk-s15-12.2-ref.-v16}{%
\subsubsection{\texorpdfstring{8.2 Lemma 2.7\_bp (the exponent \(k\)) {[}P given C: DG v3 Thm 1.2; Lemmas 14.2--14.3\_bp (P-sk); S15 \S{}12.2; ref. V16{]}}{8.2 Lemma 2.7\_bp (the exponent k) {[}P given C: DG v3 Thm 1.2; Lemmas 14.2--14.3\_bp (P-sk); S15 \S{}12.2; ref. V16{]}}}\label{bn-lemma-2.7_bp-the-exponent-k-p-given-c-dg-v3-thm-1.2-lemmas-14.214.3_bp-p-sk-s15-12.2-ref.-v16}}

\textbf{Statement.} Fix an integer \(k\ge53\); we take \(k=53\). For every \(d_\gamma\) in the interval of \S{}8.1:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(ks>8\), \(ks/4>2\) and \(ks/2>1\);
\item
  \(q:=s'-1/k>0\) for \(s'\in\{s/2,s/4\}\); at \(s'=s/4\), \(q\ge0.019184\).
\end{enumerate}

Hence RN Lemma 2.7 applies verbatim: (14.6)--(14.7)\_bp hold with \(q=s'-1/k\); Lemma 14.3\_bp holds, since \(ks'>1\); the zoomed laws of Prop. 3.3, which lie in \(\mathfrak{FG}(2,s/4)\), satisfy \(ks/4>2\) (V7-11).

\emph{Proof.} \(s\ge1/(2\cdot3.284962)=0.152209\), so \(53s\ge8.0671\). Exactly, \(ks>8\iff k>16d_\gamma\), and \(16d_{\rm up}=\frac{32}9(8+\sqrt{46})=52.559395\in(52,53)\); so \(k=52\) fails at the upper end (\(52s_{\min}=7.9149\)), and 53 is the least integer that works on the whole interval. The other items follow from \(1/53=0.018868\). RN Lemma 2.7\textquotesingle s proof uses only (14.2), concatenation, stationarity, and the Minkowski, Lyapunov and Markov inequalities, all of which hold for \(G^+\) (\S{}2.5), and no value of \(\gamma\). \ensuremath{\blacksquare} (K3, Q1.)
\emph{Remarks.} \(k\) enters elsewhere only through \(A_0\) (\S{}8.5) and through moment conditions, which hold for every \(k\) because \(\max(1,i_1)\) has exponential moments below \(\log2\) (K5). Watabiki\textquotesingle s value would allow \(k\ge50\); not used.

\hypertarget{bn-lemma-2.14_bp-cone-law-chart-chart-unit-s15-12.3-ref.-v16-c2}{%
\subsubsection{8.3 Lemma 2.14\_bp (cone law, chart, chart unit) {[}S15 \S{}12.3; ref. V16 C2{]}}\label{bn-lemma-2.14_bp-cone-law-chart-chart-unit-s15-12.3-ref.-v16-c2}}

\textbf{(a) The cone law away from its mark {[}C: {[}13, Def. 4.10{]}; P-sk for the rest, as in RN{]}.} The cone law on \(B_1\) is \(G_1-\gamma\log|\cdot|\), for every \(\gamma\). Away from 0 and the pin it is locally in \(\mathfrak G\) (\ensuremath{\ell}10098--10141: Markov decomposition, finite-energy cutoff, change of exterior pins; no use of \(\gamma\)). The identity (16.1), \(-\gamma\log|z/R|-Q_\gamma\log R=-\gamma\log|z|+(\gamma-Q_\gamma)\log R\), is algebra valid for all \(\gamma,Q_\gamma\).

\textbf{(b) The chart {[}P{]}.} \(\varphi(z)=\frac12+z/512\) maps \(\bar B_{16}\) onto \(\bar D(\frac12,\frac1{32})\subset\{\frac{15}{32}\le|w|\le\frac{17}{32}\}\subset B_1\setminus\{0\}\). The pinning circle is \(\varphi^{-1}(\partial B_1)=\{|z+256|=512\}\), at distance 240 from \(\bar B_{16}\) (tree chart: 48). The image lies inside the tree patch \(\varphi_{\rm tree}(\bar B_{16})=\bar D(\frac12,\frac18)\). The reference shell \(\{1/16<|z|<4\}\) lies in \(B_{16}\). (K2, Q3.)

\textbf{(c) The threshold inequality (16.2) {[}P{]}.} Verbatim; pure measure theory, no \(\gamma\).

\textbf{(d) The chart unit is \(v=2^{-24}\) {[}P{]}.} In the chart, \(h\circ\varphi+Q_\gamma\log(1/512)=g+c_v\) with \(c_v=-Q_\gamma\log512\). Since \(c_v=\gamma^{-1}\log v\) in \(T_v\) (Lemma 2.3\_bp(a)), \(v=512^{-\gamma Q_\gamma}=2^{-9\cdot8/3}=2^{-24}\) exactly (Q3). So a Gaussian test on \(\mathcal S\) of a law \(\mathbf K\) read in the cone chart tests \(\mathbf K^{(2^{-24})}\).

\emph{Why 512.} A chart \(z\mapsto\frac12+z/2^m\) gives \(v=2^{-8m/3}\). The index-shift identity (16.5), \(G_i^{(2^{-\ell})}=(b_{i+\ell}/b_i)G_{i+\ell}\), needs \(\ell\) to be an integer, so \(3\mid m\). The tree chart \(m=7\) gives \(v=2^{-56/3}\); \(m=9\) is the least \(m\ge7\) with \(3\mid m\). \emph{Remark:} \(m=9\) is a choice; \(m=6\) (\(v=2^{-16}\), shift 16) satisfies (b) in a weak form but its patch is not inside the tree patch. With \(m=9\) every statement about the buffered patch is used on a subset of the set where it was proved. No other constant depends on \(m\).

\hypertarget{bn-lemma-2.19_bp-threshold-transfer-index-shift-24-p-s15-12.4-ref.-v16-c2}{%
\subsubsection{8.4 Lemma 2.19\_bp (threshold transfer; index shift 24) {[}P; S15 \S{}12.4; ref. V16 C2{]}}\label{bn-lemma-2.19_bp-threshold-transfer-index-shift-24-p-s15-12.4-ref.-v16-c2}}

\textbf{(a) Probability threshold.} RN Lemma 2.19(a) verbatim, on the patch \(\varphi(\bar B_{16})\): \(Z\) is the density of the Gaussian unit reference law with respect to the cone law on that patch (the same for all indices); \(T\) is chosen first, with \(E_{\rm cone}[Z;Z>T]\le\varepsilon_*/2\).

\textbf{(b) Index shift.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  By Lemma 2.14\_bp(d) and (16.5), the cone test of \(G_i\) on \(\varphi(\mathcal S)\) is the Gaussian test of \(G_i^{(2^{-24})}=(b_{i+24}/b_i)G_{i+24}\).
\item
  Along a success run \(q_{i+1}/q_i\in(R^{-1},R)\). Since \(b_i=2^{ip}q_i\): \(a_i:=b_{i+24}/b_i=2^{24p}q_{i+24}/q_i\in[a_-,a_+]:=[2^{24p}R^{-24},2^{24p}R^{24}]\).
\item
  If \(G_i\) passes the cone test \(T(m,M)\), then \(G_{i+24}\) passes the Gaussian test \(T(m',M')\) with \(m'=m\min\{1,a_+^{-1}\}\), \(M'=M\max\{1,a_-^{-1}\}\) (certificate costs are divided by \(a_i\); the \(D\)-parts are unchanged).
\item
  (17.8) gives \(R>2\max\{2,2^pR_0,2^{-p}R_0\}\ge4\) (V11 F6). For every admissible \(d_\gamma\), \(2^p\le2^{1/(2\sqrt2)}=1.2777\). So \(a_-<1<a_+\), and \(m'=m2^{-24p}R^{-24}\), \(M'=M2^{-24p}R^{24}\).
\item
  In physical units (V11 F6.4) the pair is \((mR^{-24},MR^{24})\).
\end{enumerate}

Assumption 2 of Prop. 2.20\_bp therefore holds for \(i\ge i_0+24\), with \((m',M')\). Only finiteness and positivity of \((m',M')\), uniformly in \(i\), are used. \ensuremath{\blacksquare}
\emph{Checks.} K7: randomized check of the factors, 0 failures in 200,000 draws (the V10b-type factors \((ma_-,Ma_+)\), a negative control, fail 133,495 times; K7 models (17.8) by V11\textquotesingle s reading and is an algebra check, not a test of (17.8)). Q2: symbolic identities; at \(R=4\), \(m'/m\in[9.9\cdot10^{-18},2.2\cdot10^{-17}]\) across the interval of \(p\).

\hypertarget{bn-a_0-at-k53-p-lemma-14.0_bp2-2.5-ref.-v14-value-recomputed-by-v16-c3-cf1}{%
\subsubsection{\texorpdfstring{8.5 \(A_0\) at \(k=53\) {[}P: Lemma 14.0\_bp(2) (\S{}2.5), ref. V14; value recomputed by V16 C3; CF1{]}}{8.5 A\_0 at k=53 {[}P: Lemma 14.0\_bp(2) (\S{}2.5), ref. V14; value recomputed by V16 C3; CF1{]}}}\label{bn-a_0-at-k53-p-lemma-14.0_bp2-2.5-ref.-v14-value-recomputed-by-v16-c3-cf1}}

\(A_0^k=\frac9{16}+2^{k-4}+\mathrm{Fub}(k)/4\) with \(\mathrm{Fub}\) the ordered Bell numbers. At \(k=53\): \(\mathrm{Fub}(53)=8420141109\allowbreak 3107933278\allowbreak 3532220015\allowbreak 8368310453\allowbreak 2737174375\allowbreak 7452358691\allowbreak 6094603900\allowbreak 22991581\); \(A_0^{53}=2.105035\cdot10^{77}\); \(A_0=28.769308\) (two independent computations, K4 and Q5; V16 also matched the closed form against a direct case analysis for \(k=1,2,3,8\)). BP\textquotesingle s value \(29.148032\) is \((Ec_1^k)^{1/k}\), only an upper bound (S13 D1). \(A_0\) is used only through \(0<A_0<\infty\): \(B\ge A_0K^{-1}2^{sj}\) (\ensuremath{\ell}8788) and the extra term \(2/A_0=0.069519\) in \(C_T\) of edit E1.

\hypertarget{bn-the-perturbation-constant-at-a-cut-n-s15-12.5-ref.-v16-reproduced-within-noise-v16-c8-cf30}{%
\subsubsection{8.6 The perturbation constant at a cut {[}N; S15 \S{}12.5; ref. V16 (reproduced within noise); V16 c8; CF30{]}}\label{bn-the-perturbation-constant-at-a-cut-n-s15-12.5-ref.-v16-reproduced-within-noise-v16-c8-cf30}}

Not used in any proof. Every use of Lemma 15.3\_bp is at almost surely non-identified times (BF2): fixed tips, independent Poisson cuts, and the integer intervals of \S{}17.4. Logs: \texttt{bp\_\allowbreak{}s19\_\allowbreak{}idcut.\allowbreak{}log}; fitted exponents (least-squares slope of log ratio against log \(n\)) from Q6.

\textbf{Notation (V16 c8).} S15\textquotesingle s table labels its first row "\(A_j=E\,X_{[0,n]}\)". That is the first moment, not the \(k\)-th-moment norm \(A_j\) of (14.1)\_bp; it is renamed \(\bar A_n:=E\,X_{[0,n]}\) here, and the ratios below are divided by \(\bar A_n\).

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Quantity
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(n=256\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
1024
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
4096
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
16384
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Fitted exponent: all \(n\); \(n\le4096\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\bar A_n=E\,X_{[0,n]}\) & 16.35 & 26.95 & 41.51 & 72.43 (*) & --- \\
fixed cut, \(d=\sqrt n\) & 0.163 & 0.121 & 0.104 & 0.056 & \ensuremath{-}0.242; \ensuremath{-}0.162 \\
fixed cut, \(d=n^{3/4}\) & 0.289 & 0.238 & 0.197 & 0.157 & \ensuremath{-}0.146; \ensuremath{-}0.138 \\
X-identified cut, \(d=\sqrt n\) & 0.557 & 0.436 & 0.391 & 0.270 & \ensuremath{-}0.165; \ensuremath{-}0.128 \\
X-identified cut, \(d=n^{3/4}\) & 0.749 & 0.743 & 0.763 & 0.578 & \ensuremath{-}0.054; +0.007 \\
Y-identified cut, \(d=\sqrt n\) & 0.416 & 0.359 & 0.312 & 0.215 & \ensuremath{-}0.153; \ensuremath{-}0.104 \\
Y-identified cut, \(d=n^{3/4}\) & 0.612 & 0.579 & 0.600 & 0.550 & \ensuremath{-}0.021; \ensuremath{-}0.007 \\
tree, identified cut, \(d=\sqrt n\) (V10b \S{}8.3) & 0.28 & 0.26 & 0.25 & --- & --- \\
\end{longtable}

\emph{Rows.} For a fixed cut the entry is \(E|X_{[0,n]}-X_{[d,n]}|/\bar A_n\); for an identified cut it is \(E\,X_{[d,b]}/\bar A_n\), where 0 and \(b\ge n/2\) are identified (tails for X, heads for Y). \emph{Sample sizes (V16 c8):} S15 used 600, 300 and 120 walks at \(n=256,1024,4096\); (*) the \(n=16384\) column uses 40 walks (fixed cut) or 80 (identified cut), and \(\bar A_n\) there is noisy (\texttt{bp\_\allowbreak{}s19\_\allowbreak{}perturb.\allowbreak{}log} gives 65.9). The fitted exponents are correspondingly noisy. V16\textquotesingle s independent Monte Carlo (3000/800/200 walks) gives \(\bar A_n=16.20\pm0.15\), \(26.78\pm0.48\), \(42.05\pm1.48\) and fixed-cut ratios \(0.177,0.133,0.091\) (\(d=\sqrt n\)), within 1.4--2\ensuremath{\sigma}.

\emph{Interpretation {[}N; heuristic{]}.} For a fixed cut the perturbation decays, consistent with Lemma 15.3\_bp. At an identified cut with \(d=n^{3/4}\) the ratio stays near 0.55--0.75 with no trend for \(n\le4096\): the bipolar form of V10b\textquotesingle s "\ensuremath{\approx} 0.25 \(A_j\)", showing that the singleton-fibre hypothesis of Lemma 15.3\_bp is essential. With \(d=\sqrt n\) the ratio decreases (unlike the tree): heuristically the cost back to the identified vertex is of the order of the level gap at the tip, of order \(d^{1/2}\), while \(\bar A_n\asymp n^p\) with \(p\in[0.304,0.354]\); a shift \(n^\alpha\) with \(\alpha\ge2p\) is needed, and \(\alpha=3/4>2p_{\max}=0.7071\) works (Q6). With four sizes the heuristic is not confirmed quantitatively. \emph{Summary:} BP\textquotesingle s "\ensuremath{\approx} 0.25 \(A_j\) at an identified cut" becomes "\ensuremath{\approx} 0.55--0.75 \(\bar A_n\) at an identified cut (shift \(n^{3/4}\), \(n\le4096\))".

\hypertarget{bn-other-constants}{%
\subsubsection{8.7 Other constants}\label{bn-other-constants}}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Constant
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Where
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Value
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Check
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
exponential-moment threshold of a step & Lemma 2.2\_bp (Zai98 hypothesis); Lemma 14.0\_bp & \(\log2\), for \(\lvert\cdot\rvert_1\) and \(\lvert\cdot\rvert_2\) & K5 \\
\(\nu(0,0)\) & strong aperiodicity; (19.9)\_bp & \(1/8\) & K6 \\
lower constant in (19.4)\_bp & (19.4)\_bp, (19.6)\_bp, Prop. 11.1 & \(q_L(0,0)\ge\frac3{512}L^{-4}\); minimum ratio 21.33 (\(L\le600\); V16: \(L\le3000\)) & B1, B2 \\
upper constant in (19.4)\_bp & (19.4)\_bp & \(2C\) (V16 c4) & --- \\
\(c_0=\lim L^4q_L(0,0)\) & (19.4)\_bp, (19.9)--(19.10)\_bp & \(4/(\sqrt3\pi)=0.735105\), numerical identification; only \(0<c_0<\infty\) is used & K8, L2 \\
\(c_K\) & (19.9)\_bp & 0.183776 (numerical; not used) & L1; V16 K5 \\
\(\sup_nE\lvert S_n\rvert^6/n^3\) & (19.6)\_bp & 5362 at \(n=1\); limit 528 & K10; V16 C4 \\
tail of \(Y_1\) & Prop. 11.1(iii) & \(P^{\rm exc}_L(Y_1\ge m)\le C(m+1)^22^{-m}\); numerically ratio \(\le0.437\) & B4; V16 K4 \\
maximal step cost under \(P^{\rm exc}_L\) & Prop. 19.5\_bp E1 & \(\le9\log_2(L+1)\) w.p. \(\ge1-2(L+1)^{-2}\); interpolation error \(\le18\log_2(L+1)/B_L\) & Lemma 13.K \\
endpoint costs & (19.14)--(19.16)\_bp & \(D([0,1])=0\), \(D([L-1,L])\le2\) & E1 \\
\(c\) in (G) & (19.3)\_bp & any fixed \(c\in(0,c_G]\), \(c_G\) the proved constant (\(\approx3\cdot10^{-13}\), \S{}4.10); the sums of (19.6)\_bp are finite for every \(c>0\), with constant of order \(c^{-8}\) & K9 \\
\(C'\) in Corollary (G) & \S{}4.9 & \(128C\) & V13 \\
numerical thresholds for \(c\) & \S{}4.11 & one-sided (G): \(\approx0.2048\); two-sided Theorem 1: \(c^*\approx0.137\) & V13-2; V16 C6 \\
chart; unit; shift; \(k\); \(A_0\) & \S{}\S{}8.2--8.5 & \(\frac12+z/512\); \(2^{-24}\); 24; 53; 28.769308 & V16 C1--C3 \\
ratio \(\lambda\) of the geometric volume sequence of Def. 8.2 (RN Def. 1.1 item 1: \(\lambda>1\), \(v_i=\lambda^{-i}\); not the imaginary-geometry \(\lambda=\pi\sqrt3/2\) of the Notation) & RN Theorem 1.10; indexed systems \(\mathbf K_i=\mathbf K^{(2^{-i})}\); Lemmas 2.14\_bp, 2.19\_bp; Prop. 15.9 ((15.14) with \(v=2^{-i}\)) & \(\lambda=2\), as for trees (\ensuremath{\ell}3282--3283: "\ensuremath{\lambda} = 4 for FK and \ensuremath{\lambda} = 2 for spanning trees"; \ensuremath{\ell}10095, \ensuremath{\ell}10147) & --- (V17-7) \\
\end{longtable}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{bn-trust-base}{%
\subsection{9. Trust base}\label{bn-trust-base}}

The conclusion rests on condition (1) (RN Theorem 1.10 and RN\textquotesingle s trust base, \S{}9.2) and condition (2) (the external results of \S{}9.1), and on the in-note statements with their tags. "Checked" below means that a fragment author or a referee opened the cited version and compared the statement with its use; "re-checked" names the referee.

\hypertarget{bn-external-results-versions-and-statement-numbers}{%
\subsubsection{9.1 External results (versions and statement numbers)}\label{bn-external-results-versions-and-statement-numbers}}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Work (version)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Statements
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Used for
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Status; who read it
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
KMSW arXiv:1511.04068v2 & Thms 1--2 and \S{}2.2 (sewing, bijection; proof of Thm 2: boundary counts, reversal); Rem. 3 (step law; Baxter count); Rem. 6 (bilateral i.i.d. walk); proof of Thm 6 (reweighting); Prop. 4 (p. 11; excursion invariance principle); Thm 9 (peanosphere convergence for fixed boundary lengths) & Theorem 13.1\_bp (\S{}2.1); Prop. 11.1; \S{}7.3 & C; S13, S15; V14 checked Rem. 3; V16 checked Prop. 4 and Thm 9 against the paper \\
Baxter count (Baxter 2001; FPS 2009; via KMSW Rem. 3) & number of plane bipolar orientations with \(n\) edges & Theorem 13.1\_bp(b) item 5; Lemma 13.J(b); (19.4)\_bp & C; numerically checked (\(8^Lq_L(0,0)=\mathrm{Baxter}(L-1)\) for \(L\le40\), S13; by an independent DP for \(L\le520\), V16) \\
GHS arXiv:1711.00723v3 & \S{}3.3.2 (construction), L. 3.11 (proof omitted in GHS), L. 3.13, L. 3.14, Prop. 3.16, Def. 3.18, Prop. 3.19; Rem. 1.3; \S{}1.4, \S{}2 (2.4) & Theorem 13.1\_bp(c), Prop. 13.E, Lemma 13.G(g), Remark 13.H, Prop. 11.1(i); D-a & C for \S{}3.3.2, Prop. 3.16, Def. 3.18, Prop. 3.19 and Rem. 1.3; S13, S15; V14 checked Rem. 1.3. \textbf{L. 3.11, 3.13, 3.14: P since version 2.3} (GN Thm G.2, Props G.3, G.4, with GHS L. 3.7 proved per V21 G-1; ref. V21); one sentence of GHS\textquotesingle s proof of L. 3.14 is false as written, the lemma holds (Remark 13.G\ensuremath{{}^{\prime\prime}}) \\
DG arXiv:1807.01072v3 & Thm 1.2, (1.4)--(1.5) (bounds on \(d_\gamma\), branch \(\gamma\le\sqrt{8/3}\)); Thm 1.6, model 3, (1.12) (volume growth of the UIBOM); \S{}4.1.2 & \S{}8.1--8.2 (\(k=53\)); (13.4)\_bp, Lemma 14.1\_bp, Prop. 2.20\_bp & C; V14 checked both; V16 recomputed the bounds \\
DMS arXiv:1409.7055v4 {[}13{]} & L. 8.2; Thm 1.9, Rem. 1.10, Thm 1.11; \S{}8.2: (8.9), L. 8.8 (record statement in its proof, p. 143), L. 8.11 (properness), L. 8.12--8.15, Thm 8.18, p. 147 (boundary paths; covering claim in the proof of L. 8.13); fn. 4; Def. 4.10, Prop. 4.13 (cone law); Def. 4.21(ii) (sphere); Prop. A.13 & \S{}3 (inputs (I1)--(I5), G0--G4, BF1--BF5, Theorem D); Lemma 2.14\_bp(a); \S{}1.2; \S{}7.3 & C; K12 (re-read \S{}8 line by line, \S{}3.2); V14 checked the quoted statements, including the two proof-internal sketches (I2) and the L. 8.8 record statement (CF12). \textbf{Since version 2.3 no proof-internal sketch of DMS remains on the path:} (I2) is CS Thm 3.5 (P given C, statements only), the record statement is CS Thm 4.0 / Cor. 4.6 (P given C, with (BM) = Thm 1.9 and L. 8.2 read pathwise), BF2 at fixed and Poisson times is CS Lemma 3.7 (without L. 8.15); ref. V21 \\
IG4 arXiv:1302.4738v2 & Thms 1.1, 1.7, 1.9, 1.11, 1.12, 1.15, 1.19; \S{}2.3 (p. 58); (1.3), (3.14)--(3.15) (p. 108); Prop. 4.9 & \S{}3.1 (interaction rules, \(\theta_c=\pi/2\), \(n=1\)), G1, BF1\ensuremath{{}^{\prime}} & C; K12; V14 (numbering as in v2; CF9, CF10) \\
GHMS arXiv:1510.04687v2 & Thm 1.1 (correlation \(-\cos(4\pi/\kappa')\), stated for \(\gamma\in(0,\sqrt2)\)); L. 1.4, 1.8, 1.9; \S{}1.3 & \S{}3.1, G4, BF4 second route & C; K12; V14 (CF8) \\
GHS16 arXiv:1603.01194v2 & \S{}1.4.2--1.4.3 & \S{}3.3--3.5 & C; K12; V14 \\
Survey arXiv:1910.04713v2 {[}18{]} & p. 31; L. 3.21; (4.3); Thm 4.6; L. 4.9; p. 39; Rem. 5.2 & \S{}3; locality (row 17); Lemma 19.2\_bp ({[}18, L. 4.9{]} for the cone) & C; K12; V14 (rows 1--12, 16) \\
GMS arXiv:1807.07511v3 {[}24{]} & \S{}2.1, \S{}2.1.3, L. 2.4 & locality (\S{}3.6 row 17--18; Lemma T3.7\_bp(ii)) & C; K12; parameter arithmetic re-done by V14, rows not re-checked \\
Benoist arXiv:1708.03801v1 {[}3{]} & p. 11, Def. 2.11, Prop. 3.3 (\(\kappa=4/3<4\), \(d=7/6\), \(\tilde\gamma^2=1/3<7/3\)) & locality (frontier lengths) & C; K12; as GMS. Transfer to whole-plane flow lines: P given C (CS Thm 2.0, ref. V21; residual C: Survey v2 pp. 33, 35) \\
CHG arXiv:2406.08674v1 {[}8{]} & L. 3.7 & locality & C; K12; as GMS. No longer needed since version 2.3 (CS \S{}1.2 proves the cell statement) \\
CS (\texttt{repair/\allowbreak{}trust/\allowbreak{}continuum\_\allowbreak{}steps.\allowbreak{}md}) and its citations (CS \S{}5: DMS v4, GMS v3, IG4 v2, GHMS v2, RS05 v4, LSW04 v3, Benoist v1, LR15 v2, SW05 v1, IG1 v2, Survey v2, SS13) & Thms 1.0, 2.0, 3.5, 4.0; Cor. 3.6, 4.6; Lemma 3.7 & (I2), G2, G3, BF1\ensuremath{{}^{\prime}}, BF2, \S{}3.6 rows 6, 17, 18; Prop. 13.4(2)\_bp & P given C; ref. V21 (CS 0.80); SS13 L. 3.9 not re-read \\
BMFR arXiv:1905.04256v3 & Prop. 8.2 (harmonic function of \(p\)-tandem walks), Prop. 8.3 (fixed-endpoint local limit), \S{}3, \S{}9.1 (Baxter\textquotesingle s formula) & credit for \(\mathrm{Vb}\) (\S{}4.1 (F2)), for the shape of Theorem 1 (\S{}4.12) and for the \(q_L(0,0)\) identity ((19.4)\_bp) & credit only, not used in a proof; read by PAT \\
BoMa arXiv:2008.09086; Var99 & BoMa: lemma "techn\_estimates" (fixed-endpoint asymptotic for the KMSW walk); Var99: Thm 5 (bounded jumps) & credit (\S{}4.12) & credit only; Var99 read through Raschel--Tarrago (secondary) \\
MS15 arXiv:1506.03804v4 {[}34{]} & Thm 1.1 (branch \(\gamma\le\sqrt2\), pp. 47--49), fn. 4, final paragraph of the proof (p. 49) & root fibre (\S{}3.5); \S{}7.3; Lemma 19.2\_bp & C; K12, S15; V14 (root fibre) and V16 (use in Section 19\_bp); K12 rows 13--14 not re-checked by V14 \\
RS arXiv:math/0106036v4 & Thm 7.1 (transience, \(\kappa\ne8\)) & BF4 second route only & C; K12; V14 \\
Zai98, ESAIM: P\&S 2 (1998) 41--108 & Cor. 1.4 (p. 43; a.s. infinite-horizon \(O(\log n)\) coupling under exponential moments); Thm 1.3 (finite horizon; cross-check only); Def. 1.2 & Lemma 2.2\_bp (\S{}5.2) & C; S15 quoted it; \textbf{V16 verified the quotation verbatim} in the journal version (CF16) \\
DW arXiv:1110.1254v3 & Thm 5 (p. 8); \S{}1.4 (strong aperiodicity); Example 2 (wedge of opening \(\pi/3\), \(p=3\)) & (19.9)\_bp, hence (19.4)\_bp limit and (19.10)\_bp & C; S15; V16 (CF17) \\
DuW arXiv:1508.07966v3 & Thm 4 (p. 4) & \S{}7.3 (KMSW Prop. 4 is a special case) & C; S15; V16 \\
DW-rev arXiv:2112.10244v1 & Thm 3(a) (uniform survival) & cross-check of Lemma B only (\S{}4.4) & C, not used in a proof \\
Kallenberg, FMP, 2nd ed. (Springer 2002) & Lemma 3.22 (randomization), Thm 6.10 (transfer), Thm 4.30 (Skorokhod coupling); 3rd ed. (2021): Lemma 4.22, Thms 8.17, 5.31 & Def. 2.1\_bp, Lemma 2.2\_bp, Theorem 2.5\_bp, Prop. 3.8\_bp(2) & C; \textbf{numbers confirmed} (GN \S{}2.1, V21 T-1), from published citers that quote statement, number and edition (secondary; the book itself was not read); CF25 \\
Billingsley, \emph{Convergence of Probability Measures}, 2nd ed. (Wiley 1999) & Thm 6.7 (p. 70; Skorokhod representation) & Theorem 2.5\_bp & C; \textbf{number confirmed} in the book (GN \S{}2.1, primary) \\
Standard plane topology & \ensuremath{\theta}-curve lemma; Jordan curve theorem; Schoenflies theorem & Theorem D (\S{}3.4) & standard; \textbf{no book reference given} (V14 K6, not applied: \S{}10.4) \\
Standard probability (version 2) & Fourier inversion on \(\mathbb Z^2\) (written out in L154 Lemma 4.1); Donsker\textquotesingle s invariance principle for random walks with finite variance, compound Poisson form; local lattice convergence plus tightness implies weak convergence & Lemma 15.4\_bp(c) (\S{}6.10; L154 Lemma 6.3) & standard; \textbf{no book reference given} \\
\end{longtable}

Not read and not used: Varopoulos (1999/2000; paywalled; hypotheses taken from Raschel--Tarrago arXiv:1803.09253v3 (5) and DW p. 2, \S{}4.12; cited since version 2.3 for credit only); Einmahl (1989). Prior art: PA (single pass, 2026-12-09) and PAT (independent novelty referee, 2026-12-09) (\S{}0.7).

\hypertarget{bn-inherited-rn-trust-base}{%
\subsubsection{9.2 Inherited RN trust base}\label{bn-inherited-rn-trust-base}}

Condition (1) of the Main Theorem is RN Theorem 1.10 with its RN status, together with RN \S{}4 for every RN or source statement that this note uses verbatim. Specifically:

\begin{itemize}
\tightlist
\item
  \textbf{Use of RN Theorem 1.10 below \(\gamma=\sqrt2\) (V17 F6, V17-4).} RN Theorem 1.10 is stated for \(\gamma\in(0,2)\) (RN \S{}1.13). The source\textquotesingle s Section 8 assumes \(\sqrt2\le\gamma<2\) (\ensuremath{\ell}3278--3280), and its Theorem 8.30 is stated for \(\gamma\in[\sqrt2,2)\); the extension to \(\gamma\in(0,\sqrt2)\) is RN\textquotesingle s, not the source\textquotesingle s. This note uses Theorem 1.10 at \(\gamma=\sqrt{4/3}<\sqrt2\), which appears to be the first load-bearing use of that range (V17 \S{}3.4). The \(\gamma<\sqrt2\) range of RN\textquotesingle s extension is therefore part of condition (1); neither V17 nor this note re-verified it.
\item
  \textbf{RN \S{}4.1 (external literature)}, as used by RN Theorem 1.10 and by the RN statements of \S{}6.1 and \S{}7.1 formerly marked "BP only" (re-read by V22): GM ({[}23{]} and source Thm 3.5); Bhatia--Kavvadias {[}6{]} (strong confluence (R5), in RN Prop. 8.15 inside Theorem 1.10; its Prop. 6 checked against arXiv:2512.09219 by V19); random closed sets (X2; proved in RN v2.3, Remark after RN Def. 1.1(4)); the GFF facts (C-ext); the standard-probability numbers (Billingsley, Kallenberg, Kechris; confirmed in RN v2.3, GN \S{}2.1); the readability citations {[}8{]}, {[}24{]}, {[}3{]}, {[}18{]} (re-used here at \(\kappa'=12\) with K12\textquotesingle s parameter check, \S{}3.6 row 17). RN \S{}4.1\textquotesingle s tree-specific rows are \textbf{not} inherited: Mullin {[}36{]} and Bernardi {[}4{]} are replaced by KMSW/GHS (\S{}9.1); the row "DMS fibre facts BF1--BF5" ("standard for independent coordinates") is replaced by \S{}3 (\S{}0.3 row 3); {[}34{]} is used in its \(\gamma\le\sqrt2\) branch at \(\gamma=\sqrt{4/3}\) (\S{}9.1).
\item
  \textbf{RN \S{}4.2 (source statements used but not re-proved)}: Cor. 8.6 (first assertion) and Lemma 8.5 (upper form), Props 8.15, 8.26 (non-order case), 8.31, Lemma 8.32, Lemma 8.12 (as RN Lemma 1.11), Lemmas 8.8, 8.10, 8.11, 8.13, 8.16, 8.17, 8.19, 8.20, 8.22, Lemma 8.4 (second paragraph) and Lemma 8.1, each inside RN Theorem 1.10, Prop. 2.20\_bp (step 5 and case 2), Lemma 2.21 or Prop. 3.3 (as listed in RN \S{}4.2); the Section 15 first-generation statements Props 15.5, 15.9 (used here verbatim given Lemma 15.4\_bp; T26 \S{}11 item 9) and the coordinate-free paragraphs of the proof of Lemma 15.4 (\ensuremath{\ell}9420--9429, \ensuremath{\ell}9504--9597; with (2) and templates of negative level), which Lemma 15.4\_bp keeps (\S{}6.10; the rest of that proof is replaced, V17 F1); the shell tests of Prop. 16.4 and their strict slack (\ensuremath{\ell}10578--10584; Prop. 3.5); the identification \(\lambda=Cu^p\) (\ensuremath{\ell}10770--10812; Prop. 3.8\_bp(3)); (15.20) (Theorem 2.5\_bp). RN \S{}4.2\textquotesingle s tree-specific rows (Section 13 of the source at \(\kappa'=8\); the tree formulas of Section 19) are replaced by \S{}\S{}2--3 and \S{}7. In version 2.2, V19 re-derived Cor. 8.6(1) with Lemma 8.5 (upper), Props 8.15, 8.26 (singleton order), 8.31 and Lemmas 8.19, 8.20, 8.32: no error, and nothing in them depends on \(\gamma\ge\sqrt2\) or on independent coordinates. The singleton case of Prop. 8.26 uses the imaginary field (a whole-plane GFF modulo \(2\pi\chi\) with uniform phase), which has the same structure at \(\kappa'=12\) (V19 \S{}3.2). V20 re-derived Props 15.5, 15.9 (model-free given Lemma 15.4\_bp) and the identification \(\lambda=Cu^p\), which is now P-sk given C, in RN and here (Prop. 3.8\_bp).
\item
  \textbf{RN \S{}4.3 (steps seen by one referee, V11; and, since RN v2.3, CS and GN seen by V21, the X2 proof and V23-1 seen by V23)} and RN\textquotesingle s version-2 text "new in v2, V11" (author only), to the extent that they lie inside RN Theorem 1.10 or the RN statements used verbatim (e.g. Lemma 1.16, Lemma 2.12\textquotesingle s combination step, Def.--Lemma 2.15, Prop. 3.8(2), the lower bound at the mark in Prop. 3.3).
\item
  \textbf{RN \S{}4.4} applies unchanged to everything inherited.
\item
  \textbf{RN\textquotesingle s end-to-end estimate.} V11\textquotesingle s estimate of 0.5 for RN\textquotesingle s tree half (RN \S{}4) includes Section 8; condition (1) inherits the Section 8 part of that risk. V17 estimates the end-to-end conclusion of this note, including RN\textquotesingle s trust base, at about 0.35 (range 0.25--0.45), with a factor 0.95 for the \(\gamma<\sqrt2\) use of Theorem 1.10 (\S{}0.5). V19 and V20 (version 2.2) put RN\textquotesingle s tree half at about 0.60 and 0.59, and this note at about 0.38 each (ranges 0.33--0.43 and 0.30--0.45). V23 (version 2.3) re-derived RN Lemma 1.18 and the interfaces of RN Prop. 1.19 blind, found no error, and puts RN\textquotesingle s tree half at \ensuremath{\approx} 0.62 and this note at \ensuremath{\approx} 0.41; the tangent and forcing steps are no longer the main residual risk, and they use no \(\gamma\ge\sqrt2\) (\(Q_\gamma-2\approx0.309\) here against 0.121 at \(\sqrt2\); V23-9). The combined estimate is in \S{}0.5.
\end{itemize}

\hypertarget{bn-items-seen-by-one-referee-or-by-none}{%
\subsubsection{9.3 Items seen by one referee, or by none}\label{bn-items-seen-by-one-referee-or-by-none}}

\begin{itemize}
\tightlist
\item
  \textbf{Every bipolar fragment has been seen by exactly one cold referee:} G by V13; S13 and K12 by V14; T26 by V15; S15 by V16. No statement of \S{}\S{}2--8 has been checked by two independent referees. V17 refereed version 1 of this note as a whole. Lemma 15.4\_bp (L154; \S{}6.10), new in version 2, has been seen by one referee, V18 (versions 2--2.2 said "by no referee" here; CF33). Version 2.3: CS and GN (\S{}3, \S{}2.1) have been seen by one referee, V21; Lemma 13.G(g)\_bp and the V22 inputs by V22 only, and by script B1; the Theorem D Step 4 repair by its proposer (ChatGPT 5C) and the author of this note.
\item
  \textbf{Seen by a referee only for structure.} V16 checked the P-sk "verbatim" transfers of S15 (Lemma 19.2\_bp, Prop. 19.5\_bp, Lemma 2.18\_bp, Prop. 2.20\_bp) "for structure but not against every source sentence" (V16 \S{}6). V14 accepted K12 \S{}6.12 (sphere fibres) "as P-sk" in its verdict table without a recorded line-by-line check (CF31). V14 did not re-check K12 rows 13--18 (MS15, Benoist, GMS, CHG), only their parameter arithmetic.
\item
  \textbf{Re-read line by line for the bipolar model by one referee only, V22 (version 2.3); "BP only" up to version 2.2.} RN Prop. 2.4 (partially re-read by S15 for integer units), Def. 2.8, Thm 2.9 (Route A), Lemma 2.10, Lemma 2.12, Def.--Lemma 2.15, Prop. 2.16 (apart from Lemma 15.4 and Props 15.5, 15.9), Lemma 2.21, Thm 2.22 as statements, and all of RN \S{}3.1 (Section 17\_bp, \S{}7.1). V22 found one minor fix (Lemma 13.G(g)\_bp) and is an instance of the same AI system as the other referees. V17 re-read these rows for parameter dependence only (F2, F3) and found the proof of source Lemma 15.4 not model-free (F1). V20 (version 2.2) re-derived source Props 15.5 and 15.9 blind, checking every sentence of their proofs for model-specific content, re-derived the identification \(\lambda=Cu^p\), and checked Route A for model dependence (F3.4); all transfer (Props 15.5, 15.9 given Lemma 15.4\_bp). BP itself is unrefereed. (\S{}10.3.)
\item
  \textbf{Single checks of external citations.} Zai98 Cor. 1.4 (S15 and V16); DW Thm 5, DuW Thm 4, KMSW Prop. 4 and Thm 9 (S15 and V16); DMS v4 \S{}8.2 for \(\kappa'>8\) (K12 and V14); GHMS Thm 1.1\textquotesingle s range (K12 and V14); the CS citations (CS \S{}5 and V21); the theorem numbers (GN \S{}2.1 and V21 T-1; secondary except Billingsley). Each was read by one author and one referee, both instances of the same system (\S{}9.4).
\item
  \textbf{External reviews (version 2.3).} ChatGPT (cross-vendor) and Claude Fable 5.2 reviewed version 2.2 of this note, RN and the source, without fragments or scripts (\S{}0.5). Their confirmed findings (ChatGPT 5C; Fable 2, 7, 10, 13) are applied.
\item
  \textbf{Author only (this note).} Every passage marked "\textbf{new}" (listed in the changelog), including: the main-theorem formulation and \S{}\S{}1.4--1.5; the \S{}6.1 table and the status remark after Theorem 2.22\_bp; the integration of V15 C8 and C11 (the arithmetic \(|J|N_{l_k}2^{-(3j_{l_k}+1)-1}\le|J|2^{-2k-1}\) in Lemma 9.1, corrected in version 2 by V17-5, and the joining bound \(\le4\Omega'+2\kappa_l\) in Prop. 2.13\_bp(2)); \S{}6.10 and L154 (Lemma 15.4\_bp, Prop. 13.4(2)\_bp, the bipolar reading of RN Prop. 2.16); the clarification of V14 C1 in \S{}7.2; the \S{}7.1 table; the conflict register CF1--CF35; the version-2.3 integration of CS, GN, V21--V23, PAT and the external reviews (labelled by their items; listed in the changelog).
\item
  \textbf{Prior art (PA).} One search pass, by one instance; it found no proof of the Main Theorem (\S{}0.7).
\end{itemize}

\hypertarget{bn-what-the-verification-does-not-certify}{%
\subsubsection{9.4 What the verification does not certify}\label{bn-what-the-verification-does-not-certify}}

\textbf{No human referee has read any part of this note, its fragments, or RN. The fragment authors, the referees V13--V23 (and RN\textquotesingle s referees), and the assembler of this note are all instances of one AI system.} The two external reviews (ChatGPT, cross-vendor; Claude Fable 5.2) are AI reviews from outside that system, of the notes and the source only. Their checks are therefore not independent in the sense in which two human referees are: an error of understanding shared by the system can pass every check. The referee probabilities (\S{}0.5) are that system\textquotesingle s subjective estimates.

This verification does not certify:

\begin{itemize}
\tightlist
\item
  that RN Theorem 1.10 is correct (condition (1)), nor anything in RN\textquotesingle s trust base (\S{}9.2), including the long source Section 8 and Section 15 proofs that were read but not rewritten;
\item
  that the published versions of the cited works prove what is attributed to them (only the arXiv versions, and the journal version of Zai98, were read), nor that the cited statements apply beyond the checks recorded in \S{}9.1;
\item
  the RN statements and source Section 17 that are used verbatim, beyond V22\textquotesingle s line-by-line re-reading for the bipolar model by the same AI system (\S{}9.3, \S{}10.3);
\item
  the P-sk steps beyond the level of sketch at which they are written (Lemmas 14.2--14.4\_bp, Props 2.13\_bp, 2.17\_bp, 5.5\_bp, 19.5\_bp, Lemmas 2.18\_bp, 19.2\_bp, Prop. 2.20\_bp, \S{}19.5\_bp, K12 \S{}6.12, Remark 6.1\textquotesingle s record statement, Lemma 15.4\_bp); the CS proofs (the two locality transfers, (I2), the L. 8.8 record statement) beyond V21\textquotesingle s check, and the pathwise reading of DMS Thm 1.9 they use;
\item
  the "new" passages of this note, which only their author has checked;
\item
  anything numerical beyond the finite instances that the scripts check ({[}N{]} items are illustrations, not proofs);
\item
  the Kallenberg and Kechris theorem numbers beyond the secondary sources of GN \S{}2.1 (only Billingsley was read in the book).
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{bn-gap-table-and-remaining-x-items}{%
\subsection{10. Gap table and remaining X items}\label{bn-gap-table-and-remaining-x-items}}

\hypertarget{bn-gap-table}{%
\subsubsection{10.1 Gap table}\label{bn-gap-table}}

Status: \textbf{P} = repaired by a proof (P-sk where so marked); \textbf{C} = reduced to a cited statement (\S{}9); \textbf{X} = open. "Gap" means a place where the source, RN or BP does not transfer to the bipolar model as written, or where BP\textquotesingle s plan asserted something without proof. The referee corrections themselves (V13-1 to V16 c9, and V17-1 to V17-7) are mapped item by item in \texttt{changelog.\allowbreak{}md}.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1429}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1429}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1429}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1429}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1429}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1429}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1429}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\#
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Gap
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Origin
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Repair
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Where
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Status
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Referee
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1 & Mixed classes excluded by polarity of planar BM (independent coordinates) & source \ensuremath{\ell}8477--8484; DMS \S{}1.3 fn. 2 & IG4 rule \(n=1\) applied to boundary paths (BF1\ensuremath{{}^{\prime}}) & \S{}3.3 & P given C ((I2): CS Thm 3.5; L. 8.8 record statement: CS Thm 4.0, with (BM) read pathwise; up to version 2.2 both were proof-internal sketches of DMS) & V14; CS: V21 \\
2 & Fibre facts for the sphere via "{[}13, \S{}1.3{]}" (independent excursions) & RN Lemma 3.10 & DMS \S{}8.2 with K12 \S{}6.12 & \S{}3.5, \S{}7.4 & P-sk given C & V14 (P-sk), V16 \\
3 & "BF standard for independent coordinates" & RN \S{}4.1 & G0--G4, BF1--BF5 & \S{}3.3 & P given C & V14 \\
4 & DMS \S{}8 hypothesis \(\kappa'\in(4,8]\) & DMS p. 137 & it governs \S{}8.1 only; GHMS Thm 1.1 for the covariance & \S{}3.2 & C by inspection & V14 \\
5 & Correlation \(\rho=-1/2\), cone exponent \(p_c=3\) & BP \S{}1.2 item 1 & exponents \(n^{-3/2}\), \(n^{-4}\) throughout & \S{}1.5, \S{}4, \S{}7.2 & P & V13, V16 \\
6 & Naive internal graph disconnected (prob. exactly 1/8 for one step) & BP item 2; GHS Rem. 1.3 & face links: \(G_I^+\) & \S{}2.3 & P & V14 \\
7 & Vertices are mixed (tail-class glued to head-class) & BP item 3 & glue pairs as hidden witnesses; Lemma D.1; BF1 single coordinate & \S{}6.2--6.4 & P given C & V15 \\
8 & Levels skipped by one arc per coordinate & BP item 4 & exact integer levels, one-sided skip-free hits (Lemma D.2); realization within the maximal jump & \S{}6.2, \S{}6.4 & P & V15 \\
9 & Exit-sign embedding (15.17) has no KMSW analogue & BP item 5 & strong approximation (Lemma 2.2\_bp) & \S{}5.2 & P given C (Zai98 Cor. 1.4) & V16 \\
10 & Chart unit \(2^{-56/3}\) not dyadic & BP item 6 & chart \(\frac12+z/512\), \(v=2^{-24}\), shift 24 & \S{}8.3--8.4 & P & V16 \\
11 & No uniform killed-kernel bound in the literature & BP item 7 & Theorem 1, Corollary (G) & \S{}4 & P & V13 \\
12 & DEW Theorem 1 does not apply (overshoot) & BP item 8 & exact harmonic \(\mathrm{Vb}\), (F1)--(F4) & \S{}4.1 & P & V13 \\
13 & Lemma 15.2 in band language & BP \S{}1.3 item 2 & Theorem 2.6\_bp, Lemmas D.1--D.5, K.1--K.4, T3.3\_bp--T3.7\_bp & \S{}6.2--6.4 & P given C & V15 \\
14 & Mullin encoding and (13.2)--(13.3) & source \ensuremath{\ell}8386--8431 & Theorem 13.1\_bp, (B0)--(B3\ensuremath{{}^{\prime}}), Props 13.C, 13.E & \S{}2.1--2.2 & P (rules); C (bijection: KMSW, GHS) & V14 \\
15 & Lemmas 14.2--14.4 for \(G^+\) & source \ensuremath{\ell}8737--8878 & edits E1, E2 (V14 C4) & \S{}2.5 & P-sk & V14 \\
16 & Lemma 15.3 (index vs clock time) & source \ensuremath{\ell}9346--9388 & Lemma 15.3a\_bp, Lemma 15.3\_bp & \S{}2.6 & P (15.3a); P-sk (15.3) & V14 \\
17 & Cells are closed disks at \(\kappa'=12\) (stated without proof in DG, GMS) & BP \S{}4 item 6 & Theorem D (Jordan curve, Schoenflies); Step 4 repaired in version 2.3 (ChatGPT 5C) & \S{}3.4 & P given G2, G4 (\ensuremath{\theta}-curve lemma: no book reference, \S{}10.4) & V14; Step 4: ChatGPT 5C \\
18 & Properness cited to IG4 Thm 1.12 & BP \S{}4 item 7 & DMS L. 8.11; second route & \S{}3.5 & C + P & V14 \\
19 & Root fibre via positivity of the excursion & BP row Lemma 3.11 & K12 \S{}6.11 & \S{}3.5, \S{}7.4 & P given C & V14 \\
20 & \(q_L(0,0)\asymp L^{-4}\) asserted & BP \S{}5.2 & \(q_L(0,0)\ge\frac3{512}L^{-4}\) for all \(L\) (the identity with Baxter numbers is known: PAT C6) & \S{}7.2 & P given C (Baxter count) & V16 \\
21 & End-block costs and "by reversal" & BP \S{}5.4 & \(D([0,1])=0\), \(D([L-1,L])\le2\), \(f^{\rm end}\) with the corrected reversal & \S{}7.2, \S{}7.5 & P & V16 \\
22 & Excursion time modulus for Lemma 13.L (C\_fwd) & S13 & Proposition 8.1 & \S{}7.5 & P given C & V16 \\
23 & Uniform and degree vertex measures & BP \S{}5.5 & Lemma 19.4\_bp & \S{}7.6 & P given C & V16 \\
24 & Tightness of \(d_P-d_M\) asserted ("geometric tails") & BP \S{}5.6 & Prop. 11.1(ii)--(iii) & \S{}7.7 & P & V16 \\
25 & \(A_0\) formula & BP & exact \(A_0\) (S13 D1) & \S{}2.5, \S{}8.5 & P & V14, V16 \\
26 & Exponent \(k\) & BP & \(k=53\), minimal over the DG interval & \S{}8.2 & P given C (DG) & V16 \\
27 & Variance normalization of the background & S15 Def. 2.1\_bp & deterministic linear time--space map \(\Psi\) (V16 m3) & \S{}5.1 & P & V16 \\
28 & A4 for first-generation bipolar laws & RN Prop. 2.17 & Prop. 2.17\_bp, Lemma 9.1 (fixed subsequence) & \S{}6.7 & P-sk (Lemma 9.1: P) & V15 \\
29 & A6: \(0<C<\infty\) & RN Lemma 2.18, Prop. 2.20 & Lemma 2.18\_bp (deterministic lifting), Prop. 2.20\_bp & \S{}6.8 & P-sk given C & V16 (structure); its Section 8 inputs (Cor. 8.6(1), Prop. 8.31, Lemma 8.32): V19 \\
30 & Sphere identification and normalization & source \S{}19 & Prop. 19.5\_bp, \S{}19.5\_bp & \S{}7.7 & P-sk given C & V16 \\
31 & Section 17 for the bipolar model & BP \S{}6.2 item 8 & BP classifies RN \S{}3.1 as V; no fragment re-read it. \textbf{Version 2.3:} V22 re-read RN \S{}3.1 line by line for the bipolar model: no item fails; one minor fix, the lift (Lemma 13.G(g)\_bp, \S{}2.3); inputs filled in (C2). The identification clause of Prop. 3.8\_bp(3) was re-derived by V20 \S{}4 (version 2.2) & \S{}7.1, \S{}2.3 & P given C; identification P-sk given C & V22 (line by line; same AI system); identification: V20 \\
32 & Perturbation constant at an identified cut & BP row Lemma 2.18 & {[}N{]} only; not used & \S{}8.6 & --- & V16 (numerics) \\
33 & Source Lemma 15.4: the density argument uses independent coordinates and the one-dimensional LCLT & source \ensuremath{\ell}9390, \ensuremath{\ell}9430--9485 (and the bridges, \ensuremath{\ell}9488--9503); V17 F1 & joint 2D density (15.8)\(_{\rm bp}\) with a block-diagonal unimodular offset map; 2D LCLT by Fourier inversion; 2D bridge bounds (Lemma 15.4\_bp) & \S{}6.10; L154 & P-sk given C & V17 (finding); repair: V18 \\
34 & Internal optimal paths as full-graph paths with trace in their interval: the tree proofs quote it from \ensuremath{\ell}8676 (R4 Lemma 4.3, RN Prop. 3.3); no bipolar text stated it & V22 fix F-a (C1) & Lemma 13.G(g)\_bp (lift of internal paths), with S15 \S{}12.5 step 3 for the converse; script B1 & \S{}2.3; used in \S{}6.1 (Prop. 2.4, Lemma 2.10) and \S{}7.1 (Prop. 3.3) & P & V22 (proposer) \\
35 & Theorem D Step 4: the condensed inference "a visit \ldots{} would give an interval mapped into \(P_a\)" was not justified & ChatGPT 5C (minor) & Step 3 identity \(F_a=\bar D\cup F_b\), continuity and area parametrization (consistent with K12 \S{}6.9) & \S{}3.4 & P & ChatGPT (proposer); checked against K12 \S{}6.9 \\
\end{longtable}

\hypertarget{bn-discharge-of-the-forward-references-c_fwd}{%
\subsubsection{10.2 Discharge of the forward references (C\_fwd)}\label{bn-discharge-of-the-forward-references-c_fwd}}

Every C\_fwd of the fragments is discharged inside this note. None remains.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Fragment item
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Forward reference
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Discharged by
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Check
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
S13 Lemma 13.L & time modulus under the excursion law (Section 19\_bp) & Proposition 8.1 (\S{}7.5), non-cyclic part & S15 \S{}8; V16 \S{}3.8 \\
S13 Lemma 15.3\_bp(iii) & uniform contour coupling; fibre description (13.6)\_bp & Lemma 2.2\_bp (\S{}5.2); BF1 (\S{}3.3) & V16; V14 \\
T26 \S{}11 item 1 & Lemma 2.2\_bp: per half-line \(O(\log n)\) a.s., \(Z=\Phi(B,U')\) & Lemma 2.2\_bp(a)--(c): one bilateral walk, a.s.; stronger than assumed & S15 \S{}13; V16 \S{}3.13 \\
T26 \S{}11 item 2 & Def. 2.1\_bp & Def. 2.1\_bp (\S{}5.1), with two additions (\(\Delta_I\) in (E6); the normalization, as corrected by V16 m3) & S15 \S{}13; V16 \\
T26 \S{}11 item 3 & Theorem 2.5\_bp & Theorem 2.5\_bp (\S{}5.4); (iii) with a.s. convergence & S15 \S{}13; V16 \\
T26 \S{}11 item 4 & Lemma 2.3\_bp & Lemma 2.3\_bp (\S{}5.3) & S15 \S{}13; V16 \\
T26 \S{}11 item 10 & slot convention of Def. A in Lemma 2.18\_bp, Lemma 3.10\_bp, Prop. 2.20\_bp & \S{}6.8 (step 3), \S{}7.4 (Lemma 5.2\_bp), \S{}6.8 (Prop. 2.20\_bp item 3) & S15 \S{}13; V16 \\
T26 Lemmas K.1--K.4, Prop. 2.13\_bp(1),(5) & "P given C\_fwd (Thm 2.5\_bp)" & Theorem 2.5\_bp (\S{}5.4) & --- \\
\end{longtable}

T26 \S{}11 items 5--8 (Lemmas 14.2\_bp, 15.3\_bp; K12; S13 Props 13.C, 13.E) were C, not C\_fwd; S13 and K12 supply them in the assumed form (V14). Item 9 (source Lemma 15.4, Props 15.5, 15.9): source Lemma 15.4 is replaced by Lemma 15.4\_bp (\S{}6.10; V17 F1); Props 15.5, 15.9 remain C, given Lemma 15.4\_bp (\S{}10.3); V20 \S{}\S{}1--2 confirmed that they are model-free given Lemma 15.4\_bp.

\hypertarget{bn-the-v-rows-up-to-version-2.2-the-main-gap-in-verification}{%
\subsubsection{10.3 The V rows (up to version 2.2 the main gap in verification)}\label{bn-the-v-rows-up-to-version-2.2-the-main-gap-in-verification}}

These statements are used verbatim on the strength of BP\textquotesingle s classification. No fragment re-read them for the bipolar model. V17 re-read them for parameter dependence only, not line by line (F2, F3). Except source Lemma 15.4, whose proof fails as written for \(\rho\ne0\) (V17 F1; last rows), they are not known to fail. V20 re-derived source Props 15.5, 15.9 and the identification clause of RN Prop. 3.8(3) in version 2.2, and checked RN Thm 2.9 for model dependence (F3.4).

\textbf{Version 2.3 (V22).} V22 re-read every RN row below line by line for the bipolar model (RN Prop. 2.16 apart from Lemma 15.4 and Props 15.5, 15.9): each now reads "re-read line by line for the bipolar model by V22; one minor fix (Lemma 13.G(g)\_bp)". V22 found that Section 17 uses the model only through fifteen primitive facts S1--S15, each with a bipolar source, and that the BP-only rows use only S1--S15, BF2, BF4, the bipolar constants and the C inputs already named. Independent coordinates, the \(\pm1\) rule, unit step costs and the tree chart appear nowhere; \((0,0)\)-steps are metrically lazy (Remark 13.G\ensuremath{{}^{\prime}}). V22 is an instance of the same AI system as the earlier referees, so this is not an independent check, and the external reviewers\textquotesingle{} request for independent verification of these transfers stands (\S{}0.4). The rows\textquotesingle{} inputs follow V22 C5, C6.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Statement
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
BP label and comment
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Role on the proof path
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
RN Prop. 2.4 (integer units) & V; inputs Lemma 2.2\_bp(c) along real \(N\), Lemma 2.7\_bp with E1, L154 \S{}7 for (E7), T26 Conventions (general \(N_l\)), Lemma 13.G(g)\_bp; re-read by V22 & Theorem 2.5\_bp, Prop. 5.5\_bp (S15 \S{}4 re-read the integer-units clause only) \\
RN Def. 2.8 & V; re-read by V22 & Route A \\
RN Thm 2.9 (Route A) & V given the Section 15\_bp statements, \textbf{including Lemma 15.4\_bp (\S{}6.10)}. Model-free (V20 F3.4): it uses only (14.5), \(A_{j+1}\le2A_j\) (Lemma 13.G(f)), Lemma 14.3\_bp and Lemma 2.3\_bp. It replaces source Lemma 15.7 completely, checked use by use (V20 \S{}3.3). Re-read by V22 & Prop. 2.20\_bp step 3; Section 17\_bp \\
RN Lemma 2.10 (sequences of continuum laws) & V; "model-free given Prop. 15.1\_bp" and Lemma 2.11\_bp (V17 F3); inputs Lemma 2.11\_bp(b),(c), BF4, Prop. 2.13\_bp(1),(4), Lemma 13.G(g)\_bp; re-read by V22 & Prop. 2.20\_bp step 3; Lemma 3.4, Prop. 3.3 \\
RN Lemma 2.12 (joint shell tests) & V; uses BF4 at \(\kappa'=12\) (DMS L. 8.11); re-read by V22 & Prop. 3.5 \\
RN Def.--Lemma 2.15 (kernels on all sets) & V; re-read by V22 & A0 \\
RN Prop. 2.16 (A1--A3; singleton order) & V given Thm 2.6\_bp, Prop. 13.4(2)\_bp (seam orientation from oriented cells at \(\kappa'=12\): \S{}3.6 rows 17--18, BF1--BF3, Theorem D; V17 F2) and Lemma 15.4\_bp (V17 F1); "Props 15.5 and 15.9 are model-free". Singleton order: \ensuremath{\ell}10168--10171 with Lemma 15.4\_bp(2) and Prop. 13.4(2)\_bp (\S{}6.10). Status: P modulo C, \textbf{given Lemma 15.4\_bp}. Re-read by V22, apart from Lemma 15.4 and Props 15.5, 15.9 & A1--A3; the singleton order (which keeps RN\textquotesingle s X item on Prop. 8.26 off the path, \S{}10.4) \\
RN Lemma 2.21 (M0 bridge) & V; \(Q_\gamma-\gamma=2/\sqrt3>0\) checked (\S{}1.5), used twice; inputs BF2, Prop. 2.13\_bp(2) along the Lemma 9.1 subsequence, Prop. 2.20\_bp via (16.7); re-read by V22 & Prop. 2.20\_bp step 6; Prop. 3.3 lower bound \\
RN Thm 2.22 (as a statement) & V given the rows above; re-read by V22 & Theorem 2.22\_bp (\S{}6.9) \\
RN \S{}3.1: Def. 3.1, Lemma 3.2, Props 3.3, 3.5 (V/K), 3.8, Lemmas 3.4, 3.6, 3.7 & V. The identification clause of Prop. 3.8(3) (\(\lambda=Cu^p\)) was re-derived by V20 \S{}4: model-free, P-sk given C (dyadic rigidity along every subsequence), with Lemma 15.3\_bp for the moving endpoints. All of \S{}3.1 re-read by V22 (one minor fix, Lemma 13.G(g)\_bp; inputs in \S{}7.1) & Section 17\_bp (\S{}7.1): \(B_L\), joint extraction, \(\Lambda\), (17.12)\_bp/(17.19)\_bp \\
Source Lemma 15.4 & V; "model-free". \textbf{Fails as written for \(\rho\ne0\)} (V17 F1): the proof uses independent coordinates (\ensuremath{\ell}9390, \ensuremath{\ell}9430--9462) and the one-dimensional LCLT (15.9)--(15.10). \textbf{Repaired} by Lemma 15.4\_bp (\S{}6.10; L154): joint 2D density, 2D LCLT, 2D bridge bounds; \textbf{P-sk} given C (ref. V18) & Prop. 2.16; Props 15.5, 15.9; Lemma 2.3\_bp(d) (E7) \\
Source Props 15.5, 15.9 & V given Lemma 15.4\_bp; "model-free" (V17 F3 re-read Prop. 15.9 for parameter dependence). \textbf{Confirmed by V20 \S{}\S{}1--2} (blind re-derivation; every sentence of the proofs checked for model-specific content): the model enters only through Lemma 15.4\_bp, Theorem 2.6\_bp(iii) with Lemmas T3.3\_bp, T3.7\_bp(ii) (both coordinates), and Prop. 13.4(2)\_bp & Prop. 2.16; locality in Lemma T3.7\_bp(ii) (used in Theorem 2.6\_bp(iii)); rigidity transport in Lemma 3.2 \\
\end{longtable}

\hypertarget{bn-remaining-x-items-and-corrections-not-applied}{%
\subsubsection{10.4 Remaining X items and corrections not applied}\label{bn-remaining-x-items-and-corrections-not-applied}}

\textbf{X items opened by the bipolar work: none.} G, S13, K12, T26 and S15 each open no X item; K12\textquotesingle s "X" labels (\S{}0 item 4, row 20, \S{}8.4) are scope labels ("not re-read here"), not open items (CF29). V13--V16 found no fatal or serious error. V17 found one serious, fixable gap in a verbatim transfer (F1, not an X item of a fragment); version 2 repairs it by Lemma 15.4\_bp (P-sk), which opens no X item.

\textbf{X items inherited from RN \S{}5.4}, with their position relative to this note\textquotesingle s proof path:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{V3 F10a} (cosmetic; \textbf{closed in version 2.2: P (edit)}, V20 \S{}5): densities for the gap durations in the reference parameters. It sits inside the density-ratio argument of source Lemma 15.4, in version 2 that of Lemma 15.4\_bp (\S{}6.10), which feeds Prop. 15.5 and hence A1(a), A2. So \textbf{this item lies on the proof path of this note}, as it does on RN\textquotesingle s. RN\textquotesingle s fix applies unchanged: give the gap durations a smooth density, or condition on them. V17 F1: this is right about F10a but was incomplete, because the surrounding density argument first had to be replaced by the joint two-dimensional one. Lemma 15.4\_bp does that, and states F10a\textquotesingle s fix as the bracketed clause of its (R1); the gap durations enter (15.8)\(_{\rm bp}\) only through \(p_{ng_i}\), as in the source. Version 2.1 kept the item unchanged: X (cosmetic), as in RN. V20 \S{}5 found the fix harmless downstream under either form, including for the bipolar model, and closed the item in RN; with V18 C6 applied in \S{}6.10(d), it is closed here too.
\item
  \textbf{Route B} (certificate calculus for laws outside \(\bigcup\mathfrak{FG}\)): unused here, as in RN.
\item
  \textbf{The order-dependent case of Prop. 8.26}: off the path \textbf{provided} the bipolar model\textquotesingle s order is a singleton, i.e. provided RN Prop. 2.16 A1(b),(c) transfers. It does, given Lemma 15.4\_bp(1),(2) and Prop. 13.4(2)\_bp (\S{}6.10; V17 F2; v2.5, O-19); RN Prop. 2.16 is otherwise a V row, re-read by V22 (\S{}10.3).
\item
  \st{\textbf{Theorem numbers to check} (Kallenberg FMP, Billingsley, Kechris; editorial).} \textbf{Closed in version 2.3} (GN \S{}2.1, confirmed by V21 T-1; RN \S{}5.4 item 5): Billingsley 2nd ed. (1999) Thm 6.7, read in the book; Kallenberg FMP 2nd ed. (2002) Lemma 3.22, Thms 4.30, 6.10 and Kechris (1995) Thm 21.10, from published citers (secondary); RN\textquotesingle s "Lemma 4.22" was the 3rd-edition number and is corrected in RN v2.3 (CF25).
\item
  \textbf{The FK half} of the source: out of scope.
\end{enumerate}

So \textbf{no X item lies on the proof path} since version 2.3: item 4 was the last one with a trivial fix, as in RN, and item 1 was closed in version 2.2. The remaining X items (2, 3, 5) are off the path. \textbf{No substantive X item} lies on the path, subject to the V rows of \S{}10.3, now re-read by V22 only.

\textbf{Referee corrections not applied.}

\begin{itemize}
\tightlist
\item
  \textbf{V14 K6} (cosmetic): give a book reference for the \ensuremath{\theta}-curve lemma used in Theorem D. No fragment supplies one, and this note does not invent one. The lemma is cited as standard plane topology (\S{}3.4).
\item
  \textbf{V16 c9} is now applied in full: the FMP numbers it gives are confirmed (GN \S{}2.1, V21), and "number to check" is removed in version 2.3 (CF25).
\item
  \textbf{V20 \S{}6.2 items 1 and 3, the parts addressed to \texttt{bipolar/\allowbreak{}L154\_\allowbreak{}bp.\allowbreak{}md}} (L154 \S{}0.3 row "Source Lemma 15.7", \S{}8 and \S{}9 first bullet; V18 C6 in L154 \S{}2): not applied, because version 2.2 edits only this note and its changelog. The note\textquotesingle s own text carries these corrections (\S{}6.10).
\end{itemize}

Every other correction of V13 (items 1--5), V14 (C1--C5, K1--K5, K7), V15 (C1--C12) and V16 (m1--m3, c4--c8) is applied, and so is every correction of V17 (V17-1 to V17-7, version 2); the changelog gives the place of each. Version 2.2 applies V20 \S{}6.2 items 1--5 in this note, except the L154 parts listed above, and records V19\textquotesingle s results (V19\textquotesingle s \S{}5 corrections concern RN). Version 2.3 applies V22 C1--C9, the confirmed external items (ChatGPT 5C; Fable 2, 7, 10, 13), the status changes supported by CS, GN and V21, and the credits of PAT; V23\textquotesingle s corrections concern RN and are applied there. V18 C4--C6 (wording, version 2.1 header) are not re-examined here.

\textbf{Final status of the Main Theorem.} {[}P-sk given C{]}, conditional on (1) RN Theorem 1.10 and RN\textquotesingle s trust base and (2) the external results of \S{}9.1; within that conditional claim, subject to the V rows of \S{}10.3 (re-read line by line by V22 only) and with no X item on the proof path (item 4 closed in version 2.3); every bipolar step of version 1 checked by exactly one referee, Lemma 15.4\_bp (version 2) by one (V18), Lemma 13.G(g)\_bp (version 2.3) by its proposer V22 and a script; all internal referees are instances of one AI system, and two external AI reviews (ChatGPT, Fable) found no fatal or serious error (\S{}0.5, \S{}9.4). Combined internal estimate, end to end: \ensuremath{\approx} 0.41 (V22, V23); external: \ensuremath{\approx} 35\% (ChatGPT), 0.15--0.2 unconditional (Fable).

\clearpage
\part{The LCDT note (LN)}
\hypertarget{ln-ghp-scaling-limit-of-two-dimensional-locally-causal-dynamical-triangulations-on-a-causal-diamond-conditional-on-a-repaired-rigidity-framework}{%
\section{GHP scaling limit of two-dimensional locally causal dynamical triangulations on a causal diamond, conditional on a repaired rigidity framework}\label{ln-ghp-scaling-limit-of-two-dimensional-locally-causal-dynamical-triangulations-on-a-causal-diamond-conditional-on-a-repaired-rigidity-framework}}

This note is assembled from the LCDT fragments K, E, S19 and T26-L and from the plan BP-L. Version 1 (frozen as \texttt{lcdt\_\allowbreak{}note\_\allowbreak{}v1.\allowbreak{}md}, same folder) applied every correction of the referee reports V24 (on K) and V25 (on E and S19), and integrated T26-L as written. Version 2 applies the corrections F1--F6 of V26 (on T26-L; \S{}10.4) and C1--C16 of V27 (a cold referee report on version 1 as a whole; \S{}10.5). None of them changes a statement of Theorem R, Theorem T or Theorem 2.6\_T. The changelog (\texttt{changelog.\allowbreak{}md}, same folder) maps each correction to its place here.

\textbf{Framework.} This note is a companion to two notes.

\begin{itemize}
\tightlist
\item
  The repair note RN (\texttt{repair/\allowbreak{}note/\allowbreak{}repair\_\allowbreak{}note.\allowbreak{}md}, version 2.3). It proves a closed-axiom rigidity theorem, RN Theorem 1.10 (= Theorem 8.30\ensuremath{{}^{\prime}}), for every \(\gamma\in(0,2)\).
\item
  The bipolar note BN (\texttt{bipolar/\allowbreak{}note/\allowbreak{}bipolar\_\allowbreak{}note.\allowbreak{}md}, version 2.3). It verifies RN\textquotesingle s axioms for uniform bipolar-oriented maps (\(\gamma=\sqrt{4/3}\)). It also runs the source\textquotesingle s Sections 17 and 19 for that model.
\end{itemize}

This note does three things for locally causal dynamical triangulations (LCDT) on the causal diamond, at every face weight \(\mu>0\):

\begin{itemize}
\tightlist
\item
  it verifies RN\textquotesingle s axioms for the red skeleton, and separately for the full triangulation;
\item
  it replaces the kernel input of BN (\S{}4);
\item
  it runs Sections 17 and 19 in epoch time.
\end{itemize}

RN Theorem 1.10 is used as a black box. Statements of RN and BN are cited by number ("RN Lemma 2.10", "BN Lemma 13.G(g)\_bp" or "BN \S{}6.4") and are not repeated. The source of RN and BN is the AI-written, unrefereed preprint described in RN and BN ("Metric-measure limits of subcritical FK and spanning-tree planar maps", openai/math family 211). It is cited only through RN and BN.

\textbf{The project\textquotesingle s LCDT note.} LN is the project\textquotesingle s earlier note on LCDT (\texttt{recherche2/\allowbreak{}lcdt/\allowbreak{}arxiv/\allowbreak{}main.\allowbreak{}tex}; Zenodo DOI 10.5281/zenodo.24981392). It proves the dictionary with transversal structures, the walk encoding, peanosphere convergence and \(d_\gamma>2\). This note cites it by its compiled statement numbers. LN was not refereed; it is condition (6) of \S{}0.1 (V27 C12).

\textbf{How to read this note.}

\begin{itemize}
\tightlist
\item
  The suffix "\_LCDT" marks the LCDT version of the source, RN or BN statement with the same number. "\_T" marks the version for the full triangulation (Theorem T). "\_bp" refers to BN.
\item
  Fragment-internal labels (Lemma W, Lemma G-b, Lemma BL, Lemma D.6, Definition B\_T, \ldots) are kept, so every statement can be found in its fragment.
\item
  Every statement is given in full, with its status tag and a pointer "{[}fragment \S{}; referee item{]}". Short proofs are given in full. Long proofs that a referee checked and that are unchanged here are given as numbered outlines, with a pointer to the fragment section that has every line.
\item
  Where this note says "verbatim", the BN (or RN) statement and proof are used word for word, with the LCDT inputs named in the same sentence.
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{ln-conventions}{%
\subsection{Conventions}\label{ln-conventions}}

\hypertarget{ln-status-tags}{%
\subsubsection{Status tags}\label{ln-status-tags}}

The tags are those of RN and BN.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Tag
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Meaning
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\textbf{{[}P{]}} & Proved. The proof is in this note, or in the named fragment, with its outline here. \\
\textbf{{[}P-sk{]}} & Proved at sketch level: every step is named, and routine measure-theoretic verifications are not all written out. \\
\textbf{{[}C{]}} & Rests on a cited statement that this verification did not re-prove: a statement of RN or BN (with its number and its own status there), or of the literature (with version and number; \S{}9.1). \\
\textbf{{[}X{]}} & Open. \\
\textbf{{[}N{]}} & Numerical illustration by a script. Not a statement, and not used in any proof. \\
\end{longtable}

"P given C" means: proved, assuming the cited items listed after it. "P given (S)" and similar mean: proved, assuming the named input.

\textbf{Who checked each step.} After the tag, a second label records this.

\begin{itemize}
\tightlist
\item
  \textbf{"ref. V24"} and \textbf{"ref. V25"} mean that the cold referee V24 (of K) or V25 (of E and S19) checked the step.
\item
  \textbf{"ref. V26"} marks a statement of T26-L checked by the cold referee V26. V26\textquotesingle s verdict: correct after one minor and six cosmetic corrections, which are applied in version 2 (\S{}10.4); probability 0.94 for Theorem 2.6\_T (i)--(ii) and 0.88 for T26-L as a whole (V26 \S{}7). (Version 1 marked these statements "ref. pending (V26)".)
\item
  \textbf{"V27"} is the cold referee report on version 1 of this note as a whole. Its corrections C1--C16 are applied in version 2 and cited as "V27 Ck" in place (\S{}10.5).
\item
  \textbf{"author only"} means that only the fragment\textquotesingle s author checked the step.
\item
  \textbf{"V by BP-L"} marks a BN statement used for LCDT on the strength of the plan\textquotesingle s classification. No LCDT fragment re-read it for the LCDT model, and no referee re-proved it line by line; V27 checked these statements, their BN proof outlines and the S1--S15 inventory of Section 17 for bipolar-specific inputs (\S{}6, \S{}7.1, \S{}9.3).
\item
  \textbf{"new"} marks text written for this note, to carry out a referee correction or to join two fragments. Only the author of this note has checked it. It is a provenance label: it does not say that the mathematics is new in the literature. Literature claims follow the prior-art table PAT-L (\S{}0.3).
\end{itemize}

"Script-checked" means that a finite instance was verified by the named script in \texttt{lcdt/\allowbreak{}}. That is a check, not a proof.

\textbf{Reuse labels.} Each BN statement used here carries one of three labels.

\begin{itemize}
\tightlist
\item
  \textbf{reused verbatim}: the BN statement and proof hold word for word.
\item
  \textbf{reused, constants changed}: the same statement and proof, with the LCDT values of the named constants.
\item
  \textbf{new for LCDT}: a new statement or a new proof.
\end{itemize}

\hypertarget{ln-fragments-and-reviews}{%
\subsubsection{Fragments and reviews}\label{ln-fragments-and-reviews}}

All files are under \texttt{lcdt\_\allowbreak{}ghp/\allowbreak{}}.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Label
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
File
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Content
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Cold referee
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
RN & \texttt{repair/\allowbreak{}note/\allowbreak{}repair\_\allowbreak{}note.\allowbreak{}md} (v2.3) & rigidity Thm 1.10 (= 8.30\ensuremath{{}^{\prime}}), Sections 17 and 19 for trees, trust base & V6--V11, V19, V20, V23 (RN \S{}0) \\
BN & \texttt{bipolar/\allowbreak{}note/\allowbreak{}bipolar\_\allowbreak{}note.\allowbreak{}md} (v2.3) & bipolar verification of the axioms; Sections 17 and 19 for bipolar maps & V13--V18, V21, V22 (BN \S{}0.5) \\
BP-L & \texttt{lcdt/\allowbreak{}blueprint.\allowbreak{}md} & LCDT plan: statement-by-statement table, H1--H5, constants, probabilities & none \\
K & \texttt{lcdt/\allowbreak{}K\_\allowbreak{}kernel\_\allowbreak{}lcdt.\allowbreak{}md} & kernel inputs (S), (U), (L), (LLT), (F3)\_LCDT; Lemmas G-a, G-b, G-c; replacements of (19.3)--(19.11) & V24 \\
E & \texttt{lcdt/\allowbreak{}E\_\allowbreak{}encoding\_\allowbreak{}lcdt.\allowbreak{}md} & Theorem 13.1\_LCDT; Sections 13--14 and Lemma 15.3 for LCDT; Lemma BL; Def. 13.F\_T; continuum facts for \(\kappa'>8\) & V25 \\
S19 & \texttt{lcdt/\allowbreak{}S19\_\allowbreak{}epoch\_\allowbreak{}coupling\_\allowbreak{}lcdt.\allowbreak{}md} & coupling; Lemma 15.4\_LCDT; Section 19 in epoch time; constants & V25 \\
T26-L & \texttt{lcdt/\allowbreak{}T26\_\allowbreak{}full\_\allowbreak{}triangulation.\allowbreak{}md} & Theorem 2.6\_T (full triangulation): crossing test, composite blue links, capture & V26 (corrections applied in version 2, \S{}10.4) \\
PAT-L & \texttt{lcdt/\allowbreak{}prior\_\allowbreak{}art\_\allowbreak{}table.\allowbreak{}md} & prior art and novelty, items L1--L5 & none \\
LN & \texttt{recherche2/\allowbreak{}lcdt/\allowbreak{}arxiv/\allowbreak{}main.\allowbreak{}tex} (Zenodo 10.5281/zenodo.24981392) & the project\textquotesingle s LCDT note & none (internal) \\
\end{longtable}

The label T26-L is used for the LCDT file \texttt{T26\_\allowbreak{}full\_\allowbreak{}triangulation.\allowbreak{}md}, to avoid a clash with the bipolar fragment "T26" (\texttt{bipolar/\allowbreak{}T26\_\allowbreak{}lemma152\_\allowbreak{}bp.\allowbreak{}md}) that BN cites. The plan is called BP-L, not "BL", because "BL" is the name of a lemma (Lemma BL, \S{}2.3).

\textbf{Referee reports.} V24 = \texttt{reviews/\allowbreak{}V24\_\allowbreak{}K\_\allowbreak{}kernel\_\allowbreak{}lcdt.\allowbreak{}md}. V25 = \texttt{reviews/\allowbreak{}V25\_\allowbreak{}E\_\allowbreak{}S19\_\allowbreak{}lcdt.\allowbreak{}md}. V26 = \texttt{reviews/\allowbreak{}V26\_\allowbreak{}T26\_\allowbreak{}full\_\allowbreak{}triangulation.\allowbreak{}md} (on T26-L; corrections applied in version 2, \S{}10.4). V27 = \texttt{reviews/\allowbreak{}V27\_\allowbreak{}lcdt\_\allowbreak{}note\_\allowbreak{}referee.\allowbreak{}md} (on version 1 of this note; corrections applied in version 2, \S{}10.5).

\hypertarget{ln-literature-keys}{%
\subsubsection{Literature keys}\label{ln-literature-keys}}

Versions and statement numbers are those read by the fragments and referees (\S{}9.1). Keys used in BN have the same meaning here (BN, Literature keys).

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Key
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Work
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
KMSW & Kenyon--Miller--Sheffield--Wilson, arXiv:1511.04068v2 \\
GHS & Gwynne--Holden--Sun, arXiv:1711.00723v3 \\
GHMS & Gwynne--Holden--Miller--Sun, arXiv:1510.04687v2 \\
DG & Ding--Gwynne, arXiv:1807.01072v3 \\
DMS & Duplantier--Miller--Sheffield, arXiv:1409.7055v4 \\
GM & Gwynne--Miller, arXiv:1905.00383 (Conjecture 1.7) \\
DW & Denisov--Wachtel, \emph{Random walks in cones}, arXiv:1110.1254v3 (Ann. Probab. 43 (2015)) \\
DW-rev & Denisov--Wachtel, \emph{Random walks in cones revisited}, arXiv:2112.10244v1 (preprint, v1 only) \\
DuW & Duraj--Wachtel, \emph{Invariance principles for random walks in cones}, arXiv:1508.07966v3 \\
DRTW & Duraj--Raschel--Tarrago--Wachtel, arXiv:2003.03647v1 (Lemma 6, Prop. 8) \\
Var03 & Varopoulos, \emph{Gaussian estimates in Lipschitz domains}, Canad. J. Math. 55 (2003) 401--431 \\
FNS24 & Fusy--Narmanli--Schaeffer, arXiv:2105.06955 (as cited in LN) \\
LR & Loll--Ruijl, arXiv:1507.04566 (PRD 92 (2015) 084002) \\
Zai98 & A. Yu. Zaitsev, ESAIM: P\&S 2 (1998) 41--108 \\
MS15 & Miller--Sheffield, arXiv:1506.03804v4 \\
\end{longtable}

\hypertarget{ln-notation-unified-across-the-fragments-new-harmonization}{%
\subsubsection{\texorpdfstring{Notation (unified across the fragments) {[}\textbf{new}: harmonization{]}}{Notation (unified across the fragments) {[}new: harmonization{]}}}\label{ln-notation-unified-across-the-fragments-new-harmonization}}

The fragments use different letters for the same objects. This note uses the following, and translates every fragment statement into it.

\begin{itemize}
\tightlist
\item
  \textbf{Step law} (LN (5.1)--(5.2); E, Conventions). Fix \(\mu>0\). Let \(s=s(\mu)\in(0,1/2)\) be the root of \(\mu s^2(2-3s)=(1-2s)^2\). The steps are i.i.d. with
  \[\nu(\mathrm{SE})=\nu(1,-1)=u:=\frac{\mu s^2(1-s)}{(1-2s)^2},\qquad \nu(-i,j)=\mu\binom{i+j-2}{i-1}s^{i+j}\quad(i,j\ge1).\]
  At \(\mu=1\): \(s=1/3\), \(u=2/3\). The \textbf{LCDT support} is \(\{(1,-1)\}\cup\{(-i,j):i,j\ge1\}\). It has no \((0,0)\) step, no step \((0,j)\) and no step \((-i,0)\). With each face step \(r\) an independent \textbf{ladder mark} \(\omega_r\) is drawn, uniform among the \(\binom{i_r+j_r-2}{i_r-1}\) words with \(i_r-1\) letters W and \(j_r-1\) letters N.
\item
  \textbf{Walk and step data.} \(Z_t=(X_t,Y_t)\) and \(\Delta Z_t=Z_t-Z_{t-1}\). SE steps carry \(i_t=j_t=-1\) (KMSW convention), so \(\Delta Z_t=(-i_t,j_t)\) always. The \textbf{cost} is \(c_t:=1\) at SE steps and \(c_t:=i_t\) at face steps. \(\mathcal G:=\{r:\Delta Z_{r+1}=\mathrm{SE}\}\) is the set of \textbf{glue steps}. \(e_t\) is the red edge sewn at time \(t\), and \(\pi(t):=\mathrm{tail}(e_t)\).
\item
  \textbf{Sizes.} \(k\) = number of inner vertices. \(n:=k+1\) = number of \textbf{epochs}. \(m:=k+2=n+1\) = number of SE steps. \(L\) = step length of the diamond walk (\(L=m+F\), with \(F\) the number of face steps). E writes \(T\) for \(L\), and K writes \(L\) for \(n\); both are translated.
\item
  \textbf{Epoch walk} (LN Prop. A; K \S{}1.1; E, Conventions). The SE times are \(T_1<\dots<T_m=L\), with \(T_0:=0\). The epoch walk is \(S_j:=Z_{T_{j+1}-1}\) for \(0\le j\le m-1=n\). It lives in \(D:=\{x\ge0,\ y\ge1\}\) and starts at \(x_0:=(0,1)\). One epoch is one SE step followed by a \(\mathrm{Geom}(u)\) block of face steps, so the epoch increment law \(\nu_{\rm ep}\) has covariance \(\Sigma_{\rm ep}=\Sigma/u\). The \textbf{epoch windows} are those of S19, \(I_{a,b}:=[\tau_a,\tau_b]\) with \(\tau_j:=T_{j+1}-1\). E \S{}2.4 uses the windows \([T_j,T_{j+1}]\), which run from SE step to SE step. The two conventions differ by at most one step at each end (\S{}2.6; V25 item 4).
\item
  \textbf{Cone data.} \(\Sigma\) is the step covariance. At \(\mu=1\), \(\Sigma=\begin{pmatrix}8/3&-7/3\\-7/3&8/3\end{pmatrix}\) and \(\Sigma_{\rm ep}=\begin{pmatrix}4&-3.5\\-3.5&4\end{pmatrix}\). \textbf{\(\rho\) always denotes the correlation}: \(\rho=-7/8\) at \(\mu=1\), and in general \(1+\rho=s(1-2s)/(2(1-s)^2)\). \(M:=\Sigma_{\rm ep}^{-1/2}\) (symmetric root) maps the open quadrant \(Q^\circ=(0,\infty)^2\) onto an open convex wedge \(K\) of opening \(\theta:=\arccos(-\rho)\in(0,\pi/2)\); with \(h:=(1/2,-1/2)\), \(y\in D\) iff \(y+h\in Q^\circ\). \(p:=\pi/\theta\) is the cone exponent (\(6.21654\) at \(\mu=1\); irrational). \(u(z)=r^p\sin(p\varphi)\) (\(\varphi\) measured from the ray \(Me_1\)) is the positive harmonic function of \(K\) vanishing on \(\partial K\). As in K, the letter \(u\) is used both for the SE probability and for this function; the argument tells them apart.
\item
  \textbf{Laws.} \(\nu\) is the step law; \(\nu_{\rm ep}\) is the epoch law (K writes \(\nu_{\rm st}\) and \(\nu\); this note translates).
\item
  \textbf{Distances in the kernel bounds} {[}\textbf{new}: V24 F1{]}. K uses \(\rho\) both for the correlation and for a distance threshold. This note writes the distance threshold as \(r\), consistent with \(\psi(r,n):=\min(r^2/n,r)\). K\textquotesingle s intermediate radius \((1-\eta)\rho\) is written \(r'\), and \(R:=r/\sqrt n\). The constant of DW-rev Thm 3(a) (written \(R\) there) is written \(R_S\).
\item
  \textbf{Two meanings of \(s\)} {[}\textbf{new}: protocol v2, R05 O-11{]}. In \S{}\S{}1--2, \S{}4, \S{}8.5 and Lemma D.5\_LCDT, \(s=s(\mu)\) is the parameter of the step law (with \(\theta_\mu=s/(1-s)\)). In \S{}\S{}6T.6--6T.7, \S{}8.1--8.2 and every metric estimate ((14.5)--(14.7)\_T, \(k_*s\), \(s-1/k_*\)), \(s=1/(2d_\gamma)\) is the metric exponent of \S{}8.1. The context always fixes which one is meant.
\item
  \textbf{Letters in text reused verbatim from BN or RN} {[}\textbf{new}: v2.3, O-99; corrected in v2.4, O-109{]}. Where this note says "verbatim" or quotes BN/RN, the letters keep BN\textquotesingle s meanings: \(\theta\) a clock time, \(\mu\) a law, \(u\) a point or a scale; \(\rho\) a radius, except in BN\textquotesingle s kernel and local-limit passages ((19.9)\_bp and the DW quotations), where \(\rho\) is the correlation and \(p\) is DW\textquotesingle s cone exponent (\(3\) for BN); elsewhere \(p\) is the exponent \(p_\gamma\). In quoted RN text, \(\theta\) is also the failure budget of RN\textquotesingle s shell events and \(\rho\) the law of the imaginary field (v2.5, O-127). In this note\textquotesingle s own text they are the angle \(\theta=\arccos(-\rho)\) or \(\theta_\mu\), the face weight \(\mu\), the correlation \(\rho\), the cone exponent \(p\), and \(u\), which is both the SE probability and the harmonic function \(u(\cdot)\) of the cone (see "Cone data"). First-generation laws are written \(\mathcal Q\) in this note\textquotesingle s own statements (Prop. 2.13\_T, Theorems 2.22\_LCDT and 2.22\_T). The context fixes which one is meant.
\item
  \textbf{Comparison function.} \(U(y):=u\big(M(y+h)+R_Se_0\big)\) for \(y\in D\), with \(e_0\) the unit bisector of \(K\).
\item
  \textbf{Reversal.} \(\sigma(a,b):=(b-1,a+1)\), an involution of \(D\) fixing the diagonal through \(x_0\); \(J\) is the linear part of \(\sigma\).
\item
  \textbf{Kernel.} \(\tau\) is the exit time of \(D\) by the epoch walk, \(q_n(x,y):=P_x(S_n=y,\ \tau>n)\).
\item
  \textbf{Metrics.} \(d_{\rm red}\) is graph distance in the red skeleton \(M\) (red edges only). \(d_T\) is graph distance in the full triangulation (red and blue edges). Both are undirected, with every edge of cost 1.
\item
  \textbf{LQG parameters.} \(\gamma(\mu)^2=(4/\pi)\arccos(-\rho)\), \(\kappa'=16/\gamma^2\), \(\kappa=\gamma^2\), \(Q_\gamma=2/\gamma+\gamma/2\). At \(\mu=1\): \(\gamma^2=(4/\pi)\arccos(7/8)=0.643445\), \(\kappa'=24.866151\). \(d_\gamma\) is the LQG dimension, \(p_\gamma:=1/d_\gamma\) (the exponent written \(p\) in RN and BN; renamed here to avoid a clash with the cone exponent), and \(k_*\) is the fixed integer of Lemma 2.7\_LCDT (written \(k\) in RN and BN; \(k_*=48\), \S{}8).
\item
  \textbf{Rounding.} For \(b>0\) this note writes \(b_n:=\lfloor bn\rfloor\) throughout (V25 item 6; \S{}7.6).
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{ln-summary}{%
\subsection{0. Summary}\label{ln-summary}}

\hypertarget{ln-the-two-theorems-and-their-conditions}{%
\subsubsection{0.1 The two theorems and their conditions}\label{ln-the-two-theorems-and-their-conditions}}

\textbf{The model} (LN \S{}2, Prop. 2.1, Prop. 3.2; \S{}1.1 here). The causal diamond is a disk bounded by four timelike edges \(S\to W\to N\) and \(S\to E\to N\). An LCDT configuration on it is a triangulated transversal structure. Its red (timelike) edges form a plane bipolar orientation from \(S\) to \(N\): this is the \textbf{red skeleton}. The blue (spacelike) edges are the rungs of the ladders inside the red faces. Fix \(\mu>0\). For \(k\ge0\) let \(T_k\) be the LCDT diamond with \(k\) inner vertices, drawn with weight \(\mu^F\), where \(F\) is the number of red faces. By LN Prop. 3.2 this is LCDT\((\alpha,\lambda)\) at fixed \(k\) for every \((\alpha,\lambda)\) with \(\mu(\alpha,\lambda)=\mu\). At \(\mu=1\) it is uniform. Let \(V_k:=V(T_k)\) (\(k+4\) vertices).

\textbf{Measures on \(V_k\)} (Lemma 19.4\_LCDT, \S{}7.7):

\begin{itemize}
\tightlist
\item
  the uniform vertex measure \(\nu^V\);
\item
  the red degree measure \(\mu_n\);
\item
  the outdegree measure \(\nu^T_n\);
\item
  the triangle measure \(\nu^\Delta_n\), which assigns each triangle of a red face to the bottom vertex of the face.
\end{itemize}

\textbf{The limit.} \((\mathcal S,D_h,\mu_h)\) is the unit-area \(\gamma\)-quantum sphere, with its LQG metric \(D_h\) (one fixed deterministic normalization) and its area measure \(\mu_h\), as in BN \S{}1.2. Here
\[\gamma=\gamma(\mu),\qquad \gamma(\mu)^2=\frac4\pi\arccos(-\rho(\mu)),\qquad \gamma(1)^2=\frac4\pi\arccos\frac78\approx0.643445.\]
Put \(X:=\mathrm{diam}_{D_h}\mathcal S\in(0,\infty)\) a.s.

\textbf{Theorem R (red skeleton; \S{}7.8).} Fix \(\mu>0\). Let \(d_{\rm red}\) be graph distance in the red skeleton of \(T_k\). Put
\[X_k:=\mathrm{diam}_{d_{\rm red}}V_k,\qquad a_k:=\exp\!\big(m(\log X)-m(\log(X_k\vee1))\big),\tag{19.21}\]
where \(m\) is the center of source Lemma 2.4 (as in BN (19.21)). Then
\[\big(V_k,\ a_k\,d_{\rm red},\ \nu^V\big)\Longrightarrow(\mathcal S,D_h,\mu_h)\]
in the Gromov--Hausdorff--Prokhorov topology on compact metric probability spaces modulo measure-preserving isometry, along all integers \(k\ge0\). The same holds with \(\mu_n\), \(\nu^T_n\) or \(\nu^\Delta_n\) in place of \(\nu^V\). The theorem holds for every \(\mu>0\). Equivalently, it holds for every \(\alpha\in(1/4,4)\) on the critical line of LN (eq. (crit)), since \(\alpha\mapsto s(\alpha)\) is a bijection onto \((0,1/2)\) (LN \S{}5).

\textbf{Theorem T (full triangulation; \S{}7.8).} Theorem R holds verbatim with two changes:

\begin{itemize}
\tightlist
\item
  \(d_{\rm red}\) is replaced by the graph distance \(d_T\) of the full triangulation (red and blue edges);
\item
  the scale is its own normalization \(a^T_k\), defined by (19.21) with \(X^T_k:=\mathrm{diam}_{d_T}V_k\).
\end{itemize}

The statement is self-normalized: the subsequential constant \(\Lambda_T\) of the proof (Prop. 19.5\_LCDT) is absorbed by \(a^T_k\), as \(\Lambda\) is by \(a_k\) in Theorem R {[}\textbf{new}: V27 C6; version 1 listed "the subsequential constant is \(\Lambda_T\)" as a third change, which describes the proof, not the statement{]}. The constant relating the \(d_T\)-scale to the \(d_{\rm red}\)-scale is not determined: \(\Lambda_T\) is not compared with \(\Lambda\) (\S{}6T.6).

\textbf{Status of Theorem R: {[}P-sk given C{]}, conditional on (1)--(3) and (6).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{The rigidity framework of RN.} This means RN Theorem 1.10 (= Theorem 8.30\ensuremath{{}^{\prime}}) with its own status in RN ("P given C", RN \S{}1.3). It also means RN\textquotesingle s trust base (RN \S{}4) for every RN or source statement used verbatim. RN Theorem 1.10 is stated for \(\gamma\in(0,2)\) (RN \S{}1.13); this note uses it at \(\gamma(\mu)\in(0,0.8022]\) (\S{}8.1).
\item
  \textbf{The reused parts of BN, and the plan BP-L.} This means every BN statement listed as "reused" in \S{}0.2 and \S{}\S{}2--7, with its status in BN, and BN\textquotesingle s trust base (BN \S{}9). Several of them are used for LCDT on the strength of the classification of the plan \textbf{BP-L}, which was not refereed ("V by BP-L"; \S{}9.3). V27 checked these rows at the level of statements, BN proof outlines and the S1--S15 inventory of Section 17 (\S{}6, \S{}7.1), not line by line {[}\textbf{new}: V27 C12{]}.
\item
  \textbf{The cited external results of \S{}9.1.} The decisive new one is DW-rev v1 Thm 3(a), the uniform survival bound (S) behind Lemmas G-a and G-b; it is an arXiv preprint, version 1 only. The others are DW v3 Thms 1, 3, 5, 6; DuW v3 (Remark 5, Thms 1 and 4); Zai98 Cor. 1.4; KMSW v2; GHS v3; GHMS v2; DG v3 (Thm 1.2, Thm 1.6 case 4); DMS v4; MS15 v4; and the continuum inputs of BN \S{}3 at \(\kappa'(\mu)\) (\S{}3).
\end{enumerate}

\textbf{Status of Theorem T: {[}P-sk given C{]}, conditional on (1)--(3), (6) and on (4)--(5).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\setcounter{enumi}{3}
\tightlist
\item
  \textbf{T26-L} (\S{}6T), \textbf{ref. V26}. V26 finds T26-L correct after one minor and six cosmetic corrections, none of which changes a statement of Theorem 2.6\_T; they are applied in version 2 (\S{}10.4). V26\textquotesingle s probabilities: 0.94 for Theorem 2.6\_T (i)--(ii), 0.88 for T26-L as a whole (\S{}0.4).
\item
  \textbf{The T forms of Theorem 17.3 and Prop. 3.8} (Section 17 for \(d_T\)) {[}P-sk given C{]}. Neither T26-L nor the fragment referees re-checked them (T26-L \S{}12.4 item 4; S19 \S{}17.2 item 7). V27 checked them at the level of V22\textquotesingle s inventory: each of the fifteen model facts S1--S15 that Section 17 uses has a T source (\S{}7.1, "Section 17\_T"). No line-by-line re-check exists {[}\textbf{new}: V27 C5{]}.
\end{enumerate}

\textbf{Both theorems rest also on:}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\setcounter{enumi}{5}
\tightlist
\item
  \textbf{LN}, the project\textquotesingle s earlier LCDT note, which was not refereed: Props 2.1 and 3.2 (the model and its encoding; \S{}1), Prop. A (peanosphere; \S{}1.4, \S{}7.4) and, for Theorem T, Prop. B ((13.4)\_T; S11 of Section 17\_T, \S{}7.1) {[}\textbf{new}: V27 C12{]}.
\end{enumerate}

\textbf{Verification status in brief} (\S{}\S{}9--10).

\begin{itemize}
\tightlist
\item
  \textbf{One cold referee per fragment.} K was checked by V24, E and S19 by V25, and T26-L by V26. BP-L, PAT-L and LN were not refereed.
\item
  \textbf{One cold referee of the whole note.} V27 refereed version 1 as a whole and found no fatal and no serious error; its corrections C1--C16 are applied here. Its estimates: 0.82 for Theorem R and 0.70 for Theorem T, given RN, BN and the cited items; end to end, about 0.32 for Theorem R and 0.27 for Theorem T (\S{}0.4).
\item
  \textbf{No external referee.} No human referee has seen any of it. All internal referees are instances of one AI system (\S{}9.4).
\end{itemize}

\hypertarget{ln-what-is-new-for-lcdt-and-what-is-reused-from-bn}{%
\subsubsection{0.2 What is new for LCDT, and what is reused from BN}\label{ln-what-is-new-for-lcdt-and-what-is-reused-from-bn}}

"New" here is a provenance label relative to RN and BN. Literature novelty is the subject of \S{}0.3.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Part
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Reused verbatim from BN
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Reused, constants changed
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
New for LCDT
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\S{}1 Setting & --- & --- & the epoch walk as the finite-volume law (from LN Prop. A); the \(\mu\)-line \\
\S{}2 Encoding (red) & Lemmas 13.A--13.E, Def. 13.F, Lemma 13.G, rules (B0)--(B3\ensuremath{{}^{\prime}}), glue bijection, internal graphs \(G^+_I\); the clauses for \(i=0\), \(j=0\), \((0,0)\) are vacuous & Lemmas 13.H (density \(1-u\)), 13.J, 13.K (threshold), 14.0 (\(A_0\)), 14.1--14.4 (\(k_*=48\)), 15.3 (aperiodicity sentence replaced), 15.3a & Theorem 13.1\_LCDT (diamond, epoch form, forced ends, reversal); Lemma 13.I\_LCDT (epoch form); Lemma 13.L\_LCDT \\
\S{}2 Blue edges & --- & --- & in-face cost; Lemma BL; Def. 13.F\_T, Lemma 13.G\_T, Remark 13.H\_T, Lemma 14.0\_T, Section 14\_T, Lemma 15.3\_T; ends of the contour \\
\S{}3 Continuum & BF1--BF5, Theorem D, (I2), records, locality, root and sphere fibres (BN \S{}3 / K12 / CS) & the same at \(\kappa'(\mu)\in[24.866,\infty)\): every parameter condition holds for all \(\kappa'>8\) & the reduction to "\(\kappa'>8\)" (E \S{}3.2) \\
\S{}4 Kernel & --- (BN \S{}4 is replaced) & --- & (F3)\_LCDT, (L), (U), Lemmas W, U, G-a, G-b, Corollary M, Lemma T, Lemma G-c; replacements of (19.3)--(19.11) \\
\S{}5 Coupling & Lemma 2.3\_bp, Theorem 2.5\_bp (as Lemma 2.3\_LCDT, Theorem 2.5\_LCDT) & Def. 2.1\_LCDT, Lemma 2.2\_LCDT (a)--(c) & Lemma 2.2\_LCDT(d) (epoch time change); Lemma 15.4\_LCDT (torus bound \(c_\nu\), epoch constants, joint-mass density) \\
\S{}6 Axioms, red & BN \S{}6.2--\S{}6.9 (Theorem 2.6\_bp, Lemma 2.11\_bp, Props 2.13\_bp, 2.17\_bp, A6, Theorem 2.22\_bp), with the LCDT inputs ("V by BP-L" where not re-read) & Lemma 9.1, Lemma 2.7 (\(k_*\)), Lemma 2.14 (chart), Lemma 2.19 (shift 21) & --- \\
\S{}6T Axioms, triangulation & Lemmas D.1--D.4, T3.3--T3.7 (as T26-L) & Lemma D.5\_LCDT & Lemmas D.4\ensuremath{{}^{\prime}}, D.6; Defs A\_T, B\_T; K.2\_T, K.3\_T, K.4\ensuremath{{}^{\prime}}; Cor. T3.3\_T; Theorem 2.6\_T; Lemma 2.11\_T; Props 2.13\_T, 2.17\_T; Lemma 9.1\_T; Lemma L\_T; Theorem 2.22\_T \\
\S{}7 Sections 17, 19 & Section 17 (BN \S{}7.1, "V by BP-L"; S1--S15 inventory checked by V27); (19.13) excursion limit ((19.12) is void, \S{}7.4; V27 C13); Lemma 19.2 & Lemmas 3.9--3.11 (stopping-time windows) & (19.4)--(19.6) in epoch time with the reversal--swap end block; Lemmas 9.1--9.3; (19.9)--(19.11)\_LCDT; (19.14)--(19.16) with \(O(1)\) ends; Lemma 19.4\_LCDT (vertex measure = epoch measure; triangle identity); Prop. 11.1 deleted \\
\S{}8 Constants & --- & \(k_*=48\), chart \(a\), unit \(v=2^{-21}\), shift 21, \(A_0\) & the \(\mu\)-line uniformity statement and its limits \\
\end{longtable}

\hypertarget{ln-novelty-and-credits-pat-l}{%
\subsubsection{0.3 Novelty and credits {[}PAT-L{]}}\label{ln-novelty-and-credits-pat-l}}

This note claims no more literature novelty than the prior-art table PAT-L supports.

\begin{itemize}
\tightlist
\item
  \textbf{Theorems R and T are new} as GHP statements: PAT-L items L1 and L2. LCDT GHP convergence is an open instance of GM Conjecture 1.7. PAT-L found no GH or GHP result for any planar-map model with \(\gamma<\sqrt2\).
\item
  \textbf{The red skeleton is known at the exponent level.} GHS \S{}1.4 case 4 (Thms 1.5--1.7) and DG Thm 1.6 cover biased bipolar-oriented maps with exponential-tail face weights. PAT-L (L2) says this "apparently includes" the LCDT red skeleton, subject to its face law fitting KMSW \S{}2.3. It does not fit the face-weighted families of KMSW v2 Thm 6, whose step laws depend on \(i+j\) only; it fits the "biased" clause of DG\textquotesingle s case 4 and the general family of GHS v3 \S{}3.3.4 (\S{}2.5, after (13.4)\_LCDT; v2.3, O-88). This note uses DG Thm 1.6 case 4 for (13.4)\_LCDT (\S{}2.5). GHP convergence and the finite-volume (sphere) version are what is new (PAT-L L2).
\item
  \textbf{The kernel bounds of \S{}4 are partly known} (PAT-L L3), and their novelty is technical, not conceptual. Var03 eq. (3.23) proves the same Gaussian form for finite-range walks in Lipschitz cones, uniformly in both endpoints and \(n\). DW Lemmas 27--28 and Thms 5--6, DW-rev Thm 3(a) and DRTW Prop. 8 give related bounds. The closest to Lemma G-b is DRTW (arXiv v1) Lemma 6: in convex cones, under polynomial moments, \(P(|S(n)|\ge t,\tau_x\ge n)\le C\big(V(x)n^{-p/2}e^{-t^2/(cn)}+n^{-r}\big)\) for \(t\le n^{1/2+\kappa}\), i.e. a fixed-start Gaussian survival bound with an additive error and a restricted range; G-b has neither, under exponential moments {[}\textbf{new}: independent prior-art search, protocol v2, R07/R07bis; checked on arXiv v1{]}. PAT-L found no statement covering unbounded (exponential-moment) jumps uniformly in both endpoints. K does not supply one: its bounds are at the fixed start \(x_0\) only (entrance from or exit to \(x_0\); \S{}4), and the both-endpoints statement for unbounded jumps is not proved here {[}\textbf{new}: V27 C16{]}. The "no reflection group" aspect (cone angle not \(\pi/n\)) is not new.
\item
  \textbf{Peanosphere convergence and \(d_\gamma>2\)} for LCDT are in LN (Prop. 6.1 = Prop. A, Prop. 6.2 = Prop. B). The identification of the face law, \(\rho=-7/8\) and \(G=27/2\) at \(\alpha=1\) follow from FNS24 Thm 4.3, as LN credits.
\item
  \textbf{Framework.} The rigidity framework is RN\textquotesingle s, built on the source\textquotesingle s. The bipolar verification is BN\textquotesingle s. They are not claimed here.
\end{itemize}

\hypertarget{ln-review-table}{%
\subsubsection{0.4 Review table}\label{ln-review-table}}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Fragment
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Referee
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Verdict
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Probability (referee)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Items
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Applied here
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
K & V24 & correct & \(P\approx0.94\); fatal \(\le0.02\) (author\textquotesingle s estimate before review: 0.88) & F1--F8 (notation, one kept indicator term (F2), one index range, citation pages, numerical wording) & all (changelog \S{}1) \\
E & V25 & correct & \(P\approx0.95\); fatal \(\le0.02\) & items 1--4, 8 (proof sentence of 13.I(b), reversal wording, least \(k_*\), window convention; advisory citation audit) & 1--4 applied; 8 recorded, not executed (\S{}10.3) \\
S19 & V25 & correct & \(P\approx0.93\); fatal \(\le0.02\) & items 5--7 (scale in Lemma 2.2(d), rounding in Prop. 8.1, \(f_L(1)\)) & all \\
T26-L & V26 & correct, after one minor and six cosmetic corrections; no fatal or serious error & 0.97 (D.4\ensuremath{{}^{\prime}}, D.6, Def. B\_T, K.2\_T--K.4\ensuremath{{}^{\prime}}, Cor. T3.3\_T); 0.94 (Theorem 2.6\_T (i)--(ii)); 0.93 (Theorem 2.6\_T (ii\ensuremath{{}^{\prime}})--(iv), Lemma 2.11\_T, Prop. 2.13\_T (1), (5), Lemma 9.1\_T, Lemma L\_T); 0.88 (P-sk transfers, conditional on BN\textquotesingle s P-sk); 0.88 whole file (V26 \S{}7) & F1 (minor: Remark 6.1\_T); F2--F6 (cosmetic: \S{}6T.8 examples and counts, two index conventions, Prop. 2.13\_T(2), "partition") & all, in version 2 (\S{}10.4) \\
this note, version 1 (\texttt{lcdt\_\allowbreak{}note\_\allowbreak{}v1.\allowbreak{}md}) & V27 & no fatal and no serious error; five minor and eleven cosmetic items & (a) the note\textquotesingle s own reasoning, after corrections: 0.90. Given RN\textquotesingle s and BN\textquotesingle s frameworks and the cited items: (b) Theorem R 0.82; (c) Theorem T 0.70. (d) End to end: Theorem R \(\approx0.32\) (range 0.25--0.38), Theorem T \(\approx0.27\) (range 0.20--0.33) (V27 \S{}6) & C1--C16 (minor: C1, C2 bipolar constants in reused BN text; C5 T forms of Section 17; C11 apply V26; C12 LN and BP-L as conditions. Cosmetic: the other eleven) & all, in version 2 (\S{}10.5) \\
BP-L, PAT-L & none & --- & BP-L\textquotesingle s own estimates: Theorem R \(\approx0.75\), Theorem T \(\approx0.45\), both for every \(\mu\) \(\approx0.45\) (BP-L \S{}6.1; written before K, E, S19, T26-L) & --- & --- \\
\end{longtable}

V25 ran 5,181,268 independent checks with 0 failures. V26 wrote its own sewing, chart and reference graphs, without importing the authors\textquotesingle{} code (\texttt{reviews/\allowbreak{}v26\_\allowbreak{}capture.\allowbreak{}py}; 55,114 configurations; all checks passed). It notes that Lemmas 3.10, 3.11, 19.2 and Prop. 19.5 of S19 were not re-read sentence by sentence (V25 scope note). V27 ran its own checks of the \(\mu\)-line constants, the face polynomials, the kernel identities and V26 F1 (\texttt{reviews/\allowbreak{}v27\_\allowbreak{}checks.\allowbreak{}py}, \texttt{reviews/\allowbreak{}v27\_\allowbreak{}inface.\allowbreak{}py}; no failures).

\textbf{Inherited estimates.}

\begin{itemize}
\tightlist
\item
  RN \S{}4 gives a combined estimate of \(\approx0.62\) for the tree theorem, and \(\approx0.41\) for the bipolar theorem.
\item
  BN gives an end-to-end internal estimate of \(\approx0.41\). The external reviews of BN gave about 35\% (ChatGPT) and 0.15--0.2 (Fable) (BN \S{}0.5).
\end{itemize}

\textbf{End-to-end estimate (V27 \S{}6).} Version 1 gave none. V27 estimates \(0.62\times0.72\times0.88\times0.82\approx0.32\) for Theorem R (plausible range 0.25--0.38) and \(0.62\times0.72\times0.88\times0.70\approx0.27\) for Theorem T (range 0.20--0.33). The factors are RN\textquotesingle s internal estimate (0.62), V27\textquotesingle s estimate for the parts of BN that LCDT reuses (0.72), the citations beyond BN\textquotesingle s (0.88), and (b) or (c). They are correlated, since one AI system wrote and refereed most pieces, and V27 does not narrow the ranges. Theorem R rests on everything BN rests on, plus K, E, S19, LN and the "V by BP-L" rows. Theorem T rests in addition on T26-L and on Section 17 for \(d_T\).

\hypertarget{ln-conflict-register}{%
\subsubsection{0.5 Conflict register}\label{ln-conflict-register}}

The fragments and the plan disagree at the points below. Each row gives the resolution adopted.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\#
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Point
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Positions
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Resolution
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1 & Crossing rule for blue links across runs & BP-L \S{}4.2: relax "\(\hat Z^X(v)=H\)" to "\(X_v<H\le X_{v-1}\)" at a face step. T26-L \S{}8.1: this rule is unsound (false links and non-canonical slots; counterexamples), and single-band rules miss double crossings & T26-L: strict test of Lemma D.6 and the composite rule of Def. B\_T (\S{}6T.2). \textbf{ref. V26}: V26 \S{}4.1 and \S{}4.5 confirm the test and the unsoundness of the BP-L rule, also under the strict reading (F2 applied, \S{}6T.8) \\
2 & Least admissible \(k_*\) & BP-L \S{}5.1 lists least \(k\) per \(\mu\) as 46/48/45. E and S19 say "\(k=48\), least at \(\mu=1\)". V25 item 3: the least \(k\) ranges over 35--48 on the \(\mu\)-line. V27 F7: 33--48 (V25\textquotesingle s scan stopped at \(s(\mu)=10^{-4}\)) & V25: \(k_*=48\) is admissible for every \(\mu\) and is the least \textbf{uniform} choice; it is least at \(\mu=1\); the least \(k\) for a given \(\mu\) lies in \([33,48]\), and equals 33 for \(\mu\) near 0 or \(\infty\) (V27 C7; \S{}8.2) \\
3 & Level errors in the internal graph & BP-L uses \(i+j\); E uses \(i\) and \(j\) separately & E (\S{}2.3) \\
4 & East witness of Lemma BL & BP-L: unconditional. E: needs a complete walk (or the bilateral walk, a.s.) & E\textquotesingle s proviso (\S{}2.3) \\
5 & Limits of blue links & E \S{}3.5 sharpens Remark BL-lim to "\(s=\tau\) or \(\tau=\tau'\)" using BF1(\ensuremath{\Rightarrow}). T26-L does not use this; capture uses BF1(\ensuremath{\Leftarrow}) only & not a conflict; both recorded (\S{}2.3, \S{}6T.2) \\
6 & End constants of the contour & E \S{}2.4 (SE-to-SE windows): constants 3, 7, 5. S19 \S{}12 (windows \(I_{a,b}\)): first window within 1 of \(S\), last within 4 (red), 3 (\(d_T\)) & different window conventions; only finiteness is used (V25 item 4). S19\textquotesingle s constants are adopted (\S{}2.6, \S{}7.6) \\
7 & Triangle measure & BP-L: error \(O(\sqrt{k\log k})\). S19: exact identity \(2j+\langle E_j-x_0,(-1,1)\rangle\) & S19 (\S{}7.7) \\
8 & Lemma 15.3 & BP-L: unchanged. E, S19: the aperiodicity sentence is replaced (no \((0,0)\) step) & E, S19 (\S{}2.5) \\
9 & Torus bound in Lemma 15.4 & BP-L: via Lemma 3.3(i) of L154. S19: new proof, \(c_\nu=\mu s^3/\pi^2\) & S19 (\S{}5.5) \\
10 & Constant \(c_K\) of the epoch LLT & S19 draft vs K: covolume factor & covolume \(\lvert\det M\rvert\) (K \S{}2.4), cited as the standard lattice LLT (V24 F4) (\S{}4.5) \\
11 & Units & BP-L: \(B_L\) in step length. S19: \(\mathsf B_n:=B_{N_n}\), \(N_n=\lceil n/u\rceil\) & S19 (\S{}7.2) \\
12 & Constants of (G-b) & BP-L: generic \(c\). K: explicit \(c=c_3/100\) & K (\S{}4.7) \\
13 & Reversal & BP-L \S{}3.1: step level (regrouping). K Lemma R: epoch level & both correct; K\textquotesingle s is used (\S{}4.2) \\
14 & Range of \(\kappa'\) & BP-L: \((24.87,\infty)\). E: \([24.866151,\infty)\) & E; the minimum is attained at \(\mu=1\) (\S{}3.1) \\
15 & IG4 Prop. 4.9 & cited in BP-L for a continuum row; not re-read by any LCDT fragment & not used here \\
16 & Palindromy of the face polynomial & K \S{}6 Remark 3 tags "palindromy for all \(k\)" as {[}X{]}. LN Prop. 4.1 proves \(P_k(\mu)=\mu^{k+3}P_k(1/\mu)\) for \(k\ge1\) (quarter-turn duality); \(P_0=\mu\) is the exception & {[}C: LN Prop. 4.1{]} for \(k\ge1\). The remark is not used downstream (\S{}4.8). \textbf{Found in assembly; V24 did not flag it.} V27 confirmed the resolution by script (palindromy for \(1\le k\le10\); V27 \S{}3) \\
17 & Conditions of Theorem T & S19 \S{}17.2 item 7 and E \S{}2.5: Theorem T conditional on crossing bands, K.3, K.4\ensuremath{{}^{\prime}}, Theorem 2.6(ii) across runs & T26-L discharges these (ref. V26). The T forms of Theorem 17.3 and Prop. 3.8, not re-checked in T26-L (\S{}12.4 item 4), have a T source for each of S1--S15 (V27 C5; \S{}7.1, Section 17\_T): {[}P-sk given C{]}, condition (5) \\
18 & F10a & S19 \S{}17.3 lists F10a (inherited from BN, cosmetic) as X. BN v2.2 closed it by V20 \S{}5 & closed (V27 C10): the gap durations enter only through the uniform 2D LCLT (15.10)\_LCDT (\S{}5.5), which is proved here (\S{}10.2) \\
\end{longtable}

\hypertarget{ln-architecture-of-the-proof}{%
\subsubsection{0.6 Architecture of the proof}\label{ln-architecture-of-the-proof}}

The chain is BN\textquotesingle s (BN \S{}1.4), with the LCDT inputs below.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Encoding} (\S{}2): Theorem 13.1\_LCDT, the internal graphs, the norms \(A_j\) and Lemmas 14.1--14.4. For Theorem T, also Lemma BL, Def. 13.F\_T and Section 14\_T. {[}P / P-sk given C; ref. V25.{]}
\item
  \textbf{Continuum facts at \(\kappa'(\mu)>8\)} (\S{}3). {[}P given C, as BN; ref. V25.{]}
\item
  \textbf{Kernel inputs} (\S{}4): (S), (L), (U), (LLT), (F3)\_LCDT, G-a, G-b, G-c. {[}P given C: DW-rev Thm 3(a), DW Thms 1, 3, 5, 6, DuW Remark 5; ref. V24.{]}
\item
  \textbf{Coupling} (\S{}5): Def. 2.1, Lemmas 2.2, 2.3, Theorem 2.5, Lemma 15.4\_LCDT. {[}P given C; Lemma 15.4 P-sk given C; ref. V25.{]}
\item
  \textbf{Axioms} (\S{}6 red, \S{}6T triangulation): Theorem 2.6 and the RN \S{}2 rows give A0--A4 and A6, hence rigidity (Theorem 2.22\_LCDT, Theorem 2.22\_T, for first-generation laws with \(q_0>0\) satisfying assumption 1 or 2 of Prop. 2.20, resp. 2.20\_T; v2.3, O-102; v2.6, O-130) from RN Theorem 1.10. {[}Red: BN \S{}6 reused, partly "V by BP-L" (statements and outlines checked by V27). T: ref. V26 (0.94 for Theorem 2.6\_T (i)--(ii)).{]}
\item
  \textbf{Section 17} (\S{}7.1): one normalization along the full sequence. {[}"V by BP-L"; S1--S15 inventory checked by V27, not re-read line by line. For \(d_T\): Section 17\_T, P-sk given C.{]}
\item
  \textbf{Section 19 in epoch time} (\S{}7): block densities, excursion limit, endpoint diameters, measures, sphere identification (Prop. 19.5\_LCDT) and \S{}19.5\_LCDT. {[}P / P-sk given C; ref. V25.{]}
\end{enumerate}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{ln-setting}{%
\subsection{1. Setting}\label{ln-setting}}

\hypertarget{ln-lcdt-on-the-causal-diamond-and-transversal-structures-c-ln-24}{%
\subsubsection{1.1 LCDT on the causal diamond and transversal structures {[}C: LN \S{}2--\S{}4{]}}\label{ln-lcdt-on-the-causal-diamond-and-transversal-structures-c-ln-24}}

The \textbf{causal diamond} is a disk bounded by four timelike edges \(S\to W\to N\) and \(S\to E\to N\). \(S\) is the past tip and \(N\) the future tip. The boundary condition has three parts:

\begin{itemize}
\tightlist
\item
  \(S\) has only future timelike edges, and \(N\) only past timelike edges;
\item
  at \(W\) and \(E\) the two boundary edges are the whole future and past cones, so every interior edge at \(W\) or \(E\) is spacelike;
\item
  triangulations are simplicial (no loops, no multiple edges).
\end{itemize}

The Loll--Ruijl weight is LR eq. (4):
\[Z=\sum_T\exp\!\big(-\lambda a^2(c_1N_{stt}+c_2N_{sst})\big),\qquad c_1=\tfrac{\sqrt{4\alpha-1}}4,\quad c_2=\tfrac{\sqrt{\alpha(4-\alpha)}}4,\quad\tfrac14<\alpha<4,\]
with \(C_T=1\) for the rooted diamond (LN (eq:LR)).

A \textbf{transversal structure} on a triangulation of the 4-gon \((S,W,N,E)\) with no separating triangle colours each interior edge red or blue and orients it, so that (T1) and (T2) hold.

\begin{itemize}
\tightlist
\item
  \textbf{(T1)} At the four outer vertices, every interior edge points out of \(S\), into \(N\), out of \(W\) and into \(E\). It is red at \(S\) and \(N\), and blue at \(W\) and \(E\).
\item
  \textbf{(T2)} Around each interior vertex, the edges form four non-empty groups in clockwise order: outgoing red, outgoing blue, incoming red, incoming blue.
\end{itemize}

\textbf{Proposition 2.1 of LN (dictionary) {[}C: LN Prop. 2.1{]}.} Let \(k\ge1\). Colour timelike edges red and spacelike edges blue, and keep the future orientation on red edges. Each spacelike edge then carries exactly one orientation making (T1)--(T2) hold. This gives a bijection between LCDT configurations of the diamond with \(k\) inner vertices and triangulated transversal structures of the 4-gon with \(k\) inner vertices. Under it, stt triangles are those with two red edges, and sst triangles are those with two blue edges.

For \(k=0\) there is exactly one LCDT configuration, the blue chord \(WE\) (LN \S{}2).

\textbf{Lemma 2.2 of LN {[}C: LN Lemma 2.2{]}.} Colour and orient the inner edges of a triangulation of the 4-gon so that (T1) and (T2) hold, with the boundary edges red and oriented \(S\to W\to N\) and \(S\to E\to N\). Then the orientation has no directed circuit, and the triangulation has no separating triangle.

\textbf{Red skeleton and ladders.} The red edges, oriented to the future, form a plane bipolar orientation \(M\) from \(S\) to \(N\), the \textbf{red skeleton}. A red face of type \((i,j)\) has west side \(\mathrm{bot}=L_0,L_1,\dots,L_i,L_{i+1}=\mathrm{top}\) and east side \(\mathrm{bot}=R_0,\dots,R_j,R_{j+1}=\mathrm{top}\), with \(i,j\ge1\). Its blue edges are the \textbf{rungs} \(L_pR_q\) of a \textbf{ladder}: a lattice path from the rung \(L_1R_1\) to the rung \(L_iR_j\) with \(i-1\) west moves and \(j-1\) north moves.

\textbf{Lemma 3.1 of LN (faces) {[}C: LN Lemma 3.1{]}.} A red face of type \((i,j)\) contains exactly two stt triangles, the caps at its bottom and top vertices, and \(i+j-2\) sst triangles, one between each pair of consecutive rungs of its ladder.

\textbf{Proposition 3.2 of LN (weight) {[}C: LN Prop. 3.2{]}.} At fixed number \(k\ge1\) of inner vertices (equivalently, of triangles), LCDT\((\alpha,\lambda)\) on the diamond is the law on triangulated transversal structures with weight \(\mu^F\). Here \(F\) is the number of red faces and \(\mu=e^{-2\lambda a^2(c_1-c_2)}\).

\textbf{Proposition 4.1 of LN (duality) {[}C: LN Prop. 4.1{]}.} Let \(1/4<\alpha<4\) and \(\lambda>0\), and consider diamonds with a fixed number \(k\ge1\) of inner vertices. Then the LCDT measure at \((1/\alpha,\alpha\lambda)\) is the image of the LCDT measure at \((\alpha,\lambda)\) under the quarter-turn of transversal structures (red \(\leftrightarrow\) blue, outer labels rotated). Equivalently, \(\mu\leftrightarrow1/\mu\), and the face polynomials satisfy
\[P_k(\mu):=\sum_{T:\,k\text{ inner vertices}}\mu^{F(T)}=\mu^{k+3}P_k(1/\mu)\qquad(k\ge1).\tag{palin}\]
(For \(k=0\), \(P_0=\mu\), and (palin) fails; see conflict 16, \S{}4.8.)

\hypertarget{ln-the-mu-line-c-ln-5-eqclosed-eqcrit-e-3.1}{%
\subsubsection{\texorpdfstring{1.2 The \(\mu\)-line {[}C: LN \S{}5, (eq:closed), (eq:crit); E \S{}3.1{]}}{1.2 The \textbackslash mu-line {[}C: LN \S{}5, (eq:closed), (eq:crit); E \S{}3.1{]}}}\label{ln-the-mu-line-c-ln-5-eqclosed-eqcrit-e-3.1}}

As functions of \(s\in(0,1/2)\) (LN (eq:closed)):
\[\mu(s)=\frac{(1-2s)^2}{s^2(2-3s)},\qquad G(s)=\frac{2-3s}{s^2(1-s)}=\frac1{us^2},\qquad 1+\rho(s)=\frac{s(1-2s)}{2(1-s)^2},\qquad\rho=-\cos\Big(\frac{\pi\gamma^2}4\Big).\]

\begin{itemize}
\tightlist
\item
  \(\mu(s)\) decreases strictly from \(\infty\) to \(0\) on \((0,1/2)\), so each \(\mu>0\) has a unique \(s(\mu)\) {[}C: LN \S{}5{]}.
\item
  \(\mu=1\) gives \(s=1/3\), \(\rho=-7/8\), \(G=27/2\) and \(\gamma^2=(4/\pi)\arccos(7/8)\approx0.6434\). This is the maximum of \(\rho\), hence of \(\gamma\), over \(s\in(0,1/2)\). As \(\mu\to0\) or \(\mu\to\infty\), \(\rho\to-1\) and \(\gamma\to0\) {[}C: LN \S{}5; E \S{}3.1 P by calculus, script-checked{]}.
\item
  \textbf{Critical line} (LN (eq:crit)): \(\mu=G(\mu)^{1-r}\) with \(r=c_1/c_2=\sqrt{(4\alpha-1)/(\alpha(4-\alpha))}\). It has a unique solution \(s(\alpha)\) for each \(\alpha\in(1/4,4)\). The map \(\alpha\mapsto s(\alpha)\) is increasing, with \(s(1)=1/3\), and is a bijection of \((1/4,4)\) onto \((0,1/2)\). So "every \(\mu>0\)" and "every \(\alpha\in(1/4,4)\) on the critical line" are the same family {[}C: LN \S{}5{]}.
\item
  The identification \(\gamma(\mu)^2=(4/\pi)\arccos(-\rho)\) is the GHMS relation \(\rho=-\cos(\pi\gamma^2/4)\) {[}C: GHMS v2 Thm 1.1, as in E \S{}3.1 and LN{]}.
\end{itemize}

\hypertarget{ln-the-walk-encoding-c-ln-5-kmsw-fns24-e-theorem-13.1_lcdt-2.1}{%
\subsubsection{1.3 The walk encoding {[}C: LN \S{}5 (KMSW, FNS24); E Theorem 13.1\_LCDT, \S{}2.1{]}}\label{ln-the-walk-encoding-c-ln-5-kmsw-fns24-e-theorem-13.1_lcdt-2.1}}

LN encodes a transversal structure of the diamond by a lattice walk in the quadrant from \((0,1)\) to \((1,0)\), following KMSW as specialised in FNS24 (Prop. 2.8, Lemma 2.7, Thm 3.1). An edge step is \(\mathrm{SE}=(1,-1)\), and a red face of type \((i,j)\) is a step \((-i,j)\) with \(i,j\ge1\). The ladder in each face is an independent uniform choice among \(\binom{i+j-2}{i-1}\). With \(m=k+2\) SE steps, a structure with \(F\) faces has weight \(\mu^F\prod\binom{i+j-2}{i-1}\).

\textbf{I.i.d. representation {[}C: LN \S{}5{]}.} Let the steps be i.i.d. with the law \(\nu\) of the Conventions. This is a probability law exactly when \(\mu s^2(2-3s)=(1-2s)^2\), and it then has zero drift. Along any walk from \((0,1)\) to \((1,0)\) with \(m\) SE steps, \(\sum(i+j)=2(m-1)\) is fixed. Therefore the i.i.d. walk, stopped at its \(m\)-th SE step and conditioned to stay in the quadrant and to end at \((1,0)\), is exactly the fixed-\(k\) model with weight \(\mu^F\) and \(k=m-2\) inner vertices. Steps have exponential tails, with ratio \(2s<1\).

The precise statement used in the proof, with the forced ends and the reversal, is Theorem 13.1\_LCDT (\S{}2.1).

\hypertarget{ln-the-epoch-walk-and-the-finite-volume-law-p-k-1.1-ref.-v24-with-v24-f3}{%
\subsubsection{1.4 The epoch walk and the finite-volume law {[}P; K \S{}1.1; ref. V24, with V24 F3{]}}\label{ln-the-epoch-walk-and-the-finite-volume-law-p-k-1.1-ref.-v24-with-v24-f3}}

\textbf{Epochs} (LN, proof of Prop. A; K \S{}1.1; S19 \S{}1). An epoch is one SE step followed by the block of face steps before the next SE step. The number \(G\) of faces in a block has \(P(G=g)=u(1-u)^g\), \(g\ge0\). The epoch increment is \(\xi:=\mathrm{SE}+F_1+\dots+F_G\), where the \(F_l\) are i.i.d. faces with law \(\nu(\cdot\mid\text{face})\), independent of \(G\). Its law is \(\nu_{\rm ep}\). Writing \(\xi=(1-a,b-1)\) with \(a=\sum i_l\) and \(b=\sum j_l\),
\[\nu_{\rm ep}(1-a,b-1)=u\,W(a,b),\qquad\sum_{a,b\ge0}W(a,b)x^ay^b=\frac1{1-\Phi(x,y)}=\frac{1-sx-sy}{1-sx-sy-\mu s^2xy},\]
where \(\Phi(x,y)=\mu s^2xy/(1-sx-sy)\) is the face generating function. The face mass is \(\mu s^2/(1-2s)=1-u\), and \(u=(1-s)/(2-3s)\in(1/2,1)\).

\textbf{The epoch walk and the kernel.} Under \(P_y\), \(S_n=y+\xi_1+\dots+\xi_n\) with the \(\xi_l\) i.i.d. \(\nu_{\rm ep}\). Recall \(D=\{(a,b)\in\mathbb Z^2:a\ge0,\ b\ge1\}\) and \(x_0=(0,1)\). Put \(\tau:=\inf\{n\ge1:S_n\notin D\}\) and \(q_n(x,y):=P_x(S_n=y,\ \tau>n)\), with \(q_0(x,y)=\mathbf 1\{x=y\}\).

\textbf{Quadrant condition} {[}P; K \S{}1.1 as corrected by V24 F3{]}. Start the step walk at \(x_0\) and write \(S_l=(x_l,y_l)\). The step walk stays in \(\mathbb Z^2_{\ge0}\) up to the end of epoch \(n\) iff \(x_l\ge0\) for \(1\le l\le n\) and \(y_l\ge1\) for \(0\le l\le n-1\). The reason is that within an epoch, after the SE step, \(X\) only decreases and \(Y\) only increases. The condition \(y_n\ge1\) is what the next SE step needs. For the LCDT identification below the two forms agree. (K stated the equivalence loosely as "iff \(S_1,\dots,S_n\in D\)", and LN has the same looseness; V24 F3.)

\textbf{Finite-volume law} {[}P given LN \S{}5 and Prop. A; K \S{}1.1; S19 \S{}1{]}. Fix \(n\ge1\) epochs, so \(k=n-1\) inner vertices and \(m=n+1\) SE steps. \(P^{\rm exc}_n\) is the law of \(n\) i.i.d. epochs (with their steps and ladder marks) started at \(x_0\), conditioned on \(\{S_j\in D,\ 0\le j\le n;\ S_n=x_0\}\), and followed by one SE step. Under \(P^{\rm exc}_n\), the step walk \(Z_0=x_0,\dots,Z_L=(1,0)\) has \(L=n+1+F\) steps, stays in the quadrant, and sews the red skeleton of the LCDT diamond with weight \(\mu^F\) (uniform at \(\mu=1\)). The ladder marks then give the blue edges. In the notation of S19 \S{}1:

\begin{itemize}
\tightlist
\item
  \(T_1=1<T_2<\dots<T_{n+1}=L\) are the SE times, and epoch \(j\) is the step-time interval \([T_j,T_{j+1}-1]\) for \(1\le j\le n\);
\item
  \(\tau_j:=T_{j+1}-1\) (\(0\le j\le n\)), so \(\tau_0=0\), \(\tau_n=L-1\) and \(S_j=Z_{\tau_j}\);
\item
  the step window of the epoch block \([a,b]\) (\(0\le a<b\le n\)) is \(I_{a,b}:=[\tau_a,\tau_b]\); the increments \(\Delta Z_r\) with \(\tau_a<r\le\tau_b\) are exactly the steps of epochs \(a+1,\dots,b\);
\item
  "\(l\) free epochs" is the law of one SE step followed by i.i.d. steps up to (and excluding) the \(l\)-th later SE step. Its epoch increments are i.i.d. \(\nu_{\rm ep}\), by the strong Markov property at \(T_1\).
\end{itemize}

\textbf{Facts on \(\nu_{\rm ep}\) {[}P; K \S{}1.1; ref. V24{]}.}

\begin{itemize}
\tightlist
\item
  \textbf{(E1) Mean and covariance.} \(E\xi=0\) and \(\mathrm{Cov}\,\xi=\Sigma_{\rm ep}:=\Sigma/u\). \emph{Proof.} \(\xi\) is the sum of \(N\) i.i.d. centred steps, where \(N\) is the index of the first SE step: a stopping time with \(EN=1/u\). Wald\textquotesingle s first and second identities give the claim. \ensuremath{\blacksquare} The diagonal entries of \(\Sigma_{\rm ep}\) are equal (by (E3)), and its correlation is \(\rho(\mu)\). Along the \(\mu\)-line, \(\rho\in(-1,-7/8]\), with its maximum at \(\mu=1\). {[}N: \texttt{lc\_\allowbreak{}K\_\allowbreak{}law.\allowbreak{}log} (1), seven values of \(\mu\).{]}
\item
  \textbf{(E2) Exponential moments.} \(|\xi|_1\le2+\sum_l(i_l+j_l)\). For \(\vartheta\ge0\) with \(2se^\vartheta<1\) put \(g(\vartheta):=E[e^{\vartheta(i+j)}\mid\text{face}]=(1-2s)e^{2\vartheta}/(1-2se^\vartheta)\). Then
  \[Ee^{\vartheta|\xi|_1}\le e^{2\vartheta}u/(1-(1-u)g(\vartheta))\qquad\text{whenever }(1-u)g(\vartheta)<1.\]
  Let \(\theta_*(\mu):=\sup\{\vartheta>0:2se^\vartheta<1,\ (1-u)g(\vartheta)<1\}>0\), and fix \(\theta_0:=\theta_*/2\) and \(K_0:=e^{2\theta_0}u/(1-(1-u)g(\theta_0))\). At \(\mu=1\): \(\theta_*=0.217239\), \(\theta_0=0.108619\), \(K_0=1.791480\). \emph{Proof.} Condition on \(G\) and use independence. \ensuremath{\blacksquare}
\item
  \textbf{(E3) Symmetry.} \(\nu_{\rm ep}(z)=\nu_{\rm ep}(-\bar z)\) for every \(z\), where \(\bar z:=(z_2,z_1)\). \emph{Proof.} \(\nu(z)=\nu(-\bar z)\) for the step law: SE is fixed, and \((-i,j)\mapsto(-j,i)\) has the same weight, since \(\binom{i+j-2}{i-1}=\binom{i+j-2}{j-1}\). The map \(z\mapsto-\bar z\) is linear, and \(-\bar\xi=\mathrm{SE}+\sum_l(-\bar F_l)\), where the \(-\bar F_l\) are again i.i.d. faces independent of \(G\). \ensuremath{\blacksquare}
\item
  \textbf{(E4) Atoms and strong aperiodicity.} \(\nu_{\rm ep}(1,-1)=u\); \(\nu_{\rm ep}(0,0)=u\mu s^2\) (one face \((1,1)\)); \(\nu_{\rm ep}(-1,0)=\nu_{\rm ep}(0,1)=u\mu s^3\) (one face \((2,1)\), resp. \((1,2)\)). At \(\mu=1\) these are \(2/3\), \(2/27\) and \(2/81\). Since 0 is an atom and \((0,1)\), \((-1,0)\) generate \(\mathbb Z^2\), \(\nu_{\rm ep}\) is strongly aperiodic in the sense of DW \S{}1.4.
\end{itemize}

The step law itself has no \((0,0)\), \((-1,0)\) or \((0,1)\) step. This matters for Lemma 15.4\_LCDT (\S{}5.5) and Lemma 15.3\_LCDT (\S{}2.5).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{ln-the-discrete-encoding-and-the-blue-edges-source-sections-1314-lemma-15.3-bn-2}{%
\subsection{2. The discrete encoding and the blue edges (source Sections 13--14, Lemma 15.3; BN \S{}2)}\label{ln-the-discrete-encoding-and-the-blue-edges-source-sections-1314-lemma-15.3-bn-2}}

This section is E Part 1 (red skeleton) and E Part 2 (blue edges), with V25 items 1--4 applied. E writes \(T\) for the step length; here it is \(L\). The diamond walks are
\[\mathcal W_k:=\{\text{walks }Z_0=(0,1),\dots,Z_L=(1,0)\text{ in }\mathbb Z^2_{\ge0}\text{ with steps in the LCDT support and exactly }m=k+2\text{ SE steps}\}.\]
The sewing of S13 \S{}1.2 and KMSW v2 \S{}2.2 is used verbatim (BN \S{}2.1). In particular \(\mathrm{tail}(e_t)=B_t[a_t-1]=B_t[X_t]\) and \(\mathrm{head}(e_t)=B_t[a_t]\) (S13 (1.1), Lemma 13.A).

\hypertarget{ln-theorem-13.1_lcdt-e-1.1-ref.-v25-f2-applied}{%
\subsubsection{2.1 Theorem 13.1\_LCDT {[}E \S{}1.1; ref. V25 (F2 applied){]}}\label{ln-theorem-13.1_lcdt-e-1.1-ref.-v25-f2-applied}}

\textbf{Theorem 13.1\_LCDT.}

\textbf{(a) Finite bijection} {[}C: KMSW v2 Thms 1--2 (sewing bijection, as used in BN Theorem 13.1\_bp(a)); FNS24 Prop. 2.8, Lemma 2.7, Thm 3.1; LN Prop. 2.1, Lemma 2.2. The counts are P. Script-checked E-A1--E-A4{]}. Let \(k\ge0\) and \(m=k+2\). Sewing the walk and filling each face \(F_r\) by the ladder \(\omega_r\) is a bijection
\[\{(Z,(\omega_r)_r):Z\in\mathcal W_k\}\to\{\text{LCDT configurations of the diamond with }k\text{ inner vertices}\}.\]
For \(k\ge1\) the right side is the set of triangulated transversal structures of the 4-gon (LN Prop. 2.1); for \(k=0\) it is the single configuration, the blue chord \(WE\). Under the bijection:

\begin{itemize}
\tightlist
\item
  \(S=b_0\), \(W=b_1\), \(e_0=S\to W\); \(N=\mathrm{head}(e_L)\), \(E=\mathrm{tail}(e_L)\), \(e_L=E\to N\);
\item
  the red faces are the faces \(F_r\) of the face steps \(r\); \(F_r\) has type \((i_r,j_r)\) (\(i_r+1\) west and \(j_r+1\) east red edges), and its blue edges are the \(i_r+j_r-1\) rungs of its ladder \(\omega_r\) (LN Lemma 3.1);
\item
  \(|V|=m+2=k+4\); the number of red edges is \(L+1=k+3+F\); the number of blue edges is \(2k+2-F\); the number of triangles is \(\sum_r(i_r+j_r)=2k+2\); \(F\le k+1\) and \(L\le2k+3\).
\end{itemize}

\emph{What is proved in E {[}P{]}.} The counts: \(\sum_ri_r=\sum_rj_r=m-1\), and \(|V|=\#\mathrm{SE}+2\) (Cor. 13.D(3)). The identification of the four poles uses Lemma 13.B(e), Cor. 13.D(3) and \(X_L=1\). \emph{Why \(i,j\ge1\) is exactly the transversal-structure condition:} a face with \(i=0\) (or \(j=0\)) has a transitive edge, which plane bipolar posets do not have (FNS24 Lemmas 2.6--2.7). Conversely, every face with \(i,j\ge1\) receives \(\binom{i+j-2}{i-1}\) ladders. {[}E \S{}1.1(a).{]}

\textbf{(b) Weights, epoch form, forced ends, reversal} {[}P given (a); script-checked E-A1, E-A1\ensuremath{{}^{\prime}}, E-A3{]}.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Weight.} Under \(\nu\) with independent marks, every \((Z,\omega)\) with \(Z\in\mathcal W_k\) has probability \(u^m\mu^Fs^{2(m-1)}\), since \(\sum_r(i_r+j_r)=2(m-1)\) is fixed. So the i.i.d. walk with marks, stopped at its \(m\)-th SE step and conditioned on \(\{Z\in\mathcal W_k\}\), is LCDT\(_k(\mu)\): weight \(\mu^F\) per configuration. The face polynomial is \(P_k(\mu)=\sum_{Z\in\mathcal W_k}\mu^{F(Z)}\prod_r\binom{i_r+j_r-2}{i_r-1}\), and \(t_k:=P_k(1)\).
\item
  \emph{Epoch form.} The stopped walk is \((\mathrm{SE},\text{block})^{m-1},\mathrm{SE}\). The epoch walk \(S_0,\dots,S_{m-1}\) goes from \(x_0\) to \(x_0\) in \(D\), and (\S{}1.4)
  \[P(Z\in\mathcal W_k)=u\,q_{m-1}(x_0,x_0),\qquad q_{m-1}(x_0,x_0)=(us^2)^{m-1}P_k(\mu)=G(\mu)^{-(m-1)}P_k(\mu).\]
  At \(\mu=1\) this is \(q_{m-1}(x_0,x_0)=(2/27)^{m-1}t_{m-2}\).
\item
  \emph{Forced ends.} For \(k\ge0\): step 1 is SE and step 2 is a face step \((-1,j_2)\); step \(L\) is SE and step \(L-1\) is a face step \((-i_{L-1},1)\). Equivalently, the first epoch block is a single face \((-1,j)\) and the last epoch block is a single face \((-i,1)\).
  \emph{Proof.} Step 1: a face step needs \(i\le X_0=0\). Step 2: \(Y_1=0\) forbids SE, and \(X_1=1\) forces \(i=1\). Step \(L\): a face step ends at \(Y\ge j\ge1\ne0\). Step \(L-1\): \(Z_{L-1}=(0,1)\); an SE step into \((0,1)\) would start at \((-1,2)\), and a face step \((-i,j)\) into \((0,1)\) starts at \((i,1-j)\), so \(j=1\). For the blocks: the epoch ends in \(D\), so a block cannot be empty after the first SE (it would end at \(y=0\)), and a block of total \((-A,B)\) into \((0,1)\) has \(B=1\), hence one face. \ensuremath{\blacksquare}
  \emph{Geometry.} \(F_2\) has west side \(S\to W\to N\): it is the face along the west boundary, and its ladder is the fan of \(j_2\) rungs at \(W\). \(F_{L-1}\) has east side \(S\to E\to N\), with the fan of \(i_{L-1}\) rungs at \(E\). This is the boundary rule of LN \S{}2: every inner edge at \(W\) or \(E\) is blue. These forced ends replace the forced steps \((0,Y_1)\) and \((-X_{L-1},0)\) of BN Theorem 13.1\_bp(b)(1), which have \(i=0\) and \(j=0\) and do not exist here.
\item
  \emph{Reversal} {[}walk statement P; map statement P-sk, not used{]} {[}\textbf{new} wording: V25 item 2{]}. The step law is invariant under the per-step map \(z\mapsto-\bar z=(-z_2,-z_1)\). This map fixes SE and sends \((-i,j)\) to \((-j,i)\), and \(\binom{i+j-2}{i-1}\) is symmetric. \textbf{Reverse the order of the steps, then apply \(z\mapsto(-z_2,-z_1)\) to each step.} Equivalently, after translation the positions are \(Z'_t=\mathrm{swap}(Z_{L-t})\). This sends \(\mathcal W_k\) to itself (start \((0,1)\leftrightarrow\) end \((1,0)\)). On the map it is the half-turn of the diamond with all orientations reversed (\(S\leftrightarrow N\), \(W\leftrightarrow E\)), which maps transversal structures to transversal structures. (Negating the increments before swapping would send SE to \((-1,1)\), a face step, and break the forced-end structure; V25 F2.)
\end{enumerate}

\textbf{(c) Infinite volume} {[}P given C: GHS v3 \S{}3.3.2 (construction); GN Lemma G.1, Thm G.2, Props G.3--G.4; script-checked E-B{]}. Let \(Z\) be the bilateral walk with i.i.d. \(\nu\)-steps, \(Z_0=0\), and i.i.d. marks. Let \(M_\mu\) be the map built from \(Z\) by GHS\textquotesingle s padding construction, and \(\lambda(t)=e_t\) its edge labelling. Let \(T_\mu\) be \(M_\mu\) with every face \(F_t\) filled by the ladder \(\omega_t\). Then a.s.:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(\lambda:\mathbb Z\to E(M_\mu)\) is a bijection (GN Prop. G.3), and \(M_\mu\) is locally finite (GN Prop. G.4(a));
\item
  every face of \(M_\mu\) is an inner face \(F_t\) of some face step \(t\), so \(T_\mu\) is a triangulation of the plane;
\item
  (T2) holds at every vertex of \(T_\mu\).
\end{enumerate}

\emph{Proof outline} (E \S{}1.1(c)). (1) GN\textquotesingle s proofs use only the sewing, X-admissibility of the padded walks (padding uses SE steps), mean-zero nondegenerate increments, and unit down-steps of \(X\) (backward) and \(Y\) (forward). No clause uses a step with \(i=0\), \(j=0\) or \((0,0)\). (2) GN Prop. G.4(b) and Thm G.2(e). (3) Prop. 13.E(2), local bipolarity, and the rung of each mixed corner. \ensuremath{\blacksquare}

\emph{Not claimed, not used:} that \(T_\mu\) is the local limit of the finite diamonds. The volume input (13.4)\_LCDT cites DG Thm 1.6 case 4, which is stated for the map built from the bilateral walk directly (\S{}2.5).

\hypertarget{ln-rules-glue-bijection-and-internal-graphs-of-the-red-skeleton-e-1.21.3-ref.-v25}{%
\subsubsection{2.2 Rules, glue bijection and internal graphs of the red skeleton {[}E \S{}1.2--\S{}1.3; ref. V25{]}}\label{ln-rules-glue-bijection-and-internal-graphs-of-the-red-skeleton-e-1.21.3-ref.-v25}}

\textbf{Reused verbatim {[}P{]}.} S13 / BN Lemma 13.A, Lemma 13.B, Prop. 13.C ((B0)--(B3\ensuremath{{}^{\prime}})), Cor. 13.D and Prop. 13.E are proved for an arbitrary X-admissible walk with steps in the KMSW support \(\{(1,-1)\}\cup\{(-i,j):i,j\ge0\}\). The LCDT support is a subset, so they hold verbatim for \(\mathcal W_k\) and for the bilateral LCDT walk. E \S{}1.2 checks clause by clause:

\begin{itemize}
\tightlist
\item
  the alternative "\(j=0\)" of the move \(m_e\) in Lemma 13.B and Prop. 13.C is vacuous;
\item
  Cor. 13.D(4) becomes \(\#\mathrm{SE}=m=1+\sum_ri_r=1+\sum_rj_r\) (constants changed);
\item
  Prop. 13.E holds via GN for the LCDT support {[}P given C: GHS \S{}3.3.2 construction{]};
\item
  GN Rem. G.6 has the same failure with \((-1,1)\) (E-B5).
\end{itemize}

So (B0)--(B3\ensuremath{{}^{\prime}}) hold for all \(s<t\) in \([0,L]\) for \(Z\in\mathcal W_k\), and for all \(s<t\in\mathbb Z\) in \(M_\mu\). The glue map \(r\mapsto v_r:=\mathrm{head}(e_r)=\mathrm{tail}(e_{r+1})\) is a bijection from \(\mathcal G\cap[0,L-1]\) onto \(V\setminus\{S,N\}\) (diamond; Cor. 13.D(1)--(3)), and from \(\mathcal G\) onto \(V(M_\mu)\) (Prop. 13.E(4)). {[}Script-checked E-A5, E-B.{]}

\textbf{Internal graphs: reused verbatim {[}P; (g) P given GN Prop. G.3{]}.} Definition 13.F and Lemma 13.G (a)--(g), with Lemma 13.G(g)\_bp (lift), hold verbatim. Definition 13.F covers the slots; \(\approx_I\), generated by X-chords, Y-chords and glue pairs; the edges \(\varepsilon_t\) of cost 1; and the face links \(\psi_r\) of cost \(i_r\). E \S{}1.3 checks the clauses:

\begin{itemize}
\tightlist
\item
  13.G(c): the second comparison path exists for diamond walks and in \(M_\mu\), and nothing uses it;
\item
  13.G(g) for the diamond: \(V_{[0,L]}=V(M)\) and \(d^+_{[0,L]}=d_{\rm red}\) (E-A6);
\item
  \textbf{Remark 13.G\ensuremath{{}^{\prime}} (\((0,0)\)-steps lazy) is void};
\item
  Remark 13.G\ensuremath{{}^{\prime\prime}} is unchanged.
\end{itemize}

\textbf{Remark 13.H\_LCDT (naive \(G_I\)) {[}P; constants changed; E \S{}1.3; script-checked E-A7{]}.} \(G_{[r-1,r]}\) (no face links) is disconnected iff step \(r\) is a face step. Hence
\[P(G_{[0,1]}\text{ disconnected})=1-u=\mu s^2/(1-2s)\qquad(=1/3\text{ at }\mu=1;\ \text{BN: }1/8).\]
\emph{Proof.} S13 Remark 13.H, with "\(i,j\ge1\)" now automatic: tails differ by (B1) since \(i\ge1\), heads by (B2) since \(j\ge1\), there is no glue, and (B3\ensuremath{{}^{\prime}}). \ensuremath{\blacksquare} So face links are necessary, as in BN.

\hypertarget{ln-blue-edges-e-part-2-ref.-v25}{%
\subsubsection{2.3 Blue edges {[}E Part 2; ref. V25{]}}\label{ln-blue-edges-e-part-2-ref.-v25}}

Let \(r\) be a face step of type \((i,j)=(i_r,j_r)\). Put \(a:=a_{r-1}\) and \(\mathrm{lo}:=a-i-1=X_r\). In the state at time \(r-1\):

\begin{itemize}
\tightlist
\item
  the \emph{west side} of \(F_r\) is \(\mathrm{bot}=L_0,L_1,\dots,L_i,L_{i+1}=\mathrm{top}\), with \(L_p:=B_{r-1}[X_r+p]\) for \(0\le p\le i+1\);
\item
  the \emph{east side} is \(\mathrm{bot}=R_0,R_1,\dots,R_j,R_{j+1}=\mathrm{top}\), where \(R_q:=w_q\) (\(1\le q\le j\)) are the fresh vertices of step \(r\), and \(\mathrm{top}=B_{r-1}[a]=\mathrm{head}(e_{r-1})\);
\item
  \(\pi(r-1)=L_i\), \(\pi(r)=\mathrm{bot}\), and \(\mathrm{head}(e_r)=R_1\);
\item
  \emph{rungs:} the ladder \(\omega_r\) is a lattice path from \((1,1)\) to \((i,j)\), and every visited point \((p,q)\) gives the blue edge \(L_p\to R_q\). The blue edges of the configuration are exactly the rungs of all faces.
\end{itemize}

\textbf{In-face cost {[}P; E \S{}2.1; script-checked E-E, all ladders with \(i,j\le9\){]}.} Let \(\delta_r\) be the graph distance from \(L_i\) to \(\mathrm{bot}\) inside the triangulated face \(F_r\) (its two sides and its rungs). It is a function of \((i_r,j_r,\omega_r)\), and
\[1\le\delta_r\le\min(i_r,j_r+1),\qquad\delta_r=1\iff i_r=1.\]
\emph{Proof.} The west side gives \(\delta\le i\). The ladder visits column \(i\) at some \((i,q)\); the rung \(L_iR_q\) followed by \(q\) east-side edges gives \(\delta\le1+q\le1+j\). Inside \(F_r\) the neighbours of \(\mathrm{bot}\) are \(L_1\) and \(R_1\) only, so \(\delta=1\) iff \(L_i=L_1\). \ensuremath{\blacksquare} (The bound is far from tight; only the upper bound is used; V25 scope remark.)

\textbf{Lemma BL (blue edges have canonical walk witnesses) {[}P; E \S{}2.2; ref. V25 (blind sketch \S{}1.1); script-checked E-D: 58,657 rungs{]}.} Let the walk be X-admissible on \([0,L]\) (a diamond walk, or a padded walk of \S{}2.1(c)). Let \(r\) be a face step of type \((i,j)\) and \(L_pR_q\) a rung of \(F_r\) (\(1\le p\le i\), \(1\le q\le j\)).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{West witness.} \(t_p:=\max\{t\le r-1:X_t=X_r+p\}\) exists, and:

  \begin{itemize}
  \tightlist
  \item
    \(\mathrm{tail}(e_{t_p})=L_p\), and \((t_p,-)\) is the \textbf{last} slot of \(L_p\);
  \item
    \(X\ge X_{t_p}\) on \([t_p,r-1]\), and \(X_r<X_{t_p}\le X_{r-1}\) (the jump at \(r\) crosses the level \(X_{t_p}\));
  \item
    \(t_i=r-1\).
  \end{itemize}
\item
  \textbf{East witness.} If the walk is complete (diamond, padded walks), and a.s. in the bilateral walk, \(t'_q:=\min\{t\ge r:Y_t=Y_r-q+1\}\) exists, and:

  \begin{itemize}
  \tightlist
  \item
    \(\mathrm{head}(e_{t'_q})=R_q\), and \((t'_q,+)\) is the \textbf{first} slot of \(R_q\);
  \item
    \(Y\ge Y_{t'_q}\) on \([r,t'_q]\), and \(Y_{r-1}<Y_{t'_q}\le Y_r\);
  \item
    \(t'_1=r\).
  \end{itemize}
\item
  \textbf{Canonical witnesses.} \(t_p\le r-1<r\le t'_q\). The blue edge is determined by \((t_p,r,t'_q)\) together with \(\omega_r\): it is \(\iota(t_p,-)\to\iota(t'_q,+)\). Here \(t_p\) is a function of the increments on \([t_p,r]\), and \(t'_q\) of the increments on \([r,t'_q]\).
\item
  \textbf{No parallel red edge.} \(L_pR_q\) is never a red edge.
\end{enumerate}

In the bilateral map \(M_\mu\) (and \(T_\mu\)) the same holds for all \(r\in\mathbb Z\), a.s.

\emph{Proof outline} (E \S{}2.2, every line there).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Put \(x:=X_r+p\). Then \(X_r<x\le X_{r-1}\), and \(x\) is visited before \(r-1\): \(X\) rises by unit steps (finite walk), or GN Fact O applies (bilateral). After \(t_p\), \(X>x\) on \((t_p,r-1]\). So Lemma 13.A(2) gives \(B_{r-1}[x]=\mathrm{tail}(e_{t_p})\). The index \(x\) is neither a tail nor a head index after \(t_p\), and is deleted at \(r\) (Lemma 13.A(4)).
\item
  \(R_q\) is created at \(r\) with level \(y:=Y_r-q+1\) (Lemma 13.B). The level is reached after \(r\) for a complete walk (\(Y_L=\mu_L\le Y_{r-1}<y\)), or by GN Fact O. Lemma 13.B(a), (c), (d) give the first slot.
\item
  Item 3 is items 1--2.
\item
  Item 4 is simplicity (Theorem 13.1\_LCDT(a); E-A2). \ensuremath{\blacksquare}
\end{enumerate}

\emph{Negative controls} (E-D). With "first visit" in place of "last visit", 25,511 exhaustive rungs get the wrong vertex. A non-first slot occurs on 5,358.

\textbf{Conflict 4 (\S{}0.5).} BP-L states the east witness without proviso. E\textquotesingle s proviso (complete walk, or the bilateral walk a.s.) is adopted.

\textbf{Remark BL-lim (continuum shadow) {[}P-sk given C: Lemma 2.2\_LCDT (\S{}5.2), Lemma 13.K\_LCDT; E \S{}2.2{]}.} Along the coupling, let \(t_p/n\to s\), \(r/n\to\tau\) and \(t'_q/n\to\tau'\). The level errors are \(|X_{t_p}-X_{r-1}|\le i_r\) and \(|Y_{t'_q}-Y_r|\le j_r\), which are \(O(\log n)=o(\sqrt n)\) uniformly. So the limit satisfies \(X_s=X_\tau=\inf_{[s,\tau]}X\) and \(Y_\tau=Y_{\tau'}=\inf_{[\tau,\tau']}Y\): a weak X-chord followed by a weak Y-chord sharing the time \(\tau\). By BF1(\ensuremath{\Leftarrow}), \(\eta(s)=\eta(\tau)=\eta(\tau')\). E \S{}3.5 adds that BF1(\ensuremath{\Rightarrow}) sharpens this to "\(s=\tau\) or \(\tau=\tau'\)". T26-L does not use the sharpening (conflict 5, \S{}0.5).

\textbf{Definition 13.F\_T {[}E \S{}2.3{]}.} Let \(I=[a,b]\). The slots, \(\approx_I\), \(V_I\), \(\pi_I\) and the edges \(\varepsilon_t\) (\(t\in I\), cost 1) are those of Definition 13.F. In addition:

\begin{itemize}
\tightlist
\item
  \emph{face links} \(\psi_r:\pi_I(r-1)-\pi_I(r)\) for every face step \(a<r\le b\), of cost \(\delta_r\) (instead of \(i_r\));
\item
  \emph{blue links} \(\beta_{r,p,q}:[(t_p,-)]-[(t'_q,+)]\), of cost 1, for every face step \(r\) and rung \((p,q)\) of \(F_r\) with \(t_p,t'_q\in I\) (then \(a<r\le b\) automatically).
\end{itemize}

\(G_I^{+,T}\) is the resulting graph and \(d^{+,T}_I\) its least-cost distance. Put \(X^T_I:=d^{+,T}_I(\pi_I(a),\pi_I(b))\) and \(\Delta^T_I:=\mathrm{diam}\,G_I^{+,T}\). The T-cost is \(c^T_r:=1\) at SE steps and \(\delta_r\) at face steps.

\textbf{Lemma 13.G\_T {[}P; (g) P given GN Prop. G.3 and Lemma BL; E \S{}2.3; ref. V25; script-checked E-E: 74,102 windows, 2,691,239 class pairs, 10,690,544 capture slot pairs{]}.} Work on a diamond walk with marks (\(I\subset[0,L]\)), or on the bilateral walk (\(T_\mu\)).

\begin{itemize}
\tightlist
\item
  \textbf{(a) Measurability.} \(G_I^{+,T}\), with its labels, is a function of the increments and marks of the steps \(a+1,\dots,b\). Hence, for the i.i.d. walk with i.i.d. marks, graphs on intervals with disjoint interiors are independent, and the law depends only on \(b-a\).
\item
  \textbf{(b) Restriction.} \(V_I\), \(\approx_I\) and \(\iota_I\) are those of Lemma 13.G(b). \(\iota_I\) maps \(\varepsilon_t\) to \(e_t\), \(\psi_r\) to the pair \((L_{i_r},\mathrm{bot})\) of \(F_r\), and \(\beta_{r,p,q}\) to the blue edge \(L_pR_q\).
\item
  \textbf{(c) Comparison.} \(d_T(\iota_Iu,\iota_Iw)\le d^{+,T}_I(u,w)\).
\item
  \textbf{(d) Monotonicity.} If \(I\subset J\), then \(d^{+,T}_J\le d^{+,T}_I\) on \(V_I\).
\item
  \textbf{(e) Connectivity and costs.} \(d^{+,T}_I(\pi_I(t-1),\pi_I(t))\le c^T_t\le\max(1,i_t)\), and every vertex is within 1 of a contour vertex. Hence \(G_I^{+,T}\) is connected, and
  \[X^T_I\le\sum_{a<r\le b}c^T_r\le\sum_{a<r\le b}\max(1,i_r),\qquad\Delta^T_I\le2+\max_{a\le s\le t\le b}X^T_{[s,t]},\qquad X^T_I\le X_I.\]
\item
  \textbf{(f) Concatenation.} \(X^T_{[a,c]}\le X^T_{[a,b]}+X^T_{[b,c]}\).
\item
  \textbf{(g) Exhaustion.} In \(T_\mu\), for \(u,w\in V_I\), \(d^{+,T}_J(u,w)\) decreases to \(d_T(\iota_Iu,\iota_Iw)\) as \(J\uparrow\mathbb Z\), with equality for all large \(J\). For a diamond, \(V_{[0,L]}=V\) and \(d^{+,T}_{[0,L]}=d_T\).
\item
  \textbf{(h) Lift} (analogue of Lemma 13.G(g)\_bp). Extend the full graph \(\mathfrak G_l\) of BN/T26 Def. A by blue links of cost \(1/B_l\) between the slots \((t_p,-)\) and \((t'_q,+)\), with witness set \(\{t_p,t'_q\}\). The face step \(r\in(t_p,t'_q]\) is a hidden witness. Give face links the cost \(\delta_r/B_l\). Then for all slots \(x,y\) of \(I\), \(d^{+,T}_I(x,y)/B_l\) is the least cost of a full-graph path from \(x\) to \(y\) whose trace lies in the slot times of \(I\).
\end{itemize}

\emph{Proof outline.} (a)--(f) as Lemma 13.G with the additions; for (a), the backward scan of \(X\) from \(r-1\) inside \(I\) finds \(t_p\) iff \(t_p\ge a\). (g) A \(d_T\)-geodesic has red edges \(\lambda(t)\) (GN Prop. G.3) and blue edges with finite witnesses (Lemma BL); take \(J\) containing them. (h) Each internal link has its witnesses in \(I\), and conversely. {[}E \S{}2.3.{]} \ensuremath{\blacksquare}

\textbf{Remark 13.H\_T (face links are still needed) {[}P; E \S{}2.3; E-E{]}.} For a face step \(r\), the one-step window \([r-1,r]\) with blue links but without face links is connected iff the rung \((i_r,1)\) is present. On the full window, face links are redundant.

\textbf{Lemma 14.0\_T {[}P; E \S{}2.3; E-E{]}.} \(X^T_{[0,1]}=1\) at an SE step and \(X^T_{[0,1]}=\delta_1\) at a face step. Hence
\[(A^T_0)^{k_*}=u+E[\delta_1^{k_*};\text{face step}]\in[1,A_0^{k_*}].\]
Only \(0<A^T_0<\infty\) is used. E1 becomes \(2/A^T_0\le2\), and E2 holds with \(c^T_r\le\max(1,i_r)\).

\textbf{Section 14\_T and Lemma 15.3\_T {[}P / P-sk, as for the red metric; E \S{}2.3{]}.}

\begin{itemize}
\tightlist
\item
  (14.1)\_T is (14.1) with \(X^T_I\). (14.2)\_T follows from (f). Independence and stationarity follow from (a), \textbf{including the marks}.
\item
  Lemma 14.1\_T is verbatim, with (13.4)\_T (LN Prop. B) and the glue count \(\mathrm{Bin}(2^j,u)\).
\item
  Lemmas 14.2--14.4\_T {[}P-sk{]}: E1 with \(2/A^T_0\), and E2 with \(c^T_r\).
\item
  Lemma 15.3a\_T {[}P{]}: \(|d^{+,T}_J(\pi(a),x)-d^{+,T}_J(\pi(a'),x)|\le\sum_{a<r\le a'}c^T_r\).
\item
  Lemma 15.3\_T {[}P-sk given C: as Lemma 15.3\_bp, plus BF2{]}. The witness list gains blue links. A newly available blue link has \(t_p\) or \(t'_q\) in a fringe. If \(t_p/n\to c\), a fixed or independent Poisson cut, then \((c,\tau)\) is a weak X-chord by Remark BL-lim. So \(\tau=c\), since the fibre at \(c\) is a singleton (BF2). Then \((c,\tau')\) is a weak Y-chord, so \(\tau'=c\). The link is discarded with the fringe visits.
\end{itemize}

\hypertarget{ln-vertex-measures-glue-density-face-sizes-e-1.5-ref.-v25-f1-applied}{%
\subsubsection{2.4 Vertex measures, glue density, face sizes {[}E \S{}1.5; ref. V25 (F1 applied){]}}\label{ln-vertex-measures-glue-density-face-sizes-e-1.5-ref.-v25-f1-applied}}

\textbf{Lemma 13.I\_LCDT {[}P; reused verbatim, with a new epoch identity{]}.}

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \tightlist
  \item
    Slot measures: the number of tail slots of \(v\) is \(\mathrm{outdeg}(v)\), and the number of head slots is \(\mathrm{indeg}(v)\).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    \(\sum_v\delta_v=\delta_S+\delta_N+\sum_{r\in\mathcal G\cap[0,L-1]}\delta_{\pi(r+1)}\).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    Bilateral: \(\sum_v\delta_v=\sum_{r\in\mathcal G}\delta_{\pi(r+1)}\).
  \end{enumerate}
\end{itemize}

\emph{Proof of (b)} {[}\textbf{new} sentence: V25 item 1{]}. The non-glued vertices are \(b_0=S\) and the final upper chain \(\{\mathrm{head}(e_L)\}=\{N\}\) (Cor. 13.D(2)--(3)). \(W=b_1\) is glued at \(r=0\) (\(\pi(T_1)=W\)). The claim then follows from the glue bijection (\S{}2.2). \ensuremath{\blacksquare} (S13\textquotesingle s sentence "for an excursion, \(b_0=S\) and \(b_1=N\)" is false for the diamond, where the initial boundary is \((S,W)\). It was the only "verbatim" clause that silently used the bipolar start; V25 F1.)

\emph{Epoch form {[}P; script-checked E-A8{]}.} The points \(\pi(r+1)\) for \(r\in\mathcal G\) are \(w_j:=\pi(T_j)\), \(1\le j\le m\). So
\[\nu^V=\frac1{k+4}\Big(\delta_S+\delta_N+\sum_{j=1}^m\delta_{w_j}\Big),\qquad\|\nu^V-\nu^{\rm ep}\|_{TV}\le\frac2{k+4},\qquad\nu^{\rm ep}:=\frac1m\sum_{j=1}^m\delta_{w_j}.\]
Here \(w_1=W\) and \(w_m=E\) (\S{}2.6). {[}In S19\textquotesingle s notation \(n=k+1\), these are \(1/(n+3)\) and \(2/(n+3)\); Lemma 19.4\_LCDT(b), \S{}7.7.{]}

\textbf{Lemma 13.J\_LCDT (glue density) {[}constants changed{]}.}

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \tightlist
  \item
    Bilateral {[}P{]}. The indicators \(\mathbf 1\{\Delta Z_{r+1}=\mathrm{SE}\}\) are i.i.d. Bernoulli\((u)\), and \(n^{-1}\sup_{|a|,|b|\le t_0n}|G(a,b)-u(b-a)|\to0\) a.s. for every fixed \(t_0>0\). In epoch time the glue density is exactly 1.
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    Conditioning cost {[}P given Lemma G-c (\S{}4.8); C: DW Thm 6{]}. \(P(Z\in\mathcal W_k)=u\,q_{m-1}(x_0,x_0)\ge u\,c_-(m-1)^{-p-1}\) for all \(k\ge0\). This replaces the Baxter bound of 13.J(b)\_bp.
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    {[}P given (b){]}. For every event \(A\) measurable with respect to the steps and marks up to the \(m\)-th SE time, \(P^{\rm LCDT}_k(A)\le P(A)/P(Z\in\mathcal W_k)\le C(k+2)^{p+1}P(A)\). Since \(L\le2k+3\) on \(\mathcal W_k\), Hoeffding gives \(P^{\rm LCDT}_k(\max_{t\le L}|G(0,t)-ut|>\varepsilon k)\le C(k+2)^{p+2}e^{-\varepsilon^2k/3}\to0\).
  \end{enumerate}
\end{itemize}

\textbf{Lemma 13.K\_LCDT (maximal face size) {[}P; constants changed; script-checked E-C{]}.} For one step and \(m'\ge1\),
\[P(\text{face step with }i_r=i)=\mu s\Big(\frac s{1-s}\Big)^i,\qquad P(i_r\ge m')=P(j_r\ge m')=\frac{\mu s(1-s)}{1-2s}\Big(\frac s{1-s}\Big)^{m'}.\]
At \(\mu=1\), \(P(i_r\ge m')=(2/3)2^{-m'}\) (BN: \(2^{-m'-1}\)), and \(P(\max(i_r,j_r)\ge m')\le(4/3)2^{-m'}\). Also \(Ee^{\vartheta i_r}<\infty\) iff \(\vartheta<\log((1-s)/s)\).

\begin{itemize}
\tightlist
\item
  \emph{Bilateral.} \(P(\max_{|r|\le t_0n}\max(i_r,j_r)\ge A\log n)\le C(2t_0n+1)n^{-A\log((1-s)/s)}\) (fixed \(t_0>0\)), which is summable for \(A\log((1-s)/s)>2\). At \(\mu=1\), the threshold \(3\log_2n\) works as in BN.
\item
  \emph{Diamond.} By 13.J(c), \(P^{\rm LCDT}_k(\max_r\max(i_r,j_r)\ge A\log(k+2))\le C(k+2)^{p+2-A\log((1-s)/s)}\), which tends to 0 for \(A>(p+2)/\log((1-s)/s)\). At \(\mu=1\) (\(p=6.2165\)), \(A=9/\log2\), i.e. the threshold \(9\log_2(k+2)\), suffices and gives the bound \(C(k+2)^{-0.78}\).
\end{itemize}

\textbf{Lemma 13.L\_LCDT {[}P given Prop. 8.1\_LCDT (\S{}7.6); E \S{}1.5{]}.} In epoch time the statement is the identity of Lemma 13.I\_LCDT (TV error \(2/(k+4)\)); no coupling of glue times is needed. In step time the S13 proof applies with glue density \(u\) in place of \(1/2\): \(|g_l+1-l/u|\le C\varepsilon k\) on the Hoeffding event of 13.J(c). (S19 \S{}12 notes that 13.L is now unconditional, since Prop. 8.1\_LCDT is proved.)

\hypertarget{ln-section-14_lcdt-13.4_lcdt-and-lemma-15.3_lcdt-e-1.4-1.6-1.7-ref.-v25-f3-applied}{%
\subsubsection{2.5 Section 14\_LCDT, (13.4)\_LCDT and Lemma 15.3\_LCDT {[}E \S{}1.4, \S{}1.6, \S{}1.7; ref. V25 (F3 applied){]}}\label{ln-section-14_lcdt-13.4_lcdt-and-lemma-15.3_lcdt-e-1.4-1.6-1.7-ref.-v25-f3-applied}}

\textbf{(14.1)\_LCDT.} \(X_I:=d^+_I(\pi_I(a),\pi_I(b))\), \(\Delta_I:=\mathrm{diam}(G_I^+)\) and \(A_j:=(EX_{[0,2^j]}^{k_*})^{1/k_*}\), with \(k_*=48\). {[}\textbf{new} wording, V25 item 3: \(k_*=48\) is admissible for every \(\mu\), and it is the least admissible value at \(\mu=1\); for other \(\mu\) the least admissible value lies in \([33,48]\) (V27 C7), so 48 is the least \textbf{uniform} choice (\S{}8.2). E and S19 said "least \(k\) for every \(\mu\)".{]}

\textbf{(13.4)\_LCDT (volume growth) {[}C: DG v3 Thm 1.6, case 4, (1.12); GHS v3 \S{}3.3.4; checked in BP-L \S{}4.1{]}.} For a vertex \(\varrho\) of \(M_\mu\), a.s. \(\log\#B_{d_{\rm red}}(\varrho,R)/\log R\to d_\gamma\) with \(\gamma=\gamma(\mu)\). For \(T_\mu\) the same holds with \(d_T\) {[}P given C: LN Prop. B, i.e. GHS Lemma 3.20 (general setting, Rem. 3.22) and Lemma 1.11{]}. Root independence {[}P{]} is as in S13. It is used only in Lemma 14.1\_LCDT. DG case 4 is a proof by reference to GHS\textquotesingle s general setting (\S{}9.3).

\emph{Why the red skeleton is in case 4} {[}P for the hypotheses; v2.3, O-88{]}. DG\textquotesingle s case 4 is "one of the other distributions on infinite bipolar-oriented maps considered in {[}KMSW15, Section 2.3{]} for which the face degree distribution has an exponential tail and the correlation between the coordinates of the encoding walk is \(-\cos(\pi\gamma^2/4)\) (e.g., \ldots{} or one of the bipolar-oriented maps with biased face degree distributions considered in {[}KMSW15, Remark 1{]} (see also {[}GHS17, Section 3.3.4{]}), for which \(\gamma\in(0,\sqrt2)\))" (DG v3, list before Thm 1.6; quotation corrected in v2.4, O-106).

\begin{itemize}
\tightlist
\item
  The face-weighted families of KMSW v2 Thm 6 give the move \(m_{i,j}\) the probability \(a_{i+j+2}\lambda^{i+j}/C\), a function of \(i+j\). The red step law \(\mu\binom{i+j-2}{i-1}s^{i+j}\) is not of this form. It is a biased law in the sense of KMSW v2 Remark 5 (the remark that DG and GHS cite as "Remark 1"): the probabilities are not fixed by the face size, and the law is symmetric under \((-i,j)\mapsto(-j,i)\).
\item
  DG prove Thm 1.6 for the maps other than the mated-CRT map through the coupling results of GHS: "Proposition 4.7 together with the coupling results for M and G established in {[}GHS17{]} (see in particular {[}GHS19, Theorem 1.5 and Lemma 1.12{]}) shows \ldots" (DG v3, proof of Thm 1.6, p. 49). DG also point to {[}GHS17, Section 3.3.4{]} for these maps ("see also"); there the couplings are proved under (3.20)--(3.21), which the next two items check (v2.4, O-107; reworded in v2.5, O-126).
\item
  GHS v3 \S{}3.3.4 proves those couplings for every encoding walk with two properties: "The only properties of Z = (L, R) that we used in Sections 3.3.2 and 3.3.3 are as follows: (3.20) \ldots{} (3.21) \ldots{} as long as Z satisfies (3.20)-(3.21), we can construct an infinite planar map associated with Z \ldots{} Thus, we have established Theorem 1.9 in case 4." (3.20): i.i.d. increments, mean zero, correlation in \((-1,1)\). (3.21): support in their (3.7), and \(E[e^{b|\Delta Z_1|}]<\infty\) for some \(b>0\).
\item
  The red walk satisfies both: its steps are i.i.d. and centred, with correlation \(\rho(\mu)\in(-1,-7/8]\) (\S{}1.2); its support \(\{(1,-1)\}\cup\{(-i,j):i,j\ge1\}\) lies in the KMSW support, which is GHS\textquotesingle s (3.7) up to their reflection (GHS footnote 7); it has exponential moments (Lemma 13.K\_LCDT). \(M_\mu\) is the map sewn from the bilateral walk (Theorem 13.1\_LCDT(c)), as in GHS \S{}3.3.4.
\end{itemize}

\textbf{Lemma 14.0\_LCDT {[}P; constants changed; script-checked E-C{]}.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Cost bound.} \(X_I\le\sum_{a<r\le b}c_r=\sum_{a<r\le b}\max(1,i_r)\), and \(Ee^{\vartheta\max(1,i_1)}<\infty\) for \(\vartheta<\log((1-s)/s)\). Hence \(A_j\le2^j\|\max(1,i_1)\|_{k_*}<\infty\).
\item
  \emph{Exact \(A_0\).} In \(G^+_{[0,1]}\): \(X_{[0,1]}=1\) at an SE step, and \(X_{[0,1]}=i\) at a face step \((-i,j)\). (At a face step there is no X-chord, no Y-chord and no glue. So the four slots are four classes, joined by \(\varepsilon_0\), \(\varepsilon_1\) and \(\psi_1\), of cost \(i\). BN\textquotesingle s cases "\(i=0\)" and "\(i\ge2\) and \(j=0\)" are vacuous.) Hence
  \[A_0^{k_*}=u+\mu s\sum_{i\ge1}i^{k_*}\Big(\frac s{1-s}\Big)^i;\qquad\text{at }\mu=1:\ A_0^{k_*}=\tfrac23+\tfrac23\mathrm{Fub}(k_*),\]
  with \(\mathrm{Fub}(k)=\sum_{i\ge1}i^k2^{-i-1}\) the ordered Bell numbers. At \(k_*=48\): \(A_0^{48}=2.6081943043\cdot10^{68}\), \(A_0=26.6281144832\) and \(2/A_0=0.0751086\). (This is an exact rational computation, E-C3.)
\item
  Positivity, (14.2), independence and stationarity are verbatim (Lemma 13.G(a), (f)).
\end{enumerate}

\textbf{Lemma 14.1\_LCDT (norm growth) {[}P given C: (13.4)\_LCDT{]}.} \(\limsup_j(\log_2A_j)/j\ge p_\gamma\). The proof is verbatim, with the count of distinct vertices in the ball replaced by \(G(0,2^j)\sim\mathrm{Bin}(2^j,u)\): with probability \(\to1\) the ball contains \(\ge u2^j/2\) distinct glue vertices (Lemma 13.I(c)).

\textbf{Lemmas 14.2--14.4\_LCDT {[}P-sk: S13 / BN with edits E1, E2{]}.} Verbatim. E1 uses \(2/A_0=0.0751\) (\(k_*=48\), \(\mu=1\)). E2 uses one-step costs \(\le\max(1,i_r)\). The change of units uses \(\Sigma\).

\textbf{Lemma 15.3a\_LCDT {[}P; verbatim{]}.} \(|d^+_J(\pi(a),x)-d^+_J(\pi(a'),x)|\le\sum_{a<r\le a'}\max(1,i_r)\). With Lemma 13.K\_LCDT, one-step perturbations are \(O(\log n)=o(B_n)\).

\textbf{Lemma 15.3\_LCDT {[}P-sk given C, as Lemma 15.3\_bp; constants changed{]}.} The proof edits (i)--(iv) of S13 \S{}6 are verbatim. One sentence of the Poisson-clock paragraph changes. BN\textquotesingle s "there is no parity constraint: \(\nu(0,0)=1/8\)" becomes: \textbf{the step walk is strongly aperiodic because the differences of its support points generate \(\mathbb Z^2\): \((-2,1)-(-1,1)=(-1,0)\) and \((-1,2)-(-1,1)=(0,1)\)} (E-C1). The clock covariance is \(\Sigma\). (Conflict 8, \S{}0.5: BP-L said "unchanged".)

\hypertarget{ln-the-ends-of-the-contour-e-2.4-ref.-v25-f4-applied}{%
\subsubsection{2.6 The ends of the contour {[}E \S{}2.4; ref. V25 (F4 applied){]}}\label{ln-the-ends-of-the-contour-e-2.4-ref.-v25-f4-applied}}

Let \(v_t:=\pi(t)\) for \(0\le t\le L\), and \(w_j:=\pi(T_j)\) for \(1\le j\le m\). Let \(D(I):=\max_{s,t\in I}d^+_I(\pi(s),\pi(t))\), computed in \(G^+_I\) (red) or \(G^{+,T}_I\) (T).

\textbf{Lemma (ends of the contour) {[}P; E \S{}2.4; script-checked E-F on 4,754 diamonds{]}.} For every diamond (\(k\ge0\)), with \(F_2\) the first face (type \((1,j_2)\)) and \(F_{L-1}\) the last face (type \((i_{L-1},1)\)):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(v_0=S\), \(v_1=W\), \(v_2=S\), \(v_3=R_1(F_2)\); \(v_{L-2}=L_{i_{L-1}}(F_{L-1})\), \(v_{L-1}=S\), \(v_L=E\). The contour vertices are \(V\setminus\{N\}\), and \(N\) is adjacent to \(W\) and to \(E\). Also \(w_1=W\), \(w_2=R_1(F_2)\), \(w_{m-1}=L_{i_{L-1}}(F_{L-1})\) and \(w_m=E\).
\item
  \emph{Step-time end blocks (both metrics).} \(D([0,1])=D([0,2])=D([L-1,L])=1\), \(d(S,E)=1\) and \(d(S,N)=2\).
\item
  \emph{Epoch-time end blocks, SE-to-SE windows.} The first window \([T_1,T_2]=[1,3]\) and the last \([T_{m-1},T_m]=[L-2,L]\) satisfy
  \[\begin{gathered}D_{\rm red}([1,3])=2,\quad D_T([1,3])=1;\\ D_{\rm red}([L-2,L])=\min(\max(i_{L-1},2),3)\le3,\quad D_T([L-2,L])=\min(i_{L-1},2)\le2.\end{gathered}\]
  Also \(d(w_1,w_m)=d(W,E)=2\) for \(k\ge1\) (1 for \(k=0\)). Finally \(d_{\rm red}(w_1,w_2)=d_{\rm red}(w_{m-1},w_m)=2\) and \(d_T(w_1,w_2)=d_T(w_{m-1},w_m)=1\).
\end{enumerate}

\emph{Proof outline} (E \S{}2.4). The proof follows the sewing through steps 1--3 and \(L-2,\dots,L\) using the forced ends, and reads off the classes of \(G^+_{[1,3]}\) and \(G^+_{[L-2,L]}\). In \(T\), the rung \((1,1)\) of \(F_2\) (fan at \(W\)) and the rung \((i,1)\) of \(F_{L-1}\) (fan at \(E\)) give blue links. \(WE\) is not an edge for \(k\ge1\) (LN Lemma 2.2). \ensuremath{\blacksquare}

\textbf{Consequence for (19.15)\_LCDT.} BN\textquotesingle s additive constant \(2B_L^{-1}\) becomes:

\begin{itemize}
\tightlist
\item
  in step time, \((1+1+1)B^{-1}=3B^{-1}\);
\item
  in SE-to-SE epoch windows, \((2+3+2)B^{-1}=7B^{-1}\) (red) and \((1+2+2)B^{-1}=5B^{-1}\) (\(d_T\)).
\end{itemize}

Only finiteness of these constants is used. Every vertex is within distance 1 of a contour vertex.

\textbf{Window conventions} {[}\textbf{new} sentence: V25 item 4{]}. E\textquotesingle s epoch windows \([T_j,T_{j+1}]\) run from SE step to SE step. S19 and this note use \(I_{j-1,j}=[\tau_{j-1},\tau_j]=[T_j-1,T_{j+1}-1]\) (\S{}1.4). The two differ by one step at each end. In S19\textquotesingle s convention the end constants are: the first window lies within distance 1 of \(S\), and the last within 4 (red) or 3 (\(d_T\)) (S19 \S{}12; \S{}7.6). Both statements are correct in their own convention (V25 F4); this note uses S19\textquotesingle s. The red end bound 4 is sharp: it is attained on 149 tested diamonds (V25 scope remark). (Conflict 6, \S{}0.5.)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{ln-continuum-facts-for-kappa8-e-part-3-ref.-v25}{%
\subsection{\texorpdfstring{3. Continuum facts for \(\kappa'>8\) {[}E Part 3; ref. V25{]}}{3. Continuum facts for \textbackslash kappa\textquotesingle\textgreater8 {[}E Part 3; ref. V25{]}}}\label{ln-continuum-facts-for-kappa8-e-part-3-ref.-v25}}

The sources are BN \S{}3 (and \S{}1.5, \S{}6.3), the bipolar fragment K12 \S{}\S{}2--7 and the trust-base file CS (\texttt{repair/\allowbreak{}trust/\allowbreak{}continuum\_\allowbreak{}steps.\allowbreak{}md}) \S{}\S{}S, 1--4. E did not re-open the cited papers. The hypotheses and ranges below are those recorded in K12 and CS (K12 \S{}1 and CS \S{}5 list the versions read). "C" therefore means "C, as read in K12/CS". V25 checked the arithmetic and the identities, but not the hypotheses of the cited theorems. Its advisory item 8 asks for a citation audit of R1--R10 before submission; that audit has not been done (\S{}10.3).

\hypertarget{ln-the-parameters-on-the-mu-line-p-by-calculus-c-ghms-v2-thm-1.1-for-the-identification-of-gamma-script-checked-lc_e_params}{%
\subsubsection{\texorpdfstring{3.1 The parameters on the \(\mu\)-line {[}P by calculus; C: GHMS v2 Thm 1.1 for the identification of \(\gamma\); script-checked \texttt{lc\_\allowbreak{}E\_\allowbreak{}params}{]}}{3.1 The parameters on the \textbackslash mu-line {[}P by calculus; C: GHMS v2 Thm 1.1 for the identification of \textbackslash gamma; script-checked {]}}}\label{ln-the-parameters-on-the-mu-line-p-by-calculus-c-ghms-v2-thm-1.1-for-the-identification-of-gamma-script-checked-lc_e_params}}

\begin{itemize}
\tightlist
\item
  \textbf{Correlation.} The step law has mass 1, zero drift, equal variances, and correlation
  \[\rho(\mu)=-1+f(s)/2,\qquad f(s):=\frac{s(1-2s)}{(1-s)^2},\qquad s=s(\mu).\]
\item
  \textbf{\(\gamma\), \(\kappa\), \(\kappa'\).} \(\gamma(\mu)\) is the unique \(\gamma\in(0,\sqrt2)\) with \(\rho=-\cos(\pi\gamma^2/4)\). Equivalently, \(\rho\) equals the correlation \(-\cos(4\pi/\kappa')\) of GHMS v2 Thm 1.1, which is stated for \(\gamma\in(0,\sqrt2)\). So \(\gamma^2=(4/\pi)\arccos(-\rho)\), \(\kappa:=\gamma^2\) and \(\kappa':=16/\gamma^2\).
\item
  \textbf{Range {[}P{]}.} \(f'(s)=(1-3s)/(1-s)^3\), so \(f\) has its maximum \(f(1/3)=1/4\), and \(f\to0\) at both ends of \((0,1/2)\). Also \(\mu(s)\) is strictly decreasing. Hence \(\rho(\mu)\in(-1,-7/8]\), with equality iff \(\mu=1\), and
  \[\kappa=\gamma^2\in(0,0.643445],\qquad\kappa'\in[24.866151,\infty)\quad\text{for every }\mu>0.\]
  \(\kappa'(\mu)\) is decreasing on \((0,1]\), increasing on \([1,\infty)\), and tends to \(\infty\) as \(\mu\to0\) or \(\infty\). {[}Script: 40,001 values of \(\mu\in[1.25\cdot10^{-25},1.28\cdot10^{26}]\).{]} (Conflict 14, \S{}0.5: BP-L wrote \((24.87,\infty)\).)
\end{itemize}

\textbf{Table 3.1} (from \texttt{lc\_\allowbreak{}E\_\allowbreak{}params.\allowbreak{}log}; E \S{}3.1).

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.1667}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Quantity
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Formula
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\mu=1\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\mu=0.05\) or \(20\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\mu=100\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
BN (\(\kappa'=12\))
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\rho\) & \(-\cos(\pi\gamma^2/4)\) & \(-0.875\) & \(-0.9363\) & \(-0.9678\) & \(-1/2\) \\
\(\gamma\) & & 0.80215 & 0.67595 & 0.56934 & 1.1547 \\
\(\kappa=\gamma^2\) & & 0.643445 & 0.45691 & 0.32415 & 4/3 \\
\(\kappa'\) & \(16/\kappa\) & 24.866 & 35.018 & 49.359 & 12 \\
\(\chi\) & \(2/\sqrt\kappa-\sqrt\kappa/2\) & 2.0922 & 2.6208 & 3.2281 & \(2/\sqrt3\) \\
\(\lambda\) & \(\pi/\sqrt\kappa\) & 3.9165 & 4.6476 & 5.5179 & \(\pi\sqrt3/2\) \\
\(\theta_c\) & \(\pi\kappa/(4-\kappa)\) & 0.6022 & 0.4051 & 0.2770 & \(\pi/2\) \\
(8.9) index \(n\) & \(\kappa/4\in((n-1)/n,n/(n+1)]\) & 1 & 1 & 1 & 1 \\
gap bound & \(2\lambda-\pi\chi=\pi\sqrt\kappa/2\) (vs \(\pi\chi\)) & 1.260 (vs 6.573) & 1.062 (vs 8.234) & 0.894 (vs 10.14) & \(\pi/\sqrt3\) (vs \(2\pi/\sqrt3\)) \\
force point \(\rho_f\) & \(2-\kappa\) & 1.3566 & 1.5431 & 1.6758 & 2/3 \\
interior weight & \(2\kappa-8\) & \(-6.7131\) & \(-7.0862\) & \(-7.3517\) & \(-16/3\) \\
frontier dimension \(d\) & \(1+\kappa/8\) & 1.0804 & 1.0571 & 1.0405 & 7/6 \\
chaos parameter \((\gamma/2)^2\) (vs \(2d\)) & \(\kappa/4\) & 0.1609 (vs 2.161) & 0.1142 (vs 2.114) & 0.0810 (vs 2.081) & 1/3 (vs 7/3) \\
\(Q_\gamma\) & \(2/\gamma+\gamma/2\) & 2.8944 & 3.2968 & 3.7975 & \(4/\sqrt3\) \\
\(\gamma Q_\gamma\) & \(2+\kappa/2\) & 2.3217 & 2.2285 & 2.1621 & 8/3 \\
zipper wedge parameter & \(\gamma-2/\gamma\) (\(<Q_\gamma\)) & \(-1.6912\) & \(-2.2828\) & \(-2.9435\) & \(-1/\sqrt3\) \\
cone wedge weight & \(2-\gamma^2/2\) (\(\ge\gamma^2/2\)) & 1.6783 & 1.7715 & 1.8379 & 4/3 \\
cone exponent \(p\) & \(\pi/\arccos(-\rho)=\kappa'/4\) & 6.2165 & 8.7544 & 12.340 & 3 \\
\end{longtable}

\hypertarget{ln-the-conditions-as-functions-of-kappa-alone-p-by-arithmetic-e-3.2-script-part-b-200000-values-of-kappain8108}{%
\subsubsection{\texorpdfstring{3.2 The conditions, as functions of \(\kappa'\) alone {[}P by arithmetic; E \S{}3.2; script Part B: 200,000 values of \(\kappa'\in(8,10^8]\){]}}{3.2 The conditions, as functions of \textbackslash kappa\textquotesingle{} alone {[}P by arithmetic; E \S{}3.2; script Part B: 200,000 values of \textbackslash kappa\textquotesingle\textbackslash in(8,10\^{}8{]}{]}}}\label{ln-the-conditions-as-functions-of-kappa-alone-p-by-arithmetic-e-3.2-script-part-b-200000-values-of-kappain8108}}

Every hypothesis on the parameter carried by the inputs of BN \S{}3, K12 and CS is one of R1--R10. Let \(\kappa'>8\), so \(\kappa=16/\kappa'\in(0,2)\) and \(\gamma=\sqrt\kappa\in(0,\sqrt2)\).

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\#
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Condition
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Holds for \(\kappa'>8\) because
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Used by (as recorded in K12/CS)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
R1 & \(\kappa'>4\) & --- & DMS L. 8.2, L. 8.11, Thm 1.9, Thm 1.11; GMS v3 L. 2.4, \S{}2.1.3 \\
R2 & \(\kappa'\ge8\) & --- & GHMS v2 L. 1.4; DMS L. 8.12; Theorem D as stated in DG, GMS, Survey \\
R3 & \(\kappa'\ne8\) & --- & RS v4 Thm 5.1, Thm 7.1 (LSW04 is needed only at \(\kappa'=8\)) \\
R4 & \(2\lambda-\pi\chi\le\pi\chi\) & \(2\lambda-\pi\chi=\pi\sqrt\kappa/2\le\pi\chi\iff\kappa\le2\) & IG4 Thm 1.7 (G1(c)) \\
R5 & \(n=1\) in DMS (8.9) & \(\kappa/4<1/2\); equivalently \(\theta_c<\pi\) & BF1 (size \(\le3\)), the DMS p. 147 band analysis \\
R6 & \(-\kappa/2\ge\kappa/2-2\) & \(\iff\kappa\le2\) & GHMS L. 1.8 with IG4 \S{}2.3 (G1(b)) \\
R7 & \(\kappa\le8/3\) & \(\kappa<2\) & IG4 Thm 1.1 (G1(a)); IG1 Rem. 2.3 (\(\rho_f=2-\kappa\ge\kappa/2-2\)) \\
R8 & \(\gamma<\sqrt2\) & \(\kappa<2\) & GHMS v2 Thm 1.1; MS15 v4 Thm 1.1, branch \(\gamma\le\sqrt2\); DMS Thm 1.9 \\
R9 & \(\gamma\in(0,2)\), \(Q_\gamma>2\), \(\chi=Q_\gamma-\gamma>0\) & \(Q_\gamma-2=(2-\gamma)^2/(2\gamma)\), \(Q_\gamma-\gamma=(4-\gamma^2)/(2\gamma)\) & MS15 v4 Thm 1.1; Survey v2 (4.3), L. 4.9; QZIP / She16 Thm 1.8; CHG L. 3.7; BN \S{}1.5 (RN Thm 1.10, Lemma 8.1) \\
R10 & \(\kappa<4\); \((\gamma/2)^2<2d\); \(\gamma-2/\gamma<Q_\gamma\) & \(\kappa<2\); \(\kappa/4<1/2<2<2d\); \(\gamma-2/\gamma<0<Q_\gamma\) & Benoist v1 Prop. 3.3, Def. 2.11, Rem. 2.17; LR15 v2 Thm 1.1 \\
\end{longtable}

\textbf{Therefore every condition holds, strictly, at every \(\kappa'>8\).} No input needs an upper bound on \(\kappa'\). Two kinds of margin go to 0:

\begin{itemize}
\tightlist
\item
  R2 and R4--R8 as \(\kappa'\to8+\);
\item
  \(\gamma>0\) as \(\kappa'\to\infty\).
\end{itemize}

On the \(\mu\)-line every margin is minimal at \(\mu=1\), except \(\gamma>0\) and \((\gamma/2)^2<2d\).

\hypertarget{ln-fact-by-fact-e-3.3}{%
\subsubsection{3.3 Fact by fact {[}E \S{}3.3{]}}\label{ln-fact-by-fact-e-3.3}}

Notation is as in BN \S{}3.1. \(\eta\) is whole-plane space-filling SLE\(_{\kappa'}\) with \(\kappa'=\kappa'(\mu)\), from \(\infty\) to \(\infty\). It is independent of a \(\gamma(\mu)\)-quantum cone and parametrized by \(\mu_h\)-area, and \(Z=(L,R)\) is its boundary-length process. "As BN" means that the BN/K12/CS statement and proof are used word for word, with the values of Table 3.1 (\textbf{reused, constants changed}).

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\#
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Fact (BN \S{}3 numbering; K12/CS)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
LCDT statement
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Inputs (\S{}3.2)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Status
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
1 & Brownian law & \(Z\) is a two-sided planar BM with stationary increments and correlation \(\rho(\mu)=-\cos(4\pi/\kappa')\in(-1,-7/8]\) & R1, R8 (DMS L. 8.2, Thm 1.9; GHMS v2 Thm 1.1) & C \\
2 & Determination, interval determination & as BN & R1, R9 (DMS Thm 1.11; Survey L. 4.9) & C \\
3 & Topological mating; fibres = \(\equiv\)-classes (K12 \S{}3) & as BN. The K12 \S{}3 audit of DMS \S{}8.2 reads for every \(\kappa'>4\); (8.9) is the only \(\kappa\)-dependent input & R1, R2, R5 & C \\
4 & \(n=1\) and rules G1(a)--(d) & flow lines are simple and transient; \(\eta_x^L\cap\eta_x^R=\{x\}\); \(\eta_x^L\cap\eta_y^R=\emptyset\); same-angle lines merge & R4--R7 (IG4 Thms 1.1, 1.7, 1.9, 1.12, (3.14)--(3.15); GHMS L. 1.8) & C \\
5 & (I1), BF4 properness & as BN & R1 (DMS L. 8.11); second route R2, R3 & C + P \\
6 & (I2) = CS Thm 3.5: at every time, \(\partial P_t\) is two boundary paths covered by rational flow lines & as BN & (I1), (I3), (D) (GMS v3 \S{}2.1.3), G1 & P given C \\
7 & G0, G2 (CS Cor. 3.6) & as BN, all pairs of times & (I2), G1 & P given C \\
8 & Record statement G3 = CS Thm 4.0, Cor. 4.6 (DMS L. 8.8) & forward and backward records from \(t(z)\) lie on \(\eta_z^L\), in order, with the converse and the lengths & R1, R2, R3; G1; CS Lemma 3.7 & P given C \\
9 & BF2 (CS Lemma 3.7) & fixed and Poisson times have singleton fibres & R1 & P \\
10 & BF3 & as BN & none & P \\
11 & BF1\ensuremath{{}^{\prime}} (no mixed records) & as BN & G2(b), G3, BF2 & P given C \\
12 & BF1 (fibres: classes of (13.6), size \(\le3\), single coordinate, triples) & as BN & R5; BF1\ensuremath{{}^{\prime}}, BF3 & P given C \\
13 & G4 (two half-planes) & as BN & G0, G2 & P given C \\
14 & Theorem D (cells \(\eta([a,b])\) are closed disks), BF5 & as BN & G0, G2, G4, BF2 & P given C \\
15 & Future chordal SLE\(_{\kappa'}\); no \(\pi/2\)-cone times & as BN & R2 & C + P \\
16 & Sphere encoding, symmetric interval & the unit-area sphere with SLE\(_{\kappa'}\) is encoded by the correlated cone excursion with correlation \(\rho(\mu)\) & R8 (MS15 v4 Thm 1.1, branch \(\gamma\le\sqrt2\)) & C \\
17 & Root fibre (19.13) & \(\eta_{\rm sph}^{-1}(q)=\{0,1\}\) & MS15 Thm 1.1 construction, BF4, Theorem D & P given C \\
18 & Sphere fibres on \((0,1)\) & BF1--BF3, BF5 on compact subintervals & as BN & P-sk \\
19 & Locality, CS Step 1 (Thm 1.0) & as BN & R1 (GMS v3 L. 2.4); IG4 Thms 1.1--1.2 with SS13 L. 3.9 (not re-read, as in CS); Theorem D & P given C \\
20 & Benoist transfer, CS Step 2 (Thm 2.0) & as BN, with \(d=1+\kappa/8\) and \((\gamma/2)^2=\kappa/4\) & R10, R9; CS Lemma 2.3. Residual C: identification of the DMS length with \(C\Phi\) (Survey v2 pp. 33, 35), as in CS \S{}2.5 & P given C \\
21 & CS Lemma 2.3(ii), the force-point line & \(\eta_w^L\) is whole-plane SLE\(_\kappa(\rho_f)\) with \(\rho_f=2-\kappa\); after \(1/g_{T_1}\) and a M\"{o}bius map it is chordal SLE\((\kappa;2-\kappa,2\kappa-8)\), mutually absolutely continuous with chordal SLE\(_\kappa\) up to the exit time of the \(\delta\)-constraints (SW05 Thms 3, 6, Rem. 7; IG1 Rem. 2.3) & R7. For every \(\kappa'>8\), \(\rho_f\in(0,2)\): there is always a boundary force point, so the \(\kappa'=12\) version of the proof is the template & P given C \\
22 & Labelled frontier arcs & as BN & CS Thm 1.0 & P given C \\
23 & Range conditions of BN \S{}1.5 & RN Thm 1.10 (\(\gamma\in(0,2)\), \(Q_\gamma>2\), \(\chi>0\), \(\xi=\gamma p_\gamma>0\)); Lemma 8.1 (\(Q_\gamma>\gamma\)); GMS \(\kappa'>4\); uniqueness of \(\gamma\) from \(\rho\) & R1, R8, R9 & P by arithmetic \\
24 & Seams (BN \S{}6.3, Lemmas T3.3--T3.7) & as BN; in T3.7(ii) "SLE\(_{4/3}\)-type, dimension 7/6, \((\gamma/2)^2=1/3<7/3\)" becomes "SLE\(_\kappa\)-type, dimension \(1+\kappa/8\), \((\gamma/2)^2=\kappa/4<2d\)" & BF1, BF1\ensuremath{{}^{\prime}}, BF2--BF4, rows 19--20 & as BN (P / P modulo C) \\
\end{longtable}

\textbf{Conclusion {[}P given the C items of the table; E \S{}3.3{]}.} Every continuum fact used by BN \S{}3 (and \S{}\S{}1.5, 6.3), K12 and CS holds at \(\kappa'=\kappa'(\mu)\) for every \(\mu>0\), and more generally at every \(\kappa'>8\), with the same proofs.

\textbf{The range conditions of RN and BN at \(\gamma(\mu)\)} (row 23) {[}P by arithmetic{]}:

\begin{itemize}
\tightlist
\item
  RN Theorem 1.10 needs \(\gamma\in(0,2)\), \(Q_\gamma>2\), \(\chi>0\) and \(\xi>0\). Here \(\gamma\le0.80215\), \(Q_\gamma\ge2.8944\) and \(\chi\ge2.0922\).
\item
  Lemma 8.1 needs \(Q_\gamma>\gamma\), and \(Q_\gamma-\gamma=\chi>0\).
\end{itemize}

\hypertarget{ln-parameter-specific-items-e-3.4}{%
\subsubsection{3.4 Parameter-specific items {[}E \S{}3.4{]}}\label{ln-parameter-specific-items-e-3.4}}

These items are to be re-read in a write-up, not re-proved.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{Text substitutions:}

  \begin{itemize}
  \tightlist
  \item
    "SLE\(_{12}\)" becomes "SLE\(_{\kappa'}\)";
  \item
    "SLE\(_{4/3}(2/3)\)" becomes "SLE\(_\kappa(2-\kappa)\)";
  \item
    "\(\rho=-1/2\)" becomes "\(\rho(\mu)=-\cos(4\pi/\kappa')\)";
  \item
    "\(\kappa=4/3<4\), \(d=7/6\), \(\tilde\gamma^2=1/3<7/3\)" becomes "\(\kappa<4\), \(d=1+\kappa/8\), \(\tilde\gamma^2=\kappa/4<2d\)";
  \item
    "wedge parameter \(-1/\sqrt3<Q\)" becomes "\(\gamma-2/\gamma<0<Q_\gamma\)".
  \end{itemize}
\item
  \emph{The force-point weights in CS Lemma 2.3(ii).} \(\rho_f=2-\kappa\in[1.3566,2)\) and the interior weight \(2\kappa-8\in(-8,-6.7131]\) on the \(\mu\)-line.
\item
  \emph{(8.9) with \(n=1\).} The index is constant (\(=1\)) on \(\kappa\in(0,2]\). The margin is \(\theta_c=0.6022<\pi\). \(\theta_c\) itself enters no proof.
\item
  \emph{\(I(\kappa')=3\)} (merge points are triple points, 1-flow points are double points). It is used only as a consistency check of BF1 item 2. It is read from IG4 Prop. 4.9 in BP-L \S{}4.4. No LCDT fragment re-read IG4 Prop. 4.9, and nothing in this note uses it (conflict 15, \S{}0.5).
\item
  \emph{Benoist\textquotesingle s parameters:} \((\gamma/2)^2=\kappa/4=0.1609\) and \(d=1+\kappa/8=1.0804\) at \(\mu=1\).
\item
  \emph{Parameter-specific but not continuum facts:}

  \begin{itemize}
  \tightlist
  \item
    the cone exponent \(p=\kappa'/4\) (\S{}4);
  \item
    \(\gamma Q_\gamma=2+\kappa/2\in(2,2.3218]\), which enters the chart constant \(a=2^{21/(\gamma Q_\gamma)}\) (\S{}8.3);
  \item
    the DG v3 Thm 1.2 branch \(\gamma\le\sqrt{8/3}\), used for the exponents (\S{}\S{}8.1--8.2);
  \item
    (13.4)\_LCDT (\S{}2.5).
  \end{itemize}
\end{enumerate}

\hypertarget{ln-remarks-e-3.5}{%
\subsubsection{3.5 Remarks {[}E \S{}3.5{]}}\label{ln-remarks-e-3.5}}

\begin{itemize}
\tightlist
\item
  \textbf{Uniformity in \(\mu\) is not claimed here.} Every statement above is for a fixed \(\mu\). As \(\mu\to0\) or \(\infty\), \(\gamma\to0\) and \(Q_\gamma\to\infty\), so constants such as the chart constant and the cone exponent degenerate. The theorems are stated for each fixed \(\mu\) (\S{}8).
\item
  \textbf{Blue links in the limit {[}P-sk given Remark BL-lim and BF1{]}.} In Remark BL-lim, \(s,\tau,\tau'\) lie in one fibre (BF1 "\ensuremath{\Leftarrow}"). By the single-coordinate clause of BF1 (BF1 "\ensuremath{\Rightarrow}", which holds a.s. for all fibres at once), one of the two chords is degenerate: \(s=\tau\) or \(\tau=\tau'\). T26-L does not use this sharpening; capture uses BF1(\ensuremath{\Leftarrow}) only (\S{}6T.4).
\item
  \textbf{Not covered (X), as in K12 \S{}8.4 and BN:} the \(\theta\)-curve lemma has no book reference (BN \S{}3.4), and SS13 L. 3.9 was not re-read (CS).
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{ln-kernel-inputs-replaces-bn-4-k-16-ref.-v24}{%
\subsection{4. Kernel inputs (replaces BN \S{}4) {[}K \S{}\S{}1--6; ref. V24{]}}\label{ln-kernel-inputs-replaces-bn-4-k-16-ref.-v24}}

BN \S{}4 proves a two-sided Gaussian bound for the killed bipolar kernel through the exact Doob drift of the polynomial harmonic function \(W\) (BN Lemma C0, Prop. H, Lemma F). For LCDT the cone exponent \(p\) is irrational, so no polynomial harmonic function exists and that route is closed (K \S{}5). This section replaces BN \S{}4 by inputs at the fixed start \(x_0\). Section 19 needs nothing more (\S{}4.9, \S{}7). \textbf{Everything in this section is new for LCDT} (provenance). Literature credits are in \S{}0.3 (PAT-L L3).

Notation is that of the Conventions and \S{}1.4: the epoch walk \(S_n\), the kernel \(q_n\), and \(\psi(r,n)=\min(r^2/n,r)\). For \(\alpha\in[0,1]\), \(\psi(\alpha r,n)\ge\alpha^2\psi(r,n)\); \(\psi(r,\cdot)\) is nonincreasing; and \(\min(Ar^2/n,Br)\ge\min(A,B)\psi(r,n)\). \textbf{Renaming} {[}V24 F1{]}: K\textquotesingle s distance \(\rho\) is \(r\) here, K\textquotesingle s \((1-\eta)\rho\) is \(r'\), K\textquotesingle s \(\rho/\sqrt n\) is \(R\), and DW-rev\textquotesingle s constant (K\textquotesingle s \(R\)) is \(R_S\).

\hypertarget{ln-the-cone-chart-p-k-1.2-ref.-v24}{%
\subsubsection{4.1 The cone chart {[}P; K \S{}1.2; ref. V24{]}}\label{ln-the-cone-chart-p-k-1.2-ref.-v24}}

\begin{itemize}
\tightlist
\item
  \textbf{Shift.} \(h=(1/2,-1/2)\); for \(y\in\mathbb Z^2\), \(y\in D\) iff \(y+h\in Q^\circ\); \(x_0+h=(1/2,1/2)\).
\item
  \textbf{Chart.} \(M=\Sigma_{\rm ep}^{-1/2}\) and \(K=MQ^\circ\). The walk \(Z_n:=M(S_n+h)\) has i.i.d. increments \(M\xi\) with mean 0 and identity covariance, on the lattice \(M\mathbb Z^2\). Under \(P_y\), \(\tau\) is the exit time of \(Z\) from \(K\) started at \(M(y+h)\).
\item
  \textbf{Wedge.} \(K\) is an open convex wedge of opening \(\theta=\arccos(-\rho)\in(0,\pi/2)\) (DW Example 2), and \(p=\pi/\theta\). At \(\mu=1\), \(\theta=0.505361\) and \(p=6.216538\). Along the \(\mu\)-line \(p\ge6.2165>2\) (\(p=6.3536\) at \(\mu\in\{1/2,2\}\), \(6.9517\) at \(\mu\in\{1/5,5\}\), \(8.7544\) at \(\mu\in\{1/20,20\}\)).
\item
  \textbf{Harmonic function.} \(u(z)=r^p\sin(p\varphi)\) is the positive harmonic function of \(K\) vanishing on \(\partial K\), unique up to a constant factor. Its normalisation is absorbed in \(C_S\).
\item
  \textbf{Symmetry.} \(J\Sigma_{\rm ep}J=\Sigma_{\rm ep}\), so \(JM=MJ\) and \(JK=K\): \(J\) is the reflection of \(K\) in its bisector, and \(u\circ J=u\). Since \(\sigma(y)+h=J(y+h)\), \(\sigma\) is an involution of \(D\) with \(\sigma x_0=x_0\), and \(M(\sigma y+h)=JM(y+h)\).
\item
  \textbf{Comparison function.} \(e_0:=M(1,1)/|M(1,1)|\) is the unit vector on the bisector. With \(R_S\) fixed in (S) below, \(U(y):=u(M(y+h)+R_Se_0)\) for \(y\in D\), and \(U\circ\sigma=U\).
\end{itemize}

\textbf{Lemma W (wedge constants) {[}P; K \S{}1.2{]}.} For \(x\in K\), with \(d(x):=\mathrm{dist}(x,\partial K)\),
\[\frac{2p}\pi|x|^{p-1}d(x)\le u(x)\le\frac{p\pi}2|x|^{p-1}d(x).\]
\emph{Proof.} Let \(\psi_0:=\min(\varphi,\theta-\varphi)\in(0,\theta/2]\). Since \(\theta<\pi/2\), \(d(x)=|x|\sin\psi_0\). Also \(\sin(p\varphi)=\sin(p\psi_0)\) with \(p\psi_0\in(0,\pi/2]\). Then \(\sin(p\psi_0)\ge(2/\pi)p\psi_0\ge(2p/\pi)\sin\psi_0\), and \(\sin(p\psi_0)\le p\psi_0\le p(\pi/2)\sin\psi_0\). \ensuremath{\blacksquare}

\textbf{Lemma U (comparison) {[}P; K \S{}1.2{]}.} Let \(R_S>0\). For all \(y\in D\):

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \tightlist
  \item
    \(U(y)\le C_U(1+|y-x_0|)^p\), with \(C_U:=(\|M\|+R_S)^p\);
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    \(U(y)\ge U_{\min}:=(2p/\pi)(R_S\sin(\theta/2))^p>0\);
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    for unit vectors \(w,w'\in K\) and \(z\in\bar K\), \(u(z+R_Sw')\le C(w,w')\,u(z+R_Sw)\), with \(C(w,w')\) depending only on \(p\), \(\theta\), \(d(w)\) and \(d(w')\).
  \end{enumerate}
\end{itemize}

\emph{Proof outline} (K \S{}1.2). (i) \(u(z)\le|z|^p\) and \(|x_0+h|=2^{-1/2}\). (ii) \(B(R_Se_0,R_Sd(e_0))\subset K\), so \(d(x)\ge R_S\sin(\theta/2)\); then Lemma W. (iii) Lemma W in both directions, with \(z\cdot w\ge0\). \ensuremath{\blacksquare} Item (iii) makes the choice of the star-like point in DW-rev immaterial.

\hypertarget{ln-f3_lcdt-reversal-p-k-2.1-ref.-v24}{%
\subsubsection{4.2 (F3)\_LCDT: reversal {[}P; K \S{}2.1; ref. V24{]}}\label{ln-f3_lcdt-reversal-p-k-2.1-ref.-v24}}

\textbf{Lemma R.} For \(n\ge0\) the map \(\mathcal R_n:(z_0,\dots,z_n)\mapsto(\sigma z_n,\dots,\sigma z_0)\) is a bijection from the \(D\)-valued paths \(z_0=x\to z_n=y\) onto the \(D\)-valued paths \(\sigma y\to\sigma x\). It preserves the weight \(\prod_{l=1}^n\nu_{\rm ep}(z_l-z_{l-1})\). Hence \(q_n(x,y)=q_n(\sigma y,\sigma x)\) for all \(x,y\in D\).

\emph{Proof.} \(\sigma\) is an involution of \(D\). The \(l\)-th increment of the image path is \(\sigma z_{n-l}-\sigma z_{n-l+1}=-J\xi_{n-l+1}\), and \(\nu_{\rm ep}(-J\xi)=\nu_{\rm ep}(\xi)\) by (E3). \ensuremath{\blacksquare}

\textbf{Consequences.} For \(x\in D\), \(r\ge0\) and \(L'\ge1\):

\begin{itemize}
\tightlist
\item
  (R1) \(\sum_{w\in D}q_n(w,x)=P_{\sigma x}(\tau>n)\).
\item
  (R2) \(q_n(y,x_0)=q_n(x_0,\sigma y)\), and \(\sum_{w\in D:|w-x_0|\ge r}q_n(w,x_0)=P_{x_0}(\tau>n,|S_n-x_0|\ge r)\), because \(\sigma x_0=x_0\) and \(|\sigma w-x_0|=|w-x_0|\).
\item
  (R3) \(\mathcal R_{L'}\) preserves the excursion law \(P^{\rm exc}_{L'}:=P_{x_0}(\cdot\mid\tau>L',S_{L'}=x_0)\), and maps the epoch block \([L'-2l,L'-l]\) to \([l,2l]\). The induced block map \(\omega\mapsto\omega^*\), \(\omega^*_j:=J(\omega_{l-j}-\omega_l)\), preserves the law of \(l\) free epochs, and \(|\omega^*_l|=|\omega_l|\).
\end{itemize}

BP-L \S{}3.1 proves the same identity at the step level, by reversing the step sequence and regrouping. Both proofs are correct, and the epoch-level one is used (conflict 13, \S{}0.5). {[}N: \texttt{lc\_\allowbreak{}K\_\allowbreak{}dp.\allowbreak{}log} (5), relative error \(5\cdot10^{-16}\); \texttt{lc\_\allowbreak{}kernel.\allowbreak{}log} (B).{]}

\hypertarget{ln-l-the-free-walk-p-k-2.2-ref.-v24}{%
\subsubsection{4.3 (L): the free walk {[}P; K \S{}2.2; ref. V24{]}}\label{ln-l-the-free-walk-p-k-2.2-ref.-v24}}

\textbf{Lemma L.} For all \(n\ge1\), \(v\in\mathbb Z^2\) and \(r\ge0\):

\begin{itemize}
\tightlist
\item
  \textbf{(L1)} \(P_0(S_n=v)\le C_1/n\), with \(C_1:=\pi/(8m_\nu)\) and \(m_\nu:=\nu_{\rm ep}(0,0)\min(\nu_{\rm ep}(0,1),\nu_{\rm ep}(-1,0))=u^2\mu^2s^5\).
\item
  \textbf{(L2)} For \(i=1,2\) and \(|\lambda|\le\theta_0/2\), \(Ee^{\lambda\xi^i}\le e^{\kappa_L\lambda^2}\), with \(\kappa_L:=8K_0/(e^2\theta_0^2)\). Consequently
  \[P_0(|S_n|\ge r)\le4\exp(-c_3\psi(r,n)),\qquad c_3:=\min\big(1/(8\kappa_L),\theta_0/(4\sqrt2)\big).\]
  (K writes \(\kappa\) for \(\kappa_L\); renamed here to avoid the clash with the SLE parameter.)
\end{itemize}

\emph{Proof.} (L1) \(1-|\varphi(t)|^2\ge2\nu_{\rm ep}(0)\nu_{\rm ep}(e_2)(1-\cos t_2)+2\nu_{\rm ep}(0)\nu_{\rm ep}(-e_1)(1-\cos t_1)\ge(4m_\nu/\pi^2)|t|^2\) on \([-\pi,\pi]^2\), so \(|\varphi(t)|^n\le\exp(-(2m_\nu/\pi^2)n|t|^2)\), and Fourier inversion gives \(\pi/(8m_\nu n)\). (L2) \(e^a\le1+a+(a^2/2)e^{|a|}\) and \(a^2e^{-\theta_0|a|/2}\le(4/(e\theta_0))^2\) give the sub-Gaussian bound. Chernoff with \(\lambda=\min(a/(2\kappa_Ln),\theta_0/2)\) and \(a=r/\sqrt2\) per coordinate. \ensuremath{\blacksquare} {[}K \S{}2.2, every line.{]}

\emph{Values.} At \(\mu=1\): \(m_\nu=4/2187\), \(C_1=2187\pi/32=214.7\), \(\kappa_L=164.4\), \(c_3=7.60\cdot10^{-4}\). Every constant of Lemma L is an explicit continuous function of \(\mu\in(0,\infty)\).

\hypertarget{ln-s-uniform-survival-c-dw-rev-v1-thm-3a-checked-against-the-text-by-k-and-v24}{%
\subsubsection{4.4 (S): uniform survival {[}C: DW-rev v1 Thm 3(a), checked against the text by K and V24{]}}\label{ln-s-uniform-survival-c-dw-rev-v1-thm-3a-checked-against-the-text-by-k-and-v24}}

\textbf{The cited statement} (DW-rev v1, p. 4, Theorem 3, display (7)): "Let the assumptions (G) and (M) hold. Assume also that \(p\ge1\). Then one has: (a) there exist positive constants \(C\) and \(R\) such that \(P(\tau_x>n)\le Cu(x+Rx_0)/n^{p/2}\) for all \(x\in K\)". Its proof is Lemma 23 (p. 21), from Lemma 20 (p. 17) and Lemma 22 (p. 20). Lemma 23 is stated for all \(n\).

\textbf{Hypotheses, checked for \(Z=M(S+h)\)} {[}P; K \S{}2.3{]}:

\begin{itemize}
\item
  the cross-section is an open arc of length \(\theta\);
\item
  (G): \(K\) is a planar convex wedge, hence Lipschitz and star-like, with star-like point \(e_0\) and \(\mathrm{dist}(e_0+K,\partial K)=\sin(\theta/2)\);
\item
  \begin{enumerate}
  \def\labelenumi{(\Alph{enumi})}
  \setcounter{enumi}{6}
  \tightlist
  \item
    (4)--(5): this is Lemma W;
  \end{enumerate}
\item
  (M1)--(M2): \(E[M\xi]=0\) and \(\mathrm{Cov}(M\xi)=I\) by (E1);
\item
  (M3): exponential moments (E2);
\item
  \(p\ge1\): indeed \(p\ge6.2165\);
\item
  DW-rev needs no lattice assumption.
\end{itemize}

The constants \(C\) and \(R\) depend on the cone and on the law of \(M\xi\), hence on \(\mu\). DW-rev gives no values.

\textbf{(S) for the epoch walk.} With \(R_S\) the constant of DW-rev Thm 3(a) (for the law of \(M\xi\) and the point \(e_0\)), \(U\) as in \S{}4.1, and \(C_S:=C\):
\[P_y(\tau>n)\le C_SU(y)n^{-p/2}\qquad\text{for all }y\in D,\ n\ge1.\tag{S}\]
With Lemma U(i):
\[P_y(\tau>n)\le C_SC_U(1+|y-x_0|)^pn^{-p/2};\qquad P_{x_0}(\tau>n)\le C_0n^{-p/2},\quad C_0:=C_SU(x_0).\tag{S$'$}\]
{[}N: \(n^{p/2}P_{x_0}(\tau>n)=1.4656\) at \(n=2048\) and \(1.4691\) at \(n=8192\) (\(\mu=1\)). V24 \S{}5 item 4: the supremum over \(|y-x_0|\le140\) of \(n^{p/2}P_y(\tau>n)/U_1(y)\) is attained at \(y=x_0\) for every \(n\le512\).{]}

\textbf{Trust.} (S) is the one external input on which Lemmas G-a and G-b rest. DW-rev is an arXiv preprint, version 1 only (\S{}9.4).

\hypertarget{ln-llt-local-limit-theorems-c-dw-v3-thms-1-5-6-duw-v3-p.-4-and-remark-5-standard-lattice-llt-k-2.4-ref.-v24-f4-applied}{%
\subsubsection{4.5 (LLT): local limit theorems {[}C: DW v3 Thms 1, 5, 6; DuW v3 p. 4 and Remark 5; standard lattice LLT; K \S{}2.4; ref. V24 (F4 applied){]}}\label{ln-llt-local-limit-theorems-c-dw-v3-thms-1-5-6-duw-v3-p.-4-and-remark-5-standard-lattice-llt-k-2.4-ref.-v24-f4-applied}}

\textbf{The cited statements.}

\begin{itemize}
\tightlist
\item
  \textbf{DW v3, Theorem 1} (p. 5). Under the cone, normalisation and moment assumptions, \(V\) is finite and harmonic for the killed walk, strictly positive on \(K_+\), and \(P(\tau_x>n)\sim\kappa V(x)n^{-p/2}\). Here \(\kappa\) is DW\textquotesingle s constant, and \(K_+\) is the set of \(x\in K\) for which some \(\gamma'>0\) has the following property: for every \(R>0\) there is \(n\) with \(P(x+S(n)\in D_{R,\gamma'},\tau_x>n)>0\), where \(D_{R,\gamma'}:=\{x\in K:|x|\ge R,\ \mathrm{dist}(x,\partial K)\ge\gamma'|x|\}\).
\item
  \textbf{DW v3, Theorem 5} (p. 8), under the lattice assumption (strongly aperiodic, on a non-degenerate linear image of \(\mathbb Z^d\)):
  \[\sup_{y\in K}\big|n^{p/2+d/2}P(x+S(n)=y,\tau_x>n)-\kappa V(x)H_0u(y/\sqrt n)e^{-|y|^2/2n}\big|\to0.\]
\item
  \textbf{DW v3, Theorem 6} (p. 9). For every fixed \(y\in K\), \(P(x+S(n)=y,\tau_x>n)\sim\varrho H_0^2V(x)V'(y)/n^{p+d/2}\), where \(V'\) is the harmonic function for \(-S\) and \(\varrho=\kappa^2\int_Ku^2(w)e^{-|w|^2/2}dw\).
\item
  \textbf{DuW v3} (p. 4). In DW Theorem 5 the supremum is over \(D_n(x):=\{y:P(x+S(n)=y)>0\}\), and Theorem 6 needs \(y\in D_n(x)\). \textbf{Remark 5:} "The assumption \(x\in K_+\) and \(y\in\tilde K_+\) should be added to the statement of Theorem 6 in {[}DW{]}, because it is necessary for its proof."
\end{itemize}

\textbf{Hypotheses for \(Z\) at \(x=y=z_0:=M(x_0+h)\) {[}P; K \S{}2.4{]}.}

\begin{itemize}
\tightlist
\item
  The cone: \(K\) is convex; DW Example 2 is exactly the correlated quadrant.
\item
  Normalisation and moments: as in \S{}4.4.
\item
  The lattice: \(M\mathbb Z^2\), and \(\nu_{\rm ep}\) is strongly aperiodic (E4).
\item
  \(z_0\in K_+\cap\tilde K_+\). Forward, \(k\) epochs \((0,1)\) followed by \(\lfloor k/2\rfloor\) epochs \((1,-1)\) reach \(D_{R,\gamma'}\). Backward, the mirror path works.
\item
  \(y\in D_n(x)\), since \((0,0)\) is an atom.
\item
  \(V'=V\circ J\) by (E3), and \(V'(z_0)=V(z_0)>0\).
\end{itemize}

\textbf{Lattice constant} {[}\textbf{new} wording: V24 F4{]}. DW state Theorem 5 under their lattice assumption (a non-degenerate linear image of \(\mathbb Z^d\)), but its display (9) has no covolume factor, and the proof is written for \(\mathbb Z^d\) ("for simplicity", DW v3 p. 45, \S{}6.2; K wrote p. 44; v2.3, O-86). For the lattice \(M\mathbb Z^2\) the Gaussian term is multiplied by the covolume \(|\det M|\). This is the standard lattice local limit normalisation for a strongly aperiodic walk (e.g. Spitzer; Stone, as DuW cite). DuW\textquotesingle s p. 4 remark on a lattice-dependent constant concerns walks that are not strongly aperiodic, and is not the reference for this factor. Only \(0<c_K<\infty\) is used, for \(c_K:=\kappa V(z_0)H_0|\det M|\). {[}N, V24 \S{}5 item 2: with the covolume, the ratio of \(n^{p+1}q_n\) to its predicted value is 0.99874 at \(n=16384\) (\(\mu=1\)); without it, the limit would be \(1/|\det M|=1.94\).{]} (Conflict 10, \S{}0.5.)

\textbf{Literature for comparison, not used in proofs {[}C; K \S{}2.5{]}.}

\begin{itemize}
\tightlist
\item
  DW v3 Lemmas 27--29: bounds with constants \(C(x)\) or \(C(x,y)\). Lemma G-a is Lemma 28\textquotesingle s argument with three pieces, and with DW-rev Thm 3(a) in place of \(C(x)\) and \(C(y)\).
\item
  Var03 \S{}0.4 and (3.23) need finite span and ellipticity. Both fail here: \(\nu_{\rm ep}\) has unbounded support, and \((1,0)\), \((0,-1)\) are not atoms.
\item
  DuW v3 Thm 1 (meander limit) was cited in K\textquotesingle s Remark M2. V24 F8 shows it is not needed (\S{}4.7).
\end{itemize}

\hypertarget{ln-lemma-g-a-polynomial-kernel-bounds-p-given-c-dw-rev-thm-3a-through-s-k-3-ref.-v24}{%
\subsubsection{4.6 Lemma G-a: polynomial kernel bounds {[}P given C: DW-rev Thm 3(a) through (S); K \S{}3; ref. V24{]}}\label{ln-lemma-g-a-polynomial-kernel-bounds-p-given-c-dw-rev-thm-3a-through-s-k-3-ref.-v24}}

\textbf{Lemma G-a.} For all \(n\ge1\) and \(x,y\in D\):

\begin{itemize}
\tightlist
\item
  \textbf{(a)} \(q_n(y,x)\le C_aU(y)U(x)n^{-p-1}\), with \(C_a:=\max(3\cdot5^pC_1C_S^2,\ 2^{p+1}/U_{\min}^2)\);
\item
  \textbf{(b)} in particular \(q_n(x_0,x)\) and \(q_n(x,x_0)\) are both \(\le C_aU(x_0)U(x)n^{-p-1}\le C_aU(x_0)C_U(1+|x-x_0|)^pn^{-p-1}\);
\item
  \textbf{(c)} \(\sup_xq_n(x_0,x)=\sup_xq_n(x,x_0)\le C'_an^{-1-p/2}\), with \(C'_a:=\max(1,2\cdot3^{p/2}C_1C_0)\).
\end{itemize}

\emph{Proof.} (a) For \(n\in\{1,2\}\), \(q_n\le1\le2^{p+1}n^{-p-1}U(y)U(x)/U_{\min}^2\). For \(n\ge3\) let \(n_1=n_3=\lfloor n/3\rfloor\ge n/5\) and \(n_2=n-2n_1\ge n/3\). By Chapman--Kolmogorov, dropping the survival constraint in the middle piece, (L1), (R1), (S) twice and \(U\circ\sigma=U\):
\[q_n(y,x)\le\frac{C_1}{n_2}P_y(\tau>n_1)P_{\sigma x}(\tau>n_3)\le\frac{3C_1}n\,C_SU(y)(n/5)^{-p/2}\,C_SU(x)(n/5)^{-p/2}.\]

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\setcounter{enumi}{1}
\tightlist
\item
  is (a) with \(y=x_0\) or \(x=x_0\). (c) Split at \(n_1=\lfloor n/2\rfloor\) and use (L1), (S\ensuremath{{}^{\prime}}); the exit form follows by (R2). \ensuremath{\blacksquare}
\end{enumerate}

A Gaussian factor in (a) at a general start would need Lemma G-b at general starts, i.e. BN Lemma F. That is open {[}X{]} and not needed (\S{}4.9). {[}N: \(\sup_xn^{p+1}q_n(x_0,x)/U_1(x)=0.8345\) at \(n=8192\), \(\mu=1\).{]}

\hypertarget{ln-lemma-g-b-gaussian-survival-at-the-fixed-start-p-given-c-dw-rev-thm-3a-through-s-k-4-ref.-v24-conflict-12}{%
\subsubsection{4.7 Lemma G-b: Gaussian survival at the fixed start {[}P given C: DW-rev Thm 3(a) through (S); K \S{}4; ref. V24; conflict 12{]}}\label{ln-lemma-g-b-gaussian-survival-at-the-fixed-start-p-given-c-dw-rev-thm-3a-through-s-k-4-ref.-v24-conflict-12}}

For \(n\ge1\) and \(r\ge0\) put \(a_n(r):=n^{p/2}P_{x_0}(\tau>n,|S_n-x_0|\ge r)\).

\textbf{Lemma G-b.} Let \(c:=c_3/100\). For all \(n\ge1\) and \(r\ge0\),
\[P_{x_0}(\tau>n,\ |S_n-x_0|\ge r)\le C_*\,n^{-p/2}\exp(-c\,\psi(r,n)),\]
equivalently \(a_n(r)\le C_*e^{-c\psi(r,n)}\), with \(C_*\) as below.

\textbf{Constants, in the order in which they are chosen.} All are explicit in \(p\), \(c_3\), \(C_S\) and \(R_S\) (through \(C_U\) and \(C_0\)). None depends on \(C_*\).

\begin{itemize}
\tightlist
\item
  \(\eta:=1/10\), so \(c=c_3\eta^2\le c_3/2\); and \(K_*:=p/c_3\).
\item
  \(C_0:=C_SU(x_0)\); \(C'_1:=4\cdot3^{p/2}C_0\); \(C_2:=2^{p/2}4^pC_SC_U\).
\item
  \(B_G:=(0.9\sqrt3)^p\cdot2(p/(0.62e))^{p/2}\) and \(B_L:=2(2p/(ce))^p\).
\item
  \(R_0\) is the least \(R\ge2\) with \(cR^2\ge2.24\) and \(C_2B_Gc^{-p/2}e^{-0.31cR^2}\le1/2\).
\item
  \(N_0\) is the least integer \(N\ge2\) such that every \(n\ge N\) satisfies (i) \(n>K_*\log n\), (ii) \(cn/6\ge\log2\), and (iii) \(C_2B_Le^{-cn/6}\le n^{-p/2}/4\).
\item
  \(C_*:=\max(4,\ 4C'_1,\ C_0e^{cR_0^2},\ 4N_0^{p/2})\).
\end{itemize}

\emph{Proof outline} (strong induction on \(n\); K \S{}4.2 has every line).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Base, \(n<N_0\).} By (L2), \(a_n(r)\le4N_0^{p/2}e^{-c_3\psi}\le C_*e^{-c\psi}\).
\item
  \textbf{Induction step.} Let \(n\ge N_0\), and assume the bound for all \(m<n\).
\item
  \textbf{Case 1, \(\psi(r,n)\ge K_*\log n\).} Then \(n^{p/2}\le e^{(c_3/2)\psi}\), and (L2) gives the bound.
\item
  \textbf{Otherwise.} Then \(r\le n\) by (i), so \(\psi=R^2\) with \(R:=r/\sqrt n\), and \(R^2<K_*\log n\).
\item
  \textbf{Case 2, \(R<R_0\).} \(a_n(r)\le a_n(0)\le C_0\le C_*e^{-cR_0^2}\).
\item
  \textbf{Case 3, \(R\ge R_0\).} Let \(m:=\lfloor n/2\rfloor\) and \(r':=(1-\eta)r=0.9R\sqrt n\ge1\). If \(|S_n-x_0|\ge r\), then \(|S_m-x_0|\ge r'\) or \(|S_n-S_m|\ge\eta r\). This gives the split \(\mathrm I+\mathrm{II}\).

  \begin{itemize}
  \tightlist
  \item
    \textbf{I.} By (S\ensuremath{{}^{\prime}}) and (L2), \(n^{p/2}\mathrm I\le C'_1e^{-cR^2}\le(C_*/4)e^{-cR^2}\).
  \item
    \textbf{II.} By the Markov property at \(m\), (S), and shells \(A_j:=\{2^jr'\le|S_m-x_0|<2^{j+1}r'\}\):
    \[n^{p/2}\mathrm{II}\le C_2\sum_{j\ge0}(2^jr'/\sqrt m)^p\,a_m(2^jr').\tag{4.1}\]
  \item
    \textbf{Gaussian shells} (\(2^jr'\le m\)). \(\psi(2^jr',m)\ge1.62\cdot4^jR^2\), since \(m\le n/2\). Their contribution is \(\le(C_*/2)e^{-cR^2}\), by the choice of \(R_0\).
  \item
    \textbf{Linear shells} (\(2^jr'>m\)). The contribution is \(\le C_2C_*B_Le^{-cn/6}\le(C_*/4)n^{-p/2}\le(C_*/4)e^{-cR^2}\), since \(cR^2<(p/100)\log n\).
  \item
    Hence \(a_n(r)\le(1/4+1/2+1/4)C_*e^{-cR^2}\). \ensuremath{\blacksquare}
  \end{itemize}
\end{enumerate}

\emph{Remarks.}

\begin{itemize}
\tightlist
\item
  \textbf{What is used.} (S) at the fixed start (Case 2 and I) and in the \(U\)-weighted form at the random point \(S_m\) (II); Lemma U(i); (L2). Not (L1), and not G-a.
\item
  \textbf{The constants are poor but harmless.} At \(\mu=1\), \(c=7.6\cdot10^{-6}\), while the true Gaussian exponent at \(R=6\) is about 0.46 (V24 \S{}5 item 5: 0.458). Only the existence of some \(c>0\) is used.
\item
  \textbf{Where the fixed start matters.} In II the weight \(U(S_m)\) is a polynomial in \(|S_m-x_0|\), centred at the same point \(x_0\) as the event of the hypothesis. At a general start the cross term \(|z||y|^{p-1}\) does not close the induction (K \S{}4.2 Remark 3, \S{}5).
\end{itemize}

\textbf{Why there is no logarithmic loss {[}P; K \S{}5{]}.} The bipolar plan observed that general-purpose routes to the meander moments lose a factor \(l^\varepsilon\) or \((\log l)^c\), which is fatal in (19.15). The induction above does not lose, for five reasons:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The hypothesis is used at time \(m\approx n/2\) and distance \(\ge0.9r\), where its Gaussian exponent is \(1.62\cdot4^jR^2\), against \(R^2\) in the conclusion.
\item
  The gain beats the polynomial weight once \(R\ge R_0\), so the recursion is contractive, and the same \(C_*\) reproduces itself at every level.
\item
  Below \(R_0\) no recursion is used.
\item
  \(R_0\) and \(N_0\) do not depend on \(C_*\).
\item
  The moments are obtained by one integration (Corollary M), not by recursion.
\end{enumerate}

{[}N: the dyadic increments of \(E_{x_0}[|S_n-x_0|^p;\tau>n]\) decrease geometrically (\texttt{lc\_\allowbreak{}K\_\allowbreak{}dp.\allowbreak{}log} (3); V24 \S{}5 item 6). Corollary M excludes a log term by proof.{]}

\textbf{Corollary M (meander moments) {[}P given G-b; K \S{}4.3{]}.} For every \(q>0\) and \(n\ge1\),
\[E_{x_0}[|S_n-x_0|^q;\tau>n]\le C_qn^{(q-p)/2},\qquad C_q:=C_*\big(\Gamma(q/2+1)c^{-q/2}+\Gamma(q+1)c^{-q}\big).\]
For \(q=0\) this is (S\ensuremath{{}^{\prime}}). \emph{Proof.} Integrate the tail of G-b, using \(e^{-c\min(a,b)}\le e^{-ca}+e^{-cb}\). \ensuremath{\blacksquare}

\textbf{Remark M2 (conditional moments converge) {[}P given C: DW Thm 1, DW Thm 3; K \S{}4.3 with V24 F8{]}.} By DW Thm 1 and \(V(z_0)>0\), \(\inf_nn^{p/2}P_{x_0}(\tau>n)>0\). Corollary M then gives \(\sup_nE_{x_0}[(|S_n-x_0|/\sqrt n)^q\mid\tau>n]<\infty\) for every \(q\), so the family is uniformly integrable. By \textbf{DW Thm 3} (convergence of the time-\(n\) marginal under \(P(\cdot\mid\tau_x>n)\), every \(x\in K\)), every conditional moment converges to the corresponding moment of \(M^{-1}M_K(1)\), where \(M_K\) is the Brownian meander in \(K\). {[}\textbf{new} wording: V24 F8. K cited DuW Thm 1, which is not needed here.{]}

\textbf{Lemma T (tail functional) {[}P given G-b; K \S{}4.3{]}.} For \(n\ge1\), \(r\ge0\), \(A\ge0\) and \(t:=r/\sqrt n\),
\[E_{x_0}\big[(1+A+|S_n-x_0|)^p;\ \tau>n,\ |S_n-x_0|\ge r\big]\le2^{p-1}C_*\Big(1+\frac{1+A}{\sqrt n}\Big)^p\varepsilon(t),\]
where \(\varepsilon(t):=(1+t^p)e^{-c\min(t^2,t)}+\int_t^\infty pv^{p-1}e^{-c\min(v^2,v)}dv\). \(\varepsilon\) is bounded and nonincreasing, and \(\varepsilon(t)\to0\) as \(t\to\infty\). (Monotonicity: with \(g(v):=e^{-c\min(v^2,v)}\), \(\varepsilon(t)=g(t)+\int_0^\infty pv^{p-1}g(\max(v,t))dv\); K \S{}7.)

\emph{Proof.} \((1+A+X)^p\le2^{p-1}((1+A)^p+X^p)\). Bound the first term by G-b, and the second by the layer-cake formula and G-b, after the substitution \(r=v\sqrt n\). \ensuremath{\blacksquare}

\textbf{The sum form used in S19} {[}\textbf{new} wording: V24 F6{]}. S19 uses a bound of the form \((R^p+(1+|\Delta|/\sqrt n)^p)e^{-c\min(R^2/a,R)}\). This form is given by the \textbf{proof} of Lemma T, whose two terms are bounded separately, with the same \(c\). The reason is that \(\int_t^\infty pv^{p-1}e^{-cv}dv\le C_{p,c}(1+t)^{p-1}e^{-ct}\). Either form suffices, since both tend to 0 as \(R\to\infty\) for bounded \(|\Delta|/\sqrt n\).

\hypertarget{ln-lemma-g-c-the-local-value-at-x_0-p-given-c-dw-v3-thms-1-and-6-duw-v3-remark-5-k-6-ref.-v24-f5-applied}{%
\subsubsection{\texorpdfstring{4.8 Lemma G-c: the local value at \(x_0\) {[}P given C: DW v3 Thms 1 and 6, DuW v3 Remark 5; K \S{}6; ref. V24 (F5 applied){]}}{4.8 Lemma G-c: the local value at x\_0 {[}P given C: DW v3 Thms 1 and 6, DuW v3 Remark 5; K \S{}6; ref. V24 (F5 applied){]}}}\label{ln-lemma-g-c-the-local-value-at-x_0-p-given-c-dw-v3-thms-1-and-6-duw-v3-remark-5-k-6-ref.-v24-f5-applied}}

\textbf{Lemma G-c.}

\begin{itemize}
\tightlist
\item
  \textbf{(a)} \(c_0:=\lim_{n\to\infty}n^{p+1}q_n(x_0,x_0)\) exists, and \(0<c_0<\infty\). In DW\textquotesingle s notation, \(c_0=\varrho H_0^2V(z_0)^2|\det M|\).
\item
  \textbf{(b)} \(q_n(x_0,x_0)\ge\nu_{\rm ep}(0,0)^n>0\) for every \(n\ge1\).
\item
  \textbf{(c)} For all \(n\ge1\), \(c_-n^{-p-1}\le q_n(x_0,x_0)\le c_+n^{-p-1}\), where \(c_+:=C_aU(x_0)^2\) and \(c_-:=\inf_{n\ge1}n^{p+1}q_n(x_0,x_0)>0\).
\item
  \textbf{(d) Exact form.} \(q_n(x_0,x_0)=(us^2)^nP_{n-1}(\mu)\), where \(P_{n-1}(\mu)\) is the face polynomial of \S{}2.1(b) with \(k=n-1\). \(P_0(\mu)=\mu\), and \(P_{n-1}(1)=1,1,2,6,24,116,642,3938,26194\) for \(n=1,\dots,9\); these are the LCDT counts \(t_{n-1}\) of LN.
\end{itemize}

\emph{Proof.} (a) DW Thm 6 at \(x=y=z_0\), with the hypotheses of \S{}4.5 (including DuW Remark 5) and the covolume \(|\det M|\); \(V'(z_0)=V(z_0)>0\), and \(\varrho\) and \(H_0\) are positive and finite. (b) The path that stays at \(x_0\). (c) The upper bound is G-a(a); the lower bound follows from (a) and (b). (d) On a path from \(x_0\) to \(x_0\), \(\sum i=\sum j=n\), so the weight is \(u^ns^{2n}\prod\mu\binom{i+j-2}{i-1}\). \ensuremath{\blacksquare}

\emph{Remarks.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{\(c_-\) is not explicit} {[}\textbf{new} wording: V24 F5{]}. Only \(c_->0\) is used. \textbf{Numerically}, \(n^{p+1}q_n(x_0,x_0)\) is nondecreasing over the computed range: \(n\le16384\) at \(\mu=1\) and \(n\le8192\) at \(\mu=5\) (V24 \S{}5 item 1). So numerically \(c_-=\nu_{\rm ep}(0,0)=u\mu s^2\) (\(2/27\) at \(\mu=1\)). K wrote "so \(c_-=\nu(0,0)\)", which rests on monotonicity checked for finitely many \(n\).
\item
  \textbf{Consistency with DW Thm 5} {[}P{]}. \(\int_{\bar Q}K_{1/2}(v)^2dv=\varrho H_0^2V(z_0)^2|\det M|\), which agrees with (a) (\S{}7.3). V24 found the equivalent closed form \(c_0=A^2|\det M|\theta p^2\Gamma(p+1)/(8\Gamma(p/2+1)^2)\), with \(A=\lim n^{p/2}P_{x_0}(\tau>n)\). It confirmed this to a ratio of 0.99874 at \(n=16384\) (V24 \S{}5 item 2) {[}N{]}.
\item
  \textbf{Duality \(\mu\leftrightarrow1/\mu\) (not used).}

  \begin{itemize}
  \tightlist
  \item
    {[}P{]} Put \(r_0:=(1-2s)/s\). The map \(r_0\mapsto1/r_0\) sends \(\mu\) to \(1/\mu\) and \(us^2\) to \(\mu\cdot us^2\), so \(p(1/\mu)=p(\mu)\).
  \item
    {[}C: LN Prop. 4.1{]} \textbf{Palindromy} \(P_k(\mu)=\mu^{k+3}P_k(1/\mu)\) holds for every \(k\ge1\) (quarter-turn duality); it fails for \(k=0\). K checked it numerically for \(1\le k\le8\) at \(\mu=16/5\) and tagged "palindromy for all \(k\)" as {[}X{]}. LN Prop. 4.1 proves it, so the tag here is {[}C: LN Prop. 4.1{]} (conflict 16, \S{}0.5; found in assembly; V24 did not flag it). The two statements together give the following {[}P given C: LN Prop. 4.1{]}: \(q_n(x_0,x_0)|_{1/\mu}=\mu^{-2}q_n(x_0,x_0)|_\mu\) for every \(n\ge2\), and \(c_0(1/\mu)=\mu^{-2}c_0(\mu)\). Nothing downstream uses this. {[}N: the ratio \(4.00000\) of \(n^{p+1}q_n\) at \(\mu=2\) and \(\mu=1/2\), \(n=4096\).{]}
  \end{itemize}
\end{enumerate}

\hypertarget{ln-the-kernel-bounds-used-by-section-19-k1k4-p-given-c-dw-rev-thm-3a-k-7.1-ref.-v24}{%
\subsubsection{4.9 The kernel bounds used by Section 19: (K1)--(K4) {[}P given C: DW-rev Thm 3(a); K \S{}7.1; ref. V24{]}}\label{ln-the-kernel-bounds-used-by-section-19-k1k4-p-given-c-dw-rev-thm-3a-k-7.1-ref.-v24}}

For \(m\ge1\), \(x\in D\), \(r\ge0\) and \(A\ge0\), with \(C_K:=C_aU(x_0)C_U\):

\begin{itemize}
\tightlist
\item
  \textbf{(K1)} \(\max(q_m(x_0,x),q_m(x,x_0))\le C_aU(x_0)U(x)m^{-p-1}\le C_K(1+|x-x_0|)^pm^{-p-1}\). {[}G-a(b){]}
\item
  \textbf{(K2)} \(\sup_xq_m(x_0,x)=\sup_xq_m(x,x_0)\le C'_am^{-1-p/2}\). {[}G-a(c){]}
\item
  \textbf{(K3)} \(\sum_{x:|x-x_0|\ge r}q_m(x_0,x)=\sum_{x:|x-x_0|\ge r}q_m(x,x_0)=P_{x_0}(\tau>m,|S_m-x_0|\ge r)\le C_*m^{-p/2}e^{-c\psi(r,m)}\). {[}G-b and (R2){]}
\item
  \textbf{(K4)} \(\sum_{x:|x-x_0|\ge r}q_m(x_0,x)(1+A+|x-x_0|)^p\), and the same sum with \(q_m(x,x_0)\), are \(\le2^{p-1}C_*(1+(1+A)/\sqrt m)^p\varepsilon(r/\sqrt m)\). {[}Lemma T and (R2){]}
\end{itemize}

\textbf{What changed from (19.3)\_bp.} BN has the Gaussian factor pointwise in \(x\), in both kernels. Here the pointwise bounds (K1)--(K2) are polynomial. The Gaussian factor is carried by the integrated tails (K3)--(K4) of the entrance kernel at \(x_0\), and it passes to the exit kernel through (R2). BN \S{}7.2 uses (19.3)\_bp in four places:

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \tightlist
  \item
    far parts of Riemann sums ((19.4), (19.10)) and (ii) the block-density sum ((19.6)): there it is always multiplied by a polynomial weight and summed over \(x\), which is exactly (K1) with (K4);
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    Prop. 11.1(iii): void (\S{}7.7);
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{3}
  \tightlist
  \item
    Lemma 19.3: unused (\S{}7.4).
  \end{enumerate}
\end{itemize}

\textbf{Kernel dependence of Section 19} (S19 \S{}17.1). Section 19 uses the kernel only through entrance from \(x_0\) and exit to \(x_0\). No general-start bound is used.

\textbf{Dictionary BN \ensuremath{\to} LCDT} (K \S{}7).

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
BN (bipolar)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
LCDT
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(Q\), start and end 0 & \(D\), start and end \(x_0\) \\
\(W(x)=(x_1+1)(x_2+1)(x_1+x_2+2)\) & \(U(x)\), with \(U\le C_U(1+\lvert x-x_0\rvert)^p\) \\
\(q_L(0,0)\asymp L^{-4}\), cone exponent 3 & \(q_L(x_0,x_0)\asymp L^{-p-1}\), \(p=\pi/\arccos(-\rho)\) \\
\((1+\lvert\Delta\rvert/\sqrt l)^3\) & \((1+\lvert\Delta\rvert/\sqrt l)^p\) \\
pointwise Gaussian factor in (19.3)\_bp & integrated Gaussian tails (K3)--(K4) \\
reversal \(z\mapsto\bar z\) & \(\sigma\) on \(D\), \(J\) on increments (Lemma R) \\
\(u(w)=w_1w_2(w_1+w_2)\), \(\langle w,\Sigma^{-1}w\rangle\) & \(u(Mw)\), \(\lvert Mw\rvert^2\) \\
\(L^{5/2}\) & \(L^{p/2+1}\) \\
\((3/512)L^{-4}\) & \(c_-L^{-p-1}\) (Lemma G-c) \\
\end{longtable}

\textbf{Remark (a pointwise Gaussian bound; not used) {[}P; K \S{}7.1{]}.} There are \(C,c'>0\) such that \(q_m(x_0,x)\le Cm^{-1-p/2}e^{-c'\psi(|x-x_0|,m)}\) for all \(m\ge1\) and \(x\in D\). By (R2) the same holds for \(q_m(x,x_0)\). \emph{Proof outline.} For \(m=1\) use (E2). For \(m\ge2\) split at \(m_1=\lfloor m/2\rfloor\), according to which half moves by \(\ge r/2\), and use (K3), (K2), (L1), (L2). \ensuremath{\blacksquare} The weighted form \(CU(x)m^{-p-1}e^{-c\psi}\) near \(\partial D\) far from the apex would need BN Lemma F {[}X{]}.

\textbf{Open, not needed {[}X; K \S{}0, \S{}5{]}.} The two-sided bound with a Gaussian factor at a general start (BN Theorem 1, Lemma F).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{ln-the-coupling-and-lemma-15.4_lcdt-source-15.5-bn-5-6.10-s19-parts-iii-ref.-v25-f5-applied}{%
\subsection{5. The coupling and Lemma 15.4\_LCDT (source \S{}15.5; BN \S{}5, \S{}6.10) {[}S19 Parts I--II; ref. V25 (F5 applied){]}}\label{ln-the-coupling-and-lemma-15.4_lcdt-source-15.5-bn-5-6.10-s19-parts-iii-ref.-v25-f5-applied}}

The bilateral free object is the KMSW \textbf{step} walk of the red skeleton, as in BN. \(G_I^+\), the chart graphs and all of Sections 13--17 live in step time. The epoch walk enters only in Section 19 (\S{}7), where its coupling with a Brownian motion is a corollary (Lemma 2.2\_LCDT(d)).

\hypertarget{ln-definition-2.1_lcdt-microscopic-randomness-and-data-space-definition-measurability-p-s19-2-bn-5.1-reused-verbatim-up-to-the-items-below}{%
\subsubsection{5.1 Definition 2.1\_LCDT (microscopic randomness and data space) {[}definition; measurability P; S19 \S{}2; BN \S{}5.1 reused verbatim up to the items below{]}}\label{ln-definition-2.1_lcdt-microscopic-randomness-and-data-space-definition-measurability-p-s19-2-bn-5.1-reused-verbatim-up-to-the-items-below}}

\(\omega=(B,U',\Theta,\mathcal P,U)\) has independent components.

\begin{itemize}
\tightlist
\item
  \(B\) is a two-sided Brownian motion in \(\mathbb R^2\) with \(B(0)=0\) and \(\mathrm{Cov}\,B(t)=|t|\Sigma\), where \(\Sigma\) is the step covariance. Its correlation is \(\rho=-\cos(4\pi/\kappa')\).
\item
  \(U'\) is uniform on \([0,1]\). The bilateral \textbf{marked} walk \(Z^{\rm disc}=\Phi(B,U')\) (Lemma 2.2\_LCDT) carries the steps and, for Theorem T, the ladder word of each face step.
\item
  \(\Theta\) is a rate-one Poisson clock, \(\mathcal P\) the cuts, and \(U\) the background randomness. \(C:=G(B,U)\) with \(G(b,U)\sim Q(b,\cdot)\) {[}C: FMP 2nd ed. Lemma 3.22, as BN \S{}5.1{]}.
\end{itemize}

\emph{Background.} \(Q(b,dc)\) is the conditional law, given its contour, of the \(\gamma(\mu)\)-quantum cone decorated by an independent whole-plane space-filling SLE\(_{\kappa'}\) (\(\kappa'=16/\gamma^2\)), parametrized by quantum area, with its residual data {[}C: DMS v4 Thm 1.9, Rem. 1.10, Thm 1.11 (any \(\kappa'>4\)); GHMS v2 Thm 1.1{]}. \emph{Variance normalization} (BN \S{}5.1): \(B(t)=\kappa_1(\text{DMS contour})(\kappa_2t)\) for deterministic \(\kappa_1,\kappa_2>0\). Here \(\mathrm{Var}\,B^X_t=\sigma^2|t|\), with \(\sigma^2=8/3\) at \(\mu=1\). The deterministic metric factor is absorbed into \(\Lambda\).

\emph{Scale-\(j\) data and data space \(\mathfrak E\).} These are BN \S{}5.1 (E1)--(E8) verbatim, with two LCDT remarks.

\begin{itemize}
\tightlist
\item
  (E4) \textbf{Theorem R}: verbatim (slots, edges \(\varepsilon_t\), face links \(\psi_r\) of cost \(i_r\)). \textbf{Theorem T}: the raw arrays of the full graph with blue links (cost 1) between canonical slots, and face links of in-face cost \(\delta_r\) (Lemma BL; \S{}6T).
\item
  (E6) is verbatim.
\end{itemize}

\emph{Measurability} {[}P{]}. The marked walk is \(\Phi(B,U')\). \(G_I^+\), the chord, glue and face-link structure, the ladder marks and the chart graphs are functions of the marked step sequence and the clock.

\hypertarget{ln-lemma-2.2_lcdt-contour-coupling-replaces-15.17-p-given-c-zai98-cor.-1.4-quoted-in-s15-2.1-checked-against-the-journal-pdf-by-v16-3.1-fmp-2nd-ed.-thm-6.10-s19-3-ref.-v25}{%
\subsubsection{5.2 Lemma 2.2\_LCDT (contour coupling; replaces (15.17)) {[}P given C: Zai98 Cor. 1.4 (quoted in S15 \S{}2.1, checked against the journal PDF by V16 \S{}3.1); FMP 2nd ed. Thm 6.10; S19 \S{}3; ref. V25{]}}\label{ln-lemma-2.2_lcdt-contour-coupling-replaces-15.17-p-given-c-zai98-cor.-1.4-quoted-in-s15-2.1-checked-against-the-journal-pdf-by-v16-3.1-fmp-2nd-ed.-thm-6.10-s19-3-ref.-v25}}

\textbf{Lemma 2.2\_LCDT.}

\begin{itemize}
\tightlist
\item
  \textbf{(a) One walk.} There is a Borel map \(\Phi:C(\mathbb R,\mathbb R^2)\times[0,1]\to(\mathbb Z^2\times\mathcal W)^{\mathbb Z}\), where \(\mathcal W\) is the countable set of ladder words, with the following property. If \(U'\) is uniform and independent of \(B\), then \(Z:=\Phi(B,U')\) has \(Z_0=0\) and i.i.d. marked steps (steps of law \(\nu\), ladder words uniform given the step), and a.s.
  \[\sup_{n\in\mathbb Z}|Z_n-B(n)|/\log(|n|+2)<\infty.\tag{2.1}\]
\item
  \textbf{(b) All scales at once.} A.s., for every \(T<\infty\), as \(N\to\infty\) through the reals, \(\sup_{|t|\le T}N^{-1/2}|Z(\lfloor Nt\rfloor)-B(Nt)|=O(N^{-1/2}\log N)\to0\).
\item
  \textbf{(c) The clock.} A.s., for every \(T\), \(\sup_{|t|\le T}|N^{-1/2}Z(J(Nt))-(S_NB)(t)|\to0\) and \(N^{-1}\sum_k\delta_{\theta_k/N}\to\mathrm{Leb}\) vaguely, also in integer units.
\item
  \textbf{(d) The epoch clock (new for LCDT).} Let \(\dots<T_0\le0<T_1<T_2<\dots\) be the SE times of \(Z\), \(\tau_j:=T_{j+1}-1\) and \(E_j:=Z_{\tau_j}\) (\(j\in\mathbb Z\)), the bilateral epoch walk. Then a.s., for every \(T<\infty\),
  \[\sup_{|t|\le T}N^{-1/2}\big|E_{\lfloor Nt\rfloor}-B(Nt/u)\big|\to0,\qquad\sup_{|j|\le TN}N^{-1}|\tau_j-j/u|\to0.\]
  Here \(t\mapsto B(t/u)\) is a Brownian motion with covariance \(\Sigma_{\rm ep}=\Sigma/u\) per unit time.
\end{itemize}

\textbf{Hypothesis check {[}P; \texttt{lc\_\allowbreak{}S\_\allowbreak{}constants.\allowbreak{}py} (S2){]}.} \(Ee^{\langle h,\xi\rangle}\) is finite on the open neighbourhood \(\{s(e^{-h_1}+e^{h_2})<1\}\) of 0, and also on its reflection. \(E\xi=0\). \(\Sigma\) is positive definite, with eigenvalues \(\sigma^2(1\pm\rho)\) (\(1/3\) and \(5\) at \(\mu=1\)). Zai98 Cor. 1.4 needs nothing else. The exponential-moment threshold of \(|\xi|_1\) is \(\log(1/(2s))\) (\(\log1.5\) at \(\mu=1\); BN: \(\log2\)).

\emph{Proof outline} (S19 \S{}3).

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \tightlist
  \item
    BN \S{}5.2 verbatim. The ladder words come from the transfer theorem applied to the joint law of \(B\) and the marked walk.
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    BN \S{}5.2 verbatim with the variance changed: \(P(\mathrm{osc}_{[m,m+1]}B>x)\le4e^{-x^2/(16\sigma^2)}\), and \(x_m=6\sigma\sqrt{\log(|m|+2)}\).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    BN \S{}5.2 verbatim with \(M=\lceil N\rceil\), events \(E_1(M)\) and \(E_2(M)\). On \(E_2(M)\), increments of \(B\) over windows of length \(\le M^{2/3}\) in \([-(T+2)M,(T+2)M]\) are \(\le M^{0.45}\).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{3}
  \tightlist
  \item
    The gaps \(T_{j+1}-T_j\) (\(j\ne0\)) are i.i.d. geometric with mean \(1/u\). Bernstein gives \(P(|\tau_j-\tau_0-j/u|>|j|^{2/3})\le2\exp(-c|j|^{1/3})\), so a.s. \(|\tau_j-j/u|\le2|j|^{2/3}\) for all large \(|j|\). Then \(|E_j-B(j/u)|\le|Z_{\tau_j}-B(\tau_j)|+|B(\tau_j)-B(j/u)|=O(\log|j|)+O(|j|^{0.45})\) a.s. The first term is (2.1). The second is the event \(E_2(M)\) of (c), for windows of length \(\le M^{2/3}\) at the scale \textbf{\(M=\lceil3|j|/u\rceil\)} {[}\textbf{new}: V25 item 5{]}. \ensuremath{\blacksquare}
  \end{enumerate}
\end{itemize}

\emph{Correction to S19} (V25 F5). S19 wrote "at scale \(M\asymp|j|/u\)". The window bound needs \(M\ge2^{3/2}|j|\). Taken literally with \(M=|j|/u\), it fails whenever \(u>2^{-3/2}\approx0.354\), which is the case on the whole \(\mu\)-line (\(u\in(1/2,1)\)). With \(M=\lceil3|j|/u\rceil\) the polynomial-decay conclusion is unchanged.

\emph{Remarks} (S19 \S{}3). The rate \(O(|j|^{0.45})\) is weaker than KMT, but it is \(o(\sqrt{|j|})\), and that is all that is used. Applying Zai98 Cor. 1.4 directly to \(\nu_{\rm ep}\) would give an \(O(\log j)\) coupling of the epoch walk alone, but with a different Brownian motion. It is not needed.

\hypertarget{ln-lemma-2.3_lcdt-finite-resolution-structure-and-transport-p-given-c-15.18-as-bn-5.3-reused-verbatim-s19-4-ref.-v25}{%
\subsubsection{5.3 Lemma 2.3\_LCDT (finite-resolution structure and transport) {[}P given C: (15.18), as BN \S{}5.3; reused verbatim; S19 \S{}4; ref. V25{]}}\label{ln-lemma-2.3_lcdt-finite-resolution-structure-and-transport-p-given-c-15.18-as-bn-5.3-reused-verbatim-s19-4-ref.-v25}}

BN \S{}5.3 (a)--(d) hold verbatim, with \(\gamma=\gamma(\mu)\).

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \tightlist
  \item
    (15.19): \(\mathrm{Law}(C_j\mid B_j,Y_j)=Q(B_j,\cdot)\). (15.18) comes from the invariance (13.12) of the decorated cone under \((S_v,T_v)\), which is valid for every \(\gamma\in(0,2)\) with \(c_v=\gamma^{-1}\log v\) {[}C, source \ensuremath{\ell}10022--10039{]}.
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    Independence of the cuts {[}P{]}.
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    Exact coherence {[}P{]}: one walk, with its marks, serves all scales.
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{3}
  \tightlist
  \item
    Transport on (E4)--(E6) {[}P given RN\textquotesingle s R4 Lemma 1.3 for (E7){]}. Blue links (Theorem T) are decided by increments and marks inside the interval (Lemma 13.G\_T(a)), so they are scale-free, like chords.
  \end{enumerate}
\end{itemize}

\hypertarget{ln-theorem-2.5_lcdt-coupling-p-given-c-15.20-billingsley-2nd-ed.-thm-6.7-fmp-2nd-ed.-thms-4.30-6.10-as-rn-thm-2.5-reused-verbatim-s19-5-ref.-v25}{%
\subsubsection{5.4 Theorem 2.5\_LCDT (coupling) {[}P given C: (15.20); Billingsley 2nd ed. Thm 6.7, FMP 2nd ed. Thms 4.30, 6.10, as RN Thm 2.5; reused verbatim; S19 \S{}5; ref. V25{]}}\label{ln-theorem-2.5_lcdt-coupling-p-given-c-15.20-billingsley-2nd-ed.-thm-6.7-fmp-2nd-ed.-thms-4.30-6.10-as-rn-thm-2.5-reused-verbatim-s19-5-ref.-v25}}

BN \S{}5.4 verbatim. For a discrete generating sequence \(\mu^{B_l}_{j_l}\to\mu\) there are \(D_l\sim\mu^{B_l}_{j_l}\) and \(D_\infty\sim\mu\) on one space such that:

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \tightlist
  \item
    \(D_l\to D_\infty\) a.s.;
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    \(D_l=F_{j_l,B_l}(\omega_l)\) with \(\omega_l\sim\omega\);
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    \(\hat Z_\infty=B_\infty\), \(\varrho_\infty=\mathrm{Leb}\), the contour of \(C_\infty\) is \(B_\infty\), \((B_\infty,C_\infty,H_\infty)\) is independent of the cuts, and (15.20) holds.
  \end{enumerate}
\end{itemize}

The statement also holds in integer units (RN Prop. 2.4).

\emph{In addition} {[}P; new for LCDT{]}. By Lemma 2.2\_LCDT(d), in the limit the epoch walk rescaled by \(N\) in epoch time equals \(B_\infty(\cdot/u)\): epoch time \(t\) corresponds to step (clock) time \(t/u\). Section 19 uses this to pass between epoch blocks and step windows (Lemma 9.3, \S{}7.2).

\hypertarget{ln-lemma-15.4_lcdt-finite-reference-experiment-p-sk-given-c-as-lemma-15.4_bp-the-same-c-items-source-paragraphs-ux211394209597-other-than-ux211394309503-donsker-for-the-poissonized-walk-s19-6-ref.-v25}{%
\subsubsection{5.5 Lemma 15.4\_LCDT (finite reference experiment) {[}P-sk given C, as Lemma 15.4\_bp: the same C items (source paragraphs \ensuremath{\ell}9420--9597 other than \ensuremath{\ell}9430--9503; Donsker for the Poissonized walk); S19 \S{}6; ref. V25{]}}\label{ln-lemma-15.4_lcdt-finite-reference-experiment-p-sk-given-c-as-lemma-15.4_bp-the-same-c-items-source-paragraphs-ux211394209597-other-than-ux211394309503-donsker-for-the-poissonized-walk-s19-6-ref.-v25}}

\textbf{Statement.} BN Lemma 15.4\_bp (= \texttt{bipolar/\allowbreak{}L154\_\allowbreak{}bp.\allowbreak{}md} \S{}2; BN \S{}6.10), with (15.6), (a)--(d) and (1)--(3), holds verbatim, with two changes:

\begin{itemize}
\tightlist
\item
  "Poissonized KMSW string" is replaced by "Poissonized \textbf{marked LCDT} string";
\item
  \(p\) is the joint two-dimensional transition mass of the Poissonized LCDT step walk.
\end{itemize}

Section 15 lives in step time; the epoch walk does not enter Lemma 15.4.

\textbf{What changes, item by item} (every L154 item not listed is verbatim).

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
L154 item
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
LCDT form
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Tag
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
(R2) strings; the \((0,0)\)-steps form an independent Poisson process & \textbf{void}: there is no \((0,0)\) step, so the path determines the jump times and the steps. The only extra string data are the ladder words (Theorem T only), independent uniform given the steps; \(W_n\) does not depend on them & P \\
Lemma 3.1 (moments) & \(E\xi=0\), \(\mathrm{Cov}\,\xi=\Sigma\); \(Ee^{b\lvert\xi\rvert_1}<\infty\) iff \(b<\log(1/(2s))\); \(C_3=E\lvert\xi\rvert^3=24.0577\) at \(\mu=1\) (only \(C_3<\infty\) is used) & P \\
Lemma 3.2 (torus bound) & \textbf{new proof}, (6.1)--(6.2) below. The bipolar proof used the steps \((-1,0)\), \((0,1)\) and the mass \(\nu(0,0)\), none of which exists here & P \\
Lemma 3.3 (strong aperiodicity) & (i), (ii) verbatim. (iii) does not apply to \(\nu\). \(\nu\) is strongly aperiodic because \((-2,1)-(-1,1)=(-1,0)\) and \((-1,2)-(-1,1)=(0,1)\). (iii) applies to \(\nu_{\rm ep}\) & P \\
Lemma 4.1 (2D LCLT, Poissonized) & verbatim with \(c_\nu=\mu s^3/\pi^2\) and the constant changes (6.3) & P \\
Lemmas 5.1, 5.2 (exact joint density (15.8)) & verbatim: the joint-mass numerator \(\prod_ip_{ng_i}(\epsilon_n^{-1}(s_{i+1}-s_i-e_i))\) & P \\
"Why the verbatim formula fails" & stronger here: \(\mathrm{TV}(p_s,p^X_s\otimes p^Y_s)=0.4804,0.4767,0.4758\) at \(s=64,256,1024\), against the Gaussian value \(0.4755\) for \(\rho=-7/8\) (bipolar: \(0.1846\)) & N \\
Lemma 6.1 (\(W_n\to W\)) & verbatim; the numerator limit lies in \([g_{\min},(2\pi t_-\sqrt{\det\Sigma})^{-1}]\) & P \\
Lemma 6.2 (bridge bounds) & verbatim with (6.3); bridge density \(\le C_B:=1/(\pi c_\nu t_-g_{\min})\); reversal: the reversed increments have law \(\nu\circ\mathrm{swap}\), with the same constants & P \\
Lemma 6.3 (2D bridges) & verbatim; maximal jump \(\epsilon_nO(\log n)\); the limit bridges have covariance \(\Sigma\) per unit time & P-sk given C (Donsker) \\
L154 \S{}7 (source paragraphs) & verbatim with Donsker for the 2D Poissonized LCDT walk & C \\
L154 \S{}8 (F10a) & with the bracketed clause of (R1), as in BN v2.2: the gap durations enter only through (15.10)\_LCDT (V27 C10) & P (edit); see \S{}10.2 \\
\end{longtable}

\textbf{(6.1) Torus bound for the step law {[}P; S19 \S{}6{]}.} For \(\vartheta\in[-\pi,\pi]^2\),
\[\mathrm{Re}(1-\varphi(\vartheta))\ge c_\nu|\vartheta|^2,\qquad c_\nu:=\mu s^3/\pi^2\quad(=1/(27\pi^2)=0.0037526\text{ at }\mu=1).\]
\emph{Proof.} Put \(f(x):=1-\cos x\). \(\mathrm{Re}(1-\varphi(\vartheta))=\sum_z\nu(z)f(\vartheta\cdot z)\). Keep \(z=(-1,1)\) (mass \(\mu s^2\)) and \(z=(-2,1),(-1,2)\) (mass \(\mu s^3\) each). Since \(f(a-b)\le2f(a)+2f(b)\),
\[f(\vartheta_1)+f(\vartheta_2)\le2f(\vartheta\cdot(-2,1))+2f(\vartheta\cdot(-1,2))+4f(\vartheta\cdot(-1,1)).\]
Multiply by \(\mu s^3/2\) and use \(2\mu s^3\le\mu s^2\). Then \(f(x)\ge2x^2/\pi^2\) on \([-\pi,\pi]\). \ensuremath{\blacksquare} {[}N: the grid minimum is \(0.013509\) at \(\mu=1\), so the constant is conservative by a factor 3.6. Only positivity is used (V25 scope remark).{]} (Conflict 9, \S{}0.5: BP-L proposed to reuse L154 Lemma 3.3(i).)

\textbf{(6.2) Discrete-time bounds {[}P; S19 \S{}6{]}.}

\begin{itemize}
\tightlist
\item
  Step law: \(1-|\varphi(\vartheta)|^2\ge(4/\pi^2)\mu^2s^5|\vartheta|^2\) (not used below).
\item
  Epoch law: \(\mathrm{Re}(1-\varphi_{\rm ep}(\vartheta))\ge c_{\rm ep}|\vartheta|^2\) with \(c_{\rm ep}:=2u\mu s^3/\pi^2\), and \(1-|\varphi_{\rm ep}|\ge\nu_{\rm ep}(0,0)c_{\rm ep}|\vartheta|^2\). Hence
  \[\sup_vP_0(S_n=v)\le\frac{C_1}n,\qquad C_1:=\frac1{4\pi\nu_{\rm ep}(0,0)c_{\rm ep}}=\frac\pi{8u^2\mu^2s^5}\quad(=214.71\text{ at }\mu=1).\]
  This is (L1) of \S{}4.3 with the same constant. The exact epoch masses are those of (E4) (\S{}1.4).
\end{itemize}

\textbf{(6.3) The LCLT constants {[}P; S19 \S{}6{]}.} In L154 Lemma 4.1 the proof bounds \(B(u)=\frac12u\cdot\Sigma u\) below using \(\lambda_{\min}(\Sigma)=1\) (KMSW). Here \(\lambda_{\min}=\sigma^2(1+\rho)\) (\(=1/3\) at \(\mu=1\)). So:

\begin{itemize}
\tightlist
\item
  \(B(u)\ge\frac12\lambda_{\min}|u|^2\ge c_\nu|u|^2\), which needs \(\lambda_{\min}\ge2c_\nu\). This holds on the whole \(\mu\)-line: \(\inf_\mu\lambda_{\min}/(2c_\nu)=\pi^2/2=4.9348\), approached as \(s(\mu)\to0\) and not attained (V27 C8; the value \(4.937\) of \texttt{lc\_\allowbreak{}S\_\allowbreak{}constants.\allowbreak{}log} S3h is a scan minimum, and the ratio is \(4.9368\) at \(s=10^{-4}\));
\item
  \(I_2\le\frac{2\pi}{t\lambda_{\min}}e^{-\pi^2tn\lambda_{\min}/2}\);
\item
  \(g_{\min}:=e^{-M^2/(2t_-\lambda_{\min})}/(2\pi t_+\sqrt{\det\Sigma})\);
\item
  \(\sup_kp_s(k)\le1/(4\pi c_\nu s)\).
\end{itemize}

\[(15.10)_{\rm LCDT}:\quad|\epsilon_n^{-2}p_{nt}(k)-g_t(\epsilon_nk)|\le(2\pi)^{-2}\Big[\frac{\pi^{3/2}C_3}{8c_\nu^{5/2}}t^{-3/2}n^{-1/2}+\frac{2\pi}{t\lambda_{\min}}e^{-\pi^2tn\lambda_{\min}/2}\Big],\]
uniformly in \(k\in\mathbb Z^2\). Only finiteness is used.

\textbf{Uniformity in \(\mu\).} All constants of this section (\(c_\nu\), \(c_{\rm ep}\), \(C_1\), \(C_3\), \(\lambda_{\min}\), \(g_{\min}\), \(C_B\)) are finite and positive for every fixed \(\mu\). They degenerate as \(\mu\to0\) or \(\mu\to\infty\), which is irrelevant since \(\mu\) is fixed (\S{}8).

\textbf{Status} (S19 \S{}6). {[}P-sk given C, as Lemma 15.4\_bp.{]}

\begin{itemize}
\tightlist
\item
  P: (6.1)--(6.3), and the LCDT forms of L154 Lemmas 3.1--3.3, 4.1, 5.1, 5.2, 6.1, 6.2.
\item
  P-sk given C: Lemma 6.3 (Donsker).
\item
  C: the source paragraphs of L154 \S{}7.
\item
  P (edit): F10a, closed in version 2 (V27 C10; \S{}10.2).
\end{itemize}

{[}Script: \texttt{lc\_\allowbreak{}S\_\allowbreak{}L154.\allowbreak{}log}, 39 PASS, 0 FAIL.{]} \textbf{RN Prop. 2.16 (A1--A3) for LCDT} follows from Lemma 15.4\_LCDT exactly as in BN \S{}6.10.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{ln-theorem-2.6-and-the-axioms-for-the-red-skeleton-bn-6-reused}{%
\subsection{6. Theorem 2.6 and the axioms for the red skeleton (BN \S{}6 reused)}\label{ln-theorem-2.6-and-the-axioms-for-the-red-skeleton-bn-6-reused}}

For the red metric \(d_{\rm red}\) the faces have \(i,j\ge1\), so the face link \(\psi_r\) (cost \(i_r\)) and Lemma D.4 apply as in BN, and the clauses for \(i=0\) are vacuous. BP-L \S{}2.5 classifies every row of BN \S{}6 for the red skeleton as \textbf{V} (verbatim) or \textbf{K} (constants changed). \textbf{No LCDT fragment re-read the V rows of BN \S{}6 for the LCDT model.} They are used here on the strength of BP-L\textquotesingle s classification ("V by BP-L"; \S{}9.3, \S{}10.1). V27 read each of them with its BN proof outline, looking for any use of the bipolar step law, \(\kappa'=12\), \(\sqrt{4/3}\), bipolar constants, Baxter or excursion conditioning, (G) or Vb. It found none beyond the three bipolar residues corrected below (V27 C1--C3). This is a check of statements and outlines, not a line-by-line re-proof (V27 \S{}5). The K rows carry constants computed and checked in E, S19 and T26-L (\S{}8). T26-L re-proves the T forms of the same statements (\S{}6T); for the red metric it uses the BN statements unchanged.

\hypertarget{ln-statement-table-bn-6-lcdt-red-metric}{%
\subsubsection{6.1 Statement table: BN \S{}6 \ensuremath{\to} LCDT, red metric}\label{ln-statement-table-bn-6-lcdt-red-metric}}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
BN statement (status in BN)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
LCDT, red metric
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Reuse
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Checked for LCDT by
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\S{}6.1 RN \S{}2 rows & model-free & verbatim & V by BP-L \\
Lemmas D.1--D.4 (P) & verbatim; the clause "if \(i=0\), \(\psi_r\) is a loop" of D.4 is vacuous & verbatim & T26-L \S{}1.1 (as a statement about the LCDT support); ref. V26 \\
Lemma D.5 (P) & Lemma D.5\_LCDT: \(P(i_1\ge m)=P(j_1\ge m)=C_\mu\theta_\mu^m\) with \(\theta_\mu:=s/(1-s)\), \(C_\mu:=\mu s(1-s)/(1-2s)\); for \(N\sim\mathrm{Poisson}(\lambda)\) steps, \(P(\max_{r\le N}\max(c_r,i_r,j_r)\ge m)\le2\lambda C_\mu\theta_\mu^m\) (\(m\ge2\)) & constants changed & T26-L \S{}1.3; E Lemma 13.K (ref. V25) \\
Def. A, Def. B, Def. C; Lemmas K.1--K.4 (P given C) & verbatim & verbatim & V by BP-L \\
Lemmas T3.3--T3.6, T3.7 (P given C; T3.7(ii) P-sk given C; v2.2, O-65) & verbatim; in T3.7(ii) the frontier arcs are SLE\(_\kappa\)-type flow lines of Minkowski dimension \(1+\kappa/8\), with \((\gamma/2)^2=\kappa/4<2d\) (\S{}3.3 row 24) & constants changed (T3.7) & E \S{}3.3 (ref. V25) \\
Theorem 2.6\_bp (P given C) & Theorem 2.6\_LCDT: verbatim given the rows above, except the explicit jump threshold in (ii\ensuremath{{}^{\prime}}), which is deleted (\S{}6.2; V27 C1) & verbatim & V by BP-L \\
Remark 6.1 & verbatim & verbatim & V by BP-L \\
Lemma 2.11\_bp (P given C) & verbatim & verbatim & V by BP-L \\
Prop. 2.13\_bp (P-sk) & verbatim, with the Lemma D.5\_LCDT constants; item (2) at discrete stages along the subsequence of Lemma 9.1\_LCDT (v2.6, O-129) & constants changed & V by BP-L \\
Lemma 9.1 (P) & Lemma 9.1\_LCDT (\S{}6.2): the proof of Lemma 9.1\_T with \(m_l=\lceil3j_l\log2/\log(1/\theta_\mu)\rceil\); BN\textquotesingle s \(m=3j+1\) fails for \(\mu\le\mu^*\approx0.100456\) & constants changed & proof of Lemma 9.1\_T (ref. V26); V27 C2 \\
Prop. 2.17\_bp (P-sk) & tail \(C_\mu\theta_\mu^m\) in Lemma D.5 & constants changed & V by BP-L \\
Lemma 2.18\_bp, Prop. 2.20\_bp (A6; P-sk given C) & index shift 21 in place of 24 (Lemma 2.19\_LCDT, \S{}8.4) & constants changed & S19 \S{}14 (constants; ref. V25) \\
Theorem 2.22\_bp (P-sk given C) & Theorem 2.22\_LCDT: model-free given the rows & verbatim & V by BP-L \\
Lemma 15.4\_bp & Lemma 15.4\_LCDT (\S{}5.5) & new proof of three lemmas & S19 \S{}6 (ref. V25) \\
\end{longtable}

\textbf{Bipolar numbers in reused text} {[}\textbf{new}: V27 C3{]}. The BN text reused through this table quotes bipolar numerical counts and constants (script tallies, and constants such as the \(2TN_l^{-2}\) of BN Lemma D.5 and Theorem 2.6\_bp(ii\ensuremath{{}^{\prime}})). None of them is used for LCDT.

\hypertarget{ln-theorem-2.6_lcdt-and-the-rigidity-theorem-for-the-red-skeleton}{%
\subsubsection{6.2 Theorem 2.6\_LCDT and the rigidity theorem for the red skeleton}\label{ln-theorem-2.6_lcdt-and-the-rigidity-theorem-for-the-red-skeleton}}

\textbf{Theorem 2.6\_LCDT (capture, realization, reconstruction; red metric) {[}P given C, as BN Theorem 2.6\_bp; V by BP-L{]}.} BN Theorem 2.6\_bp (i) capture, (ii) realization, (ii\ensuremath{{}^{\prime}}), (iii) reconstruction and (iv) the interior clause, for the LCDT red skeleton, with the inputs of \S{}\S{}2--5 in place of the bipolar ones. Statement and proof are those of BN \S{}6.4, with one clause of (ii\ensuremath{{}^{\prime}}) deleted.

\emph{The jump threshold in (ii\ensuremath{{}^{\prime}})} {[}\textbf{new}: V27 C1{]}. BN\textquotesingle s (ii\ensuremath{{}^{\prime}}) bounds the local jump by \(3\log_2N_l+1\) outside an event of probability \(\le2TN_l^{-2}\) (BN Lemma D.5), and by \(o(N_l^{1/2})\) a.s. (K.1(b)). The first bound comes from the bipolar tail \(2^{-m-1}\). With the LCDT tail \(C_\mu\theta_\mu^m\) it holds only when \(\theta_\mu\le1/2\), i.e. \(\mu\ge1\); for \(\mu\le\mu^*\approx0.100456\) (the root of \(2\theta_\mu^3=1\); Lemma 9.1\_LCDT; v2.4, O-110) the probability of the excluded event does not even tend to 0 (V27 F1). For LCDT the explicit threshold is therefore deleted, and (ii\ensuremath{{}^{\prime}}) keeps only the bound \(o(N_l^{1/2})\) a.s. (K.1(b)), which is the only one its proof uses.

\textbf{Lemma 9.1\_LCDT (the overshoot vanishes along a fixed subsequence; red metric) {[}P given Lemma D.5\_LCDT and (14.5); new wording: V27 C2{]}.} Let \(\kappa_l(J):=\max(1,\max\{c_r:\text{step }r\text{ has clock time in }J\})/B_l\), as in BN Lemma 9.1. There is a deterministic subsequence \((l_k)\) such that, almost surely, \(\kappa_{l_k}(J)\to0\) for every rational window \(J\).

\emph{Proof.} As for Lemma 9.1\_T (\S{}6T.6), with \(\kappa_l\) in place of \(\kappa^T_l\), the red units \(B_l\ge A_0K^{-1}2^{sj_l}\) (\S{}8.5), and the same \(m_l:=\lceil3j_l\log2/\log(1/\theta_\mu)\rceil\): Lemma D.5\_LCDT bounds the maximum of \(c_r\) over the window, hence \(\kappa_l(J)B_l\). \ensuremath{\blacksquare} BN\textquotesingle s proof takes \(m=3j+1\). With the LCDT tail it bounds the probability by \(2|J|NC_\mu\theta_\mu^{3j+1}\) (the factor 2 of Lemma D.5\_LCDT; v2.5, O-128) with \(N<2^{j+1}\), which is summable only when \(2\theta_\mu^3<1\), i.e. \(\mu>\mu^*\), where \(\mu^*=0.10045642\ldots\) is the root of \(2\theta_\mu^3=1\) (v2.3, O-101; v2.4, O-110). So BN\textquotesingle s proof, read literally with the LCDT tail, fails for \(\mu\le\mu^*\approx0.100456\) (V27 F2).

\textbf{Theorem 2.22\_LCDT (rigidity for the red skeleton) {[}P-sk given C: RN Theorem 1.10, the RN \S{}2 rows (BN \S{}6.1), Theorem 2.6\_LCDT, Lemma 2.11, Props 2.13, 2.17, Lemma 2.18, Prop. 2.20, Lemma 15.4\_LCDT; as BN Theorem 2.22\_bp; V by BP-L{]}.} Let \(\mathcal Q\) be a first-generation red-skeleton law with \(q_0(\mathcal Q)>0\) (nonzero internal endpoint norm; v2.6, O-130) satisfying assumption 1 or 2 of Prop. 2.20 (as in BN Theorem 2.22\_bp; v2.3, O-102; the law is written \(\mathcal Q\), v2.4, O-111). Its data satisfy RN\textquotesingle s axioms A0--A4 and A6. Hence, by RN Theorem 1.10, its limit is \(F_U=C\cdot D_h\) with a deterministic \(0<C<\infty\). The laws used in Section 17 and Prop. 19.5\_LCDT satisfy these hypotheses, as in BN: the laws of Section 17 are normalized by \(A_j\) (\S{}7.1: BN Prop. 3.8\_bp, used verbatim, puts \(B_N=A_{j(N)}\) as RN Prop. 3.8), so \(q_0=1\) by Lemma 14.3\_LCDT, and Section 19 uses only the conclusions of Section 17 (BN \S{}7.1, \emph{Use in Section 19\_bp}) (v2.7, O-140).

The inputs are:

\begin{itemize}
\tightlist
\item
  Lemma 15.4\_LCDT for A1--A3 (RN Prop. 2.16, as BN \S{}6.10), with Theorem 2.6\_LCDT(iii) and the seam orientation of Prop. 13.4(2) at \(\kappa'(\mu)\) (v2.3, O-103);
\item
  Prop. 2.17 for A4;
\item
  Lemma 2.18 and Prop. 2.20 for A6.
\end{itemize}

Locally determined costs hold because \(G^+_I\) is a function of the increments on \(I\) (Lemma 13.G(a), verbatim).

\textbf{Range of \(\gamma\).} RN Theorem 1.10 holds for \(\gamma\in(0,2)\). The range conditions it uses hold at \(\gamma(\mu)\) (\S{}3.3 row 23).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{ln-t.-theorem-2.6_t-the-full-triangulation-t26-l-ref.-v26-correct-after-one-minor-and-six-cosmetic-corrections-applied-here-0.94-for-theorem-2.6_t-iii-0.88-for-t26-l}{%
\subsection{\texorpdfstring{6T. Theorem 2.6\_T: the full triangulation {[}T26-L; \textbf{ref. V26}: correct after one minor and six cosmetic corrections, applied here; 0.94 for Theorem 2.6\_T (i)--(ii), 0.88 for T26-L{]}}{6T. Theorem 2.6\_T: the full triangulation {[}T26-L; ref. V26: correct after one minor and six cosmetic corrections, applied here; 0.94 for Theorem 2.6\_T (i)--(ii), 0.88 for T26-L{]}}}\label{ln-t.-theorem-2.6_t-the-full-triangulation-t26-l-ref.-v26-correct-after-one-minor-and-six-cosmetic-corrections-applied-here-0.94-for-theorem-2.6_t-iii-0.88-for-t26-l}}

This section integrates T26-L. Every statement in it is tagged with T26-L\textquotesingle s status and \textbf{ref. V26}; V26\textquotesingle s verdict on each statement is in \texttt{changelog.\allowbreak{}md} \S{}3.1. V26\textquotesingle s verdict on the file is "correct, after one minor and six cosmetic corrections", and none of them changes a statement of Theorem 2.6\_T (\S{}0.4). The corrections are applied in version 2, at the places marked "V26 Fk" below and listed in \S{}10.4; apart from them, T26-L is integrated as written. T26-L\textquotesingle s status lines are given as stated there. "C\_fwd" in T26-L refers to S19 statements (Theorem 2.5\_LCDT, Def. 2.1\_LCDT with the T-coordinates, Lemmas 2.2--2.3\_LCDT), which are now discharged by \S{}5 (ref. V25).

\textbf{What T26-L adds.} T26-L closes the one item that E \S{}2.5 left open for \(d_T\): capture of blue links whose walk witnesses fall in different runs of a chart. It does so without new template data. A cross-run blue link is the shadow of one or two seam coincidences of the existing kind, and Def. B\_T adds a discrete crossing rule to each band. It also verifies A0--A4 and A6 for \(d_T\) with locally determined costs.

\textbf{Conventions} (T26-L, Conventions). These are as in \S{}2.3, plus the following.

\begin{itemize}
\tightlist
\item
  \emph{Skip pattern.} Forward in time, \(X\) moves by \(+1\) or \(-i\) and \(Y\) by \(-1\) or \(+j\), so \(X\) is forward-skipping and \(Y\) backward-skipping.
\item
  \emph{Levels of a rung.} \(x_p:=X_r+p\in(X_r,X_{r-1}]\) and \(y_q:=Y_r-q+1\in(Y_{r-1},Y_r]\). The face step \(r\) is the \textbf{hidden witness} of the rung.
\item
  \emph{Step costs.} \(c_r\) (red) and \(c^T_r\) (T), with \(c^T_r\le c_r=\max(1,i_r)\).
\item
  \emph{Stages.} The stages, clock and contour are those of T26 (the bipolar fragment), with the LCDT objects of S19: scales \(j_l\to\infty\), cost units \(B_l\to\infty\) with (14.5)\_T (the T-norms \(A^T_j\)), \(N_l:=2^{j_l}\), and clock times \(\tau_l(k):=\theta_k/N_l\). The limit contour \(B\) has covariance \(\Sigma\), and \(\eta\) is the space-filling SLE\(_{\kappa'}\) with contour \(B\).
\item
  \emph{Fibre facts.} BF1--BF5 at \(\kappa'(\mu)\) are \S{}3.3 rows 9--14. As in BN \S{}6.3 (V15 \S{}3.10), BF1 is used in two halves:

  \begin{itemize}
  \tightlist
  \item
    \textbf{BF1(\ensuremath{\Leftarrow})}: the two endpoints of a weak continuum chord have the same \(\eta\)-image;
  \item
    \textbf{BF1(\ensuremath{\Rightarrow}, single coordinate)}: every fibre is a \(\equiv\)-class of size \(\le3\) that uses a single coordinate, proved via BF1\ensuremath{{}^{\prime}}.
  \end{itemize}
\end{itemize}

\hypertarget{ln-t.1-discrete-lemmas-deterministic-t26-l-1}{%
\subsubsection{6T.1 Discrete lemmas (deterministic) {[}T26-L \S{}1{]}}\label{ln-t.1-discrete-lemmas-deterministic-t26-l-1}}

The setting is a diamond walk with marks, a padded walk, or the bilateral marked walk sewing \(M_\mu\) and \(T_\mu\). In the bilateral case all witnesses exist a.s. (Lemma BL).

\textbf{Lemmas D.1--D.4 {[}P; reused verbatim from BN \S{}6.2 / T26 \S{}1; T26-L \S{}1.1; ref. V26{]}.} These are Lemma D.1 (vertex classes are chains), Lemma D.2 (skip pattern, one-sided skip-free hits, record arcs), Lemma D.3 (the scalar test (15.5)\_bp) and Lemma D.4 (west side of a face). They concern paths with steps in the KMSW support, of which the LCDT support is a subset, and the sewing. They hold verbatim; the clause "if \(i=0\), \(\psi_r\) is a loop" is vacuous. In particular:

\begin{itemize}
\tightlist
\item
  D.2(d): \(O^X\) and \(I^Y\) are contiguous arcs; \(I^X\) and \(O^Y\) skip, by at most the local jump.
\item
  D.3: for blocks \(b=[p_b,q_b]<d=[p_d,q_d]\) and \(g^a(b,d):=\min_{q_b<k<p_d}Z^a_k\) (\(+\infty\) if empty), \((u,v)\in b\times d\) is an \(a\)-chord iff \(u\in O^a_b\), \(v\in I^a_d\), \(Z^a_u=Z^a_v=:H\) and \(H\le g^a(b,d)\).
\item
  D.4: for a face step \(r\) and \(h\in[X_r,X_{r-1}-1]\), put \(u_h:=\max\{u\le r-1:X_u=h\}\). The west side of \(F_r\) is \(e_{u_h}\) (\(h=X_r,\dots,X_{r-1}-1\)), then \(e_{r-1}\). Note \(t_p=u_{x_p}\) for \(1\le p\le i-1\), and \(t_i=r-1\).
\end{itemize}

\textbf{Lemma D.4\ensuremath{{}^{\prime}} (east side of a face) {[}P; new; T26-L \S{}1.2; script-checked C1; ref. V26{]}.} Let the walk be complete (diamond or padded walk) or bilateral. Let \(r\) be a face step of type \((i,j)\). For \(1\le q\le j+1\) put \(y_q:=Y_r-q+1\) and \(t'_q:=\min\{t\ge r:Y_t=y_q\}\), so \(y_1=Y_r\), \(t'_1=r\) and \(y_{j+1}=Y_{r-1}\). Then:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(Y>y_q\) on \([r,t'_q)\). For \(q\ge2\), step \(t'_q\) is an SE step, \(Y_{t'_q-1}=y_q+1=y_{q-1}\), and \(t'_{q-1}\le t'_q-1\).
\item
  The east side of \(F_r\) consists of \(e_{t'_1}=e_r,e_{t'_2},\dots,e_{t'_{j+1}}\), from bottom to top: \(\mathrm{tail}(e_{t'_q})=R_{q-1}\) and \(\mathrm{head}(e_{t'_q})=R_q\), with \(R_0=\mathrm{bot}\) and \(R_{j+1}=\mathrm{top}\).
\item
  The chain
  \[(r,-)\overset{e_r}{\hxemdash{}}(r,+)\approx(t'_2-1,+)\approx(t'_2,-)\overset{e}{\hxemdash{}}(t'_2,+)\approx\cdots\approx(t'_{j+1},-)\overset{e}{\hxemdash{}}(t'_{j+1},+)\approx(r-1,+)\]
  is a map path of \(j+1\) edges from \(\mathrm{bot}=\mathrm{tail}(e_r)\) to \(\mathrm{top}=\mathrm{head}(e_{r-1})\). Each "\(\approx\)" is a Y-chord or a glue pair.
\end{enumerate}

\emph{Proof outline} (T26-L \S{}1.2). (1) \(Y\) decreases forward only by unit (SE) steps. (2) Y-chords \((t'_{q-1},t'_q-1)\) and (B2), glue at the SE step \(t'_q\), and Lemma BL(2). For \(q=j+1\), \((r-1,t'_{j+1})\) is a Y-chord. (3) is (1)--(2) with (B1)--(B3). \ensuremath{\blacksquare}

\textbf{Lemma D.5\_LCDT {[}P; T26-L \S{}1.3; ref. V26{]}.} This is the statement in \S{}6.1, with \(c^T_r\) included in the maximum. \emph{Proof.} E Lemma 13.K\_LCDT, Poisson thinning, and Markov. \ensuremath{\blacksquare}

\textbf{Lemma D.6 (the crossing test (15.5)\_T) {[}P; new; T26-L \S{}1.4; script-checked C2, C3; ref. V26{]}.} Let \(r\) be a face step of type \((i,j)\), \((p,q)\) a rung of \(\omega_r\), \(x:=x_p=X_r+p\) and \(y:=y_q=Y_r-q+1\).

\begin{itemize}
\tightlist
\item
  \textbf{(a) One-sided characterizations.} For \(u\le r-1\) and \(v\ge r\):

  \begin{itemize}
  \tightlist
  \item
    \(u=t_p\) iff \(X_u=x\) and \(X>x\) on \((u,r-1]\) (the \textbf{X-part test});
  \item
    \(v=t'_q\) iff \(Y_v=y\) and \(Y>y\) on \([r,v)\) (the \textbf{Y-part test}).
  \end{itemize}
\item
  \textbf{(b) Split form across blocks.} Let \(b=[p_b,q_b]\le c=[p_c,q_c]\le d=[p_d,q_d]\) be index intervals in chronological order (\(b=c\) and \(c=d\) allowed), with \(u\in b\), \(r\in c\), \(v\in d\). Put \(g^a(b,c):=\min_{q_b<k<p_c}Z^a_k\) (\(+\infty\) if empty).

  \begin{itemize}
  \tightlist
  \item
    If \(b=c\), the X-part test reads inside \(c\): \(u=\max\{k\in[p_c,r-1]:X_k=x\}\).
  \item
    If \(b<c\), the X-part test is equivalent to the conjunction of three conditions.

    \begin{itemize}
    \tightlist
    \item
      (X1) \(X_u=x\) and \(X>x\) on \((u,q_b]\): \(u\) is the last point of the out-arc \(O^X_b\) at its level \(x\).
    \item
      (X2) \(x<g^X(b,c)\), \textbf{strictly}.
    \item
      (X3) \(X>x\) on \([p_c,r-1]\). Equivalently, \(r\in I^X_c\) and \(X_r<x<\min_{[p_c,r-1]}X\): \(x\) is a level \textbf{skipped} by the in-arc \(I^X_c\) at its face step \(r\).
    \end{itemize}
  \item
    If \(c=d\), the Y-part test reads inside \(c\): \(v=\min\{k\in[r,q_c]:Y_k=y\}\).
  \item
    If \(c<d\), the Y-part test is equivalent to the conjunction of three conditions.

    \begin{itemize}
    \tightlist
    \item
      (Y1) \(Y>y\) on \([r,q_c]\): \(y\) is a level \textbf{skipped} by the out-arc \(O^Y_c\) at step \(r\).
    \item
      (Y2) \(y<g^Y(c,d)\), \textbf{strictly}.
    \item
      (Y3) \(Y_v=y\) and \(Y>y\) on \([p_d,v)\): \(v\) is the first point of the in-arc \(I^Y_d\) at its level \(y\).
    \end{itemize}
  \end{itemize}
\item
  \textbf{(c) Uniqueness.} For each \((r,p,q)\) at most one \(u\) and at most one \(v\) pass. If both pass, \((u,v)\) is the canonical witness pair of the rung \(L_pR_q\), with \(\iota(u,-)=L_p\) and \(\iota(v,+)=R_q\).
\item
  \textbf{(d) Level sets.} For blocks \(b<c\), the set of levels of crossing X-parts from \(b\) into \(c\) is
  \[\bigcup_{r\in c\text{ face step}}\Big(\big(X_r,\ \min(g^X(b,c),\min_{[p_c,r-1]}X)\big)\cap\mathrm{lev}(O^X_b)\Big),\qquad\mathrm{lev}(O^X_b)=[m^X_b,X_{q_b}]\cap\mathbb Z.\]
  These are the levels skipped by \(I^X_c\) that lie in the contiguous out-arc of \(b\) and strictly below the gap minimum. Symmetrically, crossing Y-parts from \(c\) into \(d\) sit at the levels skipped by \(O^Y_c\) that lie in \(\mathrm{lev}(I^Y_d)=[m^Y_d,Y_{p_d}]\cap\mathbb Z\) and strictly below \(g^Y(c,d)\). Each crossing level carries at least one rung.
\end{itemize}

\emph{Proof outline} (T26-L \S{}1.4). (a) \(X\) increases only by unit steps, and \(Y\) decreases only by unit steps. (b) Split \((u,r-1]\) into \((u,q_b]\), the gap and \([p_c,r-1]\), and the Y side likewise. (c) follows from (a) and Lemma BL. (d) uses the contiguity of \(O^X_b\) (D.2(d)) and the exactness of one-sided hits (D.2(a)). \ensuremath{\blacksquare}

\textbf{Comparison with Lemma D.3.} Cross-block \textbf{chords} occur exactly at the levels \textbf{attained} by the skipping arc inside the seam range. The X-parts and Y-parts of cross-block \textbf{blue links} occur exactly at the levels \textbf{skipped} by the same arc, strictly below the gap minimum. So the two kinds of cross-block objects are disjoint, and together they cover every level of the seam range except skipped levels equal to the gap minimum, which carry neither because of the strict cap. {[}V26 F6: version 1, like T26-L \S{}0 item 2, said that they "partition the seam range level by level".{]}

\textbf{Remark (the crossing gap test is strict) {[}T26-L \S{}1.4{]}.} D.3 allows \(H=g\), whereas D.6 requires \(x<g^X\) and \(y<g^Y\).

\begin{itemize}
\tightlist
\item
  If \(x=g^X(b,c)\) (or \(x=\min_{[p_c,r-1]}X\)), the slot \((u,-)\) is still the vertex \(L_p\), but \(u\ne t_p\). The link would be non-canonical, and the exact realization (ii) fails.
\item
  If \(x>g^X(b,c)\), the link is \textbf{false}.
\item
  The Y side is symmetric.
\end{itemize}

\hypertarget{ln-t.2-definitions-a_t-b_t-c-t26-l-2-ref.-v26}{%
\subsubsection{6T.2 Definitions A\_T, B\_T, C {[}T26-L \S{}2; ref. V26{]}}\label{ln-t.2-definitions-a_t-b_t-c-t26-l-2-ref.-v26}}

\textbf{Definition A\_T (the full graph with blue links).} Fix a stage \(l\). The full graph \(\mathfrak G^T_l\) has the vertices of \(T_l\), represented by slots through \(\iota\). Its links are:

\begin{itemize}
\tightlist
\item
  the edges \(\varepsilon_t\), of cost \(1/B_l\);
\item
  the face links \(\psi_r\) joining \((r-1,-)\) and \((r,-)\), of cost \(\delta_r/B_l\);
\item
  the \textbf{blue links} \(\beta_{r,p,q}\) joining \((t_p,-)\) and \((t'_q,+)\), of cost \(1/B_l\), for every face step \(r\) and rung \((p,q)\) of \(\omega_r\).
\end{itemize}

Representative changes have cost 0. Paths, cost, trace \(\mathcal T(\mathfrak p)\), projected range, marks and raw arrays are as in T26 Def. A. The trace contains every link witness that is a slot time: \(t\) for edges; \(r-1,r\) for face links; the two slot times for representative changes; and \(t_p,t'_q\) for blue links. \textbf{Hidden witnesses} (not in the trace) are the glue pair and chord partners of a representative change, and, for a blue link, the face step \(r\) (with \(r-1\)) and its mark \(\omega_r\).

\emph{Remark 1 {[}P given C: GN Prop. G.3; Lemma BL{]}.} The least cost of a full-graph path from \(\sigma\) to \(\sigma'\) is \(d_T(\iota\sigma,\iota\sigma')/B_l\). \emph{Remark 3.} Face links are kept because short windows need them (Remark 13.H\_T). Remark 6.1\_T replaces them by in-face paths.

\textbf{Definition B\_T (templates and chart graphs with crossing permissions).}

\begin{itemize}
\tightlist
\item
  \textbf{Templates and admissibility.} These are T26 Def. B and BN Def. T3.4\_bp verbatim. \textbf{No new template data.}
\item
  \textbf{Blocks.} Blocks at stage \(l\), \(I_{b,l}=[p_b,q_b]\), with start heights \(s^{a,l}_b\), minima \(m^{a,l}_b\) and arcs \(O^{a,l}_b\), \(I^{a,l}_b\), are as in T26. The marked string of block \([p,q]\) consists of the increments and ladder marks of its steps \(p,\dots,q\): a block\textquotesingle s string carries its own first step, since the start height \(s_b=Z_{p-1}\) is the value at the cut. So a face step at a block start, \(r=p_c\), is admissible chart data. {[}V26 F4.{]}
\item
  \textbf{Internal part of \(G^T_{c,l}\).} For each run \(b\), this is \(G^{+,T}_{I_{b,l}}\) of Def. 13.F\_T. It has internal blue links with \(t_p,t'_q\in I_{b,l}\), and it is a function of the marked string (Lemma 13.G\_T(a)).
\item
  \textbf{Band identifications.} These are T26 Def. B verbatim. A band \(\beta=(b,d,a,\alpha,\bar\beta,W)\) permits \((u,v)\in I_{b,l}\times I_{d,l}\) if:

  \begin{itemize}
  \tightlist
  \item
    \(u\in O^{a,l}_b\), \(v\in I^{a,l}_d\), and \(\hat Z^a_l(u)=\hat Z^a_l(v)=:H\);
  \item
    \(\alpha\le H-s^{a,l}_b\le\bar\beta\);
  \item
    \(H\le m^{a,l}_w\) for \(w\in W\).
  \end{itemize}

  It identifies \((u,\varepsilon(a))\) with \((v,\varepsilon(a))\).
\item
  \textbf{Crossing blue links (new).} Let \(b\le c\le d\) be runs, not all equal. Let \(u\in I_{b,l}\), let \(r\in I_{c,l}\) be a face step with a rung \((p,q)\) of \(\omega_r\), and let \(v\in I_{d,l}\). Put \(x:=X_r+p\) and \(y:=Y_r-q+1\).

  \begin{itemize}
  \tightlist
  \item
    The X-part \((u;r,p)\) is \textbf{permitted} in two cases.

    \begin{itemize}
    \tightlist
    \item
      By "int", if \(b=c\) and \(u=\max\{k\in[p_c,r-1]:X_k=x\}\).
    \item
      By an X-band \(\beta_X=(b,c,X,\alpha,\bar\beta,W)\), if \(b<c\) and the following hold: (X1); (X3); \(\alpha\le N_l^{-1/2}x-s^{X,l}_b\le\bar\beta\); and \(N_l^{-1/2}x\) \textbf{\(<\)} \(m^{X,l}_w\) for \(w\in W\).
    \end{itemize}
  \item
    The Y-part \((r,q;v)\) is permitted in two cases.

    \begin{itemize}
    \tightlist
    \item
      By "int", if \(c=d\) and \(v=\min\{k\in[r,q_c]:Y_k=y\}\).
    \item
      By a Y-band \(\beta_Y=(c,d,Y,\alpha',\bar\beta',W')\), if \(c<d\) and the following hold: (Y1); (Y3); \(\alpha'\le N_l^{-1/2}y-s^{Y,l}_c\le\bar\beta'\); and \(N_l^{-1/2}y\) \textbf{\(<\)} \(m^{Y,l}_{w'}\) for \(w'\in W'\).
    \end{itemize}
  \item
    If both parts are permitted, and not both by "int", the chart graph has a \textbf{crossing blue link} of cost \(1/B_l\) between \((u,-)\) and \((v,+)\), labelled \((r,p,q)\). It has one of three types:

    \begin{itemize}
    \tightlist
    \item
      \textbf{X-crossing}: \(b<c=d\);
    \item
      \textbf{Y-crossing}: \(b=c<d\);
    \item
      \textbf{double crossing}: \(b<c<d\).
    \end{itemize}
  \end{itemize}
\item
  \textbf{Equivalence and paths.} \(\approx_{c,l}\) is generated by the internal generators and the band identifications; crossing links are links, not identifications. Chart paths use internal links, crossing blue links, and changes between \(\approx_{c,l}\)-equivalent slots.
\end{itemize}

\emph{What the crossing rule reads.} It reads the marked strings within \(b\), \(c\), \(d\), and the level offsets along the X-forest (for \(b,c\)) and the Y-forest (for \(c,d\)). These are exactly the data that the band identifications already use. \emph{Why "strictly below the cap":} Lemma D.6(b), conditions (X2) and (Y2). For large \(l\) the gap minimum is \(m^{X,l}_w\) (Step 2 of \S{}6T.5).

\textbf{Conflict 1 (\S{}0.5).} BP-L \S{}4.2 proposed the rule "relax \(\hat Z^X(v)=H\) to \(X_v<H\le X_{v-1}\) at a face step". T26-L \S{}8.1 shows it is unsound. The composite strict rule above replaces it.

\textbf{Definition C (approach, capture) {[}T26 Def. C verbatim{]}.} \(c\) captures \(\mathfrak p\) at stage \(l\) if three conditions hold:

\begin{itemize}
\tightlist
\item
  every slot of \(\mathfrak p\) is a chart slot;
\item
  every link of \(\mathfrak p\) is an internal link or a crossing blue link of \(G^T_{c,l}\) \textbf{with the same label};
\item
  every representative change \(\sigma\to\sigma'\) of \(\mathfrak p\) satisfies \(\sigma\approx_{c,l}\sigma'\).
\end{itemize}

A captured path is a chart path with the same slots, trace, marks and cost.

\hypertarget{ln-t.3-pathwise-consequences-of-the-coupling-t26-l-3-ref.-v26}{%
\subsubsection{6T.3 Pathwise consequences of the coupling {[}T26-L \S{}3; ref. V26{]}}\label{ln-t.3-pathwise-consequences-of-the-coupling-t26-l-3-ref.-v26}}

The setting is the probability space of Theorem 2.5\_LCDT (\S{}5.4). The stage-\(l\) walk is a bilateral marked \(\nu\)-walk. So, almost surely and at every stage at once, Props 13.C and 13.E, Lemma BL (bilateral clause) and Lemma 13.G\_T hold.

\textbf{Lemma K.1 (pathwise consequences) {[}(a)--(d) P given Theorem 2.5\_LCDT; (e) P given the convergence of the generating sequence of Theorem 2.6\_T (Def. 2.1\_LCDT with the T-coordinates of \S{}6T.7) (v2.2, O-68); T26 K.1 verbatim{]}.} Almost surely, for every rational \(T\):

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \tightlist
  \item
    \(\sup_{|t|\le T}|\hat Z_l(t)-B(t)|\to0\);
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    the scaled maximal jump \(J_l(T)\to0\);
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    the maximal clock gap \(g_l(T)\to0\);
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{3}
  \tightlist
  \item
    the cut points converge rank-preservingly;
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{4}
  \tightlist
  \item
    \(H_{l,J,m}\to H_{J,m}\) and \(Y_{c,l}\to Y_c\), and the stored \(X^T_I\), \(X^{T,{\rm cl}}_I\), \(\Delta^T_I\) converge.
  \end{enumerate}
\end{itemize}

By (b), every level error of a rung (\(|x_p-X_r|\le i_r\), \(|y_q-Y_{r-1}|\le j_r\), etc.) vanishes after scaling.

\textbf{Lemma K.2\_T (bounded witnesses) {[}P given Theorem 2.5\_LCDT{]}.} Almost surely, for every \(T\) there are \(T''<\infty\) and \(l_0\) such that, for \(l\ge l_0\):

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \tightlist
  \item
    {[}T26 K.2{]} every discrete chord with one time in \([-T,T]\) has both times in \((-T'',T'')\), and every vertex with a slot time in \([-T,T]\) has all its slot times in \((-T'',T'')\);
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    for every face step \(r\) and rung \((p,q)\) of \(\omega_r\) such that one of \(t_p,r,t'_q\) has clock time in \([-T,T]\), all three have clock times in \((-T'',T'')\);
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    for every face step \(r\) with \(\tau_l(r)\in[-T,T]\), the west-side times \(u_h\) (D.4) and the east-side times \(t'_q\), \(1\le q\le j_r+1\) (D.4\ensuremath{{}^{\prime}}), have clock times in \((-T'',T'')\).
  \end{enumerate}
\end{itemize}

\emph{Proof outline.} (a) is T26 K.2. For (b) and (c), for \(S>0\) let \(T'(S)>S+1\) be such that \(B^a\) dips by more than 1 below \(\min_{[-S,S]}B^a\) on \([S,T'(S)]\) and on \([-T'(S),-S]\), for \(a=X,Y\); put \(T_1:=T'(T)\) and \(T'':=T'(T_1)\). The record properties of Lemma BL (and D.4(1), D.4\ensuremath{{}^{\prime}}(1)) bound the time next to the one in \([-T,T]\) by \(T_1\), and then the remaining time by \(T''\), so no witness time leaves \((-T'',T'')\). (One \(T'\) is not enough: if \(\tau(t_p)\in[-T,T]\), then \(\tau(r)\) may lie in \((T,T_1)\) with \(B^Y(\tau(r))\) below \(\min_{[-T,T]}B^Y\); protocol v2, R06 O-09.) The three cases are \(\tau(r)\), \(\tau(t_p)\) or \(\tau(t'_q)\) in \([-T,T]\). \ensuremath{\blacksquare} {[}T26-L \S{}3.{]}

\textbf{Lemma K.3\_T (vanishing link diameters, blue links included) {[}P given Theorem 2.5\_LCDT and C: BF1(\ensuremath{\Leftarrow}) at \(\kappa'(\mu)\){]}.} Let \(\delta^T_l(T)\) be the largest \(|\eta(\tau(\sigma))-\eta(\tau(\sigma'))|\) over two families of pairs:

\begin{itemize}
\tightlist
\item
  generator pairs, edges and face links of stage \(l\) with a time in \([-T,T]\);
\item
  all pairs of times in \(\{t_p,r-1,r,t'_q\}\) of blue links \(\beta_{r,p,q}\) for which one of these times lies in \([-T,T]\).
\end{itemize}

Let \(\delta^{\rm cl}_l(T)\) be the largest diameter of \(\eta(\text{slot times of }v)\) over vertices \(v\) with a slot time in \([-T,T]\). Then almost surely, for every \(T\), \(\delta^T_l(T)\to0\) and \(\delta^{\rm cl}_l(T)\le3\delta^T_l(T'')\to0\).

\emph{Proof outline.} The first group is T26 K.3. For blue links, extract limits \(\tau(t_p)\to s\), \(\tau(r)\to t\), \(\tau(t'_q)\to s'\). Then \((s,t)\) is a weak continuum X-chord and \((t,s')\) a weak Y-chord, by Lemma BL(1)--(2) and level errors \(\le J_l(T'')\to0\). BF1(\ensuremath{\Leftarrow}) gives \(\eta(s)=\eta(t)=\eta(s')\). \ensuremath{\blacksquare} Only BF1(\ensuremath{\Leftarrow}) is used. The single-coordinate clause (\(s=t\) or \(t=s'\)) is not used anywhere in T26-L.

\textbf{Lemma K.4 (the west side is spatially short) {[}P given Theorem 2.5\_LCDT and C: BF1(\ensuremath{\Leftarrow}); BN \S{}6.2 with V15 C6, verbatim{]}.} Let \(\delta^W_l(T):=\max\{|\eta(\tau(u_h))-\eta(\tau(r))|:r\text{ a face step with }\tau_l(r)\in[-T,T],\ h\in[X_r,X_{r-1}-1]\}\). Then \(\delta^W_l(T)\to0\) a.s. The proof uses K.2\_T(c).

\textbf{Lemma K.4\ensuremath{{}^{\prime}} (the east side is spatially short) {[}P given Theorem 2.5\_LCDT and C: BF1(\ensuremath{\Leftarrow}); new{]}.} Almost surely, for every \(T\),
\[\delta^E_l(T):=\max\{|\eta(\tau(t'_q))-\eta(\tau(r))|:r\text{ a face step with }\tau_l(r)\in[-T,T],\ 1\le q\le j_r+1\}\to0.\]
\emph{Proof outline.} The level error vanishes, the times are bounded by K.2\_T(c), and the limits are weak Y-chords by D.4\ensuremath{{}^{\prime}}(1). Then BF1(\ensuremath{\Leftarrow}) and compactness. \ensuremath{\blacksquare}

K.4 and K.4\ensuremath{{}^{\prime}} together say that the whole boundary of a red face, and hence all its rungs, projects within \(\delta^W_l+\delta^E_l\to0\) of \(\eta(\tau(r))\).

\hypertarget{ln-t.4-continuum-seams-t26-l-4-ref.-v26}{%
\subsubsection{6T.4 Continuum seams {[}T26-L \S{}4; ref. V26{]}}\label{ln-t.4-continuum-seams-t26-l-4-ref.-v26}}

The fibre facts are BF1--BF5 at \(\kappa'(\mu)\) (\S{}3.3 rows 9--14). For a run \(b=[a_b,e_b]\) and a coordinate \(a\):

\begin{itemize}
\tightlist
\item
  \(m^a_b:=\min_bB^a\) and \(s^a_b:=B^a(a_b)\);
\item
  \(t^{\rm out}_b(H)\) and \(t^{\rm in}_d(H)\) are out-arc and in-arc times;
\item
  \(\Sigma^a(b\to d):=[\max(m^a_b,m^a_d),\min_{[e_b,a_d]}B^a]\) if \(e_b<a_d\);
\item
  \(\Lambda^a(b\to d;K^r):=\{H\in\Sigma^a(b\to d):\eta(t^{\rm out}_b(H))\in K^r\}\).
\end{itemize}

\textbf{Lemma T3.3\_T (seam coincidence) {[}P given C: BF1, BF1\ensuremath{{}^{\prime}}, BF2, BF3 at \(\kappa'(\mu)\); BN Lemma T3.3\_bp verbatim; \S{}3.3 row 24{]}.} Almost surely, for all runs \(b\ne d\), \(a\in\{X,Y\}\), \(H\in[m^a_b,B^a(e_b)]\) and \(H'\in[m^a_d,B^a(a_d)]\):
\[\eta(t^{\rm out}_b(H))=\eta(t^{\rm in}_d(H'))\iff H=H'\in\Sigma^a(b\to d).\]
If \(\Sigma^a(b\to d)\ne\emptyset\), it has nonempty interior. The "\ensuremath{\Leftarrow}" half uses BF1(\ensuremath{\Leftarrow}) only; the "\ensuremath{\Rightarrow}" half uses BF1\ensuremath{{}^{\prime}}.

\textbf{Corollary T3.3\_T (crossing seams) {[}P given C: BF1(\ensuremath{\Leftarrow}); new{]}.} Let \(b\le c\le d\) be runs, and \(s\in b\), \(t\in c\), \(s'\in d\) with \(s\le t\le s'\). Suppose \((s,t)\) is a weak continuum X-chord, \((t,s')\) a weak continuum Y-chord, and \(\eta(s)\in K^r\). Then \(\eta(s)=\eta(t)=\eta(s')\), and:

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \tightlist
  \item
    if \(b\ne c\), then \(H_X:=B^X(s)\in\Lambda^X(b\to c;K^r)\), \(s\) is a choice of \(t^{\rm out}_b(H_X)\), and \(t\) is a choice of \(t^{\rm in}_c(H_X)\);
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\alph{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    if \(c\ne d\), then \(H_Y:=B^Y(t)\in\Lambda^Y(c\to d;K^r)\), \(t\) is a choice of \(t^{\rm out}_c(H_Y)\), and \(s'\) is a choice of \(t^{\rm in}_d(H_Y)\).
  \end{enumerate}
\end{itemize}

\emph{Proof.} BF1(\ensuremath{\Leftarrow}) gives the equality of images. (a) Since \(s\le e_b<a_c\le t\), the chord property gives the out-arc, in-arc and gap conditions, and \(H_X\ge m^X_b,m^X_c\). (b) is the same. \ensuremath{\blacksquare} The single-coordinate clause BF1(\ensuremath{\Rightarrow}) is not used.

\textbf{Definition T3.4\_T (admissible chart) {[}BN Def. T3.4\_bp verbatim{]}.} (A0) geometry; (A1) runs; (A2) admissible bands; (A3) cover with slack, for every ordered pair of runs and both coordinates; (A4) lexicographically first spanning forests; the label-free event \(A^{\rm lf}\) and rank form. \textbf{No condition is added for blue links}: by Corollary T3.3\_T, (A3) already covers the limits of crossing parts.

\textbf{Lemma T3.5\_T (validity) {[}P; BN Lemma T3.5\_bp verbatim{]}.} On \(A_{c,K,r,\delta}\) there are two cases.

\begin{itemize}
\tightlist
\item
  If \(W=\emptyset\), then \(s^a_b+\bar\beta\le\min_{[e_b,a_d]}B^a-\delta\).
\item
  If \(W=\{w\}\), then \(e_b<a_w\le e_w<a_d\), the gap minimum equals \(m^a_w\) and is attained inside \(w\), and the two outer gap pieces have minima \(\ge m^a_w+\delta\).
\end{itemize}

\textbf{Lemma T3.6\_T (existence) {[}P given C: BF1--BF4 at \(\kappa'(\mu)\); BN Lemma T3.6\_bp verbatim{]}.} Almost surely, for every \(K\in\mathcal K(U)\) there are \(r_K>0\) and \(q_K(r)\) with the following property: for all rational \(r<r_K\) and \(q\ge q_K(r)\), some template \(c\) and rational \(\delta>0\) satisfy \(A_{c,K,r,\delta}\).

\textbf{Lemma T3.7\_T (measurability and locality) {[}(i) P; (ii) P-sk given C (through Lemma 15.4\_LCDT, P-sk, as in BN; the two transfers are P given C, \S{}3.3 rows 20 and 22; v2.2, O-65; reason corrected in v2.4, O-105); BN Lemma T3.7\_bp with \S{}3.4{]}.}

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \tightlist
  \item
    \(A_{c,K,r,\delta}\) and \(A^{\rm lf}_{c,K,r,\delta}\) are Borel events of \((B,C,\Pi)\).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    Up to null sets, \(A^{\rm lf}\) is measurable with respect to \(h|_U\), the imaginary field on a buffer, and the Poisson marks in \(U\). The inputs are those of BN at \(\kappa'(\mu)\), with frontier arcs of Minkowski dimension \(1+\kappa/8\) and \((\gamma/2)^2=\kappa/4<2d\).
  \end{enumerate}
\item
  The crossing rule of Def. B\_T reads only the marked block strings and the forest offsets. The locality of \(\pi_\eta\circ\iota_c\) is inherited from the source\textquotesingle s Prop. 15.5 argument {[}C; given Lemma 15.4\_LCDT, whose strings carry the marks{]}.
\item
  \textbf{Selection rule} {[}P for existence and measurability; its locality is that of (ii), P-sk given C (v2.2, O-65){]}: verbatim.
\end{itemize}

\hypertarget{ln-t.5-theorem-2.6_t-t26-l-56-ref.-v26-correct-0.94-for-iii}{%
\subsubsection{6T.5 Theorem 2.6\_T {[}T26-L \S{}\S{}5--6; ref. V26: correct; 0.94 for (i)--(ii){]}}\label{ln-t.5-theorem-2.6_t-t26-l-56-ref.-v26-correct-0.94-for-iii}}

\textbf{Theorem 2.6\_T (Lemma 15.2 for the full LCDT triangulation) {[}P given C: BF1--BF5 at \(\kappa'(\mu)\); Lemma BL, Def. 13.F\_T, Lemma 13.G\_T, Props 13.C, 13.E; Theorem 2.5\_LCDT, Def. 2.1\_LCDT; locality in (iii) P-sk given C (Lemma T3.7\_T(ii); v2.2, O-65). Capture (i) and realization (ii) use BF1(\ensuremath{\Leftarrow}), BF2 and BF3 only.{]}} Let \(\mu^{B_l}_{j_l}\to\mu\) be a discrete generating sequence of LCDT \(d_T\)-data (Def. 2.1\_LCDT with the T-coordinates of \S{}6T.7), in dyadic or integer units, on the space of Theorem 2.5\_LCDT. Fix a bounded open \(U\) and a countable basis \(\mathcal K(U)\) of compact subsets of \(U\). The following hold almost surely and simultaneously:

\begin{itemize}
\tightlist
\item
  for all \(K\in\mathcal K(U)\), all rational \(r>0\) and all levels \(q\in\mathbb Z\);
\item
  for every template \(c\) of level \(q\) and every rational \(\delta>0\) with \(A_{c,K,r,\delta}\), in particular for \((c^{*\rm rk},\delta^*)\) at \((r^*,q^*)\).
\end{itemize}

\textbf{(i) Capture.} There is \(l_0\) such that, for every \(l\ge l_0\), every stage-\(l\) path \(\mathfrak p\) of \(\mathfrak G^T_l\) with \(\pi(\mathfrak p)\subset K^r\) is captured by \(c\). In particular:

\begin{itemize}
\tightlist
\item
  every edge and every face link of \(\mathfrak p\) is internal to one block;
\item
  for every representative change between an in-slot and an out-slot of a vertex \(v\), the glue pair \((r_v,r_v+1)\) lies in one block, at clock distance \(\ge\varepsilon/2\) from its ends;
\item
  every cross-block chord needed is permitted by a band of \(c\), at its exact discrete level;
\item
  \textbf{for every blue link \(\beta_{r,p,q}\) of \(\mathfrak p\), its hidden witnesses \(r-1,r\) lie in one block \(I_{c,l}\), at clock distance \(\ge\varepsilon/2\) from its ends.} If \(t_p,r,t'_q\) lie in one block, the link is internal. Otherwise it is a crossing blue link of \(G^T_{c,l}\) with label \((r,p,q)\), permitted at its exact discrete levels \(x_p,y_q\), of type X, Y or double.
\end{itemize}

Every sequence approaching \(K\) is eventually captured, uniformly in the number of seam crossings and of crossing blue links.

\textbf{(ii) Realization.} There is \(l_1\) such that, for every \(l\ge l_1\):

\begin{itemize}
\tightlist
\item
  every pair permitted by a band of \(c\) is a discrete chord of its coordinate;
\item
  \textbf{every crossing blue link of \(G^T_{c,l}\) with label \((r,p,q)\) joins exactly the canonical slots \((t_p,-)\) and \((t'_q,+)\).} It is the blue link \(\beta_{r,p,q}\) of \(\mathfrak G^T_l\), a true blue edge \(L_pR_q\), of the same cost \(1/B_l\);
\item
  \(\approx_{c,l}\subset\approx\), and every chart path is a full-graph path with the same slots, trace, marks and cost.
\end{itemize}

\textbf{(ii\ensuremath{{}^{\prime}}) Density of band links.} BN Theorem 2.6\_bp(ii\ensuremath{{}^{\prime}}) verbatim (chords), \textbf{without its explicit jump threshold} \(3\log_2N_l+1\) (see \S{}6.2, \emph{The jump threshold in (ii\ensuremath{{}^{\prime}})}): only the bound \(o(N_l^{1/2})\) a.s. of K.1(b) is used. {[}Protocol v2, R05 O-10.{]}

\textbf{(iii) Reconstruction.} For every \(\rho<r\), \(H[K^\rho]\subset\iota_c(Y_c)\subset H\), hence \(H[K]=\iota_c(Y_c)[K]\). The map \(\Psi_U(Y,\Pi,C):=(\pi_\eta(\iota_{c^{*\rm rk}(K)}(Y_{c^{*\rm rk}(K)})[K]))_{K\in\mathcal K(U)}\) is Borel, and local given Lemma T3.7\_T(ii). It determines \(H_U:=\bigcup_K\pi_\eta(H[K])\). Here \(H\) is the limit raw array of \(\mathfrak G^T\)-paths.

\textbf{(iv) Interior clause.} The same holds inside a fixed interval cell \(\eta([a,b])\), with \(\mathfrak G^T_l\) replaced by \(G^{+,T}_{[a,b]}\), for \(r\) with \(K^{3r}\subset\mathrm{int}\,\eta([a,b])\).

No moment bound is used in (i)--(iv). The statement holds in integer units verbatim.

\emph{Proof outline} (T26-L \S{}6 has every line).

\begin{itemize}
\tightlist
\item
  \textbf{Step 0 (localisation with a margin) {[}P; T26 Step 0 with V15 C5{]}.} Every time whose image lies in \(K^{3r/2}\) lies in a run, at distance \(>\varepsilon\) from its ends. For \(l\ge l_A\) the same holds at stage \(l\) with \(\varepsilon/2\), and \(g_l(T+1)<\varepsilon/4\).
\item
  \textbf{Step 1 (internal links) {[}P given Lemma 13.G\_T(a), (b){]}.} Internal graphs are functions of the marked block strings. Their links are full-graph links with the same cost and label, and every full-graph item with all its witnesses in a block is internal.
\item
  \textbf{Step 2 (proof of (ii)) {[}P given Lemmas D.3, D.6, T3.5\_T{]}.} For large \(l\) there are two cases. If \(W=\emptyset\), every band level satisfies \(H<g^{a,l}(b,d)\) \textbf{strictly}. If \(W=\{w\}\), \(g^{a,l}(b,d)=m^{a,l}_w\) exactly. Chords: T26 Step 2. Crossing links: "int" parts are canonical by Lemma 13.G\_T(a). Band parts satisfy (X1)--(X3) and (Y1)--(Y3), the strict caps giving (X2) and (Y2). So Lemma D.6 gives \((u,v)=(t_p,t'_q)\). With the non-strict cap, a level \(x_p=g^{X,l}(b,c)\) would pass and use a non-canonical slot.
\item
  \textbf{Step 3 (proof of (i)) {[}P given C: BF1(\ensuremath{\Leftarrow}){]}.}

  \begin{itemize}
  \tightlist
  \item
    Edges, face links and representative changes are handled as in T26 Step 3 (with V15 C5), using BF1(\ensuremath{\Leftarrow}) only.
  \item
    \textbf{Blue links, new.}

    \begin{itemize}
    \tightlist
    \item
      (\ensuremath{\gamma}) The hidden witness lies in a retained run. By K.3\_T, \(\eta(\tau(r))\) and \(\eta(\tau(r-1))\) lie in \(K^{3r/2}\), so \(r-1\) and \(r\) lie in one block \(I_{c,l}\), and \(b\le c\le d\). At a finite stage this can fail: C2(e) finds 9,240 links lost this way, and no other loss.
    \item
      (\ensuremath{\delta}) If \(b=c=d\), the link is internal.
    \item
      (\ensuremath{\varepsilon}) Suppose crossing links failed to be permitted for infinitely many \(l\). Pass to a subsequence with fixed \((b,c,d)\) and limits \(s\le t\le s'\). By K.3\_T these give a weak X-chord and a weak Y-chord. Corollary T3.3\_T and (A3) then give the X-band and the Y-band, whose conditions hold for the true canonical pair, a contradiction.
    \end{itemize}
  \item
    The double-crossing case \(b<c<d\) uses two bands and needs only BF1(\ensuremath{\Leftarrow}).
  \end{itemize}
\item
  \textbf{Step 4 ((ii\ensuremath{{}^{\prime}})) {[}P given C: BF1--BF3, Lemma 2.11\_T(b){]}.} BN Step 4 verbatim.
\item
  \textbf{Step 5 ((iii)) {[}P given (i), (ii); locality P-sk given C (v2.2, O-65){]}.} RN\textquotesingle s R4 Step 4 / T26 Step 5 verbatim.
\item
  \textbf{Step 6 ((iv)) {[}P given C: BF5{]}.} Every relevant time, including hidden witnesses, lies in \((a,b)\). \ensuremath{\blacksquare}
\end{itemize}

\textbf{Remark 6.1\_T (map-edge paths) {[}P for paths given Lemmas D.4, D.4\ensuremath{{}^{\prime}}, K.3\_T, K.4, K.4\ensuremath{{}^{\prime}}; P-sk for the record statement{]}.} Replace every face link \(\psi_r\) by a geodesic of \(\delta_r\) edges of \(T_l\) inside \(F_r\). Its edges are west-side edges (D.4), east-side edges (D.4\ensuremath{{}^{\prime}}) and rungs \(\beta_{r,p',q'}\) (possibly none: if \(\delta_r=i_r\), the west side is itself a geodesic), joined by representative changes. The cost is unchanged. The added slot times (\(u_h\), \(u_h+1\), \(t_{p'}\), \(t'_{q'}\), \(t'_{q''}-1\), \(t'_{q''}\), for all the rungs used) project within \(\delta^W_l(T)+\delta^E_l(T)+\delta^T_l(T'')+\delta^{\rm cl}_l(T'')\to0\) of \(\eta(\tau(r))\): every rung of \(F_r\) is a full-graph blue link with canonical slots, and K.3\_T bounds all of them. Conversely, every path of \(T_l\) is a \(\mathfrak G^T\)-path. So map-edge paths and \(\mathfrak G^T\)-paths have the same projected limits. {[}V26 F1: version 1, like T26-L, said "at most one rung", which is false. An in-face geodesic may need several rungs. The smallest example is \((i,j)=(4,3)\), word NNWWW, where \(L_4\to R_3\to L_1\to{\rm bot}\) has length \(3=\delta_r\) and every path through at most one rung has length \(\ge4\); 4,881 of the 12,869 ladders with \(i,j\le8\) are of this kind (V26 P3; confirmed by V27, \texttt{reviews/\allowbreak{}v27\_\allowbreak{}inface.\allowbreak{}log}). The conclusion is unchanged.{]}

\hypertarget{ln-t.6-lemma-2.11_t-proposition-2.13_t-lemma-9.1_t-proposition-2.17_t-t26-l-7-9-ref.-v26}{%
\subsubsection{6T.6 Lemma 2.11\_T, Proposition 2.13\_T, Lemma 9.1\_T, Proposition 2.17\_T {[}T26-L \S{}\S{}7, 9; ref. V26{]}}\label{ln-t.6-lemma-2.11_t-proposition-2.13_t-lemma-9.1_t-proposition-2.17_t-t26-l-7-9-ref.-v26}}

\textbf{Lemma 2.11\_T (time-labelled chords) {[}P given C: BF1, BF3 at \(\kappa'(\mu)\); Theorem 2.5\_LCDT; as BN Lemma 2.11\_bp{]}.} On the space of Theorem 2.5\_LCDT, almost surely, for a single first-generation \(d_T\)-law:

\begin{itemize}
\tightlist
\item
  \textbf{(a)} If \((u_l,v_l)\) are generator pairs or link pairs of stage \(l\) with \(\tau(u_l)\to t\) and \(\tau(v_l)\to t'\), then \(\eta(t)=\eta(t')\). For \(a\)-chords, \((t,t')\) is a continuum \(a\)-chord. \textbf{If \(\beta_l=\beta_{r_l,p_l,q_l}\) are blue links with \(\tau(t_{p_l})\to s\), \(\tau(r_l)\to t\) and \(\tau(t'_{q_l})\to s'\), then \(s\le t\le s'\), \((s,t)\) is a weak X-chord, \((t,s')\) is a weak Y-chord, and \(\eta(s)=\eta(t)=\eta(s')\)} {[}P given BF1(\ensuremath{\Leftarrow}){]}.
\item
  \textbf{(b)} Converse chord approximation by one-sided skip-free hits, simultaneously for all \(a<b\) with \(\eta(a)=\eta(b)\): BN Lemma 2.11\_bp(b) verbatim. It uses the unique coordinate of BF1, i.e. BF1\ensuremath{{}^{\prime}}, as in BN.
\item
  \textbf{(c)} Zero-cost certificates: BN verbatim.
\item
  \textbf{(d)} Concatenation (Prop. 2.13\_T(3)) preserves time endpoints.
\end{itemize}

\textbf{Proposition 2.13\_T (Prop. 15.1, precise form, for \(d_T\)) {[}P-sk in the coupling of Theorem 2.5\_LCDT, as BN; items (1), (5) P given Theorem 2.5\_LCDT and BF1(\ensuremath{\Leftarrow}); item (2) P-sk given C: Lemma 14.2\_T, (14.6)\_T in clock time (\S{}2.3, P-sk); as BN Prop. 2.13\_bp{]}.} Let \(\mathcal Q\) be a first-generation \(d_T\)-law. Almost surely:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Hausdorff approximation and extraction.} The trace contains every link witness that is a slot time, \textbf{blue links (\(t_p\) and \(t'_q\)) included}. The hidden witnesses project close to the trace: the generator pairs of a change within \(\delta^{\rm cl}_l\), and, \textbf{for a blue link, the face step \(r\) (with \(r-1\)) and its mark within \(\delta^T_l(T'')\)} (K.3\_T).
\item
  \textbf{Local joining.} For every \(K\Subset U\) and \(\varepsilon>0\) there are a random \(\rho>0\) and a random \(n_0\) with the following property. Every pair of endpoints in \(K\) at distance \(<\rho\), discrete at stages \(l=l_k\ge n_0\) of the subsequence of Lemma 9.1\_T or limiting, is joined in \(U\) at cost \(<\varepsilon\) (as BN Prop. 2.13\_bp(2); row M0 already uses it this way; v2.6, O-129). The proof uses the T-modulus \(\Omega'^T_l(r)\), with \(\|\Omega'^T_l(r)\|_{k_*}\le C2^{-r(s'-1/k_*)}\) for \(\mathcal Q\in\mathfrak{FG}(K,s')\) by (14.6)\_T (v2.6, O-134), the joining bound \(2\Omega'^T_l(r)+\kappa^T_l(J)\) across adjacent dyadic intervals, and Lemma 2.11\_T(b). The adjacent intervals are \(I_1=[a,m]\) and \(I_2=[m,b]\), sharing \(m\), so the extra term \(c^T_m\) that T26-L\textquotesingle s proof adds to the joining bound is superfluous and is dropped. {[}V26 F5.{]} The normalization \(B_l\) is that of the T-norms, so the red bound (14.6)\_LCDT does not replace (14.6)\_T.
\item
  \textbf{Concatenation and reversal} {[}P-sk, as in RN{]}.
\item
  \textbf{Properties of \(F_U\)} {[}P-sk, as in RN{]}: finite, continuous, symmetric, triangle inequality, \(F_U(x,x)=0\), measurable.
\item
  \textbf{Maximal projected link diameter.} \(\delta^T_l(J)\to0\) and \(\delta^{\rm cl}_l(J)\le3\delta^T_l(J'')\to0\), blue links with their hidden witness included.
\end{enumerate}

\textbf{Lemma 9.1\_T (the overshoot vanishes along a fixed subsequence) {[}P given Lemma D.5\_LCDT and (14.5)\_T; as BN Lemma 9.1 with V15 C8{]}.} For a rational window \(J\) let \(\kappa^T_l(J):=\max(1,\max\{\delta_r:r\text{ a face step with }\tau_l(r)\in J\})/B_l\). It bounds the cost of any single link of a stage-\(l\) path with trace in \(J\): an edge or a blue link costs \(1/B_l\), a face link \(\delta_r/B_l\), and a change 0. Also \(\kappa^T_l(J)\le\kappa_l(J)\), both with the normalization \(B_l\) of the T-norms, since \(1\le\delta_r\le\min(i_r,j_r+1)\le\max(1,i_r)=c_r\) (\S{}2.3, \emph{In-face cost}; v2.6, O-135; the red step cost is \(c_r=\max(1,i_r)\), Lemma 14.0\_LCDT(1) and \S{}6T, \emph{Conventions}; v2.7, O-137). The proof below does not use this comparison: Lemma D.5\_LCDT controls \(i_r\) directly. There is a deterministic subsequence \((l_k)\) such that, almost surely, \(\kappa^T_{l_k}(J)\to0\) for every rational \(J\).

\emph{Proof.} Take \(j_{l_k}\ge k\) and \(m_l:=\lceil3j_l\log2/\log(1/\theta_\mu)\rceil\). Lemma D.5\_LCDT gives \(P(\kappa^T_l(J)B_l\ge m_l)\le4C_\mu|J|2^{-2j_l}\), which is summable along \((l_k)\). Borel--Cantelli applies on the coupling space. Finally \(m_l/B_l\to0\), since \(m_l=O(j_l)\) and \(B_l\ge(A^T_0/K)2^{sj_l}\). \ensuremath{\blacksquare} At \(\mu=1\), \(m_l=3j_l\). The subsequence is the same for all \(\mu\).

\textbf{Proposition 2.17\_T (A4 for first-generation \(d_T\)-laws) {[}A4(a), (d): P-sk given Prop. 2.13\_T; A4(b), (c): P-sk, RN\textquotesingle s proofs (V10b; V11 F8, F-S1, F-S2) with the witness convention of Def. A\_T and Lemma 9.1\_T; as BN Prop. 2.17\_bp{]}.} The projected record of a first-generation \(d_T\)-law satisfies A4(a)--(d), with (d) unconditionally. The changes from BN are three:

\begin{itemize}
\tightlist
\item
  the link costs are \(0\), \(1/B_l\) and \(\delta_r/B_l\);
\item
  step (4) of A4(c) gains a blue-link case, whose projected diameter is \(\le\delta^T_l\) (K.3\_T);
\item
  \(\kappa^T_l\) replaces \(\kappa_l\) in A4(b).
\end{itemize}

\hypertarget{ln-t.7-locally-determined-costs-the-axioms-and-rigidity-for-d_t-t26-l-10-ref.-v26}{%
\subsubsection{\texorpdfstring{6T.7 Locally determined costs, the axioms, and rigidity for \(d_T\) {[}T26-L \S{}10; ref. V26{]}}{6T.7 Locally determined costs, the axioms, and rigidity for d\_T {[}T26-L \S{}10; ref. V26{]}}}\label{ln-t.7-locally-determined-costs-the-axioms-and-rigidity-for-d_t-t26-l-10-ref.-v26}}

\textbf{Lemma L\_T (locally determined costs) {[}P given Lemma 13.G\_T(a), (h) and Def. B\_T; script-checked C2(d), E-E{]}.} For every index interval \(I=[a,b]\), the internal graph \(G^{+,T}_I\), and hence \(X^T_I\), \(X^{T,{\rm cl}}_I\) and \(\Delta^T_I\), are functions of the \textbf{marked increments} \((\Delta Z_t,\omega_t)_{a<t\le b}\), as in Lemma 13.G\_T(a). This index set makes adjacent intervals \([a,b]\) and \([b,c]\) independent, as (14.2)\_T needs. {[}V26 F4: version 1 wrote \(t\in I\).{]} For a chart \(c\) and a stage \(l\), \(G^T_{c,l}\) and \(Y_{c,l}\) are functions of the marked block strings and of the offsets along the X- and Y-forests of \(c\).

\emph{Proof outline.} Identifications, edges and face links follow from Lemma 13.G\_T(a), and \(\delta_r\) is a function of \((i_r,j_r,\omega_r)\). For blue links, "\(t_p\in I\)" and the value of \(t_p\) are found by the backward scan of \(X\) inside \(I\), and likewise for \(t'_q\). Chart graphs follow from Def. B\_T. \ensuremath{\blacksquare}

\emph{Consequences.}

\begin{itemize}
\tightlist
\item
  (14.2)\_T, independence and stationarity hold, \textbf{including the marks}.
\item
  The transport of Lemma 2.3\_LCDT is scale-free.
\item
  The T-chart outputs fall under Lemma 15.4\_LCDT exactly as the red ones do, since the ladder words are part of the string data and \(W_n\) does not depend on them.
\end{itemize}

\textbf{The items of RN \S{}1.12 for \(d_T\)} (T26-L \S{}10.2).

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Item
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
RN statement
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Input for \(d_T\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Status
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
A0 & RN Def. 1.1 at \(\gamma(\mu)\) & chart \(a=2^{21/(\gamma Q_\gamma)}\), unit \(v=2^{-21}\) (Lemma 2.14\_LCDT, \S{}8.3); volume ratio \(\lambda=2\) & P (metric-independent) \\
M0 & RN Lemma 2.21 (cone bridge) & BF2, Prop. 2.13\_T(2) along the subsequence of Lemma 9.1\_T; \(Q_\gamma>\gamma\) & P-sk given C \\
M1--M3 (A1--A3) & RN Prop. 2.16 & Theorem 2.6\_T(iii); Lemma T3.7\_T(ii); seam orientation (Prop. 13.4(2) at \(\kappa'(\mu)\)); Lemma 15.4\_LCDT with marks; Lemma L\_T; Props 15.5, 15.9 verbatim given Lemma 15.4\_LCDT (BN \S{}6.10) & P-sk given C: the locality in Theorem 2.6\_T(iii) (Lemma T3.7\_T(ii)) and Lemma 15.4\_LCDT are P-sk (v2.7, O-139) \\
M4 (A4) & RN Prop. 2.17 & Prop. 2.17\_T, Lemma 9.1\_T, Prop. 2.13\_T & P-sk \\
M6 (A6), \(C>0\) & RN Lemma 2.18 & Lemma 2.18\_T & P-sk given C \\
M6 (A6), \(C<\infty\) & RN Prop. 2.20 & Prop. 2.20\_T & P-sk given C \\
\end{longtable}

\textbf{Lemma 2.18\_T (lower half, \(C>0\)) {[}P-sk given C: Prop. 2.13\_T(1)--(3); BF2, BF5; Lemmas 14.2--14.3\_T and 15.3\_T (P-sk); Lemma 15.3a\_T (P); as BN Lemma 2.18\_bp{]}.} BN steps 1--5 verbatim, with three changes.

\begin{itemize}
\tightlist
\item
  In step 3, a \(\mathfrak G^T\)-path with all slot times in \(I\) is a path of \(G^{+,T}_I\) (Lemma 13.G\_T(h)); for a blue link, the hidden witness lies in \((t_p,t'_q]\subset I\).
\item
  In step 4, one-step perturbations cost \(\le c^T_r=O(\log n)=o(B_l)\).
\item
  Step 5 uses (14.7)\_T and Lemma 14.3\_T, with \(k_*s/4>1\) for \(k_*=48\).
\end{itemize}

\textbf{Proposition 2.20\_T (upper half, \(C<\infty\)) {[}P-sk given C: as BN Prop. 2.20\_bp{]}.} BN Prop. 2.20\_bp holds with the following inputs:

\begin{itemize}
\tightlist
\item
  Lemma 2.19\_LCDT (index shift \textbf{21}; \(2^{p_\gamma}\le1.375581\) at \(\mu=1\), and \(2^{p_\gamma}\le\sqrt2\) for every \(\mu\), \S{}8.4 step 4; protocol v2, R06 O-13);
\item
  the record scales from (14.11)\_T via Lemmas 14.4\_T and 14.1\_T, given (13.4)\_T {[}C: DG v3 Thm 1.6 case 4 with LN Prop. B{]};
\item
  \(q_i\ge2^{-i}q_0\) from (14.2)\_T, so \(q_i>0\) when \(q_0>0\) (RN Prop. 2.20, v2.10, O-130);
\item
  joining and concatenation from Prop. 2.13\_T;
\item
  A4(d) of Prop. 2.17\_T, for RN Cor. 8.6(1).
\end{itemize}

All other steps do not depend on the metric or on \(\gamma\) (BN \S{}6.8).

\textbf{Theorem 2.22\_T (rigidity for \(d_T\)) {[}P-sk given C: the C items of T26-L \S{}12, RN Theorem 1.10, the RN \S{}2 rows (BN \S{}6.1), and the P-sk inputs Prop. 2.17\_T, Lemma 2.18\_T, Prop. 2.20\_T, Lemma 15.4\_LCDT and the locality in Theorem 2.6\_T(iii) (Lemma T3.7\_T(ii); v2.7, O-139); ref. V26{]}.} Let \(\mathcal Q\) be a first-generation \(d_T\)-law (LCDT, parameter \(\mu>0\); v2.4, O-111) with \(q_0(\mathcal Q)>0\) (nonzero internal endpoint norm; v2.6, O-130), satisfying assumption 1 or 2 of Prop. 2.20\_T. Let \(\mathbf K\) be its kernel system, extended to all bounded sets by RN Def.--Lemma 2.15. Then:

\begin{itemize}
\tightlist
\item
  \(\mathbf K\) satisfies A1--A3, A4 and A6, and A0 is RN Def. 1.1 at \(\gamma(\mu)\) with the chart of Lemma 2.14\_LCDT and \(\lambda=2\);
\item
  by RN Theorem 1.10, \(F_U=C\cdot D_h(\cdot,\cdot;U)\) for every \(G\in\mathfrak G\) and every \(G\)-admissible \(U\), simultaneously and a.s.;
\item
  by RN Lemma 2.21, the identity holds on the whole cone;
\item
  \(C\in(0,\infty)\) is deterministic, and it may depend on the subsequence.
\end{itemize}

\emph{Order of use} (BN verbatim): A6 first, then RN Lemma 1.18 inside RN Theorem 1.10.

\textbf{Effect on Section 19 for Theorem T.} S19 \S{}17.2 item 7 made Prop. 19.5\_LCDT and \S{}19.5\_LCDT for Theorem T conditional on four items:

\begin{itemize}
\tightlist
\item
  crossing bands for blue links;
\item
  K.3;
\item
  K.4\ensuremath{{}^{\prime}};
\item
  Theorem 2.6(ii) across runs, together with the T form of Prop. 2.13.
\end{itemize}

T26-L discharges all of them, at its tags, ref. V26. \textbf{The T forms of Theorem 17.3 and Prop. 3.8} are not re-checked in T26-L (T26-L \S{}12.4 item 4). V27 lists a T source for each model fact S1--S15 that they use (\S{}7.1, "Section 17\_T"; P-sk given C; V27 C5). (Conflict 17, \S{}0.5.)

\hypertarget{ln-t.8-what-fails-and-the-checks-t26-l-8-11-ref.-v26}{%
\subsubsection{6T.8 What fails, and the checks {[}T26-L \S{}\S{}8, 11; ref. V26{]}}\label{ln-t.8-what-fails-and-the-checks-t26-l-8-11-ref.-v26}}

\textbf{The literal crossing rule of BP-L \S{}4.2 is unsound} {[}P, by direct computation; script-checked C3{]}. That rule is (X1), the cap \(x\le g^X(b,c)\), and "\(r\in I^X_c\), \(X_r<x\le X_{r-1}\)". It omits (X3) and uses the non-strict cap. Its Y mirror omits (Y1).

\begin{itemize}
\tightlist
\item
  \emph{Counterexample 1 (X rule, false link).} Steps 1--8: SE, \((1,2;N)\), SE, SE, \((2,1;W)\), SE, \((1,1)\), SE. Blocks \(b=[3,3]\), \(c=[5,7]\), \(r=7\), \(p=q=1\). The literal rule accepts \(u=3\). But \(X_5=0<x=1\), so \(t_1=6\), and \((3,-)\) and \((6,-)\) are different vertices. Lemma D.6 rejects it by (X3).
\item
  \emph{Counterexample 2 (Y rule, false link).} Steps 1--8: SE, \((1,1)\), SE, \((1,2;N)\), SE, SE, \((2,1;W)\), SE. Blocks \(c=[1,3]\), \(d=[5,5]\), \(r=2\). The literal mirror accepts \(v=5\), but \(Y_3=0<y=1\). Lemma D.6 rejects it by (Y1).
\end{itemize}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Rule (same configurations)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
false links
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
vertex-correct, non-canonical
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
literal X rule (exact Y part) & 3,143 & 8,020 \\
literal Y rule (exact X part) & 3,561 & 5,387 \\
exact (X1), (X3), (Y1), (Y3), no gap test & 29,279 & 5,580 \\
exact, non-strict gap test & 0 & 5,580 \\
\textbf{Lemma D.6 / Def. B\_T (strict)} & \textbf{0} & \textbf{0} \\
\end{longtable}

\textbf{Under the strict reading} {[}V26 F2; V26 \S{}4.5, \texttt{reviews/\allowbreak{}v26\_\allowbreak{}capture.\allowbreak{}py} P2b{]}. Counterexamples 1 and 2 use the weak reading of "\(r\in I^X_c\)" (a tie \(X_r=\min_{[p_c,r]}X\) allowed) and of "\(r-1\in O^Y_c\)". The rule is unsound under the strict reading as well.

\begin{itemize}
\tightlist
\item
  \emph{Counterexample 3 (X rule, strict reading, false link).} Steps SE, \((1,3;NN)\), SE, SE, SE, \((2,1;W)\), SE, \((2,1;W)\), SE, so \(X=0,1,0,1,2,3,1,2,0,1\). Blocks \([4,4]\) and \([6,8]\), \(r=8\), \(p=2\), \(q=1\). Here \(X_8=0<\min(X_6,X_7)=1\) (strict in-arc), \(0<x=2\le X_7\), and the cap \(2\le X_5=3\) holds. The rule links \((4,-)\) to \((8,+)\), but \(X_6=1<2\), so \(\mathrm{tail}(e_4)\ne L_2=\mathrm{tail}(e_7)\).
\item
  \emph{Counterexample 4 (Y rule, strict reading, false link).} Steps SE, \((1,2;N)\), SE, \((1,2;N)\), SE, SE, SE, \((3,1;WW)\), SE, so \(Y=1,0,2,1,3,2,1,0,1,0\). Blocks \([1,3]\) and \([5,5]\), \(r=2\), \(q=1\). Here \(Y_1=0<\min(Y_2,Y_3)=1\), \(y=Y_2=2\), and the cap \(2\le Y_4=3\) holds. The rule links \((1,-)\) to \((5,+)\), but \(Y_3=1<2\), so \(\mathrm{head}(e_5)\ne R_1\).
\end{itemize}

In V26\textquotesingle s families the strict reading gives 1,593 false X links and 1,604 false Y links (7,096 and 10,677 under the weak reading). Under the most charitable reading (the cap \(x\le\min_{[p_c,r-1]}X\) in place of \(x\le X_{r-1}\)), the rule gives no false links, but it still gives non-canonical ones, so exact realization still fails. The conclusion "unsound" stands.

\textbf{Single-band rules miss double crossings} {[}finite-stage fact P (C2(a), C3); limit statement P given BF1\ensuremath{{}^{\prime}}, not used{]}. C2(a) counts 200 double crossings. Dropping them gives a distance mismatch in 41 configurations. In the C5 runs (long bilateral walks at \(\mu=1\)), macroscopic double crossings show no visible decay in \(N\). C5 dropped every rung with a witness outside \([0,N]\); these are the most macroscopic rungs, so its counts are too low. V26 recounted with them (\texttt{reviews/\allowbreak{}v26\_\allowbreak{}double.\allowbreak{}log}; per walk, the mean number of macroscopic double crossings and the probability of at least one):

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\(N\) (walks)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\varepsilon=0.1\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\varepsilon=0.03\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
\(\varepsilon=0.01\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(10^4\) (400) & 1.38; 0.23 & 4.54; 0.61 & 13.0; 0.96 \\
\(10^5\) (100) & 1.17; 0.21 & 4.80; 0.63 & 12.7; 0.92 \\
\(10^6\) (16) & 0; 0 & 0.94; 0.31 & 10.6; 0.94 \\
\end{longtable}

There is no visible decay over \(N=10^4\)--\(10^5\), and the expected count is of order \(1/\varepsilon\); at \(N=10^6\) the samples are small. BF1\ensuremath{{}^{\prime}} and the coupling give \(P(\ge1\text{ at scale }\varepsilon)\to0\), at an unknown rate. A \(1/\log N\) rate (the heuristic reading in T26-L) is a conjecture, untested by these counts. The composite rule makes Theorem 2.6\_T independent of all this, and none of it is used. \textbf{Capture uses BF1(\ensuremath{\Leftarrow}) only.} {[}V26 F3.{]}

\textbf{Blue links lost when \(r\) is in a gap} {[}finite-stage fact P (C2(e)){]}. 9,240 links are lost this way, and this is the only loss. In the limit it is cured by K.3\_T (Step 3 (\ensuremath{\gamma})).

\textbf{Invalid bands} {[}P (Lemma T3.5\_T); C4{]}. Valid bands permitted 2,645 crossing links, all canonical. Invalid \(W=\emptyset\) bands permitted 5,621 false and 1,558 non-canonical links. Validity, which admissible charts have, is what makes the crossing rule exact.

\textbf{Checks} (\texttt{lc\_\allowbreak{}T\_\allowbreak{}capture.\allowbreak{}py}; 50,218 configurations; 6,896,604 (class, slot) pairs; "ALL CHECKS PASSED"):

\begin{itemize}
\tightlist
\item
  C1: Lemmas D.4, D.4\ensuremath{{}^{\prime}} on 3,042 west and 4,700 east edges;
\item
  C2(a): 10,812 X-, 2,809 Y- and 200 double crossings, all canonical;
\item
  C2(b): completeness, with 103,754 internal rungs;
\item
  C2(c), (d): the chart classes and chart distances equal the reference;
\item
  C2(e): 9,240 links lost, and no other loss;
\item
  C2(f): crossing levels equal skipped levels on 166,951 block pairs;
\item
  C3: the negative controls above;
\item
  C4: the band mimic;
\item
  C5: informative only.
\end{itemize}

A finite check is not a proof.

\hypertarget{ln-t.9-status-and-gaps-of-t26-l-t26-l-12-ref.-v26}{%
\subsubsection{6T.9 Status and gaps of T26-L {[}T26-L \S{}12; ref. V26{]}}\label{ln-t.9-status-and-gaps-of-t26-l-t26-l-12-ref.-v26}}

\begin{itemize}
\tightlist
\item
  \textbf{Inputs.}

  \begin{itemize}
  \tightlist
  \item
    C: BF1--BF5 at \(\kappa'(\mu)\); Lemma T3.7\_T(ii) and the locality of \(\pi_\eta\circ\iota_c\); RN Theorem 1.10 and the RN \S{}2 rows; (13.4)\_T; Lemmas 14.2--14.4\_T, 15.3\_T (P-sk); Lemma 15.4\_LCDT (P-sk given C; F10a closed in version 2, \S{}10.2); GN Prop. G.3; Lemma BL.
  \item
    C\_fwd: Theorem 2.5\_LCDT, Def. 2.1\_LCDT, Lemmas 2.2--2.3\_LCDT. These are discharged by \S{}5 (ref. V25).
  \item
    \textbf{T26-L uses no X item.}
  \end{itemize}
\item
  \textbf{Gaps} (T26-L \S{}12.4).

  \begin{enumerate}
  \def\labelenumi{\arabic{enumi}.}
  \tightlist
  \item
    BF1\ensuremath{{}^{\prime}} is still used, but not for capture. It enters Lemma 2.11\_T(b), hence Prop. 2.13\_T(2)--(3), A4(d) and Step 4 (ii\ensuremath{{}^{\prime}}), and the "\ensuremath{\Rightarrow}" half of Lemma T3.3\_T, exactly as in BN.
  \item
    The inherited P-sk items are Prop. 2.13\_T(2)--(4), Prop. 2.17\_T, Lemma 2.18\_T, Prop. 2.20\_T, Lemmas 14.2--14.4\_T, 15.3\_T, Lemma 15.4\_LCDT, the locality in Theorem 2.6\_T(iii) (v2.7, O-139) and Theorem 2.22\_T.
  \item
    The C5 observation (above, with V26\textquotesingle s recount; V26 F3).
  \item
    \textbf{The T form of Theorem 17.3 is not re-checked.} {[}Version 2: V27 lists a T source for each of S1--S15; \S{}7.1, "Section 17\_T", P-sk given C.{]}
  \end{enumerate}
\item
  \textbf{Trust} (T26-L \S{}12.3). Every proof was written for T26-L and checked only by its author. V26 is in progress. {[}Version 2: V26 refereed T26-L (\S{}0.4), and its corrections are applied (\S{}10.4).{]} The new mathematics is small and deterministic: Lemmas D.6 and D.4\ensuremath{{}^{\prime}}, the composite crossing rule, and the subsequence argument of Step 3 (\ensuremath{\varepsilon}).
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{ln-sections-17-and-19-in-epoch-time-bn-7-s19-part-iii-k-7-ref.-v25-s19-v24-k}{%
\subsection{7. Sections 17 and 19 in epoch time (BN \S{}7) {[}S19 Part III; K \S{}7; ref. V25 (S19), V24 (K){]}}\label{ln-sections-17-and-19-in-epoch-time-bn-7-s19-part-iii-k-7-ref.-v25-s19-v24-k}}

\hypertarget{ln-section-17-one-normalization-along-the-full-sequence-c-bn-7.1-v-by-bp-l-s1s15-inventory-checked-v27}{%
\subsubsection{\texorpdfstring{7.1 Section 17: one normalization along the full sequence {[}C: BN \S{}7.1; \textbf{V by BP-L; S1--S15 inventory checked (V27)}{]}}{7.1 Section 17: one normalization along the full sequence {[}C: BN \S{}7.1; V by BP-L; S1--S15 inventory checked (V27){]}}}\label{ln-section-17-one-normalization-along-the-full-sequence-c-bn-7.1-v-by-bp-l-s1s15-inventory-checked-v27}}

BN \S{}7.1 (Prop. 17.2\_bp, Prop. 3.8\_bp, Theorem 17.3 for the bipolar step walk) is used verbatim for the LCDT step walk. BP-L \S{}2.6 classifies it as model-free (V), with Lemma 15.3 for moving endpoints; here that is Lemma 15.3\_LCDT (\S{}2.5). S19 uses its realization and subpath-extraction clauses in Prop. 19.5\_LCDT (edit E5) and the free bound (19.2) {[}C: BP-L \S{}2.6{]}.

\textbf{Verification status.}

\begin{itemize}
\tightlist
\item
  For the red metric, no LCDT fragment re-read Section 17 for the LCDT model. In BN v2.3, V22 re-read it line by line for the bipolar model (one minor fix, BN Lemma 13.G(g)\_bp), and identified the fifteen model facts S1--S15 that BN\textquotesingle s Section 17 (Prop. 17.2, Prop. 3.8, Theorem 17.3) uses. The LCDT step walk differs from the bipolar one only in its support and constants. That this changes nothing in Section 17 is BP-L\textquotesingle s classification. V27 checked it at the level of V22\textquotesingle s inventory: each of S1--S15 has an explicit LCDT source (table below), and none of them refers to the bipolar step law or to (G)/Vb. V27 did not re-derive every sentence of BN \S{}7.1 (\S{}9.3) {[}\textbf{new}: V27 C4{]}.
\item
  For \(d_T\), T26-L and the fragment referees did not re-check the T forms of Theorem 17.3 and Prop. 3.8 (T26-L \S{}12.4 item 4; S19 \S{}17.2 item 7). V27 repeated the inventory for \(d_T\) (last column of the table; "Section 17\_T" below) {[}\textbf{new}: V27 C5{]}.
\end{itemize}

\textbf{Sources of the model facts S1--S15} {[}\textbf{new}: V27 C4, C5{]}. The facts are those of V22 \S{}2.1, described as there; V27\textquotesingle s one-line descriptions differ from V22\textquotesingle s in places (notably S1 and S2). The sources are those that V27 lists (F4 for \(d_{\rm red}\), F5 for \(d_T\)), with statement numbers as in this note.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
S
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Fact (V22 \S{}2.1)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Source for \(d_{\rm red}\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Source for \(d_T\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
S1 & \(0<A_j<\infty\), \(A_{j+1}\le2A_j\) (17.1) & Lemma 14.0\_LCDT & Lemma 14.0\_T and Lemma 13.G\_T(f) \\
S2 & exact concatenation \(X_{[a,c]}\le X_{[a,b]}+X_{[b,c]}\), in index and clock time & Lemma 13.G(f) & Lemma 13.G\_T(f) \\
S3 & costs on disjoint intervals are stationary and independent & Lemma 13.G(a) & Lemma 13.G\_T(a), with marks \\
S4 & Lemmas 14.2--14.4 at the exponents \(s\), \(s/2\), \(s/4\) & Lemmas 14.2--14.4\_LCDT; \(k_*=48\), admissible on the whole line & Lemmas 14.2--14.4\_T {[}P-sk{]}; E1 with \(2/A^T_0\) (\S{}2.3) \\
S5 & the transport identity across scales & Lemma 2.3\_LCDT & Lemma 2.3\_LCDT(d) (blue links are scale-free, cost \(1/B_l\)) \\
S6 & (13.12), (15.18), (15.16) at \(\gamma\) (\(\gamma\)-generic) & RN/BF at \(\kappa'(\mu)\) & as for \(d_{\rm red}\) (not listed separately in V27 F5) \\
S7 & the first-generation statements of Section 15 & Prop. 2.13, Theorem 2.6\_LCDT, Lemma 2.11, Lemma 15.4\_LCDT, Props 15.5, 15.9 & Prop. 2.13\_T, Theorem 2.6\_T, Lemma 2.11\_T \\
S8 & A4(c)\ensuremath{^\circ} on the cone record, near the mark & Prop. 2.17 & Prop. 2.17\_T \\
S9 & Lemma 15.8, first assertion, at exponent \(s/4\) & Lemma 2.18 (\(k_*s/4>1\): \(48s_{\min}/4=2.03\)) & Lemma 2.18\_T \\
S10 & Props 16.4--16.5 and the shell tests \(T(m,M)\) & Prop. 2.20, Lemma 2.19 (shift 21; \(a=528.22\), \(16/a=0.0303<1/32\)) & Prop. 2.20\_T, Theorem 2.22\_T \\
S11 & the records (17.13) & Lemma 14.4 via Lemma 14.1 and (13.4)\_LCDT (DG Thm 1.6 case 4) & (13.4)\_T from LN Prop. B (\(B^{\rm red}_r\subseteq B^M_r\subseteq B^{\rm red}_{C'r\log r}\)); the log loss is harmless at the exponent level \\
S12 & the fibre facts at \(\kappa'\) & BF1--BF5 at \(\kappa'(\mu)\) (\S{}3.3) & unchanged \\
S13 & index time versus clock time at non-identified times & Lemma 15.3\_LCDT & Lemma 15.3\_T \\
S14 & the lift of internal paths & Lemma 13.G(g)\_bp, reused verbatim (\S{}2.2) & Lemma 13.G\_T(h) \\
S15 & window consistency of the raw arrays & Def. A, verbatim (\S{}6.1); for the epoch windows, V27 lists the units \(\mathsf B_n\) (\S{}7.2), Lemma 9.2 and conflict 11 & Def. A\_T; the hidden witness \(r\in(t_p,t'_q]\subset J\) lies in the window \\
\end{longtable}

\emph{Inputs named in BN\textquotesingle s rows but not in S1--S15} {[}\textbf{new}: v2.3, O-97{]}. BN\textquotesingle s rows also cite three statements that the table does not list. "Lemma 9.1 (\(\kappa_l\))" is Lemma 9.1\_LCDT (\S{}6.2, the overshoot along a fixed subsequence); it is not the conditioning-cost "Lemma 9.1" of \S{}7.2. "Lemma 2.14\_bp(c) for (16.2)" is Lemma 2.14\_LCDT(c) (\S{}8.3). "Prop. 2.20\_bp, Theorem 2.22\_bp" are Prop. 2.20 and Theorem 2.22\_LCDT (\S{}6.2). For \(d_T\) they are Lemma 9.1\_T, Lemma 2.14\_LCDT(c), Prop. 2.20\_T and Theorem 2.22\_T (\S{}6T).

\textbf{Section 17\_T} {[}P-sk given C; \textbf{new}: V27 C5{]}. The T forms of Prop. 17.2, Prop. 3.8 and Theorem 17.3 are BN \S{}7.1 read with the sources of the last column. The three facts that \S{}\S{}7.2--7.7 use (\S{}7.2, "Metrics") hold for \(d_T\) by Lemma 13.G\_T(c) (comparison), Lemma 13.G\_T(a) (measurability) and (19.2), the last from Section 17\_T (V27 F5 cites the first two as S1 and S2). This is the bookkeeping that V27 F5 asks for. It is a transfer at the level of the inventory, with no line-by-line re-check, so condition (5) remains a condition of Theorem T (G22). V27 places the remaining risk for Theorem T not here but in T26-L\textquotesingle s P-sk transfers and in Theorem 2.5\_LCDT and BF1 at \(\kappa'(\mu)\ge24.87\) (V27 F5; V26 \S{}7).

\hypertarget{ln-units-the-free-bounds-and-the-epoch-clock-s19-7-9-ref.-v25}{%
\subsubsection{7.2 Units, the free bounds and the epoch clock {[}S19 \S{}\S{}7, 9; ref. V25{]}}\label{ln-units-the-free-bounds-and-the-epoch-clock-s19-7-9-ref.-v25}}

\textbf{Units.} \(N_n:=\lceil n/u\rceil\), and \(\mathsf B_n:=B_{N_n}=A_{\lfloor\log_2N_n\rfloor}\), with \(A_j\) the norms (14.1)\_LCDT (\(k_*=48\)). For Theorem T the T-norms \(A^T_j\) are used, with their own \(\mathsf B^T_n\) and \(\Lambda_T\). Excursion statements are in units \(\mathsf B_n\). Time is rescaled by \(n\) (epoch time) or by \(L\) (step time), and \(L/N_n\to1\) under \(P^{\rm exc}_n\) (Lemma 9.2). BP-L used \(B_L\) in step length; S19\textquotesingle s \(\mathsf B_n\) is adopted (conflict 11, \S{}0.5).

\textbf{Metrics.} Theorem R uses \(d_M=d_{\rm red}\) and \(G^+_I\); Theorem T uses \(d_M=d_T\) and \(G^{+,T}_I\). Every statement of \S{}\S{}7.2--7.7 holds verbatim for T, because it uses only three facts:

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \tightlist
  \item
    \(d_M\le d^+_I\) on contour vertices of \(I\);
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    \(G^+_I\) is a function of the marked increments on \(I\);
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    (19.2).
  \end{enumerate}
\end{itemize}

{[}S19 \S{}7.{]} \S{}7.8 uses in addition the realization and subpath-extraction clauses of Theorem 17.3 / Prop. 3.8 (edit E5 of Prop. 19.5\_LCDT) {[}\textbf{new}: V27 C14; version 1 said "\S{}\S{}7.2--7.8"{]}. For T, the three facts hold by Lemma 13.G\_T(c), Lemma 13.G\_T(a) and (19.2) of Section 17\_T, and the clauses used in E5 are those of Section 17\_T (\S{}7.1; P-sk given C).

\textbf{Diamond facts {[}P; S19 \S{}7; script \texttt{lc\_\allowbreak{}S\_\allowbreak{}maps.\allowbreak{}log} M1--M8, 409 maps, \(k\le150\){]}.} Write \(S=\pi(0)\), \(W=\pi(1)\), \(E=\pi(L)\) and \(N=\mathrm{head}(e_L)\).

\begin{itemize}
\tightlist
\item
  \(e_0=S\to W\), \(e_1=W\to N\), \(e_{L-1}=S\to E\) and \(e_L=E\to N\), so \(\pi(L-1)=S\) and \(d_M(S,E)=d_M(E,N)=1\).
\item
  Every vertex except \(N\) is a contour vertex.
\item
  \(j\mapsto\pi(T_j)\) is a bijection from \(\{1,\dots,n+1\}\) onto \(V\setminus\{S,N\}\), with \(\pi(T_1)=W\) and \(\pi(T_{n+1})=E\); \(|V|=n+3\).
\item
  \(L=n+1+F\le2n+1\).
\end{itemize}

\textbf{Density.} For every event \(A\) of the marked steps up to the \((n+1)\)-th SE time, \(P^{\rm exc}_n(A)=P(A\cap\{Z\in\mathcal W_k\})/P(Z\in\mathcal W_k)\), with \(P(Z\in\mathcal W_k)=u\,q_n(x_0,x_0)\). The density of the \(n\) epochs relative to \(n\) free epochs is \(\mathbf 1\{E_j\in D\ \forall j,\ E_n=x_0\}/q_n(x_0,x_0)\); it depends only on the epoch path.

\textbf{(19.2) {[}C: BP-L \S{}2.6, BN (19.2)\_bp from Theorem 17.3 and Lemma 14.2 for the LCDT step walk (Lemmas 14.2--14.4\_LCDT, P-sk){]}.} For deterministic integer intervals \(I\) with \(1\le|I|\le TN\), \(\|\Delta_I\|_{L^{k_*}}/B_N\le C_T(|I|/N)^s\). Also \(\mathsf B_n\ge cN_n^s\) by (14.5).

\textbf{(19.2\ensuremath{{}^{\prime}}) Sub-window maxima {[}P given the hypotheses of (19.2){]}.} Put \(\Omega(J):=\max\{X_{[s,t]}:[s,t]\subset J\}\). Then \(\Omega\) is monotone, \(d_M(\pi(s),\pi(t))\le\Omega(J)\) for \(s,t\in J\), and \(\|\Omega(I)\|_{L^{k_*}}/B_N\le C_T(|I|/N)^s\). \emph{Proof.} The proof of (14.6) bounds \(X_{[a,b]}/B\) simultaneously for all \([a,b]\subset I\). \ensuremath{\blacksquare}

\textbf{Lemma 9.1 (conditioning cost) {[}P given (G-c); = Lemma 13.J\_LCDT(c){]}.} \(P^{\rm exc}_n(A)\le P(A)/(u\,q_n(x_0,x_0))\le Cn^{p+1}P(A)\).

\textbf{Lemma 9.2 (epoch clock, length, faces, height) {[}P given Lemma 9.1{]}.} For \(0<\varepsilon\le1/2\):

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \tightlist
  \item
    \(P^{\rm exc}_n(\max_{0\le j\le n}|\tau_j-j/u|>\varepsilon n)\le Cn^{p+2}e^{-c\varepsilon^2n}\). On the complement \(|L-N_n|\le\varepsilon n+2\); in particular \(L/N_n\to1\) in probability.
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    \(P^{\rm exc}_n(\max_r\max(i_r,j_r)\ge A\log(n+1))\le C(n+1)^{p+2-A\log((1-s)/s)}\), for any \(A>(p+2)/\log((1-s)/s)\); for example \(A=9/\log2\) at \(\mu=1\).
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    For every \(\eta>0\), \(P^{\rm exc}_n(\max_{j\le n}|E_j-x_0|>n^{1/2+\eta})\le Cn^{p+2}e^{-cn^{2\eta}}\).
  \end{enumerate}
\end{itemize}

\emph{Proof.} Bernstein for the geometric gaps (i) and for the epoch increments (iii); Lemma 13.K\_LCDT (ii); then Lemma 9.1. \ensuremath{\blacksquare}

\textbf{Lemma 9.3 (epoch blocks versus step windows) {[}P given Lemma 9.2(i){]}.} Let \(\mathcal G_n(\varepsilon):=\{\max_{j\le n}|\tau_j-j/u|\le\varepsilon n\}\). On \(\mathcal G_n(\varepsilon)\):

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \tightlist
  \item
    for all \(0\le a\le b\le n\), \([a/u+\varepsilon n,b/u-\varepsilon n]\subset I_{a,b}\subset[a/u-\varepsilon n,b/u+\varepsilon n]\);
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    \(\sup_{t\in[0,1]}|\tau_{\lfloor tn\rfloor}/L-t|\le4\varepsilon+6/n\).
  \end{enumerate}
\end{itemize}

So normalized epoch time and normalized step time agree up to \(o_P(1)\). With Lemma 2.2\_LCDT(d), this is the time change "epoch \(t\) \ensuremath{\leftrightarrow} step \(t/u\)" of Theorem 2.5\_LCDT, in finite volume.

\textbf{(9.1) The free epoch-block bound {[}P given (19.2\ensuremath{{}^{\prime}}){]}.} Let \(\omega\) be \(l\) free epochs (\(1\le l\le n\)) with \(\lambda(\omega)\) steps, and let \(\Omega_\omega:=\Omega([0,\lambda(\omega)])\). Then
\[\|\Omega_\omega\|_{L^{k_*}(\rm free)}\le C\,\mathsf B_n(l/n)^s+C\,l\,e^{-cl}.\]
\emph{Proof.} Take \(m_l:=\lceil2l/u\rceil\). The SE-conditioning density is \(\le1/u\). On \(\{\lambda\le m_l\}\) apply (19.2\ensuremath{{}^{\prime}}). On \(\{\lambda>m_l\}\), \(\Omega_\omega\le\sum_{r\le\lambda}c_r\) and \(P(\lambda>m_l)\le e^{-cl}\). \ensuremath{\blacksquare}

\textbf{(14.7) The free modulus {[}C: Lemma 14.2\_LCDT (P-sk), i.e. source (14.7){]}.} For \(2^{-j}\le\delta\le1\), \(\|\Omega_{j,T}(\delta)\|_{L^{k_*}}\le C_TK\delta^q\), with \(q=s-1/k_*>0\).

\hypertarget{ln-block-densities-19.419.6-k-7.27.4-s19-8-ref.-v24-v25-v24-f2-applied}{%
\subsubsection{7.3 Block densities: (19.4)--(19.6) {[}K \S{}\S{}7.2--7.4; S19 \S{}8; ref. V24, V25; V24 F2 applied{]}}\label{ln-block-densities-19.419.6-k-7.27.4-s19-8-ref.-v24-v25-v24-f2-applied}}

\textbf{(19.4)\_LCDT {[}P given Lemma G-c, (K1), (K4), (19.9)\_LCDT; K \S{}7.2{]}.} For all \(n\ge1\), \(c_-n^{-p-1}\le q_n(x_0,x_0)\le c_+n^{-p-1}\). Moreover \(n^{p+1}q_n(x_0,x_0)\to c_0=\int_{\bar Q}K_{1/2}(v)^2dv\in(0,\infty)\), with \(K_t\) as in \S{}7.4.

\emph{Proof.} The bounds and \(c_0\) come from Lemma G-c. For the identification, split at \(m=\lfloor n/2\rfloor\). The near part is a Riemann sum, by (19.9). The far part is \(\le2^{3p}C_KC_*\varepsilon(R)\), by (K1) and (K4). \ensuremath{\blacksquare} {[}N: 61.40 at \(n=2048\), \(\mu=1\), increasing.{]} (BP-L used DW Thm 6 directly. That is the same input, through Lemma G-c.)

\textbf{(19.5)\_LCDT (block densities) {[}P given Lemma R; K \S{}7.3; S19 \S{}8{]}.} For \(1\le l\le n/4\), let \(\omega\) be the marked step string of epochs \(l+1,\dots,2l\), \(\omega^{\rm ep}_i\) (\(0\le i\le l\)) its epoch partial sums, and \(\Delta=\omega^{\rm ep}_l\). Relative to \(l\) free epochs, its law under \(P^{\rm exc}_n\) has density
\[f_{n,l}(\omega)=\frac1{q_n(x_0,x_0)}\sum_{x\in D}q_l(x_0,x)\,\mathbf 1\{x+\omega^{\rm ep}_i\in D,\ 0\le i\le l\}\,q_{n-2l}(x+\Delta,x_0).\tag{19.5}\]
For the end block (epochs \(n-2l+1,\dots,n-l\)),
\[f^{\rm end}_{n,l}(\omega)=\frac1{q_n(x_0,x_0)}\sum_{x\in D}q_{n-2l}(x_0,x)\,\mathbf 1\{x+\omega^{\rm ep}_i\in D\ \forall i\}\,q_l(x+\Delta,x_0)=f_{n,l}(\omega^*),\tag{19.5$'$}\]
where \(\omega^*\) is the reversed--swapped epoch path, \(\omega^{*,\rm ep}_i:=J(\omega^{\rm ep}_{l-i}-\omega^{\rm ep}_l)\), with \(|\omega^{*,\rm ep}_l|=|\Delta|\). Under the free law, \(\omega^{*,\rm ep}\) has the law of \(\omega^{\rm ep}\).

\emph{Proof.} The Markov property at epochs \(l\) and \(2l\) gives the formulas. For the identity, substitute \(y:=\sigma(x+\Delta)\) and use Lemma R (R2), \(\sigma(a+b)=\sigma(a)+Jb\), and \(\sigma(D)=D\). Alternatively, (R3) applies directly. \ensuremath{\blacksquare} This \textbf{exact reversal--swap identity} for the end block is new for LCDT. In BN the end block was handled by reversal \(z\mapsto\bar z\) alone.

\textbf{First and last epochs {[}P given G-a, G-c, (U){]}.} Relative to one free epoch, the densities of epoch 1 and epoch \(n\) are
\[f^{\rm first}_n(\Delta)=\frac{\mathbf 1\{x_0+\Delta\in D\}\,q_{n-1}(x_0+\Delta,x_0)}{q_n(x_0,x_0)},\qquad f^{\rm last}_n(\Delta)=f^{\rm first}_n(-J\Delta)=\frac{q_{n-1}(x_0,x_0-\Delta)}{q_n(x_0,x_0)}.\]
Their sum is \(\le2(4/3)^{p+1}C_Kc_-^{-1}(1+|\Delta|)^p\) (K \S{}7.4), which has every moment under \(\nu_{\rm ep}\).

\textbf{(19.6)\_LCDT {[}P given (K1), (K4), Lemma G-c; K \S{}7.4, S19 \S{}8; V24 F2 applied{]}.} For all \(n\ge4\) and \(1\le l\le n/4\),
\[f_{n,l}(\omega)+f^{\rm end}_{n,l}(\omega)\le C_6\Big(1+\frac{|\Delta|}{\sqrt l}\Big)^p,\qquad C_6:=2^{3p+1}C_KC_*\varepsilon(0)/c_-.\]
For every \(r\ge1\), \(\sup_{n,l}E^{\rm free}[f_{n,l}^r]=\sup_{n,l}E^{\rm free}[(f^{\rm end}_{n,l})^r]\le C_6^r2^{pr-1}(1+M_{pr})\), with \(M_k:=4(\Gamma(k/2+1)c_3^{-k/2}+\Gamma(k+1)c_3^{-k})\).

\emph{Proof} {[}\textbf{new} step 1: V24 F2{]}.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Bound the in-block indicator by its last term.} \(\mathbf 1\{x+\omega^{\rm ep}_i\in D,\ 0\le i\le l\}\le\mathbf 1\{x+\Delta\in D\}\). (K \S{}7.4 step 1 and S19 \S{}8 dropped the whole indicator. The next step applies (K1) to \(q_{n-2l}(x+\Delta,x_0)\), which is stated only for starting points in \(D\). For \(z\notin D\), \(P_z(S_m=x_0,\tau>m)\) is not zero in general and is not covered by (S). Keeping the \(i=l\) term fixes this, and nothing else changes; V24 F2.)
\item
  On \(\{x+\Delta\in D\}\), apply (K1) to the exit kernel: \(q_{n-2l}(x+\Delta,x_0)\le C_K(1+|x+\Delta-x_0|)^p(n-2l)^{-p-1}\le2^{p+1}C_K(1+|x-x_0|+|\Delta|)^pn^{-p-1}\).
\item
  Use \(q_n(x_0,x_0)\ge c_-n^{-p-1}\) (Lemma G-c).
\item
  Apply (K4) with \(A=|\Delta|\), \(r=0\), \(m=l\): \(\sum_xq_l(x_0,x)(1+|\Delta|+|x-x_0|)^p\le2^{p-1}C_*(1+(1+|\Delta|)/\sqrt l)^p\varepsilon(0)\).
\item
  Use \((1+(1+|\Delta|)/\sqrt l)^p\le2^p(1+|\Delta|/\sqrt l)^p\).
\item
  The end block follows from (19.5\ensuremath{{}^{\prime}}). For the moments, use \(E|S_l|^k\le M_kl^{k/2}\) (L2). \ensuremath{\blacksquare}
\end{enumerate}

S19 \S{}8 gives the same proof in the form "\(f_{n,l}\le CE_{x_0}[U(S_l+\Delta);\tau>l]\), then (U), the meander moment and (S)". The same F2 correction applies there: the bound is \(CE_{x_0}[U(S_l+\Delta)\mathbf 1\{S_l+\Delta\in D\};\tau>l]\).

\(C_6\) does not depend on \(l\); there is no logarithm (\S{}4.7). {[}N: \(\sup_\Delta F_{n,l}/(1+|\Delta|/\sqrt l)^p=7.94\), at \(\Delta=0\).{]}

\hypertarget{ln-local-limits-and-the-excursion-limit-19.919.12-k-7.57.6-s19-10-ref.-v24-v25-v24-f2-f6-f7-applied}{%
\subsubsection{7.4 Local limits and the excursion limit: (19.9)--(19.12) {[}K \S{}\S{}7.5--7.6; S19 \S{}10; ref. V24, V25; V24 F2, F6, F7 applied{]}}\label{ln-local-limits-and-the-excursion-limit-19.919.12-k-7.57.6-s19-10-ref.-v24-v25-v24-f2-f6-f7-applied}}

\textbf{Notation} (S19 \S{}10). \(\bar u(w):=u(Mw)\) on \(\bar Q\), extended by 0. For \(t>0\),
\[K_t(w):=c_K\,t^{-p-1}\,\bar u(w)\exp\!\big(-\langle w,\Sigma_{\rm ep}^{-1}w\rangle/(2t)\big),\qquad c_K=\kappa V(z_0)H_0|\det M|.\]

\textbf{Lemma 10.1 (Lipschitz) {[}P; S19 \S{}10{]}.} For \(0<t_-\le t_+\), \(K_t\) is continuous on \(\mathbb R^2\) and Lipschitz, uniformly in \(t\in[t_-,t_+]\). Also \(K_t(\bar w)=K_t(w)\).

\emph{Proof.} \(u={\rm Im}(z^p)\) in a rotated coordinate, with \(|\nabla u(z)|\le p|z|^{p-1}\), vanishing on \(\partial K\). The extension by 0 is continuous and piecewise \(C^1\). The symmetry holds because \(M\) commutes with the swap. \ensuremath{\blacksquare}

\textbf{(19.9)\_LCDT (local limits) {[}P given C: DW Thm 5, (F3)\_LCDT, (G-c); K \S{}7.5, S19 \S{}10{]}.} For \(0<t_-\le t_+<\infty\),
\[\sup_{t\in[t_-,t_+]}\sup_{x\in D}\big|n^{p/2+1}q_{\lfloor tn\rfloor}(x_0,x)-K_t(x/\sqrt n)\big|\to0,\qquad\sup_{t\in[t_-,t_+]}\sup_{x\in D}\big|n^{p/2+1}q_{\lfloor tn\rfloor}(x,x_0)-K_t(x/\sqrt n)\big|\to0,\]
and \(n^{p+1}q_n(x_0,x_0)\to c_0\).

\emph{Proof.} DW Thm 5 at \(m=\lfloor tn\rfloor\), homogeneity of \(u\), and Lemma 10.1 to remove the shift \(h\) at cost \(O(n^{-1/2})\). The exit form follows from (F3) and \(K_t(\bar w)=K_t(w)\). \ensuremath{\blacksquare} There is no parity lattice: the epoch walk is strongly aperiodic, so the source\textquotesingle s factor 2 in "\(2c_*\)" does not occur.

\emph{Remark 1 (the supremum in DW Thm 5)} {[}\textbf{new} wording: V24 F7{]}. DuW restrict the supremum to \(D_n(x)\). This changes nothing here. From \(x_0\), every \(y\) with \(|y-x_0|_1\le n/4\) is reachable using the atoms \((1,-1)\), \((0,1)\), \((-1,0)\) and \((0,0)\). \textbf{At points of \(D\) outside \(D_n(x_0)\), all of which satisfy \(|y-x_0|_1>n/4\), the probability is 0 and the Gaussian term is \(\le Ce^{-c'n}\).} So the supremum over all \(y\) is equivalent. (K wrote "at the other points of \(D\)"; points with \(|y-x_0|_1>n/4\) can be reachable.)

\textbf{(19.10)\_LCDT (limiting block density) {[}P given (19.9) and (G-a), (G-b), (G-c), (S), (U); K \S{}7.6, S19 \S{}10{]}.} Fix \(0<a<b<1\), \(a_n=\lfloor an\rfloor\) and \(b_n=\lfloor bn\rfloor\). The free block consists of \(b_n-a_n\) free epochs. \(W_n(t):=n^{-1/2}\omega^{\rm ep}_{\lfloor tn\rfloor}\) converges to \(W\), a Brownian motion with covariance \(\Sigma_{\rm ep}\) per unit epoch time. For a continuous path \(w\) on \([0,b-a]\), put \(d=w(b-a)\), \(m_i=\min_tw_i(t)\), and
\[f_{a,b}(w):=\frac1{c_0}\int_{\mathbb R^2}K_a(v)\,K_{1-b}(v+d)\,\mathbf 1\{v_i+m_i\ge0,\ i=1,2\}\,dv.\tag{19.10}\]
The discrete density is \(f_n(\omega)=q_n(x_0,x_0)^{-1}\sum_{x\in D}q_{a_n}(x_0,x)\mathbf 1\{x+\omega^{\rm ep}_i\in D\ \forall i\}q_{n-b_n}(x+\Delta,x_0)\). Then:

\begin{itemize}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \tightlist
  \item
    if \(W_n(\omega_n)\to w\) uniformly, then \(f_n(\omega_n)\to f_{a,b}(w)\), and \(f_{a,b}\) is continuous;
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{1}
  \tightlist
  \item
    \(f_n(\omega)\le C_{a,b}\varepsilon(0)(1+|\Delta|/\sqrt n)^p\), with \(C_{a,b}:=2^{p-1}C_KC_*c_-^{-1}(1-b)^{-p-1}(8/a)^{p/2}\); hence \(\sup_nE^{\rm free}[f_n^2]\le C_{a,b}^2\varepsilon(0)^22^{2p-1}(1+M_{2p})<\infty\);
  \end{enumerate}
\item
  \begin{enumerate}
  \def\labelenumi{(\roman{enumi})}
  \setcounter{enumi}{2}
  \tightlist
  \item
    the part of the sum with \(|x-x_0|>R\sqrt n\) is \(\le C_{a,b}\,\varepsilon(R/\sqrt a)(1+|\Delta|/\sqrt n)^p\).
  \end{enumerate}
\end{itemize}

\emph{Proof.} In (ii) and (iii) the in-block indicator is first bounded by \(\mathbf 1\{x+\Delta\in D\}\) {[}\textbf{new}: V24 F2; K \S{}7.6(ii)--(iii) and S19 \S{}10 (ii) dropped it{]}. Then argue as in (19.6), with entrance length \(a_n\) and exit length \(n-b_n\ge(1-b)n/2\). For (i): the near part \(|x-x_0|\le R\sqrt n\) is a Riemann sum by (19.9), and the rescaled indicator converges off a null set. The far part is (iii). \ensuremath{\blacksquare}

\emph{The sum form of the far part} {[}\textbf{new} wording: V24 F6{]}. S19 writes the far-part majorant as \(C_{a,b}(R^p+(1+|\Delta|/\sqrt n)^p)e^{-c\min(R^2/a,R)}\). This form follows from the \textbf{proof} of Lemma T (\S{}4.7), with the same \(c\). K\textquotesingle s product form (iii) follows from its statement. Either tends to 0 as \(R\to\infty\), uniformly in \(n\), for bounded \(|\Delta|/\sqrt n\).

\textbf{(19.11)\_LCDT {[}P given (19.10); verbatim \ensuremath{\ell}11561--11575{]}.} If \((W_n,H_n)\Rightarrow(W,H)\) under the free law, where the \(H_n\) are block-measurable data, then \(E[f_n(W_n)\Phi(W_n,H_n)]\to E[f_{a,b}(W)\Phi(W,H)]\) for bounded continuous \(\Phi\). With \(\Phi=1\), \(f_{a,b}\) integrates to one.

\emph{Epoch and step normalizations} (S19 \S{}10). Under Theorem 2.5\_LCDT and Lemma 2.2\_LCDT(d), the free block\textquotesingle s step path in units \((N_n,N_n^{1/2})\) converges to \(\hat B\) on \([0,b-a]\), and \(W=u^{-1/2}\hat B\). So \(f_{a,b}(W)\) is a continuous function of the step-time limit.

\textbf{(19.7)--(19.8) and (19.12): void.} There is no coordinate reflection formula and no schedule decomposition.

\textbf{The excursion limit {[}C: LN Prop. A (DuW Thm 4 for the epoch walk, DW Thm 6, time change); MS15 v4 Thm 1.1, branch \(\gamma\le\sqrt2\){]}.} Under \(P^{\rm exc}_n\), \((n^{-1/2}E_{\lfloor tn\rfloor})_{t\le1}\) converges to the Brownian excursion in \(\bar Q\) with covariance \(\Sigma_{\rm ep}\). Also \((L^{-1/2}Z_{\lfloor tL\rfloor})_{t\le1}\) converges to the cone excursion with covariance \(\Sigma\) of duration one; its time change is Lemma 9.3(ii). By MS15 v4 Thm 1.1 (\(\gamma^2\le0.6434\) for every \(\mu\)), this excursion encodes the unit-area \(\gamma(\mu)\)-quantum sphere with its area-parametrized space-filling SLE\(_{\kappa'}\). The source\textquotesingle s endpoint tightness paragraph is replaced by LN Prop. A, since DuW Thm 4 includes the endpoints.

\textbf{Exponent bookkeeping} (K \S{}7.7).

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Item
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
BN
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
LCDT
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
kernel decay at the fixed endpoint & \(L^{-4}\) & \(L^{-p-1}\) \\
local limit scale & \(L^{5/2}\) & \(L^{p/2+1}\) \\
block-density growth & \((1+\lvert\Delta\rvert/\sqrt l)^3\) & \((1+\lvert\Delta\rvert/\sqrt l)^p\) \\
free moments needed for \(Ef^r\) & order \(3r\) & order \(pr\) (all exist, (E2)) \\
exit constant in (19.6) & \(16=2^4\) & \(2^{p+1}\) \\
(19.10) exit factor & \((1-b)^{-4}\) & \((1-b)^{-p-1}\) \\
\end{longtable}

\hypertarget{ln-lemma-3.9_lcdt-and-lemmas-3.10-3.11-19.2-19.3-s19-11-ref.-v25-lemmas-3.10-3.11-19.2-not-re-read-sentence-by-sentence}{%
\subsubsection{7.5 Lemma 3.9\_LCDT and Lemmas 3.10, 3.11, 19.2, 19.3 {[}S19 \S{}11; ref. V25 (Lemmas 3.10, 3.11, 19.2 not re-read sentence by sentence){]}}\label{ln-lemma-3.9_lcdt-and-lemmas-3.10-3.11-19.2-19.3-s19-11-ref.-v25-lemmas-3.10-3.11-19.2-not-re-read-sentence-by-sentence}}

\textbf{Lemma 3.9\_LCDT (what is reweighted) {[}P given (19.5), (19.10)--(19.11), Lemma 2.2\_LCDT(d){]}.} Fix \(0<a<b<1\), the epoch block \([a_n,b_n]\) and \(l_n=b_n-a_n\). Let \(\omega_n\) be its marked step string, and \(\zeta=(\Theta,\mathcal P)\).

\begin{itemize}
\tightlist
\item
  \textbf{(i) Reweighting.} \(\zeta\) is independent of the walk under both laws, and \(E^{\rm exc}_n[\Phi(\omega_n,\zeta)]=E^{\rm free}[f_n(\omega_n)\Phi(\omega_n,\zeta)]\). Block-measurable data (iii) use \(\zeta\) through its restriction to the block\textquotesingle s clock window, re-centred at the ring time \(t_{\rm st}\) of the block\textquotesingle s first step. This keeps the law of what they use. Steps are indexed by rings, and the gaps between consecutive rings, except the one that contains time 0, are i.i.d. Exp(1); the block\textquotesingle s step range is fixed by the walk, which is independent of \(\Theta\), so the gaps inside the block are i.i.d. Exp(1). \(\mathcal P\) is independent of \((\Theta,\text{walk})\) and its Lebesgue intensity is invariant under time shifts, so \(\mathcal P\) shifted by the random time \(t_{\rm st}\) has the law of \(\mathcal P\) (BN \S{}5.1: independent components, \(\Theta\) of rate one, \(\mathcal P\) of Lebesgue intensity). The whole re-centred clock is not a Poisson process (it has a ring at time 0), and it is not used as one (v2.3, O-98; v2.4, O-108). There is no walk randomness \(U'\) to carry.
\item
  \textbf{(ii) The free block is a stopping-time window.} For the bilateral free walk, the SE times \(T_1<T_2<\dots\) in \([1,\infty)\) are stopping times. So \((\xi_{T_1},\dots,\xi_{T_{l+1}-1})\) has the law of \(l\) free epochs. Its step window is \(\mathbb W_l:=[T_1-1,T_{l+1}-1]\).
\item
  \textbf{(iii) Block-measurable data} are measurable functions of \((\omega_n,\zeta)\). They include \(G^+_I\) and \(G^{+,T}_I\) (with chords, glues, face links and blue links), the chart graphs computed from the block, the (E6) variables, and \(\Omega\) and \(X_{[s,t]}\).
\item
  \textbf{(iv) Limits through a random window.} Under Theorem 2.5\_LCDT, a.s. \((T_1-1)/N_n\to0\) and \((T_{l_n+1}-1)/N_n\to b-a\). Certificates of the bilateral limit whose step-time range is compactly inside \((0,b-a)\) are block-measurable for all large \(n\), and keep probability one under \(f_{a,b}\) by (19.11). Certificates near the window ends are discarded, as in the source (\ensuremath{\ell}11628--11630).
\item
  \textbf{(v) Moving endpoints.} Where a statement is available only for deterministic windows, use nested deterministic windows: \([\varepsilon N_n,l_n/u-\varepsilon N_n]\subset\mathbb W_{l_n}\subset[0,l_n/u+\varepsilon N_n]\) with probability \(\to1\). Endpoint changes are absorbed by (14.7) and Lemma 15.3\_LCDT {[}C: P-sk{]}.
\end{itemize}

\emph{Proof.} (i) is (19.5) with Def. 2.1\_LCDT. (ii) is the strong Markov property. (iii) holds by Def. 13.F and \S{}\S{}2.2--2.3. (iv)--(v) follow from Lemma 2.2\_LCDT(d) and the source\textquotesingle s clearance argument. \ensuremath{\blacksquare}

\textbf{Lemma 3.10\_LCDT (excursion versions of Prop. 2.13 and Theorem 2.6) {[}as BN Lemma 3.10\_bp: 5.2--5.4 P given C; 5.5 P-sk given C{]}.}

\begin{itemize}
\tightlist
\item
  \emph{Internal capture (5.2).} For Theorem R this is verbatim. For Theorem T it holds with blue links between canonical slots (\texttt{lc\_\allowbreak{}triang.\allowbreak{}log} T4).
\item
  \emph{Representative closeness (5.3).} Verbatim. For T, the witnesses include the blue-link witnesses \((t_p,t'_q)\).
\item
  \emph{Interior capture (5.4).} Verbatim.
\item
  \emph{Prop. 5.5.} A.s. conclusions of the free block data transfer to the excursion block \([\delta n,(1-\delta)n]\), i.e. the step window \([\delta L,(1-\delta)L]+o_P(L)\) (Lemma 9.3), by Lemma 3.9\_LCDT and (19.10)--(19.11).
\end{itemize}

\textbf{Lemma 3.11\_LCDT (root fibre) {[}P given C: MS15 v4 Thm 1.1 (construction) and the area time change{]}.} (19.13): \(\eta^{-1}(\{q\})=\{0,1\}\). (19.20): for every \(\delta>0\) there is \(r_\delta>0\) with \(\eta^{-1}(B_{D_h}(q,2r_\delta))\subset[0,\delta)\cup(1-\delta,1]\).

\textbf{Lemma 19.2\_LCDT (interior sphere metric) {[}P-sk given C, as BN Lemma 19.2\_bp; reused verbatim{]}.} Verbatim (\ensuremath{\ell}11614--11655), with three inputs: Lemma 3.10\_LCDT, (19.11)\_LCDT, and the symmetric-interval statement of MS15 v4. The interior epoch block \([\delta n,(1-\delta)n]\) has normalized step window \([\delta,1-\delta]+o_P(1)\) (Lemma 9.3(ii)).

\textbf{Lemma 19.3: not used} (as in BN).

\hypertarget{ln-endpoint-diameters-and-the-excursion-time-modulus-s19-12-ref.-v25-v25-item-6-applied}{%
\subsubsection{7.6 Endpoint diameters and the excursion time modulus {[}S19 \S{}12; ref. V25; V25 item 6 applied{]}}\label{ln-endpoint-diameters-and-the-excursion-time-modulus-s19-12-ref.-v25-v25-item-6-applied}}

Let \(\mathcal T_n(\delta):=\{\pi(t):0\le t\le\tau_{\lfloor\delta n\rfloor}\text{ or }\tau_{n-\lfloor\delta n\rfloor}\le t\le L\}\), the end sets in epoch time.

\textbf{The ends {[}P; S19 \S{}12; E \S{}2.4{]}.} The first epoch window \(I_{0,1}=[0,2]\) has \(\pi(0)=\pi(2)=S\) and \(\pi(1)=W\), so every contour vertex there is within 1 of \(S\). The last epoch window together with the final SE step is \([\tau_{n-1},L]=[L-3,L]\). Every contour vertex there is within 4 of \(S\) (within 3 for \(d_T\)). Both ends are \(O(1)\) \textbf{deterministically}. (These are S19\textquotesingle s constants, in S19\textquotesingle s window convention; E\textquotesingle s SE-to-SE constants are 3/7/5; \S{}2.6.)

\textbf{(19.14)\_LCDT {[}P given (19.6), (9.1){]}.} For \(1\le l\le n/4\),
\[E^{\rm exc}_n[\Omega(I_{l,2l})]\le\|f_{n,l}\|_{L^2(\rm free)}\|\Omega_\omega\|_{L^2(\rm free)}\le C\,\mathsf B_n(l/n)^s+C\,l\,e^{-cl},\]
and the same holds for \(\Omega(I_{n-2l,n-l})\) with \(f^{\rm end}_{n,l}\).

\textbf{(19.15)\_LCDT {[}P given (19.14){]}.} For \(0<\delta\le1/8\) with \(\delta n\ge1\),
\[E^{\rm exc}_n\big[\mathsf B_n^{-1}\mathrm{diam}_{d_M}\mathcal T_n(\delta)\big]\le C\delta^s+C\mathsf B_n^{-1}.\]
\emph{Proof.} Front chain: the epoch blocks \([0,1],[1,2],[2,4],\dots,[2^J,2^{J+1}]\) with \(2^J\le\delta n<2^{J+1}\), by (19.14). End chain: \([\tau_{n-1},L]\), then the blocks \([n-2^{r+1},n-2^r]\) with \(f^{\rm end}\). Join both chains at \(S=\pi(0)=\pi(L-1)\). \ensuremath{\blacksquare} The geometric sum \(\sum_r(2^r/n)^s\le C\delta^s\) is where a logarithmic loss in (19.6) would have been fatal; (19.6) has none (\S{}4.7).

\textbf{(19.16)\_LCDT {[}P{]}.} For every \(\varepsilon>0\), \(\lim_{\delta\downarrow0}\limsup_nP^{\rm exc}_n(\mathsf B_n^{-1}\mathrm{diam}\,\mathcal T_n(\delta)>\varepsilon)=0\).

\textbf{Proposition 8.1\_LCDT (excursion time modulus) {[}P given C: (19.2\ensuremath{{}^{\prime}}), (14.7) (Lemma 14.2\_LCDT, P-sk), (19.10)(ii), Lemmas 9.2--9.3{]}.} Put
\[\omega_n(\delta):=\max\big\{d_M(\pi(s),\pi(t))/\mathsf B_n:0\le s,t\le L,\ |s-t|\le\delta L\text{ or }|s-t|\ge(1-\delta)L\big\}.\]
Then for every \(\varepsilon>0\), \(\lim_{\delta\to0}\limsup_nP^{\rm exc}_n(\omega_n(\delta)>\varepsilon)=0\). Also \(\mathsf B_n^{-1}\mathrm{diam}_{d_M}V(M_n)\) is tight.

\emph{Proof outline} (S19 \S{}12). Fix \(\eta\in(0,1/32]\) and \(\delta\le\eta\), and work on \(\mathcal G_n(\eta/16)\).

\begin{itemize}
\tightlist
\item
  \textbf{Ends.} These are controlled by \(\mathrm{diam}\,\mathcal T_n(4\eta)\) and (19.16).
\item
  \textbf{Interior.} With \(a_n=\lfloor\eta n/2\rfloor\) and \(b_n=\lfloor(1-\eta/2)n\rfloor\), we have \([\eta L,(1-\eta)L]\subset I_{a_n,b_n}\) on \(\mathcal G_n(\eta/16)\) for large \(n\). The interior maximum \(Y_n(\delta)\) is a function of the block string. Under the free law it is bounded by (14.7) and Markov. Under the excursion law it is bounded by Lemma 3.9\_LCDT(i), Cauchy--Schwarz and (19.10)(ii).
\item
  \textbf{Diameter.} Cover by windows of length \(\le\delta L\), and use \(d(N,E)=1\). \ensuremath{\blacksquare}
\end{itemize}

\emph{Rounding} {[}\textbf{new}: V25 item 6{]}. S19 wrote \(b_n=\lceil(1-\eta/2)n\rceil\) here, but \(b_n=\lfloor bn\rfloor\) in (19.10). This note uses \(\lfloor\cdot\rfloor\) throughout. The difference is one epoch, which the \(\eta/16\) margin absorbs (V25 F6).

\textbf{Consequence.} The forward hypothesis of Lemma 13.L\_LCDT is Prop. 8.1\_LCDT (non-cyclic part), so Lemma 13.L\_LCDT is now unconditional (\S{}2.4).

\hypertarget{ln-measures-lemma-19.4_lcdt-s19-13-ref.-v25-v25-item-7-applied}{%
\subsubsection{7.7 Measures: Lemma 19.4\_LCDT {[}S19 \S{}13; ref. V25; V25 item 7 applied{]}}\label{ln-measures-lemma-19.4_lcdt-s19-13-ref.-v25-v25-item-7-applied}}

\textbf{Lemma 19.4\_LCDT (measures).}

\begin{itemize}
\tightlist
\item
  \textbf{(a) Slot and degree measures} {[}P; BN Lemma 19.4\_bp(a) verbatim; Lemma 13.I\_LCDT(a){]}. For every vertex \(v\), \(\#\{0\le t\le L:\mathrm{tail}(e_t)=v\}=\mathrm{outdeg}(v)\). There are \(L+1\) red edges. Put \(f_L(v'):=\pi(\lfloor(L+1)v'\rfloor)\) \textbf{for \(v'\in[0,1)\), and \(f_L(1):=\pi(L)\)} {[}\textbf{new}: V25 item 7; S19 left \(f_L(1)\) undefined, since the index \(L+1\) is out of range{]}. With the half-slot map \(g_L\) of BN, \((f_L)_*\mathrm{Leb}=\nu^T_n:=\sum_v\mathrm{outdeg}(v)\delta_v/(L+1)\) and \((g_L)_*\mathrm{Leb}=\mu_n:=\sum_v\deg(v)\delta_v/(2(L+1))\) (red degrees). Also \(d_M(f_L(v'),g_L(v'))\le1\).
\item
  \textbf{(b) Vertex measure = epoch measure} {[}P; Lemma 13.I\_LCDT (epoch form); \texttt{lc\_\allowbreak{}S\_\allowbreak{}maps.\allowbreak{}log} M3{]}. Exactly,
  \[\nu^V_n:=\frac1{n+3}\sum_{v\in V}\delta_v=\frac1{n+3}\Big(\delta_S+\delta_N+\sum_{j=1}^{n+1}\delta_{\pi(T_j)}\Big).\]
  With \(h_n(v'):=\pi(T_{\lceil(n+1)v'\rceil})\) for \(v'\in(0,1]\), \((h_n)_*\mathrm{Leb}=\nu^{\rm ep}_n:=\frac1{n+1}\sum_{j=1}^{n+1}\delta_{\pi(T_j)}\) and \(\|\nu^V_n-\nu^{\rm ep}_n\|_{TV}\le2/(n+3)\). Moreover, on \(\mathcal G_n(\varepsilon)\) and for \(n\ge n_0(\varepsilon)\), for all \(v'\in(0,1]\),
  \[d_M\big(h_n(v'),\pi(\lfloor v'L\rfloor)\big)\le1+\mathsf B_n\,\omega_n(5\varepsilon).\tag{19.17$'$}\]
  \emph{Proof of (19.17\ensuremath{{}^{\prime}}).} With \(j=\lceil(n+1)v'\rceil\), \(\pi(T_j)\) and \(\pi(\tau_{j-1})\) are joined by the glue edge \(e_{T_j-1}\), and \(|\tau_{j-1}/L-v'|\le4\varepsilon+8/n\) by Lemma 9.3(ii). \ensuremath{\blacksquare} No coupling of glue times (BN Lemma 13.L) is needed: there is one SE step per epoch, and one vertex per SE step.
\item
  \textbf{(c) Triangle measure} {[}P; \texttt{lc\_\allowbreak{}S\_\allowbreak{}maps.\allowbreak{}log} M4--M5{]}. Assign each of the \(i_r+j_r\) triangles of the face \(F_r\) to \(\pi(r)=\mathrm{bot}(F_r)\), and let \(\nu^\Delta_n\) be the normalized count (\(2n\) triangles in all). Then, \textbf{exactly}, the number of triangles in epochs \(1,\dots,j\) is
  \[2j+\langle E_j-x_0,(-1,1)\rangle\qquad(0\le j\le n).\]
  \emph{Proof.} \(E_j-x_0=j(1,-1)+\sum(-i_r,j_r)\) over the faces of epochs \(\le j\); pair with \((-1,1)\). \ensuremath{\blacksquare} By Lemma 9.2(iii) the deviation from \(2j\) is \(\le n^{1/2+\eta}\) uniformly in \(j\), with probability \(\to1\). Every triangle of epoch \(j\) is assigned within the epoch cost (\(\le C\log n\) w.h.p.) of \(\pi(T_j)\). Hence \(d_{\rm Prok}(\nu^\Delta_n,\nu^{\rm ep}_n)\to0\) in probability, in the metric \(d_M/\mathsf B_n\), by Prop. 8.1. This is the finite-volume form of LN\textquotesingle s remark on physical area. For \(\alpha\ne1\) the same argument applies to the weights \(2c_1+(i_r+j_r-2)c_2\), with an LLN in place of the identity. (Conflict 7, \S{}0.5: BP-L had an \(O(\sqrt{k\log k})\) error.)
\item
  \textbf{(d)} BN\textquotesingle s item (c), about the plane bipolar orientation \(P_L\), is \textbf{void}: there is no model reduction.
\end{itemize}

\hypertarget{ln-sphere-identification-and-the-proofs-of-theorems-r-and-t-s19-13-ref.-v25-prop.-19.5-not-re-read-sentence-by-sentence}{%
\subsubsection{7.8 Sphere identification and the proofs of Theorems R and T {[}S19 \S{}13; ref. V25 (Prop. 19.5 not re-read sentence by sentence){]}}\label{ln-sphere-identification-and-the-proofs-of-theorems-r-and-t-s19-13-ref.-v25-prop.-19.5-not-re-read-sentence-by-sentence}}

\textbf{Proposition 19.5\_LCDT (sphere identification) {[}P-sk given C, as BN Prop. 19.5\_bp{]}.} For every sequence \(n\to\infty\) there are a further subsequence and a deterministic \(\Lambda\in(0,\infty)\) such that
\[\big(V(M_n),\ \mathsf B_n^{-1}d_M,\ \nu^V_n\big)\Rightarrow(\mathcal S,\ \Lambda D_h,\ \mu_h)\tag{19.18}\]
in the GHP topology, with \((\mathcal S,D_h,\mu_h)\) the unit-area \(\gamma(\mu)\)-quantum sphere. The same holds with \(\mu_n\), \(\nu^T_n\) or \(\nu^\Delta_n\) in place of \(\nu^V_n\). The constants \(\Lambda\) lie in a fixed deterministic compact subset of \((0,\infty)\). For Theorem R, \(d_M=d_{\rm red}\). For Theorem T, \(d_M=d_T\), with its own units and \(\Lambda_T\).

\emph{Proof.} Source \ensuremath{\ell}11795--11873, with edits E1--E6.

\begin{itemize}
\tightlist
\item
  \textbf{E1 (interpolation).} \(d_M(\pi(t-1),\pi(t))\le c_t\le\max(1,i_t)\). Fix any \(A>(p+2)/\log((1-s)/s)\) (\S{}8.7). By Lemma 9.2(ii), \(\max_t\max(1,i_t)\le A\log(n+1)\) with probability \(\ge1-C(n+1)^{p+2-A\log((1-s)/s)}\to1\); at \(\mu=1\), \(A=9/\log2\) gives the threshold \(9\log_2(n+1)\) and the bound \(C(n+1)^{-0.78}\) {[}\textbf{new}: V27 C15; version 1 stated only the \(\mu=1\) values{]}. So bilinear interpolation changes \(\rho_n\) by \(\le2A\log(n+1)/\mathsf B_n\to0\). Prop. 8.1\_LCDT gives tightness.
\item
  \textbf{E2 (projection).} Lemma 3.10\_LCDT (5.3), including blue links for T, and (19.13).
\item
  \textbf{E3 (coverage).} Every vertex except \(N\) is a contour vertex, and \(d_M(E,N)=1\). So \(R_n:=\{(\pi(\lfloor Lt\rfloor),\eta(t))\}\cup\{(N,q)\}\) is a correspondence.
\item
  \textbf{E4 (measures).} Couple \(v'\sim\mathrm{Leb}\) to \((h_n(v'),\eta(v'))\), and use (19.17\ensuremath{{}^{\prime}}) and Lemma 19.4(b). For \(\mu_n\) and \(\nu^T_n\) use Lemma 19.4(a) and Lemma 13.L\_LCDT; for \(\nu^\Delta_n\) use Lemma 19.4(c).
\item
  \textbf{E5 (metric identification (19.19)).} Verbatim, with Lemma 19.2\_LCDT, Lemma 3.11\_LCDT, and the realization and subpath-extraction clauses of Theorem 17.3 / Prop. 3.8 for the LCDT step walk {[}C: \S{}7.1, V by BP-L, S1--S15 inventory checked by V27; for T, Section 17\_T, P-sk given C{]}.
\item
  \textbf{E6 (\(\Lambda\)).} \(\Lambda\) is deterministic and lies in a fixed compact subset of \((0,\infty)\), by Theorem 17.3. \ensuremath{\blacksquare}
\end{itemize}

\textbf{\S{}19.5\_LCDT (a deterministic normalization for every integer) {[}P-sk given C: \ensuremath{\ell}11875--11890 verbatim, source Lemma 2.5{]}.} Let \(X:=\mathrm{diam}_{D_h}\mathcal S\), \(X_n:=\mathrm{diam}_{d_M}V(M_n)\), and \(a_n\) as in (19.21). Source Lemma 2.5, with hypotheses from Prop. 19.5\_LCDT and \(s_n=\mathsf B_n\to\infty\), gives \((V(M_n),a_nd_M,\nu^V_n)\Rightarrow(\mathcal S,D_h,\mu_h)\) along all \(n\), i.e. along all \(k=n-1\ge0\) inner vertices. The same holds with \(\mu_n\), \(\nu^T_n\) and \(\nu^\Delta_n\).

\textbf{Proposition 11.1 (model reduction): deleted.} The walk from \((0,1)\) to \((1,0)\) sews the diamond itself (Theorem 13.1\_LCDT(a)). There is no second model, so BN Prop. 11.1 and its use of (19.3)\_bp are void.

\textbf{Proof of Theorem R.} Apply \S{}19.5\_LCDT with \(d_M=d_{\rm red}\). By \S{}1.4, the law of \(M_n\) under \(P^{\rm exc}_n\) is the red skeleton of \(T_k\) with \(k=n-1\). The inputs are:

\begin{itemize}
\tightlist
\item
  Prop. 19.5\_LCDT, which needs Theorem 2.22\_LCDT (\S{}6.2), Section 17 (\S{}7.1) and Lemmas 3.9--3.11, 19.2 (\S{}7.5);
\item
  the measures of Lemma 19.4 (\S{}7.7);
\item
  the continuum facts of \S{}3 at \(\kappa'(\mu)\).
\end{itemize}

The status is that of \S{}0.1. \ensuremath{\blacksquare}

\textbf{Proof of Theorem T.} The same, with \(d_M=d_T\), the T-norms, and Theorem 2.22\_T (\S{}6T.7) in place of Theorem 2.22\_LCDT. It rests in addition on the T forms of Theorem 17.3 and Prop. 3.8 (\S{}7.1, Section 17\_T; P-sk given C) and on T26-L, ref. V26. \ensuremath{\blacksquare}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{ln-constants-and-mu-line-uniformity-bn-8-s19-part-iv-1415-k-8-bp-l-5-e-3.1-3.5-ref.-v25-s19-1415-e-3-v24-k-8}{%
\subsection{\texorpdfstring{8. Constants and \(\mu\)-line uniformity (BN \S{}8) {[}S19 Part IV \S{}\S{}14--15; K \S{}8; BP-L \S{}5; E \S{}3.1, \S{}3.5; ref. V25 (S19 \S{}\S{}14--15, E \S{}3), V24 (K \S{}8){]}}{8. Constants and \textbackslash mu-line uniformity (BN \S{}8) {[}S19 Part IV \S{}\S{}14--15; K \S{}8; BP-L \S{}5; E \S{}3.1, \S{}3.5; ref. V25 (S19 \S{}\S{}14--15, E \S{}3), V24 (K \S{}8){]}}}\label{ln-constants-and-mu-line-uniformity-bn-8-s19-part-iv-1415-k-8-bp-l-5-e-3.1-3.5-ref.-v25-s19-1415-e-3-v24-k-8}}

Every value below is computed by a script, and V25 recomputed every value of S19 \S{}\S{}14--15 independently (\texttt{reviews/\allowbreak{}v25\_\allowbreak{}constants.\allowbreak{}log} C1--C6, \texttt{reviews/\allowbreak{}v25\_\allowbreak{}extra.\allowbreak{}log}). V25 also re-read DG v3 Thm 1.2 from the PDF (V25 verdict table, rows 1.6 and 14--15). Exponent ranges are taken over the whole interval allowed by DG v3 Thm 1.2 at \(\gamma(\mu)\), never at a conjectured value of \(d_\gamma\). The value \(\mu=1\) is used unless stated otherwise. Script abbreviations: SC = \texttt{lc\_\allowbreak{}S\_\allowbreak{}constants.\allowbreak{}log}, SL = \texttt{lc\_\allowbreak{}S\_\allowbreak{}L154.\allowbreak{}log}, SM = \texttt{lc\_\allowbreak{}S\_\allowbreak{}maps.\allowbreak{}log} (S19 \S{}16); \texttt{lc\_\allowbreak{}constants.\allowbreak{}log} is BP-L\textquotesingle s.

\textbf{Map from BN \S{}8} (BP-L \S{}2.7).

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
BN
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Here
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Label
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\S{}8.1 exponents & \S{}8.1 & reused, constants changed \\
\S{}8.2 Lemma 2.7\_bp (\(k=53\)) & \S{}8.2, Lemma 2.7\_LCDT (\(k_*=48\)) & reused, constants changed \\
\S{}8.3 Lemma 2.14\_bp (chart \(1/2+z/512\), \(v=2^{-24}\)) & \S{}8.3, Lemma 2.14\_LCDT & reused, constants changed; the choice of chart is new for LCDT \\
\S{}8.4 Lemma 2.19\_bp (shift 24) & \S{}8.4, Lemma 2.19\_LCDT (shift 21) & reused, constants changed \\
\S{}8.5 \(A_0\) & \S{}8.5 & reused, constants changed \\
\S{}8.6 perturbation constant at a cut & \S{}8.6 & void (numerical only in BN; not recomputed) \\
\S{}8.7 other constants & \S{}8.7 & reused, constants changed \\
--- & \S{}8.8 uniformity on the \(\mu\)-line & new for LCDT \\
\end{longtable}

\hypertarget{ln-exponents-p-given-c-dg-v3-thm-1.2-branch-gammalesqrt83-bp-l-5.1-s19-14-ref.-v25}{%
\subsubsection{\texorpdfstring{8.1 Exponents {[}P given C: DG v3 Thm 1.2, branch \(\gamma\le\sqrt{8/3}\); BP-L \S{}5.1; S19 \S{}14; ref. V25{]}}{8.1 Exponents {[}P given C: DG v3 Thm 1.2, branch \textbackslash gamma\textbackslash le\textbackslash sqrt\{8/3\}; BP-L \S{}5.1; S19 \S{}14; ref. V25{]}}}\label{ln-exponents-p-given-c-dg-v3-thm-1.2-branch-gammalesqrt83-bp-l-5.1-s19-14-ref.-v25}}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 4\tabcolsep) * \real{0.3333}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Quantity
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Value at \(\mu=1\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Check
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\gamma^2=(4/\pi)\arccos(7/8)\); \(\gamma\) & \(0.6434449860\); \(0.8021502266\) & \texttt{lc\_\allowbreak{}constants}, SC S3g \\
\(Q_\gamma=2/\gamma+\gamma/2\); \(\gamma Q_\gamma=2+\gamma^2/2\) & \(2.89437367\); \(2.3217224930\) & \texttt{lc\_\allowbreak{}constants} \\
\(\kappa'=16/\gamma^2\); \(\kappa=\gamma^2\) & \(24.866151\); \(0.64344499\) & \texttt{lc\_\allowbreak{}E\_\allowbreak{}params} \\
\(d_\gamma\) (DG v3 Thm 1.2) & \(d_{\rm lo}=2.173717\le d_\gamma\le d_{\rm up}=2.950230\) & \texttt{lc\_\allowbreak{}constants}; V25 C2 \\
\(p_\gamma=1/d_\gamma\) & \([0.338957,\,0.460042]\) & V25 C2 \\
\(s=p_\gamma/2\); \(s/4\) & \([0.169478,\,0.230021]\); \([0.042370,\,0.057505]\) & \texttt{lc\_\allowbreak{}constants} \\
\end{longtable}

The lower bound is \(d_{\rm lo}(\gamma)=2\gamma^2/(4+\gamma^2-\sqrt{16+\gamma^4})=(4+\gamma^2+\sqrt{16+\gamma^4})/4\) (exact identity, SC S6c--d).

\textbf{Two meanings of \(s\)} {[}\textbf{new}: harmonization{]}. In this section, and in the exponents of \S{}7.2 ((9.1), (14.7)), \(s\) is the H\"{o}lder exponent \(p_\gamma/2\) of RN, BN and S19, and \(s/2\), \(s/4\) are its halves. It is not the step parameter \(s(\mu)\) of \S{}1.2. Where both occur, the step parameter is written \(s(\mu)\).

\textbf{Along the \(\mu\)-line} {[}P; S19 \S{}15 item 1; SC S6a{]}. \(\frac d{ds}\frac{s(1-2s)}{(1-s)^2}=\frac{1-3s}{(1-s)^3}\) for the step parameter \(s=s(\mu)\). So \(1+\rho\) is largest at \(s(\mu)=1/3\), i.e. at \(\mu=1\). Hence, for every \(\mu>0\):

\begin{itemize}
\tightlist
\item
  \(\rho(\mu)\le-7/8\);
\item
  \(\gamma(\mu)^2\le\gamma(1)^2=0.643445\), so \(\gamma(\mu)\in(0,0.8022]\) and \(\kappa'(\mu)\ge24.866151\);
\item
  MS15\textquotesingle s case \(\gamma\le\sqrt2\) applies on the whole line, and the DG v3 Thm 1.2 branch \(\gamma\le\sqrt{8/3}\) is the one used;
\item
  the cone exponent satisfies \(p=\pi/\arccos(-\rho)\ge6.2165\).
\end{itemize}

\hypertarget{ln-lemma-2.7_lcdt-the-exponent-k_-p-given-c-dg-v3-thm-1.2-lemmas-14.214.3_lcdt-p-sk-bp-l-5.1-e-1.6-s19-1415-ref.-v25-item-3-applied}{%
\subsubsection{\texorpdfstring{8.2 Lemma 2.7\_LCDT (the exponent \(k_*\)) {[}P given C: DG v3 Thm 1.2; Lemmas 14.2--14.3\_LCDT (P-sk); BP-L \S{}5.1; E \S{}1.6; S19 \S{}\S{}14--15; ref. V25 (item 3 applied){]}}{8.2 Lemma 2.7\_LCDT (the exponent k\_*) {[}P given C: DG v3 Thm 1.2; Lemmas 14.2--14.3\_LCDT (P-sk); BP-L \S{}5.1; E \S{}1.6; S19 \S{}\S{}14--15; ref. V25 (item 3 applied){]}}}\label{ln-lemma-2.7_lcdt-the-exponent-k_-p-given-c-dg-v3-thm-1.2-lemmas-14.214.3_lcdt-p-sk-bp-l-5.1-e-1.6-s19-1415-ref.-v25-item-3-applied}}

\textbf{Statement.} Fix the integer \(k_*=48\). For every \(\mu>0\) and every \(d_\gamma\) in the interval of DG v3 Thm 1.2 at \(\gamma(\mu)\):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(k_*s>8\), \(k_*s/4>2\) and \(k_*s/2>1\);
\item
  \(q:=s'-1/k_*>0\) for \(s'\in\{s/2,s/4\}\); at \(s'=s/4\), \(q\ge0.021536\).
\end{enumerate}

Hence RN Lemma 2.7 applies verbatim, as in BN \S{}8.2: (14.6)--(14.7)\_LCDT hold with \(q=s'-1/k_*\); Lemma 14.3\_LCDT holds, since \(k_*s'>1\); and the zoomed laws of Prop. 3.3 satisfy \(k_*s/4>2\).

\emph{Proof.} At \(\mu=1\): \(s\ge1/(2\cdot2.950230)=0.169478\), so \(48s\ge8.1350\). Exactly, \(k_*s>8\) iff \(k_*>16d_\gamma\), and \(16d_{\rm up}=47.2037\in(47,48)\). So \(k=47\) fails at the upper end (\(47s_{\min}=7.9655\)), and 48 is the least integer that works on the whole DG interval at \(\mu=1\). The other items follow from \(1/48=0.020833\). For general \(\mu\): \(d_{\rm up}\) is increasing in \(\gamma\) on \((0,\gamma(1)]\) (SC S6b), so \(\sup_\mu16d_{\rm up}=47.2037\), attained at \(\mu=1\), and \(48s_{\min}\ge8.1350>8\) on the whole line (SC S3a--b). RN Lemma 2.7\textquotesingle s proof uses only (14.2), concatenation, stationarity, and the Minkowski, Lyapunov and Markov inequalities. All of these hold for \(G^+\) (\S{}2.5), and the proof uses no value of \(\gamma\). \ensuremath{\blacksquare} (SC S5a, S3a--b; \texttt{lc\_\allowbreak{}constants}; V25 C2, C6.)

\textbf{The least admissible \(k\)} {[}\textbf{new} wording, V25 item 3 (F3){]}. \(k_*=48\) is admissible for every \(\mu\). It is the least admissible value at \(\mu=1\) and the least \textbf{uniform} choice. For a given \(\mu\) the least admissible value depends on \(\mu\) and lies in \([33,48]\); it equals 33 for \(\mu\) near 0 or \(\infty\) {[}\textbf{new}: V27 C7{]}. (V25\textquotesingle s scan, \texttt{v25\_\allowbreak{}constants.\allowbreak{}log} C6, gave \([35,48]\), but it stopped at \(s(\mu)=10^{-4}\) and \(1/2-10^{-4}\). By V27 F7, as \(\mu\to0\) or \(\infty\), \(\gamma\to0\) and DG\textquotesingle s small-\(\gamma\) branch of the upper bound, \(d_{\rm up}=2+\gamma^2/2+\sqrt2\gamma\), tends to 2, so \(16d_{\rm up}\to32\); V27 finds the least \(k\) equal to 33 at \(s=10^{-6},10^{-8},10^{-10}\) and \(1/2-10^{-8}\), \texttt{reviews/\allowbreak{}v27\_\allowbreak{}checks.\allowbreak{}log}.) Sample values: 43 at \(\alpha=3.9\), 45 at \(\alpha=0.26\), 48 at \(\alpha=1\) (S19 \S{}15); 46 at \(\mu\in\{0.05,20\}\), 45 at \(\mu\in\{100,317\}\) (BP-L \S{}5.1). E \S{}1.6 and S19 \S{}\S{}14--15 said "least \(k\) for every \(\mu\)"; that wording is replaced (conflict 2, \S{}0.5).

\emph{Remarks.} \(k_*\) enters elsewhere only through \(A_0\) (\S{}8.5) and through moment conditions. The moment conditions hold for every \(k\), because \(\max(1,i_1)\) has exponential moments below \(\log((1-s(\mu))/s(\mu))\) (\(\log2\) at \(\mu=1\); S19 \S{}14).

\hypertarget{ln-lemma-2.14_lcdt-cone-law-chart-chart-unit-a-as-bn-8.3a-bd-p-bp-l-5.2-s19-1415-ref.-v25}{%
\subsubsection{8.3 Lemma 2.14\_LCDT (cone law, chart, chart unit) {[}(a) as BN \S{}8.3(a); (b)--(d) P; BP-L \S{}5.2; S19 \S{}\S{}14--15; ref. V25{]}}\label{ln-lemma-2.14_lcdt-cone-law-chart-chart-unit-a-as-bn-8.3a-bd-p-bp-l-5.2-s19-1415-ref.-v25}}

\textbf{(a) The cone law away from its mark.} BN \S{}8.3(a) verbatim. The argument uses no value of \(\gamma\).

\textbf{(b) The chart {[}P{]}.} Put \(a:=2^{21/(\gamma Q_\gamma)}\), which is \(528.2249\) at \(\mu=1\), and \(\varphi(z):=\frac12+z/a\).

\begin{itemize}
\tightlist
\item
  \(\varphi(\bar B_{16})=\bar D(\frac12,16/a)=\bar D(\frac12,0.030290)\subset\bar D(\frac12,\frac1{32})\) (the bipolar patch) \(\subset\bar D(\frac12,\frac18)\) (the tree patch).
\item
  The pinning circle \(\varphi^{-1}(\partial B_1)=\{|z+a/2|=a\}\) is at distance \(a/2-16=248.11\) from \(\bar B_{16}\) (BN: 240).
\item
  The reference shell \(\{1/16<|z|<4\}\) lies in \(B_{16}\).
\end{itemize}

(SC S5e--f, S3c--d.)

\textbf{(c) The threshold inequality (16.2).} Verbatim; pure measure theory, no \(\gamma\).

\textbf{(d) The chart unit is \(v=2^{-21}\) {[}P{]}.} \(v=a^{-\gamma Q_\gamma}=2^{-21}\) exactly. So a Gaussian test on \(\mathcal S\) of a law \(\mathbf K\) read in the cone chart tests \(\mathbf K^{(2^{-21})}\).

\emph{Why this chart} {[}BP-L \S{}5.2{]}. BN used \(\frac12+z/2^m\) with \(3\mid m\), because \(\gamma Q_\gamma=8/3\) makes \(v=2^{-8m/3}\) a dyadic unit only then. For LCDT, \(\gamma Q_\gamma=2+(2/\pi)\arccos(-\rho)\); at \(\mu=1\) it is irrational (BP-L \S{}5.1), so a dyadic \(a\) would not give an integer shift. The chart therefore takes \(a:=2^{l/(\gamma Q_\gamma)}\) with \(l\) an integer. Then \(v=2^{-l}\) exactly, and (16.5), \(G_i^{(2^{-l})}=(b_{i+l}/b_i)G_{i+l}\), applies with integer \(l\). Nothing in Lemma 2.14(b) requires \(a\) to be dyadic: only the containments matter. The argument does not use the irrationality of \(\gamma Q_\gamma\); it works for every \(\mu\). \(l=21\) is the least \(l\) with \(a\ge512\), so that the patch lies inside the bipolar patch (\(l=20\) gives \(a=391.9<512\); S19 \S{}14).

\textbf{Along the \(\mu\)-line} {[}P; S19 \S{}15 item 3{]}. \(\gamma Q_\gamma=2+\gamma^2/2\in(2,2.3217]\), so \(a(\mu)\in[528.2249,2^{10.5})\) (with \(2^{10.5}=1448.15\)), \(16/a\le0.030290\le1/32\) and \(a/2-16\ge248.11\) for every \(\mu\) (SC S3c--d). Values: \(a=538.25\) at \(\mu\in\{0.5,2\}\), \(686.71\) at \(\mu\in\{0.05,20\}\), \(839.21\) at \(\mu=100\), \(947.25\) at \(\mu=317\) (BP-L \S{}5.2).

\hypertarget{ln-lemma-2.19_lcdt-threshold-transfer-index-shift-21-p-bp-l-5.2-s19-1415-ref.-v25}{%
\subsubsection{8.4 Lemma 2.19\_LCDT (threshold transfer; index shift 21) {[}P; BP-L \S{}5.2; S19 \S{}\S{}14--15; ref. V25{]}}\label{ln-lemma-2.19_lcdt-threshold-transfer-index-shift-21-p-bp-l-5.2-s19-1415-ref.-v25}}

\textbf{(a) Probability threshold.} BN \S{}8.4(a) verbatim, on the patch \(\varphi(\bar B_{16})\) of \S{}8.3.

\textbf{(b) Index shift.} BN \S{}8.4(b) steps 1--5, with 24 replaced by 21 and \(p\) by \(p_\gamma\):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  By Lemma 2.14\_LCDT(d) and (16.5), the cone test of \(G_i\) on \(\varphi(\mathcal S)\) is the Gaussian test of \(G_i^{(2^{-21})}=(b_{i+21}/b_i)G_{i+21}\).
\item
  Along a success run \(q_{i+1}/q_i\in(R^{-1},R)\). Since \(b_i=2^{ip_\gamma}q_i\), \(a_i:=b_{i+21}/b_i\in[a_-,a_+]:=[2^{21p_\gamma}R^{-21},2^{21p_\gamma}R^{21}]\).
\item
  If \(G_i\) passes the cone test \(T(m,M)\), then \(G_{i+21}\) passes the Gaussian test \(T(m',M')\) with \(m'=m\min\{1,a_+^{-1}\}\) and \(M'=M\max\{1,a_-^{-1}\}\).
\item
  (17.8) gives \(R\ge4\) (as in BN). At \(\mu=1\), \(2^{p_\gamma}\le2^{0.460042}=1.375581<2\) for every admissible \(d_\gamma\). For general \(\mu\), \(d_{\rm lo}\ge2\) (by the identity of \S{}8.1; SC S6c--d), so \(2^{p_{\max}}=2^{1/d_{\rm lo}}\le\sqrt2\) (SC S3e). So \(a_-<1<a_+\), \(m'=m2^{-21p_\gamma}R^{-21}\) and \(M'=M2^{-21p_\gamma}R^{21}\).
\item
  In physical units the pair is \((mR^{-21},MR^{21})\).
\end{enumerate}

So Assumption 2 of Prop. 2.20\_LCDT holds for \(i\ge i_0+21\), with \((m',M')\). Only finiteness and positivity of \((m',M')\), uniformly in \(i\), are used. \ensuremath{\blacksquare} \emph{Check:} at \(R=4\) and \(\mu=1\), \(m'/m\in[2.8\cdot10^{-16},1.6\cdot10^{-15}]\) across the interval of \(p_\gamma\) (SC S5d, S5f). Shift 21 works for every \(\mu\) (S19 \S{}15 item 3).

\hypertarget{ln-a_0-p-lemma-14.0_lcdt2-2.5-e-value-recomputed-by-v25-exact-fubini-number-sc-s4ac}{%
\subsubsection{\texorpdfstring{8.5 \(A_0\) {[}P: Lemma 14.0\_LCDT(2) (\S{}2.5); E; value recomputed by V25 (exact Fubini number); SC S4a--c{]}}{8.5 A\_0 {[}P: Lemma 14.0\_LCDT(2) (\S{}2.5); E; value recomputed by V25 (exact Fubini number); SC S4a--c{]}}}\label{ln-a_0-p-lemma-14.0_lcdt2-2.5-e-value-recomputed-by-v25-exact-fubini-number-sc-s4ac}}

\begin{itemize}
\tightlist
\item
  \textbf{Red metric.} By \S{}2.5, \(A_0^{k_*}=u+\mu s\sum_{i\ge1}i^{k_*}\big(s/(1-s)\big)^i\) with \(s=s(\mu)\); at \(\mu=1\), \(A_0^{k_*}=\frac23+\frac23\mathrm{Fub}(k_*)\). At \(k_*=48\): \(A_0^{48}=2.6081943043\cdot10^{68}\), \(A_0=26.628114483239\) and \(2/A_0=0.075108585\).
\item
  \textbf{Triangulation metric.} \((A^T_0)^{k_*}=u+E[\delta_1^{k_*};\text{face step}]\in[1,A_0^{k_*}]\) (\S{}2.3), so \(1\le A^T_0\le A_0\) and \(2/A^T_0\le2\).
\item
  \textbf{Use.} As in BN \S{}8.5, \(A_0\) and \(A^T_0\) are used only through \(0<A_0<\infty\): in the lower bound \(B\ge A_0K^{-1}2^{sj}\) and in the extra term \(2/A_0\) of \(C_T\) in edit E1.
\item
  \textbf{Along the \(\mu\)-line} (S19 \S{}15; SC S4). \(A_0(k_*=48)=7.15,\ 9.94,\ 20.12,\ 26.63,\ 36.20,\ 110.8,\ 769.9\) at \(\mu=100,20,2,1,0.5,0.05,0.001\), and \(A_0\to\infty\) as \(\mu\to0\) (because \(s/(1-s)\to1\)). It is finite for every \(\mu\) and \textbf{not uniform}.
\end{itemize}

\hypertarget{ln-the-perturbation-constant-at-a-cut-void}{%
\subsubsection{8.6 The perturbation constant at a cut {[}void{]}}\label{ln-the-perturbation-constant-at-a-cut-void}}

BN \S{}8.6 is numerical, and BN uses it in no proof. BP-L classifies it as void for LCDT (BP-L \S{}2.7). It was not recomputed, and nothing here depends on it.

\hypertarget{ln-other-constants-s19-14-k-1.1-2.2-4.1-9-bp-l-5.4-ref.-v25-s19-v24-k}{%
\subsubsection{8.7 Other constants {[}S19 \S{}14; K \S{}1.1, \S{}2.2, \S{}4.1, \S{}9; BP-L \S{}5.4; ref. V25 (S19), V24 (K){]}}\label{ln-other-constants-s19-14-k-1.1-2.2-4.1-9-bp-l-5.4-ref.-v25-s19-v24-k}}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Constant
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Value (\(\mu=1\))
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
General \(\mu\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Used in
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Check
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(s(\mu)\), \(u\), \(1-u\) & \(1/3\), \(2/3\), \(1/3\) & \(u=\mu s^2(1-s)/(1-2s)^2\), \(1-u=\mu s^2/(1-2s)\) & everywhere & SC S1a--g \\
\(\Sigma\): eigenvalues, \(\det\), \(\rho\) & \(1/3,5\); \(5/3\); \(-7/8\) & \(1+\rho=s(1-2s)/(2(1-s)^2)\) & Lemma 2.2\_LCDT, (6.3) & SC S1c, S1e, S1f \\
\(\Sigma_{\rm ep}=\Sigma/u\) & \(\det=15/4\) & Wald & \S{}\S{}4, 7 & SL T3b \\
\(\nu_{\rm ep}\) atoms at \((1,-1),(0,0),(-1,0),(0,1)\) & \(2/3,\ 2/27,\ 2/81,\ 2/81\) & \(u,\ u\mu s^2,\ u\mu s^3,\ u\mu s^3\) & (6.2); strong aperiodicity & SL T3a \\
exponential-moment threshold of \(\lvert\xi\rvert_1\) & \(\log1.5=0.4055\) & \(\log(1/(2s))\) & Lemma 2.2\_LCDT & SC S2c \\
threshold of the face size \(i_r\) & \(\log2=0.6931\) & \(\log((1-s)/s)\) & Lemma 9.2(ii), E1 & SC S3 \\
\(c_\nu\) (torus bound, step law) & \(1/(27\pi^2)=0.0037526\) (grid minimum \(0.013509\)) & \(\mu s^3/\pi^2\) & (6.1), Lemma 4.1 & SL T2; SC S3f \\
\(c_{\rm ep}\) (torus bound, epoch law) & \(4/(81\pi^2)=0.0050035\) & \(2u\mu s^3/\pi^2\) & (6.2), (L) & SL T3c \\
\(C_1\) (free local bound (L)) & \(2187\pi/32=214.71\) (true value \(\approx0.083\)) & \(\pi/(8u^2\mu^2s^5)\) & Lemma G-a via (L) & SL T8 \\
\(C_3=E\lvert\xi\rvert^3\) & \(24.0577\) & finite & Lemma 4.1 & SL T5 {[}N; only finiteness used{]} \\
\(\lambda_{\min}/(2c_\nu)\) & \(44.4\) & \(>\pi^2/2=4.9348\) on the whole line (infimum as \(s(\mu)\to0\), not attained; V27 C8) & (6.3) & SC S3h; V27 \\
cone exponent \(p\) & \(\pi/\arccos(7/8)=6.21654\) & \(\ge6.2165\) & (19.6), (19.9) & SC S3g \\
\(\theta_*\), \(\theta_0\), \(K_0\) (K \S{}1.1) & \(0.217239\), \(0.108619\), \(1.791480\) & continuous in \(\mu\) & Lemma L & \texttt{lc\_\allowbreak{}K\_\allowbreak{}law} (2) \\
\(m_\nu\), \(\kappa_L\), \(c_3\) (Lemma L) & \(4/2187\), \(164.4\), \(7.60\cdot10^{-4}\) & continuous in \(\mu\) & Lemmas L, G-b & \texttt{lc\_\allowbreak{}K\_\allowbreak{}law} (2) \\
\(c\) (Lemma G-b) & \(c_3/100\) (\(\eta=1/10\)) & --- & Lemma G-b & --- \\
\(c_0=\lim n^{p+1}q_n(x_0,x_0)\) & \(61.40\) at \(n=2048\), \(62.06\) at \(n=8192\) (increasing) & \(\in(0,\infty)\) & (19.4), Lemma 9.1 & \texttt{lc\_\allowbreak{}kernel.\allowbreak{}log}, \texttt{lc\_\allowbreak{}K\_\allowbreak{}dp.\allowbreak{}log} {[}N; only \(0<c_0<\infty\) used{]} \\
\(\lim n^{p/2}P_{x_0}(\tau>n)\) & \(1.4656\) at \(n=2048\), \(1.4691\) at \(n=8192\) & \(\in(0,\infty)\) & (S) at \(x_0\) & \texttt{lc\_\allowbreak{}K\_\allowbreak{}dp.\allowbreak{}log} {[}N{]} \\
\(\sup_\Delta f_{n,l}/(1+\lvert\Delta\rvert/\sqrt l)^p\) & \(7.94\) (at \(\Delta=0\)) & finite & (19.6) & \texttt{lc\_\allowbreak{}kernel.\allowbreak{}log} {[}N{]} \\
max-face threshold & \(9\log_2(n+1)\); failure probability \(\le C(n+1)^{-0.78}\) & any \(A>(p+2)/\log((1-s)/s)\) & Lemma 9.2(ii), E1 & SM S3 \\
epoch clock & \(\max_j\lvert\tau_j-j/u\rvert/n=0.045\) at \(n=401\) (sampled) & Bernstein, \(Cn^{p+2}e^{-c\varepsilon^2n}\) & Lemmas 9.2--9.3 & SM S1, S2, S5 {[}N{]} \\
end constants & first epoch window within 1 of \(S\); last epoch and final SE within 4 (red), 3 (\(d_T\)) & same & (19.15) & SM M1, M6, M8 (conflict 6: E\textquotesingle s 7 and 5 are for another convention) \\
\(q=s_{\min}/4-1/48\) & \(0.021536\) & \(>0\) & (14.7), Prop. 8.1 & SC S5b \\
glue density; faces per epoch; \(E[i+j\mid\text{face}]\); triangles per epoch & \(u=2/3\); \(1/2\); \(4\); \(2\) & --- & Lemmas 13.J, 14.1, 19.4 & BP-L \S{}5.4 \\
volume ratio \(\lambda\) & 2 (unchanged) & 2 & RN Theorem 1.10 & --- \\
\end{longtable}

\hypertarget{ln-uniformity-on-the-mu-line-p-for-the-listed-items-s19-15-k-prop.-8.1-e-3.5-ref.-v25-v24}{%
\subsubsection{\texorpdfstring{8.8 Uniformity on the \(\mu\)-line {[}P for the listed items; S19 \S{}15, K Prop. 8.1, E \S{}3.5; ref. V25, V24{]}}{8.8 Uniformity on the \textbackslash mu-line {[}P for the listed items; S19 \S{}15, K Prop. 8.1, E \S{}3.5; ref. V25, V24{]}}}\label{ln-uniformity-on-the-mu-line-p-for-the-listed-items-s19-15-k-prop.-8.1-e-3.5-ref.-v25-v24}}

The map \(s\mapsto\mu(s)=(1-2s)^2/(s^2(2-3s))\) is a continuous, strictly decreasing bijection \((0,1/2)\to(0,\infty)\), and \(\alpha\in(1/4,4)\mapsto\mu(\alpha)\) covers \((0,\infty)\) (LN \S{}5; K \S{}8; S19 \S{}15). SC S3 scans 20,001 values of \(s\).

\textbf{8.8.1 Uniform statements {[}P; S19 \S{}15; SC S3, S6{]}.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(\rho\) and \(\gamma\) are extremal at \(\mu=1\) (\S{}8.1).
\item
  \(k_*=48\) works everywhere (\S{}8.2).
\item
  The chart and shift 21 work everywhere (\S{}\S{}8.3--8.4).
\item
  Positivity: \(c_\nu\), \(c_{\rm ep}\), \(\lambda_{\min}>0\) and \(\lambda_{\min}/(2c_\nu)>\pi^2/2=4.9348\) on the whole line (infimum as \(s(\mu)\to0\), not attained; SC S3f, S3h; V27 C8).
\end{enumerate}

\textbf{8.8.2 Kernel constants (K Prop. 8.1) {[}ref. V24{]}.}

\begin{itemize}
\item
  \textbf{(a) {[}P{]} Explicit constants.} These are continuous functions of \(\mu\in(0,\infty)\), hence bounded above and below by positive constants on every compact \(I\subset(0,\infty)\):

  \begin{itemize}
  \tightlist
  \item
    \(s\), \(u\), \(\Sigma_{\rm ep}\), \(\rho\), \(\theta\), \(p\), \(M\), \(\|M\|\) and \(|\det M|\);
  \item
    \(\nu_{\rm ep}(0,0)\), \(m_\nu\) and \(C_1\);
  \item
    \(\theta_*\), \(\theta_0\), \(K_0\), \(\kappa_L\), \(c_3\), \(c\), \(K_*\), \(B_G\) and \(B_L\);
  \item
    for a fixed \(R\): \(C_U\), \(U_{\min}\) and \(U(x_0)\).
  \end{itemize}

  \emph{Proof outline} (K \S{}8). The inverse of \(s\mapsto\mu(s)\) is continuous. Everything listed except \(\theta_*\) is an algebraic or elementary function of \((s,u,\mu)\). \(\theta_*\) is the unique root in \((0,\log(1/(2s)))\) of \((1-u)g(\theta)=1\), with \(g\) continuous and strictly increasing from \(g(0)=1\) to \(+\infty\), so it is continuous too.
\item
  \textbf{(b) {[}P{]} Conditional uniformity.} Let \(I\) be compact. Suppose DW-rev Thm 3(a) holds for every \(\mu\in I\) with constants \(C(\mu)\le\bar C\) and \(R_S(\mu)\le\bar R\). Then (S) holds for every \(\mu\in I\) with the common \(\bar R':=\max(\bar R,1)\) and the common constant \(C_S':=\bar C\cdot\sup_{\mu\in I}(\pi^2/4)2^{(p+1)/2}/\sin(\theta/2)\). Moreover \(C_a\), \(C_a'\), \(C_0\), \(R_0\), \(N_0\), \(C_*\), \(C_q\), \(C_K\), \(c_+\) and \(\varepsilon(\cdot)\) are bounded on \(I\), uniformly in their other arguments. Under (d), \(C_6\) and \(C_{a,b}\) are bounded on \(I\) as well.

  \emph{Proof outline} (K \S{}8). For \(R\le R'\) and \(z\in\bar K\), \(u(z+Re_0)\le(\pi^2/4)2^{(p+1)/2}\sin(\theta/2)^{-1}u(z+R'e_0)\) (from the proof of Lemma U(iii)). Each listed constant is an explicit monotone function of quantities bounded by (a) and by \(\bar C\), \(\bar R'\). \(R_0\) and \(N_0\) are least solutions of inequalities that stay true for larger arguments. \ensuremath{\blacksquare}
\item
  \textbf{(c) {[}X; not needed; "likely true" (K){]} Uniform DW-rev constants.} That \(C(\mu)\) and \(R_S(\mu)\) can be chosen bounded on compact sets. The proof of DW-rev Thm 3(a) (its Lemmas 20, 22, 23) uses the law of \(M\xi\) through its moments and through Brownian approximation, and the cone through \(\theta\), all continuous in \(\mu\) by (a). The proof was not tracked.
\item
  \textbf{(d) {[}X; not needed{]} Uniform \(c_-\).} That \(\inf_{\mu\in I}c_-(\mu)>0\). This would follow from (c) and a version of DW Thm 6 that is uniform on \(I\). Numerically \(c_-=\nu_{\rm ep}(0,0)=u\mu s^2\) for every \(\mu\) tested (K \S{}6, Remark 1).
\end{itemize}

\textbf{8.8.3 What is not uniform} (each holds for every fixed \(\mu\)) {[}S19 \S{}15; E \S{}3.5; K \S{}8; split into two lists: \textbf{new}, V27 C9{]}.

\emph{Bounded above and below on compact \(\mu\)-sets, but degenerate at the ends of the line} (continuous in \(\mu\); V27 \S{}3, Target 3):

\begin{itemize}
\tightlist
\item
  \(A_0(k_*=48)\) (\S{}8.5): \(A_0\to\infty\) as \(\mu\to0\).
\item
  \(c_\nu=\mu s^3/\pi^2\), \(c_{\rm ep}\) and \(C_1\): \(c_\nu=8.4\cdot10^{-6}\) at \(\alpha=3.9\) and \(1.7\cdot10^{-3}\) at \(\alpha=0.26\); \(\mu s^3\to0\) at both ends of the line.
\item
  The cone exponent \(p\to\infty\) at both ends (\(p=23.3\) at \(\alpha=3.9\), \(16.1\) at \(\alpha=0.26\)).
\item
  The exponential-moment thresholds \(\log(1/(2s))\) and \(\log((1-s)/s)\) tend to 0 as \(\mu\to0\).
\item
  As \(\mu\to0\) or \(\infty\), \(\gamma\to0\) and \(Q_\gamma\to\infty\), so constants such as the chart constant and the cone exponent degenerate (E \S{}3.5).
\end{itemize}

\emph{Not known to be bounded even on compact \(\mu\)-sets} (\textbf{X}, not needed; \S{}8.8.2 (c), (d)):

\begin{itemize}
\tightlist
\item
  The kernel constants \(C_S\), \(R_S\) (DW-rev) and \(c_\pm\) of Lemma G-c.
\end{itemize}

\textbf{8.8.4 Why uniformity is not needed} {[}K \S{}8; E \S{}3.5; S19 \S{}15{]}. Theorems R and T are stated for each fixed \(\mu>0\), and every constant of Sections 13--19 may depend on \(\mu\). Uniformity would matter only for statements made simultaneously over \(\mu\), such as continuity of the limit in \(\mu\) or a regime \(\mu_n\to\mu\). Neither is claimed. For the kernel inputs, \S{}8.8.2 (b) reduces any such statement to (c) and (d). The subsequential constants \(\Lambda\) and \(\Lambda_T\) of Prop. 19.5\_LCDT depend on \(\mu\) and are not determined; nothing is claimed about their dependence on \(\mu\).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{ln-trust-base}{%
\subsection{9. Trust base}\label{ln-trust-base}}

Theorem R rests on conditions (1)--(3) and (6) of \S{}0.1: RN Theorem 1.10 with RN\textquotesingle s trust base (\S{}9.2), the reused parts of BN with BN\textquotesingle s trust base (\S{}9.2) and the plan BP-L for the "V by BP-L" rows, the external results of \S{}9.1, and LN. Theorem T rests in addition on conditions (4)--(5). Both rest on the in-note statements with their tags. "Checked" below means that a fragment author or a referee opened the cited version and compared the statement with its use. "Re-checked" names the referee.

\hypertarget{ln-external-results-versions-and-statement-numbers}{%
\subsubsection{9.1 External results (versions and statement numbers)}\label{ln-external-results-versions-and-statement-numbers}}

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Work (version)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Statements
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Used for
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Status; who read it
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
DW-rev arXiv:2112.10244v1 & Thm 3(a) (uniform survival in cones) & (S) (\S{}4.4), hence Lemmas G-a, G-b, Cor. M, (K1)--(K4) and Section 19 & C; \textbf{load-bearing} here (in BN it was a cross-check only). K quoted it and checked it against the text; V24 re-checked. \textbf{Preprint, version 1 only} (\S{}9.4) \\
DW arXiv:1110.1254v3 & Thm 1 (survival asymptotics); Thm 3 (conditioned marginal); Thm 5 (local limit); Thm 6 (local value); Example 2 (correlated quadrant); \S{}1.4 (strong aperiodicity) & (LLT) \S{}4.5; Lemma G-c \S{}4.8; Remark M2 \S{}4.7; (19.9) \S{}7.4 & C; K; V24 (F4: covolume factor; F5; F8: DW Thm 3 replaces DuW Thm 1 in Remark M2) \\
DuW arXiv:1508.07966v3 & p. 4 and Remark 5 (the hypothesis \(x\in K_+\), \(y\in\tilde K_+\) added to DW Thm 6); Thm 4 (invariance principle in cones) & Lemma G-c; the excursion limit (\S{}7.4, through LN Prop. A) & C; K; V24. DuW Thm 1 is not needed (V24 F8) \\
Zai98, ESAIM: P\&S 2 (1998) 41--108 & Cor. 1.4 (a.s. \(O(\log n)\) coupling under exponential moments) & Lemma 2.2\_LCDT (\S{}5.2) & C; quoted verbatim in S15 \S{}2.1 and checked against the journal version by V16 \S{}3.1 (bipolar); hypotheses checked for the LCDT step law by S19 (SC S2) and V25 \\
Kallenberg, FMP, 2nd ed. & Lemma 3.22 (randomization), Thm 6.10 (transfer), Thm 4.30 (Skorokhod coupling) & Def. 2.1\_LCDT, Lemma 2.2\_LCDT, Theorem 2.5\_LCDT & C; numbers as confirmed in BN \S{}5.4 and BN \S{}9.1 (secondary sources; the book itself was not read) \\
Billingsley, 2nd ed. & Thm 6.7 (Skorokhod representation) & Theorem 2.5\_LCDT & C; number confirmed in the book (BN \S{}9.1) \\
KMSW arXiv:1511.04068v2 & Thms 1--2 and \S{}2 (sewing bijection) & Theorem 13.1\_LCDT(a) (\S{}2.1) & C; E; V25 \\
FNS24 arXiv:2105.06955 & Prop. 2.8, Lemma 2.7, Thm 3.1 (walk encoding of transversal structures); Thm 4.3 (face law, \(\rho\), \(G=27/2\) at \(\alpha=1\)) & \S{}1.3, Theorem 13.1\_LCDT(a); credit (\S{}0.3) & C, through LN; E \\
GHS arXiv:1711.00723v3 & \S{}3.3.2 (infinite-volume construction), \S{}3.3.4 & Theorem 13.1\_LCDT(c); (13.4)\_LCDT & C; E; V25 \\
GN (BN\textquotesingle s trust-base file) & Lemma G.1, Thm G.2, Props G.3, G.4 (GHS Lemmas 3.11, 3.13, 3.14 proved) & Theorem 13.1\_LCDT(c); Lemmas 13.G(g), 13.G\_T(g); Def. A\_T Remark 1 & P given C in BN (ref. V21); E checked that the proofs use no step with \(i=0\) or \(j=0\) (\S{}2.1); V25 \\
DG arXiv:1807.01072v3 & Thm 1.2 (bounds on \(d_\gamma\), branch \(\gamma\le\sqrt{8/3}\)); Thm 1.6, case 4, (1.12) (volume growth; "biased" clause, through GHS v3 \S{}3.3.4, (3.20)--(3.21)) & \S{}\S{}8.1--8.2 (\(k_*=48\)); (13.4)\_LCDT and (13.4)\_T & C; Thm 1.2 re-read from the PDF by V25; Thm 1.6 case 4 checked in BP-L \S{}4.1 and E (proof by reference to DG; \S{}10.1); membership of the red skeleton: \S{}2.5 (v2.3, O-88) \\
GHMS arXiv:1510.04687v2 & Thm 1.1 (correlation \(-\cos(4\pi/\kappa')\), stated for \(\gamma\in(0,\sqrt2)\)); L. 1.4, 1.8 & identification of \(\gamma(\mu)\) (\S{}3.1); \S{}3 rows R2, R6, R8 & C; E; V25 \\
DMS arXiv:1409.7055v4 & L. 8.2, 8.11, 8.12; Thms 1.9, 1.11; \S{}8.2 ((8.9), L. 8.8 through CS) & \S{}3 (BN \S{}3 inputs at \(\kappa'(\mu)\)); \S{}5 (the cone law) & C; via K12 and CS as in BN; E checked the \(\kappa'\)-dependence (R1--R10); V25 \\
IG4 arXiv:1302.4738v2 & Thms 1.1, 1.7, 1.9, 1.12; (3.14)--(3.15); \S{}2.3 & \S{}3 rows R4--R7 (rules G1(a)--(d)) & C; via K12, as in BN; E; V25. IG4 Prop. 4.9 is not used here (conflict 15) \\
MS15 arXiv:1506.03804v4 & Thm 1.1, branch \(\gamma\le\sqrt2\) & root fibre (\S{}3); the excursion limit (\S{}7.4); Lemma 19.2\_LCDT & C; as in BN; the branch applies on the whole \(\mu\)-line (\S{}8.1) \\
The other continuum inputs of BN \S{}3 at \(\kappa'(\mu)\): GMS v3, RS v4, Survey v2, Benoist v1, LR15 v2, IG1, CHG, QZIP/She16; CS and K12 & as listed in \S{}3 rows R1--R10 & \S{}3 (BF1--BF5, G0--G4, Theorem D) & C; E \S{}3 checked each condition as a function of \(\kappa'\) (script: 200,000 values of \(\kappa'\in(8,10^8]\)); V25 re-checked. \textbf{V25 advisory 8 (an audit of the R1--R10 citations against the cited texts) was not executed} (\S{}10.3) \\
LN (\texttt{recherche2/\allowbreak{}lcdt/\allowbreak{}arxiv/\allowbreak{}main.\allowbreak{}tex}; Zenodo 10.5281/zenodo.24981392) & Props 2.1, 3.2, 4.1, A (= 6.1), B (= 6.2); Lemmas 2.2, 3.1; \S{}5 ((5.1)--(5.2), (crit)) & \S{}1 (model, dictionary, \(\mu\)-line, encoding, finite-volume law); the excursion limit; (13.4)\_T; palindromy (conflict 16) & C; \textbf{the project\textquotesingle s own earlier note, not refereed} for this verification; read by E, K and S19; condition (6) of \S{}0.1 (V27 C12) \\
Standard results & lattice local limit theorem (with covolume factor); Fourier inversion on \(\mathbb Z^2\); Donsker\textquotesingle s invariance principle (compound Poisson form); Bernstein\textquotesingle s inequality & (LLT) \S{}4.5; (6.1)--(6.3) \S{}5.5; Lemma 15.4\_LCDT; epoch clock \S{}7.2 & standard; no book reference given \\
Credit only (not used in a proof) & Var03 eq. (3.23), \S{}0.4; DW Lemmas 27--28; DRTW Prop. 8; GM Conjecture 1.7; LR eq. (4) & \S{}0.3 (novelty, PAT-L), \S{}1.1 (the weight) & read by PAT-L or by K; Var03 does not apply (finite span and ellipticity fail; \S{}4.6) \\
\end{longtable}

\hypertarget{ln-inherited-trust-bases-of-rn-and-bn}{%
\subsubsection{9.2 Inherited trust bases of RN and BN}\label{ln-inherited-trust-bases-of-rn-and-bn}}

\begin{itemize}
\tightlist
\item
  \textbf{RN (condition (1)).} RN Theorem 1.10 with its RN status, and RN \S{}4 for every RN or source statement used verbatim (RN \S{}4.1 external literature, \S{}4.2 source statements used but not re-proved, \S{}4.3 steps seen by one referee, \S{}4.4 what is not certified). RN\textquotesingle s combined internal estimate is \(\approx0.62\) for the tree half and \(\approx0.41\) for the bipolar note (RN \S{}4, per V22 and V23).
\item
  \textbf{Use of RN Theorem 1.10 below \(\gamma=\sqrt2\).} RN Theorem 1.10 is stated for \(\gamma\in(0,2)\) (RN \S{}1.13). The source\textquotesingle s Section 8 assumes \(\sqrt2\le\gamma<2\), and the extension to \(\gamma\in(0,\sqrt2)\) is RN\textquotesingle s, not the source\textquotesingle s (BN \S{}9.2, V17 F6). BN used it at \(\gamma=\sqrt{4/3}\). This note uses it at \(\gamma(\mu)\in(0,0.8022]\), further below \(\sqrt2\). The range \(\gamma<\sqrt2\) of RN\textquotesingle s extension is therefore part of condition (1). Neither BN, nor V24--V27, nor this note re-verified it (V27 \S{}5).
\item
  \textbf{BN (condition (2)).} BN \S{}9 for every BN statement reused here: BN \S{}9.1 (external results, including the BN \S{}3 continuum inputs through K12 and CS), \S{}9.2 (BN\textquotesingle s inheritance of RN), \S{}9.3 (items seen by one referee or by none), \S{}9.4. In particular every reused BN statement carries its BN status. The P-sk transfers of BN (Lemmas 14.2--14.4\_bp, Props 2.13\_bp, 2.17\_bp, 19.5\_bp, Lemmas 2.18\_bp, 19.2\_bp, Prop. 2.20\_bp, \S{}19.5\_bp, Lemma 15.4\_bp) are used here through their LCDT versions at the same level of sketch. BN\textquotesingle s end-to-end internal estimate is \(\approx0.41\); the external reviews of BN gave about 35\% (ChatGPT) and 0.15--0.2 unconditional (Fable) (BN \S{}0.5).
\item
  \textbf{Source.} RN and BN rest on the AI-written, unrefereed source preprint. This note cites it only through RN and BN.
\end{itemize}

\hypertarget{ln-items-seen-by-one-referee-or-by-none}{%
\subsubsection{9.3 Items seen by one referee, or by none}\label{ln-items-seen-by-one-referee-or-by-none}}

\begin{itemize}
\tightlist
\item
  \textbf{One cold referee per fragment, and one for the whole note.} K was seen by V24 only, E and S19 by V25 only, and T26-L by V26 only. V27 refereed version 1 of this note as a whole. It checked the proof path in detail at the points listed in V27 \S{}3 (Target 5), and the rest at the level of statements, proof outlines and inventories, not every fragment proof line by line (V27 \S{}5).
\item
  \textbf{Seen by no referee.} BP-L (the plan), PAT-L (prior art; one pass) and LN (the project\textquotesingle s earlier note) were not refereed for this verification. Statements cited from LN ({[}C: LN ...{]}) rest on LN alone (condition (6)). V27 spot-checked LN\textquotesingle s encoding through the face-polynomial and kernel identities (exact match) and read the proof of LN Prop. 4.1.
\item
  \textbf{"V by BP-L".} The BN \S{}6 rows marked "V by BP-L" (\S{}6.1) and Section 17 for the red metric (\S{}7.1) are used for LCDT on the strength of BP-L\textquotesingle s classification. No LCDT fragment re-read them for the LCDT model. V27 checked the \S{}6 rows at the level of statements and BN proof outlines, and Section 17, for \(d_{\rm red}\) and for \(d_T\), at the level of V22\textquotesingle s S1--S15 inventory (\S{}7.1). Neither check is a line-by-line re-proof (V27 \S{}5); for \(d_T\) this is condition (5).
\item
  \textbf{Read by a referee, but not sentence by sentence.} V25 did not re-read S19\textquotesingle s Lemmas 3.10, 3.11, 19.2 and Prop. 19.5 sentence by sentence (V25 scope note). V26 checked T26-L\textquotesingle s verbatim transfers (\S{}\S{}9--10 of T26-L) for T-specific content, not against every BN sentence (V26 \S{}7).
\item
  \textbf{Single checks of external citations.} DW-rev Thm 3(a), DW Thms 1, 3, 5, 6 and DuW Remark 5 (K and V24); DG v3 Thm 1.2 (BP-L, E and V25, from the PDF); DG v3 Thm 1.6 case 4 (BP-L and E); the R1--R10 conditions as functions of \(\kappa'\) (E and V25; the citations themselves are inherited from BN, K12 and CS). Each was read by one author and one referee, both instances of the same system (\S{}9.4).
\item
  \textbf{Author only (this note).} Every passage marked \textbf{"new"}: the unified notation and the "two meanings of \(s\)" remark; the formulation of Theorems R and T and their conditions (\S{}0.1); the reuse table (\S{}0.2); the conflict register and its resolutions (\S{}0.5), including the resolution of the palindromy conflict (row 16) by LN Prop. 4.1, which V27 confirmed by script; the wording of every referee correction as applied here. V27 read the version-1 passages as part of the whole note; the wording of the V26 and V27 corrections in version 2 has been checked by its author only. These passages are listed in \texttt{changelog.\allowbreak{}md} \S{}\S{}4--6.
\end{itemize}

\hypertarget{ln-what-the-verification-does-not-certify}{%
\subsubsection{9.4 What the verification does not certify}\label{ln-what-the-verification-does-not-certify}}

\textbf{No human referee has read any part of this note, its fragments, RN or BN. The fragment authors, the referees V24--V27 (and the referees of RN and BN), and the assembler of this note are all instances of one AI system.} Their checks are not independent in the sense in which two human referees are: an error of understanding shared by the system can pass every check. The referee probabilities (\S{}0.4) are that system\textquotesingle s subjective estimates. No external review of this note exists; the external reviews of BN (\S{}9.2) did not see any LCDT material.

This verification does not certify:

\begin{itemize}
\tightlist
\item
  that RN Theorem 1.10 is correct (condition (1)), in particular its extension to \(\gamma<\sqrt2\), nor anything in RN\textquotesingle s or BN\textquotesingle s trust base (\S{}9.2);
\item
  that \textbf{DW-rev Thm 3(a)} is correct: it is an arXiv preprint, and only \textbf{version 1} was read. It is the one external input on which Lemmas G-a and G-b rest (\S{}4.4);
\item
  that the published versions of the other cited works prove what is attributed to them (only the arXiv versions, the journal version of Zai98 and, for theorem numbers, Billingsley\textquotesingle s book were read), nor that the cited statements apply beyond the checks recorded in \S{}9.1;
\item
  the R1--R10 citations of \S{}3 beyond the parameter arithmetic: V25\textquotesingle s advisory audit (item 8) was not executed (\S{}10.3);
\item
  the BN statements used under "V by BP-L", and Section 17 for LCDT, beyond BP-L\textquotesingle s classification and V27\textquotesingle s check of statements, outlines and the S1--S15 inventory (\S{}9.3); the T forms of Theorem 17.3 and Prop. 3.8 beyond that inventory (\S{}7.1);
\item
  the P-sk steps beyond the level of sketch at which they are written (Lemmas 14.2--14.4\_LCDT and \_T, Lemma 15.3\_LCDT, Lemma 15.4\_LCDT, Props 2.13, 2.17, 19.5, Lemmas 2.18, 19.2, Prop. 2.20, \S{}19.5, in their LCDT and T forms);
\item
  T26-L beyond V26\textquotesingle s single check;
\item
  anything stated by LN, which was not refereed (\S{}9.3);
\item
  the "new" passages of this note, which only their author has checked;
\item
  anything numerical beyond the finite instances that the scripts check. Scripts are checks, not proofs; {[}N{]} items are illustrations.
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{ln-gap-table-and-remaining-x-items}{%
\subsection{10. Gap table and remaining X items}\label{ln-gap-table-and-remaining-x-items}}

\hypertarget{ln-gap-table}{%
\subsubsection{10.1 Gap table}\label{ln-gap-table}}

Status: \textbf{P} = repaired by a proof (P-sk where so marked); \textbf{C} = reduced to a cited statement (\S{}9.1) or to a BN statement with its BN status; \textbf{X} = open. A "gap" is a place where BN does not transfer to LCDT as written, or where the plan BP-L asserted something without proof. The referee corrections themselves are mapped item by item in \texttt{changelog.\allowbreak{}md}.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1429}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1429}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1429}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1429}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1429}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1429}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 12\tabcolsep) * \real{0.1429}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\#
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Gap
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Origin
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Repair
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Where
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Status
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Referee
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
G1 & BN\textquotesingle s proof chain for the kernel bound (BN \S{}4: polynomial harmonic function, exact Doob drift, Lemma C0, Prop. H) does not transfer: the cone exponent \(p\) is irrational, so there is no polynomial harmonic function & BP-L H1, \S{}2.3 & (S) from DW-rev Thm 3(a); Lemmas G-a, G-b (strong induction), G-c; (K1)--(K4), with entrance from or exit to \(x_0\) only & \S{}4 & P given C (DW-rev v1, DW v3, DuW v3) & V24 \\
G2 & Meander moments without log loss & BP-L \S{}3.4 & Cor. M and Lemma T from Lemma G-b & \S{}4.7 & P given C & V24 (F6, F8) \\
G3 & Fixed \(k\) gives a random step length; Section 19 in step time does not apply & BP-L H4 & Section 19 in epoch time; units \(\mathsf B_n=B_{\lceil n/u\rceil}\); Lemmas 9.1--9.3 & \S{}7 & P, P-sk given C & V24, V25 \\
G4 & (19.6): K and S19 dropped the in-block indicator & V24 F2 & keep \(\mathbf 1\{x+\Delta\in D\}\) & \S{}7.3, \S{}7.4 & P & V24 \\
G5 & (19.9): the local-limit constant & conflict 10 & \(c_K\) with the covolume \(\lvert\det M\rvert\) & \S{}4.5, \S{}7.4 & P given C & V24 (F4) \\
G6 & End blocks under reversal & BP-L \S{}3.1; conflict 13 & Lemma R at the epoch level; the reversal--swap identity & \S{}4.2, \S{}7.3 & P & V24 \\
G7 & Encoding: the LCDT support has no \((0,0)\), \((0,j)\) or \((-i,0)\) step & BP-L \S{}2.1 & Theorem 13.1\_LCDT; BN\textquotesingle s clauses for \(i=0\), \(j=0\), \((0,0)\) are vacuous & \S{}\S{}2.1--2.2 & P given C (KMSW, FNS24, LN, GN) & V25 \\
G8 & Blue edges: the full triangulation is not in BN & BP-L H3 & Lemma BL, Def. 13.F\_T, Lemmas 13.G\_T, 13.H\_T, 14.0\_T, Section 14\_T & \S{}2.3 & P given C; Lemmas 14.2--14.4\_T P-sk & V25 \\
G9 & Lemma 15.3: the aperiodicity sentence uses a \((0,0)\) step & conflict 8 & aperiodicity from differences of the support & \S{}2.5 & P & V25 \\
G10 & Lemma 15.4: the torus bound of L154 Lemma 3.3 fails (\(\nu(0,0)=0\)) & conflict 9 & new proof (6.1), \(c_\nu=\mu s^3/\pi^2\) & \S{}5.5 & P & V25 \\
G11 & Continuum facts at \(\kappa'(\mu)\in[24.866,\infty)\) instead of \(\kappa'=12\) & BP-L H5 & R1--R10 as conditions on \(\kappa'\); facts table & \S{}3 & C (citations, as in BN) and P (arithmetic) & V25 (advisory 8 not executed) \\
G12 & Volume growth (13.4) for LCDT & BP-L H2 & DG v3 Thm 1.6 case 4 ("biased" clause; GHS v3 \S{}3.3.4, (3.20)--(3.21) checked in \S{}2.5, v2.3, O-88) & \S{}2.5 & C (proof by reference to DG) & BP-L, E; V25 \\
G13 & Vertex and triangle measures & BP-L \S{}2.6; conflict 7 & vertex measure = epoch measure; exact triangle identity & \S{}7.7 & P & V25 (item 7) \\
G14 & Ends of the contour; window conventions & conflict 6 & \(O(1)\) ends, S19\textquotesingle s convention adopted & \S{}2.6, \S{}7.6 & P & V25 (items 4, 6) \\
G15 & BN Prop. 11.1 (model reduction) & BN & void: the walk sews the diamond itself & \S{}7.8 & P & V25 \\
G16 & Constants at \(\gamma(\mu)\): \(k_*\), chart, shift, \(A_0\) & BN \S{}8 & \(k_*=48\), \(a=2^{21/(\gamma Q_\gamma)}\), shift 21, exact \(A_0\) & \S{}\S{}8.2--8.5 & P given C (DG v3 Thm 1.2) & V25 (item 3) \\
G17 & Blue links whose witnesses lie in different runs (crossing bands, K.3 for blue links, K.4\ensuremath{{}^{\prime}}, Theorem 2.6(ii) across runs) & E \S{}2.5; S19 \S{}17.2 item 7 & Lemma D.6, Def. B\_T (composite rule), K.3\_T, K.4\ensuremath{{}^{\prime}}, Cor. T3.3\_T & \S{}6T & P given C (BF1(\ensuremath{\Leftarrow}), BF2, BF3); C\_fwd discharged by \S{}5 & V26 (corrections applied, \S{}10.4) \\
G18 & BP-L\textquotesingle s crossing rule is unsound & conflict 1 & the strict composite rule & \S{}6T.2, \S{}6T.8 & P & V26 (F2 applied) \\
G19 & The axioms A0--A4, A6 for \(d_T\) with locally determined costs & BP-L H3 & Lemma L\_T; Props 2.13\_T, 2.17\_T; Lemma 2.18\_T; Prop. 2.20\_T; Theorem 2.22\_T & \S{}\S{}6T.6--6T.7 & P-sk given C & V26 \\
G20 & BN \S{}6 rows for the red metric & BP-L \S{}2.5 & "V by BP-L"; bipolar residues corrected: the jump threshold in (ii\ensuremath{{}^{\prime}}), Lemma 9.1\_LCDT, bipolar numbers (V27 C1--C3) & \S{}6.1, \S{}6.2 & C (BN status); statements and BN proof outlines checked for LCDT, not line by line & V27 \\
G21 & Section 17 for the red metric & BP-L \S{}2.6 & "V by BP-L"; S1--S15 inventory checked (V27 C4) & \S{}7.1 & C (BN status); checked at inventory level, not line by line & V27 \\
G22 & T forms of Theorem 17.3 and Prop. 3.8 & S19 \S{}17.2 item 7; T26-L \S{}12.4 item 4 & Section 17\_T: a T source for each of S1--S15 (V27 C5) & \S{}7.1 & P-sk given C, at inventory level (condition (5)) & V27 \\
G23 & Palindromy of the face polynomial & conflict 16 & LN Prop. 4.1 (\(k\ge1\)) & \S{}4.8 & C; not used downstream & V27 (script; found in assembly) \\
G24 & Uniformity in \(\mu\) & K \S{}8 & not needed: the theorems are for fixed \(\mu\) & \S{}8.8 & (a), (b) P; (c), (d) X, not needed & V24 \\
\end{longtable}

\hypertarget{ln-remaining-x-items}{%
\subsubsection{10.2 Remaining X items}\label{ln-remaining-x-items}}

None of these is used in the proof of Theorem R or Theorem T.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{BN Lemma F at a general start} (the two-sided bound with a Gaussian factor at a general starting point). \textbf{X, not needed}: every kernel quantity of Section 19 has entrance from \(x_0\) or exit to \(x_0\) (K \S{}0; S19 \S{}17.1; \S{}4.9).
\item
  \textbf{Uniform DW-rev constants} \(C(\mu)\), \(R_S(\mu)\) on compact sets. \textbf{X, not needed; "likely true" (K Prop. 8.1(c))} (\S{}8.8.2).
\item
  \textbf{Uniform \(c_-\)} on compact sets. \textbf{X, not needed} (K Prop. 8.1(d)) (\S{}8.8.2).
\item
  \textbf{Inherited from BN, status as there:} the \(\theta\)-curve lemma has no book reference (BN \S{}3.4; V14 K6 not applied in BN), and SS13 L. 3.9 was not re-read (CS). Both enter \S{}3 exactly as in BN.
\end{enumerate}

\textbf{Not an X item, but checked only at the level of an inventory:} condition (5) of Theorem T, the T forms of Theorem 17.3 and Prop. 3.8 (\S{}7.1, Section 17\_T, P-sk given C; G22).

\textbf{No longer X:}

\begin{itemize}
\tightlist
\item
  K \S{}6 Remark 3 tagged palindromy for all \(k\) as {[}X{]}; it is {[}C: LN Prop. 4.1{]} for \(k\ge1\) and fails for \(k=0\) (conflict 16, \S{}4.8). T26-L uses no X item (T26-L \S{}12.1).
\item
  \textbf{F10a} (cosmetic; conflict 18) {[}closed in version 2: V27 C10{]}. S19 inherits L154 \S{}8 without the bracketed clause of (R1) (the gap durations among the cut parameters) and lists F10a as X (cosmetic). BN v2.2 closed it with that clause, as P (edit), after V20 \S{}5 checked that no consumer of Lemma 15.4 sees the gap density for the bipolar model. Version 1 noted that the check of the consumers for LCDT had not been done. V27 F10 supplies it: the gap durations enter only through the uniform 2D LCLT (15.10)\_LCDT (\S{}5.5), which is proved here. With the clause adopted, F10a is P (edit) here as well.
\end{itemize}

\hypertarget{ln-corrections-not-applied}{%
\subsubsection{10.3 Corrections not applied}\label{ln-corrections-not-applied}}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{V25 advisory 8} (E, S19): an audit of the R1--R10 citations against the cited texts. Recorded, not executed. The R1--R10 rows therefore rest on the citations inherited from BN, K12 and CS, with only the parameter arithmetic re-checked for \(\kappa'(\mu)\) (\S{}3, \S{}9.4).
\item
  \textbf{T26-L \S{}12.5} suggests changes to BP-L, E, S19 and the claims registry. The fragments are not edited. The substance is recorded here: the crossing rule (conflict 1), the open items of E \S{}2.5 and S19 \S{}17.2 item 7 (conflict 17), and the new statements (\S{}6T).
\item
  \textbf{Inherited from BN:} V14 K6 (a book reference for the \(\theta\)-curve lemma) was not applied in BN and is not applied here.
\end{enumerate}

Every correction of V24 (F1--F8), every item 1--7 of V25, every correction F1--F6 of V26 and every correction C1--C16 of V27 is applied (\texttt{changelog.\allowbreak{}md} \S{}\S{}1--2, 6). V27 C1 offers two forms; the second is applied (the explicit threshold is deleted and only K.1(b) is kept; \S{}6.2, \texttt{changelog.\allowbreak{}md} \S{}6). The fragments themselves are not edited: V26\textquotesingle s corrections are applied to the text of T26-L as integrated here.

\hypertarget{ln-v26-corrections-applied}{%
\subsubsection{10.4 V26: corrections applied}\label{ln-v26-corrections-applied}}

The V26 report (\texttt{reviews/\allowbreak{}V26\_\allowbreak{}T26\_\allowbreak{}full\_\allowbreak{}triangulation.\allowbreak{}md}) arrived at the end of assembly of version 1; its corrections are applied in version 2. \textbf{Verdict: correct, after one minor and six cosmetic corrections; no fatal or serious error.} None of the corrections changes a statement of Theorem 2.6\_T (V26 \S{}6). V26 wrote its own sewing, chart and reference graphs (\texttt{reviews/\allowbreak{}v26\_\allowbreak{}capture.\allowbreak{}py}; 55,114 configurations; all checks passed) and confirmed both \S{}8.1 counterexamples under the weak reading.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 8\tabcolsep) * \real{0.2000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\#
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Where in T26-L
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Where here (applied)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Correction (V26 \S{}6)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Severity
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
F1 & Remark 6.1\_T & \S{}6T.5, Remark 6.1\_T & "at most one rung" \ensuremath{\to} "one or more rungs"; list \(t_{p'}\), \(t'_{q'}\) for all of them; the conclusion is unchanged (K.3\_T) & minor \\
F2 & \S{}8.1 & \S{}6T.8, "Under the strict reading" (counterexamples 3 and 4) & add the strict-reading counterexamples (V26 \S{}4.5) and one sentence on the charitable reading (non-canonical links only) & cosmetic \\
F3 & \S{}8.2, \S{}11 C5, \S{}12.4 item 3 & \S{}6T.8 (double crossings, recount table); \S{}6T.9 gap 3 & state that out-of-window witnesses were dropped; recount with them (they are macroscopic); call the \(1/\log N\) rate a conjecture & cosmetic \\
F4 & Lemma L\_T; Def. B\_T & \S{}6T.7, Lemma L\_T; \S{}6T.2, Def. B\_T "Blocks" & index set \(a<t\le b\); the string of block \([p,q]\) is steps \(p,\dots,q\), so \(r=p_c\) is admissible & cosmetic (two items) \\
F5 & Prop. 2.13\_T(2) & \S{}6T.6, item 2 & drop \(c^T_m\), or use \([a,m-1]\) and \([m,b]\) (the first is applied) & cosmetic \\
F6 & \S{}0 item 2; comparison after D.6 & \S{}6T.1, "Comparison with Lemma D.3" & "disjoint, and covering every level except skipped levels equal to the gap minimum" instead of "partition" & cosmetic \\
\end{longtable}

\textbf{V26\textquotesingle s probabilities} (given the cited C and C\_fwd items): 0.97 for D.4\ensuremath{{}^{\prime}}, D.6, Def. B\_T, K.2\_T--K.4\ensuremath{{}^{\prime}}, Cor. T3.3\_T; 0.94 for Theorem 2.6\_T (i)--(ii), including blue links across runs and double crossings; 0.93 for Theorem 2.6\_T (ii\ensuremath{{}^{\prime}})--(iv), Lemma 2.11\_T, Prop. 2.13\_T (1), (5), Lemma 9.1\_T, Lemma L\_T; 0.88 for the P-sk transfers, conditional on BN\textquotesingle s P-sk being right; 0.88 for the whole file. V26 places the main residual risks outside T26-L: BF1(\ensuremath{\Leftarrow}) at \(\kappa'(\mu)\ge24.87\) (\S{}3.3), Theorem 2.5\_LCDT, and BN\textquotesingle s P-sk chain. Within T26-L the risk is in the verbatim transfers, which V26 checked for T-specific content but not against every BN sentence.

\textbf{V26 on the priority items.} Capture uses only BF1(\ensuremath{\Leftarrow}), as claimed; double crossings are permitted by the composite rule, so BF1\ensuremath{{}^{\prime}} is not needed for capture. The P-sk items (Prop. 2.17\_T, Lemma 2.18\_T, Prop. 2.20\_T, Theorem 2.22\_T) are fairly tagged. Blue-link costs break no axiom: not A3\textquotesingle s affine rule, and not A4\textquotesingle s certificate calculus (V26 \S{}4.8).

\textbf{Updates made with V26 in version 2.}

\begin{itemize}
\tightlist
\item
  "ref. pending (V26)" is replaced by "ref. V26" in every \S{}6T statement (V26\textquotesingle s verdict on each: \texttt{changelog.\allowbreak{}md} \S{}3.1), in \S{}6.1 (the row of Lemmas D.1--D.4), in \S{}0.6 and in \S{}7.8 (proof of Theorem T).
\item
  F1--F6 are applied at the places above; the inline "{[}V26 Fk{]}" flags of version 1 are replaced by short notes "{[}V26 Fk{]}" that record what changed.
\item
  The preamble, the Conventions (status labels, fragments table, referee reports), \S{}0.1 condition (4), \S{}0.4, \S{}0.5 rows 1 and 17, \S{}9.3 and \S{}9.4 are updated.
\end{itemize}

\hypertarget{ln-v27-corrections-applied}{%
\subsubsection{10.5 V27: corrections applied}\label{ln-v27-corrections-applied}}

V27 (\texttt{reviews/\allowbreak{}V27\_\allowbreak{}lcdt\_\allowbreak{}note\_\allowbreak{}referee.\allowbreak{}md}) is a cold referee report on version 1 of this note as a whole. \textbf{Verdict: no fatal and no serious error;} five minor and eleven cosmetic items, none of which changes a statement (V27 \S{}\S{}1, 6). Its probabilities are in \S{}0.4.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
\#
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Correction (V27 \S{}4)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Where here (applied)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Severity
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
C1 & bipolar jump threshold in BN Theorem 2.6\_bp(ii\ensuremath{{}^{\prime}}) & \S{}6.2, "The jump threshold in (ii\ensuremath{{}^{\prime}})" (explicit threshold deleted; K.1(b) kept); \S{}6.1 row of Theorem 2.6 & minor \\
C2 & Lemma 9.1\_LCDT via the proof of Lemma 9.1\_T; BN\textquotesingle s \(m=3j+1\) fails for \(\mu\le\mu^*\approx0.100456\) & \S{}6.2, Lemma 9.1\_LCDT; \S{}6.1 row of Lemma 9.1 & minor \\
C3 & disclaimer for bipolar numbers in reused prose & \S{}6.1, "Bipolar numbers in reused text" & cosmetic \\
C4 & label of Section 17 for \(d_{\rm red}\); S1--S15 source table & \S{}7.1 (heading, verification status, table); G21; \S{}0.2; \S{}0.6 item 6 & cosmetic \\
C5 & Section 17\_T: T sources of S1--S15, status P-sk given C & \S{}7.1 ("Section 17\_T"); \S{}0.1 condition (5); G22; \S{}0.5 row 17; \S{}6T.7; \S{}6T.9 gap 4; \S{}7.2; \S{}7.8 & minor \\
C6 & third bullet of Theorem T & \S{}0.1, Theorem T & cosmetic \\
C7 & least admissible \(k\) in \([33,48]\) & \S{}0.5 row 2; \S{}2.5, (14.1)\_LCDT; \S{}8.2 & cosmetic \\
C8 & \(\inf\lambda_{\min}/(2c_\nu)=\pi^2/2\) & \S{}5.5, (6.3); \S{}8.7 table; \S{}8.8.1 item 4 & cosmetic \\
C9 & split of the "not uniform" list & \S{}8.8.3 & cosmetic \\
C10 & close conflict row 18 (F10a) & \S{}0.5 row 18; \S{}5.5 (table and status); \S{}10.2 & cosmetic \\
C11 & apply V26 F1--F6 & \S{}6T; \S{}10.4 & minor \\
C12 & LN and BP-L as named conditions & \S{}0.1 conditions (2) and (6); preamble ("The project\textquotesingle s LCDT note"); \S{}9 introduction; \S{}9.1 row LN & minor \\
C13 & "(19.12)--(19.13)" \ensuremath{\to} "(19.13)" & \S{}0.2, row \S{}7 & cosmetic \\
C14 & "\S{}\S{}7.2--7.8 \ldots{} only three facts" \ensuremath{\to} "\S{}\S{}7.2--7.7" & \S{}7.2, "Metrics" & cosmetic \\
C15 & general-\(\mu\) threshold in E1 & \S{}7.8, Prop. 19.5\_LCDT, E1 & cosmetic \\
C16 & the kernel bounds are at the fixed start \(x_0\) & \S{}0.3, third bullet & cosmetic \\
\end{longtable}

With V27\textquotesingle s verdict, the following are also updated: \S{}0.1 (verification status), \S{}0.4 (review table, end-to-end estimate), \S{}0.5 row 16, the Conventions, \S{}6 (introduction), \S{}9.2--\S{}9.4 and the gap table (G20--G23).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\emph{End of the note.}

\end{document}